\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Kurt Hensel, Papers on p-adic Numbers, 1897–1905, and Theory of Algebraic Numbers, 1908. Original text with an AI translation into English},
pdfsubject={Five of the writings in which Kurt Hensel founded the p-adic numbers: his papers of 1897, 1901, 1904 and 1905 and the book Theorie der algebraischen Zahlen of 1908, with the expansion of algebraic numbers in power series, Hensel's lemma, prime divisors, the discriminant of a field and its inessential divisors, in German with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Kurt Hensel},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Hensel-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Hensel}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Hensel}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}

\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\UnitName{or}{1}{1\enspace Neue Begründung (1897)}
\UnitName{or}{2}{2\enspace Entwickelung in Potenzreihen}
\UnitName{or}{3}{3\enspace Neue Grundlagen der Arithmetik}
\UnitName{or}{4}{4\enspace Neue Begründung (1904)}
\UnitName{or}{B0}{5\enspace Vorrede}
\UnitName{or}{B1}{5.1\enspace Die positiven ganzen Zahlen}
\UnitName{or}{B2}{5.2\enspace Die Zahlen des Körpers K(p)}
\UnitName{or}{B3}{5.3\enspace Die ganzen rationalen Funktionen}
\UnitName{or}{B4}{5.4\enspace Zerlegung der ganzen Funktionen}
\UnitName{or}{B5}{5.5\enspace Algebraische Zahlen, ihre Größe}
\UnitName{or}{B6}{5.6\enspace Algebraische Zahlen für den Bereich von p}
\UnitName{or}{B7}{5.7\enspace Auflösung der Gleichungen, Divisoren}
\UnitName{or}{B8}{5.8\enspace Der Bereich eines Primdivisors}
\UnitName{or}{B9}{5.9\enspace Fundamentalsystem und Diskriminante}
\UnitName{or}{B10}{5.10\enspace Die Fundamentalform}
\UnitName{or}{B11}{5.11\enspace Darstellung der Divisoren}
\UnitName{or}{B12}{5.12\enspace Größe und Bereich einer Primzahl}
\UnitName{or}{B13}{5\enspace Sachregister}
\UnitName{en}{1}{1\enspace New foundation (1897)}
\UnitName{en}{2}{2\enspace Expansion in power series}
\UnitName{en}{3}{3\enspace New foundations of arithmetic}
\UnitName{en}{4}{4\enspace New foundation (1904)}
\UnitName{en}{B0}{5\enspace Preface}
\UnitName{en}{B1}{5.1\enspace The positive integers}
\UnitName{en}{B2}{5.2\enspace The numbers of the field K(p)}
\UnitName{en}{B3}{5.3\enspace Polynomials}
\UnitName{en}{B4}{5.4\enspace Factoring polynomials}
\UnitName{en}{B5}{5.5\enspace Algebraic numbers, their size}
\UnitName{en}{B6}{5.6\enspace Algebraic numbers for the domain of p}
\UnitName{en}{B7}{5.7\enspace Solving equations, divisors}
\UnitName{en}{B8}{5.8\enspace The domain of a prime divisor}
\UnitName{en}{B9}{5.9\enspace Fundamental system and discriminant}
\UnitName{en}{B10}{5.10\enspace The fundamental form}
\UnitName{en}{B11}{5.11\enspace Representation of the divisors}
\UnitName{en}{B12}{5.12\enspace Size and the domain of a prime}
\UnitName{en}{B13}{5\enspace Index}

\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\Drop{cover}{0}{Kurt Hensel}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1897 to 1908}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Kurt Hensel}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Papers on \(p\)-adic Numbers, and Theory of Algebraic Numbers\par}
\vskip 3.5mm
\noindent{\large\color{Ink}four papers and the book of 1908\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large How does one take a number apart as one takes a function apart, near one point at a time? Hensel lets the prime numbers be the points and expands every number in powers of a prime. Here one can follow the thought from the six pages of 1897 to the finished book: a new kind of number, equations that are solved step by step modulo higher and higher powers, prime factors for numbers of every field, and the discriminant.\par}
\vskip 3.5mm\noindent{\normalsize\color{Ink}Daniel E.~Otero translated the preface and the first four chapters of the book into English in 2018, for a reading group at Xavier University. We could not obtain his text; see \Go{edition}{Earlier translations}.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 8pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{or-1}{Original text, AI-transcribed}{German}
\ReadingChoice{en-1}{English translation}{AI translation of the four papers and the book}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents}\par\smallskip
\Go{en-1}{On a new foundation (1897)}\par\smallskip
\Go{en-3}{New foundations of arithmetic (1904)}\par\smallskip
\Go{en-B0}{The book of 1908: preface}\par\smallskip
\Go{en-B4}{Factoring polynomials, with Hensel's lemma}\par\smallskip
\Go{en-B10}{The fundamental form and the discriminant}\par
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers in the order of the years}
\THead
\par\addvspace{14pt}\Needspace{9\baselineskip}\noindent\Series{PAPERS, 1897--1905}\par\nobreak\vskip 5pt\Rule
\URow{1}{1}{Über eine neue Begründung der Theorie der algebraischen Zahlen}{On a New Foundation for the Theory of Algebraic Numbers}{\emph{Jahresber.\ Deutsch.\ Math.-Verein.} 6 (1897), pp.~83--88}
\URow{2}{2}{Ueber die Entwickelung der algebraischen Zahlen in Potenzreihen}{On the Expansion of Algebraic Numbers in Power Series}{\emph{Math.\ Ann.} 55 (1901), pp.~301--336}
\URow{3}{3}{Neue Grundlagen der Arithmetik}{New Foundations of Arithmetic}{\emph{J.\ reine angew.\ Math.} 127 (1904), pp.~51--84}
\URow{4}{4}{Über eine neue Begründung der Theorie der algebraischen Zahlen}{On a New Foundation for the Theory of Algebraic Numbers}{\emph{J.\ reine angew.\ Math.} 128 (1905), pp.~1--32}
\par\addvspace{14pt}\Needspace{9\baselineskip}\noindent\Series{THEORY OF ALGEBRAIC NUMBERS, VOLUME ONE (1908)}\par\nobreak\vskip 5pt\Rule
\URow{B0}{5}{Vorrede}{Preface}{Leipzig and Berlin: Teubner, 1908, pp.~III--VII}
\URow{B1}{5.1}{Erstes Kapitel. Die positiven ganzen Zahlen und die elementaren Rechenoperationen}{Chapter One. The Positive Integers and the Elementary Operations of Arithmetic}{Leipzig and Berlin: Teubner, 1908, pp.~1--16}
\URow{B2}{5.2}{Zweites Kapitel. Die Zahlen des Körpers \(K(p)\) und die elementaren Rechenoperationen}{Chapter Two. The Numbers of the Field \(K(p)\) and the Elementary Operations of Arithmetic}{Leipzig and Berlin: Teubner, 1908, pp.~17--46}
\URow{B3}{5.3}{Drittes Kapitel. Die ganzen rationalen Funktionen mit \(p\)-adischen Koeffizienten}{Chapter Three. Polynomials with \(p\)-Adic Coefficients}{Leipzig and Berlin: Teubner, 1908, pp.~47--61}
\URow{B4}{5.4}{Viertes Kapitel. Die Zerlegung der ganzen Funktionen mit \(p\)-adischen Koeffizienten in ihre irreduktiblen Faktoren}{Chapter Four. The Decomposition of Polynomials with \(p\)-Adic Coefficients into Their Irreducible Factors}{Leipzig and Berlin: Teubner, 1908, pp.~62--94}
\URow{B5}{5.5}{Fünftes Kapitel. Untersuchung der algebraischen Zahlen in bezug auf ihre Größe}{Chapter Five. A Study of Algebraic Numbers with Respect to Their Magnitude}{Leipzig and Berlin: Teubner, 1908, pp.~95--117}
\URow{B6}{5.6}{Sechstes Kapitel. Untersuchung der algebraischen Zahlen für den Bereich einer beliebigen Primzahl. Die \(p\)-adischen algebraischen Zahlen}{Chapter Six. The Study of Algebraic Numbers for the Domain of an Arbitrary Prime. The \(p\)-Adic Algebraic Numbers}{Leipzig and Berlin: Teubner, 1908, pp.~118--152}
\URow{B7}{5.7}{Siebentes Kapitel. Die Auflösung der ganzzahligen Gleichungen für den Bereich einer beliebigen Primzahl. Theorie der algebraischen Divisoren}{Chapter Seven. The Solution of Equations with Integer Coefficients for the Domain of an Arbitrary Prime Number. Theory of Algebraic Divisors}{Leipzig and Berlin: Teubner, 1908, pp.~153--179}
\URow{B8}{5.8}{Achtes Kapitel. Untersuchung der algebraischen Zahlen eines Körpers für den Bereich eines Primdivisors}{Chapter Eight. Investigation of the Algebraic Numbers of a Field for the Domain of a Prime Divisor}{Leipzig and Berlin: Teubner, 1908, pp.~180--213}
\URow{B9}{5.9}{Neuntes Kapitel. Die Darstellung der ganzen algebraischen Zahlen durch ein Fundamentalsystem und die Bestimmung der Körperdiskriminante. Das zu einem Divisor gehörige Ideal}{Chapter Nine. The Representation of Algebraic Integers by a Fundamental System and the Determination of the Discriminant of the Field. The Ideal Belonging to a Divisor}{Leipzig and Berlin: Teubner, 1908, pp.~214--260}
\URow{B10}{5.10}{Zehntes Kapitel. Die ganzen algebraischen Zahlen. Die Fundamentalform, die Fundamentalgleichung und die Fundamentaldiskriminante eines Körpers. Die wesentlichen und außerwesentlichen Diskriminantenteiler. Die gemeinsamen außerwesentlichen Diskriminantenteiler}{Chapter Ten. Algebraic Integers. The Fundamental Form, the Fundamental Equation, and the Fundamental Discriminant of a Field. Essential and Inessential Divisors of the Discriminant. Common Inessential Divisors of the Discriminant}{Leipzig and Berlin: Teubner, 1908, pp.~261--297}
\URow{B11}{5.11}{Elftes Kapitel. Die Darstellung der algebraischen Divisoren}{Chapter Eleven. The Representation of Algebraic Divisors}{Leipzig and Berlin: Teubner, 1908, pp.~298--325}
\URow{B12}{5.12}{Zwölftes Kapitel. Die Darstellung der algebraischen Zahlen ihrer Größe nach und für den Bereich einer Primzahl}{Chapter Twelve. The Representation of Algebraic Numbers in Magnitude and for the Domain of a Prime Number}{Leipzig and Berlin: Teubner, 1908, pp.~326--346}
\URow{B13}{}{Sachregister}{Subject Index}{Leipzig and Berlin: Teubner, 1908, pp.~347--349}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Hensel-or-1,level=0]{AI-transcribed original text}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}\VolumeStart{1}{Abhandlungen, 1897--1905}
\UnitStart{1}{No. 1}{1. Neue Begründung (1897) (1897)}
\Source{\emph{Jahresber.\ Deutsch.\ Math.-Verein.} 6 (1897), pp.~83--88}
\PaperTitle{\NFolio{HN97}{83}Über eine neue Begründung der Theorie der algebraischen Zahlen.}
\Center{Von K. Hensel in Berlin.}
Die Analogie zwischen den Resultaten der Theorie der algebraischen Functionen einer Variabeln und der der algebraischen Zahlen hat mir schon seit mehreren Jahren den Gedanken nahe gelegt, \NFolio{HN97}{84}die Zerlegung der algebraischen Zahlen mit Hülfe der idealen Primfactoren durch eine einfachere Behandlungsweise zu ersetzen, welche der Entwickelung der algebraischen Functionen in Potenzreihen für die Umgebung einer beliebigen Stelle völlig entspricht. Die Grundlagen dieser neuen Theorie liegen in den folgenden Sätzen:

Ist
\[f(x) = \alpha_0x^n + \alpha_1x^{n-1} + \cdots + \alpha_n = \alpha_0(x-x_1)\cdots(x-x_n) = 0\]
eine beliebige ganzzahlige Gleichung \(n^{\text{ten}}\) Grades, so genügt jede rationale ganzzahlige Function \(X = \varphi(x)\) von \(x\) ebenfalls einer ganzzahligen Gleichung \(F(X) = 0\) desselben Grades. Betrachtet man nun irgend eine solche Gleichung als Congruenz für eine beliebig hohe Potenz \(p^M\) einer reellen Primzahl als Modul (etwa für \(M = 10000\)), so besteht der Satz:

Die Congruenz:
\[F(X) \equiv 0 \ModB{\mon{p^M}}\]
besitzt genau so viele Wurzeln, als ihr Grad angiebt, wie groß auch der Exponent \(M\) angenommen werde, und jene \(n\) Congruenzwurzeln \(X_1\), \(X_2\), \(\cdots\), \(X_n\) können stets in Potenzreihen entwickelt werden, welche nach steigenden Potenzen von \(p\) fortschreiten und höchstens eine endliche Anzahl von Anfangsgliedern mit negativen Exponenten besitzen.

Im allgemeinen schreiten alle diese Entwickelungen nach Potenzen von \(p\) mit \Sp{ganzzahligen} Exponenten fort, d. h. sie können folgendermaßen geschrieben werden:
\[\EqKey{or-eq-4-1}X = \frac{A_{-h}}{p^h} + \cdots + \frac{A_{-1}}{p} + A_0 + A_1p + \cdots; \tag{1}\]
für diese Zahlen erhält man also genau dieselben Entwickelungen wie für eine algebraische Function in der Umgebung einer regulären Stelle.

Ausgenommen ist für jeden Zahlkörper nur eine beschränkte Anzahl von Primzahlen, nämlich die Teiler der Körperdiscriminante, oder, was im wesentlichen dasselbe ist, diejenigen Zahlen \(p\), welche zugleich in den Discriminanten \Sp{aller} Gleichungen \(F(X) = 0\) enthalten sind.\Fn{Man hat bei dieser zweiten Charakterisirung jener Ausnahmezahlen nur noch die sog. außerwesentlichen Discriminantenteiler jenes Körpers fortzulassen, welche ich in meiner Dissertation bestimmt habe.}

Für diese Zahlen schreiten nämlich jene Entwickelungen, genau \NFolio{HN97}{85}wie in der Umgebung eines Verzweigungspunktes eines algebraischen Gebildes, nicht nach ganzzahligen, sondern nach Potenzen von \(p\) mit rational gebrochenen Exponenten fort. Ist nämlich \(\pi_1 = \sqrt[d]{p}\) eine richtig gewählte \(d^{\text{te}}\) Wurzel aus \(p\), so erhält man für eine jener Wurzeln, etwa für \(X_1\), eine Entwickelung der folgenden Art:
\[\EqKey{or-eq-6-2}X_1 = \frac{A_{-h}}{\pi_1^h} + \cdots + \frac{A_{-1}}{\pi_1} + A_0 + A_1\pi_1 + \cdots \tag{2}\]

Sind ferner \(\pi_2\), \(\cdots\) \(\pi_d\) die zu \(\pi_1\) conjugirten \(d^{\text{ten}}\) Wurzeln aus \(p\), so stimmen die \(d\) conjugirten Entwickelungen:
\[\EqKey{or-eq-7-2a}X_i = \frac{A_{-h}}{\pi_i^h} + \cdots + \frac{A_{-1}}{\pi_i} + A_0 + A_1\pi_i + \cdots, (i = 1, 2, \cdots d) \tag{2a}\]
genau mit \(d\) von den \(n\) conjugirten Wurzeln von \(F(X) \equiv 0\) überein; jene \(d\) Entwickelungen hängen hier also genau in derselben Weise zusammen, wie die \(d\) Zweige einer algebraischen Function in der Umgebung eines Verzweigungspunktes \(V_d\) von der \((d-1)^{\text{ten}}\) Ordnung. Es sollen daher diese Primzahlen \Sp{Verzweigungszahlen} genannt werden.

Während diese Resultate wörtlich mit den entsprechenden Sätzen für algebraische Functionen übereinstimmen, müssen nunmehr zwei Bemerkungen hinzugefügt werden, durch welche sich die höhere Arithmetik principiell von jener anderen Theorie unterscheidet.

In den unter \Go{or-eq-4-1}{(1)} und \Go{or-eq-6-2}{(2)} gegebenen Entwickelungen der algebraischen Zahlen können nämlich die Coefficienten \(A\) naturgemäß nicht, wie dies in der Functionentheorie der Fall ist, als beliebige Constanten angenommen werden, vielmehr gehören sie für jede der \(n\) conjugirten Entwickelungen ganz bestimmten einfachen algebraischen Körpern an. Für eine bestimmte Wurzel, etwa für \(X_1\), sind nämlich \(A_{-h}\), \(\cdots\) \(A_0\), \(A_1\), \(\cdots\) sämtlich von der Form:
\[A = a_0 + a_1\alpha_1 + \cdots + a_{k-1}\alpha_1^{k-1},\]
wo \(\alpha_1\) eine der \(k\) Wurzeln einer auch modulo \(p\) irreduciblen Gleichung:
\[\varphi(\alpha) = \alpha^k + b_1\alpha^{k-1} + \cdots + b_k = (\alpha-\alpha_1)\cdots(\alpha-\alpha_k) = 0 \tag{3}\]
ist, und wo die Coefficienten \(a_0\), \(a_1\), \(\cdots\) \(a_{k-1}\) die Werte \(0\), \(1\), \(\cdots\), \(p-1\) annehmen können.

Ersetzt man nun in einer Wurzel \(X\) in \Go{or-eq-4-1}{(1)} oder in \Go{or-eq-6-2}{(2)} in allen Coefficienten \(A_i(\alpha_1)\) die algebraische Zahl \(\alpha_1\) der Reihe nach durch ihre conjugirten \(\alpha_2\), \(\cdots\) \(\alpha_k\), so ergeben sich \(k\) andere Entwickelungen, welche z. B. für \Go{or-eq-4-1}{(1)} folgendermaßen lauten:
\NFolio{HN97}{86}\[X^{(g)} = \frac{A_{-h}(\alpha_g)}{p^h} + \cdots + \frac{A_{-1}(\alpha_g)}{p} + A_0(\alpha_g) + \cdots, (g = 1, 2, \cdots k),\]
und jede von diesen ist einer der \(n\) conjugirten Wurzeln \(X_1\), \(\cdots\) \(X_n\) congruent. Zu jeder Wurzel (oder, für eine Verzweigungszahl \(p\), zu jedem Wurzelcyklus) gehören also \(k\) andere, welche ich \Sp{verbundene} Wurzeln oder Cyklen nennen möchte, von denen jede aus einer von ihnen dadurch hervorgeht, daß man alle Coefficienten \(A_i\) durch ihre conjugirten ersetzt.

Der zweite fundamentale Unterschied zwischen beiden Theorien ergiebt sich aus der folgenden Bemerkung: Für einen Verzweigungspunkt \(V_d\) sind die \(d\) conjugirten \(d^{\text{ten}}\) Wurzeln aus \(p\), nach welchen die \(d\) Entwickelungen \Go{or-eq-7-2a}{(2a)} fortschreiten, im allgemeinen die Wurzeln der reinen Gleichung:
\[\psi(\pi) = \pi^d-p = 0, \tag{4}\]
d. h. sie unterscheiden sich hier, wie in der anderen Theorie, einzig und allein durch die \(d\) conjugirten Kreisteilungseinheiten \(1\), \(\omega\), \(\omega^2\), \(\ldots\) \(\omega^{d-1}\), wenn
\[\omega = \cos\frac{2\pi}{d} + i\sin\frac{2\pi}{d}\]
angenommen wird.\Fn{In Wahrheit lauten jene reinen Gleichungen: \[\psi(\pi) = \pi^d-\varepsilon p = 0,\] wo \(\varepsilon\) eine bestimmte, durch \(p\) nicht teilbare Zahl des Körpers \(K(\alpha_1)\) ist. Da dieselbe für alle hier zu ziehenden Folgerungen unwesentlich ist, so wurde für diese kurze Darstellung der Theorie von ihr abgesehen.}

Eine Ausnahme macht nur der ganz specielle Fall, wenn die Anzahl \(d\) der für einen Verzweigungspunkt conjugirten Wurzeln \Go{or-eq-7-2a}{(2a)} durch die betrachtete Primzahl \(p\) teilbar ist, ein Fall, der nur für ganz specielle Teiler der Körperdiscriminante, nämlich nur für diejenigen vorkommen kann, welche \(\leqq n\) sind. Indessen haben gerade diese Zahlen der Wissenschaft große und bisher noch nicht überwundene Schwierigkeiten bereitet, und der Umstand, daß auch hier die Entwickelungen der Wurzeln im wesentlichen dieselben sind, wie für die gewöhnlichen Verzweigungspunkte, daß also jene Schwierigkeiten hier überhaupt nicht auftreten, scheint mir ein Beweis für die Berechtigung und Notwendigkeit dieser Theorie zu sein. In diesem Falle können nämlich die Zahlen \(\pi_1\), \(\pi_2\), \(\cdots\) \(\pi_d\) die conjugirten Wurzeln einer \Sp{nicht reinen} Gleichung \(d^{\text{ten}}\) Grades:
\[\psi(\pi) = \pi^d + p\varepsilon_{d-1}\pi^{d-1} + p\varepsilon_{d-2}\pi^{d-2} + \cdots + p\varepsilon_0 = 0\] \NFolio{HN97}{87}sein, deren sämtliche Coefficienten durch \(p\) teilbare ganze Zahlen des Körpers \(K(\alpha_1)\) sind, und deren constantes Glied \(p\varepsilon_0\) diese Primzahl nur einmal enthält. Auch in diesem Falle unterscheiden sich die Zahlen \(\pi_i\) von \(\sqrt[d]{p}\) nur durch Einheiten; nur sind dies nicht mehr die Kreisteilungseinheiten.

In der That, setzt man:
\[\pi = \omega\cdot\sqrt[d]{p},\]
so genügt \(\omega\) der Gleichung:
\[\omega^d + \sqrt[d]{p^{d-1}}\varepsilon_{d-1}\omega^{d-1} + \sqrt[d]{p^{d-2}}\varepsilon_{d-2}\omega^{d-2} + \cdots + \varepsilon_0 = 0,\]
d. h. \(\omega\) ist eine ganze algebraische Zahl, deren Norm \(\varepsilon_0\) \(p\) nicht enthält, also eine Einheit für \(p\). Je nachdem die conjugirten Zahlen \(\pi_1\), \(\cdots\) \(\pi_d\) für einen Verzweigungspunkt \(V_d\) einer reinen oder einer gemischten Gleichung \(d^{\text{ten}}\) Grades genügen, will ich diesen einen \Sp{Verzweigungspunkt der ersten} oder \Sp{der zweiten Art} nennen.

Alle diese Sätze können, wie in einer demnächst in den „Mathematischen Annalen“ erscheinenden Abhandlung dargelegt werden soll, mit sehr einfachen Hülfsmitteln und völlig unabhängig von der Theorie der Ideale begründet werden. Es soll jetzt noch der Zusammenhang dieser Theorie mit der der Ideale kurz dargelegt werden.

Jeder von den \(n\) conjugirten Entwickelungen \(X_1\), \(\cdots\) \(X_n\) einer rationalen Function \(X = \varphi(x)\) modulo \(p^M\) kann man, genau wie in der Theorie der algebraischen Functionen, je eine \Sp{Stelle} \((p, x_1)\), \(\cdots\) \((p, x_n)\) des zugehörigen algebraischen Zahlengebildes eindeutig zuordnen; eine solche Stelle \((p, x_i)\) ist dann \Sp{regulär} oder \Sp{singulär}, je nachdem die zugehörigen Entwickelungen aller Functionen \(X_i = \varphi(x_i)\) modulo \(p^M\) nach ganzen oder gebrochenen Potenzen von \(p\) fortschreiten, und sie ist eine singuläre oder Verzweigungsstelle der ersten oder der zweiten Art, je nachdem die zugehörige Zahl \(\pi\) einer reinen oder einer gemischten Gleichung \(\psi(\pi) = 0\) genügt. Eine beliebige Zahl \(X\) besitzt an der Stelle \((p, x_i)\) eine \(\varrho\)fache Nullstelle, wenn die Entwickelung von \(X_i\) erst mit der Potenz \(A_{\varrho}p^{\varrho}\) (bzw. \(A_{\varrho}\pi^{\varrho}\)) beginnt, und sie hat dort einen \(\varrho\)fachen Pol, wenn sie mit \(\frac{A_{-\varrho}}{p^{\varrho}}\) oder \(\frac{A_{-\varrho}}{\pi^{\varrho}}\) anfängt. Nach diesen Definitionen kann der Zusammenhang zwischen beiden Theorien einfach folgendermaßen ausgesprochen werden:

Ist \(p\) eine beliebige Primzahl und \(P\) ein idealer Primteiler von \(p\) für einen der \(n\) conjugirten Körper, etwa für \(K(x_1)\), so ist \NFolio{HN97}{88}diesem eine Stelle \((p, x_i)\) in der Weise zugeordnet, daß eine algebraische Zahl \(X\) dann und nur dann durch \(P^{\varrho}\) teilbar ist, wenn \(X\) an der zugehörigen Stelle eine \(\varrho\)fache Nullstelle hat, und daß sie \(P^{-\varrho}\) enthält, wenn \(X\) dort einen \(\varrho\)fachen Pol besitzt. Der Primteiler \(P\) ist dann vom Grade \(k\) (d. h. es ist \(Nm(P) = p^k\)), wenn zu der Stelle \((p, x_i)\) genau \(k\) verbundene Stellen gehören, und \(p\) ist genau durch \(P^d\) teilbar, wenn die zugehörige Stelle \((p, x_i)\) einem Verzweigungspunkte \((d-1)^{\text{ter}}\) Ordnung angehört, der von der ersten oder von der zweiten Art sein kann.

In zwei weiteren Arbeiten\Fn{Über die Bestimmung der Discriminante eines algebraischen Körpers. --- Über die Fundamentalgleichung und die außerwesentlichen Discriminantenteiler eines algebraischen Körpers, Göttinger Nachrichten v. J. 1897, Heft 3.} sind die hier auseinandergesetzten Principien auf die Lösung einiger Aufgaben angewendet worden, deren Lösung mit Hülfe der Idealtheorie noch nicht gelungen war.

\selectlanguage{german}\frenchspacing
\UnitStart{2}{No. 2}{2. Entwickelung in Potenzreihen (1901)}
\Source{\emph{Math.\ Ann.} 55 (1901), pp.~301--336}
\PaperTitle{\NFolio{HN01}{301}Ueber die Entwickelung der algebraischen Zahlen in Potenzreihen.}
\Center{Von}
\Center{\Name{Kurt Hensel} in Berlin.}
\Head{\SecKey{2-s1}§ 1.}
Es sei \(K(\omega)\) ein beliebiger Körper algebraischer Zahlen, \(n\) sein Grad; es sei ferner \(P\) ein Primdivisor einer beliebigen Primzahl \(p\) innerhalb \(K(\omega)\), und es mögen \(k\) die Ordnung, \(d\) der Grad von \(P\) sein, so dass: \(N(P) = p^k\), und \(p\) genau durch die Potenz \(P^d\) von \(P\) theilbar ist. Dann ist jede ganze Grösse \(\omega\) von \(K(\omega)\) modulo \(P\) einer einzigen von den \(p^k\) Zahlen:
\[\EqKey{or-eq-21-1}A = u_0 + u_1\alpha + \cdots + u_{k-1}\alpha^{k-1} \tag{1}\]
congruent, wenn die Coefficienten \(u_i\) auf die Reihe \(0\), \(1\), \(\cdots\) \(p-1\) beschränkt werden, und wenn \(\alpha\) eine Zahl von \(K(\omega)\) ist, welche modulo \(P\) einer \emph{irreductiblen} Congruenz \(k^{\text{ten}}\) Grades
\[\EqKey{or-eq-21-2}\varphi(t) = t^k + a_1t^{k-1} + \cdots + a_{\varkappa}\Sic{1} \equiv 0 \Mod{P} \tag{2}\]
mit modulo \(p\) reducirten ganzzahligen Coefficienten \(a_i\) genügt.

Ist dann \(\pi\) irgend eine Zahl des Körpers, welche durch \(P\), aber nicht durch \(P^2\) theilbar ist, so kann jede Zahl \(\omega\) von \(K(\omega)\), mag sie nun ganz oder gebrochen sein, für eine beliebig hohe Potenz \(P^M\) von \(P\) als Modul auf eine einzige Art in eine Reihe entwickelt werden
\[\EqKey{or-eq-22-3}\omega \equiv A_r\pi^r + A_{r+1}\pi^{r+1} + \cdots + A_{M-1}\pi^{M-1} \Mod{P^M}; \tag{3}\]
hier bedeuten die Coefficienten \(A_r\), \(A_{r+1}\), \(\cdots\) ganze Functionen der Form \Go{or-eq-21-1}{(1)} von \(\alpha\) mit modulo \(p\) reducirten Coefficienten, und \(r\) ist offenbar gleich der Potenz von \(P\), welche in \(\omega\) enthalten ist, d. h. gleich der Ordnungszahl von \(\omega\) in Bezug auf \(P\). Der Beweis dieser Behauptung kann sehr einfach entweder durch den Schluss von \(m\) auf \(m+1\), oder durch die Betrachtung der Anzahl \(p^{kM}\) der Modulo \(P^M\) incongruenten Zahlen von \(K(\omega)\) geführt werden. Wenn eine solche Congruenz \Go{or-eq-22-3}{(3)} wie dies im Folgenden häufig vorkommt, für jede noch so hohe Potenz des Moduls gilt, falls \NFolio{HN01}{302}man die Coefficienten \(A_r\), \(A_{r+1}\), \(\cdots\) nur weit genug berechnet, soll das letzte Glied und der Modul mitunter fortgelassen und diese Beziehung so geschrieben werden:
\[\omega \equiv A_r\pi^r + A_{r+1}\pi^{r+1} + A_{r+2}\pi^{r+2} + \cdots, \tag{3a}\]
ebenso, wie dies bei der Entwickelung einer analytischen Function in eine Potenzreihe geschieht.

Ohne diese Darstellung \Go{or-eq-22-3}{(3)} der Zahlen \(\omega\) in irgend einem wesentlichen Punkte zu ändern, kann man nun die beiden algebraischen Zahlen \(\alpha\) und \(\pi\) durch andere geeignet gewählte ersetzen, und zwar kann man für \(\alpha\) irgend eine Zahl:
\[\EqKey{or-eq-23-4}\overline{\alpha} = \alpha + A_1\pi + A_2\pi^2 + \cdots \tag{4}\]
wählen, welche zu \(\alpha\) modulo \(P\) congruent ist, und für \(\pi\) irgend eine Zahl:
\[\overline{\pi} = B_1\pi + B_2\pi^2 + \cdots, \tag{4a}\]
wo \(B_1 \gtrless 0\) ist, welche also \(P\) ebenfalls einmal und nur einmal enthält. Aus der grossen Menge der so sich ergebenden gleichwerthigen Grundzahlen \(\overline{\alpha}\) und \(\overline{\pi}\) für die Entwicklungen \Go{or-eq-22-3}{(3)} will ich nun die einfachsten und brauchbarsten auswählen.

Zuerst will ich die Zahlen \(A_1\), \(A_2\), \(\cdots\) in \Go{or-eq-23-4}{(4)} so bestimmen, dass die neue Zahl \(\overline{\alpha}\) der Congruenz \Go{or-eq-21-2}{(2)} nicht bloss für die erste Potenz des Moduls \(P\), sondern für eine beliebig hohe Potenz \(P^M\) desselben genügt. Diese Forderung kann man stets erfüllen. Ist nämlich die linke Seite von \Go{or-eq-21-2}{(2)} für \(t = \alpha\) genau durch \(P^l\) theilbar, wo \(l \geqq 1\) ist, so besteht für die algebraische Zahl \(\varphi(\alpha)\) eine Entwickelung:
\[\varphi(\alpha) = C_l\pi^l + C_{l+1}\pi^{l+1} + \cdots,\]
wo \(l \geqq 1\) und \(C_l > 0\Sic{2}\) ist. Ersetzt man dann \(\alpha\) durch:
\[\overline{\alpha} = \alpha + A_l\pi^l,\]
so wird:
\[\begin{aligned} \varphi(\overline{\alpha}) &\equiv \varphi(\alpha+A_l\pi^l) = \varphi(\alpha) + A_l\pi^l\varphi'(\alpha) + \cdots \\ &\equiv \pi^l(C_l + A_l\varphi'(\alpha)) + \cdots; \end{aligned}\]
Ist also \(\varphi'(\alpha)\) durch \(P\) nicht theilbar, so verschwindet für
\[A_l \equiv -\frac{C_l}{\varphi'(\alpha)} \Mod{P}\]
in der Entwickelung von \(\varphi(\overline{\alpha})\) auch das Glied \(l^{\text{ter}}\) Ordnung, und durch Fortsetzung jenes Verfahrens kann man erreichen, dass die Zahl \(\overline{\alpha}\) der Congruenz:
\[\varphi(\overline{\alpha}) \equiv 0 \Mod{P^M}\]
für jede noch so hohe Potenz von \(P\) als Modul genügt, ohne dass die ganzzahligen Coefficienten \(a_1 \cdots a_k\) der Function \(\varphi\) in \Go{or-eq-21-2}{(2)} sich geändert haben.

\NFolio{HN01}{303}Man zeigt aber sehr leicht, dass die Ableitung:
\[\varphi'(\alpha) = k\alpha^{k-1} + (k-1)a_1\alpha^{k-2} + \cdots + a_{k-1}\]
der modulo \(p\) irreductiblen Function \(\varphi(\alpha)\) niemals durch \(P\) theilbar sein kann; alsdann müssten ja alle Zahlencoefficienten \(ha_{k-h}\) die Primzahl \(p\) enthalten, oder alle diejenigen Coefficienten \(a_{k-h}\) durch \(p\) theilbar, also gleich Null sein, für welche der zugehörige Exponent \(h\) nicht \(p\) enthält. Dann enthielte aber \(\varphi(t)\) nur \(t^p\), es wäre also:
\[\varphi(t) = \psi(t^p) \equiv (\psi(t))^p \Mod{p},\]
d. h. es wäre \(\varphi(t)\) modulo \(p\) reducibel q. c. p.

Man kann also a priori die Zahl \(\alpha\) innerhalb \(K\) stets so gewählt voraussetzen, dass die Congruenz \Go{or-eq-21-2}{(2)} für eine beliebig hohe Potenz von \(P\) besteht, und dies soll im Folgenden bereits angenommen werden.

Etwas weniger einfach gestaltet sich die entsprechende Ueberlegung für die zweite Zahl \(\pi\). Da n. d. V. \(P\) den Grad \(d\) hat, so ist der Quotient \(\frac{\pi^d}{p}\) genau von der nullten Ordnung; man kann also \(d\) Zahlen \(B_0\), \(B_1\), \(\cdots\) \(B_{d-1}\) des Körpers \(K(\alpha)\) so bestimmen, dass die Summe:
\[\frac{\pi^d}{p} + B_{d-1}\pi^{d-1} + B_{d-2}\pi^{d-2} + \cdots + B_0 = B'\]
mindestens durch \(P^d\) theilbar ist; hierzu muss man nämlich für \(B_{d-1}\), \(\cdots\) \(B_0\) die negativ genommenen Coefficienten in der Entwickelung der Zahl \(\frac{\pi^d}{p}\) nach Potenzen von \(\pi\) wählen; speciell ist dabei \(B_0\) sicher von Null verschieden. Da ferner \(B'\) mindestens von der Ordnung \(d\) ist, so ist ganz ebenso:
\[\frac{B'}{p} + B_{d-1}'\pi^{d-1} + B_{d-2}'\pi^{d-2} + \cdots + B_0' = B'',\]
wo \(B''\) wieder mindestens durch \(P^d\) theilbar ist; ebenso ist:
\[\begin{array}{l} \frac{B''}{p} + B_{d-1}''\pi^{d-1} + B_{d-2}''\pi^{d-2} + \cdots + B_0'' = B''', \\ \hdotsfor{1} \end{array}\]
Setzt man also jeden dieser Werthe in die vorhergehende Gleichung ein, und schafft die Nenner fort, so erhält man die folgende Congruenz \(d^{\text{ten}}\) Grades für \(\pi\), welche für eine beliebig hohe Potenz \(P^M\) gilt:
\[\EqKey{or-eq-27-5}\psi(\pi) = \pi^d + pC_{d-1}\pi^{d-1} + pC_{d-2}\pi^{d-2} + \cdots + pC_0 \equiv 0 \Mod{P^M}. \tag{5}\]
Die Zahl \(\pi\) ist also eine Wurzel der Congruenz:
\[\psi(\tau) \equiv 0 \Mod{P^M},\]
deren Coefficienten \(C_i\) durch die Gleichungen:
\[\EqKey{or-eq-27-5a}C_i = B_i + pB_i' + p^2B_i'' + \cdots \tag{5a}\]
bestimmt sind; es sind also alle Coefficienten \(C_i\Sic{3}\) durch \(p\) theilbare Zahlen \NFolio{HN01}{304}des Körpers \(K(\alpha)\), von denen die letzte \(pC_0 = p(B_0 + \cdots)\) sicher keine höhere Potenz von \(p\) als die erste enthält. Jedoch sind hier die Coefficienten \(C_i\) im allgemeinen nicht modulo \(p\) reducirte ganzzahlige Functionen von \(\alpha\); je höher man vielmehr die Potenz \(P^M\) wählt, desto grösser werden auch jene Coefficienten \(C_i\) in \Go{or-eq-27-5a}{(5a)}.

Ich will aber jetzt zeigen, dass man die Zahl \(\pi\) stets durch eine äquivalente \(\overline{\pi}\) ersetzen kann, für welche die entsprechenden Coefficienten \(\overline{C}_i\) genau wie vorher bei der Function \(\varphi(t)\) ein für alle Mal dieselben Werthe haben, wie hoch auch die Potenz \(P^M\) angenommen werde. Hierzu führt die folgende Ueberlegung:

Betrachtet man in der Function \(\psi(\pi)\) in \Go{or-eq-27-5}{(5)} die einzelnen Summanden \(p^hB_i^{(h)}\Sic{4}\pi^i\), aus denen sie wegen \Go{or-eq-27-5a}{(5a)} besteht, so sind sie in Bezug auf den Divisor \(P\) alle von verschiedener Ordnung nämlich von den Ordnungen \(hd+i\), nur die beiden äussersten Glieder \(\pi^d\) und \(pB_0\) besitzen die gleiche Ordnungszahl \(d\). Wir theilen nun jene Function \(\psi(\pi)\) in zwei Theile \(\psi_0(\pi)\) und \(\psi_1(\pi)\), von denen der erste alle und nur die Glieder enthalten soll, deren Ordnungszahl \(\leqq \varkappa\) ist, wo \(\varkappa\) eine beliebige erst später zu bestimmende Zahl bedeutet, und wo \(\psi_1(\pi)\) aus allen übrigen Gliedern besteht. Schaffen wir dann in \Go{or-eq-27-5}{(5)} \(\psi_1(\pi)\) auf die rechte Seite und entwickeln diese Zahl wieder wie in \Go{or-eq-21-2}{(2\Sic{5})} nach Potenzen von \(\pi\), so ergiebt sich die Congruenz:
\[\EqKey{or-eq-29-6}\psi_0(\pi) \equiv D_l\pi^l + D_{l+1}\pi^{l+1} + \cdots \tag{6}\]
wo dann \(l > \varkappa\) ist und \(D_l \gtrless 0\) sein soll. Es ist also \(\psi_0(\pi)\) in Bezug auf \(P\) genau von der \(l^{\text{ten}}\) Ordnung.

Ich zeige nun, dass man für ein genügend gross gewähltes \(\varkappa\) die Zahl \(\pi\) durch eine äquivalente \(\overline{\pi} = \pi+\lambda\pi^r\) ersetzen kann, für welche \(\psi_0(\overline{\pi})\) in Bezug auf \(P\) nicht von der \(l^{\text{ten}}\) sondern mindestens von der \((l+1)^{\text{ten}}\) Ordnung ist. Durch Fortsetzung desselben Verfahrens erhält man dann zuletzt eine äquivalente Zahl \(\pi_0\) für welche \(\psi_0(\pi_0)\) von beliebig hoher Ordnung ist, d. h. \(\pi_0\) genügt dann der Congruenz:
\[\psi_0(\pi_0) \equiv 0 \Mod{P^M}\]
während \(\psi_0(\pi_0)\) nur aus einer endlichen Anzahl a priori bestimmter Glieder nämlich denjenigen besteht, deren Ordnung \(\leqq \varkappa\) ist und das ist es, was bewiesen werden sollte.

Ersetzt man nun in \(\psi_0(\pi)\) \(\pi\) durch \(\overline{\pi} = \pi+\lambda\pi^r\), so folgt wegen \Go{or-eq-29-6}{(6)}:
\[\EqKey{or-eq-31-7}\begin{aligned} \psi_0(\overline{\pi}) = \psi_0(\pi+\lambda\pi^r) &= \psi_0(\pi) + \lambda\pi^r\cdot\psi_0'(\pi) + \lambda^2\pi^{2r}\frac{\psi_0''(\pi)}{2!} + \cdots \\ &\equiv (D_l\pi^l + D_{l+1}\pi^{l+1} + \cdots) + \lambda\pi^r\psi_0'(\pi) + \cdots \end{aligned} \tag{7}\] \NFolio{HN01}{305}Die Zahlen:
\[\EqKey{or-eq-31-7a}\psi_0'(\pi), \frac{\psi_0''(\pi)}{2!}, \frac{\psi_0'''(\pi)}{3!}, \cdots \frac{\psi_0^{(d)}(\pi)}{d!} \tag{7a}\]
auf der rechten Seite sind nun alle so beschaffen, dass keine zwei Elemente einer und derselben Zahl \(\frac{\psi^{(i)}(\pi)}{i!}\Sic{6}\) dieselbe Ordnungszahl haben, da alle diese Ableitungen ganze Functionen von \(\pi\) von niedrigerem als dem \(d^{\text{ten}}\) Grade sind, deren Coefficienten nur ganzzahlige Potenzen von \(p\) enthalten. Jede dieser \(d\) Zahlen \Go{or-eq-31-7a}{(7a)} besitzt also die Ordnungszahl ihres niedrigsten Gliedes, welches leicht festzustellen ist. Es seien
\[\varrho_1, \varrho_2, \cdots \varrho_d \tag{7b}\]
die Ordnungszahlen der \(d\) Zahlen \Go{or-eq-31-7a}{(7a)}; offenbar bleiben dieselben einmal ungeändert, wenn \(\pi\) durch eine äquivalente Zahl \(\overline{\pi}\) ersetzt wird, dann aber auch, wenn \(\psi_0(\pi)\) durch die vollständige Function \(\psi(\pi)\) ersetzt wird, da beide Male nur Glieder höherer Ordnung hinzutreten, welche jene Anfangsglieder nicht beseitigen können. Auf der rechten Seite von \Go{or-eq-31-7}{(7)} besitzen dann die einzelnen Producte \(\lambda\pi^r\psi_0'(\pi)\), \(\lambda^2\pi^{2r}\frac{\psi_0''(\pi)}{2!}\), \(\cdots\) bezw. die Ordnungszahlen:
\[\varrho_1+r, \varrho_2+2r, \cdots \varrho_d+dr.\]
Es sei nun \(r_0\) die kleinste Zahl, für welche das erste Glied \(\lambda\pi^r\psi_0'(\pi)\) von niedrigerer Ordnung ist, als alle folgenden Glieder, für welche also:
\[\varrho_1+r_0 < \varrho_i+ir_0 \quad (i = 2, 3, \cdots d)\]
ist; dies ergiebt für \(r_0\) die Bedingung:
\[\EqKey{or-eq-31-7d}r_0 > -\frac{\varrho_i-\varrho_1}{i-1} \quad (i = 2, 3, \cdots d), \tag{7d}\]
also eine untere Grenze. Ist dann \(r\) eine beliebige Zahl \(\geqq r_0\), so sind in der Entwickelung:
\[\EqKey{or-eq-31-7e}\psi_0(\pi_0\Sic{7}+\lambda\pi^r) = \psi\Sic{8}(\pi) + \lambda\pi^r\psi_0'(\pi) + \lambda^2\pi^{2r}\frac{\psi_0''(\pi)}{2!} + \cdots \tag{7e}\]
alle folgenden Summanden von höherer Ordnung als das Anfangsglied \(C\lambda\pi^{r+\varrho_1}\) von \(\lambda\pi^r\psi_0'(\pi)\), es ist also wegen \Go{or-eq-31-7e}{(7e)} und \Go{or-eq-29-6}{(6)}:
\[\EqKey{or-eq-31-8}\begin{aligned} \psi_0(\overline{\pi}) &= \psi_0(\pi) + C\lambda\pi^{r+\varrho_1} + \cdots \\ &\equiv (D_l\pi^l + \cdots) + (C\lambda\pi^{r+\varrho_1} + \cdots). \end{aligned} \tag{8}\]
Wir verfügen jetzt über die noch willkürlich gelassene Zerlegung von \(\psi(\tau)\) in \(\psi_0(\tau)\) und \(\psi_1(\tau)\) so, dass wir in \(\psi_0(\pi)\) alle diejenigen Glieder aufnehmen, deren Ordnungszahlen gleich oder kleiner als \(r_0+\varrho_1\) sind. Dann ist in \Go{or-eq-31-8}{(8)} \(D_l\pi^l\) sicher von höherer als der \((r_0+\varrho_1)^{\text{ten}}\) Ordnung; wählt man dann \(r\) so, dass \(r+\varrho_1 = l\), also \(r = l-\varrho_1\) ist, so ist \(r \geqq r_0\), \NFolio{HN01}{306}die Entwickelung in der zweiten Klammer von \Go{or-eq-31-8}{(8)} beginnt also sicher mit dem \emph{niedrigsten} Gliede \(C\lambda\pi^l\), d. h. es wird:
\[\psi_0(\overline{\pi}) = \psi_0(\pi+\lambda\pi^r) \equiv (D_l+C\lambda)\pi^l + \cdots, \tag{8a}\]
und durch geeignete Wahl von \(\lambda\) \(\left(\text{nämlich durch } \lambda \equiv -\frac{D_l}{C} \Mod{P}\right)\) kann man dieses Anfangsglied, und durch analoges Weiterschliessen beliebig viele weitere Glieder zum Verschwinden bringen. Fasst man also dieses letzte und das vorher gefundene Resultat zusammen, so ergiebt sich der Satz:

Jede Zahl \(\omega\) des Körpers \(K\) kann für jede noch so hohe Potenz von \(P\) eindeutig in die Reihe:
\[\omega \equiv A_r\pi^r + A_{r+1}\pi^{r+1} + \cdots \Mod{P^M}\]
entwickelt werden. Die beiden Entwickelungszahlen \(\alpha\) und \(\pi\) können innerhalb des Körpers \(K(\omega)\) so ausgewählt werden, dass \(\alpha\) für jede noch so hohe Potenz von \(P\) der Congruenz:
\[\EqKey{or-eq-32-9}\varphi(t) = t^k + a_{k-1}t^{k-1} + \cdots + a_0 \equiv 0 \Mod{P^M} \tag{9}\]
mit modulo \(p\) reducirten ganzzahligen Coefficienten genügt. Ebenso kann man die Zahl \(\pi\) innerhalb \(K\) so wählen, dass sie für jede noch so hohe Potenz von \(P\) einer Congruenz:
\[\EqKey{or-eq-32-10}\psi(\tau) = \tau^d + pC_{d-1}\tau^{d-1} + pC_{d-2}\tau^{d-2} + \cdots + pC_0 \equiv 0 \Mod{P^M} \tag{10}\]
genügt, deren Coefficienten alle durch \(p\) theilbar sind, und deren letzter \(pC_0\) \(p\) nur einmal enthält: Die Coefficienten \(C_i\) dieser Congruenz sind ganze ganzzahlige Functionen von \(\alpha\), deren Zahlencoefficienten nicht nothwendig modulo \(p\) reducirt zu sein brauchen, aber sicher für jede noch so hohe Potenz von \(P^M\), als Modul unterhalb einer bestimmten Grenze liegen.

\Head{\SecKey{2-s2}§ 2.}
Im Allgemeinen wird die Congruenz \Go{or-eq-32-10}{(10)} deren Wurzel die Entwickelungszahl \(\pi\) ist, ganz ausserordentlich einfach, sie reducirt sich nämlich auf eine reine Congruenz:
\[\EqKey{or-eq-34-1}\psi(\tau) = \tau^d-Cp \equiv 0 \Mod{P^M} \tag{1}\]
in welcher \(C = a_0 + a_1\alpha + \cdots + a_{k-2}\Sic{9}\alpha^{k-1}\) eine ganze Function von \(\alpha\) mit modulo \(p\) reducirten Coefficienten ist; und zwar ist diese Wahl von \(\psi(\tau)\) nur in dem ganz singulären Falle nicht möglich, wenn der Grad \(d\) des Divisors durch die Primzahl \(p\) theilbar ist, ein Fall, der offenbar nur für \emph{gewisse} Theiler \(p\) der Köper\Sic{10}-Discriminante vorkommen kann, welche selbst höchstens gleich dem Grade \(n\) des betrachteten Körpers sein können; aber gerade diese ganz singulären Fälle zeigten bisher bei der Untersuchung Anomalien, welche nicht zu beseitigen waren, während bei dem \NFolio{HN01}{307}hier befolgten Verfahren niemals eine Ausnahme für die später abzuleitenden Resultate vorkommt.

Ist nämlich zunächst:
\[\psi(\tau) = \tau^d + pC_{d-1}\tau^{d-1} + \cdots + pC_0\]
und \(d\) durch \(p\) nicht theilbar, so ist die Ordnungszahl \(\varrho_1\) von
\[\psi'(\pi) = d\pi^{d-1} + p(d-1)C_{d-1}\pi^{d-2} + \cdots + pC_1\]
genau gleich \(d-1\), da das erste Glied diese Ordnung besitzt, und alle folgenden durch \(p\), also mindestens durch \(P^d\) theilbar sind. Genau ebenso folgt für alle höheren Ableitungen \(\frac{\psi^{(i)}(\pi)}{i!}\) dass ihre Ordnungszahlen:
\[\varrho_i \geqq d-i\]
sind. Also sind in diesem Falle die in \Go{or-eq-31-7d}{(7d)} des vorigen Abschnittes auftretenden Zahlen:
\[\frac{\varrho_1-\varrho_i}{i-1} \leqq \frac{(d-1)-(d-i)}{i-1} = 1,\]
man kann also in diesem Falle \(r_0 = 2\) wählen, und ist dann sicher, dass in der Entwickelung von \(\psi(\pi+\lambda\pi^2) = \psi(\pi) + \lambda\pi^2\psi'(\pi) + \cdots\) alle folgenden Glieder von höherer Ordnung sind als das Anfangsglied von \(\lambda\pi^2\psi'(\pi)\), welches die Ordnungszahl \(d+1 = 2+(d-1)\) besitzt. Man kann demnach in diesem Falle durch das im vorigen Abschnitte auseinandergesetzte Verfahren aus \(\psi(\pi)\) alle Glieder von höherer als der \(d^{\text{ten}}\) Ordnung herausschaffen d. h. alle ausser den beiden in \Go{or-eq-34-1}{(1)} auftretenden Summanden, man kann also in diesem Falle die Function \(\psi(\tau)\) von vorn herein in der Form \Go{or-eq-34-1}{(1)} gegeben annehmen.

Es sei jetzt \(d\) durch \(p\) theilbar, also:
\[d = p^se,\]
wo \(s > 0\) ist und \(e\) die Primzahl \(p\) nicht mehr enthält. Dann ist die Ordnungszahl \(\varrho_1\) von
\[\psi'(\pi) = d\pi^{d-1} + p(d-1)C_{d-1}\pi^{d-2} + \cdots + pC_1\]
höchstens gleich der des Anfangsgliedes \(d\pi^{d-1}\), da dieses sicher in \(\psi'(\pi)\) auftritt und sich niemals fortheben kann, d. h. es ist:
\[\varrho_1 \leqq sd+d-1,\]
während für alle folgenden Ordnungszahlen:
\[\varrho_i \geqq d\]
ist, da alle Ableitungen \(\frac{\psi^{(i)}(\pi)}{i!}\) mindestens durch \(p \sim P^d\) theilbar sind. Also ist in diesem Falle:
\[\frac{\varrho_1-\varrho_i}{i-1} \leqq sd+d-1-d = sd-1.\] \NFolio{HN01}{308}Wählt man also hier:
\[r_0 = sd,\]
so ist auch \(r_0 > 1\), und man ist sicher, dass in der Entwickelung von:
\[\psi(\pi+\lambda\pi^{sd}) = \psi(\pi) + \lambda\pi^{sd}\psi'(\pi) + \lambda^2\pi^{2sd}\frac{\psi''(\pi)}{2!} + \cdots\]
alle folgenden Summanden von höherer Ordnung sind, als das Anfangsglied von \(\lambda\pi^{sd}\psi'(\pi)\), welches seinerseits höchstens die Ordnung:
\[2sd+d-1\]
besitzt. Man kann also dadurch, dass man die Entwickelungszahl \(\pi\) durch Hinzufügung von Gliedern \(\lambda\pi^{sd} + \mu\pi^{sd+1} + \cdots\) ändert, (d. h. von Gliedern von gleicher oder höherer Ordnung als \(p^s\)) alle diejenigen Summanden aus \(\psi(\pi)\) fortschaffen, deren Ordnungszahl die Grenze \(2sd+d-1\) übersteigt. Da aber das Product \(p^{2s}\pi^{d-1}\) ebenfalls diese Ordnungszahl besitzt, so ergiebt sich leicht die Richtigkeit des in diesem allgemeinsten Falle geltenden Satzes:

Ist die Ordnungszahl \(d = p^se\) des Primtheilers \(P\) durch \(p\) theilbar, so kann man die Entwickelungszahl \(\pi\) innerhalb des Körpers \(K\) stets so auswählen, dass \(\pi\) für jede noch so hohe Potenz des Moduls \(P\) einer Congruenz:
\[\psi(\tau) = \tau^d + pC_{d-1}\tau^{d-1} + \cdots + pC_0 \equiv 0 \Mod{p^M}\Sic{11}\]
genügt, deren Coefficienten:
\[C_i = c_0 + c_1\alpha + \cdots + c_{k-1}\alpha^{k-1}\]
ganze Functionen von \(\alpha\) mit modulo \(p^{2s-1}\) reducirten Zahlencoefficienten \(c_k\) sind.

\noindent Ist z. B. \(d\) nur durch die erste Potenz von \(p\) theilbar, so sind in der Function \(\psi(\tau)\) die Coefficienten \(c_k\) modulo \(p\) reducirt.

In besonderen Fällen kann die Function \(\psi(\tau)\) auch noch weiter reducirt werden, jedoch bieten diese Specialfälle zunächst kein besonderes Interesse, ich werde aber auf sie in einem andern Zusammenhange genauer eingehen müssen, da sich aus ihnen gerade die bisher noch nicht betrachteten wahren Invarianten der einzelnen Körper \(K(\omega)\) ergeben; für die hier durchgeführte Untersuchung ist es allein wesentlich, dass eine bestimmt angebbare obere Grenze für die Grösse der Coefficienten \(C_i\) immer existirt.

\Head{\SecKey{2-s3}§ 3.}
Wir hatten bis jetzt den Körper \(K(\omega)\) für sich allein betrachtet und von seinen \(n-1\) conjugirten Körpern ganz abgesehen. Alle bis jetzt hergeleiteten Resultate bleiben aber bestehen, wenn man die algebraischen Zahlen \(\omega\) für einen Primdivisor innerhalb irgend eines Galois'schen Körpers \(\mathfrak{K}\) \NFolio{HN01}{309}betrachtet, unter welchem alle \(n\) zu \(K(\omega)\) conjugirten Körper enthalten sind. Ist nämlich \(\mathfrak{p}\) einer \emph{der} Primtheiler von \(p\) für diesen Körper \(\mathfrak{K}\), welcher in \(P\) aufgeht, so gilt ja jede Congruenz für eine beliebig hohe Potenz von \(P\) auch für eine jede Potenz \(\mathfrak{p}^M\) von \(\mathfrak{p}\).

Ich verändere jetzt die bisher angewandte Bezeichnung in der Weise, dass ich die algebraischen Zahlen \(\omega\) durch \(\omega_1\) bezeichne und es seien jedesmal \(\omega_2\), \(\omega_3\), \(\cdots\) \(\omega_n\) die \(n-1\) zu \(\omega_1\) conjugirten Zahlen.

Für eine Potenz \(\mathfrak{p}^M\) des soeben eingeführten Galois'schen Primtheilers sind nun auch alle \((n-1)\) zu \(\omega_1\) conjugirten Zahlen \(\omega_2\), \(\cdots\) \(\omega_n\) in ganz gleicher Weise in Reihen entwickelbar, wie vorher \(\omega_1\), und ihre Entwickelungszahlen \((\alpha', \pi')\), \((\alpha'', \pi'')\), \(\cdots\) bestimmen sich ganz entsprechend mit Hülfe derjenigen Primtheiler \(P'\), \(P''\), \(\cdots\) innerhalb \(K(\omega_2)\), \(K(\omega_3)\), \(\cdots\) welche durch denselben Galois'schen Divisor \(\mathfrak{p}\) ebenfalls theilbar sind und durch ihre Ordnungs- und Gradzahlen \((k', d')\), \((k'', d'')\), \(\cdots\).

Ich kehre jetzt zu den für \(K(\omega_1)\) gültigen Reihenentwickelungen zurück und betrachte neben diesem Zahlkörper noch die Körper algebraischer Zahlen, welche durch die beiden \emph{Gleichungen:}
\[\begin{aligned} \psi(t)\Sic{12} &= t^k + a_{k-1}t^{k-1} + \cdots + a_0 = 0, \\ \psi(\tau) &= \tau^d + pC_{d-1}\tau^{d-1} + \cdots + pC_0 = 0 \end{aligned} \tag{1}\]
definirt sind, wenn \(\varphi(t)\) und \(\psi(\tau)\) die linken Seiten derjenigen \emph{Congruenzen} \Go{or-eq-32-9}{(9)} und \Go{or-eq-32-10}{(10)} des \Go{or-2-s1}{§ 1} bedeuten, deren Wurzeln modulo \(\mathfrak{p}^M\) die Entwickelungszahlen \(\alpha\) und \(\pi\) von \(K(\omega)\) waren. Es seien
\[\alpha_1, \alpha_2, \cdots \alpha_k\]
die \(k\) conjugirten Wurzeln der ersten Gleichung, so dass:
\[\EqKey{or-eq-44-1a}\varphi(t) = (t-\alpha_1)(t-\alpha_2)\cdots(t-\alpha_k) \tag{1a}\]
ist, und ebenso mögen:
\[\pi_1^{(1)}, \pi_2^{(1)}, \cdots \pi_d^{(1)}\]
die Wurzeln der zweiten Gleichung
\[\EqKey{or-eq-44-1b}\psi_1(\tau) = \tau^d + pC_{d-1}^{(1)}\tau^{d-1} + \cdots + pC_0^{(1)} = \left(\tau-\pi_1^{(1)}\right)\cdots\left(\tau-\pi_d^{(1)}\right) \tag{1b}\]
sein, wenn in den Coefficienten \(C_{d-1}\), \(\cdots\) \(C_0\) \(\alpha\) durch die erste Wurzel \(\alpha_1\) von \(\varphi(\alpha) = 0\), ersetzt wird. In gleicher Weise seien allgemein:
\[\pi_1^{(i)}, \pi_2^{(i)}, \cdots \pi_d^{(i)} \quad (i = 1, \cdots k)\]
die Wurzeln der conjugirten Gleichung:
\[\psi_i(\tau) = \tau^d + pC_{d-1}^{(i)}\tau^{d-1} + \cdots + pC_0^{(i)} = \left(\tau-\pi_1^{(i)}\right)\cdots\left(\tau-\pi_d^{(i)}\right), \tag{1c}\]
wenn in den Gleichungscoefficienten \(\alpha\) durch \(\alpha_i\) ersetzt wird.

\NFolio{HN01}{310}Da die erste Gleichung sogar modulo \(p\) also sicher auch absolut irreductibel ist, und da ferner die zweite Gleichung \Go{or-eq-44-1b}{(1b)} nach dem bekannten Eisenstein'schen Theorem innerhalb des Körpers \(K(\alpha_1)\) irreductibel ist, so wird durch die Gesammtheit aller rationalen Functionen von \(\alpha_1\) und \(\pi_1^{(1)}\) ein Körper \(K\left(\alpha_1, \pi_1^{(1)}\right)\) des Grades
\[\nu = kd\]
constituirt, dessen \(\nu\) Conjugirten die Körper \(K\left(\alpha_i, \pi_g^{(i)}\right)\) sind.

Wir legen nun den weiteren Untersuchungen einen derjenigen Galois'schen Körper zu Grunde, unter dem sowohl die \(n\) conjugirten Körper \(K(\omega_h)\) als auch die \(\nu\) soeben betrachteten Körper \(K\left(\alpha_i, \pi_g^{(i)}\right)\) enthalten sind, und es sei \(\mathfrak{p}\) wieder ein in \(P\) enthaltener Primtheiler jenes Körpers.

Dann besteht der folgende Satz:

Die Entwickelungszahlen \(\alpha\) und \(\pi\) für den Körper \(K(\omega_1)\) sind für eine beliebig hohe Potenz von \(\mathfrak{p}\) je einer Wurzel der beiden Gleichungen \(\varphi(\alpha) = 0\) und \(\psi(\pi) = 0\) congruent, d. h. es ist:
\[\alpha \equiv \alpha_1,\quad \pi \equiv \pi_1^{(1)} \Mod{\mathfrak{p}^M}\]
wenn \(\alpha_1\) und \(\pi_1^{(1)}\) unter den conjugirten Wurzeln jener Gleichungen geeignet ausgewählt werden.

Ist nämlich \(\alpha\) die erste der beiden im \Go{or-2-s1}{§ 1} bestimmten Entwickelungszahlen für \(K(\omega_1)\), so war ja nach \Go{or-eq-44-1a}{(1a)}
\[\varphi(\alpha) = (\alpha-\alpha_1)(\alpha-\alpha_2)\cdots(\alpha-\alpha_k) \equiv 0 \Mod{\mathfrak{p}^M};\]
es muss daher einer oder mehrere von den rechts stehenden Factoren durch \(\mathfrak{p}\) theilbar sein; die zweite Möglichkeit kann aber nicht eintreten, denn enthielten z. B. \((\alpha-\alpha_1)\) und \((\alpha-\alpha_2)\) diesen Theiler, so müsste auch ihre Differenz \(\alpha_1-\alpha_2\) und demnach auch das Differenzenproduct \(\prod(\alpha_i-\alpha_k)\) d. h. die Discriminante \(D(\varphi)\) von \(\varphi(\alpha)\) durch \(\mathfrak{p}\) theilbar sein, d. h. \(D(\varphi)\) wäre durch die Primzahl \(p\) theilbar, und dies ist wegen der Irreductibilität von \(\varphi(t)\) modulo \(p\) ausgeschlossen. Also ist ein einziger von den \(k\) Linearfactoren etwa \((\alpha-\alpha_1)\) durch \(\mathfrak{p}^M\) theilbar, d. h. es ist in der That
\[\EqKey{or-eq-49-2}\alpha \equiv \alpha_1 \Mod{\mathfrak{p}^M}. \tag{2}\]

Ist ferner \(\pi\) die zweite Entwickelungszahl für \(K(\omega_1)\), so ist wegen \Go{or-eq-49-2}{(2)}
\[\psi(\pi, \alpha) \equiv \psi(\pi, \alpha_1) \equiv \psi_1(\pi) \Mod{\mathfrak{p}^M},\]
also ist
\[\psi(\pi) \equiv \psi_1(\pi) = \left(\pi-\pi_1^{(1)}\right)\left(\pi-\pi_2^{(1)}\right)\cdots\left(\pi-\pi_d^{(1)}\right) \equiv 0 \Mod{\mathfrak{p}^M},\]
und man zeigt wiederum leicht, dass einer, aber auch nur einer jener \(d\) Linearfactoren, für sich durch eine beliebig hohe Potenz von \(\mathfrak{p}\) theilbar \NFolio{HN01}{311}ist, während die Ordnungszahlen aller übrigen Factoren unterhalb einer a priori angebbaren Grenze liegen müssen, wenn \(M\) grösser und grösser angenommen wird.

In der That, enthielten zwei jener Factoren etwa \(\left(\pi-\pi_1^{(1)}\right)\) und \(\left(\pi-\pi_2^{(1)}\right)\) beide eine beliebig hoch angenommene Potenz \(\mathfrak{p}^{\mathfrak{M}}\) von \(\mathfrak{p}\), so wäre auch ihre Differenz \(\pi_1^{(1)}-\pi_2^{(1)}\), also auch die Discriminante der Gleichung \(\psi_1(\pi) = 0\)
\[D(\psi) = \prod_{g \gtrless h}\left(\pi_g^{(1)}-\pi_h^{(1)}\right)\]
mindestens durch \(\mathfrak{p}^{\mathfrak{M}}\) theilbar, und dies ist nicht der Fall, sobald nur \(\mathfrak{M}\) grösser als die Ordnungszahl jener Gleichungsdiscriminante in Bezug auf \(\mathfrak{p}\) angenommen wird. Also ist in der That einer und nur einer jener \(d\) Factoren etwa \(\pi-\pi_1^{(1)}\) durch \(\mathfrak{p}^M\) theilbar, d. h. es ist für jede noch so hohe Potenz von \(\mathfrak{p}\)
\[\pi \equiv \pi_1^{(1)} \Mod{\mathfrak{p}^M},\]
und somit ist die oben für \(\alpha\) und \(\pi\) aufgestellte Behauptung in ihrem ganzen Umfange bewiesen. Im Folgenden können und sollen also jetzt als Entwickelungszahlen nicht mehr die beiden Zahlen \(\alpha\) und \(\pi\) des Körpers \(K(\omega)\), sondern die hier gefundenen Zahlen \(\alpha_1\) und \(\pi_1^{(1)}\) des Körpers \(K\left(\alpha_1, \pi_1^{(1)}\right)\) von der \(\nu^{\text{ten}}\) Ordnung benutzt werden, und man findet so, dass die Zahl \(\omega\) modulo \(\mathfrak{p}^M\) einer Zahl
\[\omega^{(0)} = A_r^{(1)}\pi_1^{(1)^{r}} + A_{r+1}^{(1)}\pi_1^{(1)^{r+1}} + \cdots\]
des Körpers \(K\left(\alpha_1, \pi_1^{(1)}\right)\) congruent ist, welche nur von der \(\nu^{\text{ten}}\) Ordnung ist. Hieraus folgt aber ohne Weiteres, dass auch überhaupt jede Zahl \(\overline{\omega} = \varphi(\omega)\) des Körpers \(K(\omega)\) der entsprechenden Zahl \(\overline{\omega}^{(0)} = \varphi(\omega^{(0)})\) des Körpers \(K\left(\alpha_1, \pi_1^{(1)}\right)\) congruent ist, dass also der ganze Körper \(K(\omega)\) eindeutig umkehrbar modulo \(\mathfrak{p}^M\) auf den Körper \(K\left(\alpha_1, \pi_1^{(1)}\right)\) abgebildet ist.

In genau derselben Weise zeigt man, dass überhaupt alle \(n\) conjugirten Körper
\[K(\omega_1),\quad K(\omega_2),\quad \cdots K(\omega_n)\]
für einen und denselben Divisor \(\mathfrak{p}^M\) eindeutig auf \(n\) andere Körper:
\[K\left(\alpha_1, \pi_1^{(1)}\right), K\left(\alpha_1', \pi_1'^{(1)}\right), \cdots K\left(\alpha_1^{(n)}, \pi_1^{(n)}\right)\]
niedrigerer Ordnung abgebildet sind, welche in genau derselben Weise gefunden werden, wie der erste \(K\left(\alpha_1, \pi_1^{(1)}\right)\).

\NFolio{HN01}{312}\Head{\SecKey{2-s4}§ 4.}
Es sei jetzt \(\omega_1\) eine beliebige ganze Zahl des vorher betrachteten Körpers \(n^{\text{ter}}\) Ordnung, \(\omega_1\), \(\omega_2\), \(\cdots\) \(\omega_n\) ihre conjugirten und
\[F(\omega) = (\omega-\omega_1)(\omega-\omega_2)\cdots(\omega-\omega_n) = \omega^n + b_{n-1}\omega^{n-1} + \cdots + b_0 = 0 \tag{1}\]
die ganzzahlige Gleichung, deren Wurzeln sie sind, und es seien \(K(\omega_1)\), \(K(\omega_2)\), \(\cdots\) \(K(\omega_n)\) die zugehörigen \(n\) conjugirten Körper. Sind dann \(\omega_1^{(0)}\), \(\omega_2^{(0)}\), \(\cdots\) \(\omega_n^{(0)}\) die im vorigen Abschnitte gefundenen \(n\) Reihen der Körper \(K\left(\alpha_1, \pi_1^{(1)}\right)\), \(K\left(\alpha_1', \pi_1'^{(1)}\right)\), \(\cdots\) denen diese Zahlen modulo \(\mathfrak{p}^M\) congruent sind, wenn \(\mathfrak{p}\) jetzt einen Primtheiler des Körpers
\[K\left(\omega_1, \omega_2, \cdots \omega_n; \omega_1^{(0)}, \omega_2^{(0)}, \cdots \omega_n^{(0)}\right)\]
bedeutet, so besteht für diesen Modul und für ein variables \(\omega\) die Congruenz:
\[\EqKey{or-eq-54-2}F(\omega) \equiv \left(\omega-\omega_1^{(0)}\right)\left(\omega-\omega_2^{(0)}\right),\Sic{13} \cdots \left(\omega-\omega_n^{(0)}\right) \Mod{\mathfrak{p}^M} \tag{2}\]
und aus ihr folgt, dass allgemein:
\[F\left(\omega_i^{(0)}\right) \equiv 0 \Mod{\mathfrak{p}^M} \quad (i = 1, 2, \cdots n),\]
dass also jede dieser Reihen eine Wurzel der Congruenz \(F(\omega) \equiv 0 \Mod{\mathfrak{p}^M}\) ist.

Alle diese Zahlen \(\omega_1^{(0)}\), \(\omega_2^{(0)}\), \(\cdots\) \(\omega_n^{(0)}\) sind modulo \(\mathfrak{p}^M\) incongruent, da sonst wegen \Go{or-eq-54-2}{(2)} die Gleichungsdiscriminante von \(F(\omega)\) durch \(\mathfrak{p}^M\) theilbar, also identisch Null sein müsste, während doch \(\omega_1\) n. d. V. von der \(n^{\text{ten}}\) Ordnung ist. Ist ferner \(\overline{\omega}\) irgend eine algebraische Zahl, welche ebenfalls die Congruenz \(F(\omega) \equiv 0\) für die \(M^{\text{te}}\) Potenz von \(\mathfrak{p}\) oder eines Primtheilers \(\overline{\mathfrak{p}}\) von \(\mathfrak{p}\) für einen Oberkörper befriedigt, so folgt aus der Congruenz:
\[\EqKey{or-eq-55-2a}F(\overline{\omega}) \equiv \left(\overline{\omega}-\omega_1^{(0)}\right)\left(\overline{\omega}-\omega_2^{(0)}\right)\cdots\left(\overline{\omega}-\omega_n^{(0)}\right) \equiv 0 \Mod{\overline{\mathfrak{p}}^M} \tag{2a}\]
dass \(\overline{\omega}\) einer, aber auch nur einer der \(n\) Zahlen \(\omega_i^{(0)}\) congruent sein muss für eine beliebig hohe Potenz eines Primtheilers \(\overline{\mathfrak{p}}\) von \(\mathfrak{p}\) innerhalb des Körpers \(K\left(\omega_i^{(0)}, \omega_i, \overline{\omega}\right)\).

Man kann aber diese \(n\) Zahlen \(\omega_i^{(0)}\) auch einfach als Wurzeln der Congruenz:
\[\EqKey{or-eq-56-3}F(\omega) \equiv 0 \Mod{p^M} \tag{3}\]
definiren, wenn \(p\) die zum Divisor \(\mathfrak{p}\) gehörige reelle Primzahl bedeutet. Um dies z. B. für die erste Congruenzwurzel \(\omega_1^{(0)}\) zu beweisen, substituire ich sie in \(F(\omega)\), entwickle \(F(\omega_1^{(0)})\) nach Potenzen von \(\alpha_1\) und \(\pi_1^{(1)}\) und reducire sie dann mit Hülfe der Gleichungen \(\varphi(\alpha_1) = 0\), \(\psi_1(\pi_1^{(1)}) = 0\) bezw. auf den \((k-1)^{\text{ten}}\) und \((d-1)^{\text{ten}}\) Grad in \(\alpha_1\) und \(\pi_1^{(1)}\). Dann geht die Congruenz \(F(\omega_1^{(0)}) \equiv 0 \Mod{\mathfrak{p}^M}\) über in:
\[\EqKey{or-eq-56-4}F\left(\omega_1^{(0)}\right) \equiv \sum_{g=0}^{k-1}\sum_{h=0}^{d-1} a_{gh}\alpha_1^g\pi_1^{(1)^{h}} \equiv 0 \Mod{\mathfrak{p}^M} \tag{4}\] \NFolio{HN01}{313}oder einfacher geschrieben in:
\[\EqKey{or-eq-56-4a}F\left(\omega_1^{(0)}\right) \equiv A_0^{(0)} + A_1^{(0)}\pi_1^{(1)} + \cdots + A_{d-1}^{(0)}\pi_1^{(1)^{d-1}} \equiv 0 \Mod{\mathfrak{p}^M}, \tag{4a}\]
wo die Coefficienten \(A_i^{(0)}\) ganzzahlige Functionen des \((k-1)\Sic{14}\) Grades von \(\alpha_1\) sind. Ich zeige nun, dass die \(\nu\) algebraischen Zahlen
\[a_1^g\Sic{15}\pi_1^{(1)^{h}} \quad \left(\begin{aligned} g &= 0, 1, \cdots k-1 \\ h &= 0, 1, \cdots d-1 \end{aligned}\right) \tag{5}\]
modulo \(\mathfrak{p}^M\) rational unabhängig sind, dass also eine Congruenz \Go{or-eq-56-4}{(4)} oder \Go{or-eq-56-4a}{(4a)} dann und nur dann bestehen kann, wenn alle \(\nu\) einzelnen Summanden \(a_{gh}\alpha_1^g\pi_1^{(1)^{h}}\) für sich durch \(\mathfrak{p}^M\) theilbar sind. Ist das bewiesen, so folgt ja ohne Weiteres, da die \(a_{gh}\) reelle Zahlen sind, dass jeder einzelne Zahlcoefficient \(a_{gh}\) durch eine beliebig hohe Potenz \(p^{\overline{M}}\) von \(p\) theilbar ist, d. h. es zeigt sich, dass \(\omega_1^{(0)}\) in der That eine Wurzel der Congruenz \Go{or-eq-56-3}{(3)} ist.

Beim Beweise kann und will ich annehmen, dass die in allen Zahlcoefficienten \(a_{gh}\) gemeinsam enthaltene Potenz von \(p\) bereits durch Division beseitigt ist, ohne dass sich dadurch der Modul \(\mathfrak{p}^M\) auf Eins reducirt hat; denn anderenfalles wäre ja die Behauptung bereits bewiesen. Ist dann in der Reihe \(A_0^{(0)}\), \(A_1^{(0)}\), \(\cdots\) in \Go{or-eq-56-4a}{(4a)}. \(A_h^{(0)}\) der erste Coefficient, welcher nicht durch \(p\) theilbar ist, und ist \(\mathfrak{p}^{\delta}\) die Potenz des Primdivisors \(\mathfrak{p}\), welche genau in \(\pi_1^{(1)}\) enthalten ist, so betrachte ich die Congruenz \Go{or-eq-56-4a}{(4a)} für den Modul \(\mathfrak{p}^{(h+1)\delta}\); dann reducirt sie sich auf:
\[A_h^{(0)}\pi_1^{(1)^{h}} \equiv 0 \Mod{\mathfrak{p}^{(h+1)\delta}},\]
weil alle vorhergehenden Elemente durch \(p\) also durch \(p^{d\delta}\Sic{16}\), alle folgenden mindestens durch \(\pi_1^{(1)^{h+1}}\) theilbar sind; da aber \(\pi_1^{(1)^{h}}\) nur \(\mathfrak{p}^{h\delta}\) enthält; so muss \(A_h^{(0)}\) durch \(\mathfrak{p}^{\delta}\) also entgegen der vorher gemachten Annahme durch \(p\) theilbar sein, und damit ist die soeben aufgestellte Behauptung bewiesen. Ist ferner umgekehrt \(\overline{\omega}\) irgend eine Wurzel der Congruenz \Go{or-eq-56-3}{(3)} modulo \(p^M\), so gilt sie auch für den Modul \(\overline{\mathfrak{p}}^M\) wenn \(\overline{\mathfrak{p}}\) irgend ein Primtheiler von \(p\) ist, also muss \(\overline{\omega}\) einer der \(n\) Zahlen \(\omega_1^{(0)}\), \(\omega_2^{(0)}\), \(\cdots\), \(\omega_n^{(0)}\) modulo \(\overline{\mathfrak{p}}^M\) congruent sein, wenn \(\overline{\mathfrak{p}}\) den in \Go{or-eq-55-2a}{(2a)} benützten Divisor von \(\mathfrak{p}\) bedeutet.

Es sei nun \(\omega^{(1)}\) irgend eine der \(n\) Congruenzwurzeln von
\[\EqKey{or-eq-58-6}F(\omega) \equiv 0 \Mod{\overline{\mathfrak{p}}^M}; \tag{6}\]
diese algebraische Zahl sei von der \(\nu^{\text{ten}}\) Ordnung und
\[\omega^{(1)}, \omega^{(2)}, \cdots \omega^{(\nu)} \tag{7}\]
seien ihre \(\nu\) conjugirten Zahlen für den Körper \(\nu^{\text{ter}}\) Ordnung \(K(\alpha_1, \pi_1^{(1)})\). Da nach dem soeben bewiesenen Satze \(\omega^{(1)}\) dann auch die Congruenz
\NFolio{HN01}{314}\[F(\omega^{(1)}) \equiv 0 \Mod{p^M}\]
befriedigt, so gilt dasselbe auch für alle \(\nu\) conjugirten Zahlen \(\omega^{(k)}\), d. h. alle diese Zahlen sind Wurzeln der Congruenz \Go{or-eq-58-6}{(6)}, wenn man hier wie im Folgenden unter \(\overline{\mathfrak{p}}\) einen Theiler von \(p\) versteht, welcher für den hier betrachteten Zahlkörper den Charakter eines Primdivisors hat. Ferner sind aber jene \(\nu\) conjugirten Zahlen \(\omega^{(i)}\) modulo \(\overline{\mathfrak{p}}^M\) incongruent; denn anderenfalls würde ja ihre Discriminante ebenfalls \(\overline{\mathfrak{p}}^M\) enthalten, oder da sie eine reelle Zahl ist, durch eine beliebig hohe Potenz von \(p\) theilbar sein; jene Discriminante müsste also Null sein, d. h. der Körper \(K(\omega^{(1)})\) wäre von niedrigerer als der \(\nu^{\text{ten}}\) Ordnung. Dies ist aber sicher nicht der Fall; denn wir zeigten im \Go{or-2-s3}{§ 3}, dass jeder Körper \(K(\alpha_1, \pi_1^{(1)})\) genau von der Ordnung \(\nu = kd\) und nicht von niedrigerer Ordnung ist.

Also sind die \(\nu\) zu \(\omega^{(1)}\) conjugirten algebraischen Zahlen modulo \(\overline{\mathfrak{p}}^M\) genau \(\nu\) unter den \(n\) Wurzeln \(\omega_1^{(0)}\), \(\omega_2^{(0)}\), \(\cdots\) \(\omega_n^{(0)}\) congruent und können also für dieselben gesetzt werden.

So ergiebt sich das Resultat, dass die \(n\) conjugirten Körper \(K(\omega_1)\), \(K(\omega_2)\), \(\cdots\) \(K(\omega_n)\) für eine beliebig hohe Potenz eines Primdivisors \(\mathfrak{p}\) als Modul eindeutig auf andere und zwar ebenfalls conjugirte Körper abgebildet werden können, deren Ordnungszahlen dann natürlich im Allgemeinen kleiner sind, als \(n\). Ohne die Allgemeinheit der folgenden Ueberlegungen zu beschränken, können wir annehmen, dass bei dieser Zuordnung \emph{drei} Systeme solcher conjugirten Körper auftreten. Es seien:
\[\lambda, \mu, \nu\]
die Ordnungszahlen jener Körper; dann ist also:
\[\lambda+\mu+\nu = n,\]
und es mögen der Reihe nach:
\[\gamma_1, \gamma_2, \cdots \gamma_{\lambda};\quad \delta_1, \delta_2, \cdots \delta_{\mu};\quad \varepsilon_1, \varepsilon_2, \cdots \varepsilon_{\nu}\]
die conjugirten Zahlen jener Körper sein, welche bezw. den \(n\) conjugirten Zahlen \(\omega_1\), \(\cdots\) \(\omega_n\) modulo \(\mathfrak{p}^M\) congruent sind. Dann sind also die \(n\) Körper \(K(\omega_1)\), \(\cdots\) \(K(\omega_n)\) modulo \(\mathfrak{p}^M\) eindeutig auf die \(n\) Körper
\[K(\gamma_1), \cdots K(\gamma_{\lambda});\quad K(\delta_1), \cdots K(\delta_{\mu});\quad K(\varepsilon_1), \cdots K(\varepsilon_{\nu})\]
abgebildet.

Man beweist nun leicht, dass dies die Körper niedrigster Ordnung sind, auf welche jene Körper \(K(\omega_{\varrho})\) eindeutig abgebildet werden können. Könnte man nämlich \(K(\omega_1)\) modulo \(\mathfrak{p}^M\) eindeutig auf einen Körper \(K(\xi)\) von niedrigerer als der \(\lambda^{\text{ten}}\) Ordnung abbilden, so würde dasselbe auch für den zu \(K(\omega_1)\) congruenten Körper \(K(\gamma_1)\) gelten; auch dieser wäre also modulo \(\mathfrak{p}^M\) von niedrigerer als der \(\lambda^{\text{ten}}\) Ordnung, während doch umgekehrt \NFolio{HN01}{315}a. S. 313 bewiesen wurde, dass die algebraischen Zahlen \(\alpha_1^g\pi_1^{(1)^{h}}\) eines jeden solchen Körpers modulo \(p^M\) also auch modulo \(\mathfrak{p}^M\) rational unabhängig sind, und dass ihre Anzahl gleich der Ordnungszahl von \(K(\gamma)\) ist.

\Head{\SecKey{2-s5}§ 5.}
Da die im vorigen Abschnitte gefundenen \(n\) algebraischen Zahlen: \(\gamma_g\), \(\delta_h\), \(\varepsilon_i\) modulo \(\mathfrak{p}^M\) den \(n\) conjugirten algebraischen Zahlen \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) congruent sind, so erhält man modulo \(\mathfrak{p}^M\) die für ein variables \(\omega\) geltende Zerlegung:
\[\begin{aligned} F(\omega) &\equiv ((\omega-\gamma_1)\cdots(\omega-\gamma_{\lambda}))((\omega-\delta_1)\cdots(\omega-\delta_{\mu}))((\omega-\varepsilon_1)\cdots(\omega-\varepsilon_{\nu})) \\ &\equiv F_1(\omega)F_2(\omega)F_3(\omega) \Mod{\mathfrak{p}^M} \end{aligned} \tag{1}\]
wo \(F_1(\omega)\), \(F_2(\omega)\), \(F_3(\omega)\) die ganzen ganzzahligen Functionen sind, deren Wurzeln die conjugirten algebraischen Zahlen \(\gamma_g\), \(\delta_h\), \(\varepsilon_i\) sind. Jede dieser Functionen ist für eine genügend hohe Potenz von \(\mathfrak{p}\) als Modul irreductibel; wäre nämlich z. B.:
\[F_1(\omega) \equiv \Phi_1(\omega)\Psi_1(\omega) \Mod{\mathfrak{p}^M}\]
so ergäbe sich für \(\omega = \gamma_1\), dass einer der beiden Factoren von niedrigerem als dem \(\lambda^{\text{ten}}\) Grade \(\Phi_1(\gamma_1)\) oder \(\Psi_1(\gamma_1)\) durch eine beliebig hohe Potenz von \(\mathfrak{p}\) theilbar sein müsste, d. h. es wäre möglich, den Körper \(K(\gamma_1)\) modulo \(\overline{\mathfrak{p}}^M\) auf einen solchen niedrigerer Ordnung abzubilden. Ebenso leicht zeigt man auch, dass jene drei irreductiblen Factoren modulo \(\mathfrak{p}^M\) incongruent sind, da ja sonst z. B. eine Zahl \(\gamma_g\) einer anderen \(\delta_h\) modulo \(\mathfrak{p}^M\) congruent sein müsste. Besteht aber eine Zerlegung von \(F(\omega)\) in irreductible \emph{ganzzahlige} Factoren für diese beliebig hohe Potenz \(\mathfrak{p}^M\) eines Primdivisors, so besteht offenbar die gleiche Zerlegung für eine beliebig hohe Potenz \(p^{\overline{M}}\) der zugehörigen Primzahl \(p\), und auch für sie sind jene Factoren incongruent und irreductibel. Ist umgekehrt
\[F(\omega) \equiv F_1(\omega)F_2(\omega)F_3(\omega) \Mod{p^M} \tag{2}\]
eine solche Zerlegung modulo \(p^M\), so gilt sie auch für jedes \(\overline{\mathfrak{p}}^M\) wenn \(\overline{\mathfrak{p}}\) irgend ein Primfactor von \(p\) ist und die Wurzeln der Gleichungen \(F_i(\omega) = 0\) sind für diesen Modul bezw. den \(n\) conjugirten Zahlen \(\omega_1\), \(\omega_2\), \(\cdots\) \(\omega_n\) congruent. Welchen unter den Primdivisoren \(\overline{\mathfrak{p}}\) von \(p\) man also auch der Untersuchung zu Grunde legt, man gelangt stets zu denselben \(n\) Reihenentwickelungen für die \(n\) Zahlen \(\omega_i\), nur wird die Zuordnung derselben eine andere, wenn man den Primdivisor \(\mathfrak{p}\) durch einen anderen \(\mathfrak{p}'\) ersetzt; und da diese Zuordnung für alle Sätze der Idealtheorie ganz unwesentlich ist, so eröffnet sich hier der Weg, um die ganze Theorie der algebraischen Körper ohne Benutzung auch nur eines Satzes der Idealtheorie sondern genau ebenso wie die Untersuchung der algebraischen Functionen einer \NFolio{HN01}{316}Variablen durch Benutzung der zugehörigen Reihenentwickelungen darzustellen. Ich gehe hierauf an anderer Stelle ausführlich ein, und beschränke mich hier darauf, die Hauptmomente dieser Untersuchung kurz hervorzuheben.

Zerlegt man eine irreductible ganzzahlige Function \(F(\omega)\) successive für die Moduln \(p\), \(p^2\), \(p^3\), \(\cdots\) in ihre nicht weiter zerlegbaren Factoren, so besteht allgemein die Zerlegung für den Modul \(p^i\) auch für alle Potenzen mit niedrigerem Exponenten, jedoch brauchen diese Factoren für jene niedrigeren Potenzen noch nicht unzerlegbar zu sein. Da somit der Grad der irreductiblen Factoren mit wachsendem Exponenten nur zunehmen, aber niemals über \(n\) hinausgehen kann, so bleibt von einem bestimmten Modul \(p^h\) ab der Grad aller irreductiblen Factoren ungeändert, wie gross auch der Exponent von \(p^M\) angenommen werde. Eine obere Grenze für \(p^h\) ergiebt sich leicht aus der Betrachtung der in der Gleichungsdiscriminante \(D(F(\omega))\) enthaltenen Potenz von \(p\). Ferner kann für einen beliebig grossen Modul \(p^M\) die Aufsuchung aller irreductiblen Factoren \(F_i(\omega)\) von \(F(\omega)\) durch eine endliche Anzahl von Versuchen ausgeführt werden, da ihr Grad kleiner als \(n\) sein, und ihre Coefficienten unterhalb \(p^M\) liegen müssen. Es sei nun etwa:
\[F(\omega) \equiv F_1(\omega)\cdot F_2(\omega)\cdot F_3(\omega) \Mod{p^M}\]
jene Zerlegung für ein genügend grosses \(M\); dann sind, wie man auch leicht direct zeigt, alle Factoren \(F_i(\omega)\) für den Modul \(p^M\) incongruent. Ist dann z. B. \(\lambda\) der Grad von \(F_1(\omega)\), so kann man wieder durch eine endliche Anzahl von Versuchen die beiden Gleichungen \Go{or-eq-32-9}{(9)} und \Go{or-eq-32-10}{(10)} des \Go{or-2-s1}{§ 1}
\[\varphi(t) = t^k + a_{k-1}t^{k-1} + \cdots + a_0 = 0, \tag{3a}\]
\[\EqKey{or-eq-64-3b}\psi_1(\tau) = \tau^d + pC_{d-1}^{(1)}\tau^{d-1} + \cdots + pC_0^{(1)} = 0 \tag{3b}\]
so bestimmen, dass \(kd = \lambda\) ist, und dass die Wurzeln \(\gamma_1\), \(\gamma_2\), \(\cdots\) \(\gamma_{\lambda}\) der Congruenz:
\[F_1(\omega) \equiv 0 \Mod{p^M}\]
in der Form (S. Nr. 3 des \Go{or-2-s1}{§ 1}):
\[\EqKey{or-eq-64-4}\gamma_1 \equiv A_r^{(0)}\pi_1^{(1)^{r}} + A_{r+1}^{(0)}\pi_1^{(1)^{r+1}} + \cdots \Mod{p^M} \tag{4}\]
nebst ihren conjugirten darstellbar sind. Dann zeigt man leicht, dass für die Function \(F_1(\omega)\) und für ein variables \(\omega\) die Congruenz:
\[F_1(\omega) \equiv (\omega-\gamma_1)\cdots(\omega-\gamma_{\lambda}) \Mod{p^M}\]
besteht, und dass das Entsprechende für die beiden anderen Factoren \(F_2(\omega)\) und \(F_3(\omega)\) der Fall ist, so dass sich endlich für die ursprüngliche \NFolio{HN01}{317}Function \(F(\omega)\) modulo \(p^M\) die folgende Zerlegung in conjugirte Linearfactoren ergiebt:
\[F(\omega) \equiv (\omega-\gamma_1)\cdots(\omega-\gamma_{\lambda})\cdot(\omega-\delta_1)\cdots(\omega-\delta_{\mu})\cdot(\omega-\varepsilon_1)\cdots(\omega-\varepsilon_{\nu}) \Mod{p^M}.\]
Aus dieser Congruenz folgt aber das wichtige Resultat, dass alle symmetrischen Functionen der \(n\) conjugirten algebraischen Zahlen \(\omega_1\), \(\omega_2\), \(\cdots\) \(\omega_n\) modulo \(p^M\) durch \emph{dieselben} symmetrischen Functionen der conjugirten Zahlen \(\gamma_1\), \(\cdots\) \(\gamma_{\lambda}\); \(\delta_1\), \(\cdots\) \(\delta_{\mu}\); \(\varepsilon_1\), \(\cdots\) \(\varepsilon_{\nu}\) ersetzt, oder was dasselbe ist, dass die \(n\) conjugirten Körper \(K(\omega_i)\) in Bezug auf die Theilbarkeit ihrer Individuen durch die Primzahl \(p\) eindeutig umkehrbar auf die conjugirten Körper \(K(\gamma_g)\), \(K(\delta_h)\), \(K(\varepsilon_i)\) abgebildet werden können. Dann entspricht aber jeder Zahl \(\overline{\omega}_1\) z. B. des Körpers \(K(\omega_1)\) eindeutig eine Reihe \Go{or-eq-64-4}{(4)} des Abbildungskörpers \(K(\gamma_1)\), und für eine solche Reihe ist es nun leicht, die in ihr enthaltene ganze oder gebrochene Potenz der Primzahl \(p\) direct zu bestimmen.

Ersetzt man nämlich in der Gleichung \Go{or-eq-64-3b}{(3b)} die Grösse \(\pi_1^{(1)}\) durch \(p^{\frac{1}{d}}\varepsilon_1^{(1)}\), so erkennt man, dass die so definirte ganze algebraische Zahl \(\varepsilon_1^{(1)}\) der Gleichung \(d^{\text{ten}}\) Grades genügt:
\[\overline{\psi}_1\left(\varepsilon_1^{(1)}\right) = \varepsilon^d + p^{\frac{d-1}{d}}C_{d-1}^{(1)}\varepsilon^{d-1} + p^{\frac{d-2}{d}}C_{d-2}^{(1)}\varepsilon^{d-2} + \cdots + C_0^{(1)} = 0;\]
\(\varepsilon_1^{(1)}\) ist also eine \emph{ganze} algebraische Zahl, deren Norm gleich \(C_0^{(1)}\), also durch \(p\) nicht theilbar ist, oder \(\varepsilon_1^{(1)}\) ist eine algebraische Einheit modulo \(p\). Die Entwickelungszahl \(\pi_1^{(1)}\) nebst allen ihren \(kd\) conjugirten ist also stets, mag \(\psi(\pi) = 0\) eine reine oder eine gemischte Gleichung sein, äquivalent \(p^{\frac{1}{d}}\), und hieraus folgt sofort, dass eine Zahl \(\gamma_1\) des Körpers \(K(\gamma_1)\) nebst allen ihren \(kd\) conjugirten äquivalent \(p^{\frac{r}{d}}\) ist, wenn ihre Entwickelung in \Go{or-eq-64-4}{(4)} mit der \(r^{\text{ten}}\) Potenz von \(\pi_1^{(1)}\) beginnt.

Diese wenigen Andeutungen mögen genügen, um zu zeigen, dass und wie die Theorie der algebraischen Zahlen allein auf ihre Reihenentwickelungen modulo \(p^M\) gegründet werden können\Sic{17}. Ich gehe jetzt zu einer genaueren Untersuchung der hier gefundenen Abbildungskörper \(K(\gamma)\) auf der hier benutzten Grundlage der Idealtheorie über.

\Head{\SecKey{2-s6}§ 6.}
Es sei \(K(\gamma_1)\) einer der im \Go{or-2-s4}{§ 4} bestimmten Abbildungskörper \(K(\alpha_1, \pi_1^{(1)})\), also \(\alpha_1\) und \(\pi_1^{(1)}\) die zugehörigen Entwickelungszahlen, und \(\lambda = kd\) seine Ordnung, endlich sei \(P\) derjenige Primtheiler von \(p\) innerhalb \(K(\omega_1)\) welcher diesem Abbildungskörper zugeordnet ist. Dann besitzt \(p\) innerhalb \NFolio{HN01}{318}\(K(\gamma_1)\) nur einen einzigen Primdivisor \(\mathfrak{P}\), welche\Sic{18} in \(\pi_1^{(1)}\) ein Mal enthalten ist, also z. B. in der Linearform
\[\mathfrak{P} \sim p + u\pi_1^{(1)}\]
dargestellt werden könnte; es ist also:
\[\mathfrak{P} \sim p^{\frac{1}{d}},\]
und es sind die Ordnung und der Grad von \(\mathfrak{P}\) bezw. gleich \(k\) und \(d\), weil
\[\mathfrak{P}^d \sim p,\quad N(\mathfrak{P}) = p^k\]
ist. Die Primtheiler \(P\) von \(K(\omega_1)\) und \(\mathfrak{P}\) von \(K(\gamma_1)\) besitzen also gleiche Ordnung und gleichen Grad, und sie entsprechen einander in der Weise, dass eine algebraische Zahl \(\overline{\omega}\) von \(K(\omega_1)\) dann und nur dann durch \(P^r\) theilbar ist, wenn ihr Bild \(\overline{\gamma}\) in \(K(\gamma_1)\) genau den Divisor \(\mathfrak{P}^r\) enthält.

Die \(\lambda = kd\) algebraischen Zahlen:
\[\EqKey{or-eq-69-1}\alpha_1^g\pi_1^{(1)^{h}} \quad \left(\begin{aligned} g &= 0, 1, \cdots k-1 \\ h &= 0, 1, \cdots d-1 \end{aligned}\right) \tag{1}\]
bilden für alle modulo \(p\) ganzen algebraischen Zahlen von \(K(\gamma_1)\) ein Fundamentalsystem; denn wegen der rationalen Unabhängigkeit jener \(\lambda\) Zahlen modulo \(\mathfrak{P}^M\), ist jede solche ganze Zahl auf eine einzige Weise in der Form \(\sum a_{gh}\alpha_1^g\pi_1^{(1)^{h}}\) darstellbar.

Bildet man die aus jenen \(\lambda\) Elementen \Go{or-eq-69-1}{(1)} und ihren Conjugirten bestehende \(\lambda\)-reihige Determinante
\[\left|\alpha_r^g\pi_r^{(s)^{h}}\Sic{19}\right| \quad \left(\begin{aligned} g &= 0, 1, \cdots k-1 \\ h &= 0, 1, \cdots d-1 \\ r &= 1, 2, \cdots k \\ s &= 1, 2, \cdots d \end{aligned}\right),\]
so lehrt eine einfache Determinantenumformung, dass ihr Quadrat, d. h. die Körperdiscriminante \(D_0(\gamma)\) den folgenden einfachen Werth hat:
\[D_0(\gamma) = D(\varphi)^d\cdot N_{\alpha}(D(\psi^{(1)})),\]
wo
\[D(\varphi) = \prod_{\varrho \gtrless \sigma}(\alpha_{\varrho}-\alpha_{\sigma})\]
die Discriminante der Gleichung \(\varphi(t) = 0\),
\[D\left(\psi^{(1)}\right) = \prod_{\beta \gtrless \gamma}\left(\pi_{\beta}^{(1)}-\pi_{\gamma}^{(1)}\right)\]
die Discriminante der Gleichung \(\psi_1(\tau) = 0\) bedeutet, und \(N(D(\psi^{(1)}))\) die Norm von \(D(\psi^{(1)})\) d. h. das Product
\[N(D(\psi^{(1)})) = D(\psi^{(1)})D(\psi^{(2)})\cdots D(\psi^{(k)})\] \NFolio{HN01}{319}bedeutet. Nun ist aber erstens \(D(\varphi)\) durch \(p\) gar nicht theilbar, kann also fortgelassen werden, zweitens ist:
\[D(\psi^{(1)}) D(\psi^{(2)}) \cdots D(\psi^{(k)})=\prod_{r,s}\psi'\left(\pi_{r}^{(s)}\right)\]
wo sich jetzt das Product rechts auf alle \(\lambda=kd\) conjugirten Zahlen \(\pi_{r}^{(s)}\) bezieht; also ergiebt sich für \(D_{0}(\gamma)\) der einfachere Ausdruck:
\[\EqKey{or-eq-70-2}D_{0}(\gamma)\sim N_{\pi}(\psi'(\pi)) \tag{2}\]
wo die Norm in Bezug auf alle \(\lambda=kd\) conjugirten Werthe zu bilden ist, welche \(\psi'(\pi)\) für die \(\lambda\) conjugirten Zahlen \(\pi_{r}^{(s)}\) annimmt.

Endlich enthält aber jede dieser \(\lambda\) Zahlen \(\psi'\left(\pi_{r}^{(s)}\right)\) genau dieselbe gebrochene Potenz von \(p\); da nämlich in
\[\psi'(\pi)=d\pi^{d-1}+p(d-1)C_{d-1}\pi^{d-2}+\cdots+pC_{1},\]
wie oben bewiesen wurde, jeder Summand in Bezug auf \(p\) oder \(\mathfrak{P}\) von verschiedener Ordnung ist, so besitzt jeder von diesen \(\lambda\) Factoren die Ordnungszahl ihres niedrigsten Gliedes; hieraus ergiebt sich also für \(D_{0}(\gamma)\) die ganz einfache Gleichung:
\[\EqKey{or-eq-71-2a}D_{0}(\gamma)\sim(\psi'(\pi_{1}^{(1)}))^{\lambda}. \tag{2a}\]

Es sei nun \(\overline{d}-1\) die Ordnungszahl von \(\psi'(\pi_{1}^{(1)})\) in Bezug auf \(\mathfrak{P}\) oder, was dasselbe ist, in Bezug auf den ursprünglichen Divisor \(P\); die Zahl \(\overline{d}\) möge die \emph{Verzweigungsordnung oder die Verzweigungszahl} von \(P\) genannt werden; dann ergiebt sich aus \Go{or-eq-70-2}{(2)} und \Go{or-eq-71-2a}{(2a)} die stets gültige Gleichung:
\[D_{0}(\gamma)\sim N(P^{\overline{d}-1})\sim p^{k(\overline{d}-1)}.\]
Im Allgemeinen, falls nämlich die Ordnung \(d\) von \(P\) durch \(p\) nicht theilbar ist, ist stets:
\[\overline{d}=d,\]
da dann \(\psi(\tau)=\tau^{d}-pC\), also \(\psi'(\pi)=d\pi^{d-1}\) von der Ordnung \(d-1\) ist. Ist dagegen \(d=p^{s}e\) ein Multiplum von \(p\), so ist \(\psi(\tau)=0\) im Allgemeinen eine gemischte Gleichung; ist dann:
\[\psi'(\pi)=d\pi^{d-1}+\cdots+piC_{i}\pi^{i-1}+\cdots+pC_{1},\]
und ist etwa \(piC_{i}\) derjenige Coefficient in \(\psi'(\pi)\) welcher einmal die niedrigste Potenz \(p^{\delta_{i}}\) von \(p\) enthält, und für den zweitens der Exponent \(i\) möglichst klein ist, so besitzt \(\psi'(\pi)\) die Ordnung des Gliedes \(piC_{i}\pi^{i-1}\) d. h. es ist:
\[\overline{d}=d\delta_{i}+i\]
und es ist:
\[D_{0}(\gamma)\sim p^{k(d\delta_{i}+i-1)}.\]

\NFolio{HN01}{320}Der grösste Werth den die Ordnungszahl der Verzweigung \(\overline{d}\) an nehmen\Sic{20} kann, wenn \(d\) durch \(p\) theilbar ist, ergiebt sich, wenn in \(\psi'(\pi)\) das Anfangsglied \(d\pi^{d-1}\) das Glied niedrigster Ordnung ist; alsdann ist:
\[\overline{d}=(s+1)d;\]
den kleinsten Werth von \(\overline{d}\) erhält man dann, wenn \(s=0\) ist, d. h. in dem regulären Falle, wo \(d\) die Primzahl \(p\) nicht enthält; dann und nur dann ist
\[\overline{d}=d.\]
Man erhält also den folgenden ganz allgemeinen Satz:

Ist \(P\) ein Primtheiler von \(p\) von der Ordnung \(d\) und \(K(\gamma)\) der zugehörige Abbildungskörper, so ist die Körperdiscriminante\Sic{21} \(K(\gamma)\) stets genau durch
\[N(P^{\overline{d}-1})=p^{k(\overline{d}-1)}\]
theilbar. Die hier auftretende Zahl \(\overline{d}\), die sogenannte Verzweigungszahl von \(P\) ist im Allgemeinen gleich der Ordnung \(d\) von \(P\), nur falls \(d=p^{s}e\) durch \(p\) theilbar ist, liegt sie zwischen \(d+1\) und \((s+1)d\), beide Grenzen eingeschlossen, und kann in jedem Falle leicht direct bestimmt werden.

Wir stellen uns endlich die allgemeinere Aufgabe, ein vollständiges System aller rational unabhängigen Multipla von \(\mathfrak{P}^{\varrho}\) für den Körper \(K(\gamma)\) zu bilden, wenn \(\varrho\) irgend eine positive oder negative ganze Zahl bedeutet. Ein solches System haben wir in dem speciellen Falle \(\varrho=0\) in dem Fundamentalsystem \(\alpha_{1}^{g}\pi_{1}^{(1)^{h}}\) in \Go{or-eq-69-1}{(1)} gefunden; denn in der Form
\[\sum a_{gh}\alpha_{1}^{g}\pi_{1}^{(1)^{h}}\]
mit ganzzahligen Coefficienten sind ja in der That alle modulo \(p\) ganzen Zahlen, d. h. alle und nur die Multipla von \(\mathfrak{P}^{0}\) enthalten. Multiplicirt man aber alle \(kd\) Zahlen von \Go{or-eq-69-1}{(1)} mit \(\pi_{1}^{(1)^{\varrho}}\), so erkennt man genau ebenso, wie vorher, dass die \(kd\) Zahlen:
\[\EqKey{or-eq-75-3}\alpha_{1}^{g}\pi_{1}^{(1)^{\varrho+h}} \quad \left(\begin{aligned} g&=0,1,\cdots k-1 \\ h&=0,1,\cdots d-1 \end{aligned}\right) \tag{3}\]
ein Fundamentalsystem für alle Multipla von \(\mathfrak{P}^{\varrho}\) bilden, und die gestellte Aufgabe ist somit gelöst.

Es sei
\[D_{\varrho}(\gamma)=\left|\alpha_{r}^{g}\cdot\pi_{r}^{(s)^{h+\varrho}}\Sic{22}\right|^{2} \quad \left(\begin{aligned} g&=0,1,\cdots k-1 \\ h&=0,1,\cdots d-1 \\ r&=1,2,\cdots k \\ s&=1,2,\cdots d \end{aligned}\right)\] \NFolio{HN01}{321}die Discriminante dieses allgemeineren Fundamentalsystemes; da aus jeder Zeile der rechts stehenden Determinante der Factor \(\pi_{r}^{(s)^{\varrho}}\) herausgehoben werden kann, und nach der Unterdrückung desselben die vorher betrachtete Discriminante \(D_{0}(\gamma)\) übrig bleibt, so ergiebt sich der wichtige Satz:

Ist \(D_{\varrho}(\gamma)\) die Discriminante des Fundamentalsystemes \Go{or-eq-75-3}{(3)} für den Divisor \(\mathfrak{P}^{\varrho}\), also \(D_{0}(\gamma)\) diejenige für den Divisor \(\mathfrak{P}^{0}\), so besteht die Beziehung:
\[D_{\varrho}(\gamma)=(N(\mathfrak{P}^{\varrho}))^{2}\cdot D_{0}(\gamma)=(NP^{\varrho})^{2}N(P^{\overline{d}-1})\Sic{23}(p^{k\varrho})^{2}p^{k(\overline{d}-1)}.\]

\Head{\SecKey{2-s7}§ 7.}
Es sei jetzt wieder \(K(\omega_{1})\) ein ganz beliebiger Körper \(n^{\text{ter}}\) Ordnung, \(p\) eine beliebige Primzahl, und wir nehmen wieder der Einfachheit wegen an, dass
\[p\sim P^{d}Q^{e}R^{f} \tag{1}\]
die Zerlegung von \(p\) in Primdivisoren innerhalb \(K(\omega_{1})\) ist. Sind dann \(k\), \(l\), \(m\) die Ordnungen von \(P\), \(Q\), \(R\), so sind nach den vorher bewiesenen Sätzen die \(n\) conjugirten Körper
\[\EqKey{or-eq-79-2}K(\omega_{1}), K(\omega_{2}), \cdots K(\omega_{n}) \tag{2}\]
modulo \(\mathfrak{p}^{M}\) eindeutig auf die \(\lambda+\mu+\nu=n\) conjugirten Körper niedrigster Ordnung
\[\EqKey{or-eq-79-2a}K(\gamma_{1}), \cdots K(\gamma_{\lambda}); \quad K(\delta_{1}), \cdots K(\delta_{\mu}); \quad K(\varepsilon_{1}), \cdots K(\varepsilon_{\nu}) \tag{2a}\]
abgebildet, deren Ordnungszahlen bezw.:
\[\lambda=kd, \quad \mu=le, \quad \nu=mf\]
sind, und die nach der im \Go{or-2-s1}{§ 1} angegebenen Methode direct bestimmt werden können; hierbei bedeutet \(\mathfrak{p}\), wie stets im Folgenden irgend einen Primtheiler von \(p\) für den Galois'schen Körper niedrigster Ordnung unter welchem die conjugirten Körper \Go{or-eq-79-2}{(2)} und \Go{or-eq-79-2a}{(2a)} sämmtlich enthalten sind.

Es sei nun \(\xi_{1}\) irgend eine Zahl von \(K(\omega_{1})\) und
\[\xi_{1}, \xi_{2}, \cdots \xi_{n}\]
die zu \(\xi_{1}\) conjugirten Zahlen der Körper \Go{or-eq-79-2}{(2)}; dann ist z. B. \(\xi_{1}\) einer Zahl \(\overline{\gamma}_{1}\) des Abbildungskörpers \(K(\gamma_{1})=K(\alpha_{1},\pi_{1}^{(1)})\) congruent, d. h. es ist:
\[\xi_{1}\equiv\overline{\gamma}_{1}\equiv\sum_{g=0}^{k-1}\sum_{h=0}^{d-1}a_{gh}\alpha_{1}^{g}\pi_{1}^{(1)^{h}},\]
wenn \(\alpha_{1}\) und \(\pi_{1}^{(1)}\), wie im vorigen Abschnitte, die zu \(K(\gamma_{1})\) gehörigen Entwickelungszahlen bedeuten, und die entsprechende Darstellung mit denselben Coefficienten besteht für die \(\lambda\) ersten \(\xi_{1}\), \(\xi_{2}\), \(\cdots\) \(\xi_{\lambda}\) unter den \NFolio{HN01}{322}conjugirten Zahlen \(\xi_{i}\) welche auf die conjugirten Körper \(K(\gamma_{1})\cdots K(\gamma_{\lambda})\) abgebildet sind.

Im Folgenden will ich die \(\lambda\) Zahlen \(\alpha_{1}^{g}\pi_{1}^{(1)^{h}}\) des Fundamentalsystemes für \(K(\gamma_{1})\) in beliebiger aber fester Reihenfolge durch:
\[\gamma_{1}^{(1)}, \gamma_{1}^{(2)}, \cdots \gamma_{1}^{(\lambda)},\]
ihre conjugirten für \(K(\gamma_{2})\), \(\cdots\) \(K(\gamma_{\lambda})\) durch:
\[\begin{matrix} \gamma_{2}^{(1)}, & \gamma_{2}^{(2)}, & \cdots & \gamma_{2}^{(\lambda)}, \\ \hdotsfor{4} \\ \gamma_{\lambda}^{(1)}, & \gamma_{\lambda}^{(2)}, & \cdots & \gamma_{\lambda}^{(\lambda)} \end{matrix}\]
bezeichnen. In gleicher Weise mögen:
\[\delta_{h}^{(1)}, \delta_{h}^{(2)}, \cdots \delta_{h}^{(\mu)} \text{ und } \varepsilon_{i}^{(1)}, \varepsilon_{i}^{(2)}, \cdots \varepsilon_{i}^{(\nu)} \quad \left(\begin{aligned} h&=1,2,\cdots\lambda\Sic{24} \\ i&=1,2,\cdots\nu \end{aligned}\right)\]
die conjugirten Fundamentalsysteme für die Körper \(K(\delta_{h})\) und \(K(\varepsilon_{i})\) bezeichnen. Bei dieser Bezeichnung seien dann:
\[\EqKey{or-eq-81-3}\begin{aligned} \xi_{g}&\equiv\overline{\gamma}_{g}\equiv a_{1}\gamma_{g}^{(1)}+a_{2}\gamma_{g}^{(2)}+\cdots+a_{\lambda}\gamma_{g}^{(\lambda)} \quad (g=1,2,\cdots\lambda) \\ \xi_{\lambda+h}&\equiv\overline{\delta}_{h}\equiv b_{1}\delta_{h}^{(1)}+b_{2}\delta_{h}^{(2)}+\cdots+b_{\mu}\delta_{h}^{(\mu)} \quad (h=1,2,\cdots\mu) \\ \xi_{\lambda+\mu+i}&\equiv\overline{\varepsilon}_{i}\equiv c_{1}\varepsilon_{i}^{(1)}+c_{2}\varepsilon_{i}^{(2)}+\cdots+c_{\nu}\varepsilon_{i}^{(\nu)} \quad (i=1,2,\cdots\nu) \end{aligned} \tag{3}\]
die Darstellungen modulo \(\mathfrak{p}^{M}\) der Conjugirten\Sic{25} Zahlen \(\xi_{1}\), \(\cdots\) \(\xi_{n}\) innerhalb der \(n\) Abbildungskörper \(K(\gamma_{g})\), \(K(\delta_{h})\), \(K(\varepsilon_{i})\).

Jede der Zahlen \(\gamma_{1}^{(r)}=\alpha_{1}^{\varrho}\Sic{26}\pi_{1}^{(1)^{h}}\) ist nun durch eine ganz bestimmte und zwar eine echt gebrochene Potenz von \(p\) nämlich durch \(p^{\frac{h}{d}}\) theilbar, und dasselbe gilt von allen ihren \(\lambda\) conjugirten Zahlen \(\gamma_{1}^{(r)}\), \(\gamma_{2}^{(r)}\), \(\cdots\) \(\gamma_{\lambda}^{(r)}\). Daraus folgt, dass eine Zahl:
\[\overline{\gamma}_{1}=a_{1}\gamma_{1}^{(1)}+a_{2}\gamma_{1}^{(2)}+\cdots+a_{\lambda}\gamma_{1}^{(\lambda)}=\sum a_{gh}\alpha_{1}^{g}\pi_{1}^{(1)^{h}}\]
nebst ihren \(\lambda\) conjugirten genau durch die niedrigste Potenz von \(p\) theilbar ist, welche in den \(\lambda\) Producten \(a_{1}\gamma_{1}^{(1)}\), \(\cdots\) \(a_{\lambda}\gamma_{1}^{(\lambda)}\) enthalten ist. Ist also \(p^{\nu}\) der grösste gemeinsame Theiler der \(\lambda\) rationalen Zahlen \((a_{1}, \cdots a_{\lambda})\) und ist \(a_{r}\gamma_{1}^{(r)}=a_{gh}\alpha_{1}^{g}\pi_{1}^{(1)^{h}}\) das Product, dessen Coefficient \(a_{r}\) genau durch \(p^{\nu}\) theilbar ist, und für welche\Sic{27} ausserdem der Exponent \(h\) von \(\pi_{1}^{(1)}\) möglichst klein ist, so ist die Zahl \(\overline{\gamma}_{1}\) nebst ihren \(\lambda\) conjugirten \(\overline{\gamma}_{2}\), \(\cdots\) \(\overline{\gamma}_{\lambda}\) genau durch \(p^{\nu+\frac{h}{d}}\) theilbar, weil mindestens diese Potenz von \(p\) in allen \(\lambda\) Producten \(a_{i}\gamma_{1}^{(i)}\), enthalten ist, aber eine von ihnen, nämlich \(a_{r}\gamma_{1}^{(r)}\), durch keine höhere Potenz theilbar ist. Die so bestimmte Potenz von \(p\) soll \emph{der Theiler der \(\lambda\) conjugirten Zahlen} \((\overline{\gamma}_{1}, \cdots \overline{\gamma}_{\lambda})\) genannt werden.

\NFolio{HN01}{323}Es seien jetzt:
\[\EqKey{or-eq-83-4}\overline{\gamma}_{1}, \cdots \overline{\gamma}_{\lambda}; \quad \overline{\delta}_{1}, \cdots \overline{\delta}_{\mu}; \quad \overline{\varepsilon}_{1}, \cdots \overline{\varepsilon}_{\nu} \tag{4}\]
die \(n\) conjugirten Zahlen der Abbildungskörper denen \(\xi_{1}\), \(\cdots\) \(\xi_{n}\) modulo \(\mathfrak{p}^{M}\) congruent sind und es mögen:
\[p^{\nu+\frac{h}{d}}; \quad p^{\nu'+\frac{h'}{e}}; \quad p^{\nu''+\frac{h''}{f}}\]
die Theiler bezw. der Zahlen \(\overline{\gamma}_{g}\), \(\overline{\delta}_{h}\), \(\overline{\varepsilon}_{i}\) sein. Dann nenne ich die niedrigste unter jenen drei Potenzen \emph{den Theiler aller jener \(n\) conjugirten algebraischen Zahlen} \Go{or-eq-83-4}{(4)}. Ist \(p^{\varrho}\) jener Theiler, so ist dies die niedrigste Potenz von \(p\), welche in allen Producten
\[a_{f}\gamma^{(f)}, \quad b_{g}\delta^{(g)}, \quad c_{h}\varepsilon^{(h)}\]
in \Go{or-eq-81-3}{(3)} enthalten ist, und es giebt unter ihnen mindestens ein Glied, welches genau durch \(p^{\varrho}\) theilbar ist. Wir wollen das erste unter jenen Producten welches diese Eigenschaft hat, \emph{das zum Theiler \(p^{\varrho}\) gehörige Product} nennen.

Es sei nun
\[\EqKey{or-eq-84-5}\xi_{1}^{(1)}, \xi_{1}^{(2)}, \cdots \xi_{1}^{(n)} \tag{5}\]
ein beliebiges unabhängiges System des Körpers \(K(\omega_{1})\). Wir wollen jetzt die aus den \(n^{2}\) zu den Zahlen \Go{or-eq-84-5}{(5)} conjugirten Elementen \(\left(\xi_{i}^{(1)}, \xi_{i}^{(2)}, \cdots \xi_{i}^{(n)}\right)\) gebildete Matrix
\[S=\left(\xi_{h}^{(i)}\right) \quad (h,i=1,2,\cdots n)\]
auf ihre Theilbarkeit durch die Primzahl \(p\) untersuchen. Offenhar\Sic{28} genügt es, ihre \(n^{2}\) Elemente \(\xi_{h}^{(i)}\) modulo \(\mathfrak{p}^{M}\) zu betrachten; denn die für diesen Primdivisor gefundenen Resultate gelten dann auch für jeden anderen, und somit auch für \(p\) selbst. Thun wir dies aber, so können jene Zahlen durch die ihnen congruenten der Abbildungskörper ersetzt werden, und dies möge in dem System \(S\) bereits ausgeführt sein; dann sind die \(\lambda\) ersten Zeilen conjugirte Zahlen von \(K(\gamma_{1})\), \(\cdots\) \(K(\gamma_{\lambda})\), die \(\mu\) folgenden Zahlen von \(K(\delta_{1})\), \(\cdots\) \(K(\delta_{\mu})\), die \(\nu\) letzten gehören zu \(K(\varepsilon_{1})\), \(\cdots\) \(K(\varepsilon_{\nu})\).

Es seien nun
\[p^{\varrho_{1}}, p^{\varrho_{2}}, \cdots p^{\varrho_{n}}\]
die Theiler der in der ersten, zweiten, \(\cdots\) \(n^{\text{ten}}\) Verticalreihe stehenden conjugirten Elemente \(\left(\xi_{1}^{(i)}, \xi_{2}^{(i)}, \cdots \xi_{n}^{(i)}\right)\), und jene Zahlen mögen von vornherein so geordnet sein, dass \(\varrho_{1}\leqq\varrho_{2}\leqq\cdots\leqq\varrho_{n}\) ist, dass also die Elemente der ersten Colonne den kleinsten Theiler \(p^{\varrho_{1}}\) besitzen. Es sei etwa \(a_{i}^{(1)}\gamma_{i}^{(1)}\) das in \(\xi_{1}^{(1)}\) auftritt, das zu \(p^{\varrho_{1}}\) gehörige Glied, welches also genau \(p^{\varrho_{1}}\) enthält, während alle anderen in \(S\) auftretenden Zahlen dieselbe oder \NFolio{HN01}{324}eine höhere Potenz von \(p\) enthalten. Dann kann man von jedem\Sic{29} der \((n-1)\) folgenden Zahlen \(\xi^{(2)}\), \(\xi^{(3)}\), \(\cdots\) \(\xi^{(n)}\) ein solches Multiplum von \(\xi^{(1)}\) abziehen, dass in ihnen die entsprechenden mit \(\gamma_{i}\) multiplicirten Elemente sämmtlich fortfallen, da ja ihre Zahlcoefficienten \(a_{i}^{(1)}\Sic{30}\), \(\cdots\) \(a_{i}^{(n)}\) mindestens dieselbe Potenz von \(p\) enthalten als \(a_{i}^{(1)}\). Thut man dies, so ergiebt sich ein neues äquivalentes System:
\[\EqKey{or-eq-85-5a}\overline{\xi}^{(1)}, \overline{\xi}^{(2)}, \cdots \overline{\xi}^{(n)}, \tag{5a}\]
für welches die Theiler \(p^{\overline{\varrho}_{2}}\), \(\cdots\) \(p^{\overline{\varrho}_{n}}\) der \((n-1)\) letzten Zahlen offenbar ebenfalls mindestens gleich \(p^{\varrho_{1}}\) sind, da ja z. B. \(\overline{\xi}^{(2)}=\xi^{(2)}-g\xi^{(1)}\) ist, und \(\xi^{(1)}\) und \(\xi^{(2)}\) mindestens den Theiler \(p^{\varrho_{1}}\) enthalten. Dieses neue System hat aber weiter die Eigenschaft, dass in seinen \((n-1)\) letzten Elementen die Zahl \(\gamma_{i}^{(1)}\) nebst allen ihren \(\lambda\) conjugirten gar nicht mehr vorkommt.

Es sei jetzt wieder \(\overline{\xi}^{(2)}\) diejenige unter den \(n-1\) letzten Zahlen von \Go{or-eq-85-5a}{(5a)}, deren Theiler \(p^{\overline{\varrho}_{2}}\) möglichst klein ist, und es sei hier etwa: \(b_{k}\delta_{k}^{(1)}\) das diesem Theiler zugehörige Glied. Dann kann man wieder von \(\overline{\xi}^{(3)}\), \(\cdots\) \(\overline{\xi}^{(n)}\) solche ganzzahlige Multipla von \(\overline{\xi}^{(2)}\) abziehen, dass die neuen Elemente \(\overline{\overline{\xi}}^{(3)}\), \(\cdots\) \(\overline{\overline{\xi}}^{(n)}\) alle das Element \(\delta_{k}^{(1)}\) nebst seinen \(\mu\) conjugirten nicht mehr enthalten.

Geht man in derselben Weise fort, so erhält man zuletzt ein äquivalentes System:
\[\eta^{(1)}, \eta^{(2)}, \cdots \eta^{(n)},\]
dessen Theiler
\[p^{\sigma_{1}}, p^{\sigma_{2}}, \cdots p^{\sigma_{n}}\]
eine zunehmende (bezw. nicht abnehmende) Reihe bilden und für welches das in jeder Colonne zum Colonnentheiler zugehörige Glied \(\gamma_{i}\), \(\delta_{k}\), \(\varepsilon_{l}\) nebst seinen Conjugirten in allen folgenden Colonnen fehlt.

Nun ist aber die Anzahl aller Zahlen \(\gamma_{1}\), \(\cdots\) \(\gamma_{\lambda}\); \(\delta_{1}\), \(\cdots\) \(\delta_{\mu}\); \(\varepsilon_{1}\), \(\cdots\) \(\varepsilon_{\nu}\) genau gleich \(n\). Da aber in jeder folgenden Colonne mindestens eine derselben fortfällt, so kann in der letzten überhaupt nur ein einziges von diesen Elementen, oder gar keins vorhanden sein. Das letztere ist aber sicher nicht möglich, denn sonst wären ja die \(n\) conjugirten Zahlen \(\left(\eta_{1}^{(n)}, \cdots \eta_{n}^{(n)}\right)\) dieser Colonne durch \(\mathfrak{p}^{M}\) theilbar, mithin wäre also die ganze Determinante \(\left|\eta_{h}^{(i)}\right|\) und also auch die ihr äquivalente \(\left|\xi_{h}^{(i)}\right|\) durch die beliebig hohe Potenz \(\mathfrak{p}^{M}\) theilbar, d. h. sie müsste gleich Null sein; die \(n\) Elemente \(\xi^{(1)}\), \(\cdots\) \(\xi^{(n)}\) wären also nicht rational unabhängig. Also muss nothwendig der erste Fall eintreten, es ergiebt sich demnach der Satz:

Jedes unabhängige System \(\left(\xi_{i}^{(1)}, \cdots \xi_{i}^{(n)}\right)\) kann in ein äquivalentes \(\left(\eta_{i}^{(1)}, \cdots \eta_{i}^{(n)}\right)\) transformrt\Sic{31} werden, in dessen letzter Colonne alle Glieder \(\gamma\), \(\delta\), \(\varepsilon\) mit Ausnahme eines einzigen fehlen.

\NFolio{HN01}{325}\Head{\SecKey{2-s8}§ 8.}
Ich benutze die im vorigen Abschnitte angegebene einfache Transformation zunächst, um zu zeigen, dass und wie man von einem beliebigen Systeme \((\xi^{(1)}, \cdots \xi^{(n)})\) von unabhängigen ganzen algebraischen Zahlen ausgehend zu einem Fundamentalsysteme für die ganzen Zahlen des Körpers \(K(\omega)\) kommen, und zugleich, und das ist das Wesentliche, die charakteristischen Eigenschaften jener Systeme auffinden kann.

Formt man das System \((\xi^{(1)}, \cdots \xi^{(n)})\) in der oben angegebenen Weise um, so erhält man ein äquivalentes System \((\eta^{(1)}, \cdots \eta^{(n)})\) von ganzen Zahlen, für dessen letztes Element nebst seinen \(\lambda\) ersten Conjugirten die folgenden Congruenzen modulo \(\mathfrak{p}^{M}\) bestehen:
\[\eta_{i}^{(n)}\equiv a\gamma_{i}^{(\varrho)} \quad (i=1,2,\cdots\lambda),\]
während alle \((\mu+\nu)\) folgenden Elemente \(\eta_{\lambda+1}^{(n)}\), \(\cdots\) \(\eta_{n}^{(n)}\) durch \(\mathfrak{p}^{M}\) theilbar sind. Ich habe hier angenommen, dass \(\gamma^{(\varrho)}\) das eine Element ist, welches in der letzten Verticalreihe d. h. in der Entwickelung des letzten Elementes \(\eta^{(n)}\) allein auftritt.

Ist nun die ganze Zahl \(a\) genau durch \(p^{\nu}\) theilbar, ist also \(a=p^{\nu}e\) wo \(e\) \(p\) nicht mehr enthält, so kann man \(\eta^{(n)}\) durch
\[\overline{\eta}^{(n)}=\frac{\eta^{(n)}}{p^{\nu}}\]
ersetzen, ohne dass das neue System \((\eta^{(1)}, \cdots \eta^{(n-1)}, \overline{\eta}^{(n)})\) aufhört, ein rational unabhängiges System ganzer algebraischer Zahlen zu sein; denn auch \(\overline{\eta}^{(n)}\) enthält ja keinen Primtheiler von \(p\) in negativer Potenz und stimmt in Bezug auf alle übrigen Primtheiler mit \(\eta^{(n)}\) überein. In diesem neuen Systeme \(\left(\eta_{i}^{(1)}, \cdots \eta_{i}^{(n-1)}, \overline{\eta}_{i}^{(n)}\right)\) enthält also die letzte Colonne ebenfalls nur das eine Element \(\gamma^{(\varrho)}\), aber multiplicirt mit \(e\), d. h. mit einer Einheit modulo \(p\), während in allen früheren Colonnen die Zahl \(\gamma^{(\varrho)}\) mit einem ganzzahligen Coefficienten multiplicirt ist, welcher also \(p\) mindestens ebenso oft enthält, wie die Einheit \(e\). Man kann also jetzt von jedem der \((n-1)\) ersten Elemente \(\eta^{(1)}\), \(\cdots\) \(\eta^{(n-1)}\) ein solches ganzzahliges Multiplum des letzten \(\overline{\eta}^{(n)}\) abziehen, dass jedes der neuen Elemente
\[\overline{\eta}^{(i)}=\eta^{(i)}-g\overline{\eta}^{(n)}\]
die Zahl \(\gamma^{(\varrho)}\) nebst allen ihren conjugirten gar nicht mehr enthält, dass also \(\gamma^{(\varrho)}\), und zwar mit einer Einheit multiplicirt, allein in der letzten Colonne auftritt.

In dem so transformirten Systeme \((\overline{\eta}^{(1)}, \cdots \overline{\eta}^{(n-1)}, \overline{\eta}^{(n)})\) enthalten nun die conjugirten Elemente der vorletzten Colonne nur eine einzige der \NFolio{HN01}{326}Zahlen \(\gamma^{(i)}\), \(\delta^{(k)}\), \(\varepsilon^{(l)}\); sei etwa \(\delta^{(\sigma)}\) das einzige hier auftretende Element, d. h. es mögen von den \(n\) zu \(\overline{\eta}^{(n-1)}\) conjugirten Zahlen die \(\lambda\) ersten und die \(\nu\) letzten durch \(\mathfrak{p}^{M}\) theilbar sein, während für die \(\mu\) mittleren:
\[\overline{\eta}_{\lambda+k}^{(n-1)}\equiv b_{\sigma}\delta_{k}^{(\sigma)} \quad (k=1,2,\cdots\mu)\]
sein möge. Dividiren wir dann \(\overline{\eta}^{(n-1)}\) wieder durch die höchste in dem Coefficienten \(b_{\sigma}\) enthaltene Potenz von \(p\), so können wir jetzt genau wie oben das Element \(\delta^{(\sigma)}\) nebst allen seinen Conjugirten aus allen vorhergehenden Colonnen fortschaffen, während es in der letzten schon von selbst fehlt. Geht man in derselben Weise fort, so erhält man zuletzt ein System von \(n\) unabhängigen ganzen algebraischen Zahlen des Körpers \(K(\omega_{1})\) nebst ihren Conjugirten, in dessen Colonnen immer eins und nur eins der Elemente \(\gamma\), \(\delta\), \(\varepsilon\), multiplicirt mit einer ganzzahligen Einheit modulo \(p\) auftritt. Ordnet man jene Elemente so, dass zuerst alle Zahlen \(\gamma^{(1)}\), \(\cdots\) \(\gamma^{(\lambda)}\), dann \(\delta^{(1)}\), \(\cdots\) \(\delta^{(\mu)}\), endlich \(\varepsilon^{(1)}\), \(\cdots\) \(\varepsilon^{(\nu)}\) auftreten, und bezeichnet man jedesmal z. B. das Product aus \(\gamma^{(i)}\) mit der zugehörigen für das Weitere unwesentlichen ganzzahligen Einheit \(e\) wiederum durch \(\gamma^{(i)}\), so ergiebt sich das folgende wichtige Resultat:

Es giebt stets ein System \((\xi^{(1)}, \cdots \xi^{(n)})\) von ganzen algebraischen Zahlen eines beliebigen Körpers \(K(\omega)\) für welche das zugehörige algebraische System \(\left(\xi_{k}^{(i)}\right)\) modulo \(\mathfrak{p}^{M}\) congruent ist dem folgenden einfachen Systeme:
\[(S)\equiv\begin{pmatrix} \gamma_{1}^{(1)} & \cdots & \gamma_{1}^{(\lambda)}, & 0 & \cdots & 0, & 0 & \cdots & 0 \\ \vdots & & & & & & & & \\ \gamma_{\lambda}^{(1)} & \cdots & \gamma_{\lambda}^{(\lambda)}, & 0 & \cdots & 0, & 0 & \cdots & 0 \\ 0 & \cdots & 0, & \delta_{1}^{(1)} & \cdots & \delta_{1}^{(\mu)}, & 0 & \cdots & 0 \\ & & & \vdots & & & & & \\ 0 & \cdots & 0, & \delta_{\mu}^{(1)} & \cdots & \delta_{\mu}^{(\mu)}, & 0 & \cdots & 0 \\ 0 & \cdots & 0, & 0 & \cdots & 0, & \varepsilon_{1}^{(1)} & \cdots & \varepsilon_{1}^{(\nu)} \\ & & & & & & \vdots & & \\ 0 & \cdots & 0, & 0 & \cdots & 0, & \varepsilon_{\nu}^{(1)} & \cdots & \varepsilon_{\nu}^{(\nu)} \end{pmatrix} \Mod{\mathfrak{p}^{M}},\]
wo
\[\Gamma=\left(\gamma_{i}^{(\varkappa)}\right), \quad \Delta=\left(\delta_{i'}^{(\varkappa')}\right), \quad \mathrm{E}=\left(\varepsilon_{i''}^{(\varkappa'')}\right)\]
Fundamentalsysteme modulo \(\mathfrak{p}\) für die Abbildungskörper \(K(\gamma)\), \(K(\delta)\), \(K(\varepsilon)\) sind. Für dieses System ist also:
\NFolio{HN01}{327}\[S\equiv\begin{pmatrix} \Gamma, & 0, & 0 \\ 0, & \Delta, & 0 \\ 0, & 0, & \mathrm{E} \end{pmatrix} \Mod{\mathfrak{p}^{M}}\]
d. h. es zerfällt modulo \(\mathfrak{p}^{M}\) in die drei Partialsysteme \(\Gamma\), \(\Delta\), \(\mathrm{E}\) entsprechend den zugehörigen Abbildungskörpern.

Ein solches System \(\xi^{(1)}\), \(\cdots\) \(\xi^{(n)}\) ist aber auch sicher ein Fundamentalsystem modulo \(p\) für den Körper \(K(\omega_{1})\), denn eine Zahl:
\[\xi=u_{1}\xi_{1}^{(1)}+\cdots+u_{n}\xi_{n}^{(n)}\Sic{32}\]
ist nur dann durch \(p\) algebraisch theilbar, wenn alle ihre \(n\) Conjugirten den Galois'schen Primtheiler \(\mathfrak{p}\) ebenso oft enthalten, als dieser in \(p\) vorkommt. Ist also \(p\) genau durch \(\mathfrak{p}^{r}\) theilbar, und ersetzt man jene \(n\) conjugirten Zahlen durch die ihnen modulo \(\mathfrak{p}^{M}\) congruenten der Abbildungskörper, so erhält man die drei Systeme von bezw. \(\lambda\), \(\mu\), \(\nu\) Congruenzen:
\[\begin{aligned} u_{1}\gamma_{g}^{(1)}+\cdots+u_{\lambda}\gamma_{g}^{(\lambda)}&\equiv 0 \Mod{\mathfrak{p}^{r}}, \quad (g=1,2,\cdots\lambda) \\ u_{\lambda+1}\delta_{h}^{(1)}+\cdots+u_{\lambda+\mu}\delta_{h}^{(\mu)}&\equiv 0 \Mod{\mathfrak{p}^{r}}, \quad (h=1,2,\cdots\mu) \\ u_{\lambda+\mu+1}\varepsilon_{i}^{(1)}+\cdots+u_{n}\varepsilon_{i}^{(\nu)}&\equiv 0 \Mod{\mathfrak{p}^{r}}, \quad (i=1,2,\cdots\nu) \end{aligned}\]
aus denen unmittelbar hervorgeht, dass die \(n\) Coefficienten \(u_{h}\) in der That alle durch \(p\) theilbar sein müssen. So ergiebt sich also leicht der ganz allgemeine Satz:

Ein System \((\xi^{(1)}, \cdots \xi^{(n)})\) ist dann und nur dann ein Fundamentalsystem für die ganzen Zahlen des zugehörigen Körpers, wenn es für jede Primzahl \(p\) äquivalent ist einem anderen, welches modulo \(\mathfrak{p}^{M}\) in die zu \(p\) gehörigen Partialsysteme \(\Gamma\), \(\Delta\), \(\cdots\) \(\mathrm{E}\) zerfällt, wenn \(\mathfrak{p}\) irgend einen Galois'schen Primtheiler von \(p\) für das betrachtete Gebiet bedeutet.

Ganz dasselbe Verfahren führt nun auch zur Lösung der folgenden Aufgabe, welche als ein Grundproblem der höheren Arithmetik bezeichnet werden kann:

Es sei
\[\mathfrak{D}=P^{\varrho}Q^{\sigma}R^{\tau}\cdots S^{\upsilon}\]
ein beliebiger Divisor des Körpers \(K(\omega_{1})\), \(P\), \(Q\), \(\cdots\) \(S\), also Primfactoren innerhalb \(K(\omega_{1})\), welche natürlich auch zu verschiedenen reellen Primzahlen \(p\), \(q\), \(\cdots\) gehören können, und \(\varrho\), \(\sigma\), \(\cdots\) \(\upsilon\) bedeuten ganzzahlige Exponenten, welche positiv, oder negativ, oder aber auch Null sein können. Die Gesammtheit aller Zahlen von \(K(\omega_{1})\) welche Multipla von \(\mathfrak{D}\) sind, bildet dann einen Theilbereich dieses Körpers, \emph{das zu \(\mathfrak{D}\) gehörige Ideal \(J(\mathfrak{D})\)}. Wir stellen uns nun die Aufgabe, ein Fundamentalsystem für alle Multipla von \(\mathfrak{D}\) zu suchen, d. h. ein System:
\NFolio{HN01}{328}\[\eta^{(1)}, \eta^{(2)}, \cdots \eta^{(n)}\]
von \(n\) solche\Sic{33} Zahlen von \(J(\mathfrak{D})\) zu finden, dass alle Multipla von \(\mathfrak{D}\) und nur sie in der Form:
\[u_{1}\eta^{(1)}+\cdots+u_{n}\eta^{(n)}\]
mit ganzzahligen Coefficienten darstellbar sind.

Ist speciell \(\mathfrak{D}=1\), so ist \(J(\mathfrak{D})=J(1)\) der Bereich aller \emph{ganzen} algebraischen Zahlen; die vorher gelöste Aufgabe ist also ein Specialfall dieser allgemeineren.

Es sei nun \(p\) irgend eine reelle Primzahl, \(p\sim P^{d}Q^{e}R^{f}\) ihre Zerlegung innerhalb \(K(\omega_{1})\) und es seien \(P^{\varrho}\), \(Q^{\sigma}\), \(R^{\tau}\) die Potenzen jener Primfactoren, welche in \(\mathfrak{D}\) auftreten, wobei natürlich auch einige von den Exponenten \(\varrho\), \(\sigma\), \(\tau\) Null sein können, wenn der zugehörige Primfactor gar nicht in \(\mathfrak{D}\) vorkommt. Dann zeige ich, dass man ein beliebiges System \((\xi^{(1)}, \cdots \xi^{(n)})\) von unabhängigen Zahlen stets so umformen kann, dass es ein Fundamentalsystem zunächst für das Product \(P^{\varrho}Q^{\sigma}R^{\tau}\) der zu \(p\) gehörigen Primfactoren von \(\mathfrak{D}\) ist, während es in Bezug auf jede andere Primzahl \(q\), \(r\), \(\cdots\) gar nicht geändert ist.

Zu diesem Zwecke kann und will ich gleich voraussetzen, dass alle \(n\) Elemente \(\xi^{(1)}\), \(\cdots\) \(\xi^{(n)}\) bereits zu \(J(\mathfrak{D})\) gehören, also Multipla von \(\mathfrak{D}\) sind, da man dies im entgegengesetzten Falle durch Multiplication derselben mit geeignet gewählten reellen ganzen Zahlen stets erreichen kann. Ich betrachte dann wieder das zugehörige algebraische System:
\[S=\left(\xi_{g}^{(h)}\right) \quad (g,h=1,2,\cdots n)\]
modulo \(\mathfrak{p}^{M}\), wo \(\mathfrak{p}\) der vorher benutzte Primtheiler von \(p\) ist, und ersetze die \(n^{2}\) Zahlen \(\xi_{g}^{(h)}\) durch die ihnen congruenten der \(n\) Abbildungskörper \(K(\gamma)\), \(K(\delta)\), \(K(\varepsilon)\). Es seien dann:
\[\overline{\gamma}^{(1)}, \cdots \overline{\gamma}^{(\lambda)}; \quad \overline{\delta}^{(1)}, \cdots \overline{\delta}^{(\mu)}; \quad \overline{\varepsilon}^{(1)}, \cdots \overline{\varepsilon}^{(\nu)}\]
die \(\lambda+\mu+\nu\) Elemente der Partialsysteme \(\varrho^{\text{ter}}\), \(\sigma^{\text{ter}}\) und \(\tau^{\text{ter}}\) Ordnung für diese Abbildungskörper, welche für diese die Fundamentalsysteme für die Multipla bezw. von \(P^{\varrho}\), \(Q^{\sigma}\), \(R^{\tau}\) sind; dann besteht z. B. das erste Partialsystem aus den \(\lambda\) Elementen:
\[\EqKey{or-eq-102-1}\alpha_{1}^{g}\pi_{1}^{(1)^{h+\varrho}} \quad \left(\begin{aligned} g&=0,1,\cdots k-1 \\ h&=0,1,\cdots d-1 \end{aligned}\right) \tag{1}\]
u. s. w. Ist dies der Fall, so sind die \(n^{2}\) Zahlen \(\left(\xi_{g}^{(h)}\right)\) von \(S\) modulo \(\mathfrak{p}^{M}\) homogen und linear mit \emph{ganzzahligen} Coefficienten durch die Elemente \Go{or-eq-102-1}{(1)} und ihre Conjugirten darstellbar, genau ebenso, wie bei dem vorher betrachteten Falle (\(\mathfrak{D}=1\)) alle Elemente durch die \(n\) Zahlen
\[\gamma^{(1)}, \cdots \gamma^{(\lambda)}; \quad \delta^{(1)}, \cdots \delta^{(\mu)}; \quad \varepsilon^{(1)}, \cdots \varepsilon^{(\nu)}\] \NFolio{HN01}{329}ganzzahlig darstellbar waren. Transformirt man also dieses System \(\left(\xi_{g}^{(h)}\right)\) wörtlich ebenso wie dies in dem speciellen Falle \(\mathfrak{D}=1\) vorher geschah, so gelangt man auch wörtlich zu demselben Resultate, und man erhält so den ganz allgemeinen Satz:

In dem zu einem Divisor \(\mathfrak{D}\) gehörigen Ideale \(J(\mathfrak{D})\) existirt stets ein System \((\xi^{(1)}, \cdots \xi^{(n)})\) algebraischer Zahlen, dessen zugehöriges System \(S=\left(\xi_{g}^{(h)}\right)\) modulo \(\mathfrak{p}^{M}\) dem folgenden Systeme äquivalent ist:
\[S\equiv\begin{pmatrix} \Gamma_{\varrho} & 0 & 0 \\ 0 & \Delta_{\sigma} & 0 \\ 0 & 0 & \mathrm{E}_{\tau} \end{pmatrix} \Mod{\mathfrak{p}^{M}}.\]
Hier ist \(\mathfrak{p}\) ein Galois'scher Primtheiler der Primzahl \(p\), und es bedeutet z. B.:
\[\Gamma_{\varrho}=\begin{pmatrix} \overline{\gamma}_{1}^{(1)} & \cdots & \overline{\gamma}_{1}^{(\lambda)} \\ \vdots & & \\ \overline{\gamma}_{\lambda}^{(1)} & \cdots & \overline{\gamma}_{\lambda}^{(\lambda)} \end{pmatrix}\]
ein Partialsystem \(\varrho^{\text{ter}}\) Ordnung des Abbildungskörpers \(K(\gamma)\), u. s. w.; ein solches System \((\xi^{(1)}, \cdots \xi^{(n)})\) ist umgekehrt auch sicher ein Fundamentalsystem für alle Multipla von
\[P^{\varrho}Q^{\sigma}R^{\tau}.\]

Macht man nun dieselbe Reduction für alle in \(\mathfrak{D}\) auftretenden Primzahlen \(q\), \(r\), \(\cdots\) für welche das System noch kein Fundamentalsystem sein sollte, so erhält man \emph{nach einer endlichen Anzahl} solcher Umformungen ein System \(\xi^{(1)}\), \(\xi^{(2)}\), \(\cdots\) \(\xi^{(n)}\), welches in Bezug auf \emph{jede} Primzahl \(p\) ein Fundamentalsystem für \(J(\mathfrak{D})\) ist, welches somit also ein absolutes Fundamentalsystem für die Multipla von \(\mathfrak{D}\) ist. Da ferner jedes andere Fundamentalsystem für \(\mathfrak{D}\) dem hier gefundenen offenbar äquivalent ist, so ergiebt sich der folgende wichtige und meines Wissens noch nicht ausgesprochene Satz, welcher einmal die nothwendige und hinreichende Bedingung dafür enthält, dass ein System \((\xi^{(1)}, \cdots \xi^{(n)})\) überhaupt ein Fundamentalsystem für einen algebraischen Divisor ist, und der zweitens erlaubt den zugehörigen Divisor \(\mathfrak{D}\) aus seinem Fundamentalsysteme zu bestimmen.

I) Ein System \((\xi^{(1)}, \cdots \xi^{(n)})\) ist dann und nur dann ein Fundamentalsystem für ein Ideal, wenn es für einen beliebigen Galois'schen Primtheiler \(\mathfrak{p}\) modulo \(\mathfrak{p}^{M}\) in Partialsysteme
\[\Gamma_{\varrho}, \Delta_{\sigma}, \cdots \mathrm{E}_{\tau}\]
zerfällt, entsprechend der Zerlegung:
\[p\sim P^{d}Q^{e}\cdots R^{f}\] \NFolio{HN01}{330}der zu \(\mathfrak{p}\) gehörigen Primzahl \(p\) in ihre Primfactoren für \(K(\omega_{1})\), und wenn dasselbe für jede andere Primzahl \(q\), \(r\), \(\cdots\) der Fall ist.

II) Ist ferner \(P\) irgend ein Primtheiler des Körpers \(K(\omega_{1})\) und \(\varrho\) die Ordnung des zugehörigen Partialsystemes \(\Gamma_{\varrho}\) für das System \((\xi^{(1)}, \cdots \xi^{(n)})\), so ist
\[\mathfrak{D}=\prod_{(P)}P^{\varrho}\]
der Divisor, für welchen \((\xi^{(1)}, \cdots \xi^{(n)})\) ein Fundamentalsystem ist, wenn das Product auf alle Primfactoren des Körpers \(K(\omega_{1})\) erstreckt wird.

\Head{\SecKey{2-s9}§ 9.}
Durch den am Schlusse des letzten Abschnittes bewiesenen Satz kann man die Richtigkeit einer grösseren Anzahl von Fundamentalsätzen der Idealtheorie direct in Evidenz setzen, deren Beweis sonst grosse und manchmal nicht völlig überwundene Schwierigkeiten bot. So habe ich in zwei kleineren Notizen die Aequivalenz der Körperdiscriminante und der Discriminante der Fundamentalgleichung bewiesen, und die Theiler dieser Körperdiscriminante vollständig bestimmt\Fn{„Ueber die Bestimmung der Discriminante eines algebraischen Körpers“ und „Ueber die Fundamentalgleichung und die ausserwesentlichen Discriminantentheiler eines algebraischen Körpers“. Nachrichten der Göttinger Akademie v. J. 1897 (Sitzung am 30. October 1897).}.

Ich möchte noch kurz zeigen, wie einfach sich unter Anwendung der hier auseinander gesetzten Methoden die Lösung der folgenden allgemeineren bekannten aber bisher noch nicht vollständig gelösten Aufgabe gestaltet.

Es sei:
\[\mathfrak{D}=P^{\varrho}Q^{\sigma}\cdots S^{\upsilon}\]
ein beliebiger Divisor, \((\xi^{(1)}, \cdots \xi^{(n)})\) ein Fundamentalsystem für das Ideal \(J(\mathfrak{D})\). Es soll der Werth der zugehörigen Discriminante:
\[D(\mathfrak{D})=\left|\xi_{g}^{(h)}\right|^{2}\]
gefunden werden.

Offenbar braucht man nur zu bestimmen, wie oft ein beliebiger Galois'scher Primtheiler \(\mathfrak{p}\) irgend einer reellen Primzahl \(p\) in \(D(\mathfrak{D})\) auftritt. Ist \(p\sim P^{d}Q^{e}R^{f}\) die Zerlegung von \(p\) innerhalb \(K(\omega_{1})\) und sind wieder \(P^{\varrho}\), \(Q^{\sigma}\), \(R^{\tau}\) die in \(\mathfrak{D}\) enthaltenen Potenzen jener Primfactoren, so ist das System \(\left(\xi_{g}^{(h)}\right)\) äquivalent einem andern, welches modulo \(\mathfrak{p}^{M}\) einem zerfallenden Systeme von der Form:
\NFolio{HN01}{331}\[\begin{pmatrix} \Gamma_{\varrho}, & 0 & 0 \\ 0, & \Delta_{\sigma} & 0 \\ 0, & 0 & \mathrm{E}_{\tau} \end{pmatrix}\]
congruent ist. Also besteht für \(D(\mathfrak{D})\) die folgende Congruenz:
\[D(\mathfrak{D})\equiv|\Gamma_{\varrho}|^{2}\cdot|\Delta_{\sigma}|^{2}\cdot|\mathrm{E}_{\tau}|^{2} \Mod{\mathfrak{p}^{M}},\]
wo die drei Factoren auf der rechten Seite bezw. gleich den Discriminanten \(D_{\varrho}(\gamma)\), \(D_{\sigma}(\delta)\), \(D_{\tau}(\varepsilon)\) der Partialsysteme \(\varrho^{\text{ter}}\), \(\sigma^{\text{ter}}\) und \(\tau^{\text{ter}}\) Crdnung\Sic{34} für die Körper \(K(\gamma)\), \(K(\delta)\) und \(K(\varepsilon)\) sind. Es ist also:
\[D(\mathfrak{D})\equiv D_{\varrho}(\gamma)\cdot D_{\sigma}(\delta)\cdot D_{\tau}(\varepsilon) \Mod{\mathfrak{p}^{M}}.\]
Nun war aber nach dem am Schlusse von \Go{or-2-s6}{§ 6} bewiesenen Satze:
\[D_{\varrho}(\gamma)=N(P^{\varrho})^{2}\cdot D_{0}(\gamma)=N(P^{\varrho})^{2}\cdot N(P^{\overline{d}-1})\]
wenn \(\overline{d}\) wieder die in \Go{or-2-s6}{§ 6} bestimmte Verzweigungszahl für \(P\) bedeutet, also besteht für jede reelle Primzahl \(P\Sic{35}\) die Aequivalenz:
\[D(\mathfrak{D})\sim N(P^{\varrho}Q^{\sigma}R^{\tau})^{2}\cdot N(P^{\overline{d}-1}Q^{\overline{e}-1}R^{\overline{f}-1});\]
bestimmt man also in derselben Weise die in \(D(\mathfrak{D})\) enthaltene Potenz einer jeden reellen Primzahl, so erkennt man sofort, dass \(D(\mathfrak{D})\) in der folgenden einfachen Weise dargestellt werden kann:
\[D(\mathfrak{D})=\pm N\left(\prod_{P}P^{\varrho}\right)^{2}\cdot N\left(\prod_{P}P^{\overline{d}-1}\right),\]
wenn die Multiplicationen beide Male auf alle Primdivisoren \(P\) des Körpers \(K(\omega)\) erstreckt werden und jedesmal \(P^{\varrho}\) die Potenz von \(P\) bedeutet, welche in \(\mathfrak{D}\) enthalten ist, während \(\overline{d}\) die Verzweigungsordnung von \(P\) ist. Also ist das erste Product \(\prod P^{\varrho}=\mathfrak{D}\); setzt man ferner:
\[\prod_{(P)}P^{\overline{d}-1}=\mathfrak{Z}_{\omega}\]
und nennt \(\mathfrak{Z}_{\omega}\) \emph{den Verzweigungstheiler} von \(K(\omega)\), so besteht derselbe aus allen und nur aus den Divisoren, deren Verzweigungsordnung grösser ist als Eins, und man erhält das einfache Resultat:
\[D(\mathfrak{D})=\pm(N(\mathfrak{D}))^{2}\cdot(N(\mathfrak{Z}_{\omega}))=\pm N(\mathfrak{D}^{2}\mathfrak{Z}_{\omega}).\]
Setzt man speciell \(\mathfrak{D}=1\), so ergiebt sich für die Körperdiscriminante \(D(1)\) die Gleichung:
\[D(1)=N\Sic{36}(\mathfrak{Z}_{\omega})=\prod p^{k(\overline{d}-1)},\]
welche allgemein gültig ist, während der Werth der Körperdiscriminante bisher nur in dem sogenannten regulären Falle bekannt war, wenn für keinen Divisor \(P\) der Grad \(d\) durch die zugehörige Primzahl \(p\) theilbar ist.

\NFolio{HN01}{332}\Head{\SecKey{2-s10}§ 10.}
Es sei jetzt wieder \(\mathfrak{D}\) ein beliebiger Divisor, \((\xi^{(1)}, \xi^{(2)}, \cdots \xi^{(n)})\) ein Fundamentalsystem für \(\mathfrak{D}\), und es möge \((\overline{\xi}^{(1)}, \overline{\xi}^{(2)}, \cdots \overline{\xi}^{(n)})\) das zu jenem „\emph{complementäre}“ System sein, d. h. dasjenige, welches man erhält, wenn man für das zugehörige algebraische System
\[S=\begin{pmatrix} \xi_{1}^{(1)} & \cdots & \xi_{1}^{(n)} \\ \vdots & & \\ \xi_{n}^{(1)} & \cdots & \xi_{n}^{(n)} \end{pmatrix}\]
in gewöhnlicher Weise das reciproke System bildet, dann aber in diesem Zeilen und Colonnen vertauscht. Man erhält dann ein System:
\[\overline{S}=\begin{pmatrix} \overline{\xi}_{1}^{(1)} & \cdots & \overline{\xi}_{1}^{(n)} \\ \vdots & & \\ \overline{\xi}_{n}^{(1)} & \cdots & \overline{\xi}_{n}^{(n)} \end{pmatrix},\]
deren\Sic{37} Elemente ebenfalls ein System linear unabhängiger Zahlen des Körpers \(K(\omega_{1})\) nebst ihren conjugirten sind, wie sich aus der Natur reciproker Systeme leicht ergiebt, und ebenso folgt leicht, dass zwei Systeme \((\xi^{(i)})\) und \((\overline{\xi}^{(k)})\) dann und nur dann complementär sind, wenn zwischen ihren Elementen die \(n^{2}\) Gleichungen:
\[\sum_{h=1}^{n}\xi_{h}^{(i)}\overline{\xi}_{h}^{(k)}=\delta_{ik} \quad \left(\begin{aligned} \delta_{ik}&=0, \quad i\gtrless k \\ &=1, \quad i=k \end{aligned}\right)\]
bestehen, oder einfacher, wenn für unbestimmte \(u_{i}\), \(\overline{u}_{k}\) die \emph{eine} Gleichung:
\[\sum_{h=1}^{n}\left(u_{1}\xi_{h}^{(1)}+\cdots+u_{n}\xi_{h}^{(n)}\right)\left(\overline{u}_{1}\overline{\xi}_{h}^{(1)}+\cdots+\overline{u}_{n}\overline{\xi}_{h}^{(n)}\right)=u_{1}\overline{u}_{1}+\cdots+u_{n}\overline{u}_{n} \tag{1}\]
erfüllt ist.

Ich will nun als letzte Anwendung der hier gefundenen Resultate den wichtigen auf einem ganz anderen Wege von Herrn Dedekind bewiesenen Satz ableiten, dass das complementäre System eines Fundamentalsystemes für einen Divisor \(\mathfrak{D}\) wieder ein Fundamentalsystem für einen anderen Divisor \(\overline{\mathfrak{D}}\) ist, und hierauf die Beziehung angeben, welche zwischen zwei solchen Divisoren besteht.

Zu diesem Zwecke brauche ich wegen des im \Go{or-2-s8}{§ 8} bewiesenen Fundamentalsatzes I nur zu zeigen, dass auch das System \((\overline{S})\) für einen jeden Galois'schen Primtheiler \(\mathfrak{p}\) modulo \(\mathfrak{p}^{M}\) in Partialsysteme zerfällt; ist dies geschehen, so liefern die Ordnungszahlen jener Partialsysteme nach (II) \NFolio{HN01}{333}desselben Satzes sofort die Potenzen der einzelnen in \(\overline{\mathfrak{D}}\) enthaltenen Primfactoren.

Es sei also wieder \(p\) eine beliebige reelle Primzahl, \(P\), \(Q\), \(R\) ihre Primfactoren innerhalb \(K(\omega_{1})\), und es mögen \(P^{\varrho}\), \(Q^{\sigma}\), \(R^{\tau}\) die Potenzen von \(P\), \(Q\), \(R\) sein, welche in \(\mathfrak{D}\) enthalten sind. Ist dann \(\mathfrak{p}\) einer der vorher betrachteten Galois'schen Primtheiler von \(p\), so besteht nach dem soeben erwähnten Satze für das zu \((\xi^{(1)}, \cdots \xi^{(n)})\) gehörige algebraische System die folgende Aequivalenz modulo \(\mathfrak{p}^{M}\):
\[\left(\xi_{i}^{(\varkappa)}\right)\sim\begin{pmatrix} \Gamma_{\varrho} & 0 & 0 \\ 0 & \Delta_{\sigma} & 0 \\ 0 & 0 & \mathrm{E}_{\tau} \end{pmatrix} \Mod{\mathfrak{p}^{M}},\]
wo \(\Gamma_{\varrho}\), \(\Delta_{\sigma}\), \(\mathrm{E}_{\tau}\) die Partialsysteme der \(\varrho^{\text{ten}}\), \(\sigma^{\text{ten}}\) und \(\tau^{\text{ten}}\) Ordnung für die Abbildungskörper \(K(\gamma)\), \(K(\delta)\), \(K(\varepsilon)\) bedeuten. Ist dies aber der Fall, so ist bekanntlich das reciproke und somit auch das complementäre System ebenfalls einem in gleicher Weise zerfallenden äquivalent, d. h. es besteht die Aequivalenz:
\[\left(\overline{\xi}_{i}^{(\varkappa)}\right)\sim\begin{pmatrix} \overline{\Gamma} & 0 & 0 \\ 0 & \overline{\Delta} & 0 \\ 0 & 0 & \overline{\mathrm{E}} \end{pmatrix} \Mod{\mathfrak{p}^{M}},\]
wo jetzt z. B. \(\overline{\Gamma}\) das zu \(\Gamma_{\varrho}\) complementäre System bedeutet. Ich werde jetzt zeigen, dass jedes dieser complementären Systeme \(\overline{\Gamma}\), \(\overline{\Delta}\), \(\overline{\mathrm{E}}\) ein Partialsystem \(\Gamma_{\overline{\varrho}}\), \(\Delta_{\overline{\sigma}}\), \(\mathrm{E}_{\overline{\tau}}\) für jene Abbildungskörper ist. Ist dies bewiesen, so ist damit gezeigt, dass \((\overline{\xi}^{(1)}, \cdots \overline{\xi}^{(n)})\) ein Fundamentalsystem für einen Divisor \(\overline{\mathfrak{D}}\) ist, welcher \(P\), \(Q\) und \(R\) bezw. in der \(\overline{\varrho}^{\text{ten}}\), \(\overline{\sigma}^{\text{ten}}\), \(\overline{\tau}^{\text{ten}}\) Potenz enthält.

Offenbar braucht dieser letzte Beweis nur für irgend eines von jenen Partialsystemen etwa für \(\Gamma_{\varrho}\) geführt zu werden. Es seien \(\alpha\) und \(\pi\) die Entwickelungszahlen für einen der \(\nu=kd\) Abbildungskörper \(K(\gamma)\), dann bilden die \(\nu=kd\) Zahlen
\[\EqKey{or-eq-117-2}\alpha^{g}\pi^{h+\varrho} \quad \left(\begin{aligned} g&=0,1,2,\cdots k-1 \\ h&=0,1,2,\cdots d-1 \end{aligned}\right) \tag{2}\]
nebst ihren Conjugirten das Partialsystem \(\Gamma_{\varrho}\), seine Elemente sind also die Coefficienten der Producte \(u_{g}v_{h}\) in dem entwickelten Ausdrucke:
\[(u_{0}+u_{1}\alpha+\cdots+u_{k-1}\alpha^{k-1})(v_{0}\pi^{\varrho}+v_{1}\pi^{\varrho+1}+\cdots+v_{d-1}\pi^{\varrho+d-1}). \tag{3}\]
Mit Hülfe dieser Bemerkung kann man aber leicht das zu \Go{or-eq-117-2}{(2)} complementäre System finden.

\NFolio{HN01}{334}In der That, seien wieder:
\[\begin{aligned} \varphi(t)&=t^{k}+a_{k-1}t^{k-1}+\cdots+a_{0}=\left(t-\alpha_{1}\right)\cdots\left(t-\alpha_{k}\right)=0 \\ \psi(\tau)&=\tau^{d}+pC_{d-1}\tau^{d-1}+\cdots+pC_{0}=\left(\tau-\pi_{1}^{(1)}\right)\cdots\left(\tau-\pi_{d}^{(1)}\right)=0 \end{aligned} \tag{4}\]
die beiden Gleichungen, denen \(\alpha\) und \(\pi\) nebst ihren Conjugirten genügen. Entwickelt man dann die Quotienten:
\[\frac{\varphi(t)}{(t-\alpha)\varphi'(\alpha)} \text{ und } \frac{\psi(\tau)}{(\tau-\pi)\psi'(\pi)\pi^{\varrho}}\]
nach Potenzen von \(t\) und \(\tau\) und sei dann:
\[\EqKey{or-eq-118-5}\begin{aligned} \frac{\varphi(t)}{(t-\alpha)\varphi'(\alpha)}&=\overline{\alpha}^{(0)}+\overline{\alpha}^{(1)}t+\cdots+\overline{\alpha}^{(k-1)}t^{k-1}, \\ \frac{\psi(\tau)}{(\tau-\pi)\psi'(\pi)\pi^{\varrho}}&=\overline{\pi}^{(\varrho)}+\overline{\pi}^{(\varrho+1)}\tau+\cdots+\overline{\pi}^{(\varrho+d-1)}\tau^{d-1}, \end{aligned} \tag{5}\]
so behaupte ich, dass das aus den beiden Systemen:
\[(\overline{\alpha}^{(0)}, \overline{\alpha}^{(1)}, \cdots \overline{\alpha}^{(k-1)}) \text{ und } (\overline{\pi}^{(\varrho)}, \overline{\pi}^{(\varrho+1)}, \cdots \overline{\pi}^{(\varrho+d-1)})\]
componirte:
\[\overline{\alpha}^{(g)}\overline{\pi}^{(\varrho+h)} \quad \left(\begin{aligned} g&=0,1,\cdots k-1 \\ h&=0,1,\cdots d-1 \end{aligned}\right)\]
zu dem Systeme \(((\alpha^{g}\pi^{\varrho+h}))\) complementär ist. Der Beweis dieses Satzes ergiebt sich sofort aus der Identität:
\[\begin{gathered} \sum_{\alpha}\sum_{\pi}(u_{0}+u_{1}\alpha+\cdots+u_{k-1}\alpha^{k-1})(v_{0}\pi^{\varrho}+v_{1}\pi^{\varrho+1}+\cdots+v_{d-1}\pi^{\varrho+d-1}) \\ \times\frac{\varphi(t)}{(t-\alpha)\varphi'(\alpha)}\cdot\frac{\psi(\tau)}{(\tau-\pi)\psi'(\pi)\pi^{\varrho}}=(u_{0}+u_{1}t+\cdots+u_{k-1}t^{k-1})(v_{0}+v_{1}\tau+\cdots+v_{d-1}\tau^{d-1}), \end{gathered}\]
welche ihrerseits nur ein specieller Fall der Lagrange'schen Interpolationsformel ist; denn die ganze Function von \(t\) und \(\tau\) auf der rechten Seite stimmt für die \(\nu=kd\) Werthsysteme \(\left(t=\alpha_{g}, \tau=\pi_{g}^{(h)}\right)\) mit der Summe auf der linken Seite überein, beide Seiten sind also identisch. Ersetzt man aber in der Summe links die beiden letzten Factoren jedesmal durch ihre Entwickelungen \Go{or-eq-118-5}{(5)} und multiplicirt dann aus, so geht jene Gleichung über in:
\[\sum_{\alpha,\pi}\left(\left(\sum_{g,h}u_{g}v_{h}\alpha^{g}\pi^{\varrho+h}\right)\left(\sum_{g',h'}t^{g'}\tau^{h'}\overline{\alpha}^{(g')}\overline{\pi}^{(\varrho+h')}\right)\right)=\sum_{g,h}u_{g}v_{h}t^{g}\tau^{h},\]
und aus ihr ergeben sich durch Coefficientenvergleichung die folgenden \(\nu^{2}\) Gleichungen:
\[\sum_{\alpha,\pi}(\alpha^{g}\pi^{\varrho+h})(\overline{\alpha}^{(g')}\overline{\pi}^{(\varrho+h')})=\left\{\begin{aligned} 1 \\ 0 \end{aligned}\right.,\] \NFolio{HN01}{335}je nachdem die beiden Indexsysteme \((g,h)\) und \((g',h')\) gleich oder verschieden sind; diese Gleichungen sagen aber in der That aus, dass die beiden Systeme:
\[\alpha^{g}\pi^{\varrho+h} \text{ und } \overline{\alpha}^{(g)}\overline{\pi}^{(\varrho+h)}\]
complementär sind.

Dass dieses complementäre System \(((\overline{\alpha}^{(g)}\overline{\pi}^{(\varrho+h)}))\) aber ein Partialsystem ist, zeigt man jetzt sehr leicht. Bekanntlich sind nämlich die algebraischen Zahlen \((\overline{\alpha}^{(0)}, \overline{\alpha}^{(1)}, \cdots \overline{\alpha}^{(k-1)})\) und \((\overline{\pi}^{(\varrho)}, \overline{\pi}^{(\varrho+1)}, \cdots \overline{\pi}^{(\varrho+d-1)})\) in \Go{or-eq-118-5}{(5)} durch die folgenden aus \Go{or-eq-118-5}{(5)} unmittelbar sich ergebenden Gleichungen bestimmt:
\[\begin{aligned} \overline{\alpha}^{(g)}&=\frac{\alpha^{k-g-1}+a_{k-1}\alpha^{k-g-2}+\cdots+a_{k-g-1}}{\varphi'(\alpha)}\Sic{38}, \\ \overline{\pi}^{(\varrho+h)}&=\frac{\pi^{d-h-1}+pC_{d-1}\pi^{d-h-2}+\cdots+pC_{d-h-1}}{\psi'(\pi)\pi^{\varrho}}\Sic{39}; \end{aligned} \tag{6}\]
beachtet man also, dass die Gleichungscoefficienten \(a_{r}\), \(C_{s}\) \emph{ganze} reelle bezw. ganze algebraische Zahlen des Rationalitätsbereiches \(K(\alpha)\) sind, so ergiebt sich zunächst, dass die Systeme:
\[(\overline{\alpha}^{(0)}, \overline{\alpha}^{(1)}, \cdots \overline{\alpha}^{(k-1)}) \text{ und } (\overline{\pi}^{(\varrho)}, \overline{\pi}^{(\varrho+1)}, \cdots \overline{\pi}^{(\varrho+d-1)}) \tag{7}\]
bezw. äquivalent sind den folgenden:
\[\EqKey{or-eq-119-7a}\left(\frac{1}{\varphi'(\alpha)}, \frac{\alpha}{\varphi'(\alpha)}, \cdots \frac{\alpha^{k-1}}{\varphi'(\alpha)}\right) \text{ und } \left(\frac{1}{\psi'(\pi)\pi^{\varrho}}, \frac{\pi}{\psi'(\pi)\pi^{\varrho}}, \cdots \frac{\pi^{d-1}}{\psi'(\pi)\pi^{\varrho}}\right); \tag{7a}\]
nun ist aber \(\varphi'(\alpha)\) durch \(p\) gar nicht theilbar, und \(\psi'(\pi)\) ist äquivalent \(\pi^{\overline{d}-1}\), wo die ganze Zahl \(\overline{d}\) die in \Go{or-2-s6}{§ 6} definirte Verzweigungsordnung für den Divisor \(P\) ist. Also sind die beiden Systeme \Go{or-eq-119-7a}{(7a)} für sich äquivalent:
\[(1, \alpha, \cdots \alpha^{k-1}) \text{ und } (\pi^{-(\varrho+\overline{d}-1)}, \pi^{-(\varrho+\overline{d})}\Sic{40}, \cdots),\]
und das aus ihnen componirte complementäre System ist demnach äquivalent dem folgenden:
\[\alpha^{g}\pi^{\overline{\varrho}+h} \quad \left(\begin{aligned} g&=0,1,\cdots k-1 \\ h&=0,1,\cdots d-1 \end{aligned}\right),\]
wo zur Abkürzung:
\[\overline{\varrho}=-(\varrho+\overline{d}-1)\]
gesetzt ist.

Das zu \(\Gamma_{\varrho}\) reciproke\Sic{41} System ist also in der That ein Partialsystem \(\Gamma_{\overline{\varrho}}\), dessen Ordnung \(\overline{\varrho}\) mit \(\varrho\) durch die Gleichung:
\[\varrho+\overline{\varrho}=-(\overline{d}-1)\]
verbunden ist.

Dieselbe Beziehung besteht nun aber für jeden Divisor \(P\). Bezeichnen wir also wie früher durch:
\[\mathfrak{Z}_{\omega}=\prod P^{\overline{d}-1}\] \NFolio{HN01}{336}den zu dem Körper \(K(\omega)\) gehörigen Verzweigungstheiler, so ergiebt sich aus den soeben durchgeführten Untersuchungen ein neuer und einfacher Beweis des folgenden wichtigen Satzes:

Ist \((\xi^{(1)}, \xi^{(2)}, \cdots \xi^{(n)})\) ein Fundamentalsystem für einen beliebigen Divisor \(\mathfrak{D}\), so ist das complementäre System \((\overline{\xi}^{(1)}, \cdots \overline{\xi}^{(n)})\) ebenfalls ein Fundamentalsystem für einen anderen Divisor \(\overline{\mathfrak{D}}\) und zwischen diesen beiden Divisoren besteht stets die Gleichung:
\[\mathfrak{D}\overline{\mathfrak{D}}=\frac{1}{\mathfrak{Z}_{\omega}},\]
wenn \(\mathfrak{Z}_{\omega}\) den Verzweigungstheiler jenes Körpers bedeutet.

\Right{\Sp{Berlin}, den 28. Juni 1900.}
\selectlanguage{german}\frenchspacing
\UnitStart{3}{No. 3}{3. Neue Grundlagen der Arithmetik (1904)}
\Source{\emph{J.\ reine angew.\ Math.} 127 (1904), pp.~51--84}
\PaperTitle{\NFolio{HN04a}{51}Neue Grundlagen der Arithmetik.}
\Center{Von \emph{K. Hensel}.}
In der Arithmetik sind die positiven ganzen Zahlen und nur sie durch die Natur gegeben; die Null, die negativen, die gebrochenen, die irrationalen und die imaginären Zahlen sind Symbole, welche man hinzugenommen hat, um in dem erweiterten Gebiete alle Rechnungsoperationen ausführen zu können. In welcher Weise man diese neu eingeführten Symbole bezeichnet, ist gleichgiltig. Ich möchte in den folgenden Betrachtungen eine von der gewöhnlichen verschiedene Darstellung dieser Zahlen einführen und zugleich die aus ihr folgenden neuen Prinzipien der Arithmetik zur Begründung einer neuen Theorie der algebraischen Zahlen benutzen. Ich bemerke dabei aber, daß man auf diesem Wege auch Mittel für die arithmetische Untersuchung der transzendenten Zahlen erhält, insbesondere allgemeine Kriterien dafür, ob eine Zahl algebraisch oder transzendent ist; denn die vorliegenden Untersuchungen ergeben zum ersten Male eine notwendige Bedingung dafür, daß eine vorgelegte Zahl algebraisch und nicht transzendent ist, und zwar stimmt dieselbe wörtlich mit dem \emph{Cauchy-Puiseux}schen Kriterium für die algebraischen Funktionen einer Variablen überein.

\Head{\SecKey{3-s1}§ 1.}
Es sei \(p\) eine beliebige Primzahl; dann kann jede ganze positive Zahl \(A\) auf eine einzige Art nach steigenden Potenzen von \(p\) so entwickelt werden, daß die Koeffizienten Zahlen der Reihe \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p-1\) sind. Ist
\[\EqKey{or-eq-127-1}A=a_{\alpha}p^{\alpha}+a_{\alpha+1}p^{\alpha+1}+\cdots+a_{\varrho}p^{\varrho} \tag{1.}\]
diese Entwicklung, also \(a_{\alpha}\) der erste von Null verschiedene Koeffizient, so sagen wir, \emph{\(A\) besitzt in bezug auf \(p\) die Ordnungszahl \(\alpha\)}. Eine Zahl
\NFolio{HN04a}{52}\[E=e_{0}+e_{1}p+\cdots+e_{\varrho}p^{\varrho}, \tag{\(1^{\text{a}}\).}\]
deren Anfangskoeffizient \(e_{0}>0\) ist, soll \emph{eine Einheit modulo \(p\)} genannt werden. Dann folgt aus \Go{or-eq-127-1}{(1.)} die Gleichung
\[A=p^{\alpha}E. \tag{2.}\]

Jede Zahl ist also auf eine einzige Weise als Produkt einer Einheit und einer Potenz von \(p\) darstellbar, deren Exponent gleich der Ordnungszahl von \(A\) ist.

Zur leichteren Repräsentation einer solchen Reihe:
\[B=b_{0}+b_{1}p+b_{2}p^{2}+\cdots+b_{\varrho}p^{\varrho} \tag{3.}\]
benutzen wir nach Analogie der Dezimalbrüche die Darstellung
\[B=b_{0}, b_{1}b_{2}\ldots b_{\varrho}, \tag{\(3^{\text{a}}\).}\]
wobei allgemein der mit \(p^{k}\) multiplizierte Koeffizient \(b_{k}\) an die \(k\)-te Stelle hinter dem Komma gesetzt ist.

Bei der Untersuchung einer Zahl \(A\) in bezug auf ihr Verhalten für die Primzahl \(p\) spielt ihre absolute Größe eine ganz nebensächliche Rolle; dagegen ist es von besonderer Wichtigkeit, welche Potenz von \(p\) sie als Faktor enthält, und welches ihre Anfangsglieder in der Darstellung \Go{or-eq-127-1}{(1.)} sind. Bei der Darstellung (\(3^{\text{a}}\).) sind also die ersten Ziffern \(b_{0}\), \(b_{1}\), \(b_{2}\), \(\ldots\) für diese Untersuchungen viel wichtiger als die letzten \(b_{\varrho}\), \(b_{\varrho-1}\), \(\ldots\) .

Fügt man z. B. zu der Zahl \(13=3+2\cdot 5\) das Glied \(4\cdot 5^{10}\) hinzu, so kann die so sich ergebende sehr große Zahl \(13+4\cdot 5^{10}\) in allen Kongruenzen für eine Potenz \(5^{h}\) als Modul, deren Exponent \(h\leqq 10\) ist, unbedenklich für 13 gesetzt werden und umgekehrt. Für alle derartigen Untersuchungen sind also die beiden Zahlen
\[3,2 \text{ und } 3,2000000004\]
äquivalent, genau ebenso, wie die beiden gleich bezeichneten dekadischen Dezimalbrüche äquivalent sein würden, wenn keine höhere Genauigkeit als die einer Einheit der neunten Dezimalstelle gefordert wird, oder wenn Zahlen von der Größenordnung \(\left(\frac{1}{10}\right)^{10}\) vernachlässigt werden.

Wir wollen dieser Eigenschaft der Zahlen in bezug auf die Primzahl \(p\) in der Weise Rechnung tragen, daß wir für den Bereich von \(p\) die sämtlichen ganzen Zahlen in anderer Weise anordnen.

\NFolio{HN04a}{53}Von zwei Zahlen
\[B=b_{0}, b_{1}b_{2}\ldots \text{ und } C=c_{0}, c_{1}c_{2}\ldots\]
soll \(B\) für den Bereich von \(p\) größer als \(C\) heißen, wenn von den Differenzen
\[b_{0}-c_{0}, b_{1}-c_{1}, \ldots\]
die erste nicht verschwindende positiv ausfällt.

Um diese Ordnung deutlicher hervortreten zu lassen, ordnen wir jeder Zahl
\[\begin{aligned} B&=b_{0}+b_{1}p+b_{2}p^{2}+\cdots+b_{\varrho}p^{\varrho} \\ &=b_{0}, b_{1}b_{2}\ldots b_{\varrho} \end{aligned}\]
eine Maßzahl
\[\overline{B}=b_{0}+\frac{b_{1}}{g}+\frac{b_{2}}{g^{2}}+\cdots+\frac{b_{\varrho}}{g^{\varrho}}\]
zu, in welcher \(g\) eine willkürlich aber ein für alle Male fest gewählte ganze Zahl bedeutet, welche größer als \(p\) ist. Für die unterhalb 10 liegenden Primzahlen \(p=2,\penalty300  3,\penalty300  5,\penalty300  7\) können und wollen wir \(g\) einfach gleich 10 annehmen. Dann ist für solche Bereiche die zu einer Zahl \(B=b_{0}, b_{1}b_{2}\ldots b_{\varrho}\) zugehörige Maßzahl \(\overline{B}\) einfach der mit denselben Ziffern geschriebene gewöhnliche Dezimalbruch.

Zu jeder Zahl \(B\) gehört dann offenbar eine und nur eine Maßzahl \(\overline{B}\), und die soeben gegebene Anordnung jener Zahlen fällt zusammen mit der folgenden:

Von zwei Zahlen \(B\) und \(C\) ist diejenige für den Bereich von \(p\) die größere, welche die größere Maßzahl besitzt.

Wir wollen diese Beziehung durch die Ungleichung ausdrücken
\[B>C \quad (p);\]
in Worten: \(B\) ist größer als \(C\) für den Bereich von \(p\).

Läßt man in \(B\) die auf eine Ziffer \(b_{k}\) folgenden fort, so erhält man eine Zahl
\[B_{k}=b_{0}, b_{1}b_{2}\ldots b_{k},\]
welche zwar von \(B\) verschieden, aber für alle Potenzen von \(p\) als Modul, deren Exponent kleiner oder gleich \(k+1\) ist, kongruent ist zu \(B\). Ich will diese Zahlen \(B_{k}\) daher \emph{die Näherungswerte von \(B\) für den Bereich von \(p\)} \NFolio{HN04a}{54}nennen, weil man sie bei allen Untersuchungen für \(B\) setzen kann, bei denen Vielfache von \(p^{k+1}\) vernachlässigt werden dürfen. Auf Grund der neu definierten Größenanordnung unterscheiden sich dann die Näherungswerte \(B_{0}\), \(B_{1}\), \(B_{2}\), \(\ldots\) der Reihe nach um immer kleiner werdende Zahlen von \(B\). Ist \(B=b_{0}, b_{1}\ldots b_{\varrho}\), so sind alle Näherungswerte \(B_{\varrho+1}\), \(B_{\varrho+2}\), \(\ldots\) einander gleich, nämlich gleich \(B\).

Sieht man von der Beschränkung ab, daß die Koeffizienten \(b_{i}\) modulo \(p\) reduziert sein sollen, so kann man eine und dieselbe Zahl \(B\) auf sehr verschiedene Arten in der Form
\[B=\overline{b}_{0}+\overline{b}_{1}p+\cdots+\overline{b}_{\sigma}p^{\sigma}\]
darstellen; wir wollen auch solche „\emph{nicht reduzierte}“ Darstellungen zulassen, sie aber von der eindeutig bestimmten „\emph{reduzierten}“ Darstellung genau unterscheiden.

Schreibt man die nicht reduzierte Zahl \(B=\sum\overline{b}_{i}p^{i}\) in der Form
\[\begin{aligned} B&=(\overline{b}_{0}-p\varepsilon_{1})+(\varepsilon_{1}+\overline{b}_{1}-p\varepsilon_{2})p+(\varepsilon_{2}+\overline{b}_{2}-p\varepsilon_{3})p^{2}+\cdots \\ &=b_{0}+b_{1}p+b_{2}p^{2}+\cdots, \end{aligned}\]
so kann man die Zahlen \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\) auf eine einzige Weise so bestimmen, daß die neuen Koeffizienten \(b_{0}\), \(b_{1}\), \(b_{2}\), \(\ldots\) sämtlich reduziert sind. Man erhält nämlich die linearen Bestimmungsgleichungen:
\[\begin{matrix} \overline{b}_{0} & = & b_{0}+p\varepsilon_{1} \\ \varepsilon_{1}+\overline{b}_{1} & = & b_{1}+p\varepsilon_{2} \\ \varepsilon_{2}+\overline{b}_{2} & = & b_{2}+p\varepsilon_{3} \\ \hdotsfor{3} \end{matrix}\]

Aus der ersten Gleichung bestimmt sich \(b_{0}\) als der kleinste Rest von \(\overline{b}_{0}\) modulo \(p\) und somit auch \(\varepsilon_{1}\) offenbar eindeutig, aus der zweiten ebenso \(b_{1}\) und \(\varepsilon_{2}\) usw.; diese Gleichungen ergeben also stets eine eindeutig bestimmte Lösung, so groß auch ihre Anzahl sei. Schreibt man \(B\) in der abgekürzten Form
\[B=\overline{b}_{0}, \overline{b}_{1}\overline{b}_{2}\ldots,\]
so hat man von links nach rechts gehend jede Ziffer durch ihren kleinsten Rest modulo \(p\) zu ersetzen und die nächste Ziffer um \(\varepsilon_{i}\) zu vermehren, wenn bei der vorigen \(\varepsilon_{i}p\) fortgelassen wurde.

\NFolio{HN04a}{55}Die Addition und die Multiplikation zweier Zahlen
\[B=b_{0}, b_{1}b_{2}\ldots \text{ und } C=c_{0}, c_{1}c_{2}\ldots\]
erfolgt genau so wie die Addition und Multiplikation von Dezimalbrüchen, nur beginnen die Operationen nicht bei den letzten, sondern bei den ersten Ziffern \(b_{0}\) und \(c_{0}\); und falls eine der so sich ergebenden Ziffern größer als \(p-1\) ist, so wird nicht die nach links, sondern die nach rechts benachbarte Ziffer um die entsprechende Anzahl von Einheiten vermehrt. Offenbar ergeben sich nämlich für die Summe und für das Produkt der beiden Zahlen \(B\) und \(C\) die folgenden Darstellungen in der nicht reduzierten Form:
\[\begin{aligned} B+C&=(b_{0}+c_{0})+(b_{1}+c_{1})p+(b_{2}+c_{2})p^{2}+\cdots \\ BC&=b_{0}c_{0}+(b_{0}c_{1}+b_{1}c_{0})p+(b_{0}c_{2}+b_{1}c_{1}+b_{2}c_{0})p^{2}+\cdots \end{aligned}\]
und diese sind dann nach der soeben gegebenen Vorschrift in ihre reduzierte Form überzuführen. Das Verfahren übersieht man am einfachsten an den beiden folgenden Beispielen, bei denen die Primzahl \(p\) gleich 5 angenommen ist:
\[\begin{array}{r@{}l} 2, & 3042134 \\ +3, & 2413123 \\ \hline 0, & 10113031 \end{array}\]
\[\begin{array}{r@{}l@{}l@{}l@{}l@{}l@{}l@{}l} 4, & 3 & 2 & 4 & & & & \\ 3, & 4 & 0 & 3 & & & & \\ \hline 2, & 1 & 3 & 3 & 2 & & & \\ & 1 & 0 & 1 & 3 & 3 & & \\ & & & 2 & 1 & 3 & 3 & 2 \\ \hline 2, & 2 & 3 & 1 & 2 & 2 & 4 & 2 \end{array} \quad (5)\]

Sind
\[B=p^{\beta}E, C=p^{\gamma}E'\]
zwei beliebige Zahlen, so folgt aus der Gleichung
\[BC=p^{\beta+\gamma}EE',\]
wenn man beachtet, daß das Produkt zweier Einheiten modulo \(p\) offenbar wieder eine Einheit ist, der Satz:

Die Ordnungszahl eines Produktes ist gleich der Summe der Ordnungszahlen seiner Faktoren.

Die Summe oder das Produkt beliebig vieler Zahlgrößen ergibt wieder eine Zahlgröße derselben Art.

\NFolio{HN04a}{56}Anders ist es bei der Differenz und bei dem Quotienten zweier Zahlgrößen. Unter gewissen Bedingungen findet sich das Resultat einer solchen Operation nicht in dem bis jetzt definierten Bereiche, und wir sind daher gezwungen, denselben in geeigneter Weise zu erweitern.

Unter der Differenz \(A-B\) verstehe ich eine reduzierte Zahlgröße
\[C=c_{0}, c_{1}c_{2}\ldots,\]
welche der Bedingung
\[B+C=A\]
oder der Bedingung
\[\EqKey{or-eq-147-4}(b_{0}+c_{0})+p(b_{1}+c_{1})+p^{2}(b_{2}+c_{2})+\cdots=a_{0}+a_{1}p+a_{2}p^{2}+\cdots \tag{4.}\]
genügt. Analog verstehe ich unter dem Quotienten \(\frac{A}{B}\) eine Zahlgröße \(D\), für welche \(BD=A\) ist.

Schreibt man die Gleichung \Go{or-eq-147-4}{(4.)} in der Form
\[\begin{aligned} C&=c_{0}+c_{1}p+c_{2}p^{2}+\cdots=(a_{0}-b_{0})+(a_{1}-b_{1})p+(a_{2}-b_{2})p^{2}+\cdots \\ &=(a_{0}-b_{0}+p\varepsilon_{1})+(a_{1}-\varepsilon_{1}-b_{1}+p\varepsilon_{2})p+(a_{2}-\varepsilon_{2}-b_{2}+p\varepsilon_{3})p^{2}+\cdots, \end{aligned}\]
so ergeben sich für die reduzierten Koeffizienten \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) die folgenden Gleichungen:
\[\EqKey{or-eq-148-5}\left\{\begin{matrix} c_{0} & = & a_{0} & -b_{0}+p\varepsilon_{1} \\ c_{1} & = & a_{1}-\varepsilon_{1} & -b_{1}+p\varepsilon_{2} \\ c_{2} & = & a_{2}-\varepsilon_{2} & -b_{2}+p\varepsilon_{3}, \\ \hdotsfor{4} \end{matrix}\right. \tag{5.}\]
durch welche dieselben sukzessive eindeutig bestimmt werden; denn aus der ersten ergeben sich \(c_{0}\) und \(\varepsilon_{1}\), aus der zweiten \(c_{1}\) und \(\varepsilon_{2}\), usw.

Die so sich ergebende Vorschrift für die Subtraktion einer Zahl \(B=b_{0}, b_{1}\ldots b_{\varrho}\) von einer andern \(A=a_{0}, a_{1}\ldots a_{\varrho}\) stimmt also vollständig mit derjenigen für die Subtraktion von Dezimalbrüchen überein. Nur muß man wieder die Operation mit den ersten Ziffern \(a_{0}\) und \(b_{0}\) beginnen und jedesmal, wenn der Subtrahendus \(b_{i}\) größer ist, als der Minuendus \(a_{i}\), von der nach rechts benachbarten Ziffer \(a_{i+1}\) eine Einheit derselben borgen. So erhält man für die Grundzahl 5 folgendes Beispiel:
\[\begin{array}{r@{}l} 3, & 121341 \\ -4, & 434320 \\ \hline 4, & 131411 \end{array} \quad (5)\] \NFolio{HN04a}{57}Diese Operation ist immer ausführbar und ergibt stets ein eindeutig bestimmtes Resultat, wenn die ganze Zahl \(A\) im gewöhnlichen Sinne des Wortes größer ist, als die ganze Zahl \(B\) oder ihr gleich ist. Wenn dagegen \(B\) kleiner\Sic{42} ist als \(A\), so muß das Gebiet der positiven ganzen Zahlen in jedem Falle erweitert werden, damit sich das Resultat der Operation \(A-B\) in dem Zahlengebiete findet. Gewöhnlich geschieht das so, daß man jeder Zahl \(A\) ein \emph{Symbol \(A'=-A\)} zuordnet, welches durch die Gleichung
\[A+A'=0\]
definiert wird. Diese Erweiterung würde nun bei der Untersuchung der Zahlen in ihrem Verhältnis zu der Primzahl \(p\) eine nicht naturgemäße Anordnung aller Zahlensymbole herbeiführen und die Einsicht in die hier geltenden Gesetze wesentlich erschweren.

Ich will daher mit Hilfe der folgenden Betrachtungen das Gebiet der positiven ganzen Zahlen in anderer Weise erweitern und dann nachweisen, daß in diesem größeren Gebiete zunächst die vier elementaren Rechenoperationen ohne jede Beschränkung ausgeführt werden können und stets zu eindeutig bestimmten Resultaten führen.

Sind
\[A=a_{0}, a_{1}a_{2}\ldots a_{\varrho}, \quad B=b_{0}, b_{1}b_{2}\ldots b_{\varrho}\]
ganz beliebig gegeben, so liefert uns die Auflösung der linearen Gleichungen \Go{or-eq-148-5}{(5.)} in jedem Falle eine eindeutig bestimmte, beliebig weit fortsetzbare Reihe modulo \(p\) reduzierter ganzer Zahlen
\[c_{0}, \quad c_{1}, \quad c_{2}, \quad \ldots,\]
welche aber, falls \(A\) kleiner als \(B\) ist, nicht abbricht. Betrachtet man die aus den \(\sigma+1\) ersten Zahlen dieser Reihe gebildete positive ganze Zahl
\[C_{\sigma}=c_{0}, c_{1}c_{2}\ldots c_{\sigma}=c_{0}+c_{1}p+c_{2}p^{2}+\cdots+c_{\sigma}p^{\sigma},\]
so befriedigt sie zwar nicht die Gleichung \(A-B=C_{\sigma}\), wohl aber genügt sie der Kongruenz
\[A-B\equiv C_{\sigma} \quad \ModB{\mon{p^{\sigma+1}}},\]
da die \(\sigma+1\) Zahlen \(c_{0}\), \(c_{1}\), \(\ldots\), \(c_{\sigma}\) den Gleichungen \Go{or-eq-148-5}{(5.)} genügen. Die Zahl \(C_{\sigma}\) würde also nach der auf S. 51\Sic{43} gegebenen Definition ein Näherungswert \NFolio{HN04a}{58}einer durch die Gleichung
\[A-B=C\]
definierten Zahlgröße sein, und diese Beziehung besteht für jeden noch so großen Wert von \(\sigma\), wenn man die Reihe der Koeffizienten \(c\) genügend weit verlängert.

Untersucht man die Zahlen nicht in bezug auf ihr Verhalten modulo \(p\), sondern wie gewöhnlich in bezug auf ihre Größe, so wird man gezwungen, sogenannte \emph{irrationale} Zahlen einzuführen; so definiert man z. B. die Zahl \(\pi\) durch den ins unendliche fortgesetzten Dezimalbruch
\[\pi=3,14159265\ldots,\]
weil man ein Mittel kennt, seine Ziffern beliebig weit so zu berechnen, daß er der für \(\pi\) geltenden Definitionsgleichung mit jeder vorgegebenen Genauigkeit genügt.

In derselben Weise wollen wir den Bereich der positiven ganzen Zahlen erweitern, indem wir jede begrenzte oder unbegrenzte Reihe mit modulo \(p\) reduzierten ganzen Koeffizienten
\[C=c_{0}+c_{1}p+c_{2}p^{2}+\cdots=c_{0}, c_{1}c_{2}\ldots\]
als \emph{eine Zahlgröße für den Bereich von \(p\)} definieren, wenn eine Vorschrift existiert, ihre Koeffizienten so weit zu berechnen, als man nur immer will.

Ich zeige zunächst, daß in diesem erweiterten Bereiche, aber auch nur in diesem, nicht nur die Subtraktion, sondern auch die Division einer gewöhnlichen ganzen Zahl durch eine andere ein wohl definiertes Resultat ergibt. Es seien
\[A=a_{0}, a_{1}a_{2}\ldots a_{\varrho}, \quad B=b_{0}, b_{1}b_{2}\ldots b_{\varrho}\]
zwei ganze Zahlen, und es sei vorläufig \(b_{0}\) nicht gleich Null. Ist dann zunächst \(A\) ein Vielfaches von \(B\), so ist \(C=\frac{A}{B}\) diejenige ganze Zahl, für welche \(A=BC\) ist. Die unbekannten Koeffizienten \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) ergeben sich aus der Gleichung
\[a_{0}+a_{1}p+a_{2}p^{2}+\cdots=b_{0}c_{0}+(b_{0}c_{1}+b_{1}c_{0})p+(b_{0}c_{2}+b_{1}c_{1}+b_{2}c_{0})p^{2}+\cdots.\]
Schreibt man die linke Seite in der Form
\[(a_{0}+p\varepsilon_{1})+(a_{1}-\varepsilon_{1}+p\varepsilon_{2})p+(a_{2}-\varepsilon_{2}+p\varepsilon_{3})p^{2}+\cdots,\] \NFolio{HN04a}{59}so ergeben sich zur Bestimmung der ganzen Zahlen \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\) die Gleichungen:
\[\begin{matrix} c_{0} & = & \frac{a_{0}+p\varepsilon_{1}}{b_{0}}, \\ c_{1} & = & \frac{a_{1}-\varepsilon_{1}+p\varepsilon_{2}-b_{1}c_{0}}{b_{0}}, \\ c_{2} & = & \frac{a_{2}-\varepsilon_{2}+p\varepsilon_{3}-(b_{1}c_{1}+b_{2}c_{0})}{b_{0}}, \\ \hdotsfor{3} \end{matrix}\]
und hier ist, was stets möglich ist, \(\varepsilon_{1}\) so zu bestimmen, daß \(c_{0}\) eine reduzierte ganze Zahl wird; hierauf \(\varepsilon_{2}\) so, daß \(c_{1}\) reduziert ist u. s. w. Ist \(\frac{A}{B}\) ganz, so bricht die Reihe ab. Ist \(\frac{A}{B}\) nicht ganz, so erhält man auf diese Weise eine wohldefinierte Reihe \(C=c_{0}, c_{1}c_{2}\ldots\), deren Näherungswerte \(C_{k}\) mit jeder Annäherung die Kongruenz
\[A\equiv BC_{k} \quad \ModB{\mon{p^{k+1}}}\]
befriedigen, falls der Exponent \(k\) groß genug gewählt wird, und die daher als der Quotient \(\frac{A}{B}\) für den Bereich von \(p\) definiert werden soll.

Auch die Division einer Zahl \(A\) durch eine andere \(B\) kann, wie man sich leicht überzeugt, genau ebenso wie die zweier Dezimalbrüche ausgeführt werden; man bestimme nämlich die erste Ziffer \(c_{0}\) so, daß \(A\) und \(c_{0}B\) in der ersten Ziffer übereinstimmen, sodaß also
\[A-c_{0}B=0, a_{1}'a_{2}'\ldots\]
ist. Dann bestimme man \(c_{1}\), \(c_{2}\), \(\ldots\) so, daß
\[\begin{aligned} A-(c_{0}+c_{1}p)B&=0, 0a_{2}''\ldots, \\ A-(c_{0}+c_{1}p+c_{2}p^{2})B&=0, 00a_{3}'''\ldots \end{aligned}\]
ist. Dann wird in der Tat für
\[\begin{gathered} C_{k}=c_{0}+c_{1}p+c_{2}p^{2}+\cdots+c_{k}p^{k} \\ A-C_{k}B\equiv 0 \quad \ModB{\mon{p^{k+1}}}, \end{gathered}\]
d. h. die so sich ergebende Zahlgröße \(C=\sum c_{k}p^{k}\) ist der gesuchte Quotient \(\frac{A}{B}\) für den Bereich von \(p\).

\NFolio{HN04a}{60}So ergibt sich z. B. für die Grundzahl \(p=5\):
\[\begin{array}{r@{}l@{}l@{}l@{}l@{}l@{}l@{}l@{}l@{}l@{}l@{}l} 3, & 1 & 2 & \multicolumn{9}{@{}l}{:4,21=2,\overline{4220} \overline{4220}4\ldots} \\ 3, & 0 & 3 & & & & & & & & & \\ \cline{1-3} & 1 & 4 & 4 & 4 & \ldots & & & & & & \\ & 1 & 1 & 1 & 1 & & & & & & & \\ \cline{2-6} & & 3 & 3 & 3 & 4 & 4 & \ldots & & & & \\ & & 3 & 0 & 3 & & & & & & & \\ \cline{3-8} & & & 3 & 0 & 4 & 4 & \ldots & & & & \\ & & & 3 & 0 & 3 & & & & & & \\ \cline{4-8} & & & & & 1 & 4 & 4 & 4 & 4 & \ldots & \\ & & & & & 1 & 1 & 1 & 1 & & & \\ \cline{6-11} & & & & & & 3 & 3 & 3 & 4 & 4 & \ldots \end{array} \quad (5)\]
Man erkennt, daß diese Division eine periodische Reihe ergibt.

Mit diesen neuen Zahlgrößen, von denen die rationalen Zahlen einen Teilbereich bilden, will ich mich im folgenden genauer beschäftigen und zunächst die Vorschriften für die elementaren Rechnungsoperationen mit ihnen geben.

\Head{\SecKey{3-s2}§ 2.}
Es sei
\[A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots=a_{0}, a_{1}a_{2}\ldots\]
eine beliebige Zahl des im vorigen Abschnitte definierten Bereiches, deren Koeffizienten \(a_{0}\), \(a_{1}\), \(a_{2}\), \(\ldots\) also eine unendliche Reihe wohldefinierter reduzierter ganzer Zahlen bilden. Dann soll für jedes \(k=0, 1, 2 \ldots\) die ganze Zahl
\[A_{k}=a_{0}+a_{1}p+a_{2}p^{2}+\cdots+a_{k}p^{k}=a_{0}, a_{1}a_{2}\ldots a_{k}\]
\emph{der \(k\)-te Näherungswert von \(A\)} genannt werden. Diese Näherungswerte
\[A_{0}, A_{1}, A_{2}, \ldots\]
oder die ganzen Zahlen
\[a_{0}, \quad a_{0}, a_{1}, \quad a_{0}, a_{1}a_{2}, \ldots\]
bilden dann eine eindeutig bestimmte Reihe von wohldefinierten ganzen Zahlen, für welche allgemein
\[A_{k}=A_{k-1}+a_{k}p^{k},\]
also
\[A_{k}\equiv A_{k-1} \quad \ModB{\mon{p^{k}}}\] \NFolio{HN04a}{61}ist. Jede dieser ganzen Zahlen ist also ein Näherungswert für alle auf sie folgenden Zahlen dieser Reihe. Wir wollen die Zahl \(A\) selbst den Grenzwert der Reihe der ganzen Zahlen
\[A_{0}, A_{1}, A_{2}, \ldots\]
nennen und diese Beziehung durch die Gleichung
\[A=\lim_{k=\infty}A_{k} \quad (p)\]
ausdrücken.

Auch hier soll unter der \emph{Maßzahl von \(A\)} die gewöhnliche rationale oder irrationale Zahl
\[\overline{A}=a_{0}+\frac{a_{1}}{g}+\frac{a_{2}}{g^{2}}+\cdots\]
verstanden werden, in welcher \(g\) irgend eine ein für alle Male fest angenommene oberhalb \(p\) liegende ganze Zahl bedeutet. Dann ist \(\overline{A}\) der Grenzwert, welchem sich die Maßzahlen \(\overline{A}_{0}\), \(\overline{A}_{1}\), \(\overline{A}_{2}\), \(\ldots\) der Näherungswerte \(A_{0}\), \(A_{1}\), \(A_{2}\), \(\ldots\) von \(A\) unbegrenzt annähern, d. h. es ist im gewöhnlichen Sinne
\[\overline{A}=\lim_{k=\infty}\overline{A}_{k}.\]

Von zwei Zahlen \(A\) und \(B\) unseres Bereiches bezeichne ich diejenige als die größere für den Bereich von \(p\), deren Maßzahl den größeren Wert hat. Ist \(A>B\) \((p)\), so besteht für irgend zwei ganzzahlige Näherungswerte \(A_{k}\) und \(B_{l}\) dieselbe Ungleichung, sobald nur \(k\) und \(l\) groß genug gewählt sind.

Ist
\[A=a_{\alpha}p^{\alpha}+a_{\alpha+1}p^{\alpha+1}+\cdots,\]
ist also \(a_{\alpha}\) der erste von Null verschiedene Koeffizient von \(A\), so sage ich, \emph{\(A\) besitzt für den Bereich von \(p\) die Ordnungszahl \(\alpha\)}. Eine Zahl
\[E=e_{0}+e_{1}p+e_{2}p^{2}+\cdots,\]
für welche \(e_{0}>0\) ist, heißt \emph{eine Einheit für den Bereich von \(p\)}.

Zwei Zahlen
\[A=a_{0}, a_{1}a_{2}\ldots, A'=a_{0}', a_{1}'a_{2}'\ldots\]
heißen \emph{gleich}, wenn ihre Näherungswerte
\[A_{0}, A_{1}, A_{2}, \ldots, \quad A_{0}', A_{1}', A_{2}', \ldots\] \NFolio{HN04a}{62}für genügend große Indizes kongruent sind für jede noch so hohe Potenz von \(p\) als Modul, wenn also für eine beliebig hohe Potenz \(p^{M}\) von \(p\) die Kongruenzen
\[A_{k}\equiv A_{l}' \quad \ModB{\mon{p^{M}}}\]
bestehen, sobald \(k\) und \(l\) genügend groß angenommen werden. Hieraus folgt sofort, daß \(A\) dann und nur dann gleich \(A'\) ist, wenn die entsprechenden reduzierten Zahlen \(a_{i}\) und \(a_{i}'\) alle gleich sind, also wenn \(A\) und \(A'\) gleiche Ziffern haben, oder wenn die Grenzwerte der Maßzahlen der Näherungswerte von \(A\)\Sic{44} einander gleich sind.

Wir wollen auch hier von der Beschränkung absehen, daß die Koeffizienten \(a_{0}\), \(a_{1}\), \(\ldots\) der Zahlen \(A\) reduziert, d. h. kleiner als \(p\) sein sollen, und auch Reihen
\[\EqKey{or-eq-164-1}A=\overline{a}_{0}+\overline{a}_{1}p+\overline{a}_{2}p^{2}+\cdots \tag{1.}\]
betrachten, deren Koeffizienten entweder beliebige ganze Zahlen, oder auch ebenfalls unendliche Reihen, d. h. allgemeine Zahlgrößen unseres Bereiches sind. Dann besteht der wichtige Satz:

Jede Zahlgröße \(A=\overline{a}_{0}+\overline{a}_{1}p+\cdots\) ist einer eindeutig bestimmten reduzierten Zahlgröße \(a_{0}+a_{1}p+\cdots\) gleich.

\noindent Denn schreibt man jene Reihe \Go{or-eq-164-1}{(1.)} in der Form
\[\overline{a}_{0}+\overline{a}_{1}p+\overline{a}_{2}p^{2}+\cdots=(\overline{a}_{0}-p\varepsilon_{1})+(\varepsilon_{1}+\overline{a}_{1}-p\varepsilon_{2})p+(\varepsilon_{2}+\overline{a}_{2}-p\varepsilon_{3})p^{2}+\cdots,\]
so kann man sukzessive \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\), \(\ldots\) so bestimmen, daß die Koeffizienten der Reihe rechts, so weit man auch gehen mag, modulo \(p\) reduzierte Zahlen sind; und die rechts stehende reduzierte Reihe ist der gegebenen nach der soeben aufgestellten Definition gleich, da ihre Näherungswerte zuletzt für jede noch so hohe Potenz von \(p\) als Modul kongruent werden.

Speziell ist die durch die Reihe
\[O=p, p-1\ p-1\ p-1\ \ldots\]
definierte Zahlgröße \(O\) gleich Null, da sie gleich der Reihe
\[O=p+p(p-1)+p^{2}(p-1)+\cdots\]
ist, deren Näherungswerte \(O_{k}=p^{k+1}\) mit wachsendem \(k\) durch jede noch so hohe Potenz von \(p\) teilbar sind. Aus demselben Grunde ist auch die Reihe
\[O_{r}=0,00\ldots p\ p-1\ p-1\ \ldots\] \NFolio{HN04a}{63}gleich Null, weil sie gleich \(p^{r}\cdot O\) ist. Allgemein ist eine nicht reduzierte Zahl
\[O=o_{0}+o_{1}p+o_{2}p^{2}+\cdots\]
dann und nur dann gleich Null, wenn ihre Koeffizienten die Gleichungen
\[\begin{matrix} o_{0} & = & p\varepsilon_{1}, \\ o_{1}+\varepsilon_{1} & = & p\varepsilon_{2}, \\ o_{2}+\varepsilon_{2} & = & p\varepsilon_{3}, \\ \hdotsfor{3} \end{matrix}\]
erfüllen, d. h. wenn man die Größen \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\) so bestimmen kann, daß alle diese Gleichungen befriedigt werden. Man erkennt die Richtigkeit der Behauptung, wenn man \(O\) in der Form schreibt:
\[O=(o_{0}-p\varepsilon_{1})+(o_{1}+\varepsilon_{1}-p\varepsilon_{2})p+\cdots+(o_{k}+\varepsilon_{k}-p\varepsilon_{k+1})p^{k}+\cdots.\]
Wäre nämlich der Koeffizient von \(p^{k}\) der erste, welcher nicht durch geeignete Wahl von \(\varepsilon_{k+1}\) zu Null gemacht werden kann, so wird der \((k+1)\)-te Näherungswert und alle folgenden durch \(p^{k+1}\) nicht teilbar, \(O\) ist daher dann größer als Null.

Unter der Summe \(A+B\) und der Differenz \(A-B\) zweier Zahlen \(A\) und \(B\) unseres Bereiches verstehe ich jetzt die Zahlen \(C\) und \(D\), deren Näherungswerte
\[C_{0}, C_{1}, C_{2}, \ldots \text{ und } D_{0}, D_{1}, D_{2}, \ldots\]
kongruent sind der Summe bez. der Differenz der Näherungswerte von \(A\) und \(B\), d. h. bez. kongruent sind
\[A_{0}+B_{0}, A_{1}+B_{1}, \ldots \text{ und } A_{0}-B_{0}, A_{1}-B_{1}, \ldots;\]
kürzer können wir jene beiden Definitionen durch die Gleichungen
\[\begin{aligned} A+B&=\lim_{k=\infty}(A_{k}+B_{k}) \quad (p), \\ A-B&=\lim_{k=\infty}(A_{k}-B_{k}) \quad (p) \end{aligned}\]
ausdrücken.

Es ist also in der nicht reduzierten Form:
\[\begin{aligned} A+B&=(a_{0}+b_{0})+(a_{1}+b_{1})p+(a_{2}+b_{2})p^{2}+\cdots, \\ A-B&=(a_{0}-b_{0})+(a_{1}-b_{1})p+(a_{2}-b_{2})p^{2}+\cdots, \end{aligned}\]
und in der reduzierten Form geschrieben:
\NFolio{HN04a}{64}\[\begin{aligned} A+B&=(a_{0}-p\varepsilon_{1}+b_{0})+(a_{1}+\varepsilon_{1}-p\varepsilon_{2}+b_{1})p+(a_{2}+\varepsilon_{2}-p\varepsilon_{3}+b_{2})p^{2}+\cdots, \\ A-B&=(a_{0}+p\varepsilon_{1}-b_{0})+(a_{1}-\varepsilon_{1}+p\varepsilon_{2}-b_{1})p+(a_{2}-\varepsilon_{2}+p\varepsilon_{3}-b_{2})p^{2}+\cdots. \end{aligned}\]
So erhält man eindeutig bestimmte reduzierte Zahlen \(C\) und \(D\) für \(A+B\) und \(A-B\). Diese Definitionen lassen sich auch in der Form
\[A\pm B=\lim_{k=\infty}(A_{k}\pm B_{k}) \quad (p)\]
schreiben. Man erkennt auch ohne weiteres, daß man zur Bildung der Summe und der Differenz die auf Seite 55 und 56 für ganze Zahlen angegebenen Rechenvorschriften anzuwenden hat, mit der Maßgabe, daß, falls
\[A=a_{0}, a_{1}a_{2}\ldots a_{\varrho}\]
eine ganze Zahl sein sollte, eventuell zur Bildung von \(A-B\) der Minuendus \(A\) in der nicht reduzierten Form
\[a_{0}, a_{1}a_{2}\ldots a_{\varrho}+p\ p-1\ p-1\ldots\]
zu schreiben ist.

Ebenso verstehe ich unter dem Produkt \(AB\) diejenige Zahl \(C\), deren Näherungswerte \(C_{0}\), \(C_{1}\), \(C_{2}\) \(\ldots\) für eine beliebig hohe Potenz von \(p\) den Produkten
\[A_{0}B_{0}, A_{1}B_{1}, A_{2}B_{2}, \ldots\]
aus den Näherungswerten von \(A\) und \(B\) kongruent werden, so daß also
\[AB=\lim_{k=\infty}(A_{k}B_{k}) \quad (p)\]
ist. Dann erkennt man sofort, daß die Zahl \(C=AB\) eindeutig bestimmt und in ihrer nicht reduzierten Form wieder gleich
\[C=a_{0}b_{0}+(a_{0}b_{1}+a_{1}b_{0})p+\cdots\]
ist. Aus dieser Definition des Produktes folgt speziell, daß jede Zahl
\[A=a_{\alpha}p^{\alpha}+a_{\alpha+1}p^{\alpha+1}+\cdots,\]
deren Ordnungszahl gleich \(\alpha\) ist, in der Form
\[A=p^{\alpha}\cdot E=p^{\alpha}(a_{\alpha}+a_{\alpha+1}p+\cdots)\]
dargestellt werden kann, wo \(E\) eine Einheit unseres Bereiches bedeutet. Sind ferner
\[A=p^{\alpha}E, \quad B=p^{\beta}E'\] \NFolio{HN04a}{65}zwei beliebige Zahlen, \(\alpha\) und \(\beta\) ihre Ordnungszahlen, und beachtet man, daß auch hier das Produkt zweier Einheiten wieder eine solche ist, so erhält man für das Produkt die Darstellung
\[AB=p^{\alpha+\beta}EE'=p^{\alpha+\beta}\overline{E}.\]

Die Ordnungszahl eines Produktes ist also stets gleich der Summe der Ordnungszahlen seiner Faktoren.

Das Produkt zweier Zahlen \(A\) und \(B\) ist dann und nur dann gleich Null, wenn einer der Faktoren Null ist. Denn sind beide Zahlen von Null verschieden und ist \(A=p^{k}E\), \(B=p^{l}E'\), so ist ihr Produkt
\[AB=p^{k+l}EE'\]
sicher nicht gleich Null, da \(EE'\) wieder eine Einheit ist.

Sind endlich zunächst
\[A=a_{0}, a_{1}a_{2}\ldots, B=b_{0}, b_{1}b_{2}\ldots\]
zwei Einheiten unseres Bereiches, also \(a_{0}\) und \(b_{0}\) von Null verschieden, so verstehe ich unter dem Quotienten \(\frac{A}{B}\) diejenige Zahl \(G\), deren Näherungswerte \(G_{0}\), \(G_{1}\), \(G_{2}\) \(\ldots\) mit den Quotienten
\[\frac{A_{0}}{B_{0}}, \frac{A_{1}}{B_{1}}, \frac{A_{2}}{B_{2}}, \ldots\]
für beliebig hohe Potenzen von \(p\) als Modul übereinstimmen, sodaß also
\[\frac{A}{B}=\lim_{k=\infty}\frac{A_{k}}{B_{k}} \quad (p)\]
ist. Auch durch diese Forderung ist \(G\) innerhalb unseres Bereiches eindeutig bestimmt und kann mit jeder verlangten Genauigkeit durch das auf Seite 58 angegebene Divisionsverfahren gefunden werden. Man erkennt auch aus der Kongruenz
\[c_{0}\equiv\frac{a_{0}}{b_{0}} \text{ oder } c_{0}b_{0}\equiv a_{0}, \quad \ModB{\mon{p}}\]
daß auch \(c_{0}>0\), daß also der Quotient zweier Einheiten wieder eine Einheit ist.

Sind dagegen \(A\) und \(B\) keine Einheiten, ist also etwa
\[A=p^{\alpha}E, \quad B=p^{\beta}E'\] \NFolio{HN04a}{66}und definiert man den Quotienten \(\frac{A}{B}\) genau ebenso, wie dies vorher geschah, so wird
\[\frac{A}{B}=p^{\alpha-\beta}\frac{E}{E'}=p^{\alpha-\beta}\overline{E}.\]
Damit also die Division zweier Zahlen unseres Bereiches durcheinander unbeschränkt ausführbar sei, ist notwendig und hinreichend, daß wir auch solche Zahlgrößen
\[G=\frac{G_{-\varrho}}{p^{\varrho}}+\frac{G_{-(\varrho-1)}}{p^{\varrho-1}}+\cdots+\frac{G_{-1}}{p}+G_{0}+G_{1}p+\cdots\]
in denselben aufnehmen, welche eine negative Ordnungszahl haben, deren Entwicklung also mit einer endlichen Anzahl negativer Potenzen von \(p\) beginnt. Wir wollen dies tun und eine Zahl für den Bereich von \(p\) \emph{ganz} oder \emph{gebrochen} nennen, wenn sie keine negativen Potenzen von \(p\) oder eine endliche Anzahl besitzt. Der gebrochenen Zahl \(G\) geben wir dann die Ordnungszahl \(-\varrho\), wenn die Entwicklung mit \(\frac{G_{-\varrho}}{p^{\varrho}}\) beginnt, wenn also
\[G=p^{-\varrho}E\]
ist. Dann besteht der Satz:

Die Ordnungszahl des Quotienten zweier Zahlen ist gleich der Differenz der Ordnungszahlen von Zähler und Nenner.

Wir wollen die Gesamtheit aller Zahlgrößen
\[A=a_{\varrho}p^{\varrho}+a_{\varrho+1}p^{\varrho+1}+\cdots,\]
deren Koeffizienten wohldefinierte Zahlen der Reihe \(0,\penalty300  1,\penalty300  \ldots,\penalty300  p-1\) sind, und deren Ordnungszahl \(\varrho\) eine beliebige positive oder negative ganze Zahl oder Null ist, einen \emph{Zahlkörper} nennen und durch \(K(p)\) bezeichnen. Die bis jetzt durchgeführten Betrachtungen lehren dann, daß der Körper \(K(p)\) in der Weise abgeschlossen ist, daß die vier elementaren Rechenoperationen, auf zwei oder mehrere Zahlen des Körpers \(K(p)\) angewandt, wieder zu Zahlen desselben Körpers führen. Nur muß man natürlich die Division durch die Null ausschließen.

Analog wollen wir die Gesamtheit aller \emph{gewöhnlichen} positiven, negativen, ganzen und gebrochenen Zahlen auch einen Zahlkörper nennen und ihn zum Unterschiede durch \(K(1)\) bezeichnen. Auch hier führt die Addition, Subtraktion, Multiplikation und Division zweier Zahlen von \(K(1)\) wieder zu \NFolio{HN04a}{67}Zahlen desselben Bereiches. Jede Zahl des Körpers \(K(1)\) ist einer einzigen Zahl von \(K(p)\) gleich, aber wir werden sofort sehen, daß nicht das Umgekehrte gilt. Wir können somit den Körper \(K(1)\) als einen Teilkörper von \(K(p)\) bezeichnen.

Eine rationale Gleichung
\[R(A,B,C,\ldots,D)=0 \quad (p)\]
zwischen beliebig vielen Zahlen \(A\), \(B\), \(C\), \(\ldots\) \(D\) von \(K(p)\) ist dann und nur dann erfüllt, wenn dieselbe Kongruenz zwischen ihren Näherungswerten
\[R(A_{k},B_{k},C_{k},\ldots,D_{k})\equiv 0 \quad \ModB{\mon{p^{M}}}\]
für jede noch so hohe Potenz von \(p\) als Modul erfüllt ist, falls \(k\) genügend groß angenommen wird, sodaß also jene Gleichung auch in der folgenden Form geschrieben werden kann:
\[\lim_{k=\infty}R(A_{k},B_{k},C_{k},\ldots,D_{k})=0 \quad (p).\]

Eine derartige Gleichung für den Bereich von \(p\) kann in genau derselben Weise umgeformt werden wie eine gewöhnliche Gleichung. Denn es gelten auch hier die Sätze:

Gleiches zu Gleichem addiert gibt Gleiches,

Gleiches von Gleichem subtrahiert gibt Gleiches,

Gleiches mit Gleichem multipliziert gibt Gleiches,

Gleiches durch Gleiches dividiert gibt Gleiches, falls der Divisor Null ein für alle Male ausgeschlossen wird.

Sehr einfache Betrachtungen, welche denen für die Untersuchung gewöhnlicher Dezimalbrüche durchaus analog sind, beweisen nun die Richtigkeit des folgenden Satzes:

Eine Zahl des Bereiches \(K(p)\) ist dann und nur dann rational, wenn sie periodisch ist.

Zunächst ergibt sich nämlich der Satz:

Jeder negative echte Bruch des Bereiches \(K(1)\), dessen Nenner \(p\) nicht enthält, ist einer rein periodischen Zahl des Bereiches \(K(p)\) gleich und umgekehrt.

Ist nämlich
\[x=\overline{a_{0}, a_{1}a_{2}\ldots a_{\nu-1}} \overline{a_{0}a_{1}\ldots a_{\nu-1}}\ldots\] \NFolio{HN04a}{68}eine beliebige rein periodische Zahl des Bereiches \(K(p)\), deren Periode genau \(\nu\) Glieder enthält, so ist
\[p^{\nu}x=0,00\ldots 0\overline{a_{0}a_{1}\ldots a_{\nu-1}}\ldots,\]
also
\[x(1-p^{\nu})=a_{0}, a_{1}\ldots a_{\nu-1}=m=a_{0}+a_{1}p+\cdots+a_{\nu-1}p^{\nu-1},\]
wo \(m\) eine unterhalb \(p^{\nu}-1\) liegende gewöhnliche ganze Zahl ist; daher ist
\[x=-\frac{m}{p^{\nu}-1},\]
also wirklich ein negativer echter Bruch; und zwar ist \(p^{\nu}-1\) offenbar die kleinste unter den Zahlen \(p^{\overline{\nu}}-1\), für welche die Zahl \(x(1-p^{\overline{\nu}})\) ganz ist, weil andernfalls \(x\) eine kürzere Periode haben würde. Ist umgekehrt
\[x=-\frac{m_{1}}{n_{1}}\]
ein negativer echter Bruch in seiner reduzierten Form, dessen Nenner \(p\) nicht enthält, und gehört \(p\) modulo \(n_{1}\) zum Exponenten \(\nu\), sodaß
\[p^{\nu}-1=n_{1}\overline{n}\]
ist, so besteht die Gleichung
\[x=-\frac{m_{1}\overline{n}}{p^{\nu}-1}=+\frac{m}{1-p^{\nu}}=m(1+p^{\nu}+p^{2\nu}+\cdots),\]
wo \(m=a_{0}+a_{1}p+\cdots+a_{\nu-1}p^{\nu-1}\) gesetzt werden kann, weil \(m<p^{\nu}-1\) ist. So ergibt sich die Gleichung
\[x=\overline{a_{0}, a_{1}\ldots a_{\nu-1}} \overline{a_{0}a_{1}\ldots a_{\nu-1}}\ldots,\]
und damit ist unsere Behauptung bewiesen. Zugleich sehen wir, daß die rein periodische Zahl \(x\) gleich ist dem negativen echten Bruche
\[-\frac{m}{p^{\nu}-1},\]
wo \(m=a_{0}, a_{1}\ldots a_{\nu-1}\) aus den Ziffern der Periode besteht und \(\nu\) gleich der Anzahl dieser Ziffern ist.

Fügt man aber zu einer rein periodischen Zahl
\[\overline{a_{0}, a_{1}\ldots a_{\nu-1}} \overline{a_{0}a_{1}\ldots a_{\nu-1}}\ldots\]
eine positive oder negative ganze Zahl
\NFolio{HN04a}{69}\[b_{0}, b_{1}\ldots b_{\varrho} \text{ bez. } c_{0}, c_{1}\ldots c_{\varrho}\ p-1\ p-1\ p-1\ldots\]
hinzu, so erhält man offenbar wieder eine, und zwar eine gemischt periodische Zahl; dasselbe ist der Fall, wenn man mit einer ganzen positiven oder negativen Potenz von \(p\) multipliziert. Da man aber auf diese Weise aus den negativen echten Brüchen alle rationalen Brüche erhält, so ist dadurch der Beweis unserer Behauptung in seinem vollen Umfange erbracht und wir können daher den Satz aussprechen:

Der Teilbereich \(K(1)\) von \(K(p)\) enthält alle und nur die periodischen Zahlen von \(K(p)\).

\Head{\SecKey{3-s3}§ 3.}
Ich betrachte jetzt die rationalen ganzen Funktionen von \(x\)
\[f(x)=A_{0}x^{n}+A_{1}x^{n-1}+\cdots+A_{n},\]
deren Koeffizienten Zahlen des Bereiches \(K(p)\) sind. Wenn alle Koeffizienten \(A_{i}\) ganze Zahlen sind, also keiner von negativer Ordnung ist, so nennen wir \(f(x)\) eine ganze \emph{ganzzahlige} Funktion von \(x\). Zieht man aus allen Koeffizienten \(A_{0}\), \(A_{1}\), \(\ldots\) \(A_{n}\) die größte in ihnen allen gemeinsam enthaltene Potenz \(p^{\delta}\) von \(p\) heraus, so kann man \(f(x)\) in der Form schreiben:
\[f(x)=p^{\delta}f_{0}(x),\]
wo \(f_{0}(x)\) eine ganze ganzzahlige Funktion von \(x\) ist, deren Koeffizienten nun nicht mehr sämtlich durch \(p\) teilbar sind. Dann soll \(p^{\delta}\) \emph{der Zahlenteiler jener Funktion} genannt werden und \(f_{0}(x)\) eine \emph{primitive} Funktion für den Bereich von \(p\) heißen. Nach dem Vorgange von \emph{Gauß} beweist man leicht, daß das Produkt zweier primitiven Funktionen \(f_{0}(x)\) und \(g_{0}(x)\) wieder primitiv ist. Der Einfachheit wegen wollen wir zunächst nur ganzzahlige Funktionen von \(x\) betrachten, in welchen der Koeffizient \(A_{0}\) der höchsten Potenz von \(x\) gleich Eins ist. Es sei nun
\[A=a_{0}, a_{1}a_{2}\ldots\]
irgend einer der \(n\) Gleichungskoeffizienten und
\[A^{(0)}=a_{0}, \quad A^{(1)}=a_{0}, a_{1}, \quad A^{(2)}=a_{0}, a_{1}a_{2}, \ldots\]
seine Näherungswerte. Dann sollen die ganzen ganzzahligen Funktionen von \(x\) des Bereiches \(K(1)\)
\NFolio{HN04a}{70}\[\left\{\begin{matrix} f_{0}(x) & = & x^{n}+A_{1}^{(0)}x^{n-1}+\cdots+A_{n}^{(0)} \\ f_{1}(x) & = & x^{n}+A_{1}^{(1)}x^{n-1}+\cdots+A_{n}^{(1)} \\ \vdots & & \\ f_{k}(x) & = & x^{n}+A_{1}^{(k)}x^{n-1}+\cdots+A_{n}^{(k)}, \\ \hdotsfor{3} \end{matrix}\right. \tag{1.}\]
deren Koeffizienten gewöhnliche ganze positive Zahlen des Bereiches \(K(1)\) sind, der erste, zweite, \(\ldots\), \(k\)-te \(\ldots\) Näherungswert von \(f(x)\) für den Bereich von \(p\) heißen. Diese bilden dann eine solche Folge gewöhnlicher ganzzahliger Funktionen von \(x\), daß für je zwei auf einander folgende Funktionen die Kongruenz:
\[f_{k}(x)\equiv f_{k-1}(x) \quad \ModB{\mon{p^{k}}}\]
besteht, weil sich je zwei entsprechende Koeffizienten \(A_{i}^{(k-1)}\) und \(A_{i}^{(k)}\) nur um eine Zahl \(a_{k}^{(i)}p^{k}\) unterscheiden. Oder es ist:
\[f_{k}(x)=f_{k-1}(x)+\mathfrak{f}_{k}(x)p^{k},\]
wenn
\[\mathfrak{f}_{k}(x)=a_{k}^{(1)}x^{n-1}+a_{k}^{(2)}x^{n-2}+\cdots+a_{k}^{(n)}\]
eine ganze ganzzahlige Funktion von \(x\) mit modulo \(p\) reduzierten Koeffizienten bedeutet. Wir können wieder setzen:
\[f(x)=\lim_{k=\infty}f_{k}(x) \quad (p).\]

Jede der ganzzahligen Funktionen des Bereiches \(K(1)\)
\[f_{k}(x)=x^{n}+A_{1}^{(k)}x^{n-1}+\cdots+A_{n}^{(k)},\]
welche die Näherungswerte von \(f(x)\) bilden, besitzt nun, gleich Null gesetzt, im gewöhnlichen Sinne \(n\) Wurzeln
\[\alpha_{1}^{(k)}, \alpha_{2}^{(k)}, \ldots, \alpha_{n}^{(k)},\]
deren symmetrische Grundfunktionen die Koeffizienten \(A_{1}^{(k)}\), \(A_{2}^{(k)}\), \(\ldots\), \(A_{n}^{(k)}\) mit abwechselndem Vorzeichen sind. Ist nun
\[G(\alpha_{1}^{(k)}, \alpha_{2}^{(k)}, \ldots, \alpha_{n}^{(k)})\]
irgend eine ganzzahlige symmetrische Funktion dieser Wurzeln, so ist sie gleich einer ganzen ganzzahligen Funktion
\[\mathfrak{G}(A_{1}^{(k)}, A_{2}^{(k)}, \ldots, A_{n}^{(k)})\] \NFolio{HN04a}{71}der Gleichungskoeffizienten von \(f(x)\Sic{45}\). Bildet man also für die sämtlichen Näherungswerte \(f_{0}(x)\), \(f_{1}(x)\), \(\ldots\) dieselbe symmetrische Funktion
\[G(\alpha_{1}^{(0)}, \alpha_{2}^{(0)}, \ldots, \alpha_{n}^{(0)}), \quad G(\alpha_{1}^{(1)}, \alpha_{2}^{(1)}, \ldots, \alpha_{n}^{(1)}), \ldots\]
so ergeben die ihnen gleichen ganzen Zahlen
\[\mathfrak{G}(A_{1}^{(0)}, A_{2}^{(0)}, \ldots A_{n}^{(0)}), \quad \mathfrak{G}(A_{1}^{(1)}, A_{2}^{(1)}\ldots A_{n}^{(1)}), \ldots\]
eine Reihe, für deren Glieder offenbar ebenfalls die Kongruenzen
\[\mathfrak{G}(A_{1}^{(k-1)}, \ldots, A_{n}^{(k-1)})\equiv\mathfrak{G}(A_{1}^{(k)}, \ldots, A_{n}^{(k)}) \quad \ModB{\mon{p^{k}}}\]
bestehen; sie sind daher die Näherungswerte der Zahl
\[\mathfrak{G}(A_{1}, A_{2}, \ldots, A_{n})=\lim_{k=\infty}\mathfrak{G}(A_{1}^{(k)}, \ldots, A_{n}^{(k)})\]
des Bereiches \(K(p)\), welche dieselbe ganze Funktion der Koeffizienten \(A_{1}\), \(\ldots\), \(A_{n}\) ist.

So besitzt z. B. die Funktion \(f(x)\) eine Diskriminante
\[D(f(x)),\]
welche ebenfalls eine Zahl unseres Bereiches \(K(p)\) und aus den Koeffizienten von \(f(x)\) in bekannter Weise, z. B. in Determinantenform, zu bilden ist; und ihr sind die Diskriminanten der Näherungsfunktionen \(f_{k}(x)\) für eine beliebig hohe Potenz von \(p\) kongruent, sobald man nur \(k\) groß genug wählt.

Ebenso haben zwei Funktionen \(\mu\)-ten und \(\nu\)-ten Grades
\[f(x) \text{ und } g(x)\]
eine bestimmte Eliminationsresultante
\[R(f,g),\]
welche ebenfalls in Determinantenform geschrieben werden kann; und ihr sind die Eliminationsresultanten
\[R(f_{k},g_{k})=\prod_{r=1}^{\mu}\prod_{\varrho=1}^{\nu}(\alpha_{r}^{(k)}-\beta_{\varrho}^{(k)})\]
der Näherungsfunktionen von \(f(x)\) und \(g(x)\)
\[\begin{aligned} f_{k}(x)&=(x-\alpha_{1}^{(k)})\ldots(x-\alpha_{\mu}^{(k)}) \\ g_{k}(x)&=(x-\beta_{1}^{(k)})\ldots(x-\beta_{\nu}^{(k)}) \end{aligned}\]
bei genügend großem \(k\) für eine beliebig hohe Potenz von \(p\) kongruent.

\NFolio{HN04a}{72}Ist endlich
\[\EqKey{or-eq-196-2}F(x)=f(x)g(x) \quad (p) \tag{2.}\]
die Zerlegung einer Funktion \(n\)-ten Grades des Bereiches \(K(p)\) in zwei Faktoren desselben Bereiches bez. vom \(\mu\)-ten und \(\nu\)-ten Grade, so ist für jede Potenz von \(p\) als Modul:
\[F_{k}(x)\equiv f_{k}(x)g_{k}(x) \quad \ModB{\mon{p^{k+1}}}.\]
Sind dann
\[\alpha_{1}^{(k)}, \ldots, \alpha_{n}^{(k)}\]
die \(n\) Wurzeln der Gleichung \(F_{k}(x)=0\) und
\[\beta_{1}^{(k)}, \ldots, \beta_{\mu}^{(k)} \text{ bez. } \gamma_{1}^{(k)}, \ldots, \gamma_{\nu}^{(k)}\]
die Wurzeln von \(f_{k}(x)=0\) bez. \(g_{k}(x)=0\), so besteht für den Modul \(p^{k+1}\) zwischen den Diskriminanten von \(F_{k}(x)\), \(f_{k}(x)\) und \(g_{k}(x)\) und der Eliminationsresultante \(R(f_{k}(x),g_{k}(x))\) die Kongruenz
\[\begin{aligned} \prod_{h\gtrless g}(\alpha_{g}^{(k)}-\alpha_{h}^{(k)})\equiv{}&\prod(\beta_{g'}^{(k)}-\beta_{h'}^{(k)})\prod(\gamma_{g''}^{(k)}-\gamma_{h''}^{(k)})\times \\ &\prod(\beta_{g'}^{(k)}-\gamma_{h''}^{(k)})\prod(\gamma_{h''}^{(k)}-\beta_{g'}^{(k)}) \quad \ModB{\mon{p^{k+1}}} \end{aligned}\]
oder
\[D(F_{k}(x))\equiv\pm D(f_{k}(x))D(g_{k}(x))R^{2}(f_{k}(x),g_{k}(x)) \quad \ModB{\mon{p^{k+1}}};\]
und da diese Kongruenz für jede noch so hohe Potenz von \(p\) als Modul gilt, so ist sie auch für die Grenzwerte erfüllt, d. h. aus der Gleichung \Go{or-eq-196-2}{(2.)} ergibt sich die Beziehung
\[D(F(x))=\pm D(f(x))D(g(x))R^{2}(f(x),g(x)) \quad (p),\]
welche für gewöhnliche Gleichungen bekannt, nunmehr also auch für Funktionen des Bereiches \(K(p)\) bewiesen ist.

Man erkennt ohne weiteres, daß diese Resultate in ihrem ganzen Umfange bestehen bleiben, wenn man den Koeffizienten \(A_{0}\) der höchsten Potenz von \(x\) nicht gleich Eins, oder wenn man die Koeffizienten auch von negativer Ordnung annimmt. Ebenso kann man für \(G(\alpha_{1}, \ldots, \alpha_{n})\) auch eine rationale gebrochene symmetrische Funktion der Wurzeln von \(f(x)=0\) voraussetzen.

Die Gesamtheit aller ganzen oder gebrochenen Funktionen von \(x\) mit Koeffizienten des Bereiches \(K(p)\) bilden wieder einen Bereich \(K(p,x)\), dessen Elemente sich durch die vier elementaren Rechenoperationen wiedererzeugen. Analog soll \(K(1,x)\) die Gesamtheit oder den Körper aller rationalen Funktionen bedeuten, deren Koeffizienten beliebige rationale \NFolio{HN04a}{73}Zahlen oder Zahlen des Bereiches \(K(1)\) sind. Für diesen Bereich \(K(p, x)\) sind offenbar alle Methoden und Resultate der elementaren Algebra, soweit diese nur rationale Operationen voraussetzen, ohne weiteres auch in dem Falle giltig, daß die Koeffizienten nicht bloß rationale Zahlen von \(K(1)\), sondern beliebige Größen des Bereiches \(K(p)\) sind. Ich will die wichtigsten Sätze dieser Art daher nur angeben.

Ist \(\xi = \xi_0, \xi_1 \xi_2 \ldots\) eine beliebige Zahl des Bereiches \(K(p)\), so läßt sich die ganze Funktion \(f(x)\) nach dem \emph{Taylor}schen Satze folgendermaßen nach Potenzen von \(x-\xi\) entwickeln:
\[f(x) = f(\xi)+(x-\xi) f'(\xi)+(x-\xi)^{2} \frac{f''(\xi)}{2!}+\cdots+(x-\xi)^{n} \frac{f^{(n)}(\xi)}{n!}.\]

Ich nenne \(\xi\) eine Wurzel der Gleichung
\[f(x) = 0 \quad (p),\]
wenn die Zahl \(f(\xi)\) des Bereiches \(K(p)\) in dem auf Seite 61 dargelegten Sinne gleich Null ist. Dann folgt aus der obigen Darstellung von \(f(x)\) der Satz:

Besitzt die Gleichung \(f(x) = 0\) die Wurzel \(x = \xi\), so ist ihre linke Seite durch den zugehörigen Linearfaktor \(x-\xi\) teilbar.

Die Zahl \(x = \xi\) heißt eine \(h\)-fache Wurzel jener Gleichung, wenn ihre linke Seite genau durch \((x-\xi)^{h}\) teilbar ist; dies ist dann und nur dann der Fall, wenn die Ableitungen
\[f(x), f'(x), \ldots, f^{(h-1)}(x)\]
für \(x = \xi\) verschwinden, während \(f^{(h)}(\xi)\) nicht Null ist.

Eine Gleichung \(n\)-ten Grades kann nicht mehr als \(n\) gleiche oder verschiedene Wurzeln haben, es sei denn, daß alle ihre Koeffizienten Null sind. Besitzt \(f(x) = 0\) die \(k\) gleichen oder verschiedenen Wurzeln \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_k\), so besteht für ihre linke Seite die Zerlegung
\[f(x) = (x-\xi_1) \ldots (x-\xi_k) f_{k+1}(x) \quad (p),\]
wo \(f_{k+1}(x)\) eine ganze Funktion des \((n-k)\)-ten Grades bedeutet.

Eine Funktion \(f(x)\) heißt teilbar durch eine andere \(\delta(x)\), wenn \(f(x) = \delta(x) f_1(x)\) und \(f_1(x)\) eine ganze Funktion ist. Man kann sich stets durch einfache Division überzeugen, ob \(\delta(x)\) in \(f(x)\) enthalten ist oder nicht.

Zwei ganze Funktionen \(f(x)\) und \(g(x)\) besitzen den gemeinsamen Teiler \(\delta(x)\), wenn \(\delta(x)\) sowohl in \(f(x)\) als auch in \(g(x)\) enthalten ist. \NFolio{HN04a}{74}Alle gemeinsamen Teiler \(\delta(x)\) sind die sämtlichen Divisoren des „größten gemeinsamen Teilers“ \(d(x)\) von \(f(x)\) und \(g(x)\); dieser kann durch Anwendung des Euklidischen Verfahrens zur Aufsuchung des größten gemeinsamen Teilers, also allein durch sukzessive Divisionen bestimmt werden.

Sind \(f(x)\) und \(g(x)\) zwei ganze Funktionen vom \(\mu\)-ten und vom \(\nu\)-ten Grade und ist \(d(x)\) ihr größter gemeinsamer Teiler, so liefern die sukzessiven Divisionen, welche zur Bestimmung von \(f(x)\Sic{46}\) führen, zugleich auch zwei solche Multiplikatoren \(f_1(x)\) und \(g_1(x)\), daß
\[f(x) g_1(x)+g(x) f_1(x) = d(x)\]
ist, und zwar sind \(g_1(x)\) und \(f_1(x)\) höchstens vom \((\nu-1)\)-ten und vom \((\mu-1)\)-ten Grade.

Besitzen \(f(x)\) und \(g(x)\) keinen gemeinsamen Teiler, ist also \(d(x) = 1\), so geht die obige Gleichung über in
\[f(x) g_1(x)+g(x) f_1(x) = 1.\]

Etwas anders gestaltet sich dieses letzte Resultat, wenn man verlangt, daß die Multiplikatoren \(f_1(x)\) und \(g_1(x)\) ganzzahlige Koeffizienten haben sollen.

Es seien spezieller
\[\begin{aligned} f(x) &= x^{\mu}+A_1 x^{\mu-1}+\cdots+A_n\Sic{47}, \\ g(x) &= x^{\nu}+B_1 x^{\nu-1}+\cdots+B_{\nu} \end{aligned}\]
zwei teilerfremde ganze Funktionen von \(x\) mit ganzen Koeffizienten des Bereiches \(K(p)\), deren Eliminationsresultante
\[R(f, g) = r_{\varrho} p^{\varrho}+r_{\varrho+1} p^{\varrho+1}+\cdots = p^{\varrho} E,\]
also eine von Null verschiedene ganze Zahl ist, welche von der Ordnung \(\varrho\) sein möge. Diese Resultante ist gleich der Determinante \((\mu+\nu)\)-ter Ordnung:
\[R(f, g) = \begin{vmatrix} A_{\mu} & A_{\mu-1} & \ldots & 1 & 0 & & \ldots & 0 \\ 0 & A_{\mu} & \ldots & A_1 & 1 & & \ldots & 0 \\ \hdotsfor{8} \\ 0 & 0 & \ldots & A_{\mu} & A_{\mu-1} & & \ldots & 1 \\ B_{\nu} & B_{\nu-1} & \ldots & B_1 & 1 & 0 & \ldots & 0 \\ 0 & B_{\nu} & \ldots & & B_1 & 1 & \ldots & 0 \\ \hdotsfor{8} \\ 0 & 0 & \ldots & B_{\nu} & B_{\nu-1} & & \ldots & 1 \end{vmatrix} \quad (p).\]

\NFolio{HN04a}{75}Addiert man in dieser Determinante zu der ersten Spalte die der Reihe nach mit \(x\), \(x^{2}\), \(\ldots\), \(x^{\mu+\nu-1}\) multiplizierten übrigen Spalten und entwickelt sie dann nach ihrer ersten Vertikalreihe, so erhält man leicht eine Gleichung von der Form:
\[f(x) g_1(x)+g(x) f_1(x) = R(f, g) = p^{\varrho} \cdot E \quad (p),\]
wo die komplementären Funktionen \(f_1(x)\) und \(g_1(x)\) höchstens vom \((\mu-1)\)-ten und \((\nu-1)\)-ten Grade sind und ganze Koeffizienten besitzen; oder wenn man durch \(E\) dividiert und die ganzen \emph{ganzzahligen} Funktionen \(\frac{g_1(x)}{E}\) und \(\frac{f_1(x)}{E}\) wieder mit \(f_1(x)\) und \(g_1(x)\) bezeichnet, so folgt die Gleichung:
\[f(x) g_1(x)+g(x) f_1(x) = p^{\varrho} \quad (p).\]

Verlangt man also, daß die Multiplikatoren \(f_1(x)\) und \(g_1(x)\) auch ganzzahlig sein sollen, so kann man nicht mehr die Zahl \(1\), wohl aber die Zahl \(p^{\varrho}\) homogen und linear durch \(f(x)\) und \(g(x)\) darstellen, wenn die Eliminationsresultante die Ordnungszahl \(\varrho\) besitzt.

Ist aber allgemeiner
\[F(x) = p^{r} F_0(x)\]
irgend eine ganzzahlige Funktion von \(x\), deren Zahlenteiler \(p^{r}\) eine höhere als die \(\varrho\)-te Potenz von \(p\) ist, so ist auch \(F(x)\) in gleicher Weise durch \(f(x)\) und \(g(x)\) darstellbar. Denn multipliziert man die obige Gleichung mit \(p^{r-\varrho} F_0(x)\), so folgt:
\[f(x) (p^{r-\varrho} F_0(x) g_1(x))+g(x) (p^{r-\varrho} F_0(x) f_1(x)) = p^{r} F_0(x)\]
oder einfacher
\[\EqKey{or-eq-212-3}f(x) (p^{r-\varrho} G_1(x))+g(x) (p^{r-\varrho} F_1(x)) = p^{r} F_0(x). \tag{3.}\]

Wir nehmen endlich noch an, daß \(F(x) = p^{r} F_0(x)\) von niedrigerem als dem \((\mu+\nu)\)-ten Grade ist. Dann kann man \(G_1(x)\) und \(F_1(x)\) wieder auf den \((\nu-1)\)-ten und \((\mu-1)\)-ten Grad reduzieren. Dividieren wir nämlich \(G_1(x)\) durch \(g(x)\), so daß
\[G_1(x) = g(x) \lambda(x)+g_0(x)\]
wird, wo \(g_0(x)\) eine ganze ganzzahlige Funktion höchstens vom \((\nu-1)\)-ten Grade ist, so kann man die Gleichung \Go{or-eq-212-3}{(3.)} auch in der Form
\[f(x) (p^{r-\varrho} (G_1(x)-g(x) \lambda(x)))+g(x) (p^{r-\varrho} (F_1(x)+f(x) \lambda(x))) = p^{r} F_0(x)\] \NFolio{HN04a}{76}schreiben, oder in der abgekürzten Form:
\[f(x) (p^{r-\varrho} g_0(x))+g(x) (p^{r-\varrho} f_0(x)) = p^{r} \cdot F_0(x).\]

In dieser Gleichung haben die Multiplikatoren \(f_0(x)\) und \(g_0(x)\) die reduzierte Form. In der Tat steht dies für \(g_0(x)\) bereits fest. Da ferner das erste Produkt \(f(x) g_0(x)\) n. d. V. höchstens von\Sic{48} \((\mu+\nu-1)\)-ten Grade ist und das gleiche von \(F_0(x)\) gilt, so kann auch das Produkt \(g(x) f_0(x)\) höchstens diesen Grad haben, d. h. \(f_0(x)\) höchstens vom \((\mu-1)\)-ten Grade sein.

Sind also \(f(x)\) und \(g(x)\) zwei ganze ganzzahlige Funktionen von den Graden \(\mu\) und \(\nu\), deren Eliminationsresultante die Ordnung \(\varrho\) hat, so kann man jede Funktion
\[F(x) = p^{r} F_0(x),\]
deren Grad kleiner als \(\mu+\nu\) und deren Zahlenteiler \(p^{r}\) gleich oder größer als \(p^{\varrho}\) ist, in der Form
\[F(x) = f(x) G_1(x)+g(x) F_1(x) \quad (p)\]
so darstellen, daß die Grade der komplementären Multiplikatoren \(F_1(x)\) und \(G_1(x)\) kleiner als \(\mu\) und \(\nu\) und ihre Zahlenteiler mindestens gleich \(p^{r-\varrho}\) sind.

Natürlich gilt dieser Satz auch bei Kongruenzen für einen endlichen Modul \(p^{M}\), welcher nur größer sein muß als \(p^{\varrho}\).

Eine Funktion \(f(x)\) heißt \emph{unzerlegbar} oder \emph{irreduktibel} für den Bereich von \(p\), wenn sie nicht in Faktoren niedrigeren Grades zerlegt werden kann, deren Koeffizienten ebenfalls Zahlen des Bereiches \(K(p)\) sind. Eine solche Funktion ist bis auf einen Zahlenfaktor bestimmt. Wir wollen auch diesen noch dadurch festlegen, daß wir in einer irreduktiblen Funktion den Koeffizienten der höchsten Potenz von \(x\) stets gleich Eins voraussetzen. Der Begriff der Irreduktibilität ist hier wesentlich enger gefaßt, als der entsprechende für den Bereich der gewöhnlichen ganzen Zahlen. Denn eine Funktion mit ganzzahligen Koeffizienten von \(K(1)\) kann sehr wohl im Gebiete von \(K(1)\) unzerlegbar sein, aber in dem weiteren Bereiche \(K(p)\) in Faktoren niedrigeren Grades zerfallen.

Ist z. B. \(A\) eine Zahl aus dem Bereich \(K(1)\), aber keine Quadratzahl, so ist die Funktion
\[x^{2}-A\] \NFolio{HN04a}{77}in \(K(1)\) irreduktibel. Dagegen zerfällt \(x^{2}-A\) im Bereiche \(K(p)\) in das Produkt zweier Linearfaktoren \((x-\xi) (x-\xi')\), wenn man aus der Zahl
\[A = a_0, a_1 \ldots a_{\varrho}\]
innerhalb des Bereiches \(K(p)\) die Quadratwurzel ausziehen kann. So ist z. B. \(x^{2}+1\) im Gebiete der rationalen Zahlen unzerlegbar, dagegen besteht innerhalb des Bereiches \(K(5)\) die Zerlegung
\[(x^{2}+1) = (x-2,121 \ldots) (x-3,323 \ldots).\]
Dagegen ist, wie man leicht erkennt, \(x^{2}-2\) auch in diesem größeren Bereiche irreduktibel.

Man beweist nun genau wie in den Elementen der Algebra die folgenden Sätze:

Eine irreduktible Funktion ist in einer andern Funktion entweder als Teiler enthalten oder sie ist zu ihr teilerfremd.

Eine irreduktible Funktion ist in dem Produkte zweier oder mehrerer ganzen Funktionen nur dann enthalten, wenn sie in einem jener Faktoren enthalten ist.

Zwei Produkte irreduktibler Funktionen sind dann und nur dann gleich, wenn sie identisch sind.

Ist nämlich
\[A P_1(x) P_2(x) \ldots P_h(x) = B Q_1(x) Q_2(x) \ldots Q_k(x) \quad (p),\]
wo \(A\) und \(B\) Zahlen und die \(P_i(x)\) und \(Q_k(x)\) irreduktible Funktionen sind, so muß z. B. die Funktion \(P_1(x)\) mit einem der Faktoren \(Q_k(x)\) identisch sein, weil sie ein Teiler des rechts stehenden Produktes ist. Ist aber \(P_1(x)\) z. B. gleich \(Q_1(x)\), so kann man die obige Gleichung durch \(P_1(x)\) dividieren und dann für \(P_2(x)\) in gleicher Weise weiter schließen usw. Zuletzt ergibt sich dann \(A = B\) und damit der vollständige Beweis unserer Behauptung.

\Head{\SecKey{3-s4}§ 4.}
Ich beweise jetzt den für die ganze Theorie grundlegenden Satz:

Eine Funktion \(F(x)\) des Bereiches \(K(p, x)\) ist auf eine und nur eine Weise in irreduktible Faktoren zerlegbar, und es gibt ein endliches Verfahren, um diese Faktoren mit jeder vorgegebenen Genauigkeit zu berechnen.

\NFolio{HN04a}{78}Ist die Zerlegbarkeit einer Funktion in irreduktible Faktoren einmal bewiesen, so folgt aus dem am Schlusse des vorigen Abschnittes ausgesprochenen Satze, daß nur \emph{eine} solche Zerlegung möglich ist. Ferner brauchen wir auch nur ein endliches Verfahren anzugeben, mit dessen Hilfe eine beliebige Funktion in \emph{zwei} Faktoren niedrigeren Grades zerlegt oder bewiesen werden kann, daß eine solche Zerlegung nicht möglich ist. Ist nämlich
\[\EqKey{or-eq-227-1}F(x) = f(x) g(x) \quad (p), \tag{1.}\]
so kann ja jeder Faktor für sich weiter untersucht und in derselben Weise so lange fortgefahren werden, bis eine weitere Zerlegung nicht mehr möglich ist.

Wir wollen nun diesen Beweis führen und dabei der Einfachheit wegen die ganze ganzzahlige Funktion \(F(x)\) in der Form
\[F(x) = x^{n}+A_1 x^{n-1}+\cdots+A_n \tag{2.}\]
voraussetzen. Ist dann eine Zerlegung \Go{or-eq-227-1}{(1.)} überhaupt möglich, so kann man die beiden Funktionen \(f(x)\) und \(g(x)\) ebenfalls in der Form:
\[\left\{\begin{aligned} f(x) &= x^{\mu}+B_1 x^{\mu-1}+\cdots+B_{\mu}, \\ g(x) &= x^{\nu}+C_1 x^{\nu-1}+\cdots+C_{\nu} \end{aligned}\right. \tag{3.}\]
voraussetzen, wo die Koeffizienten \(B_i\) und \(C_k\) ebenfalls ganze Zahlen von \(K(p)\) sind. Zunächst kann man ja die Koeffizienten von \(x^{\mu}\) und \(x^{\nu}\) durch Division zu Eins machen. Wären dann die Koeffizienten \(B_i\) und \(C_k\) nicht alle ganze Zahlen von \(K(p)\) und wäre \(p^{\sigma}\) ihr Generalnenner, so ergäbe sich durch Multiplikation mit \(p^{\sigma}\) aus \Go{or-eq-227-1}{(1.)} eine Gleichung:
\[p^{\sigma} F(x) = \overline{f}(x) \overline{g}(x) \quad (p),\]
wo \(\overline{f}(x)\) und \(\overline{g}(x)\) primitive Funktionen sind. Da dann aber ihr Produkt wieder primitiv ist, so kann dasselbe nicht durch \(p^{\sigma}\) teilbar sein; unsere Behauptung ist somit bewiesen.

Besteht nun für \(F(x)\) eine Zerlegung \Go{or-eq-227-1}{(1.)}, so folgt aus ihr für ein beliebig großes \(k\) die Kongruenz
\[F_k(x) \equiv f_k(x) g_k(x) \quad (\text{mod } p^{k+1}), \tag{4.}\]
in welcher \(F_k(x)\), \(f_k(x)\) und \(g_k(x)\) die \(k\)-ten Näherungswerte jener Funktionen bedeuten. Eine Zerlegung von \(F(x)\) in zwei Faktoren \(\mu\)-ten und \(\nu\)-ten Grades ist demnach nur dann möglich, wenn jeder ihrer Näherungswerte \NFolio{HN04a}{79}\(F_k(x)\) modulo \(p^{k+1}\) in zwei ganzzahlige Faktoren der gleichen Grade zerfällt, in welchen die höchsten Koeffizienten ebenfalls Eins sind.

Ob nun eine solche ganzzahlige Funktion \(F_k(x)\) modulo \(p^{k+1}\) überhaupt in zwei Faktoren zerfällt oder nicht, kann für jedes beliebige \(k\) durch eine endliche Anzahl einfacher Versuche bestimmt werden. Man braucht ja nur alle modulo \(p^{k+1}\) inkongruenten ganzen ganzzahligen Funktionen vom \((n-1)\)-ten oder von niedrigerem Grade hinzuschreiben, in denen der Koeffizient der höchsten Potenz von \(x\) gleich Eins ist, und je zwei unter ihnen, deren Grade sich zu \(n\) ergänzen, miteinander zu multiplizieren. Ist dann eines jener Produkte kongruent \(F_k(x)\), so ist \(F_k(x)\) modulo \(p^{k+1}\) zerlegbar, und man kennt dann auch eine solche Zerlegung. Im entgegengesetzten Falle ist \(F_k(x)\) modulo \(p^{k+1}\) unzerlegbar. Dagegen folgt vorläufig aus der Zerlegbarkeit der Näherungsfunktionen \(F_k(x)\) modulo \(p^{k+1}\) noch keineswegs die Zerlegbarkeit von \(F(x)\) selbst. Durch die folgenden Betrachtungen wird aber die letzte Frage vollständig auf die Lösung der ersten zurückgeführt.

Wir wollen jetzt voraussetzen, daß die Diskriminante von \(F(x)\) von Null verschieden ist, und es sei
\[D(F) = p^{\delta} \cdot E\]
diese Diskriminante, also \(\delta\) ihre Ordnungszahl.

Ist dann \(F_r(x)\) irgend ein Näherungswert von \(F(x)\), dessen Index \(r\) größer als \(\delta\) ist, so ist
\[D(F_r(x)) \equiv D(F(x)) \quad (\text{mod } p^{r+1}),\]
d. h. auch die Diskriminante von \(F_r(x)\) besitzt genau die Ordnungszahl \(\delta\). Ist ferner
\[F_r(x) \equiv f_0(x) g_0(x) \quad (\text{mod } p^{r+1})\]
eine Zerlegung von \(F_r(x)\) in zwei Faktoren, so besteht, wie auf S. 70\Sic{49} bewiesen wurde, die Kongruenz:
\[D(F_r(x)) \equiv \pm D(f_0(x)) D(g_0(x)) R^{2}(f_0, g_0) \quad (\text{mod } p^{r+1});\]
und da die Diskriminanten von \(f_0(x)\) und \(g_0(x)\) jedenfalls von nicht negativer Ordnung sind, so gilt für die Ordnungszahl \(\varrho\) der Eliminationsresultante \(R\) die Ungleichung:
\[2 \varrho \leqq \delta.\]
Nach diesen Vorbereitungen beweisen wir den folgenden wichtigen Satz:

\NFolio{HN04a}{80}Ist die Diskriminante von \(F(x)\) von der Ordnung \(\delta\), so zerfällt die Funktion \(F(x)\) dann und nur dann in Faktoren niedrigeren Grades, wenn ihr \(\delta\)-ter Näherungswert \(F_{\delta}(x)\) modulo \(p^{\delta+1}\) zerfällt, und zwar entspricht jeder Zerlegung
\[F_{\delta}(x) \equiv \overline{f}(x) \overline{g}(x) \quad (\text{mod } p^{\delta+1})\]
eine eindeutig bestimmte Zerlegung
\[F(x) = f(x) g(x) \quad (p)\]
in der Weise, daß \(\overline{f}(x)\) und \(\overline{g}(x)\) Näherungswerte von \(f(x)\) und \(g(x)\) sind.

Um diesen Beweis gleich allgemein zu führen, nehme ich an, wir kennen eine Zerlegung
\[F_r(x) \equiv f_0(x) g_0(x) \quad (\text{mod } p^{r+1})\]
irgend eines \(r\)-ten Näherungswertes von \(F(x)\) in zwei Faktoren \(\mu\)-ten und \(\nu\)-ten Grades, für welchen \(r \geqq \delta\) ist; dann zeige ich, daß man zwei Zusatzfunktionen \(f_1(x)\) und \(g_1(x)\) von niedrigerem als dem \(\mu\)-ten und \(\nu\)-ten Grade so bestimmen kann, daß auch für den nächsthöheren Näherungswert \(F_{r+1}(x)\)
\[\EqKey{or-eq-234-5}F_{r+1}(x) \equiv (f_0(x)+f_1(x)) (g_0(x)+g_1(x)) \quad (\text{mod } p^{r+2}) \tag{5.}\]
ist. Fährt man dann in derselben Weise fort, so erhält man zwei Funktionen \(\mu\)-ten und \(\nu\)-ten Grades des Bereiches \(K(p, x)\)
\[\begin{aligned} f(x) &= f_0(x)+f_1(x)+f_2(x)+\cdots, \\ g(x) &= g_0(x)+g_1(x)+g_2(x)+\cdots, \end{aligned}\]
welche mit jeder vorgegebenen Genauigkeit berechnet werden können, und für welche die Gleichung
\[F(x) = f(x) g(x) \quad (p)\]
besteht; unsere Aufgabe ist dann also vollständig gelöst.

Wir schreiben die Kongruenz \Go{or-eq-234-5}{(5.)} in der Form
\[F_{r+1}(x)-f_0(x) g_0(x) \equiv (f_0(x) g_1(x)+f_1(x) g_0(x))+f_1(x) g_1(x) \quad (\text{mod } p^{r+2}) \tag{5\(^{\text{a}}\).}\]
und bestimmen \(f_1(x)\) und \(g_1(x)\) nun so, daß
\[\EqKey{or-eq-235-6}f_0(x) g_1(x)+g_0(x) f_1(x) \equiv F_{r+1}(x)-f_0(x) g_0(x) \quad (\text{mod } p^{r+2}) \tag{6.}\]
wird. Die rechte Seite besitzt dann den Zahlenteiler \(p^{r+1}\), weil sowohl
\[F_r(x)-F_{r+1}(x)\] \NFolio{HN04a}{81}als auch n. d. V. \(F_r(x)-f_0(x) g_0(x)\) durch \(p^{r+1}\) teilbar sind. Bedeutet nun wieder \(\varrho\) die Ordnungszahl der Eliminationsresultante \(R(f_0, g_0)\), so ist nach dem oben geführten Beweise \(\varrho \leqq \frac{\delta}{2} \leqq \frac{r}{2}\). Also kann man nach dem auf Seite 76 bewiesenen Satze stets zwei ganze ganzzahlige Funktionen \(f_1(x)\) und \(g_1(x)\) so bestimmen, daß die Kongruenz \Go{or-eq-235-6}{(6.)} erfüllt ist, und dieselben haben beide mindestens den Zahlenteiler
\[p^{r+1-\varrho}.\]

Daher besitzt ihr Produkt \(f_1(x) g_1(x)\) mindestens den Teiler \(p^{2r+2-2\varrho}\), dessen Exponent nach der oben gemachten Bemerkung nicht kleiner ist als \(2r+2-r = r+2\), und ist daher durch \(p^{r+2}\) teilbar. Für die so bestimmten Funktionen \(f_1(x)\) und \(g_1(x)\) bestehen also in der Tat auch die Kongruenzen \Go{or-eq-234-5}{(5\(^{\text{a}}\).)} und \Go{or-eq-234-5}{(5.)}, und damit ist unser Satz vollständig bewiesen.

Als einen speziellen Fall dieses Satzes erwähne ich noch das folgende Theorem:

Ist die Diskriminante von \(F(x)\) durch \(p\) nicht teilbar, so folgt schon aus jeder Zerlegung des \emph{ersten} Näherungswertes
\[F_0(x) \equiv f_0(x) g_0(x) \quad (\text{mod } p)\]
für den Modul \(p\) eine eindeutig bestimmte Zerlegung
\[F(x) = f(x) g(x) \quad (p)\]
für den Bereich \(K(p)\) in der Weise, daß die Funktionen \(f_0(x)\) und \(g_0(x)\) die ersten Näherungswerte von \(f(x)\) und \(g(x)\) sind.

Eine solche Funktion ist daher dann und nur dann irreduktibel, wenn ihr erster Näherungswert \(F_0(x)\) modulo \(p\) irreduktibel ist.

Mit Hilfe dieser Resultate ergibt sich z. B. die Auflösung der allgemeinen quadratischen Gleichung
\[x^{2}-A = 0 \quad (p)\]
unmittelbar. Dieselbe besitzt nämlich dann und nur dann zwei Wurzeln, wenn ihre linke Seite in diesem Bereiche zerlegbar ist. Ihre Diskriminante ist aber
\[D(x^{2}-A) = 4A.\]
Ist also \(p\) eine ungerade Primzahl und
\[A = p^{\alpha} (a_0+a_1 p+\cdots),\] \NFolio{HN04a}{82}so besitzt die Diskriminante die Ordnungszahl \(\alpha\), und die Funktion \(x^{2}-A\) zerfällt dann und nur dann in zwei Linearfaktoren, wenn ihr \(\alpha\)-ter Näherungswert
\[x^{2}-a_0 p^{\alpha}\]
modulo \(p^{\alpha+1}\) in zwei Faktoren zerfällt; dies ist aber offenbar nur dann der Fall, wenn
\[\alpha = 2 \delta \text{ und } \left(\frac{a_0}{p}\right) = +1 \text{ ist.}\]

Ist dagegen \(p = 2\), so besitzt die Diskriminante die Ordnungszahl \(\alpha+2\), und \(x^{2}-A\) besitzt dann und nur dann zwei Linearfaktoren, wenn der \((\alpha+2)\)-te Näherungswert
\[x^{2}-2^{\alpha} (1+a_1.2+a_2 \cdot 2^{2})\]
modulo \(2^{\alpha+3}\) in zwei Faktoren zerfällt. Dazu muß wieder
\[\alpha = 2 \delta \text{ und } x \equiv 2^{\delta} (1+\xi_1.2+\xi_2.2^{2}) \quad (\text{mod } 2^{\alpha+3})\]
sein, wo \(\xi_1\) und \(\xi_2\) der Kongruenz
\[(1+2 \xi_1+2^{2} \xi_2)^{2} \equiv (1+2 a_1+2^{2} a_2) \quad (\text{mod } 8)\]
oder
\[1+4 \xi_1 (\xi_1+1) \equiv 1 \equiv 1+2 a_1+2^{2} a_2 \quad (\text{mod } 8)\]
genügen müssen, d. h. es muß \(a_1 = a_2 = 0\) sein.

Somit ergeben sich für die Auflösbarkeit der Gleichung
\[x^{2}-A = 0 \quad (p)\]
oder der Kongruenz
\[x^{2}-A \equiv 0 \quad (\text{mod } p^{k})\]
für ein beliebig großes \(k\) die Bedingungen, daß erstens die Ordnung \(\alpha\) des Koeffizienten \(A = p^{\alpha} E\) eine gerade Zahl sein muß, ferner daß für ein ungerades \(p\) die erste Ziffer von \(E\) quadratischer Rest von \(p\), für \(p = 2\) aber \(E\) von der Form \(8h+1\) sein muß.

Wir wollen nunmehr die obigen Resultate anwenden zur Zerlegung einer beliebigen ganzzahligen Funktion
\[F(x) = x^{n}+a_1 x^{n-1}+\cdots+a_n,\]
deren Koeffizienten ganze Zahlen des Bereiches \(K(1)\) sind im Bereiche einer beliebigen Primzahl \(p\).

\NFolio{HN04a}{83}Hier ist die Diskriminante \(D(F)\) eine gewöhnliche ganze Zahl des Bereiches \(K(1)\). Da sie demnach nur eine endliche Anzahl von Primteilern \(q_1\), \(q_2\), \(\ldots\), \(q_{\mu}\) besitzt, so gilt der Satz:

Ist \(p\) eine Primzahl, welche nicht zu den Diskriminantenteilern \(q_1\), \(\ldots\), \(q_{\mu}\) von \(F(x)\) gehört, so zerfällt \(F(x)\) in dem Bereiche \(K(p, x)\) in genau so viele irreduktible Teiler, als sie Teiler für den Primmodul \(p\) hat.

Diese Teiler sind sämtlich modulo \(p\) betrachtet inkongruent. In der Tat sei \(F(x)\) eine beliebige Funktion des Bereiches \(K(1, x)\), deren Diskriminante \(D(F)\) eine Einheit für den Bereich von \(p\), also nicht durch \(p\) teilbar ist und
\[F_0(x) \equiv f_1^{(0)}(x) f_2^{(0)}(x) \ldots f_h^{(0)}(x) \quad (\text{mod } p)\]
die Zerlegung des ersten Näherungswertes \(F_0(x)\) von \(F(x)\) in seine modulo \(p\) irreduktiblen Faktoren. Dann müssen alle jene \(h\) Faktoren von einander verschieden sein; geht man nämlich auf beiden Seiten zu den Diskriminanten über, so folgt:
\[D(F_0) \equiv \pm \prod_{i=1}^{h} D(f_i^{(0)}(x)) \prod_{i \lessgtr k}\Sic{50} R^{2}(f_i^{(0)}(x), f_k^{(0)}(x)) \quad (\text{mod } p);\]
und da die linke Seite \(p\) nicht enthält, so darf keine Funktion \(f_i(x)\) einer andern \(f_k(x)\)\Sic{51} kongruent \((\text{mod } p)\) sein, da andernfalls ihre Eliminationsresultante \(R(f_i^{(0)}, f_k^{(0)})\) kongruent Null wäre.

Da nun zu jedem dieser Faktoren \(f_i^{(0)}(x)\) eindeutig ein Faktor gleichen Grades von \(F(x)\) gehört, so ergibt sich für \(F(x)\) hieraus eine Zerlegung:
\[F(x) = f_1(x) f_2(x) \ldots f_h(x) \quad (p),\]
deren Faktoren sämtlich schon modulo \(p\) inkongruent sind.

Ist dagegen \(D(F_0)\) durch \(p\) teilbar, so muß mindestens eine der Resultanten \(R(f_i^{0}\Sic{52}(x), f_k^{(0)}(x))\) auch durch \(p\) teilbar, d. h. mindestens zwei der Faktoren \(f_i^{(0)}(x)\) einander gleich sein, weil ja die Diskriminanten \(D(f_i^{(0)}(x))\) der irreduktiblen Funktionen \(f_i^{(0)}(x)\) nicht \(p\) enthalten können. Es folgt also der Satz:

Die Diskriminante einer Funktion \(F(x)\) aus dem Bereiche \(K(1, x)\) ist dann und nur dann durch \(p\) nicht teilbar, wenn der erste Näherungswert \(F_0(x)\) modulo \(p\) in lauter verschiedene Primfaktoren zerfällt.

Es sei nun allgemein \(F(x)\) für den Bereich \(K(p)\) irreduktibel, aber die Diskriminante \(D(F)\) möge durch eine beliebige Potenz von \(p\) teilbar \NFolio{HN04a}{84}sein. Dann muß der erste Näherungswert \(F_0(x)\) modulo \(p\) kongruent der Potenz eines Primfaktors sein, d. h. es muß eine Kongruenz bestehen:
\[F_0(x) \equiv (f_0(x))^{\delta} \quad (\text{mod } p).\]
Enthielte nämlich \(F_0(x)\) auch nur zwei verschiedene Primfaktoren modulo \(p\), so könnte man \(F_0(x)\) modulo \(p\) in das Produkt von zwei Faktoren so zerlegen, daß
\[\EqKey{or-eq-250-7}F_0(x) \equiv \varphi_0(x) \psi_0(x) \quad (\text{mod } p) \tag{7.}\]
ist und daß \(\varphi_0(x)\) und \(\psi_0(x)\) modulo \(p\) betrachtet, keinen gemeinsamen Teiler besitzen, daß also ihre Eliminationsresultante \(R(\varphi_0(x), \psi_0(x))\) eine Einheit für den Bereich von \(p\) ist. Wenn dies aber der Fall ist, so kann man aus der Zerlegung \Go{or-eq-250-7}{(7.)} auf dem oben angegebenen Wege auch eine Zerlegung für den Bereich von \(p\)
\[F(x) = \varphi(x) \psi(x) \quad (p)\]
herleiten, wo \(\varphi_0(x)\) und \(\psi_0(x)\) die ersten Näherungswerte von \(\varphi(x)\) und \(\psi(x)\) sind; und dies steht mit der vorausgesetzten Unzerlegbarkeit von \(F(x)\) im Widerspruch.

\selectlanguage{german}\frenchspacing
\UnitStart{4}{No. 4}{4. Neue Begründung (1904) (1905)}
\Source{\emph{J.\ reine angew.\ Math.} 128 (1905), pp.~1--32}
\PaperTitle{\NFolio{HN04b}{1}Über eine neue Begründung der Theorie der algebraischen Zahlen.}
\Center{(Von \emph{K. Hensel}.)}
Ich will im Folgenden die Resultate der auf S. 51--84 des vorigen Bandes d. J. veröffentlichten Arbeit „Neue Grundlagen der Arithmetik“ (ich werde sie mit G. d. A. zitieren) zur Untersuchung der algebraischen Zahlen für den Bereich einer beliebigen Primzahl \(p\) verwenden, und zeigen, daß man im wesentlichen zu denselben Resultaten für dieses größere Gebiet gelangt, wie sie a. a. O. für die rationalen Zahlen gefunden werden. Auf diese Ergebnisse läßt sich, wie dann weiter gezeigt wird, eine Theorie der algebraischen Zahlen gründen, welche vollständig mit der durch \emph{Puiseux} begründeten Theorie der algebraischen Funktionen übereinstimmt, und die auch auf der\Sic{53} Untersuchung der algebraischen Einheiten ausgedehnt werden kann, wie in einer späteren Arbeit näher dargelegt werden soll.

\Head{\SecKey{4-s1}§ 1.}
Ich erinnere zuerst an einige Definitionen und Elementarsätze über die algebraischen Zahlen und ihre Teilbarkeit durch eine ganze oder gebrochene Potenz einer Primzahl \(p\).

Eine algebraische Zahl \(\alpha\) genügt nicht bloß einer, sondern unendlich vielen Gleichungen mit rationalen Zahlkoeffizienten, deren linke Seiten aus der irreduktiblen Gleichung niedrigsten Grades für \(\alpha\)
\[\EqKey{or-eq-255-1}f(x) = x^{n}+a_1 x^{n-1}+\cdots+a_n = 0 \tag{1.}\]
dadurch hervorgehen, daß man \(f(x)\) mit einer beliebigen ganzen Funktion \NFolio{HN04b}{2}von \(x\) multipliziert. Eine algebraische Zahl \(\alpha\) soll \emph{algebraisch ganz für den Bereich von \(p\)} genannt werden, wenn irgend eine unter diesen Gleichungen für \(\alpha\)
\[F(x) = x^{m}+A_1 x^{m-1}+\cdots+A_m = 0 \tag{1\(^{\text{a}}\).}\]
lauter Koeffizienten \(A_i\) besitzt, welche für den Bereich von \(p\) ganze Zahlen sind, wenn also alle Koeffizienten \(A_i\) rationale Brüche sind, deren Nenner in ihrer reduzierten Form die Primzahl \(p\) nicht enthalten. Eine Zahl \(\alpha\) heißt also algebraisch ganz für den Bereich von \(p\) oder modulo \(p\), wenn sie wenigstens einer (reduktiblen oder irreduktiblen) Gleichung \Go{or-eq-255-1}{(1\(^{\text{a}}\).)} genügt, in der kein einziger Koeffizient eine negative Ordnungszahl hat. Aus dieser allgemeinsten Definition ergeben sich dann leicht die Folgerungen:\Fn{Vgl. z. B. \Sp{Weber} Algebra II. Aufl. Bd. II. § 149.}

1. Eine Zahl \(\alpha\) ist \emph{dann und nur dann} algebraisch ganz für den Bereich von \(p\), wenn die zugehörige \emph{irreduktible} Gleichung \Go{or-eq-255-1}{(1.)} lauter modulo \(p\) ganze Koeffizienten hat.

2. Die Summe, die Differenz und das Produkt zweier ganzen Zahlen ist wiederum ganz.

3. Jede Wurzel irgend einer algebraischen Gleichung:
\[y^{s}+\gamma_1 y^{s-1}+\cdots+\gamma_s = 0,\]
deren Koeffizienten modulo \(p\) ganze algebraische Zahlen sind, ist selbst eine modulo \(p\) ganze algebraische Zahl.

4. Hieraus folgt speziell, daß eine Zahl \(\alpha\) dann und nur dann modulo \(p\) algebraisch ganz ist, wenn irgend eine Potenz \(\beta = \alpha^{s}\) von \(\alpha\) mit positiven ganzzahligen Exponenten ebenfalls ganz ist.

Alle rationalen Funktionen von \(\alpha\) mit beliebigen rationalen Zahlenkoeffizienten bilden den zu \(\alpha\) gehörigen Körper \(K(1, \alpha)\). Ist \(\beta\) irgend eine Zahl dieses Körpers so genügt diese nebst ihren \(n\) konjugierten einer Gleichung \(n\)-ten Grades, ihrer „zugehörigen Gleichung“, deren linke Seite entweder selbst irreduktibel, oder die Potenz eines irreduktiblen Faktors ist. Hieraus folgt, daß eine Zahl \(\beta\) dann und nur dann modulo \(p\) algebraisch ganz ist, wenn die zugehörige Gleichung \(n\)-ten Grades:
\[g(y) = y^{n}+b_1 y^{n-1}+b_2 y^{n-2}+\cdots+b_n = 0 \tag{2.}\]
lauter modulo \(p\) ganze Koeffizienten besitzt.

\NFolio{HN04b}{3}Ist \(\beta\) eine beliebige Zahl des Körpers \(K(1, \alpha)\), so kann man die zugehörige Gleichung durch Multiplikation mit einer geeigneten Potenz von \(p\) stets auf die „primitive Form:“
\[\overline{g}(y) = \overline{b}_0 y^{n}+\overline{b}_1 y^{n-1}+\cdots+\overline{b}_n = 0 \tag{2\(^{\text{a}}\).}\]
bringen, in welcher alle Koeffizienten \(\overline{b}_k\) modulo \(p\) ganz d. h. von nicht negativer Ordnung sind und mindestens einer unter ihnen eine Einheit ist, also \(p\) garnicht enthält. Die Zahl \(\beta\) ist dann und nur dann algebraisch ganz, wenn der erste Koeffizient \(\overline{b}_0\) eine Einheit modulo \(p\) ist. Ich bemerke gleich hier, daß das Produkt \(\overline{g}(y) \cdot \overline{h}(y)\) zweier primitiver Funktionen offenbar wieder primitiv ist.

Eine algebraische Zahl \(\beta\) des Körpers \(K(1, \alpha)\) ist durch eine ganze oder gebrochene Potenz \(p^{\delta}\) von \(p\) algebraisch teilbar, wenn der Quotient
\[\gamma = \frac{\beta}{p^{\delta}} \tag{3.}\]
eine modulo \(p\) ganze algebraische Zahl ist. Genügt \(y = \beta\) der Gleichung
\[\EqKey{or-eq-262-4}y^{n}+b_1 y^{n-1}+b_2 y^{n-2}+\cdots+b_n = 0, \tag{4.}\]
so genügt \(z = \gamma = \frac{\beta}{p^{\delta}}\) der Gleichung:
\[z^{n}+\frac{b_1}{p^{\delta}} z^{n-1}+\frac{b_2}{p^{2\delta}} z^{n-2}+\cdots+\frac{b_n}{p^{n\delta}} = 0 \tag{4\(^{\text{a}}\).}\]
welche aus der obigen durch die Substitution: \(y = p^{\delta} z\) hervorgeht. Es sei allgemein \(\mathfrak{b}_i\) die Ordnungszahl des Gleichungskoeffizienten \(b_i\), so daß
\[b_i = p^{\mathfrak{b}_i} e_i \quad (i=1,2,\ldots n)\]
und \(e_i\) eine rationale Einheit modulo \(p\) ist. Dann kann man obige Gleichung für \(\frac{\beta}{p^{\delta}}\) so schreiben:
\[z^{n}+p^{\mathfrak{b}_1-\delta} e_1 z^{n-1}+p^{b_2-2\delta}\Sic{54} e_2 z^{n-2}+\cdots+p^{b_n-n\delta}\Sic{55} e_n = 0. \tag{4\(^{\text{b}}\).}\]
Ist dann der (ganze oder gebrochene) Exponent \(\delta\) so gewählt, daß alle Exponenten \((\mathfrak{b}_i-i\delta)\) nicht negative Zahlen sind, ist also
\[\delta \leqq \delta_0\] \NFolio{HN04b}{4}wo
\[\EqKey{or-eq-262-5}\delta_0 = \operatorname{Min} \left\{\frac{\mathfrak{b}_1}{1}, \frac{\mathfrak{b}_2}{2} \cdots \frac{\mathfrak{b}_i}{i}, \cdots \frac{\mathfrak{b}_n}{n}\right\} \tag{5.}\]
die kleinste unter den \(n\) Zahlen \(\frac{\mathfrak{b}_i}{i}\) bedeutet, so ist die Zahl \(\gamma\) algebraisch ganz, weil sie der Gleichung \Go{or-eq-262-4}{(4\(^{\text{b}}\).)} mit den modulo \(p\) \Sp{ganzen} algebraischen Koeffizienten \(p^{\mathfrak{b}i-i\delta}\Sic{56} e_i\) genügt; alsdann ist also \(\beta\) durch \(p^{\delta}\) algebraisch teilbar.

Ist dagegen \(\delta > \delta_0\), so ist in der obigen Gleichung \Go{or-eq-262-4}{(4\(^{\text{b}}\).)} für \(\gamma\) mindestens einer der Koeffizienten modulo \(p\) von negativer Ordnung; man kann also die Gleichung für \(\gamma\) in der folgenden primitiven Form schreiben:
\[\EqKey{or-eq-263-6}k(z) = p^{\varepsilon} z^{n}+\overline{b}_1 z^{n-1}+\overline{b}_2 z^{n-2}+\cdots+\overline{b}_n z^{n}\Sic{57} = 0 \tag{6.}\]
wo \(\varepsilon > 0\) ist, alle Koeffizienten \(\overline{b}_i\) von nicht negativer Ordnung sind, und mindestens einer derselben durch \(p\) garnicht teilbar ist.

Ist nun zunächst \(\delta\) eine ganze Zahl, so sind in \Go{or-eq-263-6}{(6.)} auch \(\varepsilon\) sowie alle Ordnungszahlen der Koeffizienten \(\overline{b}_i\) ganze Zahlen, und die Zahl \(\gamma = \frac{\beta}{p^{\delta}}\) gehört ebenfalls dem Körper \(K(1, \alpha)\) an, ist aber selbst eine gebrochene Zahl, da in der primitiven Gleichung \Go{or-eq-263-6}{(6.)} für \(\gamma\) der Koeffizient von \(z^{n}\) gleich \(p^{\varepsilon}\) ist. Also ist unter dieser Voraussetzung \(\beta\) nicht durch \(p^{\delta}\) teilbar.

Ist dagegen \(\delta = \frac{r}{s}\) ein rationaler Bruch, so gehört der Quotient
\[\gamma = \frac{\beta}{p^{\frac{r}{s}}} = \frac{\beta}{p^{\delta}}\]
zwar nicht dem Körper \(K(1, \alpha)\) an, wohl aber seine \(s\)-te Potenz: \(\gamma^{s} = \frac{\beta^{s}}{p^{r}}\), und man zeigt leicht, daß unter der hier gemachten Voraussetzung \(\gamma^{s}\) also auch \(\gamma\) selbst modulo \(p\) nicht algebraisch ganz ist.

Genügt nämlich \(\gamma\) der Gleichung \(k(z) = 0\) in \Go{or-eq-263-6}{(6)} und \(\gamma^{s}\) der Gleichung \(K(u) = 0\), so besteht bekanntlich zwischen den linken Seiten jener beiden Gleichungen die Relation
\[K(z^{s}) = k(z) k(\varrho z) k(\varrho^{2} z) \ldots k(\varrho^{s-1} z) \tag{7.}\]
wo \(\varrho = e^{\frac{2n i}{s}}\Sic{58}\) die primitive \(s\)-te Wurzel der Einheit ist. Jeder der \(s\) Faktoren \(k(\varrho^{i} z)\) ist aber auch eine primitive Funktion von \(z\), da seine Koeffizienten \NFolio{HN04b}{5}sich von denen von \(k(z)\) nur durch eine Potenz von \(\varrho\) unterscheiden. Also ist auch das Produkt \(K(z^{s}) = K(u)\) primitiv, besitzt aber als höchsten Koeffizienten die positive Potenz \(p^{s\varepsilon}\) von \(p\). Es ist also in der Tat \(\gamma^{s}\), mithin auch \(\gamma = \frac{\beta}{p^{\delta}}\) nicht algebraisch ganz, oder \(\beta\) durch \(p^{\delta}\) nicht algebraisch teilbar, was zu beweisen war.

Wir sagen, daß die algebraische Zahl \(\beta\) durch die ganze oder gebrochene Potenz \(p^{\delta_0}\) \emph{genau teilbar} ist, wenn \(\frac{\beta}{p^{\delta_0}}\) noch algebraisch ganz, aber für jede höhere Potenz \(p^{\delta}\) von \(p\) \(\frac{\beta}{p^{\delta}}\) gebrochen ist. Zu jeder Zahl \(\beta\) des Körpers gehört dann eine Potenz von \(p\) als genauer Teiler, deren Exponent \(\delta_0\) durch die Gleichung \Go{or-eq-262-5}{(5.)} eindeutig bestimmt ist. Der zugehörige Exponent \(\delta_0\) ist also ein rationaler Bruch, dessen Nenner eine der Zahlen \(2\), \(3\), \(\ldots\) \(n\) sein kann. Sind in der Gleichung \Go{or-eq-262-4}{(4.)} für \(\beta\) alle Koeffizienten durch \(p\) teilbar, so ist \(\beta\) mindestens durch \(p^{\frac{1}{n}}\) algebraisch teilbar und umgekehrt.

Ist \(\beta\) genau durch \(p^{\frac{r}{s}}\) teilbar, und ist in der primitiven Gleichung für \(z = \gamma = \frac{\beta}{p^{\frac{r}{s}}}\)
\[k(z) = z^{n}+\overline{b}_1 z^{n-1}+\cdots+\overline{b}_{n-\nu} z^{\nu}+\cdots+\overline{b}_n = 0\]
der Koeffizient \(\overline{b}_{n-\nu}\) von \(z^{\nu}\) in der Reihe \(\overline{b}_n\), \(\overline{b}_{n-1}\), \(\ldots\) der erste, welcher durch keine ganze oder gebrochene Potenz von \(p\) teilbar ist, so ist auch in der Gleichung für \(u = \gamma^{s}\).
\[K(u) = u^{n}+\overline{B}_1 u^{n-1}+\cdots+\overline{B}_{n-\nu} u^{\nu}+\cdots+\overline{B}_n = 0 \tag{8.}\]
der Koeffizient \(\overline{B}_{n-\nu}\) von \(u^{\nu}\) ebenfalls der letzte, welcher \(p\) garnicht enthält. Dies folgt unmittelbar aus der Gleichung:
\[K(u) = k(z) k(\varrho z) \ldots k(\varrho^{s-1} z), \tag{8\(^{\text{a}}\).}\]
wenn man links und rechts alle Koeffizienten fortläßt, welche durch eine, wenn auch noch so kleine Potenz von \(p\) teilbar sind.

Innerhalb des Körpers \(K(1, \alpha)\) der \(n\)-ten Ordnung kann man bekanntlich stets \(n\) ganze algebraische Zahlen
\[\EqKey{or-eq-269-9}\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(n)} \tag{9.}\] \NFolio{HN04b}{6}so auswählen, daß alle modulo \(p\) ganzen algebraischen Zahlen von \(\mathrm{K}\Sic{59}(1, \alpha)\) auf eine einzige Weise in der Form
\[\gamma = c_1 \gamma^{(1)}+c_2 \gamma^{(2)}+\cdots+c_n \gamma^{(n)} \tag{9\(^{\text{a}}\).}\]
mit modulo \(p\) ganzen rationalen Koeffizienten dargestellt werden können. Ein solches System heißt ein Fundamentalsystem für die modulo \(p\) ganzen algebraischen Zahlen von \(K(1, \alpha)\). Jedes andere Fundamentalsystem \((\overline{\gamma}^{(1)}, \ldots \overline{\gamma}^{(n)})\) geht aus diesem durch eine umkehrbare lineare Substitution mit modulo \(p\) ganzzahligen Koeffizienten hervor.

Ist \(p\) kein Teiler der Gleichungsdiskriminante der Gleichung \(f(x) = 0\) in \Go{or-eq-255-1}{(1.)}, so bilden die \(n\) Zahlen \((1,\penalty300  \alpha,\penalty300  \alpha^{2},\penalty300  \ldots \alpha^{n-1})\) bereits ein solches Fundamentalsystem; im entgegengesetzten Falle kann aus diesem bekanntlich sehr einfach ein Fundamentalsystem hergeleitet werden. Wir denken uns ein solches System ein für allemal gegeben.

Jede Zahl \(\gamma\) des Bereiches \(K(1, \alpha)\) ist auf eine einzige Weise in der obigen Form \Go{or-eq-269-9}{(9\(^{\text{a}}\).)} darstellbar, und die Koefficienten \(c_i\) sind ganz oder gebrochen, jenachdem \(\gamma\) selbst modulo \(p\) algebraisch ganz ist oder nicht. Speziell ist eine ganze Zahl \(\gamma\) durch \(p\) oder allgemeiner durch eine ganze Potenz \(p^{r}\) von \(p\) algebraisch teilbar, wenn alle Koeffizienten durch \(p\) bezw. durch \(p^{r}\) teilbar sind. Zwei Zahlen
\[\gamma = \sum_{1}^{n} c_i \gamma^{(i)} \text{ und } \gamma' = \sum_{1}^{n} c_i' \gamma^{(i)}\]
sind dann und nur dann modulo \(p^{r}\) kongruent, d. h. ihre Differenz \(\gamma-\gamma'\) ist durch \(p^{r}\) teilbar, wenn allgemein:
\[c_i = c_i'\Sic{60} \Mod{p^{r}}\]
ist.

\Head{\SecKey{4-s2}§ 2.}
Wir wollen nun die algebraischen Zahlen des Bereiches \(K(\alpha, 1)\) in genau derselben Weise für den Bereich der Primzahl \(p\) untersuchen, wie dies in der vorigen Arbeit für die rationalen Zahlen, d. h. für die Zahlen des Bereiches \(K(1)\) geschah. Um diese Untersuchung einfacher durchführen zu können, betrachte ich, wie a. a. O. neben dem Bereiche \(K(1)\) der rationalen Zahlen die Gesamtheit \(K(p)\) aller Zahlgrößen:
\[A = a_{\varrho} p^{\varrho}+a_{\varrho+1} p^{\varrho+1}+\cdots, \tag{1.}\] \NFolio{HN04b}{7}deren Koeffizienten \(a_{\varrho}\), \(a_{\varrho+1}\), \(\ldots\) eine im allgemeinen nicht abbrechende Reihe wohldefinierter Zahlen der Reihe \(0\), \(1\), \(\ldots\) \(p-1\) sind. Die rationalen Zahlen von \(K(1)\) bilden dann denjenigen Teilbereich von \(K(p)\), welcher aus allen periodischen Zahlgrößen besteht.

Wir betrachten zunächst \emph{die modulo \(p\) reduzierten ganzen Zahlen von} \(K(\alpha, 1)\), d. h. die \(p^{n}\) ganzen algebraischen Zahlen:
\[\varepsilon = e_1 \gamma^{(1)}+e_2 \gamma^{(2)}+\cdots+e_n \gamma^{(n)}, \tag{2.}\]
deren Koeffizienten \(e_i\) modulo \(p\) reduzierte ganze Zahlen, d. h. irgendwelche Zahlen der Reihe \(0\), \(1\), \(\ldots\) \(p-1\) sind. Nach der oben gemachten Bemerkung sind zwei solche Zahlen \(\varepsilon\) und \(\varepsilon'\) nur dann modulo \(p\) kongruent, wenn sie gleich sind.

Es sei nun:
\[\EqKey{or-eq-275-3}\gamma = c_1 \gamma^{(1)}+c_2 \gamma^{(2)}+\cdots+c_n \gamma^{(n)} \tag{3.}\]
eine beliebige ganze oder gebrochene algebraische Zahl von \(K(\alpha, 1)\). Entwickelt man dann alle \(n\) Koeffizienten \(c_i\) nach steigenden Potenzen von \(p\), so ergeben sich für den Bereich von \(p\) \(n\) Gleichungen:
\[c_i = e_{\varrho}^{(i)} p^{\varrho}+e_{\varrho+1}^{(i)} p^{\varrho+1}+\cdots \quad (p),\]
in welchen die Entwicklungskoeffizienten \(e_{\varrho}^{(i)}\), \(e_{\varrho+1}^{(i)}\), \(\ldots\) \(n\) rein oder gemischt periodische Reihen von Zahlen \((0,\penalty300  1,\penalty300  2,\penalty300  \ldots p-1)\) bilden, und wo nicht alle \(n\) Anfangskoeffizienten \(e_{\varrho}^{(1)}\), \(\ldots\) \(e_{\varrho}^{(n)}\) Null sind. Setzt man diese Reihen für die \(c_i\) in \Go{or-eq-275-3}{(3)} ein und faßt die mit denselben Potenzen von \(p\) multiplizierten Glieder zusammen, so ergibt sich für \(\gamma\) eine Entwicklung:
\[\gamma = \varepsilon_{\varrho} p^{\varrho}+\varepsilon_{\varrho+1} p^{\varrho+1}+\cdots \quad (p), \tag{3\(^{\text{a}}\).}\]
in welcher die Koeffizienten:
\[\varepsilon_r = e_r^{(1)} \gamma^{(1)}+e_r^{(2)} \gamma^{(2)}+\cdots+e_r^{(n)} \gamma^{(r)}\Sic{61} \tag{4.}\]
wohldefinierte modulo \(p\) reduzierte ganze algebraische Zahlen sind; und da die einzelnen Koeffizientenreihen \(c_{\varrho}^{(i)}\Sic{62}\), \(c_{\varrho+1}^{(i)}\Sic{63}\), \(\ldots\) periodisch sind, so gilt offenbar dasselbe für die Reihe \(\varepsilon_{\varrho}\), \(\varepsilon_{\varrho+1}\), \(\ldots\) der reduzierten algebraischen Zahlen in der obigen Entwicklung von \(\gamma\). Umgekehrt erkennt man, daß jede Reihe \Go{or-eq-275-3}{(3\(^{\text{a}}\).)} mit periodischen Koeffizienten bei der eben benutzten Definition der Gleichheit, einer Zahl des Körpers \(K(\alpha, 1)\) gleich ist.

\NFolio{HN04b}{8}Wir erweitern nun den Bereich \(K(\alpha, 1)\) der algebraischen Zahlen genau ebenso, wie dies in der vorigen Arbeit\Fn{Vgl. G. d. A. S. 58 flgde.} für den Bereich \(K(1)\) der rationalen Zahlen geschah: Wir betrachten nämlich jetzt nicht bloß die \emph{periodischen} Reihen \Go{or-eq-275-3}{(3\(^{\text{a}}\).)}, sondern die Gesamtheit aller derjenigen Zahlgrößen
\[\gamma = \varepsilon_{\varrho} p^{\varrho}+\varepsilon_{\varrho+1} p^{\varrho+1}+\cdots \quad (p)\]
deren Koeffizienten \(\varepsilon_r\) für jedes noch so große \(r\) wohldefinierte modulo \(p\) reduzierte ganze Zahlen von \(K(\alpha, 1)\) sind. Die Gesamtheit aller dieser Zahlgrößen, soll \emph{der Bereich} \(K(\alpha, p)\) genannt werden; der Bereich \(K(\alpha, 1)\) ist dann derjenige Teil von \(K(\alpha, p)\) welcher alle periodischen Reihen umfaßt.

Es sei speziell
\[\gamma = \varepsilon_0+\varepsilon_1 p+\varepsilon_2 p^{2}+\cdots = \varepsilon_0, \varepsilon_1 \varepsilon_2 \ldots \quad (p) \tag{5.}\]
eine solche Zahlgröße, welche keine negativen Potenzen von \(p\) enthält, und welche wir wieder\Fn{Vgl. G. d. A. S. 52. \Go{or-eq-275-3}{(3\(^{\text{a}}\).)}} in der früher eingeführten einfacheren Form \(\varepsilon_0, \varepsilon_1 \varepsilon_2 \ldots\) schreiben wollen. Dann soll wieder, wie a. a. O. auf S. 60 für jedes \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots\) die ganze algebraische Zahl des Bereiches \(K(\alpha, 1)\):
\[\gamma_k = \varepsilon_0+\varepsilon_1 p+\cdots+\varepsilon_k p^{k} = \varepsilon_0, \varepsilon_1 \ldots \varepsilon_k \quad (k=0,1,2,\ldots) \tag{6.}\]
\emph{der \(k\)-te Näherungswert von \(\gamma\)} genannt werden. Diese Näherungswerte:
\[\gamma_0 = \varepsilon_0, \quad \gamma_1 = \varepsilon_0, \varepsilon_1, \quad \gamma_2 = \varepsilon_0, \varepsilon_1 \varepsilon_2, \ldots \tag{6\(^{\text{a}}\).}\]
bilden dann eine eindeutig bestimmte Reihe von wohldefinierten ganzen algebraischen Zahlen, für welche allgemein:
\[\gamma_k \equiv \gamma_{k-1} \quad (\text{mod } p^{k}) \tag{6\(^{\text{b}}\).}\]
ist, und auch hier kann jede Zahl \(\gamma\) als Grenzwert ihrer Näherungswerte durch die Gleichung
\[\gamma = \lim_{k=\infty} \gamma_k \quad (p) \tag{7.}\]
definiert werden.

Eine Zahlgröße \(\gamma\) heißt gebrochen oder ganz für den Bereich von \(p\), je nachdem ihre Entwicklung negative Potenzen von \(p\) enthält oder nicht. Ist
\[\gamma = \frac{\varepsilon_{-r}}{p^{r}}+\frac{\varepsilon_{-(r-1)}}{p^{r-1}}+\cdots+\frac{\varepsilon_{-1}}{p}+\varepsilon_0+\varepsilon_1 p+\cdots\] \NFolio{HN04b}{9}gebrochen, so treten zuerst noch eine Anzahl von Näherungswerten
\[\gamma_{-r}, \cdots \gamma_{-1}\]
von negativer Ordnungszahl auf.

Eine Zahlgröße des Bereiches \(K(\alpha, p)\) ist offenbar ganz oder gebrochen, je nachdem alle ihre Näherungswerte ganze oder gebrochene algebraische Zahlen des Bereiches \(K(\alpha, 1)\) sind.

Zwei Zahlgrößen \(\gamma\) und \(\gamma'\) des Bereiches \(K(\alpha, p)\) heißen \emph{gleich} für den Bereich von \(\gamma\Sic{64}\), wenn ihre Näherungswerte
\[\gamma_0, \gamma_1, \gamma_2, \cdots, \quad \gamma_0', \gamma_1', \gamma_2', \cdots\]
für genügend große Indizes und jede noch so hohe Potenz von \(p\) kongruent sind, und dies ist wieder offenbar nur dann der Fall, wenn ihre Entwicklungskoeffizienten \(\varepsilon_r\) und \(\varepsilon_r'\) für jeden Index gleich sind. Eine Zahl \(\gamma\) ist speziell gleich Null für den Bereich von \(p\), wenn ihre Näherungswerte \(\gamma_r\) durch jede noch so hohe Potenz von \(p\) teilbar sind, falls man den Index \(r\) genügend groß wählt.

Ebenso wie innerhalb des Bereiches \(K(p)\) definieren wir auch hier die Summe, die Differenz, das Produkt und den Quotienten zweier Zahlgrößen \(\gamma\) und \(\delta\) des Bereiches \(K(\alpha, p)\) durch die Gleichungen\Fn{S. G. d. A. S. 64 und 65.}
\[\left\{\begin{aligned} \gamma \pm \delta &= \lim_{k=\infty} (\gamma_k \pm \delta_k), \\ \gamma \delta &= \lim_{k=\infty} (\gamma_k \cdot \delta_k), \\ \frac{\gamma}{\delta} &= \lim_{k=\infty} \left(\frac{\gamma_k}{\delta_k}\right), \end{aligned}\right. \quad (p) \tag{8.}\]
wobei in der letzten Gleichung nur der Fall \(\delta = 0\) \((p)\) auszuschließen ist, und wir beweisen wie a. a. O., daß jede dieser vier elementaren Operationen zu einer eindeutig bestimmten Zahlgröße des Bereiches \(K(\alpha, p)\) hinführt.

Da sich jede Zahl des Bereiches \(K(\alpha, p)\) in der Form
\[\EqKey{or-eq-282-9}\gamma = c_1 \gamma^{(1)}+\cdots+c_n \gamma^{(n)} \tag{9.}\]
mit Koeffizienten \(c_i\) des Bereiches \(K(p)\) schreiben läßt, und da die Zahlen \(\gamma^{(i)}\) rationale Funktionen von \(\alpha\) mit Koeffizienten des Bereiches \(K(1)\) sind, so \NFolio{HN04b}{10}ist jede Zahlgröße \(\gamma\) eine rationale Funktion der algebraischen Zahl \(\alpha\), deren Koeffizienten Zahlgrößen des Bereiches \(K(p)\) sind; und da sich auch umgekehrt jede solche rationale Funktion von \(\alpha\) in der Form \Go{or-eq-282-9}{(9.)} schreiben, und somit auch in der hier angegebenen Weise nach Potenzen von \(p\) entwickeln läßt, so kann der Bereich \(K(\alpha, p)\) auch als der Körper aller rationalen Funktionen von \(\alpha\) definiert werden, deren Koeffizienten dem Bereiche \(K(p)\) angehören.

\Head{\SecKey{4-s3}§ 2\Sic{65}.}
Ich nehme zuerst an, daß die linke Seite der Grundgleichung für \(\alpha\):
\[\EqKey{or-eq-284-1}f(x) = x^{n}+a_1 x^{n-1}+\cdots\Sic{66} a_n = 0, \tag{1.}\]
deren Koeffizienten ganze rationale Zahlen sind, also dem Bereiche \(K(1)\) angehören, nicht bloß innerhalb \(K(1)\), sondern auch in dem größeren Bereiche \(K(p)\) irreduktibel ist. Nach dem im \Go{or-4-s4}{§ 4} der vorigen Arbeit bewiesenen Fundamentalsatze kann man sich stets durch eine endliche Anzahl von Versuchen überzeugen, ob diese Voraussetzung für eine vorgelegte Funktion \(f(x)\) und eine gegebene Primzahl \(p\) erfüllt ist, oder nicht, und im letzten Falle kann man \(f(x)\) eindeutig in ein Produkt innerhalb \(K(p)\) irreduktibler Faktoren zerlegen.

Unter dieser Voraussetzung bestehen für die \(n\) Wurzeln \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) der Gleichung \Go{or-eq-284-1}{(1)} innerhalb des Bereiches \(K(p)\) wörtlich dieselben Sätze wie für die Wurzeln einer innerhalb \(K(1)\) irreduktiblen Gleichung in dem Bereiche \(K(1)\), und sie werden wörtlich ebenso bewiesen:

Eine Wurzel \(\alpha\) der Gleichung \Go{or-eq-284-1}{(1)} genügt dann und nur dann einer anderen Gleichung:
\[g(x) = g_0 x^{m}+g_1 x^{m-1}+\cdots+g_m = 0 \quad (p),\]
deren Koeffizienten Zahlen des größeren Bereiches \(K(p)\) sind, wenn ihre linke Seite durch \(f(x)\) teilbar, wenn also:
\[g(x) = f(x) g_1(x) \quad (p)\]
ist.

Ist nämlich \(g(\alpha) = 0\) \((p)\), so haben \(g(x)\) und \(f(x)\) mindestens eine Wurzel gemeinsam, und das ist wegen der Irreduktibilität von \(f(x)\) innerhalb \NFolio{HN04b}{11}\(K(p)\) nur dann möglich, wenn \(f(x)\) ein Teiler von \(g(x)\) ist. Hieraus folgt sofort:

Eine Gleichung
\[g(\alpha_1) = 0 \quad (p),\]
welche für eine der \(n\) Wurzeln der Gleichung \Go{or-eq-284-1}{(1)} besteht, bleibt richtig, wenn man \(\alpha_1\) durch die konjugierten Zahlen \(\alpha_2\), \(\ldots\) \(\alpha_n\) ersetzt.

Eine Gleichung von niedrigerem als dem \(n\)-ten Grade
\[g(x) = g_1 x^{n-1}+\cdots+g_{n-1}\Sic{67} = 0,\]
deren Koeffizienten zu \(K(p)\) gehören, kann nur dann für \(x = \alpha\) erfüllt sein, wenn alle ihre Koeffizienten Null sind.

Es sei nun:
\[\beta = \varphi(\alpha) \tag{2.}\]
irgend eine Zahlgröße des Bereiches \(K(\alpha, p)\). Dann entsprechen den \(n\) konjugierten Zahlen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) die \(n\) konjugierten Zahlgrößen:
\[\beta_i = \varphi(\alpha_i) \quad (i=1,2,\ldots n) \tag{2\(^{\text{a}}\).}\]
der \(n\) konjugierten Bereiche:
\[K(\alpha_1, p), \quad K(\alpha_2, p), \ldots K(\alpha_n, p).\]
Diese genügen dann ebenfalls einer Gleichung \(n\)-ten Grades:
\[\EqKey{or-eq-290-3}g(y) = (y-\beta_1) (y-\beta_2) \ldots (y-\beta_n) = y^{n}+b_1 y^{n-1}+\cdots+b_n = 0 \quad (p), \tag{3.}\]
deren Koeffizienten \(b_i\), als symmetrische Funktionen der \(\alpha_i\), Zahlengrößen des Bereiches \(K(p)\) sind. Dann gilt der weitere Satz:

Jede Zahlgröße \(\beta\) des Bereiches \(K(\alpha, p)\) genügt nebst ihren \(n\) konjugierten einer Gleichung des \(n\)-ten Grades, deren linke Seite innerhalb \(K(p)\) entweder selbst irreduktibel, oder die Potenz einer irreduktiblen Funktion ist.

Zerfällt nämlich \(g(y)\) in mehrere Faktoren, wovon man sich nach dem oben erwähnten Satze durch eine endliche Anzahl von Versuchen überzeugen kann, und ist \(g_1(y)\) derjenige unter den irreduktiblen Faktoren, welcher für
\[y = \beta_1 = \varphi(\alpha_1)\] \NFolio{HN04b}{12}für den Bereich von \(p\) gleich Null wird, so folgt, da die Gleichung:
\[g_1(\beta_1) = g_1(\varphi(\alpha_1)) = 0\]
nach dem soeben bewiesenen Satze richtig bleibt, wenn man in ihr \(\alpha_1\) der Reihe nach durch \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_n\) ersetzt, daß die Gleichung \(g_1(y) = 0\) durch alle \(n\) konjugierten Zahlgrößen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_n\) befriedigt wird; und da dasselbe von allen irreduktiblen Faktoren von \(g(y)\) gilt, so müssen sie sämtlich einander gleich, also:
\[g(y) = (g_1(y))^{\nu} \quad (p) \tag{3\(^{\text{a}}\).}\]
sein, wo \(g_1(y)\) eine für den Bereich von \(p\) irreduktible Funktion \(\mu\)-ten Grades, und \(\mu \nu = n\) ist.

Es sei nun speziell \(\beta\) eine für den Bereich von \(p\) ganze algebraische Zahlgröße, also \(g(y)\) eine ganzzahlige Funktion von \(y\). Betrachten wir dann in der Gleichung \Go{or-eq-290-3}{(3\(^{\text{a}}\).)} rechts und links die ersten Näherungswerte \(g^{(0)}(y)\) und \(g_1^{(0)}(y)\) für den Primzahlmodul \(p\) und beachten dabei, daß nach dem G. d. A. auf S. 84 bewiesenen Satze die für den Bereich von \(p\) irreduktible Funktion \(g_1(y)\) modulo \(p\) betrachtet höchstens der Potenz einer modulo \(p\) irreduktiblen Funktion kongruent sein kann, so ergibt sich der weitere Satz:

Die Gleichung \(n\)-ten Grades, der irgend eine für den Bereich von \(p\) ganze algebraische Zahl \(\beta_1\) nebst ihren Konjugierten genügt, ist modulo \(p\) betrachtet kongruent einer Potenz einer modulo \(p\) irreduktiblen ganzen ganzzahligen Funktion von \(y\).

\Head{\SecKey{4-s4}§ 4.}
Die Untersuchung des für \(p\) irreduktiblen Körpers \(K(\alpha, p)\), zu der ich jetzt übergehe, gestaltet sich nun ganz besonders einfach, und ihre Resultate entsprechen wörtlich den Ergebnissen, welche ich in der vorigen Abhandlung (G. d. A.) für die Zahlen des Bereiches \(K(p)\) hergeleitet habe.

Unter einer \emph{Einheit} für den Bereich von \(p\) verstehe ich eine ganze algebraische Zahlgröße \(\varepsilon\), deren reziproker Wert \(\frac{1}{\varepsilon}\) ebenfalls für den Bereich von \(p\) algebraisch ganz ist.

Ist
\[E(x) = x^{m}+g_1 x^{m-1}+\cdots+g_m = 0\] \NFolio{HN04b}{13}die innerhalb \(K(p)\) irreduktible Gleichung, der \(\varepsilon\) genügt, so ist bekanntlich \(\varepsilon\) dann und nur dann eine Einheit, wenn der letzte Koeffizient
\[g_m = \pm N(\varepsilon)\]
eine rationale Einheit ist, weil nur dann auch die irreduktible Gleichung für \(\frac{1}{\varepsilon}\)
\[\overline{E}(x) = x^{m}+\frac{g_{m-1}}{g_m} x^{m-1}+\cdots+\frac{1}{g_m} = 0\]
lauter ganze Koeffizienten hat.

Eine ganze algebraische Zahlgröße \(\varepsilon\) ist also dann und nur dann eine algebraische Einheit für den Bereich von \(p\), wenn ihre Norm eine rationale Einheit ist.

Das Produkt und der Quotient zweier Einheiten ist hiernach wieder eine Einheit. Ist ferner \(\varepsilon^{\nu}\) eine Einheit, d. h. sind \(\varepsilon^{\nu}\) und \(\left(\frac{1}{\varepsilon}\right)^{\nu}\) algebraisch ganz, so gilt dasselbe von \(\varepsilon\) selbst.

Eine Zahl ist also dann und nur dann eine Einheit, wenn irgend eine ihrer positiven oder negativen Potenzen eine Einheit ist.

Die nun folgende Untersuchung führt nur aus dem Grunde zu einem so besonders einfachen Resultate, weil wir den Begriff der Irreduktibilität für den Bereich von \(p\) einführen und die Grundgleichung für die algebraische Zahl \(\alpha\) als irreduktibel für diesen Bereich voraussetzen können.

Eine Zahl \(\gamma\) unseres Bereiches \(K(\alpha, p)\) ist dann und nur dann durch keine ganze oder gebrochene positive oder negative Potenz von \(p\) teilbar, wenn sie eine Einheit ist.

In der Tat, ist zunächst \(\gamma\) durch eine negative Potenz von \(p\) teilbar, so ist ja \(\gamma\) nicht algebraisch ganz, also sicher keine Einheit. Ist nun die ganze Zahl \(\gamma\) eine Einheit, ist also in der Gleichung für \(\gamma\)
\[g(y) = y^{n}+g_1 y^{n-1}+\cdots+g_n = 0\]
der letzte Koeffizient \(g_n = \pm N(\gamma)\) durch \(p\) nicht teilbar, so ist ja \(\gamma\) nach unserer früheren Definition (siehe S. 3) durch keine Potenz von \(p\) teilbar.

Es sei nun umgekehrt \(g_n\) keine Einheit, also durch \(p\) teilbar, dann zeigt man leicht, daß \(\gamma\) mindestens durch \(p^{\frac{1}{n}}\) algebraisch teilbar sein muß. \NFolio{HN04b}{14}Betrachtet man nämlich den ersten Näherungswert von \(g(y)\) modulo \(p\)
\[g_0(y) = y^{n}+g_1^{(0)} y^{n-1}+\cdots+g_{n-1}^{(0)} y,\]
indem man beachtet, daß n. d. V. \(g_n^{(0)} = 0\) ist, so erkennt man, daß \(g_0(y)\) den Linearfaktor \(y\) mindestens einmal besitzt. Da aber nach dem G. d. A. auf S. 84 bewiesenen Satze \(g_0(y)\), modulo \(p\) betrachtet, lauter gleiche irreduktible Faktoren besitzt, so muß \(g_0(y) = y^{n}\) sein, d. h. alle Koeffizienten \(g_1\), \(g_2\), \(\ldots\) \(g_n\) der Gleichung für \(\gamma\) sind durch \(p\) teilbar; \(\gamma\) ist somit nach der auf S. 5 Mitte gemachten Bemerkung sicher mindestens durch \(p^{\frac{1}{n}}\) algebraisch teilbar, wie zu beweisen war.

Wir hatten nun gesehen, daß jede algebraische Zahl auf eine einzige Weise in der Form:
\[\beta = p^{\frac{r}{s}} \gamma \tag{1.}\]
darstellbar ist, wo \(\gamma\) eine ganze algebraische Zahl ist, welche durch keine ganze oder gebrochene Potenz von \(p\) divisibel ist. Ist nun speziell \(s = 1\), also
\[\beta = p^{r} \gamma, \tag{1\(^{\text{a}}\).}\]
so ist auch \(\gamma = \frac{\beta}{p^{r}}\) eine ganze Zahl \emph{unseres Bereiches} \(K(p, \alpha)\) und sie ist also nach dem soeben bewiesenen Satze eine Einheit unseres Bereiches.

Ist dagegen \(s > 1\), so ist \(\gamma\) im allgemeinen keine Zahl unseres Bereiches, aber man zeigt leicht, daß auch in diesem Falle \(\gamma\) eine Einheit sein muß. In der Tat ergibt sich aus der obigen Gleichung:
\[\beta^{s} = p^{r} \gamma^{s}, \tag{1\(^{\text{b}}\).}\]
und hier ist
\[\gamma^{s} = \frac{\beta^{s}}{p^{r}}\]
wieder eine ganze Zahl des Bereiches \(K(p, \alpha)\), welche ebenfalls keine positive Potenz von \(p\) enthält, weil dasselbe für \(\gamma\) gilt; also ist \(\gamma^{s}\) eine Einheit, und somit gilt dasselbe für \(\gamma\) selbst, wie zu bewiesen\Sic{68} war.

Es ergibt sich also der folgende wichtige Satz, welcher eine unmittelbare Erweiterung des in G. d. A. S. 64 unten bewiesenen Fundamentaltheoremes ist:

\NFolio{HN04b}{15}Jede Zahl \(\beta\) kann auf eine einzige Weise in der Form
\[\EqKey{or-eq-309-2}\beta = p^{\frac{r}{s}} \varepsilon \tag{2.}\]
dargestellt werden, wo \(\varepsilon\) eine Einheit bedeutet.

Geht man in der aus \Go{or-eq-309-2}{(2.)} folgenden Gleichung:
\[\beta^{s} = p^{r} \varepsilon^{s} \tag{2\(^{\text{a}}\).}\]
zur Norm über und beachtet man, daß die Norm der algebraischen Einheit \(\varepsilon^{s}\) wieder eine rationale Einheit ist, so folgt aus der Gleichung:
\[N(\beta)^{s} = p^{nr} N(\varepsilon^{s}), \quad N(\beta) = p^{n \cdot \frac{r}{s}} N(\varepsilon^{s})^{\frac{1}{s}}, \tag{3.}\]
daß die Norm von \(\beta\) genau durch \(p^{n \cdot \frac{r}{s}}\) teilbar ist; und da dieser Exponent von \(p\) eine ganze Zahl sein muß, so ergeben sich die Sätze:

Eine algebraische Zahl \(\beta\) ist dann und nur dann genau durch \(p^{\frac{r}{s}}\) teilbar, wenn ihre Norm genau durch \(p^{n \cdot \frac{r}{s}}\) teilbar ist. Eine jede algebraische Zahl des Bereiches, ist also stets durch eine ganzzahlige oder gebrochene Potenz von \(p\) teilbar, in welcher der Nenner des Exponenten ein Divisor von \(n\) ist.

Sind zwei Zahlen \(\beta\) und \(\beta'\) genau durch \(p^{\varrho}\) und \(p^{\varrho'}\) teilbar, ist also:
\[\beta = p^{\varrho} \varepsilon, \quad \beta' = p^{\varrho'} \varepsilon', \tag{4.}\]
so folgt sofort aus den beiden Gleichungen:
\[\beta \beta' = p^{\varrho+\varrho'} \varepsilon \varepsilon', \quad \frac{\beta}{\beta'} = p^{\varrho-\varrho'} \frac{\varepsilon}{\varepsilon'}, \tag{4\(^{\text{a}}\).}\]
daß ihr Produkt und ihr Quotient genau bezw. durch \(p^{\varrho+\varrho'}\) und \(p^{\varrho-\varrho'}\) teilbar ist.

Um nun die algebraischen Zahlen genau ebenso für den Bereich von \(p\) darstellen zu können wie früher die rationalen Zahlen, suche ich in dem Bereiche \(K(p, \alpha)\) eine algebraische Zahl, welche eine möglichst kleine, aber noch positive Potenz von \(p\) enthält. Zu diesem Zwecke brauche ich unter allen \(p^{n}\) modulo \(p\) reduzierten ganzen algebraischen Zahlen:
\[\gamma = c_1 \gamma^{(1)}+c_2 \gamma^{(2)}+\cdots+c_n \gamma^{(n)} \quad (c_i=0,1,\ldots p-1) \tag{5.}\]
nur eine solche aufzusuchen, deren Norm durch die niedrigste aber noch \NFolio{HN04b}{16}positive Potenz von \(p\) teilbar ist. Ist keine dieser Zahlen außer \(\gamma = 0\) durch eine positive Potenz von \(p\) teilbar, so enthält eben \(p\) selbst die niedrigste positive Potenz von \(p\). In jedem Falle existiert also eine gewöhnliche ganze algebraische Zahl des Bereiches \(K(p, \alpha)\), welche die niedrigste Potenz von \(p\) enthält. Es sei:
\[\pi = p^{\frac{d}{e}} \varepsilon_0 \tag{6.}\]
eine solche Zahl, und es sei der Exponent \(\frac{d}{e}\) der in \(\pi\) enthaltenen Potenz von \(p\) bereits in seiner reduzierten Form geschrieben. Dann muß, wie oben bewiesen wurde, \(e\) ein Teiler von \(n\), außerdem aber \(d = 1\) sein. Wäre das letztere nämlich nicht der Fall, und sind \(d'\) und \(e'\) zwei so gewählte ganze Zahlen, daß
\[d d'+e e' = 1\]
ist, so folgte aus der obigen Gleichung, daß die ganze algebraische Zahl:
\[\pi' = \pi^{d'} p^{e'} = p^{\frac{dd'+ee'}{e}} \varepsilon_0^{d'} = p^{1}\Sic{69} \varepsilon, \tag{6\(^{\text{a}}\).}\]
eine niedrigere Potenz von \(p\) enthält als \(\pi\) gegen unsere Voraussetzung.

Legen wir diese Zahl \(\pi\) zugrunde, so gilt der weitere Satz:

Jede ganze oder gebrochene Zahl \(\beta\) des Bereiches \(K(p, \alpha)\) kann auf eine einzige Weise in der Form:
\[\beta = \pi^{d} \overline{\varepsilon} \tag{7.}\]
dargestellt werden, in welchen\Sic{70} \(d\) einen ganzzahligen Exponenten und \(\overline{\varepsilon}\) eine Einheit bedeutet, welche dem Körper \(K(p, \alpha)\) selbst angehört. Wir nennen den Exponenten \(d\) die Ordnungszahl von \(\beta\) für die Primzahl \(p\).

In der Tat, ist
\[\beta = p^{\varrho} \varepsilon,\]
so gibt es sicher zwei aufeinander folgende Brüche \(\frac{d}{e}\) und \(\frac{d+1}{e}\), zwischen denen der Exponent \(\varrho\) so liegt, daß
\[\EqKey{or-eq-316-8}\frac{d}{e} \leqq \varrho < \frac{d+1}{e}, \text{ d. h. } 0 \leqq \varrho-\frac{d}{e} < \frac{1}{e} \tag{8.}\] \NFolio{HN04b}{17}ist. Dann besitzt die dem Bereiche \(K(1\Sic{71}, \alpha)\) angehörige algebraische Zahl \(\frac{\beta}{\pi^{d}}\) offenbar die Darstellung
\[\frac{\beta}{\pi^{d}} = p^{\varrho-\frac{d}{e}} \cdot \frac{\varepsilon}{\varepsilon_0^{d}} = p^{\varrho-\frac{d}{e}} \overline{\varepsilon}, \tag{8\(^{\text{a}}\).}\]
wo \(\overline{\varepsilon}\) wieder eine Einheit ist; und diese Zahl wäre demnach nach \Go{or-eq-316-8}{(8.)} durch eine niedrigere Potenz von \(p\), als \(p^{\frac{1}{e}}\) genau teilbar, gegen die über \(\pi\) gemachte Voraussetzung. Ist aber \(\varrho = \frac{d}{e}\), so ist eben nach \Go{or-eq-316-8}{(8\(^{\text{a}}\).)}
\[\beta = \overline{\varepsilon} \cdot \pi^{d},\]
wo \(\overline{\varepsilon} = \frac{\beta}{\pi^{d}}\) offenbar eine Einheit des Körpers \(K(p, \alpha)\) bedeutet, und damit ist unsere Behauptung vollständig bewiesen.

Aus den oben gemachten Bemerkungen ergeben sich noch die folgenden Sätze:

Die Ordnungszahl eines Produktes bezw. eines Quotienten von zwei Zahlen ist gleich der Summe bezw. der Differenz der Ordnungszahlen seiner Faktoren. Die Primzahl \(p\) selbst besitzt die Ordnungszahl \(e\), da
\[p = \pi^{e} \varepsilon\]
ist.

Ich führe jetzt statt der rationalen Primzahl \(p\) und ihrer gebrochenen Potenzen \(p^{\frac{d}{e}}\) die algebraische Primzahl \(\pi\) und ihre ganzzahligen positiven oder negativen Potenzen ein, und nenne zwei algebraische Zahlen \emph{äquivalent} für den Bereich von \(p\), wenn sie sich nur durch eine Einheit des Körpers \(K(p, \alpha)\) unterscheiden. Dann können in allen Fragen der Teilbarkeit äquivalente Zahlen für einander als Modul gesetzt werden. Speziell ist \(p\) selbst äquivalent \(\pi^{e}\). Wir nennen zwei Zahlen \(\beta\) und \(\beta'\) kongruent für eine Potenz \(\pi^{d}\) von \(\pi\) als Modul, wenn ihre Differenz \(\beta-\beta'\) durch \(\pi^{d}\) teilbar ist, oder also\Sic{72} die Ordnungszahl \(d\) besitzt.

Die Zahl \(\pi\) selbst hat hier den Charakter einer Primzahl, denn es besteht offenbar der Satz:

Das Produkt \(\beta \beta'\) zweier Zahlen ist nur dann durch \(\pi\) teilbar, wenn mindestens einer seiner Faktoren durch \(\pi\) teilbar ist.

\NFolio{HN04b}{18}Da endlich \(p \sim \pi^{e}\) ist, so gilt jede Kongruenz modulo \(p\) a fortiori für den Modul \(\pi\), aber das Umgekehrte findet natürlich im allgemeinen nicht statt.

Ich untersuche nun zunächst die ganzen Zahlen unseres Bereiches für den Primzahlmodul \(\pi\). Jede ganze Zahl ist modulo \(p\), also auch modulo \(\pi^{e}\), einer einzigen unter den \(p^{n}\) modulo \(p\) reduzierten ganzen Zahlen
\[c_1 \gamma^{(1)}+c_2 \gamma^{(2)}+\cdots+c_n \gamma^{(n)}\]
kongruent, wenn die Koeffizienten \(c_i\) unabhängig voneinander die Reihe der Zahlen \(0\), \(1\), \(\ldots\) \(p-1\) durchlaufen. Diese \(p^{n}\) Zahlen brauchen nun für den Primzahlmodul \(\pi\) nicht sämtlich inkongruent zu sein. Wohl aber kann man aus dieser endlichen Anzahl ein vollständiges System modulo \(\pi\) inkongruenter Zahlen dadurch aussuchen, daß man unter diesen von allen einander modulo \(\pi\) kongruenten immer nur je eine beibehält. Es mögen nun die \(\sigma\) algebraischen Zahlen
\[\EqKey{or-eq-323-9}\varepsilon^{(0)}, \varepsilon^{(1)}, \ldots \varepsilon^{(\sigma-1)} \tag{9.}\]
ein vollständiges System modulo \(\pi\) inkongruenter ganzer algebraischer Zahlen bilden. Dann ist nur eine einzige unter ihnen durch \(\pi\) teilbar, und für sie kann \(\varepsilon^{(0)} = 0\) gewählt werden; alle \(\sigma-1\) anderen sind Einheiten modulo \(p\).

Ist dann \(\gamma\) eine beliebige ganze Zahl unseres Bereiches, so kann sie auf eine einzige Weise in der Form:
\[\gamma = \varepsilon^{(0)}+\pi \gamma^{(1)}\]
geschrieben werden, wo \(\varepsilon^{(0)}\) eine der \(\sigma\) Zahlen \Go{or-eq-323-9}{(9.)} und \(\gamma^{(1)}\) wieder eine bestimmte ganze Zahl bedeutet. Denn jede Zahl \(\gamma\) ist ja modulo \(\pi\) einer einzigen Zahl der Reihe \Go{or-eq-323-9}{(9.)} kongruent. Schreibt man dann \(\gamma^{(1)}\) in derselben Weise, so erhält man eine beliebig weit auszudehnende Reihe linearer Gleichungen:
\[\begin{array}{lll} \gamma & = \varepsilon^{(0)} & + \pi \gamma^{(1)} \\ \gamma^{(1)} & = \varepsilon^{(1)} & + \pi \gamma^{(2)} \\ \vdots & & \\ \gamma^{(k-1)} & = \varepsilon^{(k-1)} & + \pi \gamma^{(k)}. \\ \vdots & \quad \vdots & \end{array}\] \NFolio{HN04b}{19}Multipliziert man nun diese Gleichungen der Reihe nach mit \(1\), \(\pi\), \(\pi^{2} \ldots\), addiert sie und läßt dann die sowohl links wie rechts auftretenden Zahlen \(\gamma^{(i)} \pi^{i}\) fort, so erhält man für \(\gamma\) die folgende eindeutige Darstellung:
\[\gamma = \varepsilon^{(0)}+\pi \varepsilon^{(1)}+\pi^{2} \varepsilon^{(2)}+\cdots = \varepsilon^{(0)}, \varepsilon^{(1)} \varepsilon^{(2)} \ldots, \tag{10.}\]
wo die Gleichheit wieder so aufzufassen ist, daß die Näherungswerte der rechts stehenden Reihe der Zahl \(\gamma\) für jede noch so hohe Potenz von \(\pi\) kongruent sind, wenn man diese Reihe nur weit genug verlängert und dann abbricht.

Versteht man jetzt unter \(\gamma = \pi^{r} \varepsilon\) eine beliebige ganze oder gebrochene Zahl unseres Bereiches, so ergibt sich der wichtige Satz:

Jede Zahl \(\gamma\) des Bereiches \(K(p, \alpha)\), also auch jede Zahl des in diesem enthaltenen Bereiches \(K(1, \alpha)\) läßt sich auf eine einzige Weise in der Form darstellen:
\[\gamma = \varepsilon^{(r)} \pi^{r}+\varepsilon^{(r+1)} \pi^{r+1}+\cdots \quad (p), \tag{11.}\]
wo die Koeffizienten \(\varepsilon^{(i)}\) eindeutig bestimmte Zahlen der Reihe \Go{or-eq-323-9}{(9.)} bedeuten. Diese Darstellung stimmt mit der überein, welche G. d. A. S. 60 für die rationalen Zahlgrößen des Bereiches \(K(p)\) eingeführt wurde.

Wegen der Irreduktibilität der Grundgleichung für \(\alpha\) innerhalb des Bereiches \(K(p)\) bleibt die soeben gefundene Gleichung für \(\alpha\) bestehen, wenn man \(\alpha\) der Reihe nach durch die \(n\) konjugierten Werte \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) ersetzt. Bezeichnet man also die zu \(\gamma\), \(\pi\) und den Koeffizienten \(\varepsilon^{(k)}\) gehörigen konjugierten algebraischen Zahlen durch untere Indizes, so erhält man für die \(n\) zu \(\gamma\) konjugierten algebraischen Zahlen \(\gamma_i\) die folgenden Reihenentwicklungen für den Bereich der Primzahl \(p\):
\[\gamma_i = \varepsilon_i^{(r)} \pi_i^{r}+\varepsilon_i^{(r+1)} \pi_i^{r+1}+\cdots \quad (p), \quad (i=1,2,\ldots n) \tag{11\(^{\text{a}}\).}\]
und die Gleichung \(n\)-ten Grades für \(\gamma\)
\[g(y) = y^{n}+g_1 y^{n-1}+\cdots+g_n = 0\]
zerfällt für den Bereich von \(p\) in die \(n\) konjugierten Linearfaktoren:
\[g(y) = (y-\gamma_1) (y-\gamma_2) \ldots (y-\gamma_n) \quad (p), \tag{12.}\]
wo die \(n\) Zahlen \(\gamma_i\) die obigen konjugierten Potenzreihen bedeuten.

\NFolio{HN04b}{20}\Head{\SecKey{4-s5}§ 5.}
Ich wende mich zunächst zu einer genaueren Bestimmung der Anzahl \(\sigma\) aller modulo \(\pi\) inkongruenten ganzen Zahlen von \(K(p, \alpha)\) und beweise, daß
\[\sigma = p^{f} \tag{1.}\]
ist, wenn \(ef = n\) ist, wenn also \(f\) den zu \(e\) komplementären Faktor bedeutet.

Nach dem am Ende der\Sic{73} vorigen Paragraphen bewiesenen Satze ist nämlich jede ganze Zahl von \(K(p, \alpha)\) modulo \(p\), oder also modulo \(\pi^{e}\), kongruent einer und nur einer der \(\sigma^{e}\) ganzen algebraischen Zahlen:
\[\varepsilon^{(0)}+\varepsilon^{(1)} \pi+\varepsilon^{(2)} \pi^{2}+\cdots+\varepsilon^{(e-1)} \pi^{e-1}, \tag{2.}\]
welche man erhält, wenn man jeden dieser Koeffizienten unabhängig von den anderen ein vollständiges Restsystem modulo \(\pi\) durchlaufen läßt. Da aber dieselbe Anzahl aller modulo \(p\) inkongruenten Zahlen gleich \(p^{n}\) ist, so wird in der Tat \(\sigma = p^{f}\), wie zu beweisen war.

Man beweist nun auf bekannte Art die folgenden Sätze:

Jede der \(\sigma-1 = p^{f}-1\) modulo \(\pi\) inkongruenten Einheiten
\[\varepsilon^{(1)}, \varepsilon^{(2)}, \ldots \varepsilon^{(\sigma-1)}\]
genügt modulo \(\pi\) der Kongruenz:
\[\EqKey{or-eq-332-3}x^{\sigma-1}-1 \equiv 0 \Mod{\pi}, \tag{3.}\]
und da der Modul \(\pi\) den Charakter einer Primzahl hat, so ergibt sich für ein variables \(x\) die Zerlegung:
\[x^{\sigma-1}-1 \equiv (x-\varepsilon^{(1)}) (x-\varepsilon^{(2)}) \ldots (x-\varepsilon^{(\sigma-1)}) \Mod{\pi}, \tag{3\(^{\text{a}}\).}\]
oder wenn man auf beiden Seiten mit \(x = x-\varepsilon^{(0)}\) multipliziert
\[x^{p^{f}}-x \equiv \prod_{k=0}^{p^{f}-1} (x-\varepsilon^{(k)}) \Mod{\pi}. \tag{3\(^{\text{b}}\).}\]
Um nun die Eigenschaften der \(\sigma\) modulo \(\pi\) inkongruenten Zahlen \(\varepsilon^{(k)}\) genauer darzulegen, denke ich mir die linke Seite der Kongruenz \Go{or-eq-332-3}{(3\(^{\text{b}}\).)} in ihre modulo \(p\) irreduktiblen ganzzahligen Faktoren zerlegt. Dieselbe Zerlegung besteht dann auch modulo \(\pi\), da ja \(p \sim \pi^{e}\) ist; aber man erkennt auch sofort, daß dieselben Faktoren für den Modul \(\pi\) irreduktibel bleiben. Die \NFolio{HN04b}{21}Zerlegung der Funktion \(x^{p^{f}}-x\) modulo \(p\) ist aber wohlbekannt und leicht zu beweisen. Es ist nämlich
\[x^{p^{f}}-x \equiv \prod_{d/f} \cdot \prod_{i} g_d^{(i)}(x) \Mod{p}, \tag{4.}\]
wo das Produkt rechts auf alle und nur die inkongruenten modulo \(p\) irreduktiblen Funktionen auszudehnen ist, deren Grad \(d\) ein Teiler von \(f\) ist. Aus der somit sich ergebenden für ein variables \(x\) giltigen Kongruenz:
\[\prod_{d/f} \prod_{i} g_d^{(i)}(x) \equiv \prod_{k=0}^{\sigma-1} (x-\varepsilon^{(k)}) \Mod{\pi} \tag{5.}\]
folgt nun sofort, daß jeder der irreduktiblen Faktoren \(g_d(x)\) modulo \(\pi\) innerhalb \(K(p, \alpha)\) genau so viele inkongruente Wurzeln \(\varepsilon^{(i)}\) hat, als ihr Grad angibt, und daß umgekehrt jede Zahl von \(K(p, \alpha)\) eine und nur eine der Kongruenzen
\[g_d(x) \equiv 0 \Mod{\pi} \tag{6.}\]
befriedigt. Hieraus folgt also der Satz:

Eine modulo \(p\) irreduktible Kongruenz \(d\)-ten Grades besitzt modulo \(\pi\) innerhalb \(K(p, \alpha)\) dann und nur dann eine Wurzel, wenn \(d\) ein Teiler von \(f\) ist; dann aber besitzt sie soviel Wurzeln, als ihr Grad angibt.

Bekanntlich gibt es für jeden Grad modulo \(p\) irreduktible Funktionen; es gibt also auch solche Funktionen vom \(f\)-ten Grade, und eine solche besitzt somit innerhalb \(K(p, \alpha)\) genau \(f\) inkongruente Kongruenzwurzeln. Es sei
\[g(x) = x^{f}+g_1 x^{f-1}+\cdots+g_f \tag{7.}\]
eine solche Funktion, deren Koeffizienten also ganze Zahlen der Reihe \(0\), \(1\), \(\ldots\) \(p-1\) sind, und \(\varepsilon\) bedeute eine der \(f\) modulo \(\pi\) inkongruenten Wurzeln, der Kongruenz
\[g(x) \equiv 0 \Mod{\pi}.\]
Eine solche Einheit \(\varepsilon\), welche einer irreduktiblen ganzzahligen Kongruenz vom \(f\)-ten, d. h. von möglichst hohem Grade genügt, soll eine \emph{primitive Einheit} heißen. Dann genügt \(\varepsilon\) keiner Kongruenz niedrigeren Grades modulo \(\pi\), und hieraus folgt, daß die \(\sigma = p^{f}\) algebraischen Zahlen:
\[c_0+c_1 \varepsilon+\cdots+c_{f-1} \varepsilon^{f-1} \quad (c_i=0,1,\ldots p-1)\] \NFolio{HN04b}{22}sämtlich modulo \(\pi\) inkongruent sind. Da aber die Anzahl aller modulo \(\pi\) inkongruenten Zahlen ebenfalls gleich \(p^{f}\) ist, so ergibt sich der Satz:

Ist \(\varepsilon\) eine primitive Einheit des Bereiches \(K(p, \alpha)\), so ist jede ganze Zahl von \(K(p, \alpha)\) modulo \(\pi\) einer einzigen unter den \(p^{f}\) Zahlen
\[\varepsilon^{(i)} = c_0+c_1 \varepsilon+\cdots+c_{f-1} \varepsilon^{f-1} \quad (c_k=0,1,\ldots p-1) \tag{8.}\]
kongruent. Wir können und wollen daher in den für alle Zahlen von \(K(p, \alpha)\) geltenden Darstellungen:
\[\gamma = \varepsilon^{(r)} \pi^{r}+\varepsilon^{(r+1)} \pi^{r+1}+\cdots\]
die Entwicklungskoeffizienten \(\varepsilon^{(k)}\) stets als ganze Funktionen von \(\varepsilon\) von niedrigerem als dem \(f\)-ten Garde\Sic{74} mit modulo \(p\) reduzierten Koeffizienten annehmen.

\Head{\SecKey{4-s6}§ 6.}
Die bisher durchgeführten Untersuchungen haben ergeben, daß eine beliebige Wurzel \(\alpha\) einer für den Bereich von \(p\) irreduktiblen Gleichung:
\[f(x) = x^{n}+a_1 x^{n-1}+a_2 x^{n-2}+\cdots+a_n = 0 \tag{1.}\]
mit rationalen Zahlkoeffizienten für den Bereich von \(p\) in eine Potenzreihe
\[\EqKey{or-eq-337-2}\alpha = \varepsilon^{(r)} \pi^{r}+\varepsilon^{(r+1)} \pi^{r+1}+\cdots \quad (p) \tag{2.}\]
entwickelt werden kann, welche nach ganzen Potenzen von \(\pi \sim p^{\frac{1}{e}}\) fortschreitet, und deren Koeffizienten
\[\varepsilon^{(i)} = c_0^{(i)}+c_1^{(i)} \varepsilon+\cdots+c_{f-1}^{(i)} \varepsilon^{f-1} \tag{2\(^{\text{a}}\).}\]
wohlbestimmte ganze Funktionen von einer Zahl \(\varepsilon\) mit modulo \(p\) reduzierten Koeffizienten sind, welche selbst einer beliebig anzunehmenden irreduktiblen Kongruenz \(f\)-ten Grades
\[g(\varepsilon) = \varepsilon^{f}+g_1 \varepsilon^{f-1}+\cdots+g_f = 0\Sic{75} \Mod{\pi} \tag{3.}\]
genügt. Da dasselbe dann aber auch für alle rationalen Funktionen von \(\alpha\), d. h. für den ganzen Körper \(K(p, \alpha)\) gilt, so ist dieser ganze Körper rational durch die beiden Zahlen \(\varepsilon\) und \(\pi\) \emph{desselben} Körpers darstellbar, d. h. jene beiden Körper sind einander gleich, oder es ist
\[K(p, \alpha) = K(\varepsilon, \pi).\] \NFolio{HN04b}{23}Für die zu \(K(p, \alpha_1)\) konjugierten Körper \(K(p, \alpha_i)\) ergeben sich jedesmal die konjugierten Reihen, welche den \(n\) konjugierten Zahlenpaaren \((\varepsilon_i, \pi_i)\) entsprechen. Wir haben so für alle Zahlgrößen des algebraischen Körpers \(K(p, \alpha)\) wörtlich dieselbe Darstellung, wie wir sie früher (G. d. A.) für die Zahlgrößen des rationalen Bereiches \(K(p)\) in der Reihe:
\[A = e^{(r)} p^{r}+e^{(r+1)} p^{r+1}+\cdots \quad (p)\]
gefunden hatten; nur tritt hier an die Stelle der Entwicklungszahl \(p\) die algebraische Zahl \(\pi \sim p^{\frac{1}{e}}\) und die Entwicklungskoeffizienten \(\varepsilon^{(i)}\) können die \(p^{f}\) algebraischen Werte \Go{or-eq-337-2}{(2\(^{\text{a}}\).)}, die Koeffizienten \(e^{(i)}\) nur die \(p\) rationalen Werte \((0, 1, \ldots p-1)\) annehmen. Da aber auch hier die Koeffizienten \(\varepsilon^{(i)}\) entweder gleich Null, oder Einheiten sind, so gelten alle a. a. O. für die elementaren Rechnungsoperationen aufgestellten Definitionen und bewiesenen Sätze wörtlich auch für diese algebraischen Reihen; ich möchte daher an dieser Stelle nur auf die in \Go{or-4-s2}{§ 2} jener Arbeit auf S. 60--67 durchgeführten Untersuchungen verweisen. Auch hier will ich eine ganze algebraische Zahl
\[\beta = \varepsilon^{(0)}+\varepsilon^{(1)} \pi+\varepsilon^{(2)} \pi^{2}+\cdots \quad (p)\]
abgekürzt in der Form schreiben:
\[\beta = \varepsilon^{(0)}, \varepsilon^{(1)} \varepsilon^{(2)} \ldots \quad (p),\]
während bei einer gebrochenen Zahl eben vor dem Komma noch eine endliche Anzahl von Ziffern \(\varepsilon_{-1}\), \(\varepsilon_{-2}\), \(\ldots\) auftreten.

Ich will jetzt weiter nachweisen, daß die hier angegebene Erweiterung unseres Bereiches ausreicht, um alle \(n\) Wurzeln auch einer für den Bereich von \(p\) reduktiblen Gleichung \(n\)-ten Grades für den Bereich von \(p\) als Potenzreihen darzustellen. Während man aber im Falle einer irreduktiblen Funktion nur einen einzigen Cyklus konjugierter Reihen erhält, ergeben sich in dem allgemeineren Falle genau so viele Cyklen, als die Anzahl der für den Bereich von \(p\) irreduktiblen Faktoren der Grundgleichung beträgt, und jeder derselben enthält soviele konjugierte Wurzeln, als der Grad des betreffenden Faktors beträgt; für jeden dieser Zyklen werden natürlich die Zahlen \(e\) und \(f\) und die algebraischen Zahlen \(\pi\) und \(\varepsilon\) im allgemeinen verschieden sein.

Um dieses Resultat einfach herleiten zu können, untersuche ich zunächst, unter welcher Bedingung eine beliebige ganzzahlige Gleichung
\[\EqKey{or-eq-339-4}F(y) = y^{m}+b_1 y^{m-1}+\cdots+b_m = 0 \tag{4.}\] \NFolio{HN04b}{24}eine Wurzel
\[\gamma = \varepsilon^{(0)}+\varepsilon^{(1)} \pi+\cdots \tag{5.}\]
besitzen kann, welche einem gegebenen Körper \(K(\varepsilon, \pi)\) angehört, d. h. wann es möglich ist, bei gegebenen Werten von \(\varepsilon\) und \(\pi\) die Koeffizienten \(\varepsilon^{(0)}\), \(\varepsilon^{(1)}\), \(\ldots\) so zu bestimmen, daß \(F(\gamma)\) durch jede noch so hohe Potenz von \(\pi\) teilbar ist. Wir wollen sagen, eine Zahl \(\overline{\gamma}\) des Bereiches \(K(\varepsilon, \pi)\) ist ein Näherungswert der \(r\)-ten Ordnung der Gleichung \Go{or-eq-339-4}{(4)}, wenn \(F(\overline{\gamma})\) die Ordnungszahl \(r\) besitzt, wenn also
\[F(\overline{\gamma}) = \varepsilon^{(r)} \pi^{r}+\varepsilon^{(r+1)} \pi^{r+1}+\cdots \tag{4\(^{\text{a}}\).}\]
ist. Dann gilt der folgende sehr allgemeine Satz:

Besitzt die Gleichung \(F(y) = 0\) innerhalb \(K(\varepsilon, \pi)\) einen Näherungswert \(\overline{\gamma}\), dessen Ordnungszahl \(r\) größer ist als die doppelte Ordnungszahl von \(F'(\overline{\gamma})\), ist also der Quotient
\[\frac{F(\overline{\gamma})}{F'(\overline{\gamma})^{2}} \Sic{76}\tag{5.}\]
von positiver Ordnung, so hat diese Gleichung auch innerhalb \(K(\varepsilon, \pi)\) eine Wurzel, welche aus jenem Näherungswerte \(\overline{\gamma}\) mit jeder vorgeschriebenen Genauigkeit berechnet werden kann.

In der Tat, sei \(\overline{\gamma}\) eine solche Zahl von \(K(\varepsilon, \pi)\), daß
\[\EqKey{or-eq-341-6}\left\{\begin{aligned} F(\overline{\gamma}) &= \delta^{(r)} \pi^{r}+\cdots, \\ F'(\overline{\gamma}) &= \varepsilon^{(\varrho)} \pi^{\varrho}+\cdots \end{aligned}\right. \tag{6.}\]
und daß
\[r > 2 \varrho\]
ist. Dann kann man zu \(\overline{\gamma}\) eine solche Zahl von \(K(\varepsilon, \pi)\)
\[h = \xi^{(r-\varrho)} \pi^{r-\varrho}+\cdots\]
hinzufügen, daß \(F(\overline{\gamma}+h)\) mindestens von der \((r+1)\)-ten Ordnung wird, daß also \(\overline{\gamma}+h\) ein Näherungswert der \((r+1)\)-ten oder höherer Ordnung wird; durch analoges Weiterschließen ergibt sich so eine wohldefinierte Zahl des Bereiches \(K(\varepsilon, \pi)\)
\[\gamma = \overline{\gamma}+\xi^{(r-\varrho)} \pi^{r-\varrho}+\cdots,\]
welche unsere Gleichung befriedigt. Nun ist aber nach \Go{or-eq-341-6}{(6.)}
\NFolio{HN04b}{25}\[\begin{gathered} F(\overline{\gamma}+h) = F(\overline{\gamma})+F'(\overline{\gamma}) h+\frac{F''(\gamma)}{2!}\Sic{77} h^{2}+\cdots \\ = (\delta^{(r)}+\varepsilon^{(\varrho)} \xi^{(r-\varrho)}) \pi^{r}+\cdots; \end{gathered}\]
denn wegen der obigen Bedingung \(r > 2 \varrho\) sind alle anderen Glieder von höherer als der \(r\)-ten Ordnung. Also kann man die Einheit \(\xi^{(r-\varrho)}\) auf eine einzige Weise so bestimmen, daß der Koeffizient von \(\pi^{\varrho}\Sic{78}\) selbst durch \(\pi\) teilbar wird; und damit ist also unsere Behauptung vollständig bewiesen.

Gleichzeitig ergibt sich aus der letzten Formel, daß die Wurzel \(\gamma\) der Gleichung \(F(y) = 0\) dem Näherungswert \(r\)-ter Ordnung \(\overline{\gamma}\) unter dieser Voraussetzung für den Modul \(\pi^{r-\varrho}\) kongruent ist.

Derselbe Satz gilt auch dann, wenn die Koeffizienten \(b_1\), \(b_2\), \(\ldots\) \(b_m\) der zu untersuchenden Gleichung \Go{or-eq-339-4}{(4.)} nicht dem Bereiche \(K(1)\), sondern dem Bereiche \(K(p)\) oder dem Bereiche \(K(\varepsilon, \pi)\) angehören; denn der soeben geführte Beweis gilt ohne jede Einschränkung auch in jedem von diesen beiden Fällen.

Ich benutze diesen Satz zunächst zum Beweise der Tatsache, daß auch jede für den Bereich von \(p\) irreduktible Gleichung
\[\EqKey{or-eq-344-7}F(y) = y^{n}+b_1 y^{n-1}+\cdots+b_n = 0 \quad (p), \tag{7.}\]
deren Koeffizienten nicht gewöhnliche ganze Zahlen von \(K(1)\), sondern ganze Potenzreihen des Bereiches \(K(p)\) sind, innerhalb eines geeignet gewählten Bereiches \(K(\varepsilon, \pi)\) eine Wurzel besitzt.

Zu diesem Zwecke betrachte ich einen Näherungswert von \(F(y)\)
\[F_r(y) = y^{n}+b_1^{(r)} y^{n-1}+\cdots+b_n^{(r)}, \tag{7\(^{\text{a}}\).}\]
dessen Ordnungszahl \(r\) nur größer als die Ordnungszahl der Diskriminante \(D(F)\) von \(F(y)\) angenommen werden soll. Dann bestehen modulo \(p^{r}\) die drei Kongruenzen:
\[\EqKey{or-eq-345-8}\left.\begin{aligned} F(y) &\equiv F_r(y) \\ F'(y) &\equiv F_r'(y) \\ D(F) &\equiv D(F_r) \end{aligned}\right\} \quad (\text{mod } p^{r}). \tag{8.}\]
Die Gleichung
\[F_r(y) = 0 \quad (p)\]
hat nun lauter ganzzahlige Koeffizienten des Bereiches \(K(1)\); nach dem in \NFolio{HN04b}{26}dieser Arbeit gegebenen Beweise existiert also ein Bereich \(K(\varepsilon, \pi)\), innerhalb dessen sie eine Wurzel
\[\overline{\gamma} = \varepsilon^{(0)}+\varepsilon^{(1)} \pi+\varepsilon^{(2)} \pi^{2}+\cdots\]
besitzt. Substituiert man nun diese Wurzel in den beiden ersten unter den obigen Kongruenzen \Go{or-eq-345-8}{(8.)}, so ergibt sich:
\[\EqKey{or-eq-345-9}\left\{\begin{aligned} F(\overline{\gamma}) &\equiv 0 \quad \mon{p^{r}}. \\ F'(\overline{\gamma}) &\equiv F_r'(\overline{\gamma}). \end{aligned}\right. \tag{9.}\]
Also ist \(\overline{\gamma}\) ein Näherungswert der Gleichung \Go{or-eq-344-7}{(7.)}, und zwar zeigt man leicht, daß für ihn der Quotient
\[\frac{F(\overline{\gamma})}{F'(\overline{\gamma})^{2}} \tag{9\(^{\text{a}}\).}\]
von positiver Ordnung ist, daß also nach dem soeben bewiesenen Satze die Gleichung \(F(y) = 0\) \((p)\) in demselben Bereiche \(K(\varepsilon, \pi)\) auch eine Wurzel besitzt.

In der Tat sieht man sofort, daß \(F'(\overline{\gamma})\) nicht einmal durch \(p^{\frac{r}{n}}\) teilbar sein kann. Wäre dies nämlich der Fall, so folgte aus der zweiten Kongruenz \Go{or-eq-345-8}{(8.)}, daß auch \(F_r'(\overline{\gamma})\) ebenfalls durch \(p^{\frac{r}{n}}\), daß also wegen \Go{or-eq-345-8}{(8.)} \Go{or-4-s3}{No. 3}
\[N(F_r'(\overline{\gamma})) = D(F_r) \equiv D(F)\]
durch \(p^{r}\) teilbar sein müßte, während nach unserer Annahme \(r\) größer als die Ordnungszahl von \(D(F)\) angenommen war. Also ist der Quotient \Go{or-eq-345-9}{(9\(^{\text{a}}\).)} wirklich von positiver Ordnungszahl, da der Zähler mindestens durch \(p^{r}\), der Nenner aber nicht einmal durch \(p^{\frac{2r}{n}}\) teilbar ist; hiermit ist der verlangte Beweis vollständig erbracht.

Besitzt die für den Bereich von \(p\) irreduktible Funktion \(n\)-ten Grades
\[F(x) = x^{n}+a_1 x^{n-1}+\cdots+a_n = 0 \tag{10.}\]
für den Bereich von \(p\) die Wurzel
\[\gamma_1 = \varepsilon_1^{(0)}+\varepsilon_1^{(1)} \pi_1+\varepsilon_1^{(2)} \pi_1^{2}+\cdots \tag{11.}\]
innerhalb des Bereiches \(K(\varepsilon_1, \pi_1)\), sind \(K(\varepsilon_2, \pi_2)\), \(\ldots\) \(K(\varepsilon_n, \pi_n)\) die \(n\) zu \(K(\varepsilon_1, \pi_1)\) konjugierten Bereiche, und
\NFolio{HN04b}{27}\[\gamma_i = \varepsilon_i^{(0)}+\varepsilon_i^{(1)} \pi_i+\varepsilon_i^{(2)} \pi_i^{2}+\cdots \quad (i=1,2,\ldots n) \tag{11\(^{\text{a}}\).}\]
die \(n\) zu \(\gamma_1\) konjugierten Reihen, so folgen aus der einen Gleichung
\[F(\gamma_1) = 0 \quad (p) \tag{12.}\]
nach dem auf S. 11 bewiesenen Satze die \(n\) Gleichungen
\[F(\gamma_i) = 0, \quad (i=1,2,\ldots n) \tag{12\(^{\text{a}}\).}\]
d. h. jene Gleichung hat die \(n\) Wurzeln \(\gamma_1\), \(\ldots\) \(\gamma_n\). Das symmetrische Produkt
\[(x-\gamma_1) \ldots (x-\gamma_n)\]
ist eine ganze Funktion \(n\)-ten Grades von \(x\), deren Koeffizienten dem Bereiche \(K(p)\) angehören und die mit der irreduktiblen Funktion \(F(x)\) den Linearfaktor \(\gamma_1\Sic{79}\) gemeinsam hat. Also sind beide Funktionen identisch, die \(n\) konjugierten Linearfaktoren sind alle von einander verschieden, und es besteht für ein variables \(x\) die Gleichung
\[\EqKey{or-eq-347-13}F(x) = (x-\gamma_1) \ldots (x-\gamma_n) \quad (p). \tag{13.}\]
Endlich folgt aus dieser Zerlegung, daß jede andere Reihe
\[\delta = \xi^{(0)}+\xi^{(1)} \varrho+\xi^{(2)} \varrho^{2}+\cdots \tag{14.}\]
eines anderen Bereiches \(K(\xi, \varrho)\), welche ebenfalls eine Wurzel der irreduktiblen Gleichung \Go{or-eq-344-7}{(7.)} für den Bereich von \(p\) ist, notwendig einer von diesen \(n\) konjugierten Reihen für den Bereich von \(p\) gleich ist. Substituiert man nämlich jene Reihe für \(x\) in \Go{or-eq-347-13}{(13.)}, so folgt aus der Gleichung:
\[0 = F(\delta) = (\delta-\gamma_1) (\delta-\gamma_2) \ldots (\delta-\gamma_n) \quad (p),\]
daß einer der Faktoren \(\delta-\gamma_i\) für den Bereich von \(p\) Null sein, oder durch jede noch so hohe Potenz von \(p\) algebraisch teilbar sein muß; es ist also wirklich eine der \(n\) Gleichungen
\[\delta = \gamma_i \quad (p)\]
erfüllt, wie zu beweisen war. So ergibt sich der Satz:

Jede für den Bereich von \(p\) irreduktible Gleichung besitzt für diesen Bereich genau \(n\) und nur \(n\) Wurzeln, welche einen einzigen \NFolio{HN04b}{28}Zyklus von \(n\) konjugierten Potenzreihen bilden, die nach ganzen oder gebrochenen Potenzen von \(p\) fortschreiten.

Es werde nun der allgemeinste Fall betrachtet, der in der Theorie der ganzzahligen Gleichungen auftreten kann. Es sei
\[\EqKey{or-eq-349-15}F(x) = x^{n}+A_1 x^{n-1}+\cdots+A_n = 0 \tag{15.}\]
eine beliebige irreduktible algebraische Gleichung mit gewöhnlichen ganzzahligen Koeffizienten. Wir stellen uns die Aufgabe, dieselbe für den Bereich einer beliebigen Primzahl \(p\) zu untersuchen. Für den Bereich von \(p\) kann die absolut irreduktible Funktion \(F(x)\) in mehrere irreduktible Faktoren zerfallen. Wir wollen der Einfachheit wegen annehmen, sie zerfalle in drei solche Faktoren. Es sei
\[F(x) = f(x) g(x) h(x) \quad (p) \tag{16.}\]
jene Zerlegung und es seien
\[\lambda, \mu, \nu \quad (\lambda+\mu+\nu=n) \tag{16\(^{\text{a}}\).}\]
die Grade jener drei Faktoren.

Dann besitzt zunächst die Gleichung
\[f(x) = 0 \quad (p)\]
innerhalb eines geeignet gewählten Körpers \(K(\varepsilon_1, \pi_1)\) eine Wurzel
\[\gamma_1 = \varepsilon_1^{(0)}+\varepsilon_1^{(1)} \pi_1+\varepsilon_1^{(2)} \pi_1^{2}+\cdots \quad (p).\]
Sind dann \(K(\varepsilon_2, \pi_2)\), \(\ldots\) \(K(\varepsilon_{\lambda}, \pi_{\lambda})\) die \(\lambda\) zu \(K(\varepsilon_1, \pi_1)\) konjugierten Körper, und
\[\gamma_1, \gamma_2, \cdots \gamma_{\lambda} \tag{17.}\]
die \(\lambda\) zu \(\gamma_1\) konjugierten Potenzreihen, so sind auch diese sämtlich Wurzeln der obigen Gleichung \Go{or-eq-349-15}{(15.)}, und es besteht die Identität
\[f(x) = (x-\gamma_1) (x-\gamma_2) \ldots (x-\gamma_{\lambda}) \quad (p).\]
Es mögen in derselben Weise
\[\delta_1, \ldots \delta_{\mu}; \zeta_1, \ldots \zeta_{\nu} \tag{17\(^{\text{a}}\).}\]
die Wurzeln der beiden anderen irreduktiblen Gleichungen \(g(x) = 0\) und \(h(x) = 0\) für den Bereich von \(p\) sein. Dann ergibt sich für die gegebene Funktion \(F(x)\) die folgende Zerlegung in Linarfaktoren\Sic{80}:
\NFolio{HN04b}{29}\[F(x) = (x-\gamma_1) \ldots (x-\gamma_{\lambda}) \cdot (x-\delta_1) \ldots (x-\delta_{\mu}) \cdot (x-\zeta_1) \ldots (x-\zeta_{\nu}) \quad (p).\]
Es besteht also der Fundamentalsatz:

Jede ganzzahlige Gleichung \(F(x) = 0\) besitzt für den Bereich einer beliebigen Primzahl \(p\) genau so viele Wurzeln, als ihr Grad angibt, und diese ordnen sich in so viele Zyklen konjugierter Reihen an, als die Zahl der für den Bereich von \(p\) irreduktiblen Faktoren beträgt.

\Head{\SecKey{4-s7}§ 7.}
Jede Gleichung \(n\)-ten Grades besitzt für den Bereich einer beliebigen Primzahl \(p\) genau so viele Wurzeln, als ihr Grad angibt, und jede von ihnen ist durch eine Potenzreihe von der Form
\[\varepsilon^{(r)} \pi^{r}+\varepsilon^{(r+1)} \pi^{r+1}+\cdots \quad (p)\]
mit jeder vorgegebenen Genauigkeit dargestellt. Hier ist \(\pi\) eine ganze algebraische Zahl des Bereiches \(K(p, \alpha)\), welche genau durch \(p^{\frac{1}{e}}\) algebraisch teilbar ist, und die Koeffizienten \(\varepsilon^{(i)}\) sind modulo \(p\) reduzierte ganze Funktionen einer Zahl \(\varepsilon\), welche einer modulo \(\pi\) irreduktiblen Kongruenz \(f\)-ten Grades
\[\EqKey{or-eq-353-1}g(x) = x^{f}+g_1 x^{f-1}+\cdots+g_f \equiv 0 \quad (\text{mod } \pi) \tag{1.}\]
genügt.

Ohne dieses Resultat in irgend einem wesentlichen Punkte zu ändern, kann man nun die beiden algebraischen Zahlen \(\varepsilon\) und \(\pi\) durch andere geeignet gewählte ersetzen, und zwar kann man für \(\varepsilon\) irgend eine Zahl
\[\EqKey{or-eq-354-2}\overline{\varepsilon} = \varepsilon+a_1 \pi+a_2 \pi^{2}+\cdots \tag{2.}\]
wählen, welche nur zu \(\varepsilon\) modulo \(\pi\) kongruent ist, und für \(\pi\) irgend eine Zahl
\[\EqKey{or-eq-354-3}\overline{\pi} = b_1 \pi+b_2 \pi^{2}+\cdots, \tag{3.}\]
für welche nur \(b_1 \gtrless 0\) ist, welche also ebenfalls genau durch \(p^{\frac{1}{e}}\) algebraisch teilbar ist.\Fn{Vergl. \emph{K. Hensel}, Über die Entwicklung der algebraischen Zahlen in Potenzreihen. Math. Annalen, Bd. 50, S. 301--336 a. S. 302--306.} Aus der großen Menge der so sich ergebenden äquivalenten \NFolio{HN04b}{30}Grundzahlen \(\overline{\varepsilon}\) und \(\overline{\pi}\) will ich nun die einfachsten und brauchbarsten auswählen.

Zunächst kann und will ich die Koeffizienten \(a_1\), \(a_2\), \(\ldots\) in \Go{or-eq-354-2}{(2.)} so bestimmen, daß \(\overline{\varepsilon}\) nicht bloß die Kongruenz \Go{or-eq-353-1}{(1.)} für den Modul \(\pi\) befriedigt, sondern daß \(\overline{\varepsilon}\) eine Wurzel der \Sp{Gleichung}
\[\EqKey{or-eq-355-4}g(x) = 0 \quad (p) \tag{4.}\]
für den Bereich von \(p\) ist. Dies ist nach dem auf S. 24 bewiesenen Satze stets möglich. Da nämlich \(\varepsilon\) nach \Go{or-eq-353-1}{(1.)} ein Näherungswert für eine Wurzel jener Gleichung \Go{or-eq-355-4}{(4.)} ist, deren Ordnungszahl gleich oder größer als Eins ist, und da \(g'(\varepsilon)\) wegen der Irreduktibilität von \(g(x)\) durch \(\pi\) nicht teilbar ist, so ist der Quotient
\[\frac{g(\varepsilon)}{g'(\varepsilon)^{2}}\]
von positiver Ordnung, und nach jenem Satze kann \(\overline{\varepsilon}\) in der obigen Form stets so bestimmt werden, daß \(\overline{\varepsilon}\) eine Wurzel der Gleichung \Go{or-eq-355-4}{(4.)} ist. Wir wollen annehmen, daß bereits \(\varepsilon\) selbst eine Wurzel jener Gleichung ist.

Um nun auch die Entwicklungszahl \(\pi\) durch eine einfachere zu ersetzen, stelle ich die folgende Überlegung an: Ersetzt man in der Gleichung
\[\pi^{e} = p \varepsilon = p (\varepsilon_0+\varepsilon_1 \pi+\cdots) \quad (p)\]
die Potenzen \(\pi^{e}\), \(\pi^{2e}\), \(\ldots\) auf der rechten Seite wieder bezw. durch \(p \varepsilon\), \(p^{2} \varepsilon^{2}\), \(\ldots\) und faßt dann die mit \(1\), \(\pi\), \(\ldots\) \(\pi^{e-1}\) multiplizierten Glieder zusammen, so erkennt man, daß \(\pi\) die Wurzel einer Gleichung \(e\)-ten Grades
\[\EqKey{or-eq-356-5}\psi(\pi) = \pi^{e}+B_{e-1} \pi^{e-1}+B_{e-2} \pi^{e-2}+\cdots+B_0 = 0 \quad (p) \tag{5.}\]
ist, deren Koeffizienten sämtlich die Form haben
\[B_i = b_i^{(1)} p+b_i^{(2)} p^{2}+\cdots \quad (i=0,1,\ldots e-1)\]
also wohldefinierte ganze Zahlen des Bereiches \(K(p, \varepsilon)\) sind, von denen der letzte Koeffizient \(B_0\) auch durch keine höhere als die erste Potenz von \(p\) teilbar ist. Ich will nun \(\pi\) durch eine äquivalente Zahl \(\overline{\pi}\) von der Form \Go{or-eq-354-3}{(3.)} ersetzen, welche einer Gleichung
\[\psi_r(x) = x^{e}+B_{e-1}^{(r)} x^{e-1}+B_{e-2}^{(r)} x^{e-2}+\cdots+B_0^{(r)} = 0 \tag{5\(^{\text{a}}\).}\] \NFolio{HN04b}{31}genügt, deren linke Seite ein Näherungswert einer genügend hohen Ordnung von \Go{or-eq-356-5}{(5.)} ist; ihre Koeffizienten sind also ganze rationale Zahlen von der Form
\[B_i^{(r)} = b_1^{(i)} p+\cdots+b_r^{(i)}\Sic{81} p^{r},\]
welche bei der \(r\)-ten Potenz von \(p\) abbrechen. Zu diesem Zwecke bilde ich die Ableitung von \Go{or-eq-356-5}{(5.)} nach \(\pi\)
\[\psi'(\pi) = e \pi^{e-1}+(e-1) B_{e-1} \pi^{e-2}+\cdots+i \mathrm{B}_i\Sic{82} \pi^{i-1}+\cdots+B_1 \tag{5\(^{\text{b}}\).}\]
und bestimme ihre Ordnungszahl modulo \(\pi\). Ist nun in der Reihe der Koeffizienten
\[B_1, 2 B_2, \ldots i B_i, \ldots (e-1) B_{e-1}, e \tag{5\(^{\text{c}}\).}\]
von \(\psi'(\pi)\) \(i B_i\) der erste, welcher die kleinste Potenz von \(p\) enthält, so erkennt man ohne weiteres, daß die Ordnungszahl \(\varrho\) von \(\psi'(\pi)\) mit der Ordnungszahl des Gliedes
\[i B_i \pi^{i-1}\]
übereinstimmt, da alle \(e\) Glieder von \(\psi'(\pi)\) offenbar verschiedene Ordnungszahl besitzen. Ich setze nun \(r = 2 \varrho\); dann ist \(\psi_r(\pi)\) in \Go{or-eq-356-5}{(5\(^{\text{a}}\).)} mindestens durch \(\pi^{2\varrho+1}\) teilbar, weil sich \(\psi_r(\pi)\) von \(\psi(\pi) = 0\) um lauter Glieder von höherer als der \(2 \varrho\)-ten Ordnung unterscheidet. Andererseits ist auch
\[\psi_r'(\pi) \equiv \psi'(\pi) \quad \ModB{\mon{\pi^{2\varrho+1}}},\]
also auch genau durch \(\pi^{\varrho}\) teilbar. Daher ist der Quotient
\[\frac{\psi_r(\pi)}{(\psi_r'(\pi))^{2}}\]
mindestens durch \(\pi\) teilbar, also jedenfalls von positiver Ordnung. Also kann man in der Tat eine Zahl \(\overline{\pi}\) finden, welche der Gleichung
\[\psi_r(x) = 0 \quad (p)\]
genügt, und welche nach der auf S. 25 oben gemachten Bemerkung der Zahl \(\pi\) modulo \(\pi^{r-\varrho} = \pi^{\varrho}\) kongruent ist.

Ist die Ordnungszahl \(e\) von \(\pi\Sic{83}\) durch \(p\) nicht teilbar, so ist nach \Go{or-eq-356-5}{(5\(^{\text{b}}\).)} und \Go{or-eq-356-5}{(5\(^{\text{c}}\).)}
\[\psi'(\pi) \sim e \pi^{e-1},\]
besitzt also die Ordnungszahl \(e-1\), und man kann dann, wie man leicht erkennt (vgl. a. a. O. \Go{or-4-s2}{§ 2}), \(\psi(\pi)\) durch
\NFolio{HN04b}{32}\[\psi_0(\pi) = \pi^{e}-B_0\Sic{84} = \pi^{e}-p \varepsilon_0 = 0\]
ersetzen, wo \(\varepsilon_0\) eine reduzierte Einheit ist.

Es ergibt sich also das Schlußresultat:

Jede Gleichung \(n\)-ten Grades besitzt für den Bereich einer jeden Primzahl genau so viele von einander verschiedene Wurzeln, als ihr Grad angibt. Jede derselben ist eine Potenzreihe in einem Bereiche \(K(\varepsilon, \pi)\), in welchem \(\varepsilon\) eine der Wurzeln der irreduktiblen \emph{Gleichung} \(f\)-ten Grades
\[g(\varepsilon) = \varepsilon^{f}+g_{f-1} \varepsilon^{f-1}+\cdots+g_0 = 0 \quad (p)\]
ist, und \(\pi\) einer irreduktiblen \emph{Gleichung} \(e\)-ten Grades
\[\psi(\pi) = \pi^{e}+p c_{e-1} \pi^{e-1}+\cdots+p c_0 = 0 \quad (p)\]
genügt, wo die \(c_i\) bestimmte ganze Zahlen von \(K(\varepsilon)\) sind und \(c_0\) durch \(p\) nicht teilbar ist.

Das hier gegebene Resultat ist eine Erweiterung des \Sp{Gauß}schen Fundamentalsatzes der Algebra, daß jede algebraische Gleichung genau so viele reelle und komplexe Wurzeln besitzt, als ihr Grad angibt, und daß diese sich als reelle bezw. komplexe Dezimalbrüche darstellen lassen.

Mit den hier gegebenen Mitteln läßt sich dieser \Sp{Gauß}sche Satz ebenfalls beweisen, und man kann auf ihn dann eine neue Theorie der Einheiten gründen, welche mit der der idealen Zahlen wörtlich übereinstimmt. Hierauf soll in einer späteren Arbeit genauer eingegangen werden.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{B0}{Theorie der algebraischen Zahlen. Erster Band, 1908}
\renewcommand{\ModDot}{}
\UnitStart{B0}{PREFACE}{Vorrede}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~III--VII}
\PaperTitle{\NFolio{HN08}{III}Vorrede.}
In dem Werke, dessen ersten Band ich nach achtzehnjähriger Beschäftigung mit diesem Gegenstande der Öffentlichkeit übergebe, behandle ich die Theorie der rationalen und der algebraischen Zahlen nach den Gesichtspunkten, welche die moderne Funktionentheorie mit so gewaltigem Erfolge zur Untersuchung der rationalen und algebraischen Funktionen in ihrem weitesten Umfange benutzt hat.

In der elementaren Arithmetik, wie sie in den „disquisitiones arithmeticae“ von \Sp{Gauß} erst im Anfang des vorigen Jahrhunderts systematisiert und zum Range einer Wissenschaft erhoben worden ist, tritt als Hauptpunkt die Tatsache der Existenz der rationalen Primzahlen und der Satz in den Vordergrund, daß jede rationale Zahl auf eine einzige Weise als Produkt von Primzahlen dargestellt werden kann. Die bahnbrechenden Untersuchungen von \Sp{Kummer} über die algebraischen Zahlen und die auf ihnen sich aufbauenden Betrachtungen von \Sp{Dedekind} und \Sp{Kronecker} gehen genau auf dem von \Sp{Gauß} gewiesenen Wege weiter, und so trat jenen Forschern gleich im Anfang die Schwierigkeit entgegen, daß in diesem höheren Gebiete der Satz von der eindeutigen Zerlegbarkeit der Zahlen in Primzahlen nicht mehr besteht. Hierdurch wurden sie sofort vor die sehr schwere und zunächst fast unlösbar scheinende Aufgabe gestellt, das soeben erst erschlossene Gebiet der algebraischen Zahlen systematisch so zu erweitern, daß in dem neuen größeren Bereiche dieser Fundamentalsatz wieder seine volle Gültigkeit gewinnt. Die Art, wie dieses naturgemäß ganz am Anfang der Untersuchung auftretende schwere Problem von jedem dieser drei Forscher durch eine ihm allein eigentümliche Betrachtung bezwungen wurde, kann wohl als eine ihrer größten wissenschaftlichen Leistungen angesehen werden, und das auf diesem schwer gewonnenen Untergrunde sich erhebende Gebäude der höheren Arithmetik gehört zu den schönsten Ergebnissen, welche die Mathematik der zweiten Hälfte des vorigen Jahrhunderts verdankt.

\NFolio{HN08}{IV}In der funktionentheoretischen Behandlung der rationalen Funktionen tritt nun der Umstand, daß jede ganze Funktion auf eine einzige Weise in Linearfaktoren zerlegt werden kann, d. h. der Beweis des \Sp{Gauß}schen Fundamentaltheoremes der Algebra, zunächst völlig zurück und ebenso auch der Wunsch, diese Tatsache etwa als Grundlage für die genauere Erkenntnis der Eigenschaften der rationalen und algebraischen Funktionen zu verwenden; dies würde auch schon aus dem Grunde Schwierigkeiten haben, als die Linearfaktoren \(z-\alpha\) ja keine eigentlichen Primfaktoren sind, weil sie ebenso wie die Quotienten \(\frac{z-\alpha}{z-\beta}\) eine Nullstelle \((z=\alpha)\) und einen Pol \((z=\infty)\) haben. Dagegen tritt hier die Tatsache in den Vordergrund, daß alle rationalen und algebraischen Funktionen in der Umgebung einer beliebigen Stelle ihres Bereiches, d. h. in der Umgebung eines Punktes der zugehörigen \Sp{Riemann}schen Fläche in Potenzreihen entwickelt werden können, welche nach ganzen oder gebrochenen Potenzen des zugehörigen Linearfaktors fortschreiten, so zwar, daß jeder solchen Stelle ein Zyklus von konjugierten algebraischen Potenzreihen entspricht. Jede zwischen solchen Funktionen bestehende rationale Gleichung bleibt dann für den Bereich einer beliebigen Stelle richtig, wenn man diese Funktionen durch die zugehörigen Funktionenelemente ersetzt. Allein auf dieser Grundlage baut sich dann höchst einfach die Erkenntnis auf, daß die rationalen und die algebraischen Funktionen eindeutige bzw. endlich vieldeutige analytische Funktionen sind, welche nur Pole besitzen. Alle weiteren Ergebnisse, insbesondere der Satz über die eindeutige Zerlegung dieser Funktionen in Primfaktoren und die transzendente Darstellung dieser einfachsten Elemente sind dann verhältnismäßig einfache Folgerungen aus jenem ersten fundamentalen Resultate.

Seit meiner ersten Beschäftigung mit den Fragen der höheren Zahlentheorie glaubte ich, daß die Methoden der Funktionentheorie auch auf dieses Gebiet anwendbar sein müßten, und daß sich auf dieser Grundlage eine in mancher Hinsicht einfachere Theorie der algebraischen Zahlen aufbauen lassen könnte. Die in dieser Richtung geführten Untersuchungen habe ich in dem vorliegenden Werke von den ersten Grundlagen ausgehend so darzustellen versucht, daß sie einen bequemen Eingang in dieses Gebiet gewähren. Die wichtigsten Ergebnisse dieser neuen Zahlenlehre lassen sich kurz folgendermaßen zusammenfassen:

Bei der Untersuchung der rationalen Zahlen in bezug auf ihre Teilbarkeit im weitesten Sinne kann man jeder Primzahl \(p\) eine Stelle zuordnen; eine weitere Stelle entspricht dann der Betrachtung dieser Zahlen nach ihrer Größe. Die rationalen Zahlen haben nun die Eigenschaft, \NFolio{HN08}{V}daß sie für eine jede von diesen Stellen in konvergente Potenzreihen mit rationalen Zahlkoeffizienten entwickelt werden können, welche nach ganzen Potenzen einer zugehörigen rationalen Entwicklungszahl fortschreiten, und welche über die Beziehungen der dargestellten Zahlen zu der betreffenden Primzahl bzw. über alle ihre Größeneigenschaften mit jeder vorgegebenen Genauigkeit Aufschluß geben. Jede rationale Gleichung zwischen rationalen Zahlen bleibt für den Bereich einer beliebigen Stelle richtig, wenn man diese Zahlen durch die zugehörigen Potenzreihen ersetzt.

Die Erweiterung dieser Resultate auf das Gebiet der algebraischen Zahlen ergibt dann die folgenden Resultate: Es sei \(\gamma\) eine beliebige algebraische Zahl \(n^{\text{ter}}\) Ordnung; wir stellen uns die Aufgabe, die Zahlen des Körpers \(K(\gamma)\), d. h. alle rationalen Funktionen von \(\gamma\) mit ganzzahligen Koeffizienten sowohl in bezug auf ihre Teilbarkeitseigenschaften als auch in bezug auf ihre Größe zu untersuchen. Hier ist jeder reellen Primzahl \(p\) eine bestimmte Anzahl von Stellen zugeordnet, genau so, wie in der Theorie der algebraischen Funktionen jedem endlichen Werte \(z=\alpha\) der unabhängigen Variablen eine Anzahl von Punkten der zugehörigen \Sp{Riemann}schen Fläche entspricht. Alle algebraischen Zahlen des Körpers \(K(\gamma)\) haben dann die Eigenschaft, daß sie für den Bereich einer solchen Stelle in konvergente Reihen entwickelt werden können, welche nach ganzen Potenzen einer geeigneten rationalen oder algebraischen Entwicklungszahl fortschreiten und rationale oder algebraische Koeffizienten besitzen. Zu einer und derselben Stelle gehören im allgemeinen mehrere solche Potenzreihen, nämlich der Zyklus aller derjenigen algebraischen Entwicklungen, welche zu einer unter ihnen konjugiert sind. Für den Bereich irgend einer reellen Primzahl \(p\) besitzt jede algebraische Zahl unseres Körpers stets \(n\) solche voneinander verschiedene Entwicklungen, und diese zerfallen von selbst in so viele Zyklen von konjugierten algebraischen Potenzreihen, als es zu \(p\) zugeordnete Stellen gibt. Genau dieselben Betrachtungen gelten auch für die Untersuchung der algebraischen Zahlen nach ihrer Größe; hier existieren so viele verschiedene Stellen, als die Anzahl der unzerlegbaren reellen Faktoren ersten und zweiten Grades beträgt, in welche die linke Seite der Grundgleichung zerfällt, d. h. so viele Stellen als die Anzahl der reellen und der Paare von imaginären Wurzeln jener Gleichung beträgt.

Auch hier besteht der allgemeine Satz, daß die rationalen und die algebraischen Zahlen für den Bereich einer jeden reellen Primzahl und auch ihrer Größe nach eindeutig, bzw. endlich vieldeutig sind, und daß ihre Entwicklungen nur für eine endliche Anzahl von Stellen mit negativen \NFolio{HN08}{VI}Potenzen der Entwicklungszahl in endlicher Anzahl beginnen; hieraus folgt dann der Satz, daß jede algebraische Zahl auf eine einzige Weise als ein Produkt von Primteilern dargestellt werden kann.

Jede rationale Gleichung mit rationalen Koeffizienten zwischen beliebig vielen algebraischen Zahlen des Körpers bleibt nun für den Bereich aller Stellen richtig, wenn man die Zahlen durch die ihnen entsprechenden Reihen ersetzt. Jede solche Gleichung repräsentiert einen algebraischen Satz, wenn man die in ihnen auftretenden Zahlen ihrer Größe nach betrachtet, sie ergibt ein arithmetisches Theorem, wenn man diese Zahlen für eine zu einer reellen Primzahl gehörige Stelle untersucht. Bei dieser Auffassung ergibt sich ein vollständiger Parallelismus zwischen den Sätzen über die Größe und denjenigen über die Teilbarkeit der algebraischen Zahlen.

Es sei mir endlich noch gestattet, kurz zu erwähnen, in welchen Punkten die hier entwickelte Theorie der algebraischen Zahlen eine Vereinfachung gegenüber den oben erwähnten ausgezeichneten Darstellungen dieser Disziplin zu ergeben scheint. Fast alle arithmetischen Sätze über die algebraischen Zahlen erhält man hier deshalb ganz besonders einfach, weil man jede von den \(n\) zu einer Primzahl \(p\) gehörigen Entwicklungen einer algebraischen Zahl isolieren und sie ebenso für sich allein betrachten kann, wie ein einzelnes Element einer algebraischen Funktion in der Umgebung eines Punktes ihrer \Sp{Riemann}schen Fläche; hier braucht man also nicht die zugehörige Gleichung, d. h. die Gesamtheit der \(n\) konjugierten Entwicklungen zu betrachten, und ebenso fällt die Bildung und die arithmetische Untersuchung von Resultanten und Diskriminanten fort, wodurch in den andern Theorieen der Überblick mitunter erschwert wird. Ebenso vereinfachen sich die Beweise fast aller hier in Betracht kommenden Sätze und Beziehungen dadurch außerordentlich, daß man ihre Richtigkeit zuerst für den Bereich jeder einzelnen Stelle fast unmittelbar in Evidenz setzen, und dann zeigen kann, daß und wie sie für die Gesamtheit aller Stellen gelten. Endlich erwuchs der allgemeinen Theorie der algebraischen Zahlen dadurch eine beträchtliche in manchen Fällen bisher noch nicht völlig überwundene Schwierigkeit, daß für den gerade betrachteten Körper \(K(\gamma)\) gewisse reelle Primzahlen eine Ausnahmestellung einnahmen, so daß die Ergründung ihrer Eigenschaften besondere, nicht immer einfache Untersuchungen nötig machte; es erscheint mir als ein wesentlicher Vorzug der neuen Theorie, daß hier solche Ausnahmen überhaupt nicht auftreten.

\NFolio{HN08}{VII}In dem vorliegenden ersten Bande wird die allgemeine Theorie der Teilbarkeit der algebraischen Zahlen vollständig entwickelt. An sie schließt sich im Anfange des zweiten Bandes die Untersuchung dieser Zahlen in bezug auf ihre Größe an; die so gewonnenen Resultate sollen dann auf die genaue Untersuchung der besonderen algebraischen Zahlkörper angewendet werden. Die Vorarbeiten für diesen Band sind bereits so weit gediehen, daß seine erste Hälfte bald erscheinen kann.

Bei der Vorbereitung für die Veröffentlichung der ersten Hälfte des vorliegenden Bandes wurde ich durch Herrn \Sp{Jordan}, jetzt Lehrer an der Kotsi-Hochschule in Tsinanfu, in dankenswerter Weise unterstützt, ebenso bei Durchsicht der Druckbogen durch meine verehrten Kollegen Professor \Sp{Fuëter} in Basel und Professor E. \Sp{Neumann}; ihr wertvoller Rat ist mir an manchen Stellen von großem Nutzen gewesen. Ganz besonderen Dank schulde ich Herrn Geheimrat E. \Sp{Netto}, welcher die Druckbogen des ganzen Werkes mit der größten Sorgfalt durchgesehen und mir in schriftlichem und mündlichem Verkehre reiche Anregung für die einfache und klare Darstellung der Theorie gegeben hat. Endlich gilt mein Dank der Verlagsbuchhandlung von B. G. \Sp{Teubner}, die mir meine Arbeit durch verständnisvolles und entgegenkommendes Eingehen auf meine Wünsche wesentlich erleichterte.

\Sp{Marburg}, den 12. Juli 1908.

\Right{\textbf{K. Hensel.}}
\selectlanguage{german}\frenchspacing
\UnitStart{B1}{CHAPTER 1}{Die positiven ganzen Zahlen}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~1--16}
\PaperTitle{\NFolio{HN08}{1}Erstes Kapitel.\NL Die positiven ganzen Zahlen und die elementaren Rechenoperationen.}
\Head{\SecKey{B1-s1}\HeadMark{B1-h375}{§ 1. Einleitung. Die Methoden der Zahlentheorie und der Funktionentheorie}§ 1. Einleitung. Die Methoden der Zahlentheorie und der Funktionentheorie.}
Zwischen den beiden größten und wichtigsten Disziplinen der modernen Mathematik, der Funktionentheorie und der Zahlentheorie, besteht bezüglich der Resultate eine sehr merkwürdige und weitgehende Analogie, aber in ihren Methoden eine große Verschiedenheit; und man kann von vornherein sagen, daß eine Vergleichung jener beiden Disziplinen bezüglich der Brauchbarkeit und Wirksamkeit ihrer Methoden sehr wesentlich zu gunsten der Analysis ausfällt.

Die Analysis liefert uns die Mittel, die zu untersuchende Funktion einer komplexen Variabeln in der Umgebung einer jeden Stelle \(z=a\) oder \(z=\infty\) zu studieren; denn wir sind imstande, das zugehörige Funktionenelement in der Form einer Potenzreihe darzustellen, die in einem Kreis oder Kreisring um den betrachteten Punkt konvergent ist. Wir erhalten so für jede endliche Stelle \(z=a\) die Darstellung
\[f(z)=\sum_{\nu} b_{\nu}(z-a)^{\nu},\]
für die unendlich ferne Stelle \(z=\infty\)
\[f(z)=\sum_{\nu} c_{\nu}\left(\frac{1}{z}\right)^{\nu}.\]

Durch analytische Fortsetzung können wir zwar aus einem Funktionselemente alle anderen herleiten und damit die Eigenschaften der Funktion in der ganzen komplexen Zahlenebene studieren, auch wenn wir nur ein einziges ihrer Elemente kennen. Wenn das jedoch der einzige Weg zur Darstellung der einzelnen Funktionselemente wäre, so würde unsere Funktionentheorie wenig brauchbar sein, obwohl der hohe theoretische Wert dieser Methode nicht zu bestreiten ist. Daher ist es von größter Wichtigkeit, daß wir auch imstande sind, die \NFolio{HN08}{2}einzelnen Funktionselemente unabhängig voneinander zu finden, und zwar ist das immer der Fall, wenn die Funktion durch eine algebraische oder durch eine Differentialgleichung, oder auch durch eine Funktionalgleichung gegeben ist. Auf diesem Wege kommen wir zu voller Einsicht in die Eigenschaften der analytischen Funktionen und gewinnen gleichzeitig vollständige und höchst einfache Kriterien, um die großen Klassen jener Funktionen zu charakterisieren.

Bekanntlich scheiden sich die analytischen Funktionen zunächst in drei große Klassen:

1) Die rationalen Funktionen, welche in der ganzen Ebene eindeutig sind und keine anderen Singularitäten als Pole besitzen.

2) Die algebraischen Funktionen. \(u\) ist eine algebraische Funktion von \(z\), wenn \(u\) einer algebraischen Gleichung:
\[u^{n}+g_{1}(z)u^{n-1}+\cdots+g_{n}(z)=0\]
genügt, deren Koeffizienten \(g_{i}(z)\) rationale Funktionen von \(z\) sind. \(u\) ist dann und nur dann eine algebraische Funktion von \(z\), wenn sie endlich vieldeutig ist, und ebenfalls nur polare Unstetigkeiten besitzt.

3) Die transzendenten Funktionen. Eine Funktion \(u\) ist dann und nur dann transzendent, wenn sie weder rational, noch algebraisch ist, wenn sie also mindestens eine „wesentlich singuläre Stelle“ besitzt, oder aber unendlich vieldeutig ist. Diese große und wichtige Klasse hat nach dem analytischen Charakter der in ihr enthaltenen Funktionen eine weitgehende Unterteilung erfahren; gerade für die genauere Erkenntnis der transzendenten Funktionen hat die moderne Funktionentheorie das Größte geleistet.

Ganz anders ist dies bei den Zahlen. Auch hier haben wir allerdings eine ganz entsprechende Einteilung, indem wir wiederum drei Klassen unterscheiden:

1) Die rationalen Zahlen. Es sind dies die gewöhnlichen ganzen Zahlen und die Brüche, d. h. die Zahlen, welche sich als Quotienten zweier ganzen Zahlen darstellen lassen.

2) Die algebraischen Zahlen. Eine Größe \(x\) ist eine algebraische Zahl, wenn sie Wurzel einer algebraischen Gleichung:
\[x^{n}+g_{1}x^{n-1}+\cdots+g_{n}=0\]
ist, deren Koeffizienten ganze oder gebrochene rationale Zahlen sind.

3) Die transzendenten Zahlen. In diese Klasse gehören alle Zahlen, die weder rational noch algebraisch sind.

Die Untersuchungsmethoden für die Zahlen sind nun viel weniger entwickelt als diejenigen für die Funktionen. Es ist allerdings leicht zu bestimmen, ob eine durch einen Dezimalbruch gegebene Zahl \NFolio{HN08}{3}rational ist oder nicht; denn ein unendlicher Dezimalbruch ist dann und nur dann gleich einer rationalen Zahl, wenn er periodisch ist. Dagegen erfordert die Entscheidung, ob eine Zahl algebraisch oder transzendent ist, schwierige Untersuchungen und die Anwendung individueller Methoden für jedes einzelne Problem, während derselbe Nachweis für Funktionen im allgemeinen leicht ist. Daher hat man bis jetzt eigentlich nur für die beiden speziellen Zahlen \(e\) und \(\pi\) den Nachweis ihrer Transzendenz geführt. Allgemeine brauchbare Kriterien, um eine Zahl als transzendent zu charakterisieren, gibt es nicht, und wir sind weit entfernt von einer ähnlich genauen Kenntnis dieser Zahlen, wie wir sie bei den transzendenten Funktionen lange besitzen.

Der Grund, warum die allgemeine Untersuchung der Zahlgrößen so außerordentlich viel schwieriger ist als die der Funktionen, scheint mir nun ausschließlich der zu sein, daß wir für die Zahlen im wesentlichen nur eine einzige Darstellung kennen, während wir für jede Funktion unendlich viele Funktionenelemente finden können. Für die Zahlen haben wir nämlich allein die Darstellung ihrer Größe nach, z. B. in Form eines Dezimalbruches mit reellen oder komplexen Koeffizienten. Für eine reelle positive oder negative Zahl besteht nämlich stets die eindeutig bestimmte Entwicklung:
\[C=\pm\sum_{\nu} c_{\nu}\left(\frac{1}{10}\right)^{\nu},\]
wo die \(c_{\nu}\) Ziffern aus der Reihe \(0\), \(1\), \(\ldots\) \(9\) sind. Im Fall einer komplexen Zahl \(C=A+Bi\) erhalten wir die analoge Darstellung:
\[C=\pm\sum_{\nu} a_{\nu}\left(\frac{1}{10}\right)^{\nu}\pm i\sum_{\nu} b_{\nu}\left(\frac{1}{10}\right)^{\nu}=\pm\sum_{\nu}(a_{\nu}\pm ib_{\nu})\left(\frac{1}{10}\right)^{\nu},\]
wo die Ziffern \(a_{\nu}\) und \(b_{\nu}\) wieder Zahlen der Reihe \(0\), \(1\), \(\ldots\) \(9\) bedeuten.

Wir haben also für die Zahlen nur die Entwicklung nach fallenden Potenzen von \(10\) oder, was genau dasselbe ist, von irgend einer anderen Grundzahl; der Form nach entspricht dies der Entwicklung einer analytischen Funktion \(f(z)\) nach fallenden Potenzen von \(z\), d. h. in der Umgebung der unendlich fernen Stelle. Die Theorie der Funktionen würde genau dieselben Schwierigkeiten bieten wie die der Zahlen, wenn wir für sie etwa auch nur eine Entwicklung kennen würden, wenn sie z. B. nur in der Umgebung des Nullpunktes oder des unendlich fernen Punktes, also durch eine einzige Potenzreihe \(\sum c_{i}z^{i}\) gegeben wären und wenn wir daraus alle ihre Nullstellen, Pole usw. finden sollten. Wenn man nun für die Darstellung der Zahlen dieselbe Mannigfaltigkeit erreichen kann, wie sie die Lehre von den Funktionen auszeichnet, so wird man auf dem Wege sein, die \NFolio{HN08}{4}Zahlentheorie zu derselben methodischen Vollkommenheit und leichten Anwendbarkeit zu führen, welche die Funktionentheorie seit den grundlegenden Untersuchungen von \Sp{Cauchy}, \Sp{Riemann} und \Sp{Weierstraß} besitzt. Diese neue Darstellung möchte ich hier von ihren ersten Anfängen an geben. Dabei brauche ich fast nichts an arithmetischen Kenntnissen vorauszusetzen, denn die wenigen Hilfsmittel aus der elementaren Theorie der Zahlen werden wir hier in naturgemäßer Weise selbst herleiten.

\Head{\SecKey{B1-s2}\HeadMark{B1-h390}{§ 2. Die ganzen Zahlen. Primzahlen. Darstellung der ganzen Zahlen für den Bereich einer Primzahl}§ 2. Die ganzen Zahlen. Primzahlen. Darstellung der ganzen Zahlen für den Bereich einer Primzahl.}
Die einzigen Zahlen, welche uns von Natur gegeben sind, sind die ganzen positiven Zahlen. Von diesen gehen wir aus und knüpfen die Erweiterung des Zahlengebietes an sie an. In der elementaren Arithmetik wird gezeigt, daß und wie man die ganzen Zahlen durch die Operationen der Addition und Multiplikation miteinander verbinden kann und daß man durch Anwendung dieser Operationen nicht aus dem Bereich der ganzen Zahlen herausgeführt wird. Für die elementare Zahlentheorie ist die Multiplikation besonders wichtig, da die multiplikativen Eigenschaften der Zahlen sich leicht ermitteln lassen, während die meisten Fragen der additiven Zahlentheorie sehr schwierig sind.

Die erste sich uns darbietende Frage ist die nach den einfachsten Elementen, aus denen sich alle Zahlen multiplikativ zusammensetzen lassen. Sie wird durch den folgenden elementaren Satz beantwortet, der hier nicht mehr bewiesen zu werden braucht:

Unter den ganzen Zahlen gibt es einfachste Elemente, die Primzahlen:
\[2, 3, 5, 7, 11, \ldots\]
welche multiplikativ nicht weiter in einfachere Bestandteile zerlegt werden können. Es gibt, wie schon Euklid bewiesen hat, unendlich viele Primzahlen. Jede andere ganze Zahl läßt sich auf eine einzige Weise als Produkt von Primzahlen darstellen.

Unsere nächste Aufgabe ist nun, das Verhalten einer gegebenen Zahl \(A\) in bezug auf eine gegebene Primzahl \(p\) genau zu ergründen. Es ist zuerst zu untersuchen, durch welche Potenz der Primzahl die gegebene Zahl teilbar ist, d. h. man hat \(A\) in der Form \(p^{\delta}A_{0}\) darzustellen, wo \(A_{0}\) nicht mehr durch \(p\) teilbar ist. Hieran schließt sich dann die weitere Untersuchung der Zahl \(A_{0}\). Diese sowie alle andern hierhergehörigen Fragen werden am einfachsten und naturgemäßesten beantwortet, wenn man sich entschließt, die ganzen Zahlen ebenso nach Potenzen jener Primzahl zu entwickeln, wie man in der Funktionentheorie \NFolio{HN08}{5}die in der Umgebung einer Stelle \(z=a\) zu untersuchende Funktion nach steigenden Potenzen des zugehörigen Linearfaktors \(z-a\) entwickelt. Für diese Darstellung gilt der folgende Satz:

Jede ganze positive Zahl \(A\) läßt sich auf eine einzige Weise nach steigenden Potenzen der Primzahl \(p\) entwickeln, d. h. in der Form:
\[\EqKey{or-eq-395-1}A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots+a_{\varrho}p^{\varrho}\tag{1}\]
so darstellen, daß die Koeffizienten \(a_{i}\) eindeutig bestimmte Zahlen der Reihe \(0\), \(1\), \(2\), \(\cdots\) \((p-1)\) sind.

\noindent Diese Entwicklung ist nichts anderes als die Darstellung der Zahlen im \(p\)-adischen Zahlensystem, d. h. im System mit der Grundzahl \(p\), und entspricht genau der gewöhnlichen Darstellung der Zahlen im System mit der Grundzahl \(10\). Die Koeffizienten dieser Entwicklung sind offenbar eindeutig bestimmt; man findet sie am einfachsten durch fortgesetzte Division mit \(p\), indem man das folgende System von Gleichungen bildet:
\[\EqKey{or-eq-396-2}\begin{aligned} A&=a_{0}+p_{1}A\Sic{85},\\ A_{1}&=a_{1}+pA_{2},\\ \vdots&\\ A_{\varrho-1}&=a_{\varrho-1}+pA_{\varrho},\\ A_{\varrho}&=a_{\varrho}. \end{aligned}\tag{2}\]
Hier bedeutet allgemein \(a_{i}\) den kleinsten nicht negativen Rest, welchen \(A_{i}\) bei der Division durch \(p\) läßt. Da die Zahlen \(A\), \(A_{1}\), \(\ldots\) eine abnehmende Reihe bilden, so muß einmal ein Quotient \(A_{\varrho}\) selbst kleiner als \(p\), der nächstfolgende also Null werden, so daß die Reihe nach einer endlichen Anzahl von Divisionen abbricht. Multipliziert man die Gleichungen des Systems \Go{or-eq-396-2}{(2)} sukzessive mit \(1\), \(p\), \(p^{2}\) \(\ldots\) \(p^{\varrho}\) und addiert sie dann, so ergibt sich nach Weglassung der beiderseits auftretenden Glieder \(A_{i}p^{i}\) die gesuchte Gleichung \Go{or-eq-395-1}{(1)}. Zur Erläuterung wollen wir die Zahl \(216\) nach Potenzen von \(5\) entwickeln. Wir erhalten dafür die Gleichungen:
\[\begin{aligned} 216&=1+5\cdot 43,\\ 43&=3+5\cdot 8,\\ 8&=3+5\cdot 1,\\ 1&=1. \end{aligned}\]
Hieraus ergibt sich die Entwicklung:
\[216=1+3\cdot 5+3\cdot 5^{2}+1\cdot 5^{3}.\]

Diese Darstellung ist keineswegs auf Primzahlen beschränkt; statt der Primzahl \(p\) könnten wir auch jede beliebige andere ganze Zahl \NFolio{HN08}{6}wählen. Wir werden jedoch aus einem später anzugebenden Grunde im folgenden nur die Entwicklungen nach Primzahlpotenzen benutzen.

Die soeben gefundene Gleichung \Go{or-eq-395-1}{(1)} wollen wir \Sp{die Darstellung von \(A\) für den Bereich von \(p\) oder als \(p\)-adische Zahl} nennen. Für jede Zahl \(A\) gibt es also ebensoviele verschiedene Darstellungen, als es Primzahlen gibt.

Zur Vereinfachung der Schreibweise bei den folgenden Untersuchungen wollen wir noch einige nützliche Bezeichnungen einführen. Unter den Koeffizienten \(a_{0}\), \(a_{1}\), \(\ldots\) können gewisse Null sein. Es sei \(a_{\alpha}\) der erste nicht verschwindende Koeffizient, so daß die Entwicklung von \(A\) sich in der Form:
\[A=a_{\alpha}p^{\alpha}+a_{\alpha+1}p^{\alpha+1}+\cdots+a_{\varrho}p^{\varrho}\]
oder
\[A=p^{\alpha}(a_{\alpha}+a_{\alpha+1}p+\cdots+a_{\varrho}p^{\varrho-\alpha})\]
darstellt; d. h. \(A\) ist genau durch \(p^{\alpha}\) und durch keine höhere Potenz von \(p\) teilbar. Diese Tatsache drücken wir aus mit den Worten „\Sp{\(A\) besitzt in bezug auf \(p\) die Ordnungszahl \(\alpha\)}“. Jede Zahl unseres Bereiches besitzt also in bezug auf eine gegebene Primzahl eine bestimmte Ordnungszahl \(\alpha\), die eine ganze positive Zahl oder Null sein kann.

Eine Zahl
\[E=e_{0}+e_{1}p+e_{2}p^{2}+\cdots\]
heißt \Sp{eine Einheit für den Bereich von \(p\)}, wenn sie in bezug auf \(p\) die Ordnungszahl Null hat, wenn also \(e_{0}>0\) ist. Eine Einheit für den Bereich von \(p\) ist demnach jede durch \(p\) nicht teilbare Zahl. Jede andere Zahl \(A\) läßt sich für den Bereich von \(p\) auf eine einzige Weise in der Form:
\[A=p^{\alpha}\cdot E\]
darstellen, d. h. als Produkt einer Einheit und einer Potenz von \(p\), deren Exponent gleich der Ordnungszahl von \(A\) ist. Die größte in einer Zahl \(A\) enthaltene Potenz von \(p\) wollen wir auch \Sp{den absoluten Betrag von \(A\) für den Bereich von \(p\)} nennen und durch \(|A|=p^{\alpha}\) bezeichnen.

Bildet man aus zwei Zahlen
\[A=p^{\alpha}E,\quad B=p^{\beta}E'\]
das Produkt
\[AB=p^{\alpha+\beta}EE',\]
so findet man, da das Produkt zweier Einheiten offenbar wieder eine Einheit ist, den Satz:

Die Ordnungszahl eines Produktes aus zwei oder mehreren Faktoren ist gleich der Summe der Ordnungszahlen seiner \NFolio{HN08}{7}Faktoren. Oder auch der absolute Betrag eines Produktes ist gleich dem Produkte der absoluten Beträge seiner Faktoren.

Zur leichteren Repräsentation einer \(p\)-adischen Zahl
\[A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots+a_{\varrho}p^{\varrho}\]
will ich nach Analogie der Dezimalbrüche die Darstellung:
\[\EqKey{or-eq-403-3}A=a_{0},a_{1}a_{2}\cdots a_{\varrho}\quad(p)\tag{3}\]
benutzen, in der allgemein der mit \(p^{k}\) multiplizierte Koeffizient \(a_{k}\) an die \(k^{\text{te}}\) Stelle hinter dem Komma gesetzt ist; das beigefügte \((p)\) soll angeben, daß die Darstellung für den Bereich von \(p\) gilt. So vertreten z. B. die Gleichungen:
\[\begin{aligned} 216&=0,0011011&&(2)\\ &=0,0022&&(3)\\ &=1,331&&(5) \end{aligned}\]
bzw. die folgenden ausführlichen Gleichungen:
\[\begin{aligned} 216&=1\cdot 2^{3}+1\cdot 2^{4}+1\cdot 2^{6}+1\cdot 2^{7}\\ &=2\cdot 3^{3}+2\cdot 3^{4}\\ &=1+3\cdot 5+3\cdot 5^{2}+1\cdot 5^{3}. \end{aligned}\]
Die abgekürzte Schreibweise \Go{or-eq-403-3}{(3)} einer Zahl setzt uns auch in den Stand, ihre Ordnung unmittelbar abzulesen, denn diese ist gleich der Anzahl der Nullen, die am Anfang stehen.

\Head{\SecKey{B1-s3}\HeadMark{B1-h404}{§ 3. Die Näherungswerte, die reduzierte und nicht reduzierte Darstellung der Zahlen. Die Addition und Multiplikation}§ 3. Die Näherungswerte, die reduzierte und nicht reduzierte Darstellung der Zahlen. Die Addition und Multiplikation.}
Bei der Untersuchung einer Zahl \(A\) für den Bereich von \(p\) kann man meistens von den höheren in ihr auftretenden Potenzen von \(p\), d. h. von ihren späteren Ziffern ebenso absehen, wie man bei einer durch einen Dezimalbruch dargestellten Zahl nur eine gewisse Zahl ihrer Anfangsziffern braucht, d. h. sich mit einem für die Zwecke der jedesmaligen Untersuchung genügend genauen Näherungswerte begnügt. Aus diesem Grunde will ich auch bei unserer Untersuchung \Sp{Näherungswerte für den Bereich von \(p\)} einführen, und ich definiere dieselben folgendermaßen:

Unter dem \(k^{\text{ten}}\) Näherungswerte der Zahl
\[\EqKey{or-eq-406-1}A=a_{0},a_{1}a_{2}\cdots a_{k}a_{k+1}\cdots a_{\varrho}\tag{1}\]
verstehe ich die Zahl:
\[A_{k}=a_{0},a_{1}a_{2}\cdots a_{k}=a_{0}+a_{1}p+a_{2}p^{2}+\cdots+a_{k}p^{k},\] \NFolio{HN08}{8}die ich erhalte, wenn ich in \(A\) alle auf \(a_{k}\) folgenden Ziffern weglasse. So ist beispielsweise:
\[A_{0}=a_{0}\quad A_{1}=a_{0},a_{1}\quad A_{2}=a_{0},a_{1}a_{2},\cdots.\]
Wir bekommen so eine wohldefinierte Reihe von Zahlen
\[A_{0}, A_{1}, A_{2}, \cdots A_{k}\cdots\]
die mit \(A\) bzw. in der ersten, den beiden ersten, den drei ersten \(\ldots\) den \((k+1)\) ersten Stellen übereinstimmen und für die allgemein:
\[A_{k+1}=A_{k}+a_{k+1}p^{k+1}\]
ist. Auch für die Zahl \(A\) selbst besteht eine Gleichung:
\[A=A_{k}+p^{k+1}\bar{A}_{k},\]
d. h. sie ist gleich ihrem \(k^{\text{ten}}\) Näherungswerte, vermehrt um eine Zahl, die mindestens durch \(p^{k+1}\) teilbar ist. Die Reihe der Näherungswerte von \(A\) bricht mit dem \(\varrho^{\text{ten}}\) ab. Fügt man aber in der Darstellung \Go{or-eq-406-1}{(1)} von \(A\), was offenbar erlaubt ist, hinter \(a_{\varrho}\) noch beliebig viele Nullen hinzu, so besitzt diese Zahl \(a_{0},a_{1}\ldots a_{\varrho}00\ldots\) beliebig viele auf \(A_{\varrho}\) folgende Näherungswerte, welche aber alle mit \(A_{\varrho}=A\) übereinstimmen.

Mit Hilfe des Begriffs der Näherungswerte definieren wir die Kongruenz zweier Zahlen unseres Bereiches auf folgende Weise:

Zwei Zahlen \(A\) und \(A'\) heißen \Sp{kongruent für den Modul} \(p^{k}\), wenn ihre \((k-1)^{\text{ten}}\) Näherungswerte für den Bereich von \(p\), also auch alle früheren, übereinstimmen. Man drückt diese Beziehung folgendermaßen aus:
\[A\equiv A' \ModB{\mon{p^{k}}}.\]
Schreiben wir \(A\) und \(A'\) in der Form
\[A=A_{k-1}+p^{k}\bar{A}_{k-1},\quad A'=A_{k-1}'+p^{k}\bar{A}_{k-1}',\]
so ist also die Bedingung der Kongruenz modulo \(p^{k}\) gegeben durch:
\[A_{k-1}=A_{k-1}',\]
und hieraus folgt sofort, daß \(A-A'=p^{k}(\bar{A}_{k-1}-\bar{A}_{k-1}')\) ist, d. h. der Satz:

Zwei Zahlen sind dann und nur dann modulo \(p^{k}\) kongruent, wenn ihre Differenz durch \(p^{k}\) teilbar ist.

Bisher haben wir bei der Darstellung
\[\EqKey{or-eq-410-2}A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots+a_{\varrho}p^{\varrho}\tag{2}\]
einer Zahl für den Bereich von \(p\) vorausgesetzt, daß ihre Ziffern der Reihe \(0\), \(1\), \(\cdots\) \(p-1\) angehören, d. h. modulo \(p\) reduzierte ganze positive Zahlen sein sollen. Mitunter werden wir uns von dieser Beschränkung freimachen und auch Darstellungen:
\NFolio{HN08}{9}\[\EqKey{or-eq-410-2a}A=\bar{a}_{0}+\bar{a}_{1}p+\bar{a}_{2}p^{2}+\cdots+\bar{a}_{\sigma}p^{\sigma}\tag{2a}\]
zulassen, bei denen die Ziffern \(\bar{a}_{i}\) beliebige ganze positive Zahlen sein können. Wir werden aber solche allgemeinere „nicht reduzierte“ Darstellungen von der eindeutig bestimmten „reduzierten“ Darstellung \Go{or-eq-406-1}{(1)} genau unterscheiden. Es ist sehr leicht, eine solche nicht reduzierte Darstellung \Go{or-eq-410-2a}{(2a)} von \(A\) in die reduzierte Form \Go{or-eq-410-2}{(2)} überzuführen. Zu diesem Zwecke forme ich \Go{or-eq-410-2a}{(2a)} identisch um, indem ich schreibe:
\[\begin{aligned} A&=(\bar{a}_{0}-p\varepsilon_{1})+(\bar{a}_{1}+\varepsilon_{1}-p\varepsilon_{2})p+(\bar{a}_{2}+\varepsilon_{2}-p\varepsilon_{3})p^{2}+\cdots\\ &=a_{0}+a_{1}p+a_{2}p^{2}+\cdots. \end{aligned}\]
Hier lassen sich nun die Zahlen \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\) \(\ldots\) auf eine einzige Weise so bestimmen, daß die neuen Koeffizienten \(a_{0}\), \(a_{1}\), \(a_{2}\), \(\ldots\) reduziert sind. Man erhält nämlich die folgenden linearen Bestimmungsgleichungen:
\[\begin{aligned} \bar{a}_{0}&=a_{0}+p\varepsilon_{1},\\ \varepsilon_{1}+\bar{a}_{1}&=a_{1}+p\varepsilon_{2},\\ \varepsilon_{2}+\bar{a}_{2}&=a_{2}+p\varepsilon_{3},\\ \hdotsfor{2} \end{aligned}\]
Aus der ersten Gleichung bestimmt sich \(a_{0}\) eindeutig als der kleinste positive Divisionsrest von \(\bar{a}_{0}\) durch \(p\), und \(\varepsilon_{1}\) als der Quotient dieser Division ist ebenfalls eindeutig bestimmt; aus der zweiten Gleichung bestimmen sich ebenso \(a_{1}\) und \(\varepsilon_{2}\), usw. Diese Gleichungen ergeben also stets eine eindeutig bestimmte Lösung, wie groß auch ihre Zahl sein mag. Multiplizieren wir die Gleichungen des obigen Systems bzw. mit \(1\), \(p\), \(p^{2}\) \(\ldots\) und addieren sie, so heben sich die mit den Zahlen \(\varepsilon_{i}\) multiplizierten Glieder auf beiden Seiten fort, und wir erhalten genau die gesuchte reduzierte Darstellung.

Schreibt man auch die nicht reduzierte Darstellung \Go{or-eq-410-2a}{(2a)} in der abgekürzten Form:
\[A=\bar{a}_{0},\bar{a}_{1}\bar{a}_{2}\cdots\bar{a}_{\sigma},\]
so wird diese dadurch in die reduzierte Form übergeführt, daß man von \Sp{links nach rechts gehend} jede Ziffer \(\bar{a}_{i}\) durch ihren kleinsten positiven Rest modulo \(p\) ersetzt, dafür aber die nach rechts benachbarte Ziffer \(\bar{a}_{i+1}\) um \(\varepsilon_{i}\) vermehrt, wenn in der vorigen \(\varepsilon_{i}p\) weggelassen wurde. Ist z. B.
\[A=7,53086\quad(3),\]
so erhält man durch sukzessive Transformation nach dem soeben angegebenen Verfahren die reduzierte Form von \(A\) folgendermaßen:
\[\begin{aligned} A&=7,53086=1,73086=1,15086=1,12186=1,12128\\ &=1,121222\quad(3). \end{aligned}\] \NFolio{HN08}{10}Bei dieser nicht reduzierten, und falls \(p\) größer als \(10\) ist, auch bei der reduzierten Darstellung, können auch Zahlen als Koeffizienten der Potenzen von \(p\) auftreten, für die wir keine einfachen Zeichen mehr haben, wie \(10\), \(11\), \(\ldots\). In diesem Fall trennen wir die Koeffizienten der verschiedenen Potenzen bei der abgekürzten Darstellung durch einen etwas größeren Zwischenraum, so daß auch hier Mißverständnisse ausgeschlossen sind, z. B.:
\[A=2,\ 13\ 15\ 7\ 2\ 3\ 8\ 16\quad(5).\]
Auch hier läßt sich die Überführung von \(A\) in die reduzierte Form ebenso leicht bewerkstelligen, wie vorher.

Schon oben haben wir gesehen, daß eine Zahl ungeändert bleibt, wenn man zwei aufeinanderfolgende Ziffern \((a_{i}, a_{i+1})\) durch
\[(a_{i}+p, a_{i+1}-1)\]
ersetzt. Man kann also auch hier wie bei der gewöhnlichen Darstellung der Zahlen eine Ziffer durch „Borgen“ von der nächstbenachbarten vergrößern. Der einzige Unterschied ist, daß man hier nicht von der nach links, sondern von der nach rechts benachbarten borgt. So ist z. B.
\[1,\ 3\ 0\ 0\ 4\ 1=1,\ 3\ 0\ 5\ 3\ 1=1,\ 3\ 5\ 4\ 3\ 1\quad(5).\]

Die beiden ersten elementaren Operationen, die Addition und Multiplikation sind in dem Gebiete der ganzen Zahlen unbeschränkt ausführbar. Sind
\[A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots,\quad B=b_{0}+b_{1}p+b_{2}p^{2}+\cdots\]
zwei ganze Zahlen, so kann ihre Summe und ihr Produkt, allerdings nicht in der reduzierten Form, sofort hingeschrieben werden; es ist nämlich:
\[\begin{aligned} A+B&=(a_{0}+b_{0})+(a_{1}+b_{1})p+(a_{2}+b_{2})p^{2}+\cdots,\\ AB&=a_{0}b_{0}+(a_{0}b_{1}+a_{1}b_{0})p+(a_{0}b_{2}+a_{1}b_{1}+a_{2}b_{0})p^{2}+\cdots, \end{aligned}\]
und diese Darstellungen sind dann nach der oben gegebenen Vorschrift in ihre reduzierte Form überzuführen. Tut man dies zunächst bei der Summe, so erkennt man leicht, daß zwei Zahlen in dieser Darstellung genau so addiert werden wie zwei Dezimalbrüche, nur beginnt die Addition nicht bei den letzten, sondern bei den ersten Ziffern \(a_{0}\) und \(b_{0}\); und falls eine der so sich ergebenden Ziffern größer als \((p-1)\) ausfällt, so wird nicht die nach links, sondern die nach rechts benachbarte Ziffer um die entsprechende Zahl von Einheiten vermehrt. Wörtlich dasselbe gilt auch für die Multiplikation für den Bereich von \(p\). Man übersieht das Verfahren am einfachsten an den beiden folgenden Beispielen, in denen die Primzahl \(p\) gleich \(5\) angenommen ist:
\NFolio{HN08}{11}\[\begin{array}{rlllllllll} & 2, & 3 & 1 & 0 & 2 & 1 & 1 & 4 & \\ + & 3, & 1_{1} & 4_{1} & 1_{1} & 2 & 0 & 2 & 1 & 3_{1} \\ \cline{2-10} & 0, & 0 & 1 & 2 & 4 & 1 & 3 & 0 & 4 \end{array}\quad(5)\]
Bei der Multiplikation erscheint das Verfahren am einfachsten, daß man zunächst alle Teilprodukte in der nicht reduzierten Form aufschreibt, diese addiert und dann erst am Schluß das Resultat auf die reduzierte Form bringt. Zur Erläuterung geben wir das Beispiel:
\[\begin{array}{rrrrrrrrr} & 1, & 3 & 2 & 4 & & & & \\ & 3, & 0 & 4 & 2 & & & & \\ \cline{2-5} & 3, & 9 & 6 & 12 & & & & \\ & & & 4 & 12 & 8 & 16 & & \\ & & & & 2 & 6 & 4 & 8 & \\ \cline{2-9} & 3, & 9 & 10 & 26 & 14 & 20 & 8 & \\ = & 3, & 4 & 1 & 3 & 4 & 3 & 2 & 2. \end{array}\quad(5)\]

Es seien \(A\) und \(B\) zwei Zahlen und allgemein \(A_{k}\) und \(B_{k}\) für \(k=0\), \(1\), \(2\) \(\cdots\) ihre Näherungswerte für den Bereich von \(p\). Bezeichnet man nun mit \((A+B)_{k}\) und \((AB)_{k}\) die \(k^{\text{ten}}\) Näherungswerte der Summe und des Produktes von \(A\) und \(B\), so bestehen für jede noch so hohe Potenz von \(p\) die Kongruenzen:
\[\begin{aligned} (A+B)_{k}&\equiv A_{k}+B_{k} \ModB{\mon{p^{k+1}}},\\ (AB)_{k}&\equiv A_{k}B_{k} \ModB{\mon{p^{k+1}}}. \end{aligned}\]

Es gilt also der Satz:

Der \(k^{\text{te}}\) Näherungswert der Summe, bzw. des Produktes zweier Zahlen ist kongruent der Summe, bzw. dem Produkte der \(k^{\text{ten}}\) Näherungswerte dieser Zahlen für den Modul \(p^{k+1}\).

\noindent Der Beweis ergibt sich sofort aus den Gleichungen:
\[A=A_{k}+p^{k+1}\bar{A}_{k},\quad B=B_{k}+p^{k+1}\bar{B}_{k}\]
durch Addition bzw. Multiplikation. Umgekehrt ist die Summe \(A+B\) bzw. das Produkt \(AB\) zweier Zahlen \(A\) und \(B\) offenbar als diejenige Zahl eindeutig bestimmt, deren Näherungswerte für jede noch so hohe Potenz von \(p\) als Modul der Summe bzw. dem Produkt der entsprechenden Näherungswerte von \(A\) und \(B\) kongruent sind. Mit Hilfe dieser Definition können Summe und Produkt zweier Zahlen durch ihre Näherungswerte bis zu beliebig hoher Ordnung genau ebenso abgekürzt berechnet werden, wie dies beim Rechnen mit den gewöhnlichen Dezimalbrüchen der Fall ist. Wesentlich ist aber das theoretische Resultat, daß durch jene sukzessiven Kongruenzen \(A+B\) und \(AB\) eindeutig bestimmt sind. Gerade diese Definition \NFolio{HN08}{12}werden wir auch bei den inversen Rechenoperationen, der Subtraktion und Division, benutzen, wenn der Bereich der ganzen positiven Zahlen zu klein ist, um die Resultate jener Operationen geschlossen darzustellen.

\Head{\SecKey{B1-s4}\HeadMark{B1-h418}{§ 4. Die Subtraktion. Erweiterung des Gebietes der ganzen Zahlen durch Einführung der Zahlen für den Bereich von p oder der allgemeinen p-adischen Zahlen}§ 4. Die Subtraktion. Erweiterung des Gebietes der ganzen Zahlen durch Einführung der Zahlen für den Bereich von \(p\) oder der allgemeinen \(p\)-adischen Zahlen.}
Wir haben gesehen, daß die beiden ersten elementaren Operationen, die Addition und Multiplikation, in dem von uns bisher betrachteten Bereiche der ganzen positiven Zahlen unbeschränkt ausführbar sind. Dasselbe gilt nicht mehr für die beiden inversen Operationen, die Subtraktion und die Division, und das kann auch nicht der Fall sein; denn die erste dieser beiden Operationen ist nur dann unbeschränkt ausführbar, wenn man die negativen, die zweite nur, wenn man die gebrochenen Zahlen hinzunimmt. Diese beiden Klassen von Zahlgrößen sind Rechnungssymbole, deren Bezeichnung zunächst willkürlich ist. Nur muß die Einführung so geschehen, daß die fundamentalen Gesetze, die für das Rechnen mit den ganzen positiven Zahlen gelten, auch in dem erweiterten Gebiete erhalten bleiben. Wir wollen die negativen und gebrochenen Zahlen für den Bereich von \(p\) in einer neuen, für die hier auftretenden Fragen zweckmäßigeren Weise definieren, und die so sich ergebende Erweiterung des Zahlbegriffes wird ihre Brauchbarkeit bei allen tiefer gehenden Untersuchungen der Arithmetik bewähren.

Sind zwei ganze Zahlen gegeben:
\[A=a_{0},a_{1}a_{2}\cdots a_{\varrho},\quad B=b_{0},b_{1}b_{2}\cdots b_{\varrho}\quad(p),\]
die von gleicher Ziffernzahl vorausgesetzt werden können, da jeder Zahl rechts beliebig viele Nullen zugefügt werden dürfen, so versteht man unter ihrer Differenz \(A-B\) eine Zahlgröße
\[C=c_{0},c_{1}c_{2}\cdots\quad(p),\]
welche der Gleichung
\[B+C=A\quad(p)\tag{1}\]
oder der Bedingung
\[\EqKey{or-eq-420-1a}(b_{0}+c_{0})+(b_{1}+c_{1})p+(b_{2}+c_{2})p^{2}+\cdots=a_{0}+a_{1}p+a_{2}p^{2}+\cdots\tag{1a}\]
genügt. Ich muß also die noch unbekannten Größen \(c_{0}\), \(c_{1}\), \(c_{2}\) \(\ldots\) als Zahlen der Reihe \(0\), \(1\), \(\cdots\) \(p-1\) so bestimmen, daß die auf der linken Seite von \Go{or-eq-420-1a}{(1a)} stehende Zahl, nachdem sie auf die reduzierte Form gebracht ist, mit der Zahl \(A\) übereinstimmt. Zu diesem Zwecke schreibe ich \(B+C\) in der Form:
\NFolio{HN08}{13}\[\begin{gathered} (b_{0}+c_{0})+(b_{1}+c_{1})p+(b_{2}+c_{2})p^{2}+\cdots\\ =(b_{0}+c_{0}-p\varepsilon_{1})+(\varepsilon_{1}+b_{1}+c_{1}-p\varepsilon_{2})p+(\varepsilon_{2}+b_{2}+c_{2}-p\varepsilon_{3})p^{2}+\cdots, \end{gathered}\]
wo die \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\) \(\ldots\) so zu bestimmen sind, daß die betreffenden Koeffizienten bzw. gleich \(a_{0}\), \(a_{1}\), \(a_{2}\) \(\ldots\) werden. Es ergeben sich also für die \(c_{0}\), \(c_{1}\), \(c_{2}\) \(\ldots\) folgende Bestimmungsgleichungen:
\[\begin{aligned} b_{0}+c_{0}-p\varepsilon_{1}&=a_{0},\\ \varepsilon_{1}+b_{1}+c_{1}-p\varepsilon_{2}&=a_{1},\\ \varepsilon_{2}+b_{2}+c_{2}-p\varepsilon_{3}&=a_{2},\\ \vdots\quad&\quad\vdots \end{aligned}\tag{2}\]
oder, wenn wir sie nach den Koeffizienten \(c_{i}\) auflösen:
\[\EqKey{or-eq-420-2a}\begin{array}{llll} c_{0}&=a_{0}&-b_{0}&+p\varepsilon_{1},\\ c_{1}&=a_{1}&-b_{1}&+p\varepsilon_{2}-\varepsilon_{1},\\ c_{2}&=a_{2}&-b_{2}&+p\varepsilon_{3}-\varepsilon_{2},\\ \vdots&&&\vdots\\ c_{i-1}&=a_{i-1}&-b_{i-1}&+p\varepsilon_{i}-\varepsilon_{i-1},\\ \hdotsfor{4} \end{array}\tag{2a}\]
Hieraus bestimmen sich nacheinander die \(c_{0}\), \(c_{1}\), \(c_{2}\) \(\ldots\) eindeutig als reduzierte Zahlen; die \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\) \(\ldots\) bestimmen sich gleichfalls eindeutig, und zwar ist \(\varepsilon_{i}\) gleich \(0\) oder \(1\), je nachdem \(a_{i-1}\) nicht kleiner oder kleiner als \((b_{i-1}+\varepsilon_{i-1})\) ist.

Die so sich ergebende Vorschrift für die Subtraktion einer Zahl \(B=b_{0},b_{1}b_{2}\cdots b_{\varrho}\) von einer andern \(A=a_{0},a_{1}a_{2}\cdots a_{\varrho}\) stimmt also vollständig mit derjenigen für die Subtraktion eines Dezimalbruches von einem andern überein. Nur muß man auch hier wieder die Operation mit den beiden ersten Ziffern links, d. h. mit \(a_{0}\) und \(b_{0}\) beginnen und sich, falls \(b_{0}>a_{0}\) ist, eine Einheit der folgenden Stelle borgen usw. Zum Zeichen, daß ich von einer Stelle eine Einheit geborgt habe, setze ich einen Punkt vor die betreffende Zahl. Zur Veranschaulichung führe ich das folgende Beispiel durch, bei dem \(p=5\) gewählt ist:
\[\begin{array}{rrrrrrrrr} & 3, & .1 & .3 & .0 & .0 & .2 & .3 & .1 \\ - & 4, & 2 & 4 & 3 & 2 & 3 & 4 & 0 \\ \cline{2-9} & 4, & 3 & 3 & 1 & 2 & 3 & 3 & . \end{array}\quad(5)\]
Wählt man \(p\) größer, etwa gleich \(17\), so können wieder zweistellige Zahlen als Ziffern in unserer Darstellung auftreten. Doch das macht auch hier keinen Unterschied, sobald wir dies durch die Schreibweise deutlich machen, z. B.:
\NFolio{HN08}{14}\[\begin{array}{rrrrrr} & 15, & .12 & .3 & .11 & 12 \\ - & 16, & 13 & 12 & 0 & 8 \\ \cline{2-6} & 16, & 15 & 7 & 10 & 4. \end{array}\quad(17)\]

Die Subtraktion ist immer ausführbar und ergibt stets ein eindeutig bestimmtes Resultat, wenn der Minuendus \(A\) im gewöhnlichen Sinne des Wortes größer als der Subtrahendus \(B\) oder diesem wenigstens gleich ist. Ist dagegen \(A\) kleiner als \(B\), so können wir das Resultat der Subtraktion in dem bisherigen Gebiete der positiven ganzen Zahlen nicht darstellen, sondern müssen dies erst so erweitern, daß das Resultat der Operation \(A-B\) einen Sinn erhält. Gewöhnlich geschieht das in der Weise, daß man jeder ganzen positiven Zahl \(B\) ein Symbol \(B'=-B\) zuordnet, welches durch die Gleichung:
\[B+B'=0\]
definiert ist, und dann nachweist, daß in dem so erweiterten Gebiete jede Operation \(A-B\) ausführbar ist, da sie zu einer eindeutig bestimmten Zahlgröße dieses Bereiches führt.

Auch ich will das Gebiet der ganzen positiven Zahlen zunächst so erweitern, daß jede Subtraktion ausführbar ist. Sind
\[A=a_{0},a_{1}a_{2}\cdots a_{\varrho},\quad B=b_{0},b_{1}b_{2}\cdots b_{\varrho}\]
ganz beliebig gegeben und behält man sich bei beiden Zahlen vor, die auf die \(\varrho^{\text{ten}}\) Ziffern folgenden Stellen durch Nullen beliebig weit auszufüllen, so liefert uns die Auflösung der linearen Gleichungen \Go{or-eq-420-2a}{(2a)} eine eindeutig bestimmte, beliebig weit fortsetzbare Reihe modulo \(p\) reduzierter ganzer Zahlen:
\[\EqKey{or-eq-423-3}c_{0}, c_{1}, c_{2}, \cdots\tag{3}\]
welche aber, falls \(A<B\) ist, nicht abbricht, wie ja auch die Darstellung rationaler Brüche in Form von Dezimalbrüchen in den meisten Fällen zu unendlichen Reihen führt. So ist z. B. der rationale Bruch \(1/3\) dargestellt durch den nicht abbrechenden Dezimalbruch: \(0,333\ldots\)

\noindent Breche ich die Reihe \Go{or-eq-423-3}{(3)} bei einem gewissen Gliede, etwa bei \(c_{\sigma}\) ab, betrachte ich also nur die aus den \((\sigma+1)\) ersten Ziffern gebildete ganze Zahl:
\[C_{\sigma}=c_{0}+c_{1}p+c_{2}p^{2}+\cdots+c_{\sigma}p^{\sigma},\]
so genügt diese Zahl allerdings nicht der Gleichung:
\[A-B=C_{\sigma},\]
stellt also die Differenz \(A-B\) nicht genau dar; wohl aber genügt die ganze Zahl \(C_{\sigma}\) der Kongruenz:
\[\EqKey{or-eq-424-4}A_{\sigma}-B_{\sigma}\equiv C_{\sigma} \ModB{\mon{p^{\sigma+1}}}\tag{4}\] \NFolio{HN08}{15}für jeden noch so großen Wert von \(\sigma\). Multipliziert man nämlich die Gleichungen \Go{or-eq-420-2a}{(2a)} der Reihe nach mit \(1\), \(p\), \(p^{2}\) \(\ldots\) \(p^{\sigma}\), addiert sie und läßt die sich forthebenden Glieder \(p^{i}\varepsilon_{i}\) fort, so erhält man:
\[C_{\sigma}=A_{\sigma}-B_{\sigma}+p^{\sigma+1}\varepsilon_{\sigma+1};\tag{4a}\]
die Differenz von \((A_{\sigma}-B_{\sigma})\) und \(C_{\sigma}\) ist also in der Tat durch \(p^{\sigma+1}\) teilbar. Ist \(\sigma>\varrho\), so sind alle Näherungswerte \(A_{\sigma}\) und \(B_{\sigma}\) gleich \(A\) bzw. gleich \(B\), und die Kongruenz \Go{or-eq-424-4}{(4)} geht dann für jede noch so hohe Potenz von \(p\) über in:
\[\EqKey{or-eq-424-4b}C_{\sigma}\equiv A-B \ModB{\mon{p^{\sigma+1}}}.\tag{4b}\]

Wir wollen nun im folgenden die a. S. 7 gegebene Definition der Näherungswerte in der Weise erweitern, daß wir die eindeutig bestimmte Folge der positiven ganzen Zahlen:
\[C_{0}=c_{0}\quad C_{1}=c_{0},c_{1}\quad C_{2}=c_{0},c_{1}c_{2}\cdots\quad C_{\sigma}=c_{0},c_{1}\cdots c_{\sigma},\cdots\]
als den nullten, ersten, zweiten \(\ldots\) Näherungswert einer neuen noch unbekannten Zahlgröße \(C\) definieren. Dann folgt aus \Go{or-eq-424-4b}{(4b)} daß jene Näherungswerte \(C_{\sigma}\) zwar nicht gleich \(A-B\), wohl aber bei genügend großem \(\sigma\) in bezug auf jede noch so hohe Potenz von \(p\) kongruent \(A-B\) sind.

Die hier eingeführten neuen Zahlgrößen \(C\) sind den Irrationalzahlen in der elementaren Arithmetik sehr ähnlich. So können wir dort z. B. die Zahl \(\pi\) nicht genau durch einen Dezimalbruch darstellen; dagegen kennen wir ein Verfahren, das uns ermöglicht, die sämtlichen Näherungswerte von \(\pi\) auf eindeutige Weise zu bestimmen und damit \(\pi\) beliebig genau zu berechnen. Auf Grund dieser Eigenschaft sehen wir die Zahl \(\pi\) als bestimmt an und definieren sie als den Grenzwert ihrer Näherungswerte.

Es liegt daher nahe, auch hier den Begriff der Zahl auf die unendliche Reihe wohldefinierter Ziffern:
\[C=c_{0},c_{1}c_{2}\cdots\quad(p)\]
auszudehnen und die Differenz \(A-B\) auch in dem Falle \(A<B\) durch das Rechnungssymbol:
\[C=c_{0},c_{1}c_{2}\cdots\quad(p)\]
zu definieren, dessen Ziffern, so weit man will, aus den Gleichungen \Go{or-eq-420-2a}{(2a)} berechnet werden können. Dann ist der einzige Unterschied zwischen den beiden Fällen \(A\geqq B\) und \(A<B\) der, daß im ersten von \(c_{\varrho}\) ab alle Ziffern Null sind, während sich im zweiten die Reihe der von Null verschiedenen Ziffern ins Unendliche erstreckt.

\NFolio{HN08}{16}Schon diese erste Aufgabe führt uns also dazu, das Gebiet der positiven ganzen Zahlen durch die folgende Definition allgemeinerer Zahlgrößen zu erweitern:

Unter \Sp{einer Zahlgröße für den Bereich von \(p\)} oder \Sp{einer \(p\)-adischen Zahl} will ich jede Reihe:
\[c_{0}+c_{1}p+c_{2}p^{2}+c_{3}p^{3}+\cdots\]
mit modulo \(p\) reduzierten Koeffizienten, mag sie nun abbrechen oder nicht, verstehen, wenn eine Vorschrift existiert, nach welcher ihre Ziffern oder Koeffizienten soweit berechnet werden können als man nur immer will\Fn{Zu der gleichen Erweiterung unseres Bereiches werden wir auch durch die folgende Betrachtung geführt. Gehen wir von dem Grundelemente \(p\) aus, so ergibt sich aus ihm durch die elementaren Operationen der Multiplikation die beliebig weit zu verlängernde Reihe der Elemente: \[1, p, p^{2}, \ldots\] welche ineinander überführbar sind, da ja allgemein \(p\cdot p^{i}=p^{i+1}\) ist. \NPar Eine Zahlgröße \(C\) soll nun wohl definiert heißen, wenn wir von jedem Elemente \(p^{i}\) angeben können, wie oft es in \(C\) vorkommt. Kommt allgemein das Element \(p^{i}\) \(c_{i}\) Male in \(C\) vor, so soll \(C\) durch die Reihe \[C=c_{0}+c_{1}p+c_{2}p^{2}+\cdots+c_{i}p^{i}+\cdots\] definiert werden. Enthält \(C\) von einem Element \(p^{n}\) an kein einziges von den folgenden, so ist \(C\) eine positive ganze Zahl; ist dies nicht der Fall, so gehört eben \(C\) dem erweiterten Zahlgebiete an, dessen Eigenschaften im folgenden Kapitel genauer untersucht werden sollen.}.

In diesem erweiterten Bereich der \(p\)-adischen Zahlen führt jede Subtraktion zu einem eindeutig bestimmten Resultate; ich werde aber gleich zeigen, daß auch jeder Quotient \(\frac{A}{B}\) gleich einer einzigen Zahlgröße dieses erweiterten Bereiches ist. Entschließt man sich nun, diesen Zahlgrößen von vornherein das gleiche Bürgerrecht mit den ganzen positiven Zahlen oder den abbrechenden Reihen zu geben, so lassen sich die tiefsten Fragen der Arithmetik höchst einfach beantworten, ebenso einfach wie die entsprechenden Fragen der Funktionentheorie.

\selectlanguage{german}\frenchspacing
\UnitStart{B2}{CHAPTER 2}{Die Zahlen des Körpers K(p)}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~17--46}
\PaperTitle{\NFolio{HN08}{17}Zweites Kapitel.\NL Die Zahlen des Körpers \(K(p)\) und die elementaren Rechenoperationen.}
\Head{\SecKey{B2-s1}\HeadMark{B2-h431}{§ 1. Die allgemeinen p-adischen Zahlen. Ihre Größe. Die Näherungswerte dieser Zahlen. Reduzierte und nicht reduzierte p-adische Zahlen. Definition der Gleichheit für reduzierte und nicht reduzierte Zahlen}§ 1. Die allgemeinen \(p\)-adischen Zahlen. Ihre Größe. Die Näherungswerte dieser Zahlen. Reduzierte und nicht reduzierte \(p\)-adische Zahlen. Definition der Gleichheit für reduzierte und nicht reduzierte Zahlen.}
Wir hatten gesehen, daß die Forderung, die Subtraktion unbeschränkt auszuführen, notwendig zur Erweiterung des Zahlgebietes für den Bereich von \(p\) führt, indem jetzt jede begrenzte oder unbegrenzte Reihe mit ganzzahligen, modulo \(p\) reduzierten Koeffizienten:
\[C=c_{0}+c_{1}p+c_{2}p^{2}+\cdots+c_{k}p^{k}+\cdots=\sum_{0}^{\infty} c_{i}p^{i}\tag{1}\]
als Zahlgröße für den Bereich von \(p\) oder als \(p\)-adische Zahl definiert wird, falls eine Vorschrift gegeben ist, ihre Koeffizienten soweit zu berechnen, als man nur immer will. Auch eine solche Zahl wollen wir abgekürzt in der Form
\[\EqKey{or-eq-432-1a}C=c_{0},c_{1}c_{2}\cdots c_{k}\cdots\tag{1a}\]
schreiben, welche sich von der a. S. 7 gegebenen nur dadurch unterscheidet, daß hier die Reihe der Ziffern \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) im allgemeinen nicht abbricht. Eine solche Zahl \Go{or-eq-432-1a}{(1a)} soll nur als ein Symbol, als eine Zusammenfassung der unendlich vielen gesetzmäßig gebildeten Ziffern \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) aufgefaßt werden, mit dem nach bestimmten gleich anzugebenden einfachen Gesetzen gerechnet wird; bricht die Reihe der Ziffern ab, so stellt die \(p\)-adische Zahl \(C\) eine eindeutig bestimmte positive ganze Zahl dar.

Das einzige Bedenken, das gegen diese Erweiterung des Bürgerrechtes für die Zahlen geltend gemacht werden könnte, ist das, daß eine solche unbegrenzte Reihe, wenn man sie in gewöhnlicher Weise summieren würde, eine unendliche Summe ergäbe. Aber das tritt \NFolio{HN08}{18}eben nur dann ein, wenn wir an der gewöhnlichen Definition der Größe festhalten; wir sind jedoch heutigentags weit von dem Standpunkte entfernt, das Maß oder die Größe einer Zahl oder einer geometrischen Figur als etwas von Natur und mit Notwendigkeit Gegebenes anzusehen. Wir betrachten die Größe einer Figur oder einer Zahl vielmehr als eine Funktion ihrer Bestimmungsstücke, deren Festsetzung ganz in unser Belieben gestellt ist, und bei deren Wahl wir uns nur durch Gründe der Zweckmäßigkeit leiten lassen. So definiert man z. B. als Größe oder als den absoluten Betrag einer komplexen Zahl \(x+yi\) den Ausdruck \(+\sqrt{x^{2}+y^{2}}\). Ein innerer, der Natur des Größenbegriffes entnommener Grund dafür liegt nicht vor und\Sic{86} von vornherein könnte man ebenso gut daran denken, als Größe irgend einen anderen Ausdruck festzusetzen, etwa \(\sqrt{\lambda x^{2}+\mu y^{2}}\), wo \(\lambda\) und \(\mu\) positive Konstante sind. Die Rechtfertigung und Begründung der gewöhnlichen Definition der Größe einer komplexen Zahl liegt in ihrer Nützlichkeit für analytische Untersuchungen und vor allem auch in der einfachen und anschaulichen geometrischen Deutung, die ihr von Gauß gegeben wurde. Wir erinnern noch an die Größendefinitionen in den Nichteuklidischen Geometrieen, die von der gewöhnlichen Definition oft sehr verschieden sind und deren Wahl wiederum nur durch die mit ihrer Hilfe erreichte Einfachheit und Klarheit gerechtfertigt wird.

Um für die \(p\)-adischen Zahlen eine praktische Definition der Größe aufzufinden, orientieren wir die Betrachtung zunächst wieder an den entsprechenden Fragen der Funktionentheorie und stellen uns die Aufgabe, bei den durch Potenzreihen dargestellten Funktionen eine zweckmäßige Größendefinition zu geben. Es seien uns für die Umgebung einer Stelle \(z=a\) zwei Funktionselemente
\[\begin{aligned} f(z)&=a_{\varrho}(z-a)^{\varrho}+a_{\varrho+1}(z-a)^{\varrho+1}+\cdots,\\ g(z)&=b_{\sigma}(z-a)^{\sigma}+b_{\sigma+1}(z-a)^{\sigma+1}+\cdots \end{aligned}\]
gegeben, deren Ordnungszahlen für die Stelle \(z=a\) bzw. \(\varrho\) und \(\sigma\) sind. Wenn man diese Funktionen in einer genügend kleinen Umgebung des Punktes \(z=a\) betrachtet, so überwiegt das erste Glied an Größe die Summe aller anderen, und die Funktion ist um so größer, je größer das erste Glied für genügend kleine Werte von \((z-a)\) ist. Vergleicht man zwei Funktionen in bezug auf ihre Größe für die Stelle \(z=a\), so erkennt man bei Bildung des Quotienten, daß diejenige die größere ist, deren Ordnungszahl kleiner ist. Auf diese Weise erhält man eine einwandfreie und zweckmäßige Größenordnung der Funktionen, wenn man noch zwei Funktionen gleich groß nennt, falls ihre Ordnungszahlen übereinstimmen. Diese Vergleichung gilt \NFolio{HN08}{19}jedoch nur für die Umgebung der Stelle \(z=a\); denn bei dem Übergang zu einer anderen Stelle \(z=b\) erhält man ja andere Ordnungszahlen von \(f(x)\) und \(g(x)\)\Sic{87}, und damit wird das Größenverhältnis dieser Funktionen an der Stelle \(z=b\) ein anderes. Für jede einzelne Stelle erhält man also eine zweckmäßige Größenbestimmung, wenn man die negative Ordnungszahl als Maßzahl einführt.

Diesen selben Gedanken wollen wir festhalten für die Definition der Größe im Bereich der Primzahl \(p\). Sind uns zwei \(p\)-adische Zahlen gegeben:
\[\begin{aligned} C&=c_{\varrho}p^{\varrho}+c_{\varrho+1}p^{\varrho+1}+\cdots=0,\mathrm{oo}\cdots c_{\varrho}c_{\varrho+1}\cdots,\\ D&=d_{\sigma}p^{\sigma}+d_{\sigma+1}p^{\sigma+1}+\cdots=0,\mathrm{oo}\cdots c_{\sigma}c_{\sigma+1}\Sic{88}\cdots, \end{aligned}\]
so wollen wir diejenige \Sp{als die größere für den Bereich von \(p\)} bezeichnen, deren Ordnungszahl die kleinere ist, während Zahlgrößen von gleicher Ordnungszahl als von gleicher Größe oder als äquivalent betrachtet werden. Von zwei \(p\)-adischen Zahlen \(C\) und \(D\) ist also diejenige die kleinere, welche mehr Nullen hinter dem Komma hat. \(C\) und \(D\) sind äquivalent, wenn beide gleich viele Nullen hinter dem Komma haben. An dieser Definition wollen wir vorläufig festhalten; erst später, wenn wir unsere Untersuchung von der Beschränkung auf den Bereich einer einzigen Primzahl frei machen, und dieselbe Zahlgröße \(C\) für den Bereich verschiedener Primzahlen \(p\) oder \(q\) usw. studieren, werden wir statt der Ordnungszahl \(\varrho\) ein Vielfaches \(\varrho\cdot c\) derselben einführen, in welchem der Faktor \(c\) aber nur von \(p\) abhängt. Solange wir verschiedene Zahlen für den Bereich derselben Primzahl \(p\) untersuchen, ändert sich dieser Faktor \(c\) nicht und ist somit bedeutungslos; daher behalten alle über die Ordnungszahlen hier anzugebenden Resultate auch später ihre Gültigkeit. Es wird also jetzt jede unserer Zahlen, mag die Reihe ihrer Koeffizienten abbrechen, oder sich ins Unendliche fortsetzen, ihrer Größe nach durch eine ganze positive Zahl oder die Null charakterisiert, und gerade diese Definition wird sich für unsere späteren Zwecke als besonders praktisch erweisen.

Nachdem wir so die Bedenken gegen die Einführung der \(p\)-adischen Zahlen zurückgewiesen haben, wollen wir sofort von dem Bereich aller so definierten Zahlgrößen ausgehen, die elementaren Rechenoperationen nach einem allgemeinen Prinzipe definieren und dann zeigen, daß innerhalb des erweiterten Bereiches zunächst die vier elementaren Rechenoperationen unbeschränkt ausführbar sind.

Es sei
\[A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots=a_{0},a_{1}a_{2}\cdots\quad(p)\] \NFolio{HN08}{20}eine \(p\)-adische Zahl; dann führen wir auch hier den Begriff ihrer Näherungswerte ein. Die ganzen, aus \(A\) durch Fortlassung der späteren Ziffern hervorgehenden positiven ganzen Zahlen
\[A_{0}=a_{0},\quad A_{1}=a_{0},a_{1}=a_{0}+a_{1}p,\quad A_{2}=a_{0},a_{1}a_{2}=a_{0}+a_{1}p+a_{2}p^{2},\cdots\]
sollen wieder der nullte, erste, zweite, \(\ldots\) Näherungswert von \(A\) für den Bereich von \(p\) heißen. Diese Näherungswerte bilden eine wohldefinierte Reihe ganzer positiver Zahlen, für welche allgemein:
\[A_{k}=A_{k-1}+a_{k}p^{k},\]
also
\[A_{k}\equiv A_{k-1} \ModB{\mon{p^{k}}}\]
ist. Der einzige Unterschied gegen den a. S. 8 betrachteten einfacheren Fall der ganzen positiven Zahlen ist der, daß hier in der unendlichen Reihe
\[A_{0}, A_{1}, A_{2}, \ldots\]
der Näherungswerte von \(A\) diese ganzen Zahlen im allgemeinen nicht von einer bestimmten an alle denselben Wert haben, genau ebenso wie dies bei den gewöhnlichen irrationalen Zahlen, z. B. bei den Näherungswerten \(3\) \(3,1\) \(3,14\) \(3,141\) \(\ldots\) der Zahl \(\pi\) der Fall ist.

Zwei \(p\)-adische Zahlen
\[A=a_{0},a_{1}a_{2}a_{3}\cdots,\quad A'=a_{0}',a_{1}'a_{2}'a_{3}'\cdots\quad(p)\]
heißen wieder \Sp{kongruent für den Modul} \(p^{k+1}\), wenn ihre \(k^{\text{ten}}\) Näherungswerte \(A_{k}\) und \(A_{k}'\) noch übereinstimmen, oder was dasselbe ist, wenn ihre \((k+1)\) ersten Ziffern \(a_{0}\), \(a_{1}\), \(\ldots\) \(a_{k}\) und \(a_{0}'\), \(a_{1}'\) \(\cdots\) \(a_{k}'\) bezüglich gleich sind.

Zwei Zahlgrößen \(A\) und \(A'\) unseres Bereiches sollen ferner \Sp{gleich} heißen, wenn sie für jede noch so hohe Potenz von \(p\) als Modul einander kongruent sind. Sind dann zwei solche Größen einer und derselben dritten gleich, so sind sie untereinander gleich. Zwei Zahlen \(A\) und \(A'\) sind dann und nur dann einander gleich, wenn für jeden noch so großen Wert von \(k\) immer \(a_{k}=a_{k}'\) ist, wenn also je zwei entsprechende Ziffern gleich sind. Wären nämlich \(a_{k}\) und \(a_{k}'\) die ersten von einander verschiedenen Ziffern, so wären zwar \(A_{0}=A_{0}'\), \(\cdots\) \(A_{k-1}=A_{k-1}'\), aber \(A_{k}\gtrless A_{k}'\), und es ist daher schon die Kongruenz
\[A\equiv A' \ModB{\mon{p^{k+1}}}\]
nicht erfüllt und dasselbe gilt a fortiori für jede höhere Potenz von \(p\) als Modul.

Durch ihre Näherungswerte ist eine \(p\)-adische Zahl \(A\) mit jeder beliebigen Genauigkeit bestimmt; denn die Differenz \(A-A_{k}\) ist durch \(p^{k+1}\) teilbar und wird daher nach unserer Definition der Größe um so \NFolio{HN08}{21}kleiner, je größer ich \(k\) wähle. Da wir eine Größe, deren Ordnungszahl unendlich groß ist, als unendlich klein bezeichnen müssen, so verfahren wir konsequent, wenn wir die Zahl \(A\) als den Grenzwert ihrer Näherungswerte definieren, also setzen:
\[A=\lim_{k=\infty} A_{k}\quad(p).\]
Denn mit dieser Definition tragen wir gerade dem oben eingeführten Begriff der Gleichheit Rechnung. Wir können diesem Grenzprozeß auch noch andere Formen geben, indem wir z. B.
\[A=A_{0}+(A_{1}-A_{0})+(A_{2}-A_{1})+\cdots+(A_{k}-A_{k-1})+\cdots\quad(p)\]
schreiben. Brechen wir diese Reihe mit dem \((k+1)^{\text{ten}}\) Gliede ab, so bleibt genau \(A_{k}\) übrig, diese Reihe stellt also wirklich die Zahl \(A\) dar.

Sind in der Entwicklung von \(A\) die ersten \(\alpha\) Koeffizienten gleich Null, ist also
\[A=a_{\alpha}p^{\alpha}+a_{\alpha+1}p^{\alpha+1}+\cdots,\]
so sage ich, \Sp{\(A\) besitzt für den Bereich von \(p\) die Ordnungszahl \(\alpha\)}.

Eine Zahl \(E\), deren Ordnungszahl Null ist, in deren Entwicklung:
\[E=e_{0}+e_{1}p+e_{2}p^{2}+\cdots,\]
also der erste Koeffizient \(e_{0}\) nicht Null ist, heißt wieder \Sp{eine Einheit für den Bereich von \(p\)}.

Wir wollen auch hier von der Beschränkung absehen, daß die Koeffizienten \(a_{0}\), \(a_{1}\), \(a_{2}\), \(\ldots\) modulo \(p\) reduzierte Zahlen sein sollen und auch solche Reihen:
\[\bar{A}=\bar{a}_{0}+\bar{a}_{1}p+\bar{a}_{2}p^{2}+\cdots\]
als \(p\)-adische Zahlen bezeichnen, in denen die Koeffizienten \(\bar{a}\) nicht modulo \(p\) reduzierte, sondern beliebige ganze positive Zahlen sind.

Die ganzen positiven Zahlen:
\[\bar{A}_{0}=\bar{a}_{0},\quad\bar{A}_{1}=\bar{a}_{0},\bar{a}_{1},\quad\bar{A}_{2}=\bar{a}_{0},\bar{a}_{1}\bar{a}_{2},\cdots\]
sollen wieder der nullte, erste, zweite, \(\ldots\) Näherungswert von \(\bar{A}\) für den Bereich von \(p\) heißen. Diese Näherungswerte sind wohldefiniert und eindeutig bestimmt für eine jede nicht reduzierte Darstellung. Es besteht für sie ebenfalls die Gleichung:
\[\bar{A}_{k}=\bar{A}_{k-1}+\bar{a}_{k}p^{k},\]
oder die damit gleichwertige Kongruenz:
\[\bar{A}_{k}\equiv\bar{A}_{k-1} \ModB{\mon{p^{k}}}.\] \NFolio{HN08}{22}Auch die Zahl \(\bar{A}\) ist durch die Reihe ihrer Näherungswerte mit jeder vorgegebenen Genauigkeit bestimmt, und wir können sie deshalb definieren durch die Gleichung:
\[\bar{A}=\lim_{k=\infty}\bar{A}_{k}\quad(p).\]
Zwei reduzierte oder nicht reduzierte Zahlen heißen \Sp{kongruent für den Modul} \(p^{k+1}\), wenn ihre \(k^{\text{ten}}\) Näherungswerte für diesen Modul kongruent sind; sie heißen \Sp{gleich für den Bereich von \(p\)}, wenn sie für jede noch so hohe Potenz von \(p\) als Modul kongruent sind. Sind zwei solche Zahlen einer dritten gleich, so sind sie einander gleich.

Man sieht leicht, daß alle bisher ausgesprochenen Sätze und Definitionen im allgemeinen auch für die nicht reduzierten Darstellungen gültig bleiben. Doch das Rechnen mit den nicht reduzierten Zahlen gewinnt seine sichere Grundlage erst durch den folgenden Satz:

Jede nicht reduzierte \(p\)-adische Zahl
\[\bar{A}=\bar{a}_{0},\bar{a}_{1}\bar{a}_{2}\cdots\quad(p)\]
ist einer und nur einer reduzierten Zahl:
\[A=a_{0},a_{1}a_{2}\cdots\quad(p)\]
gleich.

Daß es \Sp{eine} solche reduzierte Zahl gibt, der \(\bar{A}\) gleich ist, zeigen wir durch das folgende Verfahren: Man bestimme in den sukzessiven Gleichungen:
\[\EqKey{or-eq-447-2}\begin{aligned} \bar{a}_{0}&=a_{0}+p\varepsilon_{1},\\ \varepsilon_{1}+\bar{a}_{1}&=a_{1}+p\varepsilon_{2},\\ \vdots\quad&\quad\vdots\\ \varepsilon_{k}+\bar{a}_{k}&=a_{k}+p\varepsilon_{k+1}\\ \vdots\quad&\quad\vdots \end{aligned}\tag{2}\]
die Größen \(a_{0}\), \(a_{1}\) \(\ldots\) \(a_{k}\) \(\ldots\) als Zahlen der Reihe \(0\), \(1\) \(\cdots\) \(p-1\). Damit sind sie eindeutig definiert, und auch die \(\varepsilon\) ergeben sich als eindeutig bestimmte Zahlen. Multipliziert man diese Gleichungen bzw. mit \(1\), \(p\), \(\ldots\) \(p^{k}\) \(\ldots\) und addiert sie, so heben sich, wenn wir bis zur \((k+1)^{\text{ten}}\) Gleichung gehen, auf beiden Seiten die Glieder mit \(\varepsilon\) weg mit Ausnahme des Gliedes \(p^{k+1}\varepsilon_{k+1}\), und wir erhalten die Gleichung:
\[\bar{a}_{0}+\bar{a}_{1}p+\cdots+\bar{a}_{k}p^{k}=a_{0}+a_{1}p+\cdots+a_{k}p^{k}+\varepsilon_{k+1}p^{k+1},\]
und damit die gesuchte Darstellung, da wir das \(k\) beliebig groß wählen können. Diese Zahl \(a_{0},a_{1}a_{2}\ldots\) ist auch eindeutig bestimmt; denn wäre dieselbe Zahl \(\bar{A}\) zwei reduzierten Zahlen gleich, so müßten diese untereinander gleich sein und dies ist nur möglich, wenn alle ihre Ziffern bzw. übereinstimmen, wenn sie also identisch sind. Hieraus folgt noch sofort der Satz:

\NFolio{HN08}{23}Zwei nicht reduzierte Zahlen sind dann und nur dann gleich, wenn die zugehörigen reduzierten Zahlen identisch sind.

\noindent Die praktische Methode, eine Zahl \(\bar{A}\) auf ihre reduzierte Form zu bringen ist genau die a. S. 9 für abbrechende Reihen gegebene, nur ist hier eben die bei \(a_{0}\) beginnende und von links nach rechts gehende Umformung so weit fortzusetzen, als es der Zweck der jedesmaligen Untersuchung erfordert. So ergibt z. B. eine leichte Rechnung die Richtigkeit der folgenden Gleichung:
\[1,\ 2\ 3\ 4\ 5\ 6\ 7\ 8\ 9\ 10\ 11\ 12\cdots=1,\ 2\ 0\ 2\ 0\ 2\ 0\ 2\ 0\ 2\ 0\ 2\ 0\cdots\quad(3).\]
Als zweites besonders wichtiges Beispiel führe ich die Darstellung der Null für den Bereich von \(p\) an. Es ist nämlich die Zahl
\[O=p,(p-1)(p-1)(p-1)\cdots\quad(p)\]
gleich Null, da sie gleich der Reihe:
\[O=p+p(p-1)+p^{2}(p-1)+\cdots\]
ist, deren Näherungswerte \(O_{k}=p^{k+1}\) mit wachsendem \(k\) durch jede noch so hohe Potenz von \(p\) teilbar, also denen der reduzierten Zahl \(0=0,000\cdots\) kongruent sind. Man sieht an diesem Beispiel, daß man sich bei einer nicht reduzierten Zahl nicht durch die Größe der Koeffizienten täuschen lassen darf; man muß sie vielmehr zunächst auf die reduzierte Form bringen, ehe man sie hinsichtlich ihrer Größe untersucht. Ebenso ist die Reihe:
\[O=0,00\cdots 0p(p-1)\cdots=p^{r}\cdot p+p^{r+1}(p-1)+\cdots\]
gleich Null, da ihre Näherungswerte \(O_{r+k}=p^{r+k}\Sic{89}\) sind, also mit denen der vorigen Reihe übereinstimmen. Allgemein stellt eine Zahl
\[O=\mathrm{o}_{0},\mathrm{o}_{1}\mathrm{o}_{2}\mathrm{o}_{3}\cdots\quad(p)\]
dann und nur dann die Null dar, wenn die zugehörige reduzierte Zahl lauter verschwindende Koeffizienten hat, d. h. wenn für alle Indizes \(k\) die Gleichungen bestehen:
\[\begin{array}{lll} &\mathrm{o}_{0}&=p\varepsilon_{1},\\ \varepsilon_{1}&+\mathrm{o}_{1}&=p\varepsilon_{2},\\ \vdots&&\vdots\\ \varepsilon_{k-1}&+\mathrm{o}_{k-1}&=p\varepsilon^{k}\Sic{90},\\ \hdotsfor{3} \end{array}\]

So ist z. B. die Zahl
\[O=p,(2p-1)(3p-2)(4p-3)(5p-4)\cdots\quad(p)\]
gleich Null, und dasselbe gilt für die Zahl:
\[p^{2},(2p^{2}-2p)(3p^{2}-4p+1)(4p^{2}-6p+2)(5p^{2}-8p+3)\cdots,\]
wie sich nach einer leichten Rechnung ergibt.

\NFolio{HN08}{24}Endlich erweitere ich den Begriff der nicht reduzierten \(p\)-adischen Zahlen dadurch, daß ich auch solche Reihen
\[\EqKey{or-eq-451-3}\bar{a}_{0}+\bar{a}_{1}p+\cdots\tag{3}\]
als \(p\)-adische Zahlen zulasse, deren Koeffizienten \(\bar{a}_{i}\) nur \Sp{modulo \(p\) ganze Zahlen}, nämlich solche positive oder negative rationale Brüche sind, deren Nenner in der reduzierten Form durch \(p\) nicht teilbar sind. Auch für sie gelten die vorher angegebenen Sätze, insbesondere das Hauptresultat, daß jede nicht reduzierte \(p\)-adische Zahl einer einzigen reduzierten gleich ist. Jede modulo \(p\) ganze Zahl \(\bar{a}=\frac{a}{b}\) kann nämlich bekanntlich ebenfalls auf eine einzige Weise in der Form \(\bar{a}=a+p\varepsilon\) geschrieben werden, wo \(a\) eine Zahl der Reihe \(0\) \(1\) \(\ldots\) \(p-1\) und \(\varepsilon=\frac{a'}{b'}\) wieder eine modulo \(p\) ganze Zahl bedeutet. Also ist das Reduktionsverfahren \Go{or-eq-447-2}{(2)} auch auf jede Reihe \Go{or-eq-451-3}{(3)} anwendbar und ergibt eine eindeutig bestimmte reduzierte Zahl.

\Head{\SecKey{B2-s2}\HeadMark{B2-h452}{§ 2. Die Addition, Subtraktion und Multiplikation der p-adischen Zahlen. Folgerungen}§ 2. Die Addition, Subtraktion und Multiplikation der \(p\)-adischen Zahlen. Folgerungen.}
Auf Grund der a. S. 22 gegebenen Definition der Gleichheit zweier \(p\)-adischen Zahlen kann man nun leicht die Summe, die Differenz, das Produkt und den Quotienten solcher Zahlen definieren und zeigen, daß das Resultat einer jeden solchen Operation wieder eine eindeutig bestimmte \(p\)-adische Zahl ist.

Sind
\[A=a_{0},a_{1}a_{2}\cdots,\quad B=b_{0},b_{1}b_{2}\cdots\quad(p)\]
zwei Zahlen unseres Bereiches, so ist nach unserer Definition der Gleichheit
\[C=A+B,\quad D=A-B,\]
wenn für jede noch so hohe Potenz von \(p\) als Modul:
\[\EqKey{or-eq-454-1}C_{i}\equiv A_{i}+B_{i},\quad D_{i}\equiv A_{i}-B_{i} \ModB{\mon{p^{i+1}}}\tag{1}\]
ist. Hiernach sind die Zahlen \(C\) und \(D\) zunächst in der nicht reduzierten Form durch die Gleichungen:
\[\EqKey{or-eq-454-2}\begin{aligned} C&=A+B=(a_{0}+b_{0})+p(a_{1}+b_{1})+\cdots,\\ D&=A-B=(a_{0}-b_{0})+p(a_{1}-b_{1})+\cdots \end{aligned}\tag{2}\]
eindeutig bestimmt, denn für sie sind ja die Kongruenzen \Go{or-eq-454-1}{(1)} für jede noch so hohe Potenz \(p^{k}\) von \(p\) als Modul offenbar erfüllt. Diese Zahlen \Go{or-eq-454-2}{(2)} kann man nach der a. S. 9 angegebenen Vorschrift dadurch auf ihre reduzierte Form bringen, daß man sie durch die ihnen gleichen Zahlen
\[\begin{aligned} C&=A+B=(a_{0}+b_{0}-p\varepsilon_{1})+p(a_{1}+\varepsilon_{1}+b_{1}-p\varepsilon_{2})+\cdots,\\ D&=A-B=(a_{0}-b_{0}+p\varepsilon_{1}')+p(a_{1}-\varepsilon_{1}'-b_{1}+p\varepsilon_{2}')+\cdots \end{aligned}\tag{2a}\] \NFolio{HN08}{25}ersetzt und die noch willkürlich bleibenden ganzen Zahlen \(\varepsilon_{i}\) und \(\varepsilon_{i}'\) so bestimmt, daß die dann sich ergebenden Koeffizienten von \(1\), \(p\), \(p^{2}\), \(\ldots\) modulo \(p\) reduzierte Zahlen werden, was sich immer auf eine einzige Weise erreichen läßt.

Die Definitionen der Summe und Differenz lassen sich auch durch die folgenden Gleichungen ausdrücken:
\[A\pm B=\lim_{k=\infty}(A_{k}\pm B_{k}),\tag{3}\]
welche deutlich erkennen lassen, daß man zur Bildung der Summe und Differenz zweier Zahlen nur die früheren Regeln für das Rechnen mit ganzen positiven Zahlen anzuwenden hat. Dies zeigt auch das folgende Beispiel:
\[\begin{array}{rl} & 2,\overline{1314}1314\ldots \\ + & 3,\overline{3130}3130\ldots \\ \cline{2-2} & 0,00000000\ldots, \end{array}\quad(5)\]
wo der Strich über den vier ersten Ziffern andeutet, daß beide Summanden je eine viergliedrige Periode haben. Die Summe der beiden Zahlen ist mithin gleich Null; wenn wir also die eine mit \(A\), die andere mit \(A'\) bezeichnen, so besteht die Gleichung:
\[A+A'=0\quad(5)\]
d. h. es ist \(A'\) gleich \(-A\).

Zur Erläuterung der Subtraktion diene das folgende Beispiel:
\[\begin{array}{rl} & 0,\overline{012}012012012012\ldots \\ - & 0,\overline{2102}21022102210\ldots \\ \cline{2-2} & 0,\overline{121110022100121}\Sic{91}\ldots; \end{array}\quad(3)\]
es werde beiläufig bemerkt, daß in diesem Falle auch die Differenz periodisch wird und ihre Periode \(3\cdot 4=12\) Ziffern enthält. Man kann die Subtraktion in dieser Weise nicht direkt ausführen, wenn der Minuendus eine geringere Anzahl Ziffern als der Subtrahendus besitzt. In diesem Falle hat man zu dem Minuendus die Zahl:
\[0,00\ldots 0p(p-1)(p-1)\cdots\quad(p)\]
zu addieren, die ja nach der Bemerkung a. S. 23 gleich Null ist, und zwar wählt man die Anzahl der Ziffern \(0\) von vornherein so, daß die Ziffer \(p\) gerade an die Stelle kommt, von welcher im Minuendus eine Einheit geborgt werden müßte, während dieser nur noch Nullen enthält. Auf diese Weise erhält man die späteren Ziffern ohne weitere Umformung sofort in der reduzierten Form. So ergibt sich z. B.:
\NFolio{HN08}{26}\[\begin{array}{rrrrrrrrrrrrrrrrrl} & & & & & & & & & & & & 5 & 4 & 4 & \ldots & & \\ & 2, & 3 & 1 & .2 & .4 & .0 & .0 & .1 & 0 & 0 & 0 & 0 & 0 & 0 & \ldots & & \\ - & 1, & 2 & 3 & 4 & 4 & 4 & 3 & 0 & 0 & 0 & \overline{3} & \overline{4} & 3 & 4 & \ldots & & \\ \cline{2-18} & 1, & 1 & 3 & 2 & 4 & 0 & 1 & 0 & 0 & 0 & 2 & 0 & \overline{1} & \overline{0} & \overline{1} & \overline{0} & \ldots. \end{array}\quad(5)\]

Eine \(p\)-adische Zahl \(C\) ist gleich dem Produkte zweier anderer Zahlen \(A\) und \(B\), wenn für jede noch so hohe Potenz von \(p\) als Modul
\[\EqKey{or-eq-457-4}C_{k}\equiv A_{k}B_{k} \ModB{\mon{p^{k+1}}}\tag{4}\]
ist. Hieraus folgt sofort, daß es eine und nur eine Zahl \(C\) gibt, für welche die Gleichung
\[C=AB=(a_{0}+a_{1}p+a_{2}p^{2}+\cdots)(b_{0}+b_{1}p+b_{2}p^{2}+\cdots)\]
erfüllt ist, und daß dieses die Zahl:
\[\begin{aligned} C=a_{0}b_{0}&+(a_{0}b_{1}+a_{1}b_{0})p+(a_{0}b_{2}+a_{1}b_{1}+a_{2}b_{0})p^{2}+\cdots\\ &+(a_{0}b_{k}+a_{1}b_{k-1}+\cdots+a_{k}b_{0})p^{k}+\cdots \end{aligned}\tag{4a}\]
ist, die dann nur noch auf ihre reduzierte Form gebracht werden muß. Bildet man nämlich die Näherungswerte:
\[C_{k}\text{ und }A_{k}B_{k}\]
und läßt in dem Produkte rechts alle Potenzen von \(p\) fort, deren Exponenten größer als \(k\) sind, so ergibt sich in der Tat die obige Kongruenz \Go{or-eq-457-4}{(4)} und damit der Beweis unseres Satzes. Auch die Definitionsgleichung des Produktes können wir mit Hilfe der Näherungswerte in der Form schreiben:
\[AB=\lim_{k=\infty}(A_{k}B_{k})\quad(p).\]
Es ist also auch die Multiplikation von zwei unbegrenzten Reihen \(A\) und \(B\) genau nach der a. S. 10 angegebenen Vorschrift für die Multiplikation von zwei ganzen Zahlen auszuführen; will man das Produkt \(C\) nur bis zum Näherungswerte \(C_{k}\) haben, so hat man die Multiplikation bei der \(k^{\text{ten}}\) Stelle abzubrechen, genau wie bei der abgekürzten Multiplikation der Dezimalbrüche. Hier ist die Rechnung aber noch einfacher, weil die Abschätzung der \((k+1)^{\text{ten}}\) Stelle unnötig ist. Das folgende Produkt wollen wir bis zur \(10^{\text{ten}}\) Stelle genau berechnen:
\NFolio{HN08}{27}\[\begin{array}{rrrrrrrrrrrl} 0, & \overline{1} & \overline{2} & \overline{3} & 1 & 2 & 3 & 1 & 2 & 3 & 1 & \ldots \\ 0, & 0 & 0 & \overline{2} & \overline{1} & 2 & 1 & 2 & 1 & 2 & 1 & \ldots \\ \hline 0, & 0 & 0 & 0 & 2 & 4 & 6 & 2 & 4 & 6 & 2 & \\ & & & & & 1 & 2 & 3 & 1 & 2 & 3 & \\ & & & & & & 2 & 4 & 6 & 2 & 4 & \\ & & & & & & & 1 & 2 & 3 & 1 & \\ & & & & & & & & 2 & 4 & 6 & \\ & & & & & & & & & 1 & 2 & \\ & & & & & & & & & & 2 & \\ & & & & & & 1 & 2 & 2 & 3 & 4 & \\ \hline 0, & 0 & 0 & 0 & 2 & 0 & 1 & 2 & 2 & 1 & 4 & \ldots. \end{array}\quad(5)\]

Aus den bisher abgeleiteten Resultaten ziehen wir noch einige Folgerungen. Zunächst ist klar, daß für die von uns definierten elementaren Operationen das kommutative und assoziative Gesetz der Addition und Multiplikation, sowie das distributive Gesetz für die Verknüpfung der Addition und Multiplikation gelten, d. h. es bestehen die folgenden Gleichungen:
\[\begin{gathered} A+B=B+A,\quad A+(B+C)=(A+B)+C,\\ AB=BA,\quad A(BC)=(AB)C,\\ A(B+C)=AB+AC. \end{gathered}\]
Ferner erkennt man unmittelbar, daß die drei Fundamentalsätze bestehen bleiben:

Gleiches zu Gleichem addiert gibt Gleiches.

Gleiches von Gleichem subtrahiert gibt Gleiches.

Gleiches mit Gleichem multipliziert gibt Gleiches.

Folgerung 1. Jede \(p\)-adische Zahl läßt sich auf eine einzige Weise in der Form
\[A=p^{\alpha}E\]
darstellen, wenn \(\alpha\) die Ordnungszahl von \(A\) und \(E\) eine Einheit ist. Denn nach der Definition des Produktes ist ja:
\[A=a_{\alpha}p^{\alpha}+a_{\alpha+1}p^{\alpha+1}+\cdots=p^{\alpha}(a_{\alpha}+a_{\alpha+1}p^{\alpha+1}\Sic{92}+\cdots),\]
wo der zweite Faktor wirklich eine Einheit ist. Auch hier soll die Potenz \(p^{\alpha}\) \Sp{der absolute Betrag von \(A\)} genannt und durch \(|A|\) bezeichnet werden.

Folgerung 2. Das Produkt zweier Einheiten ist wieder eine Einheit.

Aus der Gleichung:
\[EE'=(e_{0}+e_{1}p+\cdots)(e_{0}'+e_{1}'p+\cdots)=e_{0}e_{0}'+(e_{0}e_{1}'+e_{1}e_{0}')p+\cdots\]
folgt nämlich sofort, daß das Anfangsglied \(e_{0}e_{0}'\) von \(EE'\) nicht durch \(p\) teilbar sein kann, wenn für die Anfangsglieder von \(E\) und \(E'\) das Gleiche gilt.

\NFolio{HN08}{28}Folgerung 3. Die Ordnungszahl eines Produktes ist stets gleich der Summe der Ordnungszahlen seiner Faktoren.

Ist nämlich
\[A=p^{\alpha}E,\quad B=p^{\beta}E',\]
so ist in der Tat:
\[AB=p^{\alpha+\beta}EE'=p^{\alpha+\beta}\overline{E}\]
wo \(\overline{E}\) wieder eine Einheit ist.

Folgerung 4. Das Produkt zweier oder mehrerer Zahlen ist dann und nur dann gleich Null, wenn mindestens einer der Faktoren Null ist.

Sind nämlich z. B. in dem Produkte \(AB\) beide Faktoren nicht Null, ist also \(A=p^{\alpha}E\) und \(B=p^{\beta}E'\), so ist ihr Produkt gleich \(p^{\alpha+\beta}\overline{E}\), also sicher nicht gleich Null.

Folgerung 5. Jede Zahl unseres Bereiches kann als Summe einer positiven ganzen und einer für den Bereich von \(p\) beliebig kleinen Zahl dargestellt werden.

Ist nämlich \(A\) eine beliebige \(p\)-adische Zahl und \(A_{k}\) ihr \(k^{\text{ter}}\) Näherungswert, so ist für jeden noch so großen Wert von \(k\):
\[\begin{aligned} A&=A_{k}+p^{k+1}(a_{k+1}+a_{k+2}p+\cdots)\\ &=A_{k}+\bar{A}_{k} \end{aligned}\]
und \(\bar{A}_{k}\) ist mindestens von der Ordnung \((k+1)\), kann also in der Tat durch Vergrößerung von \(k\) beliebig klein gemacht werden.

Ist \(n\) eine beliebige zusammengesetzte ganze Zahl, so könnte man jede ganze positive Zahl \(A\) auch im \(n\)-adischen Zahlensysteme d. h. in der Form:
\[A=a_{0}+a_{1}n+a_{2}n^{2}+\cdots+a_{k}n^{k}=a_{0},a_{1}a_{2}\cdots a_{k}\quad(n)\]
darstellen und den Bereich alsdann durch Adjunktion der nicht abbrechenden \(n\)-adischen Zahlen
\[B=b_{0}+b_{1}n+\cdots+b_{k}n^{k}+\cdots=b_{0},b_{1}\cdots b_{k}\cdots\quad(n)\]
erweitern. Würde man dann die Gleichheit zweier solchen Zahlen und auf dieser Grundlage die elementaren Rechenoperationen so definieren, daß sie für die abbrechenden Reihen gültig bleiben, so würde man ebenfalls zu einer vollkommen konsequenten Arithmetik gelangen, bei welcher aber der soeben als Folgerung 4 bewiesene Fundamentalsatz nicht richtig zu sein brauchte. So ist z. B. für die Grundzahl Zehn das Produkt der beiden Zahlen:
\[A=5,213023\cdots\text{ und }B=2,110100\cdots\]
gleich Null, wie die folgende einfache Rechnung lehrt:
\NFolio{HN08}{29}\[\begin{array}{rrrrrrrl} 5, & 2 & 1 & 3 & 0 & 2 & 3 & \ldots \\ 2, & 1 & 1 & 0 & 1 & 0 & 0 & \ldots \\ \hline 10, & 4 & 2 & 6 & 0 & 4 & 6 & \ldots \\ & 5 & 2 & 1 & 3 & 0 & 2 & \ldots \\ & & 5 & 2 & 1 & 3 & 0 & \ldots \\ & & & & 5 & 2 & 1 & \ldots \\ \hline 0, & 0 & 0 & 0 & 0 & 0 & 0 & \ldots. \end{array}\]
Der Grund dieser merkwürdigen Tatsache ist der: Von den beiden Zahlen:
\[\begin{aligned} A&=5,213023\cdots=5+2\cdot 10+1\cdot 10^{2}+\cdots,\\ B&=2,110100\cdots=2+1\cdot 10+1\cdot 10^{2}+\cdots \end{aligned}\]
ist die erste, als nicht reduzierte pentadische Zahl betrachtet, gleich Null, die zweite ist ebenfalls Null, wenn man sie als nicht reduzierte dyadische Zahl schreibt; dies ergibt sich unmittelbar aus der Darstellung:
\[\EqKey{or-eq-471-5}\begin{aligned} A&=5+(2\cdot 2)\cdot 5+(1\cdot 2^{2})\cdot 5^{2}+(3\cdot 2^{3})\cdot 5^{3}+(0\cdot 2^{4})\cdot 5^{4}+(2\cdot 2^{5})\cdot 5^{5}+\cdots,\\ B&=2+(1\cdot 5)\cdot 2+(1\cdot 5^{2})\cdot 2^{2}+(0\cdot 5^{3})\cdot 2^{3}+(1\cdot 5^{4})\cdot 2^{4}+(0\cdot 5^{5})\cdot 2^{5}+\cdots. \end{aligned}\tag{5}\]
Also ist das Produkt \(AB\) nach dem soeben bewiesenen Satze für den Bereich der beiden Zahlen \(2\) und \(5\) gleich Null, und hieraus folgt leicht, daß dasselbe auch für den Bereich von \(10\) der Fall ist\Fn{Aus der Darstellung \Go{or-eq-471-5}{(5)} ergibt sich auch, wie die weiteren Ziffern von \(A\) und \(B\) gewählt werden müssen, damit die Gleichung \(AB=0\) \((10)\) mit einer beliebig vorgegebenen Genauigkeit erfüllt ist.}.

Da nun der in der vierten Folgerung für die \(p\)-adischen Zahlen bewiesene Satz das Fundament der gesamten Arithmetik ist, so würde die Hinzunahme der allgemeineren \(n\)-adischen Zahlen, für welche dieser Satz nicht mehr allgemein gilt, die Untersuchung zunächst wesentlich erschweren; aus diesem Grunde werden in der Folge nur die \(p\)-adischen Zahlen untersucht werden, deren Grundzahl eine Primzahl ist.

\Head{\SecKey{B2-s3}\HeadMark{B2-h473}{§ 3. Die Division. Die ganzen und die gebrochenen p-adischen Zahlen}§ 3. Die Division. Die ganzen und die gebrochenen \(p\)-adischen Zahlen.}
Unter dem Quotienten \(\frac{A}{B}\) zweier \(p\)-adischen Zahlen \(A\) und \(B\) verstehe ich eine Zahl \(C\), welche der Gleichung
\[\EqKey{or-eq-474-1}BC=A\quad(p)\tag{1}\]
genügt. Den Fall \(B=0\) schließen wir von vornherein aus, da er wegen der für jeden Wert von \(C\) bestehenden Gleichung \(0\cdot C=0\) nicht zu bestimmten Resultaten führen kann. Ist zunächst der Nenner \(B\) eine Einheit, so ist \(C\) als eine Zahl unseres Bereiches eindeutig bestimmt. Sind nämlich
\[A=a_{0},a_{1}a_{2}\cdots\text{ und }B=b_{0},b_{1}b_{2}\cdots\] \NFolio{HN08}{30}beliebig gegeben, so bestimmen sich die noch unbekannten Ziffern der Zahl
\[C=c_{0},c_{1}c_{2}\cdots\quad(p)\]
aus der Gleichung:
\[\EqKey{or-eq-474-2}b_{0}c_{0}+(b_{0}c_{1}+b_{1}c_{0})p+(b_{0}c_{2}+b_{1}c_{1}+b_{2}c_{0})p^{2}+\cdots=a_{0}+a_{1}p+a_{2}p^{2}+\cdots.\tag{2}\]

Durch die Auflösung der Gleichungen:
\[\begin{array}{ll} b_{0}c_{0}&=a_{0}\\ b_{1}c_{0}+b_{0}c_{1}&=a_{1}\\ b_{2}c_{0}+b_{1}c_{1}+b_{0}c_{2}&=a_{2}\\ \hdotsfor{2} \end{array}\]
nach den unbekannten Koeffizienten \(c_{0}\), \(c_{1}\), \(c_{2}\) \(\ldots\) bestimmen sich diese bekanntlich eindeutig:
\[c_{0}=\frac{a_{0}}{b_{0}},\quad c_{1}=\frac{a_{1}b_{0}-a_{0}b_{1}}{b_{0}^{2}},\quad c_{2}=\frac{a_{0}b_{1}^{2}-a_{0}b_{0}b_{2}-a_{1}b_{0}b_{1}+a_{2}b_{0}^{2}}{b_{0}^{3}},\cdots,\]
und da die Nenner dieser rationalen Brüche \(p\) nicht enthalten, weil sie stets Potenzen von \(b_{0}\) sind, so sind alle diese Brüche modulo \(p\) ganz, d. h. die so sich ergebende Zahl:
\[C=\frac{A}{B}=c_{0}+c_{1}p+c_{2}p^{2}+\cdots\]
ist in dem a. S. 24 präzisierten allgemeineren Sinne eine nicht reduzierte \(p\)-adische Zahl, welche dann in die ihr gleiche eindeutig bestimmte reduzierte \(p\)-adische Zahl übergeführt werden müßte.

Will man aber jenen Quotienten \(C\) direkt in der reduzierten Form darstellen, so führt die folgende Überlegung am einfachsten zum Ziele: Schreibt man die rechte Seite der Gleichung \Go{or-eq-474-2}{(2)} in der nicht reduzierten Form:
\[(a_{0}+p\varepsilon_{1})+(a_{1}-\varepsilon_{1}+p\varepsilon_{2})p+(a_{2}-\varepsilon_{2}+p\varepsilon_{3})p^{2}+\cdots,\]
so kann man die modulo \(p\) reduzierten Zahlen \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) und die ganzen Zahlen \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\), \(\ldots\) auf eine einzige Weise so bestimmen, daß die Koeffizienten von \(1\), \(p\), \(p^{2}\), \(\ldots\) auf beiden Seiten gleich werden, d. h. daß die Gleichungen erfüllt sind:
\[\begin{array}{rlll} b_{0}c_{0}&=a_{0}&&+p\varepsilon_{1}\\ b_{0}c_{1}+b_{1}c_{0}&=a_{1}&-\varepsilon_{1}&+p\varepsilon_{2}\\ b_{0}c_{2}+b_{1}c_{1}+b_{2}c_{0}&=a_{2}&-\varepsilon_{2}&+p\varepsilon_{3}\\ \hdotsfor{4} \end{array}\tag{3}\]
In der Tat erhält man ja durch Auflösung dieses Systems von Gleichungen:
\NFolio{HN08}{31}\[\EqKey{or-eq-476-3a}\begin{aligned} c_{0}&=\frac{a_{0}+p\varepsilon_{1}}{b_{0}},\\ c_{1}&=\frac{a_{1}-\varepsilon_{1}+p\varepsilon_{2}-b_{1}c_{0}}{b_{0}},\\ c_{2}&=\frac{a_{2}-\varepsilon_{2}+p\varepsilon_{3}-(b_{1}c_{1}+b_{2}c_{0})}{b_{0}},\\ &\ldots, \end{aligned}\tag{3a}\]
und da \(b_{0}\) von Null verschieden und durch \(p\) nicht teilbar ist, so kann man \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\), \(\ldots\) stets ganzzahlig so bestimmen, daß der erste, zweite, \(\ldots\) Bruch eine ganze modulo \(p\) reduzierte Zahl ist. Man kann nämlich allgemein \(c_{i}\) in \Go{or-eq-476-3a}{(3a)} in der Form schreiben:
\[\EqKey{or-eq-476-3b}c_{i}=\frac{\alpha_{i}+p\varepsilon_{i+1}}{b_{0}}\tag{3b}\]
wo \(\alpha_{i}\) aus gegebenen Größen und den schon vor \(c_{i}\) berechneten Zahlen \(c_{0}\), \(\ldots\) \(c_{i-1}\), \(\varepsilon_{1}\), \(\ldots\) \(\varepsilon_{i}\) zusammengesetzt, also bekannt ist, sobald die früheren Gleichungen aufgelöst sind. Da aber \(b_{0}\) und \(p\) teilerfremd sind, so kann man bekanntlich durch das sogenannte Euklidische Verfahren zur Bestimmung des größten gemeinschaftlichen Teilers, zwei Multiplikatoren \(c\) und \(\varepsilon\) so bestimmen, daß
\[cb_{0}-\varepsilon p=1\]
ist; multipliziert man diese Gleichung noch mit \(\alpha_{i}\) und setzt:
\[c\alpha_{i}=\bar{c}_{i},\quad\varepsilon\alpha_{i}=\bar{\varepsilon}_{i+1},\]
so ergibt sich:
\[\EqKey{or-eq-476-3c}\bar{c}_{i}b_{0}-\bar{\varepsilon}_{i+1}p=\alpha_{i}.\tag{3c}\]
Schreibt man endlich die Gleichung \Go{or-eq-476-3c}{(3c)} in der Form:
\[(\bar{c}_{i}-\varrho p)b_{0}-(\bar{\varepsilon}_{i+1}-\varrho b_{0})p=c_{i}b_{0}-\varepsilon_{i+1}p=\alpha_{i},\tag{3d}\]
so kann man noch den Multiplikator \(\varrho\) eindeutig so bestimmen, daß \(\bar{c}_{i}-\varrho p=c_{i}\) modulo \(p\) reduziert wird, und damit ist dann die obige Gleichung \Go{or-eq-476-3b}{(3b)} vollständig gelöst, d. h. \(c_{i}\) und \(\varepsilon_{i+1}\) den gestellten Bedingungen gemäß bestimmt.

Es gibt also stets eine Zahl \(C\), welche der Gleichung \Go{or-eq-474-1}{(1)} genügt. Man erkennt aber auch leicht, daß es nur \Sp{eine} solche Zahl geben kann. Existierte nämlich noch eine Zahl \(C'\) unseres Bereiches, welche der Gleichung \Go{or-eq-474-1}{(1)} genügt, so würde ja:
\[BC=BC'=A\quad(p)\]
sein, und hieraus folgert man sofort:
\[BC-BC'=B(C-C')=0\quad(p).\]
Da nun \(B\) nach Voraussetzung von Null verschieden ist, so muß
\[C-C'=0\text{ oder }C=C'\quad(p)\]
sein.

\NFolio{HN08}{32}Die praktische Ausführung der Division geschieht genau so wie bei Dezimalbrüchen; nur muß auch hier die Operation bei den Anfangsgliedern \(a_{0}\) und \(b_{0}\) beginnen und dann sukzessive von links nach rechts fortgeführt werden. Um die Division von \(a_{0},a_{1}a_{2}\ldots\) durch \(b_{0},b_{1}b_{2}\ldots\) durchzuführen, dividiere man zunächst \(a_{0}\) durch \(b_{0}\), d. h. man bestimme, am leichtesten durch Probieren, die reduzierte Zahl \(c_{0}\), für welche \(b_{0}c_{0}\equiv a_{0} \ModB{\mon{p}}\) ist, bilde dann die Differenz \(A-Bc_{0}\) oder ausgeführt:
\[\begin{array}{rcccl} & a_{0}, & a_{1} & a_{2} & \ldots \\ - & b_{0}c_{0}, & b_{1}c_{0} & b_{2}c_{0} & \ldots \\ \cline{2-5} & 0, & a_{1}' & a_{2}' & \ldots, \end{array}\quad(p)\]
und behandle diese Differenz dann genau in derselben Weise weiter. So ist z. B. für die Grundzahl \(5\):
\[\begin{array}{llllllllllll} 3, & 1 & 2 & \multicolumn{9}{l}{:4,21=2,\overline{4220}\ \overline{4220}\ldots\quad(5)} \\ 3 & 0 & 3 & & & & & & & & & \\ \cline{1-5} & 1 & 4 & 4 & 4 & \ldots & & & & & & \\ & 1 & 1 & 1 & 1 & & & & & & & \\ \cline{2-6} & & 3 & 3 & 3 & 4 & 4 & \ldots & & & & \\ & & 3 & 0 & 3 & & & & & & & \\ \cline{3-7} & & & 3 & 0 & 4 & 4 & \ldots & & & & \\ & & & 3 & 0 & 3 & & & & & & \\ \cline{4-9} & & & & 0 & 1 & 4 & 4 & 4 & \ldots & & \\ & & & & & 1 & 1 & 1 & 1 & & & \\ \cline{5-11} & & & & & & 3 & 3 & 3 & 4 & 4 & \ldots \\ & & & & & & \multicolumn{6}{l}{\ldots,} \end{array}\]
und man sieht, wie beiläufig bemerkt werden mag, daß dieser Quotient periodisch ist.

Aus der Gleichung \(BC=A\) folgt unmittelbar, daß der Quotient \(C=\frac{A}{B}\) eine Einheit ist, wenn auch der Zähler eine solche ist. Es gilt also der Satz:

Das Produkt und der Quotient zweier Einheiten ist wieder eine Einheit.

Sind dagegen \(A\) und \(B\) keine Einheiten, ist also etwa:
\[A=p^{\alpha}E,\quad B=p^{\beta}E'\]
und definiert man den Quotienten \(\frac{A}{B}\) wieder durch die Gleichung \Go{or-eq-474-1}{(1)}, so ergibt sich jetzt, daß die Gleichung
\[BC=A\] \NFolio{HN08}{33}oder
\[p^{\beta}E'C=p^{\alpha}E\]
durch
\[C=p^{\alpha-\beta}\frac{E}{E'}\]
erfüllt wird. Ist die Ordnung \(\beta\) des Nenners nicht größer als die des Zählers, so findet sich also der Quotient zweier Zahlen \(A\) und \(B\) auch dann noch in unserem Bereiche, wenn der Nenner keine Einheit ist. Ist aber \(\beta>\alpha\), so gibt es dann und nur dann eine Größe, welche gleich \(\frac{A}{B}\) ist, wenn wir auch Zahlen von negativer Ordnung, d. h. Größen von der Form
\[D=\frac{d_{-\varrho}}{p^{\varrho}}+\frac{d_{-(\varrho-1)}}{p^{\varrho-1}}+\cdots+\frac{d_{-1}}{p}+d_{0}+d_{1}p+d_{2}p^{2}+\cdots\tag{4}\]
unserem Bereiche adjungieren, deren Koeffizienten wieder modulo \(p\) reduzierte ganze Zahlen sind.

Wir wollen dies tun und alle bisher eingeführten Begriffe auf diese neue Klasse von Zahlen übertragen. Sie besitzen also eine negative Ordnungszahl, und wir können sie in der Form:
\[D=p^{-\varrho}E\tag{4a}\]
schreiben, wo \(E\) wieder eine Einheit und \(\varrho\) eine ganze positive Zahl ist. Auch sie wollen wir abgekürzt in der Form:
\[\EqKey{or-eq-482-4b}D=d_{-\varrho}d_{-(\varrho-1)}\cdots d_{-1}d_{0},d_{1}d_{2}\cdots\quad(p)\tag{4b}\]
schreiben, und sie ebenfalls \(p\)-adische Zahlen nennen. Wir nennen diese aber \Sp{gebrochene \(p\)-adische Zahlen}, während die bisher allein betrachteten Größen
\[A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots=a_{0},a_{1}a_{2}\ldots\]
\Sp{ganze \(p\)-adische Zahlen} heißen sollen. Die gebrochenen \(p\)-adischen Zahlen unterscheiden sich also nur dadurch von den ganzen, daß sie mehr als eine Ziffer links vom Komma haben. Jede ganze Zahl kann in der Form einer gebrochenen Zahl geschrieben werden, indem man eine beliebige Anzahl von Nullen links vom Komma hinzufügt, d. h.
\[A=00\cdots a_{0},a_{1}a_{2}\cdots\]
setzt.

Wir wollen die rationalen Brüche:
\NFolio{HN08}{34}\[\begin{aligned} D_{-\varrho} &= d_{-\varrho}\, 0\cdots \quad 0,00\cdots = \frac{d_{-\varrho}}{p^{\varrho}}, \\ D_{-(\varrho-1)} &= d_{-\varrho} d_{-(\varrho-1)} 0\cdots 0,00\cdots = \frac{d_{-\varrho}}{p^{\varrho}}+\frac{d_{-(\varrho-1)}}{p^{\varrho-1}}, \\ \vdots \quad & \quad \vdots \\ D_{0} &= d_{-\varrho} d_{-(\varrho-1)}\cdots d_{0},00\cdots = \frac{d_{-\varrho}}{p^{\varrho}}+\frac{d_{-(\varrho-1)}}{p^{\varrho-1}}+\cdots+d_{0}, \\ D_{1} &= d_{-\varrho} d_{-(\varrho-1)}\cdots d_{0}, d_{1} 0\cdots = \frac{d_{-\varrho}}{p^{\varrho}}+\frac{d_{-(\varrho-1)}}{p^{\varrho-1}}+\cdots+d_{0}+d_{1}p, \\ \vdots \quad & \quad \vdots \quad \quad \vdots \end{aligned} \tag{5}\]
welche man durch Fortlassung aller bzw. auf \(d_{-\varrho}\), \(d_{-(\varrho-1)}\) \(\ldots\) folgenden Ziffern in der Gleichung \Go{or-eq-482-4b}{(4b)} für \(D\) erhält, als die Näherungswerte \((-\varrho)^{\text{ter}}\), \(-(\varrho-1)^{\text{ter}}\) \(\ldots\) Ordnung von der gebrochenen \(p\)-adischen Zahl \(D\) bezeichnen. Dieselben bilden eine wohldefinierte Reihe rationaler Brüche mit dem Nenner \(p^{\varrho}\), welche für jedes positive oder negative \(k\) durch die Gleichung:
\[D_{k}=D_{k-1}+d_{k}\cdot p^{k} \quad (k=-(\varrho-1), -(\varrho-2), \cdots)\]
miteinander zusammenhängen. Auch jetzt gilt also für jedes noch so große \(k\) eine Gleichung:
\[D=D_{k}+p^{k+1}\overline{D}_{k} \quad (p),\]
wo \(p^{k+1}\overline{D}_{k}\) eine Zahl ist, deren Ordnung mindestens gleich \((k+1)\) ist. Es gilt also für die gebrochenen Zahlen unseres Bereiches der Satz:

Eine gebrochene \(p\)-adische Zahl ist zwar selbst im allgemeinen kein positiver rationaler Bruch, sie wird aber mit jeder vorgegebenen Genauigkeit durch einen positiven rationalen Bruch dargestellt, und zwar ist der Nenner genau \(p^{\varrho}\), wenn diese Zahl die Ordnung \(-\varrho\) besitzt. Auch hier gilt also die Gleichung:
\[D=\lim_{k=\infty} D_{k}. \tag{6}\]

Wir wollen den \((-1)^{\text{ten}}\) Näherungswert einer gebrochenen Zahl:
\[\begin{aligned} D_{-1} &= d_{-\varrho} d_{-(\varrho-1)}\cdots d_{-1} 0,00\cdots \\ &= \frac{d_{-\varrho}}{p^{\varrho}}+\frac{d_{-(\varrho-1)}}{p^{\varrho-1}}+\cdots+\frac{d_{-1}}{p}, \end{aligned} \tag{7}\]
d. h. die Summe der mit negativen Potenzen von \(p\) multiplizierten Glieder „\Sp{den Hauptteil von \(D\) für den Bereich von \(p\)}“ nennen; dieser Hauptteil ist für alle ganzen Zahlen Null, für die gebrochenen ein positiver echter Bruch, und aus der Gleichung:
\NFolio{HN08}{35}\[D=D_{-1}+d_{0}, d_{1}d_{2}\cdots\]
folgt, daß jede gebrochene Zahl unseres Bereiches gleich ihrem Hauptteil vermehrt um eine ganze Zahl ist.

Auch zwei gebrochene Zahlen \(D\) und \(D'\) heißen \Sp{kongruent für den Modul} \(p^{k+1}\), wenn ihre \(k^{\text{ten}}\) Näherungswerte \(D_{k}\) und \(D_{k}'\) einander gleich sind, und zwar soll diese Definition sowohl für positive wie für negative Werte des Exponenten \(k\) gelten. Aus den unter der Voraussetzung \(D_{k}=D_{k}'\) bestehenden Gleichungen
\[D=D_{k}+p^{k+1}\overline{D}_{k}, \quad D'=D_{k}+p^{k+1}\overline{D}_{k}'\]
folgt sofort durch Subtraktion:
\[D-D'=p^{k+1}(\overline{D}_{k}-\overline{D}_{k}').\]

Zwei gebrochene Zahlen sind also dann und nur dann modulo \(p^{k+1}\) kongruent, wenn ihre Differenz ein ganzes Vielfaches von \(p^{k+1}\) oder durch \(p^{k+1}\) teilbar ist.

So sind zum Beispiel für den Bereich von \(5\) die beiden Zahlen:
\[D=3210,2 \text{ und } D'=3222,\overline{431}\,431\cdots\]
einander modulo \(\frac{1}{5}\) kongruent, denn es ist:
\[\begin{aligned} D &= 3200,00\cdots+\left(\frac{1}{5}+2\cdot 5\right), \quad (5) \\ D' &= 3200,00\cdots+\left(\frac{2}{5}+2+4\cdot 5+3\cdot 5^{2}+\cdots\right) \quad (5), \end{aligned}\]
und ihre Differenz ist wirklich ein ganzes Vielfaches von \(\frac{1}{5}\), wie auch die Ausführung der Subtraktion lehrt:
\[\begin{array}{rl} & \phantom{3210,2}{\scriptstyle 54444} \\ & 3210,2 \\ - & 3222,431431\cdots \\ \hline & \phantom{32}42,213013\ldots. \end{array}\]

Wir weisen noch darauf hin, daß die gebrochenen Zahlen unseres Bereiches nicht übereinstimmen mit den gebrochenen Zahlen der gewöhnlichen Zahlenlehre. Denn wir nennen hier eine Zahl gebrochen oder ganz, für den Bereich von \(p\), je nachdem sie von negativer Ordnung ist oder nicht, oder was dasselbe ist, je nachdem ihre Näherungswerte negative Potenzen von \(p\) enthalten oder nicht. Ein rationaler reduzierter Bruch \(\frac{A}{B}\) ist also für den Bereich von \(p\) gebrochen oder ganz, je nachdem sein Nenner durch \(p\) teilbar ist oder nicht.

Wir wollen jetzt die Gesamtheit aller ganzen und gebrochenen \(p\)-adischen Zahlen den zu \(p\) \Sp{gehörigen Zahlkörper} nennen und ihn durch \(K(p)\) bezeichnen.

\NFolio{HN08}{36}Dann folgt aus den bis jetzt durchgeführten Betrachtungen, daß dieser Bereich \(K(p)\) so groß ist, daß in ihm die vier elementaren Rechenoperationen der Addition, Subtraktion, Multiplikation und Division unbeschränkt ausgeführt werden können, die letzte allerdings nur unter der selbstverständlichen Bedingung, daß der Divisor von Null verschieden ist. Die einfachen Regeln für die Ausführung dieser Operationen bleiben auch für die gebrochenen Zahlen unverändert bestehen; nur muß man bei der Multiplikation und Division mit Zahlen von positiver oder negativer Ordnung das Komma um so viel Stellen nach rechts oder nach links verschieben, als die Ordnungszahl des Multiplikators oder Divisors Einheiten enthält.

Für die Division wollen wir noch einige weitere Bemerkungen anfügen: Ist der Divisor \(B=p^{\beta}E'\) keine Einheit, so dividiert man zunächst durch \(E'\) und multipliziert das so erhaltene Resultat noch mit \(p^{-\beta}\), wodurch man den gesuchten Quotienten \(\frac{A}{B}\) erhält.

Wie bei der Addition, Subtraktion und Multiplikation können wir auch bei der Division den Quotienten als den Grenzwert der aus den Näherungswerten gebildeten Brüche definieren, d. h.
\[\frac{A}{B}=\lim_{k=\infty}\left(\frac{A_{k}}{B_{k}}\right) \quad (p)\]
setzen. Ist nämlich \(C=\frac{A}{B}\), also \(A=BC\), so ergibt sich durch Übergang zu den Näherungswerten für jedes \(k\) die Kongruenz:
\[B_{k}\cdot C_{k}\equiv A_{k} \quad \ModB{\mon{p^{k+1}}}\]
oder
\[B_{k}\left(C_{k}-\frac{A_{k}}{B_{k}}\right)\equiv 0 \quad \ModB{\mon{p^{k+1}}}.\]
Ist nun \(B\), also auch \(B_{k}\) von der Ordnung \(\beta\), so ist die letzte Kongruenz nur möglich, wenn \(C_{k}-\frac{A_{k}}{B_{k}}\) durch \(p^{k-\beta+1}\) teilbar ist. Es ist also für jedes noch so große \(k\)
\[C_{k}\equiv\frac{A_{k}}{B_{k}} \quad \ModB{\mon{p^{k-\beta+1}}},\]
d. h. \(C\) ist dann und nur dann gleich dem Quotienten \(\frac{A}{B}\), wenn für jede noch so hohe Potenz \(p^{M}\) von \(p\) als Modul die Kongruenz besteht,
\[C_{k}\equiv\frac{A_{k}}{B_{k}} \quad \ModB{\mon{p^{M}}},\]
sobald man hinreichend genaue Näherungswerte wählt, d. h. sobald \(k\) genügend groß ist. Man muß eben \(k\) mindestens gleich \(M+\beta-1\) wählen.

\NFolio{HN08}{37}Auf Grund der hiermit nachgewiesenen Gleichung:
\[C=\frac{A}{B}=\lim_{k=\infty}\left(\frac{A_{k}}{B_{k}}\right) \quad (p)\]
bleibt also unsere Definition der Gleichheit bestehen, wonach zwei Zahlen dann und nur dann gleich heißen, wenn ihre Näherungswerte für jede noch so hohe Potenz von \(p\) kongruent sind, sobald man nur ihre Ordnung genügend groß wählt.

Verbinden wir eine endliche Anzahl von Zahlen des Körpers \(K(p)\) durch die elementaren Rechenoperationen, so erhalten wir einen rationalen Ausdruck \(R(A,\penalty300  B,\penalty300  C,\penalty300  \cdots D)\), der wieder eine Zahl unseres Körpers darstellt. Diese Zahl ist dadurch eindeutig definiert, daß
\[R=R(A, B, C, \cdots D)=\lim_{k=\infty} R(A_{k}, B_{k}, C_{k}, \cdots D_{k}) \quad (p)\]
ist. Denn es besteht ja auch hier der Satz, daß
\[\EqKey{or-eq-495-8}R_{k}\equiv R(A_{k}, B_{k}, \cdots D_{k}) \quad \ModB{\mon{p^{M}}} \tag{8}\]
ist, wo \(M\) eine Zahl bedeutet, die mit \(k\) beliebig groß wird. Die Kongruenz \Go{or-eq-495-8}{(8)} gilt zwar nicht immer für den Modul \(p^{k+1}\), da sich, wie wir oben gesehen haben, bei der Division die Ordnung des Kongruenzmoduls erniedrigen kann; auf jeden Fall erniedrigt sie sich aber nur um eine bestimmte endliche Anzahl von Einheiten, sodaß sie durch Vergrößerung von \(k\) trotzdem beliebig groß gemacht werden kann.

\Head{\SecKey{B2-s4}\HeadMark{B2-h496}{§ 4. Der Körper K(p) der p-adischen Zahlen und der Körper K(1) der rationalen Zahlen}§ 4. Der Körper \(K(p)\) der \(p\)-adischen Zahlen und der Körper \(K(1)\) der rationalen Zahlen.}
Auch die rationalen Zahlen bilden einen in sich abgeschlossenen Bereich, dessen Elemente sich durch die vier elementaren Operationen wiedererzeugen. Jeden solchen abgeschlossenen Bereich nennen wir nach Dedekind einen \Sp{Körper} und wir wollen diesen durch \(K(1)\) bezeichnen, weil er alle und nur die Zahlen umfaßt, welche aus der Zahl \(1\) durch die beliebig aber endlich oft angewandten Operationen der Addition, Subtraktion, Multiplikation und Division entstehen. Jede Zahl des Körpers \(K(1)\), d. h. jeder rationale positive oder negative Bruch, ist für den Bereich von \(p\) gleich einer Zahl des Körpers \(K(p)\), wie wir soeben bewiesen haben. Das Umgekehrte ist aber, wie wir gleich zeigen werden, nicht der Fall, und wir wollen deshalb den Körper \(K(1)\) als einen \Sp{Teilkörper von} \(K(p)\) bezeichnen.

Wir wollen nun untersuchen, wie eine Zahl des Körpers \(K(p)\) beschaffen sein muß, damit sie für den Bereich von \(p\) gleich einem rationalen Bruche ist, also dem Teilkörper \(K(1)\) angehört. Diese Aufgabe wird vollständig durch den folgenden Satz gelöst:

\NFolio{HN08}{38}Eine Zahl des Bereiches \(K(p)\) ist dann und nur dann für den Bereich von \(p\) gleich einer rationalen Zahl, wenn sie periodisch ist.

Zunächst wissen wir, daß die ganzen positiven Zahlen und nur sie durch abbrechende Reihen dargestellt werden. Schreiben wir sie formal als unendliche Reihen, so erhalten sie die Periode \(0\). Die ganzen negativen Zahlen erhält man, indem man die entsprechende positive ganze Zahl von der Null subtrahiert. Ist \(A=a_{0}, a_{1}a_{2}\cdots a_{\varrho}\), so ist die zugehörige negative Zahl:
\[-A=(p-a_{0}), (p-1-a_{1})(p-1-a_{2})\cdots(p-1-a_{\varrho})(p-1)(p-1)\cdots.\]
Jede negative ganze Zahl ist also periodisch mit der Periode \((p-1)\); und offenbar ist auch umgekehrt jede solche Zahl für den Bereich von \(p\) einer negativen ganzen Zahl gleich.

Wir haben also den Beweis nur noch für die rationalen Brüche zu führen. Hierbei können wir uns von vornherein auf die für den Bereich von \(p\) ganzen und rein periodischen Zahlen
\[\EqKey{or-eq-501-1}x=\overline{a_{0}, a_{1}a_{2}\cdots a_{\nu-1}}\,\overline{a_{0}a_{1}\cdots a_{\nu-1}}\cdots \quad (p) \tag{1}\]
beschränken, denn jede für den Bereich von \(p\) gebrochene Zahl kann ja durch Multiplikation mit einer geeigneten Potenz von \(p\) ganz gemacht, und eine gemischt periodische Zahl
\[b_{0}, b_{1}\ldots b_{\sigma-1}\,\overline{a_{0}a_{1}\ldots a_{\nu-1}}\ldots\]
kann durch Subtraktion der ganzen positiven Zahl \(b_{0}, b_{1}\ldots b_{\sigma-1}\) und darauf folgende Division durch \(p^{\sigma}\) auf die Form \Go{or-eq-501-1}{(1)} gebracht werden. Schließlich dürfen wir annehmen, daß die obige \(\nu\)-gliedrige Periode die kleinste ist, die \(x\) besitzt. Dann folgt aus Gleichung \Go{or-eq-501-1}{(1)} nach Multiplikation mit \(p^{\nu}\):
\[p^{\nu}x=0,0\cdots 0\,\overline{a_{0}a_{1}\cdots a_{\nu-1}}\cdots \quad (p),\]
und hieraus durch Subtraktion von \Go{or-eq-501-1}{(1)}:
\[x(1-p^{\nu})=a_{0}, a_{1}\cdots a_{\nu-1}=m=a_{0}+a_{1}p+\cdots+a_{\nu-1}p^{\nu-1},\]
wo \(m\) eine unterhalb \(p^{\nu}-1\) liegende gewöhnliche ganze Zahl ist; nur dann wäre nämlich \(m=p^{\nu}-1\), wenn alle \(a_{i}=p-1\) wären, und das ist mit der Annahme nicht verträglich, daß die Zahl \(x\) in \Go{or-eq-501-1}{(1)} keine Periode von weniger als \(\nu\) Gliedern besitzen sollte. Also ist:
\[x=-\frac{m}{p^{\nu}-1} \quad (p),\]
also ein negativer echter Bruch, und zwar ist \(p^{\nu}-1\) offenbar die kleinste unter den Zahlen \(p^{\overline{\nu}}-1\), für welche die Zahl \(x(1-p^{\overline{\nu}})\) ganz ist, weil anderenfalls \(x\) eine kürzere Periode haben würde. Ist umgekehrt:
\NFolio{HN08}{39}\[x=-\frac{m_{1}}{n_{1}}\]
ein negativer echter Bruch in seiner reduzierten Form, dessen Nenner \(p\) nicht enthält, und gehört \(p\) modulo \(n_{1}\) zum Exponenten \(\nu\), so daß
\[p^{\nu}-1=n_{1}\overline{n}\]
ist, so besteht die Gleichung:
\[x=-\frac{m_{1}\overline{n}}{p^{\nu}-1}=\frac{m}{1-p^{\nu}}=m(1+p^{\nu}+p^{2\nu}+\cdots), \quad (p)\]
wo \(m=a_{0}+a_{1}p+\cdots+a_{\nu-1}p^{\nu-1}\) gesetzt werden kann, weil \(m<p^{\nu}-1\) ist. Also ergibt sich für den beliebig angenommenen negativen echten Bruch \(x\), falls dieser modulo \(p\) ganz ist, eine \(p\)-adische Darstellung von der Form:
\[x=\overline{a_{0}, a_{1}\cdots a_{\nu-1}}\,\overline{a_{0}a_{1}\cdots a_{\nu-1}}\cdots.\]

Jeder negative echte Bruch, welcher in seiner reduzierten Form \(p\) nicht im Nenner enthält, ist also für den Bereich von \(p\) einer rein periodischen \(p\)-adischen Zahl gleich, und umgekehrt ist jede rein periodische \(p\)-adische Zahl gleich einem solchen rationalen Bruche.

Da aber jeder andere rationale Bruch aus einem solchen echten Bruche durch Multiplikation mit einer Potenz von \(p\) und durch Hinzufügung einer positiven oder einer negativen ganzen Zahl hervorgeht, so ist jeder rationale Bruch gleich einer rein oder gemischt periodischen \(p\)-adischen Zahl, und umgekehrt jede periodische \(p\)-adische Zahl einem rationalen Bruche gleich. Wir können daher den Satz aussprechen:

Der Teilbereich \(K(1)\) von \(K(p)\) enthält alle und nur die periodischen reduzierten \(p\)-adischen Zahlen.

\Head{\SecKey{B2-s5}\HeadMark{B2-h505}{§ 5. Untersuchung der nicht reduzierten p-adischen Zahlen in bezug auf ihre Größe. Die p-adische Darstellung der rationalen Zahlen}§ 5. Untersuchung der nicht reduzierten \(p\)-adischen Zahlen in bezug auf ihre Größe. Die \(p\)-adische Darstellung der rationalen Zahlen.}
Die reduzierten \(p\)-adischen Zahlen sind reine Symbole, mit denen nach bestimmten Vorschriften zu rechnen ist, und die aufgestellte Definition der Gleichheit zweier \(p\)-adischen Zahlen ist von der gewöhnlichen Definition dieses Begriffes vollständig verschieden.

Betrachten wir aber neben den reduzierten auch die nicht reduzierten \(p\)-adischen Zahlen, so gibt es unter ihnen auch solche Reihen:
\[\overline{a}_{0}+\overline{a}_{1}p+\overline{a}_{2}p^{2}+\cdots,\]
welche im gewöhnlichen Sinne, d. h. ihrer Größe nach, gegen einen bestimmten Grenzwert konvergieren; sind z. B. die Koeffizienten \(\overline{a}_{i}\) hinreichend schnell abnehmende rationale Brüche, deren Nenner \(p\) nicht \NFolio{HN08}{40}enthalten, so sind diese Zahlen modulo \(p\) ganz, und jene Reihe besitzt also ihrer Größe nach einen bestimmten endlichen Wert, während sie für den Bereich von \(p\) nach der a. S. 24 oben gemachten Bemerkung einer ebenfalls bestimmten \(p\)-adischen Zahl gleich ist.

Ist z. B. \(n\) eine beliebige durch \(p\) nicht teilbare Zahl, welche größer als \(p\) ist, und \(a\) eine modulo \(p\) ganze rationale Zahl, so ist die nicht reduzierte \(p\)-adische Zahl:
\[a+a\frac{p}{n}+a\left(\frac{p}{n}\right)^{2}+\cdots\]
dem rationalen Bruche
\[\frac{a}{1-\frac{p}{n}}\]
sowohl der Größe nach, als auch für den Bereich von \(p\) gleich, weil ihr \(k^{\text{ter}}\) Näherungswert
\[a\left(1+\frac{p}{n}+\cdots+\left(\frac{p}{n}\right)^{k}\right)=a\cdot\frac{1-\left(\frac{p}{n}\right)^{k+1}}{1-\frac{p}{n}}\]
sich von jenem rationalen Bruche um die Zahl
\[a\frac{\left(\frac{p}{n}\right)^{k+1}}{1-\frac{p}{n}}\]
unterscheidet, welche mit wachsendem \(k\) sowohl der Größe nach, als auch für den Bereich von \(p\) beliebig klein gemacht werden kann. So stellt z. B. die unendliche Reihe:
\[\frac{1}{5}+\frac{1}{5}\left(\frac{2}{5}\right)+\frac{1}{5}\left(\frac{2}{5}\right)^{2}+\cdots\]
den Bruch \(\frac{1}{3}\) sowohl der Größe nach, als auch für den Bereich von \(2\) dar, d. h. ihre Näherungswerte genügend hoher Ordnung unterscheiden sich von \(\frac{1}{3}\) um beliebig kleine reduzierte Brüche, deren Zähler durch eine beliebig hohe Potenz von \(2\) teilbar sind.

Ich werde zeigen, daß und wie man alle rationalen und auch alle algebraischen Zahlen so in \Sp{konvergente} \(p\)-adische Reihen entwickeln kann, daß sie diese sowohl ihrer Größe nach als auch für den Bereich der Primzahl \(p\) mit jeder vorgegebenen Genauigkeit darstellen, und daß jede rationale Gleichung mit rationalen Koeffizienten, welche der Größe nach zwischen ihnen besteht, auch für den Bereich von \(p\) erfüllt ist, und umgekehrt.

\NFolio{HN08}{41}Zunächst beweise ich aber den wichtigen Satz, daß man eine beliebige rationale oder irrationale Zahl \(B\) stets so in eine konvergente \(p\)-adische Reihe entwickeln kann, daß diese für den Bereich von \(p\) einer ganz beliebig vorgegebenen reduzierten \(p\)-adischen Zahl:
\[\EqKey{or-eq-510-1}\overline{B}=\overline{b}_{0}+\overline{b}_{1}p+\overline{b}_{2}p^{2}+\cdots \tag{1}\]
gleich wird. So besitzt z. B. eine rationale Zahl \(B\) unendlich viele konvergente \(p\)-adische Entwicklungen, aber nur eine unter ihnen ist auch für den Bereich von \(p\) gleich derselben Zahl \(B\), und nur diese werden wir später eben die \(p\)-adische Darstellung dieser rationalen Zahl \(B\) nennen.

Man findet leicht Reihen, welche ihrer Größe nach gegen einen ganz anderen Grenzwert konvergieren, als für den Bereich von \(p\). So konvergiert z. B. die Reihe
\[\EqKey{or-eq-511-2}\frac{2}{3}+\frac{2^{2}}{13}+\frac{2^{3}}{313}+\frac{2^{4}}{195313}+\cdots \tag{2}\]
d. h. die unendliche Reihe
\[\sum_{1}^{\infty}\frac{2^{k}}{a_{k}}, \text{ wo } a_{1}=3 \text{ und } a_{k+1}=2a_{k}(a_{k}-1)+1 \tag{2a}\]
ist, ihrer Größe nach gegen \(1\), wie eine leichte Rechnung zeigt. In der Tat ergibt sich aus der obigen Rekursionsformel:
\[a_{k+1}=2^{k+1}a_{1}a_{2}\cdots a_{k}+1,\]
und hieraus folgt auf induktivem Wege, daß der \(k^{\text{te}}\) Näherungswert unserer Reihe
\[S_{k}=\frac{2}{a_{1}}+\frac{2^{2}}{a_{2}}+\cdots+\frac{2^{k}}{a_{k}}=1-\frac{1}{a_{1}\cdots a_{k}}\]
sein muß, da unter dieser Annahme für ein bestimmtes \(k\) wirklich
\[\begin{aligned} S_{k+1} &= 1-\frac{1}{a_{1}\cdots a_{k}}+\frac{2^{k+1}}{a_{k+1}}=1-\frac{a_{k+1}-2^{k+1}a_{1}\cdots a_{k}}{a_{1}\cdots a_{k}a_{k+1}} \\ &= 1-\frac{1}{a_{1}\cdots a_{k+1}} \end{aligned}\]
sich ergibt, und die Gleichung für \(k=1\) erfüllt ist. Während diese Reihe also ihrer Größe nach gegen \(1\) konvergiert, ist sie für den Bereich der Primzahl \(2\) gleich der reduzierten dyadischen Zahl
\[0,10001001\cdots=2+2^{5}+2^{8}+\cdots \quad (2),\]
also sicher nicht gleich Eins. Ferner konvergiert die unendliche Reihe
\[1+\frac{3}{1}+\frac{3^{2}}{1\cdot 2}+\cdots\] \NFolio{HN08}{42}bekanntlich ihrer Größe nach gegen \(e^{3}\), und eine leichte Rechnung zeigt, daß sie für den Bereich von \(3\) gleich der reduzierten triadischen Zahl
\[1,1122011001\cdots(3)\]
ist.

Die Entwicklung der reellen Zahl \(B\) in eine konvergente \(p\)-adische Reihe, welche für den Bereich von \(p\) gleich der beliebig gegebenen Zahl \(\overline{B}\) in \Go{or-eq-510-1}{(1)} ist, kann man nun z. B. folgendermaßen ausführen.

Es sei wieder \(n\) eine durch \(p\) nicht teilbare Zahl, welche größer als \(p\) ist. Ist dann \(\frac{\gamma}{n}\) das größte Multiplum von \(\frac{1}{n}\), welches gerade noch kleiner ist als \(B\), so bilden die \(p\) aufeinander folgenden Brüche:
\[\frac{\gamma}{n}, \frac{\gamma-1}{n}, \cdots \frac{\gamma-(p-1)}{n}\]
ein vollständiges Restsystem modulo \(p\), da sie alle modulo \(p\) inkongruent sind. Es gibt also unter ihnen einen einzigen Bruch, etwa \(\frac{c_{0}}{n}\), welcher dem nullten Näherungswerte \(\overline{b}_{0}\) der in \Go{or-eq-510-1}{(1)} gegebenen Zahl \(\overline{B}\) modulo \(p\) kongruent ist. Da ferner das ganze Intervall:
\[\left(\frac{\gamma-(p-1)}{n}, \cdots \frac{\gamma-1}{n}, \frac{\gamma}{n}, B\right)\]
höchstens gleich \(\frac{p}{n}\) ist, so ist, wo auch der Bruch \(\frac{c_{0}}{n}\) in diesem Intervalle liegen möge:
\[0<B-\frac{c_{0}}{n}\leqq\frac{p}{n}.\]
Setzt man also:
\[B=\frac{c_{0}}{n}+\frac{p}{n}\cdot B_{1},\]
so ist \(B_{1}\) eine positive Zahl, welche höchstens gleich Eins sein kann. In derselben Weise wähle ich jetzt einen neuen Bruch \(\frac{c_{1}}{n}\) so aus, daß
\[0<B_{1}-\frac{c_{1}}{n}\leqq\frac{p}{n}\]
und daß zugleich:
\[\frac{c_{0}}{n}+\frac{p}{n}\cdot\frac{c_{1}}{n}\equiv\overline{b}_{0}+\overline{b}_{1}p \quad \ModB{\mon{p^{2}}}\]
ist, wodurch wieder \(c_{1}\) nur modulo \(p\) bestimmt wird. Fährt man in derselben Weise fort, so erhält man eine Reihe von Gleichungen von der folgenden Form:
\NFolio{HN08}{43}\[\EqKey{or-eq-513-3}\begin{aligned} B &= \frac{c_{0}}{n}+\frac{p}{n}\cdot B_{1}, \\ B_{1} &= \frac{c_{1}}{n}+\frac{p}{n}\cdot B_{2}, \\ \vdots \quad & \\ B_{\varrho} &= \frac{c_{\varrho}}{n}+\frac{p}{n}\cdot B_{\varrho+1}, \end{aligned} \tag{3}\]
wo allgemein
\[0<B_{i}\leqq 1 \quad (i=1,2,\cdots\varrho+1)\]
ist, und wo die Zähler \(c_{i}\) so bestimmt sind, daß allgemein:
\[\EqKey{or-eq-513-4}\frac{c_{0}}{n}+\frac{c_{1}}{n}\left(\frac{p}{n}\right)+\frac{c_{2}}{n}\left(\frac{p}{n}\right)^{2}+\cdots+\frac{c_{i}}{n}\left(\frac{p}{n}\right)^{i}\equiv\overline{b}_{0}+\overline{b}_{1}p+\cdots+\overline{b}_{i}p^{i} \quad \ModB{\mon{p^{i+1}}} \tag{4}\]
ist.

Aus den Gleichungen \Go{or-eq-513-3}{(3)} ergibt sich also eine Darstellung von \(B\):
\[B=\frac{c_{0}}{n}+\frac{c_{1}}{n}\left(\frac{p}{n}\right)+\cdots+\frac{c_{\varrho}}{n}\left(\frac{p}{n}\right)^{\varrho}+B_{\varrho+1}\left(\frac{p}{n}\right)^{\varrho+1},\]
in welcher das Glied \(B_{\varrho+1}\) positiv und höchstens gleich Eins ist. Da nun n. d. V. \(\frac{p}{n}<1\) ist, so wird das Restglied von \(B\) mit wachsendem \(\varrho\) unendlich klein; die so bestimmte unendliche \(p\)-adische Reihe:
\[\frac{c_{0}}{n}+\frac{c_{1}}{n}\cdot\left(\frac{p}{n}\right)+\frac{c_{2}}{n}\left(\frac{p}{n}\right)^{2}+\cdots\]
konvergiert also ihrer Größe nach gegen \(B\). Da ferner die ganzen Zahlen \(c_{k}\) so gewählt sind, daß nach \Go{or-eq-513-4}{(4)} allgemein der \(i^{\text{te}}\) Näherungswert dieser Reihe, dem \(i^{\text{ten}}\) Näherungswerte der \(p\)-adischen Reihe \(\overline{B}\) modulo \(p^{i+1}\) kongruent ist, so ist dieselbe \(p\)-adische Reihe für den Bereich von \(p\) der reduzierten \(p\)-adischen Zahl \(\overline{B}\) gleich, d. h. es bestehen wirklich die beiden Gleichungen:
\[\sum_{0}^{\infty}\frac{c_{i}}{n}\left(\frac{p}{n}\right)^{i}=B; \quad \sum_{0}^{\infty}\frac{c_{i}}{n}\left(\frac{p}{n}\right)^{i}=\overline{B}, \quad (p) \tag{5}\]
w. z. b. w.\Fn{Durch eine völlig analoge Rechnung kann man diese Aufgabe offenbar auch in dem Falle lösen, wenn die gegebene \(p\)-adische Zahl \[\overline{B}=\overline{b}_{k}p^{k}+\overline{b}_{k+1}p^{k+1}+\cdots\] von beliebiger positiver oder negativer Ordnung ist.} Setzt man z. B. \(B=\pi\), \(\overline{B}=0\), \(n=100\), \(p=3\), so ergibt eine leichte Rechnung, daß schon die vier ersten Glieder der nicht reduzierten triadischen Reihe:
\[\frac{312}{100}+\frac{70}{100}\cdot\frac{3}{100}+\frac{65}{100}\cdot\left(\frac{3}{100}\right)^{2}+\frac{27}{100}\cdot\left(\frac{3}{100}\right)^{3}+\cdots\]
der Größe nach die Zahl \(\pi\) bis zur siebenten Stelle, dagegen für den Bereich von \(3\) die Null genau bis zur dritten Stelle ergeben.

Die hier angegebene Darstellung kann natürlich mannigfach abgeändert werden; in jedem Falle ist aber die sich ergebende unendliche Reihe sowohl ihrer Größe nach als auch für den Bereich von \(p\) durch \NFolio{HN08}{44}die Forderung eindeutig bestimmt, daß sie der Größe nach gegen \(B\) für den Bereich von \(p\) gegen \(\overline{B}\) konvergieren soll.

Ganz ebenso beweist man, daß auch jede komplexe Zahl \(B+Ci\) in eine konvergente \(p\)-adische Reihe
\[\EqKey{or-eq-516-6}B+Ci=\frac{b_{0}+c_{0}i}{n}+\frac{b_{1}+c_{1}i}{n}\left(\frac{p}{n}\right)+\frac{b_{2}+c_{2}i}{n}\left(\frac{p}{n}\right)^{2}+\cdots \tag{6}\]
mit komplexen Koeffizienten so entwickelt werden kann, daß sie für den Bereich von \(p\) einer beliebigen reduzierten \(p\)-adischen Zahl:
\[\overline{B}=\overline{b}_{0}+\overline{b}_{1}p+\overline{b}_{2}p^{2}+\cdots\]
gleich wird. Setzt man nämlich in \Go{or-eq-516-6}{(6)} die reellen und die imaginären Bestandteile einander gleich, so ergeben sich die beiden reellen Gleichungen:
\[\sum\frac{b_{k}}{n}\cdot\left(\frac{p}{n}\right)^{k}=B, \quad \sum\frac{c_{k}}{n}\cdot\left(\frac{p}{n}\right)^{k}=C.\]

Wählt man nun die Koeffizienten \(b_{k}\) und \(c_{k}\) nach der soeben angegebenen Methode so aus, daß diese beiden Gleichungen erfüllt sind, und daß außerdem:
\[\begin{aligned} \sum\frac{b_{k}}{n}\left(\frac{p}{n}\right)^{k} &= \overline{B}=\sum\overline{b}_{k}p^{k}, \quad (p) \\ \sum\frac{c_{k}}{n}\left(\frac{p}{n}\right)^{k} &= 0 \quad (p) \end{aligned}\]
ist, so ist den beiden Forderungen genügt, und auch hier ist die Reihe \Go{or-eq-516-6}{(6)} sowohl ihrer Größe nach, als auch für den Bereich von \(p\) eindeutig bestimmt.

Jede reelle oder komplexe Zahl kann also so in eine konvergente \(p\)-adische Reihe entwickelt werden, daß sie für den Bereich von \(p\) einer beliebig gegebenen \(p\)-adischen Zahl gleich wird.

Es seien nun:
\[\beta=\sum b_{i}p^{i}, \quad \gamma=\sum c_{i}p^{i}\]
zwei konvergente \(p\)-adische Reihen, und zwar möge der Größe nach:
\[\beta=B, \quad \gamma=C\]
sein, während für den Bereich von \(p\):
\[\beta=\overline{B}, \quad \gamma=\overline{C} \quad (p)\]
sein soll. Alsdann ist nach unserer Definition der elementaren Rechenoperationen für den Bereich von \(p\):
\[\begin{aligned} \beta\pm\gamma &= \sum(b_{i}\pm c_{i})p^{i}=\overline{B}\pm\overline{C} \quad (p), \\ \beta\gamma &= b_{0}c_{0}+p(b_{0}c_{1}+b_{1}c_{0})+\cdots=\overline{B}\,\overline{C} \quad (p), \\ \frac{\beta}{\gamma} &= \frac{b_{0}}{c_{0}}+\frac{b_{0}c_{1}-b_{1}c_{0}}{c_{0}^{2}}\Sic{93}+\cdots=\frac{\overline{B}}{\overline{C}} \quad (p). \end{aligned}\] \NFolio{HN08}{45}Dieselben Reihen konvergieren aber bekanntlich auch ihrer Größe nach, und zwar gegen die Zahlen: \(B\pm C\), \(BC\) und \(\frac{B}{C}\). Natürlich muß bei der Division der Fall, daß \(\overline{C}\) oder \(C\) gleich Null ist, ausgeschlossen werden.

Sind also \(\beta\) und \(\gamma\) zwei konvergente \(p\)-adische Reihen, welche der Größe nach gleich \(B\) und \(C\), für den Bereich von \(p\) gleich \(\overline{B}\) und \(\overline{C}\) sind, so sind \(\beta\pm\gamma\), \(\beta\gamma\), \(\frac{\beta}{\gamma}\) ebenfalls konvergente \(p\)-adische Reihen, welche der Größe nach gegen \(B\pm C\), \(BC\), \(\frac{B}{C}\), und für den Bereich von \(p\) gegen \(\overline{B}\pm\overline{C}\), \(\overline{B}\,\overline{C}\), \(\frac{\overline{B}}{\overline{C}}\) konvergieren.

\noindent Durch Verallgemeinerung dieser Resultate folgt endlich der Satz:

Haben \(\beta\) und \(\gamma\) die oben angegebene Bedeutung und ist \(\varphi(x, y)\) eine beliebige rationale Funktion von \(x\) und \(y\) mit rationalen Zahlkoeffizienten, so ist stets:
\[\begin{aligned} \varphi(\beta, \gamma) &= \varphi(B, C), \\ \varphi(\beta, \gamma) &= \varphi(\overline{B}, \overline{C}) \quad (p), \end{aligned}\]
wobei nur der Fall auszuschließen ist, daß der Nenner von \(\varphi(x, y)\) für \(x=B\), \(y=C\) der Größe nach, oder für \(x=\overline{B}\), \(y=\overline{C}\) für den Bereich von \(p\) verschwindet.

Ich betrachte jetzt speziell die positiven und negativen \Sp{rationalen} Zahlen. Jede solche Zahl \(B\) kann, wie wir sahen, auf unendlich viele Arten in eine konvergente \(p\)-adische Reihe entwickelt werden, so nämlich, daß sie außerdem einer beliebigen reduzierten oder auch nicht reduzierten \(p\)-adischen Zahl \(\overline{B}\) für den Bereich von \(p\) gleich wird. Unter diesen Entwicklungen wähle ich nun stets diejenige und bezeichne sie allein als \Sp{die \(p\)-adische Darstellung der rationalen Zahl} \(B\), welche auch für den Bereich von \(p\) \Sp{derselben} rationalen Zahl \(B\) gleich ist. Ist also
\[\beta=\sum b_{i}p^{i}\]
diese \(p\)-adische Entwicklung der rationalen Zahl \(B\), so ist sie sowohl ihrer Größe nach als auch für den Bereich von \(p\) eindeutig durch die beiden Gleichungen:
\[\beta=B \quad (p), \quad \beta=B\]
charakterisiert. So ist z. B. die a. S. 40 angegebene geometrische Reihe die \(p\)-adische Darstellung der rationalen Zahl \(\frac{a}{1-\frac{p}{n}}\); dagegen \NFolio{HN08}{46}ist die Reihe \Go{or-eq-511-2}{(2)} a. S. 41 nicht die dyadische Darstellung der Zahl \(1\), weil sie für den Bereich von \(2\) nicht gleich Eins ist. Natürlich gibt es unendlich viele formal verschiedene \(p\)-adische Darstellungen derselben rationalen Zahl \(B\), jedoch sind sie alle sowohl der Größe nach als auch für den Bereich von \(p\) einander gleich, können also ineinander übergeführt werden.

Eine rationale Gleichung:
\[\varphi(x)=0\]
mit rationalen Zahlkoeffizienten ist dann und nur dann für die \(p\)-adische Entwicklung
\[x=\beta=\sum b_{i}p^{i}\]
der rationalen Zahl \(B\) erfüllt, wenn dieselbe Gleichung auch für den Bereich von \(p\) besteht und umgekehrt, und dies ist stets und nur dann der Fall, wenn \(\varphi(B)=0\) ist.

In der Tat konvergiert ja die Zahl \(\varphi(\beta)=\varphi\left(\sum b_{i}p^{i}\right)\) sowohl der Größe nach, als auch für den Bereich von \(p\) gegen denselben Grenzwert, nämlich gegen die rationale Zahl \(\varphi(B)\) und diese ist dann und nur dann der Größe nach Null, wenn das Gleiche für den Bereich von \(p\) der Fall ist. Genau ebenso wird endlich der folgende allgemeinere Satz bewiesen:

Eine rationale Gleichung:
\[\varphi(x, y, \cdots z)=0\]
mit rationalen Zahlkoeffizienten ist dann und nur dann für die \(p\)-adischen Entwicklungen:
\[x=\beta=\sum b_{i}p^{i}, \quad y=\gamma=\sum c_{i}p^{i}, \cdots z=\delta=\sum d_{i}p^{i}\]
der rationalen Zahlen \(B\), \(C\), \(\ldots\) \(D\) erfüllt, wenn dieselbe Gleichung auch für den Bereich von \(p\) besteht und umgekehrt, und dies ist stets und nur dann der Fall, wenn die rationale Zahl \(\varphi(B, C, \ldots D)=0\) ist.

\selectlanguage{german}\frenchspacing
\UnitStart{B3}{CHAPTER 3}{Die ganzen rationalen Funktionen}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~47--61}
\PaperTitle{\NFolio{HN08}{47}Drittes Kapitel.\NL Die ganzen rationalen Funktionen mit \(p\)-adischen Koeffizienten.}
\Head{\SecKey{B3-s1}\HeadMark{B3-h527}{§ 1. Definitionen. Der Körper K(p, x) der rationalen Funktionen von x}§ 1. Definitionen. Der Körper \(K(p, x)\) der rationalen Funktionen von \(x\).}
Ich betrachte jetzt die ganzen rationalen Funktionen:
\[f(x)=A_{0}x^{n}+A_{1}x^{n-1}+\cdots+A_{n} \tag{1}\]
einer Variablen \(x\) mit beliebigen ganzen oder gebrochenen \(p\)-adischen Koeffizienten, und gebe für sie zunächst einige Definitionen und Sätze, welche aus den für die \(p\)-adischen Zahlen gefundenen Resultaten ohne weiteres hervorgehen.

Die Funktion \(f(x)\) heißt \Sp{ganzzahlig für den Bereich von} \(p\), wenn alle Koeffizienten \(A_{i}\) \Sp{ganze} \(p\)-adische Zahlen sind. Eine ganzzahlige Funktion \(f(x)\) heißt \Sp{primitiv}, wenn nicht alle ihre Koeffizienten \(A_{i}\) durch \(p\) teilbar sind, wenn also mindestens einer derselben eine Einheit ist. Jede ganze Funktion \(f(x)\) kann auf eine einzige Weise in der Form
\[f(x)=p^{\delta}\cdot f_{0}(x) \tag{2}\]
geschrieben werden, wo \(p^{\delta}\) die höchste in allen Koeffizienten \(A_{i}\) enthaltene Potenz von \(p\) und \(f_{0}(x)\) eine primitive Funktion bedeutet. Dann soll \(p^{\delta}\) \Sp{der Zahlenteiler} und \(f_{0}(x)\) \Sp{die primitive Funktion von} \(f(x)\) genannt werden. Der Zahlenteiler ist dann und nur dann eine negative Potenz von \(p\), wenn \(f(x)\) nicht ganzzahlig ist.

Es sei \(f(x)\) eine beliebige ganzzahlige Funktion von \(x\), und es mögen:
\[\begin{aligned} A_{0} &= a_{0}^{(0)}, a_{1}^{(0)}a_{2}^{(0)}\cdots, \\ A_{1} &= a_{0}^{(1)}, a_{1}^{(1)}a_{2}^{(1)}\cdots, \\ \vdots \quad & \\ A_{n} &= a_{0}^{(n)}, a_{1}^{(n)}a_{2}^{(n)}\cdots \end{aligned} \quad (p) \tag{3}\] \NFolio{HN08}{48}die Darstellungen ihrer Koeffizienten sein. Ersetzt man dann alle Koeffizienten \(A_{i}\) durch ihre Näherungswerte \(A_{i}^{(k)}\) einer und derselben \(k^{\text{ten}}\) Ordnung, so erhält man eine ganze Funktion \(n^{\text{ten}}\) Grades
\[f^{(k)}(x)=A_{0}^{(k)}x^{n}+A_{1}^{(k)}x^{n-1}+\cdots+A_{n}^{(k)} \tag{4}\]
mit positiven ganzzahligen Koeffizienten, welche \Sp{der \(k^{\text{te}}\) Näherungswert von} \(f(x)\) genannt werden soll. Die so sich ergebenden Näherungswerte
\[\begin{array}{llll} f^{(0)}(x)=a_{0}^{(0)}x^{n} & +a_{0}^{(1)}x^{n-1} & +\cdots+a_{0}^{(n)}, \\ f^{(1)}(x)=a_{0}^{(0)}, a_{1}^{(0)}x^{n} & +a_{0}^{(1)}, a_{1}^{(1)}x^{n-1} & +\cdots+a_{0}^{(n)}, a_{1}^{(n)} \\ \hdotsfor{3} \end{array} \tag{5}\]
bilden eine wohldefinierte Reihe von ganzen Funktionen mit positiven Zahlkoeffizienten, für welche dieselben Definitionen und Sätze gelten, wie für die Näherungswerte der \(p\)-adischen Zahlen.

Zwei Funktionen \(f(x)\) und \(\overline{f}(x)\) heißen \Sp{kongruent für den Modul} \(p^{k+1}\), wenn ihre \(k^{\text{ten}}\) Näherungswerte \(f^{(k)}(x)\) und \(\overline{f}^{(k)}(x)\) noch übereinstimmen, oder, was dasselbe ist, wenn alle entsprechenden Koeffizienten \(A_{i}\) und \(\overline{A}_{i}\) modulo \(p^{k+1}\) kongruent sind. Zwei Funktionen heißen \Sp{gleich} für den Bereich von \(p\), wenn ihre Näherungswerte genügend hoher Ordnung für jede noch so hohe Potenz von \(p\) kongruent, d. h. wenn ihre entsprechenden Koeffizienten beziehlich gleich sind.

Sind \(f^{(0)}(x)\), \(f^{(1)}(x)\), \(\ldots\) die sukzessiven Näherungswerte von \(f(x)\), so ist allgemein:
\[f^{(k+1)}(x)=f^{(k)}(x)+p^{k+1}\mathfrak{f}^{(k+1)}(x), \tag{6}\]
wo:
\[\mathfrak{f}^{(k+1)}(x)=a_{k+1}^{(0)}x^{n}+a_{k+1}^{(1)}x^{n-1}+\cdots+a_{k+1}^{(n)} \tag{6a}\]
das Aggregat aller Glieder von \(f(x)\) ist, die mit \(p^{k+1}\) multipliziert sind, und diese Gleichung läßt sich als Kongruenz in der Form:
\[f^{(k+1)}(x)\equiv f^{(k)}(x) \quad \ModB{\mon{p^{k+1}}}\]
schreiben. Allgemeiner besteht auch für ein beliebiges \(k\) die Kongruenz:
\[f(x)\equiv f^{(k)}(x) \quad \ModB{\mon{p^{k+1}}},\]
weil ja eben der \(k^{\text{te}}\) Näherungswert von \(f(x)\) mit \(f^{(k)}(x)\) identisch ist. Wir können also auch hier:
\[f(x)=\lim_{k=\infty}(f^{(k)}(x)) \quad (p)\]
setzen.

Eine ganzzahlige Funktion \(f_{0}(x)\) ist offenbar dann und nur dann primitiv, besitzt also keinen Zahlenteiler, wenn ihr nullter Näherungswert
\[f_{0}^{(0)}(x)=a_{0}^{(\lambda)}x^{\lambda}+\cdots+a_{0}^{(0)} \quad (a_{0}^{(\lambda)}>0)\] \NFolio{HN08}{49}nicht Null ist. Ist \(g_{0}(x)\) eine andere primitive Funktion, ist also auch ihr nullter Näherungswert:
\[g_{0}^{(0)}(x)=b_{0}^{(\mu)}x^{\mu}+\cdots+b_{0}^{(0)} \quad (b_{0}^{(\mu)}>0)\]
von Null verschieden, so ist auch ihr Produkt \(h_{0}(x)=f_{0}(x)g_{0}(x)\) primitiv, denn für den nullten Näherungswert dieses Produktes besteht die Kongruenz:
\[h_{0}^{(0)}(x)\equiv f_{0}^{(0)}(x)g_{0}^{(0)}(x)\equiv a_{0}^{(\lambda)}b_{0}^{(\mu)}x^{\lambda+\mu}+\cdots \quad \ModB{\mon{p}},\]
und hier ist der Koeffizient \(a_{0}^{(\lambda)}b_{0}^{(\mu)}\) von \(x^{\lambda+\mu}\) durch \(p\) sicher nicht teilbar, wenn \(a_{0}^{(\lambda)}\) und \(b_{0}^{(\mu)}\), wie vorausgesetzt wurde, nicht Null sind. Es ergibt sich also der Satz:

Das Produkt zweier primitiven Funktionen ist wieder primitiv. Sind \(\lambda\) und \(\mu\) die Grade der nullten Näherungswerte der Faktoren, so ist der Grad des nullten Näherungswertes ihres Produktes gleich \(\lambda+\mu\).

Sind
\[f(x)=p^{\delta}f_{0}(x), \quad g(x)=p^{\varepsilon}g_{0}(x)\]
zwei beliebige ganze Funktionen, \(f_{0}(x)\) und \(g_{0}(x)\) die zugehörigen primitiven Funktionen, so ist:
\[f(x)g(x)=p^{\delta+\varepsilon}f_{0}(x)g_{0}(x)=p^{\delta+\varepsilon}h_{0}(x),\]
und da \(h_{0}(x)\) wieder primitiv ist, so ergibt sich der allgemeinere Satz:

Der Zahlenteiler eines Produktes ist gleich dem Produkte der Zahlenteiler seiner Faktoren.

Die Gesamtheit aller rationalen ganzen oder gebrochenen Funktionen mit \(p\)-adischen Koeffizienten bildet offenbar auch einen Bereich oder Körper, dessen Individuen sich durch die elementaren Rechnungsoperationen wiedererzeugen, denn die Summe, die Differenz, das Produkt und der Quotient von zwei rationalen Funktionen ist wieder eine solche. Ich bezeichne diesen Körper kurz durch \(K(p, x)\). Analog soll \(K(1, x)\) die Gesamtheit, oder den Körper aller rationalen Funktionen von \(x\) mit gewöhnlichen rationalen Brüchen, d. h. mit Zahlen von \(K(1)\) als Koeffizienten bedeuten. Auch hier ist \(K(1, x)\) ein Teilkörper von \(K(p, x)\), denn er enthält ja alle und nur die Funktionen von \(K(p, x)\), deren Koeffizienten periodisch sind.

\Head{\SecKey{B3-s2}\HeadMark{B3-h538}{§ 2. Die einfachen und mehrfachen Gleichungswurzeln. Das Euklidische Verfahren zur Bestimmung des größten gemeinsamen Teilers}§ 2. Die einfachen und mehrfachen Gleichungswurzeln. Das Euklidische Verfahren zur Bestimmung des größten gemeinsamen Teilers.}
Für die ganzen Funktionen mit \(p\)-adischen Koeffizienten gelten offenbar alle Resultate und Methoden der elementaren Algebra, soweit diese nur die vier elementaren Rechenoperationen voraussetzen, weil \NFolio{HN08}{50}diese ja für die \(p\)-adischen Zahlen genau ebenso wie für die gewöhnlichen Zahlen definiert sind. Es sollen daher nur die wichtigsten von diesen Sätzen kurz angegeben werden.

Eine ganze Funktion \(f(x)=A_{0}x^{n}+A_{1}x^{n-1}+\cdots+A_{n}\) des Bereiches \(K(p, x)\) läßt sich stets nach Potenzen eines beliebigen Linearfaktors \(x-\xi\) entwickeln, wenn \(\xi\) eine beliebige \(p\)-adische Zahl bedeutet. Ersetzt man nämlich in \(f(x)\) die Variable \(x\) durch \(\xi+(x-\xi)\), so ergibt sich allein mit Hilfe des binomischen Lehrsatzes:
\[\EqKey{or-eq-540-1}\begin{aligned} f(x)=f(\xi+\overline{x-\xi})=f(\xi) &+\frac{f'(\xi)}{1!}(x-\xi)+\frac{f''(\xi)}{2!}(x-\xi)^{2}+\cdots \\ &+\frac{f^{(n)}(\xi)}{n!}(x-\xi)^{n} \quad (p), \end{aligned} \tag{1}\]
wenn allgemein \(f^{(i)}(\xi)\) der Wert der \(i^{\text{ten}}\) Ableitung von \(f(x)\) für \(x=\xi\) ist.

Eine \(p\)-adische Zahl \(\xi\) heißt \Sp{eine Wurzel} der Gleichung
\[f(x)=0, \quad (p) \tag{2}\]
wenn die \(p\)-adische Zahl \(f(\xi)\) für den Bereich von \(p\) gleich Null ist, d. h. wenn ihre Näherungswerte von genügend hoher Ordnung durch jede noch so hohe Potenz von \(p\) teilbar sind.

So besitzt z. B. die Gleichung:
\[f(x)=x^{2}+1=0 \quad (5)\]
die beiden Wurzeln:
\[x_{1}=2,12134\cdots, \quad x_{2}=3,32310\cdots,\]
welche durch ein der Wurzelausziehung aus Dezimalbrüchen durchaus entsprechendes Verfahren beliebig weit eindeutig bestimmt werden können. Die Gleichung
\[x^{2}-2=0 \quad (5)\]
besitzt für den Bereich von \((5)\) keine Wurzel, während die kubische Gleichung:
\[f(x)=x^{3}-2=0 \quad (5)\]
die eine Wurzel: \(\sqrt[3]{2}=3,0221\cdots\) hat, welche ebenfalls nach Analogie der gewöhnlichen Methode beliebig weit berechnet werden kann.

Dagegen besitzt diese Gleichung keine weitere pentadische Wurzel; wir werden später zeigen, daß und wie der Bereich der pentadischen Zahlen erweitert werden muß, damit sie ihrem Grade entsprechend genau drei Wurzeln habe.

Aus der Darstellung \Go{or-eq-540-1}{(1)} folgt nun genau wie in der elementaren Algebra der Satz:

\NFolio{HN08}{51}Besitzt die Gleichung \(f(x)=0\) die Wurzel \(x=\xi\), so ist ihre linke Seite durch den zugehörigen Linearfaktor \((x-\xi)\) teilbar.

In der Tat folgt ja aus \Go{or-eq-540-1}{(1)} unter der Voraussetzung \(f(\xi)=0\):
\[f(x)=(x-\xi)\left(f'(\xi)+\frac{f''(\xi)}{2!}(x-\xi)+\cdots\right)=(x-\xi)f_{1}(x), \tag{3}\]
wo \(f_{1}(x)\) eine ganze Funktion des \((n-1)^{\text{ten}}\) Grades mit \(p\)-adischen Koeffizienten ist. So ist z. B. identisch:
\[\begin{aligned} x^{2}+1 &= (x-2,12134\cdots)(x-3,32310\cdots), \quad (5) \\ x^{3}-2 &= (x-3,0221\cdots)(x^{2}+3,0221\cdots x+4,1240\cdots). \quad (5) \end{aligned}\]
In jedem Falle kann man den komplementären Divisor \(f_{1}(x)\) durch gewöhnliche Division oder aus der Gleichung:
\[\begin{aligned} \frac{f(x)}{x-\xi}=\frac{f(x)-f(\xi)}{x-\xi}=A_{0}x^{n-1} &+(A_{0}\xi+A_{1})x^{n-2} \\ &+(A_{0}\xi^{2}+A_{1}\xi+A_{2})x^{n-3}+\cdots \quad (p) \end{aligned}\]
finden.

Die Zahl \(\xi\) heißt eine \(h\)-fache Wurzel der Gleichung
\[f(x)=0 \quad (p),\]
wenn ihre linke Seite genau durch \((x-\xi)^{h}\) teilbar ist; dies ist, wie aus \Go{or-eq-540-1}{(1)} unmittelbar hervorgeht, dann und nur dann der Fall, wenn \(f(x)\) selbst und ihre \((h-1)\) ersten Ableitungen für \(x=\xi\) verschwinden, während \(f^{(h)}(\xi)\) von Null verschieden ist. Im folgenden soll immer eine \(h\)-fache Wurzel als äquivalent \(h\) gleichen einfachen Wurzeln angesehen werden. Besitzt die Gleichung \(f(x)=0\) die \(h\)-fache Wurzel \(\xi\), so folgt aus \Go{or-eq-540-1}{(1)}, daß
\[\begin{aligned} f(x) &= (x-\xi)^{h}\left(\frac{f^{(h)}(\xi)}{h!}+\frac{f^{(h+1)}(\xi)}{(h+1)!}(x-\xi)+\cdots\right) \\ &= (x-\xi)^{h}f_{1}(x) \quad (p), \end{aligned}\]
ist, wo \(f_{1}(x)\) eine ganze Funktion des \((n-h)^{\text{ten}}\) Grades ist, welche den Linearfaktor \((x-\xi)\) offenbar nicht mehr enthält. Hieraus geht hervor, daß eine Funktion \(n^{\text{ten}}\) Grades eine Wurzel höchstens \(n\)-fach enthalten kann.

Im Anschluß an diese Betrachtungen beweisen wir den folgenden allgemeinen Satz:

Besitzt die Gleichung \(f(x)=0\) für den Bereich von \(p\) die \(k\) gleichen oder verschiedenen Wurzeln \(\xi_{1}\), \(\xi_{2}\), \(\ldots\) \(\xi_{k}\), so ist ihre linke Seite durch das Produkt der \(k\) zugehörigen Linearfaktoren \((x-\xi_{1})(x-\xi_{2})\ldots(x-\xi_{k})\) teilbar.

Dieser Satz wurde für \(k=1\) soeben bewiesen, und nach der Definition der mehrfachen Wurzeln gilt er auch für ein beliebiges \(k\), falls \NFolio{HN08}{52}alle \(k\) Wurzeln einander gleich sind. Wir nehmen nun an, der Satz sei bereits für einen Wert von \(k\) bewiesen; sind dann \(\xi_{1}\), \(\xi_{2}\) \(\ldots\) \(\xi_{k}\) \(k\) gleiche oder verschiedene Wurzeln von \(f(x)=0\), so besteht die Gleichung:
\[\EqKey{or-eq-550-4}f(x)=(x-\xi_{1})(x-\xi_{2})\cdots(x-\xi_{k})f_{k+1}(x) \quad (p). \tag{4}\]
Wir können ferner annehmen, daß jede dieser Wurzeln bereits so oft aufgenommen ist, als sie überhaupt in \(f(x)\) vorkommt. Ist dann \(\xi_{k+1}\) eine weitere Wurzel unserer Gleichung, so ist diese von allen \(\xi_{1}\), \(\xi_{2}\), \(\ldots\) \(\xi_{k}\) verschieden. Ersetzt man nun in der Gleichung \Go{or-eq-550-4}{(4)} \(x\) durch \(\xi_{k+1}\), so folgt:
\[0=(\xi_{k+1}-\xi_{1})(\xi_{k+1}-\xi_{2})\cdots(\xi_{k+1}-\xi_{k})f_{k+1}(\xi_{k+1}) \quad (p),\]
und dieses Produkt kann nur dann Null sein, wenn mindestens einer seiner Faktoren gleich Null ist; da jedoch nach der Voraussetzung alle Differenzen \((\xi_{k+1}-\xi_{i})\) von Null verschieden sind, so muß \(f_{k+1}(\xi_{k+1})=0\), d. h. \(f_{k+1}(x)=(x-\xi_{k+1})f_{k+2}(x)\), also wegen \Go{or-eq-550-4}{(4)}:
\[f(x)=(x-\xi_{1})\cdots(x-\xi_{k})(x-\xi_{k+1})f_{k+2}(x) \quad (p)\]
sein, und damit ist unsere Behauptung durch den Schluß von \(k\) auf \(k+1\) bewiesen.

Besitzt unsere Gleichung speziell \(n\) gleiche oder verschiedene Wurzeln: \(\xi_{1}\), \(\xi_{2}\), \(\ldots\) \(\xi_{n}\), so ist also:
\[\EqKey{or-eq-551-5}f(x)=A_{0}(x-\xi_{1})(x-\xi_{2})\cdots(x-\xi_{n}) \quad (p), \tag{5}\]
wo \(A_{0}\) offenbar der Koeffizient von \(x^{n}\) in \(f(x)\) ist. Da somit \(f(x)\) eine \((n+1)^{\text{te}}\) Wurzel \(\xi_{n+1}\) nur dann haben kann, wenn in der Identität \Go{or-eq-551-5}{(5)} \(A_{0}=0\) ist, so ergibt sich endlich der Satz:

Eine Gleichung \(n^{\text{ten}}\) Grades kann innerhalb des Bereiches \(K(p)\) nicht mehr als \(n\) Wurzeln haben, es sei denn, daß alle ihre Koeffizienten Null sind.

Auch die Lehre von der Teilbarkeit der ganzen Funktionen können wir in vollem Umfange für den Bereich \(K(p)\) der \(p\)-adischen Zahlen entwickeln, da sie nur die elementaren Rechenoperationen voraussetzt. Eine Funktion \(f(x)\) heißt \Sp{teilbar} durch eine andere \(\delta(x)\), wenn \(f(x)=\delta(x)f_{1}(x)\) und \(f_{1}(x)\) ebenfalls eine ganze Funktion ist. Durch einfache Division kann man sich stets überzeugen, ob \(\delta(x)\) in \(f(x)\) enthalten ist oder nicht.

Zwei ganze Funktionen \(f(x)\) und \(g(x)\) besitzen den gemeinsamen Teiler \(\delta(x)\), wenn \(\delta(x)\) sowohl in \(f(x)\) als in \(g(x)\) enthalten ist. Alle gemeinsamen Teiler \(\delta(x)\) von \(f(x)\) und \(g(x)\) sind die sämtlichen Divisoren ihres größten gemeinsamen Teilers \(d(x)\); dieser kann bekanntlich durch das sogenannte Euklidische Verfahren zur Aufsuchung des größten gemeinsamen Teilers bestimmt werden. Indem ich die bezüglichen Beweise als bekannt voraussetze, will ich das Verfahren selbst \NFolio{HN08}{53}kurz angeben: \(f(x)\) und \(g(x)\) seien bzw. vom Grade \(\mu\) und \(\nu\), und es sei \(\mu\geqq\nu\). Ich bilde dann durch sukzessive Divisionen die Gleichungen:
\[\EqKey{or-eq-554-6}\begin{aligned} f(x) &= g(x)g_{1}(x)+h(x), \\ g(x) &= h(x)h_{1}(x)+k(x), \\ h(x) &= k(x)k_{1}(x)+l(x), \\ \vdots \quad & \\ q(x) &= r(x)r_{1}(x)+s(x), \\ r(x) &= s(x)s_{1}(x), \end{aligned} \quad (p) \tag{6}\]
wo z. B. \(g_{1}(x)\) der Quotient und \(h(x)\) der Rest der Division von \(f(x)\) durch \(g(x)\) ist. Da die Grade der Reste \(h(x)\), \(k(x)\), \(l(x)\), \(\ldots\) beständig abnehmen, muß man nach einer endlichen Anzahl von Divisionen zu einem Abschlusse kommen, und man zeigt dann leicht, daß der letzte von Null verschiedene Divisionsrest \(s(x)=d(x)\) der gesuchte größte gemeinsame Teiler von \(f(x)\) und \(g(x)\) ist. Ist dieser Teiler \(d(x)\) vom nullten Grade, also eine Zahl, so heißen \(f(x)\) und \(g(x)\) \Sp{teilerfremd} oder \Sp{relativ prim}.

Schreibt man die Gleichungen \Go{or-eq-554-6}{(6)} in der Form:
\[\begin{gathered} h(x)=f(x)-g(x)g_{1}(x), \\ k(x)=g(x)-h(x)h_{1}(x), \\ \hdotsfor{1} \\ s(x)=q(x)-r(x)r_{1}(x), \end{gathered} \quad (p) \tag{6a}\]
so erhält man durch sukzessive Elimination von \(h(x)\), \(k(x)\), \(\ldots\) zuletzt eine lineare homogene Darstellung des größten gemeinsamen Teilers \(s(x)=d(x)\) durch \(f(x)\) und \(g(x)\), welche sich in der Form schreiben läßt:
\[\EqKey{or-eq-555-7}f(x)\overline{g}(x)+g(x)\overline{f}(x)=d(x) \quad (p). \tag{7}\]

Sind also \(f(x)\) und \(g(x)\) zwei beliebige ganze Funktionen und \(d(x)\) ihr größter gemeinsamer Teiler für den Bereich von \(p\), so kann man stets zwei Multiplikatoren \(\overline{f}(x)\) und \(\overline{g}(x)\) so bestimmen, daß die Gleichung \Go{or-eq-555-7}{(7)} identisch erfüllt ist.

Sind speziell \(f(x)\) und \(g(x)\) teilerfremd, also ihr größter gemeinsamer Teiler \(d(x)=d\) eine Zahl, so kann man die Gleichung \Go{or-eq-555-7}{(7)} durch \(d\) dividieren. Ersetzt man dann die Multiplikatoren \(\frac{\overline{f}(x)}{d}\) und \(\frac{\overline{g}(x)}{d}\) wieder durch \(\overline{f}(x)\) und \(\overline{g}(x)\), so ergibt sich der speziellere Satz:

Sind \(f(x)\) und \(g(x)\) zwei teilerfremde ganze Funktionen, so kann man zwei Multiplikatoren \(\overline{f}(x)\) und \(\overline{g}(x)\) auf rationalem Wege so bestimmen, daß:
\[f(x)\overline{g}(x)+g(x)\overline{f}(x)=1 \tag{7a}\]
ist.

\NFolio{HN08}{54}\Head{\SecKey{B3-s3}\HeadMark{B3-h559}{§ 3. Die Resultante zweier Funktionen}§ 3. Die Resultante zweier Funktionen.}
Mit Hilfe der im vorigen Abschnitt gefundenen Resultate wollen wir nun einen aus den Koeffizienten zweier Funktionen
\[\begin{aligned} f(x) &= A_{0}x^{\mu}+A_{1}x^{\mu-1}+\cdots+A_{\mu}, \\ g(x) &= B_{0}x^{\nu}+B_{1}x^{\nu-1}+\cdots+B_{\nu} \end{aligned} \tag{1}\]
gebildeten Ausdruck \(R(f, g)\) angeben, dessen Verschwinden die notwendige und hinreichende Bedingung dafür ist, daß jene beiden Funktionen einen gemeinsamen Teiler haben; dieser Ausdruck wird \Sp{die Resultante} jener beiden Funktionen genannt und ist für unsere weiteren Betrachtungen von besonderer Wichtigkeit.

Die beiden Funktionen \(f(x)\) und \(g(x)\) besitzen dann und nur dann einen gemeinsamen Teiler, wenn man zwei Multiplikatoren \(f_{1}(x)\) und \(g_{1}(x)\) von niedrigerem als dem \(\mu^{\text{ten}}\) bzw. \(\nu^{\text{ten}}\) Grade so bestimmen kann, daß
\[\EqKey{or-eq-561-2}f(x)g_{1}(x)+g(x)f_{1}(x)=0 \quad (p) \tag{2}\]
ist.

Ist nämlich \(d(x)\) jener gemeinsame Teiler, und setzt man:
\[f(x)=d(x)f_{1}(x), \quad g(x)=-d(x)g_{1}(x),\]
so ergibt sich durch Elimination von \(d(x)\) unmittelbar die obige Gleichung. Besteht umgekehrt jene Gleichung \Go{or-eq-561-2}{(2)}, und nehmen wir an, \(f(x)\) und \(g(x)\) seien teilerfremd, so kann man, wie oben gezeigt wurde, zwei andere Multiplikatoren \(\overline{f}(x)\) und \(\overline{g}(x)\) so bestimmen, daß
\[\EqKey{or-eq-562-2a}f(x)\overline{g}(x)+g(x)\overline{f}(x)=1 \quad (p) \tag{2a}\]
ist. Eliminiert man nun aus \Go{or-eq-561-2}{(2)} und \Go{or-eq-562-2a}{(2a)} \(f(x)\), so würde sich:
\[\EqKey{or-eq-562-2b}g(x)(f_{1}(x)\overline{g}(x)-g_{1}(x)\overline{f}(x))=-g_{1}(x) \quad (p) \tag{2b}\]
ergeben, und es müßte also entweder \(g_{1}(x)\) durch \(g(x)\) teilbar sein, was unmöglich ist, da \(g_{1}(x)\) höchstens vom \(\nu-1^{\text{ten}}\) Grade ist, oder es müßte der Koeffizient von \(g(x)\) in \Go{or-eq-562-2b}{(2b)} gleich Null sein, aber auch dies ist unmöglich, da ja dann auch \(g_{1}(x)\) gleich Null sein würde.

Es seien nun
\[\begin{aligned} f_{1}(x) &= C_{0}x^{\mu-1}+C_{1}x^{\mu-2}+\cdots+C_{\mu-1}, \\ g_{1}(x) &= D_{0}x^{\nu-1}+D_{1}x^{\nu-2}+\cdots+D_{\nu-1} \end{aligned} \tag{3}\]
zwei noch unbekannte Funktionen des \(\mu-1^{\text{ten}}\) bzw. \(\nu-1^{\text{ten}}\) Grades; sucht man dann die Koeffizienten \(C_{i}\) und \(D_{k}\) so zu bestimmen, daß die Gleichung \Go{or-eq-561-2}{(2)} identisch erfüllt wird, so erhält man für diese \(\mu+\nu\) Koeffizienten ebensoviele lineare homogene Gleichungen:
\NFolio{HN08}{55}\[\begin{array}{lll} A_{0}D_{0} & +B_{0}C_{0} & =0, \\ A_{1}D_{0}+A_{0}D_{1} & +B_{1}C_{0}+B_{0}C_{1} & =0, \\ \hdotsfor{3} \\ \hdotsfor{3} \end{array} \tag{4}\]
welche besagen, daß die Koeffizienten von \(x^{\mu+\nu-1}\), \(x^{\mu+\nu-2}\), \(\cdots\) \(x\), \(1\) einzeln gleich Null sein müssen. Da aber ein System solcher Gleichungen dann und nur dann durch nicht sämtlich verschwindende Werte der Unbekannten \(C_{i}\), \(D_{k}\) befriedigt werden kann, wenn ihre Determinante gleich Null ist, so gibt das Verschwinden jener Determinante die notwendige und hinreichende Bedingung für die Existenz eines gemeinsamen Teilers von \(f(x)\) und \(g(x)\), ist also die gesuchte Resultante.

Vertauscht man in ihr noch die Zeilen und Kolonnen, so kann die Eliminationsresultante der beiden Funktionen \(f(x)\) und \(g(x)\) folgendermaßen geschrieben werden:
\[R(f, g)=\left|\begin{array}{ll} A_{0}, & A_{1}, \ldots A_{\mu}\ 0\ldots\ldots 0 \\ 0 & A_{0}, A_{1}\ldots A_{\mu}\ldots\ldots 0 \\ \vdots & \\ 0 & 0\ldots 0\ A_{0}, A_{1}\ldots\ldots A_{\mu} \\ B_{0}, & B_{1}, \ldots\ldots B_{\nu}\ 0\ldots 0 \\ 0 & B_{0}, B_{1}\ldots\ldots B_{\nu}\ldots 0 \\ \vdots & \\ 0 & 0\ldots 0\ B_{0}, B_{1}\ldots\ldots B_{\nu}. \end{array}\right|\begin{array}{l} \left.\vphantom{\begin{array}{l} A_{0} \\ 0 \\ \vdots \\ 0 \end{array}}\right\}(\nu\text{ Zeilen}) \\ \left.\vphantom{\begin{array}{l} B_{0} \\ 0 \\ \vdots \\ 0 \end{array}}\right\}(\mu\text{ Zeilen}) \end{array} \tag{5}\]

Aus dieser Darstellung der Resultante ziehe ich zunächst einige Folgerungen, welche später benutzt werden sollen. Es sei speziell
\[f(x)=x-\xi\]
eine lineare Funktion, also
\[A_{0}=1, \quad A_{1}=-\xi, \quad \mu=1.\]
Dann ist:
\[R(x-\xi, g(x))=\begin{vmatrix} 1, & -\xi & 0 & \ldots & & 0 \\ 0 & 1, & -\xi & \ldots & & 0 \\ \vdots & & & & & \\ 0 & 0 & 0 & \ldots & 1, & -\xi \\ B_{0} & B_{1} & B_{2} & \ldots & B_{\nu-1}, & B_{\nu} \end{vmatrix}. \tag{5a}\]
Man erkennt sehr leicht, daß der Wert der rechts stehenden Determinante gleich \(g(\xi)\) ist; addiert man nämlich die mit \(\xi\) multiplizierte erste Kolonne zur zweiten, addiert man hierauf die mit \(\xi\) multiplizierte zweite Kolonne zur dritten und fährt so fort, so fallen zuletzt alle Elemente \NFolio{HN08}{56}\(-\xi\) rechts von der Diagonalreihe fort, und die Determinante erhält den Wert:
\[R((x-\xi), g(x))=\begin{vmatrix} 1 & 0 & 0 & \ldots & 0 & 0 \\ 0 & 1 & 0 & \ldots & 0 & 0 \\ \vdots & & & & & \\ 0 & 0 & 0 & \ldots & 1 & 0 \\ \overline{B}_{0} & \overline{B}_{1} & \overline{B}_{2} & \ldots & \overline{B}_{\nu-1} & \overline{B}_{\nu} \end{vmatrix}=\overline{B}_{\nu},\]
wo allgemein \(\overline{B}_{i}\) der Wert ist, in den \(B_{i}\) durch jene Umformungen übergeht. Da aber offenbar
\[\overline{B}_{\nu}=B_{0}\xi^{\nu}+B_{1}\xi^{\nu-1}+\cdots+B_{\nu}=g(\xi)\]
wird, so ergibt sich wirklich:
\[R(x-\xi, g(x))=g(\xi). \tag{6}\]
In der Tat ist ja \(g(\xi)\) stets und nur dann Null, wenn \(x-\xi\) und \(g(x)\) den gemeinsamen Teiler \(x-\xi\) haben.

Einen besonders wichtigen speziellen Fall der Resultanten erhält man, wenn man annimmt, daß die zweite Funktion
\[g(x)=f'(x)=\mu A_{0}x^{\mu-1}+(\mu-1)A_{1}x^{\mu-2}+\cdots+A_{\mu-1}\]
die Ableitung der ersten ist. Diese Resultante:
\[Rf((x)\Sic{94}, f'(x))=\left|\begin{array}{l} A_{0}\ldots\ldots A_{\mu}\ 0\ldots\ldots 0 \\ 0\ A_{0}\ldots\ldots A_{\mu}\ldots\ldots 0 \\ \hdotsfor{1} \\ 0\ 0\ldots A_{0}\ldots\ldots A_{\mu} \\ \mu A_{0}\ldots\ldots A_{\mu-1}\ 0\ldots\ldots 0 \\ 0\ \mu A_{0}\ldots\ldots A_{\mu-1}\ldots 0 \\ \quad\quad\ddots \\ 0\ 0\ldots\ldots\mu A_{0}\ldots A_{\mu-1} \end{array}\right|\begin{array}{l} \left.\vphantom{\begin{array}{l} A_{0} \\ 0 \\ \vdots \\ 0 \end{array}}\right\}(\mu-1)\text{ Zeilen} \\ \left.\vphantom{\begin{array}{l} A_{0} \\ 0 \\ \ddots \\ 0 \end{array}}\right\}\mu\text{ Zeilen} \end{array} \tag{7}\]
nennt man \Sp{die Diskriminante der Funktion} \(f(x)\) und bezeichnet sie durch \(D(f(x))\). Sie verschwindet also dann und nur dann, wenn \(f(x)\) mit seiner Ableitung einen gemeinsamen Teiler hat, und dies tritt immer ein, wenn \(f(x)\) auch nur einen quadratischen Faktor besitzt. Denn ist dies der Fall, und ist
\[f(x)=(d(x))^{2}f_{1}(x),\]
so ist ja die Ableitung
\[f'(x)=2d(x)d'(x)f_{1}(x)+(d(x))^{2}f_{1}'(x)\]
offenbar durch \(d(x)\) ebenfalls teilbar, d. h. es ist wirklich
\[R(f(x), f'(x))=0.\]

\NFolio{HN08}{57}\Head{\SecKey{B3-s4}\HeadMark{B3-h567}{§ 4. Elementare Eigenschaften der Resultanten und Diskriminanten}§ 4. Elementare Eigenschaften der Resultanten und Diskriminanten.}
Ich gebe zuerst einige einfache Eigenschaften der Resultante \(R(f, g)\) an, welche sich aus der Natur der sie darstellenden Determinante \Go{or-eq-577-5}{(5)} a. S. 55 fast unmittelbar ablesen lassen.

I. Vertauscht man in dieser Determinante die erste Funktion \(f(x)\) mit der zweiten \(g(x)\), so ergibt sich sofort
\[\EqKey{or-eq-569-1}R(g, f)=(-1)^{\mu\nu}R(f, g), \tag{1}\]
denn dieser Vertauschung entsprechen offenbar in jener Determinante \(\mu\nu\) Zeilenvertauschungen.

II Es sei ferner \(\nu>\mu\); bildet man dann die Eliminationsresultante
\[R(f(x), g(x)+cx^{\nu-\mu-\lambda}f(x))\]
der beiden Funktionen:
\[\begin{gathered} f(x)=A_{0}x^{\mu}+A_{1}x^{\mu-1}+\cdots+A_{\mu}, \\ \overline{g}(x)=g(x)+cx^{\nu-\mu-\lambda}f(x)=B_{0}x^{\nu}+\cdots+(B_{\lambda}+cA_{0})x^{\nu-\lambda}+ \\ +(B_{\lambda+1}+cA_{1})x^{\nu-\lambda-1}+\cdots, \end{gathered}\]
wo \(\lambda\) eine der Zahlen \(0\), \(1\), \(\ldots\) \(\nu-\mu\) bedeuten kann, so unterscheiden sich die Koeffizienten von \(\overline{g}(x)\) von den entsprechenden von \(g(x)\) nur dadurch, daß \(B_{\lambda}\), \(B_{\lambda+1}\), \(\ldots\) \(B_{\lambda+\mu}\) bzw. um \(cA_{0}\), \(cA_{1}\), \(\ldots\) \(cA_{\mu}\) vermehrt sind. Die Determinante für \(R(f, \overline{g})\) geht also einfach dadurch aus \(R(f, g)\) in \Go{or-eq-577-5}{(5)} hervor, daß zu der ersten, zweiten, \(\ldots\) \(\mu^{\text{ten}}\) Zeile der \(B\) bzw. die mit \(c\) multiplizierte \((\lambda+1)^{\text{te}}\), \((\lambda+2)^{\text{te}}\), \(\ldots\) \((\lambda+\mu)^{\text{te}}\) Zeile der \(A\) addiert wird. Da aber diese Operationen den Wert einer Determinante nicht ändern, so ergibt sich die Gleichung:
\[R(f(x), g(x)+cx^{\nu-\mu-\lambda}f(x))=R(f(x), g(x)).\]

Es sei jetzt allgemeiner
\[h(x)=C_{0}x^{\nu-\mu}+C_{1}x^{\nu-\mu-1}+\cdots+C_{\nu-\mu}\]
eine beliebige ganze Funktion von nicht höherem als dem \((\nu-\mu)^{\text{ten}}\) Grade. Dann folgt aus dem soeben bewiesenen Satze sofort, daß:
\[R(f(x), g(x)+h(x)f(x))=R(f(x), g(x)) \tag{2}\]
ist, denn man braucht diesen Satz nur für
\[\lambda=0, 1, \ldots\nu-\mu\]
sukzessive anzuwenden, um die Richtigkeit der letzten Gleichung zu beweisen. Derselbe Satz gilt auch, wenn \(h(x)\) eine ganze Funktion beliebigen Grades von \(x\) ist, nur tritt in diesem Falle noch eine gewisse Potenz von \(A_{0}\) bzw. \(B_{0}\) als Faktor auf; der einfache Beweis dieser Tatsache, welcher ganz analog geführt wird, mag dem Leser überlassen bleiben.

III. Fast ebenso einfach kann die folgende dritte Eigenschaft der Resultante bewiesen werden.

\NFolio{HN08}{58}Sind
\[\begin{aligned} h(x) &= H_{0}x^{\alpha}+H_{1}x^{\alpha-1}+\cdots+H_{\alpha}, \\ k(x) &= K_{0}x^{\beta}+K_{1}x^{\beta-1}+\cdots+K_{\beta} \end{aligned}\]
zwei beliebige Funktionen, so besteht die Gleichung:
\[\EqKey{or-eq-573-3}R(h(x)k(x), g(x))=R(h(x), g(x))\cdot R(k(x), g(x)). \tag{3}\]
Zum Beweise dieses Satzes stellen wir (nach dem Vorgange von E. \Sp{Netto} Algebra § 152) die beiden auf der rechten Seite von \Go{or-eq-573-3}{(3)} stehenden Resultanten als Determinanten \((\alpha+\beta+\nu)^{\text{ter}}\) Ordnung dar und beweisen, daß ihr nach dem Multiplikationssatze gebildetes Produkt der linksstehenden Resultante gleich ist. Es ist nämlich:
\[B_{\nu}^{\beta}\cdot R(h(x), g(x))=\left|\begin{array}{lll|lll} H_{0} & \ldots\ldots H_{\alpha} & \ldots & & & \\ \vdots & & & & & \\ 0 & \ldots H_{0}\ldots\ldots & H_{\alpha} & \ldots & \ldots & \ldots \\ B_{0} & \ldots\ldots B_{\nu} & \ldots & \ldots & \ldots & \ldots \\ \vdots & & & & & \\ 0 & \ldots B_{0}\ldots\ldots & B_{\nu} & \ldots & \ldots & \ldots \\ \cline{1-3} 0 & \quad 0\ldots\ldots & \multicolumn{1}{l}{0} & B_{\nu} & & \\ & & \multicolumn{1}{l}{} & & \ddots & \\ 0 & \ldots 0\ldots\ldots & \multicolumn{1}{l}{0} & & & B_{\nu} \end{array}\right|\begin{array}{l} \left.\vphantom{\begin{array}{l} H_{0} \\ \vdots \\ 0 \end{array}}\right\}\nu\text{ Zeilen} \\ \left.\vphantom{\begin{array}{l} B_{0} \\ \vdots \\ 0 \end{array}}\right\}\alpha\text{ Zeilen} \\ \left.\vphantom{\begin{array}{l} 0 \\ \ddots \\ 0 \end{array}}\right\}\beta\text{ Zeilen} \end{array}\]
denn die rechtsstehende Determinante geht ja aus der Determinante für \(R(h(x), g(x))\) durch Ränderung mit \(\beta\) Zeilen und Kolonnen hervor, welche nur in der Diagonale das Element \(B_{\nu}\) und sonst lauter Nullen enthalten. Ebenso leicht erkennt man, daß:
\[K_{0}^{\alpha}\cdot R(k(x), g(x))=\left|\begin{array}{lll|lll} K_{0} & \ldots K_{\beta} & \multicolumn{1}{l}{} & & & \\ & K_{0}\ldots\ldots & \multicolumn{1}{l}{K_{\beta}} & & & \\ & \quad\ddots & \multicolumn{1}{l}{} & & & \\ & & \multicolumn{1}{l}{K_{0}} & \ldots\ldots K_{\beta} & & \\ \cline{4-6} & & & K_{0} & \ldots\ldots K_{\beta} & \\ & & & \quad\ddots & & \\ & & & & K_{0}\ldots & K_{\beta} \\ & & & B_{0} & \ldots\ldots B_{\nu} & \\ & & & \quad\ddots & & \\ & & & & B_{0}\ldots\ldots & B_{\nu} \end{array}\right|\begin{array}{l} \left.\vphantom{\begin{array}{l} K_{0} \\ K_{0} \\ \ddots \\ K_{0} \end{array}}\right\}\alpha\text{ Zeilen} \\ \left.\vphantom{\begin{array}{l} K_{0} \\ \ddots \\ K_{0} \end{array}}\right\}\nu\text{ Zeilen} \\ \left.\vphantom{\begin{array}{l} B_{0} \\ \ddots \\ B_{0} \end{array}}\right\}\beta\text{ Zeilen} \end{array}\]
ist, denn hier ist die aus den \((\nu+\beta)\) letzten Zeilen und Kolonnen gebildete Unterdeterminante gleich \(R(k(x), g(x))\), und an sie schließen sich nach links und nach oben die \(\alpha\) rändernden Spalten und Zeilen an.

\NFolio{HN08}{59}Bildet man nun das Produkt dieser beiden Determinanten in der gewöhnlichen Weise, daß die Zeilen der ersten mit den Kolonnen der zweiten multipliziert werden, so erhält man eine Determinante der \((\alpha+\beta+\nu)^{\text{ten}}\) Ordnung, deren erste \(\nu\) Zeilen völlig mit denjenigen der Resultante von
\[h(x)k(x)=H_{0}K_{0}x^{\alpha+\beta}+(H_{0}K_{1}+H_{1}K_{0})x^{\alpha+\beta-1}+\cdots+H_{\alpha}K_{\beta}\]
und \(g(x)\) übereinstimmen, aber auch die \(\alpha+\beta\) letzten Zeilen können leicht durch Zeilenverbindungen unter Heraussetzung von \(K_{0}^{\alpha}B_{\nu}^{\beta}\) in die entsprechenden Zeilen jener Resultante \(R(h(x)k(x), g(x))\) verwandelt werden. Und damit ist jener Satz vollständig bewiesen.

Wegen des Vertauschungssatzes (I) besteht dieselbe Gleichung auch in dem Falle, daß die zweite Funktion \(g(x)\) gleich dem Produkte zweier Faktoren niedrigeren Grades ist, und der Satz läßt sich offenbar auch auf den Fall von mehr als zwei Faktoren ausdehnen.

Ich gebe zuerst einige einfache Anwendungen dieses wichtigen Satzes: Ist \(f(x)=(f_{0}(x))^{s}\) die Potenz einer anderen Funktion, so folgt aus dem soeben bewiesenen Theorem:
\[R(f_{0}(x)^{s}, g(x))=R(f_{0}(x), g(x))^{s}, \tag{4}\]
also speziell für \(f_{0}(x)=x-\xi\), nach \Go{or-eq-579-6}{(6)} a. S. 56
\[R((x-\xi)^{s}, g(x))=g(\xi)^{s}. \tag{4a}\]

Besonders einfach wird der Ausdruck für die Resultante zweier Funktionen, von denen die eine, etwa die erste, in lauter Linearfaktoren zerfällt. Ist nämlich
\[f(x)=(x-\xi_{1})(x-\xi_{2})\cdots(x-\xi_{\mu}),\]
so ergibt sich aus dem Satze \Go{or-eq-573-3}{(3)}:
\[\EqKey{or-eq-577-5}\begin{aligned} R(f(x), g(x)) &= R\left(\prod_{i}(x-\xi_{i}), g(x)\right)=\prod_{i}R(x-\xi_{i}, g(x)) \\ &= \prod_{i}g(\xi_{i})=g(\xi_{1})g(\xi_{2})\cdots g(\xi_{\mu}). \end{aligned} \tag{5}\]
Ist auch \(g(x)\) gleich dem Produkte von \(\nu\) Linearfaktoren, ist also:
\[g(x)=B_{0}(x-\eta_{1})(x-\eta_{2})\cdots(x-\eta_{\nu}),\]
so ergibt die soeben gefundene Formel
\[R(f(x), g(x))=B_{0}^{\mu}\cdot\prod_{i=1}^{\mu}\prod_{k=1}^{\nu}(\xi_{i}-\eta_{k}).\]

Nehmen wir auch in \(f(x)\) den Koeffizienten \(A_{0}\) nicht gleich Eins an, so folgt unter Anwendung des Vertauschungssatzes \Go{or-eq-569-1}{(1)} leicht das allgemeine Theorem:

\NFolio{HN08}{60}Die Resultante zweier in Linearfaktoren zerlegbarer Funktionen:
\[f(x)=A_{0}(x-\xi_{1})\cdots(x-\xi_{\mu}), \quad g(x)=B_{0}(x-\eta_{1})\cdots(x-\eta_{\nu})\]
ist durch die einfachen Gleichungen
\[\EqKey{or-eq-579-6}\begin{aligned} R(f(x), g(x)) &= A_{0}^{\nu}B_{0}^{\mu}\prod_{i=1}^{\mu}\prod_{k=1}^{\nu}(\xi_{i}-\eta_{k})=A_{0}^{\nu}\cdot\prod_{i=1}^{\mu}g(\xi_{i}) \\ &= (-1)^{\mu\nu}\cdot B_{0}^{\mu}\prod_{k=1}^{\nu}f(\eta_{k}) \end{aligned} \tag{6}\]
gegeben.

Bei diesen Darstellungen sieht man ohne weiteres, daß \(R(f, g)\) dann und nur dann verschwindet, wenn \(f(x)\) und \(g(x)\) mindestens einen Linearfaktor gemeinsam haben, d. h. wenn mindestens ein \(\xi_{i}=\eta_{k}\) ist. Auch die vorher durch allerdings sehr einfache Determinantenbetrachtungen bewiesenen drei fundamentalen Eigenschaften der Resultante werden in diesem Falle alle trivial. Erst später werden wir beweisen, daß \Sp{jede} Funktion \(f(x)\) mit beliebigen \(p\)-adischen Koeffizienten auf eine einzige Weise in ein Produkt \(p\)-adischer Linearfaktoren \(x-\xi_{i}\) zerlegt werden kann. Da wir aber den Beweis dafür gerade unter Benutzung jener drei Eigenschaften der Resultante führen werden, so wurden diese hier auf direktem Wege erwiesen.

Ein für die folgenden Untersuchungen besonders wichtiges Resultat erhält man, wenn man die soeben bewiesenen Sätze auf die Diskriminanten anwendet, welche ja spezielle Resultanten sind.

Ist
\[f(x)=h(x)k(x)\]
eine Funktion \(n^{\text{ten}}\) Grades, welche gleich dem Produkt zweier Faktoren \(\alpha^{\text{ten}}\) und \(\beta^{\text{ten}}\) Grades ist, so ergibt sich aus den erwähnten Sätzen die Gleichung:
\[\begin{aligned} D(f(x)) &= R(f(x), f'(x))=R(h(x)k(x), h(x)k'(x)+k(x)h'(x)) \\ &= R(h(x), h(x)k'(x)+k(x)h'(x))\cdot R(k(x), h(x)k'(x)+k(x)h'(x)) \\ &= R(h(x), k(x)h'(x))\cdot R(k(x), h(x)k'(x)) \\ &= R(h(x), h'(x))\cdot R(k(x), k'(x))\cdot R(h(x), k(x))\cdot R(k(x), h(x)), \end{aligned}\]
es gilt also die wichtige Gleichung:
\[\EqKey{or-eq-582-7}D(h(x)\cdot k(x))=(-1)^{\alpha\beta}D(h(x))D(k(x))R^{2}(h(x), k(x)). \tag{7}\]

Ist speziell:
\[f(x)=A_{0}(x-\xi_{1})\cdots(x-\xi_{\mu})\] \NFolio{HN08}{61}eine Funktion, welche in lauter Linearfaktoren zerfällt, so folgt aus der Gleichung \Go{or-eq-577-5}{(5)} a. S. 59\Sic{95}:
\[\begin{aligned} D(f(x))=R(f(x), f'(x)) &= A_{0}^{\mu-1}f'(\xi_{1})f'(\xi_{2})\cdots f'(\xi_{\mu}) \\ &= A_{0}^{2\mu-1}(\xi_{1}-\xi_{2})(\xi_{1}-\xi_{3})\cdots(\xi_{\mu}-\xi_{\mu-1}), \end{aligned} \tag{8}\]
oder, wenn man die nur durch ihr Vorzeichen sich unterscheidenden Faktoren zusammenfaßt:
\[D(f(x))=(-1)^{\frac{\mu(\mu-1)}{2}}\cdot A_{0}^{2\mu-1}(\xi_{1}-\xi_{2})^{2}(\xi_{1}-\xi_{3})^{2}\cdots(\xi_{\mu-1}-\xi_{\mu})^{2}; \tag{8a}\]
hier erkennt man ohne weiteres, daß \(D(f(x))\) dann und nur dann verschwindet, wenn mindestens zwei unter den \(\mu\) Wurzeln \(\xi_{1}\), \(\ldots\) \(\xi_{\mu}\) einander gleich sind. Unter dieser Voraussetzung wird auch die Richtigkeit der Gleichung \Go{or-eq-582-7}{(7)} fast evident; jedoch werde der Beweis dafür dem Leser überlassen.

\selectlanguage{german}\frenchspacing
\UnitStart{B4}{CHAPTER 4}{Zerlegung der ganzen Funktionen}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~62--94}
\PaperTitle{\NFolio{HN08}{62}Viertes Kapitel.\NL Die Zerlegung der ganzen Funktionen mit \(p\)-adischen Koeffizienten in ihre irreduktiblen Faktoren.}
\Head{\SecKey{B4-s1}\HeadMark{B4-h584}{§ 1. Beweis eines Hilfssatzes}§ 1. Beweis eines Hilfssatzes.}
Die Determinantendarstellung der Resultante \(R(f, g)\) benutze ich jetzt zum Beweise eines Satzes, welcher für die folgenden Untersuchungen von fundamentaler Bedeutung ist.

Es seien wieder:
\[\begin{aligned} f(x) &= A_{0}x^{\mu}+A_{1}x^{\mu-1}+\cdots+A_{\mu}, \\ g(x) &= B_{0}x^{\nu}+B_{1}x^{\nu-1}+\cdots+B_{\nu} \end{aligned} \tag{1}\]
zwei teilerfremde ganze Funktionen \(\mu^{\text{ten}}\) und \(\nu^{\text{ten}}\) Grades von \(x\) mit ganzzahligen \(p\)-adischen Koeffizienten; dann ist ihre Resultante:
\[R(f, g)=p^{\varrho}E \tag{2}\]
eine von Null verschiedene ganze \(p\)-adische Zahl, deren Ordnungszahl \(\varrho\) sein möge.

Es sei nun:
\[F(x)=F_{0}x^{\mu+\nu-1}+F_{1}x^{\mu+\nu-2}+\cdots+F_{\mu+\nu-1} \tag{3}\]
eine beliebige Funktion mit ganzzahligen \(p\)-adischen Koeffizienten. Dann kann man stets und zwar auf eine einzige Weise zwei Multiplikatoren:
\[\begin{aligned} f_{1}(x) &= C_{0}x^{\mu-1}+C_{1}x^{\mu-2}+\cdots+C_{\mu-1}, \\ g_{1}(x) &= D_{0}x^{\nu-1}+D_{1}x^{\nu-2}+\cdots+D_{\nu-1} \end{aligned}\]
bzw. vom \((\mu-1)^{\text{ten}}\) und \((\nu-1)^{\text{ten}}\) Grade mit \(p\)-adischen Koeffizienten so bestimmen, daß
\[\EqKey{or-eq-587-4}f(x)g_{1}(x)+g(x)f_{1}(x)=F(x) \tag{4}\]
ist. Multipliziert man nämlich die linke Seite aus, und setzt dann die Koeffizienten von \(x^{\mu+\nu-1}\), \(x^{\mu+\nu-2}\), \(\ldots\) \(x\), \(1\) auf beiden Seiten gleich, so erhält man genau, wie a. S. 55, die \(\mu+\nu\) Gleichungen:
\NFolio{HN08}{63}\[\EqKey{or-eq-587-4a}\begin{array}{lll} A_{0}D_{0} & +B_{0}C_{0} & =F_{0}, \\ A_{1}D_{0}+A_{0}D_{1} & +B_{1}C_{0}+B_{0}C_{1} & =F_{1}, \\ \hdotsfor{3} \end{array} \tag{4a}\]
deren Determinante eben die Resultante \(R(f, g)\), also von Null verschieden ist. Wie also auch die Koeffizienten \(F_{i}\) von \(F(x)\) gewählt sein mögen, immer kann man diese Funktion auf eine einzige Weise in der Form \Go{or-eq-587-4}{(4)} darstellen.

Aus den linearen Gleichungen \Go{or-eq-587-4a}{(4a)} bestimmen sich die Koeffizienten \(C_{i}\) und \(D_{k}\) als Brüche, deren gemeinsamer Nenner die Resultante \(R(f, g)=p^{\varrho}E\), und deren Zähler eine homogene lineare Funktion von \(F_{0}\), \(F_{1}\), \(\ldots\) \(F_{\mu+\nu-1}\) mit ganzzahligen Koeffizienten ist. Besitzt also \(F(x)\) den Zahlenteiler \(p^{r}\), ist also:
\[F(x)=p^{r}F_{0}(x),\]
wo \(F_{0}(x)\) eine primitive Funktion ist, so sind alle Koeffizienten \(F_{i}\) durch \(p^{r}\) teilbar. Daher sind alle Koeffizienten \(C_{i}\) und \(D_{k}\) mindestens durch \(p^{r-\varrho}\) teilbar, d. h. die Multiplikatoren \(f_{1}(x)\) und \(g_{1}(x)\) haben mindestens den Zahlenteiler \(p^{r-\varrho}\). Ist also \(r\geqq\varrho\), so besitzen die Multiplikatoren \(f_{1}(x)\) und \(g_{1}(x)\) sicher ebenfalls ganzzahlige \(p\)-adische Koeffizienten. So ergibt sich der folgende wichtige Satz:

Sind \(f(x)\) und \(g(x)\) zwei ganze ganzzahlige teilerfremde Funktionen vom \(\mu^{\text{ten}}\) und \(\nu^{\text{ten}}\) Grade, deren Eliminationsresultante die Ordnungszahl \(\varrho\) besitzt, so kann man jede Funktion
\[F(x)=p^{r}F_{0}(x), \tag{3}\]
deren Grad kleiner als \(\mu+\nu\), und deren Zahlenteiler \(p^{r}\) gleich oder größer als \(p^{\varrho}\) ist, auf eine einzige Weise in der Form:
\[F(x)=f(x)g_{1}(x)+g(x)f_{1}(x) \tag{4}\]
so darstellen, daß die Grade der Multiplikatoren \(f_{1}(x)\) und \(g_{1}(x)\) bzw. kleiner als \(\mu\) und \(\nu\), und daß ihre Zahlenteiler mindestens gleich \(p^{r-\varrho}\) sind.

\Head{\SecKey{B4-s2}\HeadMark{B4-h590}{§ 2. Die primären und die irreduktiblen Funktionen mit p-adischen Koeffizienten}§ 2. Die primären und die irreduktiblen Funktionen mit \(p\)-adischen Koeffizienten.}
Auf dem im vorigen Abschnitte bewiesenen Hilfssatze beruht nun die Möglichkeit, die ganzen Funktionen von \(x\) in ihre einfachsten Bestandteile, die irreduktibeln \(p\)-adischen Faktoren zu zerlegen. Wir nennen, entsprechend den Definitionen der gewöhnlichen Algebra, eine Funktion \(f(x)\) \Sp{unzerlegbar oder irreduktibel im} \NFolio{HN08}{64}\Sp{Bereiche der \(p\)-adischen Zahlen}, wenn sie nicht in Faktoren niedrigeren Grades mit \(p\)-adischen Koeffizienten zerlegt werden kann. So sind z. B. offenbar alle Linearfaktoren \(Ax-B\) irreduktibel. Dagegen ist die quadratische Funktion \(x^{2}-A\) nur dann irreduktibel für den Bereich von \(p\), wenn sich innerhalb desselben die Quadratwurzel aus \(A\) nicht ausziehen läßt. So ist z. B.
\[x^{2}+1=(x-2,121\cdots)(x-3,323\cdots) \quad (5)\]
innerhalb \(K(5)\) zerlegbar, dagegen \(x^{2}-2\) in demselben Bereiche unzerlegbar. Ferner ist:
\[x^{3}-2=(x-3,0221\cdots)(x^{2}+3,0221\cdots x+4,1240\cdots) \quad (5)\]
innerhalb \(K(5)\) zerlegbar, während die auf der rechten Seite auftretende Funktion zweiten Grades für diesen Bereich irreduktibel ist. Aus den angeführten Beispielen geht hervor, daß eine für den Bereich \(K(1, x)\) irreduktible Funktion innerhalb des Bereiches der \(p\)-adischen Zahlen noch in Faktoren niedrigeren Grades zerfallen kann; denn es fällt ja hier die Beschränkung weg, daß die Koeffizienten rationale, d. h. periodische \(p\)-adische Zahlen sein sollen. Unser Begriff der Irreduktibilität ist also enger als der gewöhnliche.

Zunächst ist eine irreduktible Funktion nur bis auf einen multiplikativen Zahlenfaktor bestimmt. Wir wollen auch diesen Zahlenfaktor für alle reduktiblen und irreduktiblen Funktionen ein für allemal dadurch fixieren, daß wir eine bestimmte unter diesen verschiedenen Funktionen als \Sp{primär} bezeichnen:

Eine Funktion:
\[F(x)=p^{\alpha}x^{m}+A_{1}x^{m-1}+\cdots+A_{m} \tag{1}\]
soll primär heißen, wenn sie primitiv ist, und wenn zugleich der Koeffizient der höchsten Potenz \(A_{0}=p^{\alpha}\) eine reine Potenz von \(p\) ist.

Jede Funktion \(F(x)\) läßt sich dann offenbar auf eine einzige Weise in der Form:
\[F(x)=A\cdot F_{0}(x) \tag{1a}\]
darstellen, wo \(A=p^{\delta}\cdot E\) ein Zahlenfaktor und \(F_{0}(x)\) eine primäre Funktion ist. Das Produkt
\[F_{0}(x)G_{0}(x)=(p^{\alpha}x^{m}+\cdots)(p^{\beta}x^{n}\Sic{96}\cdots)=p^{\alpha+\beta}x^{m+n}+\cdots\]
zweier primären Funktionen ist wieder primär, da dasselbe ebenfalls keinen Zahlenteiler hat. Zerfällt endlich eine primäre Funktion \(F_{0}(x)\) in ein Produkt zweier Faktoren niedrigeren Grades, ist also:
\[\EqKey{or-eq-594-2}F_{0}(x)=f(x)g(x) \tag{2}\] \NFolio{HN08}{65}so ist dieselbe Funktion auch gleich dem Produkte zweier \Sp{primärer} Faktoren derselben Grade. In der Tat, sei \(f(x)\) noch nicht primär, und es sei \(f(x)=af_{0}(x)\), wo \(f_{0}(x)\) primär ist. Schreibt man dann \Go{or-eq-594-2}{(2)} in der Form:
\[F_{0}(x)=f_{0}(x)(ag(x))=f_{0}(x)g_{0}(x),\]
so muß \(ag(x)=g_{0}(x)\) auch primär sein, denn einmal hat \(g_{0}(x)\) keinen Zahlenteiler, weil sonst das Produkt \(f_{0}(x)g_{0}(x)\) denselben Zahlenteiler haben würde und zweitens folgt durch Koeffizientenvergleichung aus der Gleichung:
\[(p^{\alpha}x^{n}+\cdots)=(p^{\beta}x^{\mu}+\cdots)(g_{0}x^{\nu}+g_{1}x^{\nu-1}+\cdots),\]
daß der Koeffizient \(g_{0}=p^{\gamma}\) eine reine Potenz von \(p\) sein muß.

Ist speziell \(p^{\alpha}=1\), so folgt durch Koeffizientenvergleichung, daß auch \(p^{\beta}=p^{\gamma}=1\) sein muß; ist dagegen \(p^{\alpha}>1\), so muß mindestens eine der beiden Potenzen \(p^{\beta}\) und \(p^{\gamma}\) noch größer als Eins sein.

Es gelten nun für die irreduktibeln Funktionen \(P(x)\) mit \(p\)-adischen Koeffizienten dieselben Sätze wie für diejenigen mit rationalen Koeffizienten und zwar wollen wir die folgenden herleiten:

I) Eine irreduktible \(p\)-adische Funktion \(P(x)\) ist in einer andern Funktion \(F(x)\) entweder als Teiler enthalten oder sie ist zu ihr teilerfremd.

Hätten nämlich \(P(x)\) und \(F(x)\) einen gemeinsamen Teiler, so könnte man ihren größten gemeinsamen Teiler \(D(x)\) durch das Euklidische Verfahren rational bestimmen, und \(D(x)\) wäre ebenfalls eine ganze Funktion mit \(p\)-adischen Koeffizienten. Dann wäre aber gegen unsere Voraussetzung \(P(x)=D(x)\overline{P}(x)\) als Produkt zweier Funktionen von niedrigerem Grade dargestellt.

II) Eine irreduktible Funktion ist in dem Produkte zweier oder mehrerer Funktionen nur dann enthalten, wenn sie in einem jener Faktoren aufgeht.

Denn wenn \(f(x)\cdot f_{1}(x)\) den Teiler \(P(x)\) enthält, \(f(x)\) aber nicht, so sind \(f(x)\) und \(P(x)\) teilerfremd; also kann man die ganzen Funktionen \(\overline{f}(x)\) und \(\overline{P}(x)\) so bestimmen, daß:
\[f(x)\overline{f}(x)+P(x)\overline{P}(x)=1 \quad (p)\]
ist. Multipliziert man diese Gleichung mit \(f_{1}(x)\), so folgt:
\[(f(x)\cdot f_{1}(x))\overline{f}(x)+P(x)f_{1}(x)\overline{P}(x)=f_{1}(x) \quad (p),\]
und hier ist die linke Seite nach Voraussetzung durch \(P(x)\) teilbar, also muß auch \(f_{1}(x)\) ein Vielfaches von \(P(x)\) sein.

III) Zwei Produkte irreduktibler Funktionen sind nur dann gleich, wenn sie identisch sind.

\NFolio{HN08}{66}Ist nämlich
\[AP_{1}(x)P_{2}(x)\cdots P_{h}(x)=BQ_{1}(x)Q_{2}(x)\cdots Q_{k}(x) \quad (p),\]
wo \(A\) und \(B\) Zahlen und die \(P_{i}(x)\) und \(Q_{l}(x)\) irreduktible Funktionen sind, so muß z. B. die Funktion \(P_{1}(x)\) abgesehen von einem Zahlenfaktor mit einem der Faktoren \(Q_{l}(x)\) identisch sein, weil sie ein Teiler des rechts stehenden Produktes ist. Ist aber z. B. \(P_{1}(x)\) gleich \(Q_{1}(x)\), so kann man die obige Gleichung durch \(P_{1}(x)\) dividieren und dann für \(P_{2}(x)\) in gleicher Weise weiter schließen usw. Zuletzt ergibt sich dann \(A=B\) und damit der vollständige Beweis unserer Behauptung.

\Head{\SecKey{B4-s3}\HeadMark{B4-h603}{§ 3. Die Zerlegung der ganzen Funktionen mit p-adischen Koeffizienten in ihre irreduktiblen Faktoren}§ 3. Die Zerlegung der ganzen Funktionen mit \(p\)-adischen Koeffizienten in ihre irreduktiblen Faktoren.}
Ich beweise jetzt den für die ganze Theorie grundlegenden Satz:

IV) Eine Funktion \(F(x)\) mit \(p\)-adischen Koeffizienten ist auf eine und nur eine Weise in irreduktible \(p\)-adische Faktoren zerlegbar, und es gibt ein endliches Verfahren, um diese Faktoren mit jeder vorgegebenen Genauigkeit zu berechnen.

Ist die Zerlegbarkeit einmal bewiesen, so folgt aus Satz III), daß die Zerlegung in irreduktible Faktoren nur auf eine Weise möglich ist. Ferner brauchen wir nur ein endliches Verfahren anzugeben, mit dessen Hilfe eine beliebige Funktion in \Sp{zwei} Faktoren niedrigeren Grades zerlegt oder bewiesen werden kann, daß eine solche Zerlegung nicht möglich ist. Ist nämlich
\[\EqKey{or-eq-606-1}F(x)=f(x)\cdot g(x) \quad (p), \tag{1}\]
so kann ja jeder Faktor für sich weiter untersucht und in derselben Weise solange fortgefahren werden, bis eine weitere Zerlegung nicht mehr möglich ist.

Der Einfachheit wegen wollen und können wir die ganzzahlige Funktion \(F(x)\) als primär annehmen; es sei also
\[F(x)=p^{\alpha_{0}}x^{n}+A_{1}x^{n-1}+\cdots+A_{n}. \tag{2}\]
Ist dann eine Zerlegung \Go{or-eq-606-1}{(1)} überhaupt möglich, so kann man nach dem a. S. 65 bewiesenen Satz die beiden Funktionen \(f(x)\) und \(g(x)\) ebenfalls als primär annehmen, sie werden also die Form haben
\[\begin{aligned} f(x) &= p^{\beta_{0}}x^{\mu}+B_{1}x^{\mu-1}+\cdots+B_{\mu}, \\ g(x) &= p^{\gamma_{0}}x^{\nu}+C_{1}x^{\nu-1}+\cdots+C_{\nu}. \end{aligned} \tag{3}\]

Besteht nun für \(F(x)\) eine Zerlegung \Go{or-eq-606-1}{(1)}, so folgt aus ihr, wenn wir zu den Näherungswerten übergehen, für ein beliebig großes \(k\) die Kongruenz
\[F^{(k)}(x)\equiv f^{(k)}(x)\cdot g^{(k)}(x) \quad \ModB{\mon{p^{k+1}}}. \tag{4}\] \NFolio{HN08}{67}Sobald \(F(x)\) in zwei Faktoren \(\mu^{\text{ten}}\) und \(\nu^{\text{ten}}\) Grades zerfällt, besteht also für jeden ihrer Näherungswerte \(F^{(k)}(x)\) eine analoge Zerlegung. Wir haben daher zunächst das Resultat, daß eine Zerlegung der primären Funktion \(F(x)\) in zwei Faktoren \(\mu^{\text{ten}}\) und \(\nu^{\text{ten}}\) Grades nur dann möglich ist, wenn jeder ihrer Näherungswerte \(F^{(k)}(x)\) modulo \(p^{k+1}\) in zwei ganzzahlige primäre Faktoren der gleichen Grade zerfällt.

Die Frage, ob eine ganzzahlige Funktion \(F^{(k)}(x)\) für den Modul \(p^{k+1}\) überhaupt in zwei Faktoren zerfällt oder nicht, kann für jeden Wert von \(k\) durch eine endliche Anzahl von Versuchen entschieden werden. Man braucht ja nur alle modulo \(p^{k+1}\) inkongruenten ganzen ganzzahligen Funktionen vom \((n-1)^{\text{ten}}\) und von niedrigerem Grade, deren Anzahl immer endlich ist, hinzuschreiben, und je zwei unter ihnen, deren Grade sich zu \(n\) ergänzen, miteinander zu multiplizieren. Ist dann eins jener Produkte kongruent \(F^{(k)}(x)\) modulo \(p^{k+1}\), so ist \(F^{(k)}(x)\) für diesen Modul zerlegbar. Im entgegengesetzten Falle ist \(F^{(k)}(x)\) unzerlegbar, und daraus folgt dann sofort, daß auch \(F(x)\) nicht in zwei ganzzahlige Faktoren niedrigeren Grades mit \(p\)-adischen Koeffizienten zerlegt werden kann. Dagegen folgt aus der Zerlegbarkeit der Näherungsfunktion \(F^{(k)}(x)\) modulo \(p^{k+1}\) bis jetzt noch keineswegs die Zerlegbarkeit von \(F(x)\) selbst. Durch die folgenden Betrachtungen wird aber die letzte Aufgabe vollständig auf die Lösung der ersten zurückgeführt.

Wir wollen voraussetzen, daß die Diskriminante \(D(F)\) von \(F(x)\) von Null verschieden ist. Hierin liegt keine Beschränkung: denn wenn \(D(F)=0\) ist, so hat die Funktion \(F(x)\) mit ihrer ersten Ableitung \(F\Sic{97}(x)\) einen gemeinsamen Teiler \(D(x)\), den wir durch das Euklidische Verfahren bestimmen können. Wir hätten damit also sofort eine Zerlegung von \(F(x)\) in zwei Faktoren niedrigeren Grades gewonnen. Es sei also
\[D(F)=p^{\delta}E, \tag{5}\]
wo die Ordnungszahl \(\delta\) eine ganze nicht negative Zahl ist, welche, wie beiläufig bemerkt werde, gleich oder größer als \(\alpha_{0}\) sein muß. Denn aus der a. S. 56 gegebenen Darstellung \Go{or-eq-616-7}{(7)} von \(D(F)\) in Determinantenform folgt ja, daß \(D(F)\) durch \(A_{0}=p^{\alpha_{0}}\) teilbar ist, weil die beiden einzigen in der ersten Kolonne stehenden von Null verschiedenen Elemente Multipla von \(A_{0}\) sind.

Ist nun \(F^{(r)}(x)\) ein Näherungswert von \(F(x)\), dessen Index \(r\geqq\delta\) ist, so ist:
\[\EqKey{or-eq-611-4a}D(F^{(r)})\equiv D(F) \quad \ModB{\mon{p^{r+1}}}, \tag{4a}\]
d. h. auch die Diskriminante von \(F^{(r)}(x)\) besitzt genau die Ordnung \(\delta\).

\NFolio{HN08}{68}Die Frage nach der Zerlegbarkeit von \(F(x)\) wird nun völlig entschieden durch den folgenden wichtigen Satz:

Ist die Diskriminante von \(F(x)\) von der Ordnung \(\delta\), so zerfällt die Funktion \(F(x)\) dann und nur dann in Faktoren niedrigeren Grades, wenn ihr \(\delta^{\text{ter}}\) Näherungswert \(F^{(\delta)}(x)\) modulo \(p^{\delta+1}\) zerfällt, und zwar entspricht jeder Zerlegung
\[F^{(\delta)}(x)\equiv\overline{f}(x)\overline{g}(x) \quad \ModB{\mon{p^{\delta+1}}}\]
eine eindeutig bestimmte Zerlegung von \(F(x)\) in \(p\)-adische Faktoren
\[F(x)=f(x)g(x) \quad (p)\]
in der Weise, daß \(\overline{f}(x)\) und \(\overline{g}(x)\) Näherungswerte von \(f(x)\) und \(g(x)\) sind.

Um diesen Beweis allgemein zu führen, nehme ich an, wir kennen schon eine Zerlegung
\[\EqKey{or-eq-614-6}F^{(r)}(x)\equiv f_{0}(x)g_{0}(x) \quad \ModB{\mon{p^{r+1}}} \tag{6}\]
irgend eines Näherungswertes von \(F(x)\) in zwei Faktoren \(\mu^{\text{ten}}\) und \(\nu^{\text{ten}}\) Grades für einen Index \(r\), welcher größer oder gleich \(\delta\) ist; dann zeige ich, daß und wie man zwei Zusatzfunktionen \(f_{1}(x)\) und \(g_{1}(x)\) von niedrigerem als dem \(\mu^{\text{ten}}\) und \(\nu^{\text{ten}}\) Grade so bestimmen kann, daß auch für den nächsthöheren Näherungswert \(F^{(r+1)}(x)\) die entsprechende Kongruenz:
\[\EqKey{or-eq-614-6a}F^{(r+1)}(x)\equiv(f_{0}(x)+f_{1}(x))(g_{0}(x)+g_{1}(x)) \quad \ModB{\mon{p^{r+2}}} \tag{6a}\]
besteht. Hierbei bestimmen sich, wie gleich bewiesen wird, die Zusatzfunktionen \(f_{1}(x)\) und \(g_{1}(x)\) von selbst so, daß ihre Zahlenteiler mindestens gleich \(p^{r+1-\delta}\) sind, d. h. daß:
\[f_{1}(x)=p^{r+1-\delta}\mathfrak{f}_{1}(x), \quad g_{1}(x)=p^{r+1-\delta}\mathfrak{g}_{1}(x)\]
ist. Wendet man nun dasselbe Verfahren der Reihe nach für \(r=\delta\), \(\delta+1\), \(\delta+2\) \(\cdots\) an, so erhält man zuletzt mit jeder vorgegebenen Genauigkeit zwei wohldefinierte Funktionen \(\mu^{\text{ten}}\) und \(\nu^{\text{ten}}\) Grades:
\[\begin{aligned} f(x) &= \mathfrak{f}_{0}(x)+p\mathfrak{f}_{1}(x)+p^{2}\mathfrak{f}_{2}(x)+\cdots \\ g(x) &= \mathfrak{g}_{0}(x)+p\mathfrak{g}_{1}(x)+p^{2}\mathfrak{g}_{2}(x)+\cdots \end{aligned} \quad (p)\]
des Bereiches \(K(p, x)\), für welche die Gleichung:
\[F(x)=f(x)\cdot g(x) \quad (p)\]
besteht; und damit ist unsere Aufgabe dann vollständig gelöst.

Zum Beweise, daß aus der Kongruenz \Go{or-eq-614-6}{(6)} die Kongruenz \Go{or-eq-614-6a}{(6a)} hergeleitet werden kann, schreibe ich die letztere in der Form:
\[\begin{aligned} F^{(r+1)}(x)-f_{0}(x)g_{0}(x) &= (F^{(r+1)}(x)-F^{(r)}(x))+(F^{(r)}(x)-f_{0}(x)g_{0}(x)) \\ &\equiv f_{0}(x)g_{1}(x)+f_{1}(x)g_{0}(x)+f_{1}(x)g_{1}(x) \quad \ModB{\mon{p^{r+2}}}. \end{aligned} \tag{6b}\] \NFolio{HN08}{69}Dann ist die linke Seite eine gegebene ganze ganzzahlige Funktion von niedrigerem als dem \(n=(\mu+\nu)^{\text{ten}}\) Grade, da sich die Glieder \(n^{\text{ter}}\) Ordnung, welche alle gleich \(\pm p^{\alpha_{0}}x^{n}\) sind, wegheben, und sie besitzt den Zahlenteiler \(p^{r+1}\), da dies sowohl für \(F^{(r+1)}(x)-F^{(r)}(x)\) als für \(F^{(r)}(x)-f_{0}(x)g_{0}(x)\) der Fall ist; das erste folgt ja aus der Definition der Näherungswerte, das zweite aus der vorausgesetzten Kongruenz \Go{or-eq-614-6}{(6)}. Setzen wir diese bekannte Funktion gleich \(p^{r+1}\mathfrak{F}_{0}(x)\), so haben wir also
\[f_{1}(x)=p^{r+1-\delta}\mathfrak{f}_{1}(x), \quad g_{1}(x)=p^{r+1-\delta}\mathfrak{g}_{1}(x)\]
so zu bestimmen, daß:
\[\begin{gathered} p^{r+1-\delta}(f_{0}(x)\mathfrak{g}_{1}(x)+g_{0}(x)\mathfrak{f}_{1}(x))+p^{2r+2-2\delta}\mathfrak{f}_{1}(x)\mathfrak{g}_{1}(x) \\ \equiv p^{r+1}\mathfrak{F}_{0}(x) \quad \ModB{\mon{p^{r+2}}} \end{gathered}\]
wird, oder nach Division mit \(p^{r+1-\delta}\):
\[\EqKey{or-eq-615-6c}f_{0}(x)\mathfrak{g}_{1}(x)+g_{0}(x)\mathfrak{f}_{1}(x)+p^{r+1-\delta}\mathfrak{f}_{1}(x)\mathfrak{g}_{1}(x)\equiv p^{\delta}\mathfrak{F}_{0}(x) \quad \ModB{\mon{p^{\delta+1}}}. \tag{6c}\]

Diese Aufgabe kann aber immer gelöst werden. Es sei nämlich \(\varrho\) die Ordnungszahl der Eliminationsresultante \(R(f_{0}, g_{0})\) von \(f_{0}\) und \(g_{0}\), so folgt aus der a. S. 60 bewiesenen Gleichung \Go{or-eq-616-7}{(7)}:
\[D(f_{0}\cdot g_{0})=\pm D(f_{0})D(g_{0})R^{2}(f_{0}, g_{0})\]
und der Kongruenz \Go{or-eq-614-6}{(6)} die neue Kougruenz\Sic{98}:
\[D(F^{(r)}(x))\equiv\pm D(f_{0})D(g_{0})R^{2}(f_{0}, g_{0}) \quad \ModB{\mon{p^{r+1}}}.\]
Da die Diskriminanten \(D(f_{0})\) und \(D(g_{0})\) von \(f_{0}(x)\) und \(g_{0}(x)\) Zahlen von nicht negativer Ordnung sind, so ergibt sich hieraus, daß die Ordnungszahl \(2\varrho\) von \(R^{2}(f_{0}, g_{0})\) höchstens gleich der Ordnungszahl \(\delta\) von \(D(F^{(r)})\) ist, d. h. daß
\[\EqKey{or-eq-616-7}\varrho\leqq\frac{\delta}{2} \tag{7}\]
sein muß.

Folglich ist die in der Kongruenz \Go{or-eq-615-6c}{(6c)} rechtsstehende Funktion \(p^{\delta}\mathfrak{F}_{0}(x)\) von niedrigerem als dem \((\mu+\nu)^{\text{ten}}\) Grade und ihr Zahlenteiler größer als \(p^{\varrho}\). In diesem Falle kann man aber nach dem auf Seite 63 bewiesenen Hilfssatze zwei Multiplikatoren \(\overline{\mathfrak{f}}_{1}(x)\) und \(\overline{\mathfrak{g}}_{1}(x)\), deren Grad bzw. höchstens gleich \((\mu-1)\) und \((\nu-1)\) und deren Zahlenteiler mindestens gleich \(p^{\delta-\varrho}\) ist, so bestimmen, daß für den Bereich von \(p\):
\[f_{0}(x)\overline{\mathfrak{g}}_{1}(x)+g_{0}(x)\overline{\mathfrak{f}}_{1}(x)=p^{\delta}\mathfrak{F}_{0}(x) \quad (p)\]
ist. Betrachtet man diese Gleichung als Kongruenz für den Modul \(p^{\delta+1}\) und bezeichnet man die \(\delta^{\text{ten}}\) Näherungswerte von \(\overline{\mathfrak{f}}_{1}(x)\) und \(\overline{\mathfrak{g}}_{1}(x)\) bzw. durch \(\mathfrak{f}_{1}(x)\) und \(\mathfrak{g}_{1}(x)\), so haben auch sie mindestens den Zahlenteiler \(p^{\delta-\varrho}\)\Fn{Also erhalten die Zusatzfunktionen \(f_{1}(x)\) und \(g_{1}(x)\) in \Go{or-eq-614-6a}{(6a)} mindestens den Zahlenteiler \(p^{r+1-\delta}\cdot p^{\delta-\varrho}=p^{r+1-\varrho}\), und \(f_{0}(x)\) ist somit ein Näherungswert \((r-\varrho)^{\text{ter}}\) Ordnung von \(f(x)=f_{0}(x)+f_{1}(x)+\cdots\).} und es besteht für sie die Kongruenz:
\[f_{0}(x)\mathfrak{g}_{1}(x)+g_{0}(x)\mathfrak{f}_{1}(x)\equiv p^{\delta}\mathfrak{F}_{0}(x) \quad \ModB{\mon{p^{\delta+1}}}.\] \NFolio{HN08}{70}Dieselben Funktionen befriedigen aber auch die Bedingungskongruenz \Go{or-eq-615-6c}{(6c)}, denn \(\mathfrak{f}_{1}(x)\) und \(\mathfrak{g}_{1}(x)\) sind ja mindestens durch \(p^{\delta-\varrho}\) und somit das links noch auftretende Glied \(p^{r+1-\delta}\mathfrak{f}_{1}(x)\mathfrak{g}_{1}(x)\) mindestens durch \(p^{r+1+\delta-2\varrho}\) teilbar. Da nun nach \Go{or-eq-616-7}{(7)} \(\delta-2\varrho\geqq 0\), und nach Voraussetzung \(r\geqq\delta\) ist, so ist jenes Zusatzglied mindestens durch \(p^{\delta+1}\) teilbar und kann daher weggelassen werden.

Hiermit ist die Aufgabe, eine beliebige Funktion \(n^{\text{ten}}\) Grades in irreduktible \(p\)-adische Faktoren zu zerlegen, vollständig gelöst, und es ist leicht, eine solche Zerlegung wirklich durchzuführen. Zu diesem Zwecke bestimme man zunächst die in der Diskriminante der vorgelegten Funktion \(F(x)\) enthaltene Potenz \(p^{\delta}\) von \(p\) und untersuche, ob der \(\delta^{\text{te}}\) Näherungswert \(F^{(\delta)}(x)\) von \(F(x)\) für den Modul \(p^{\delta+1}\) Teiler besitzt oder nicht. Besitzt er keine Teiler, so ist \(F(x)\) für den Bereich von \(p\) irreduktibel. Ist dagegen \(F^{(\delta)}(x)\) zerlegbar für den Modul \(p^{\delta+1}\) und ist \(P_{1}^{0}(x)\) \Sp{der} oder wenigstens \Sp{ein} Teiler vom niedrigsten Grade, so folgt aus der Kongruenz:
\[F^{(\delta)}(x)\equiv P_{1}^{0}(x)F_{1}^{0}(x) \quad \ModB{\mon{p^{\delta+1}}}\]
nach dem soeben bewiesenen Satze, daß \(F(x)\) einen Teiler \(P_{1}(x)\) hat, dessen Näherungswert \(P_{1}^{0}(x)\) ist, d. h. es ergiebt sich eine Gleichung:
\[\EqKey{or-eq-618-8}F(x)=P_{1}(x)F_{1}(x) \quad (p). \tag{8}\]
Der so bestimmte Faktor \(P_{1}(x)\) ist nun in der Tat eine Primfunktion. Denn zerfiele etwa \(P_{1}(x)\) in das Produkt \(p_{1}(x)p_{2}(x)\) zweier Faktoren niedrigeren Grades, so wäre nach dem Vorigen auch \(P_{1}^{0}(x)\) zerlegbar; da dies nach Voraussetzung nicht der Fall ist, so muß \(P_{1}(x)\) eine Primfunktion sein. Ferner ist \(P_{1}(x)\) ein Primfaktor niedrigsten Grades von \(F(x)\), denn sonst würde ja auch \(F^{(\delta)}(x)\) modulo \(p^{\delta+1}\) einen Faktor niedrigeren Grades haben. Wendet man dasselbe Verfahren auf \(F_{1}(x)\) in \Go{or-eq-618-8}{(8)} an und fährt so fort, so erhält man schließlich die vollständige Zerlegung von \(F(x)\) in Primfaktoren:
\[F(x)=P_{1}(x)P_{2}(x)\ldots P_{h}(x) \quad (p),\]
wo die Funktionen \(P_{i}(x)\) nach steigenden Graden geordnet sind. Die Eindeutigkeit dieser Zerlegung abgesehen von Zahlenfaktoren ist schon früher in III a. S. 65 bewiesen worden.

\Head{\SecKey{B4-s4}\HeadMark{B4-h619}{§ 4. Folgerungen. Einfachere Kriterien für die Zerlegbarkeit der ganzen Funktionen. Die Eisensteinschen Funktionen}§ 4. Folgerungen. Einfachere Kriterien für die Zerlegbarkeit der ganzen Funktionen. Die Eisensteinschen Funktionen.}
Nach dem im vorigen Abschnitt bewiesenen Fundamentalsatz ist die Aufgabe, eine Funktion \(F(x)\) mit \(p\)-adischen Koeffizienten in ihre irreduktiblen \(p\)-adischen Faktoren zu zerlegen, theoretisch vollkommen gelöst. Ist aber die Ordnungszahl \(\delta\) der Diskriminante \(D(f)\) etwas \NFolio{HN08}{71}groß, so ist die Zerlegung von \(f(x)\) modulo \(p^{\delta+1}\) nicht immer leicht zu bewerkstelligen. Aus diesem Grunde sollen noch einige für das Folgende wichtige Fälle behandelt werden, in denen diese Frage entweder einfacher gelöst werden, oder in denen die Irreduktibilität der Funktion \(f(x)\) direkt erkannt werden kann.

Zunächst folgt aus den Betrachtungen des vorigen Paragraphen sofort der Satz:

Weiß man, daß für die Funktion \(F(x)\) eine Kongruenz
\[\EqKey{or-eq-622-1}F(x)\equiv f_{0}(x)g_{0}(x) \quad \ModB{\mon{p^{r+1}}} \tag{1}\]
für eine Potenz von \(p\) als Modul besteht, deren Exponent \((r+1)\) größer ist als die Ordnungszahl \(2\varrho\) des Quadrates \(R^{2}(f_{0}(x), g_{0}(x))\) der Eliminationsresultante jener beiden Faktoren, so besteht auch für \(F(x)\) eine Zerlegung:
\[F(x)=f(x)g(x) \quad (p) \tag{1a}\]
in zwei \(p\)-adische Faktoren desselben Grades, deren \((r-\varrho)^{\text{te}}\) Näherungswerte bzw. \(f_{0}(x)\) und \(g_{0}(x)\) sind.

In der Tat erhalten ja die Zusatzfunktionen \(f_{1}(x)\) und \(g_{1}(x)\) in \Go{or-eq-614-6a}{(6a)} a. S. 68 bei der dort durchgeführten Bestimmung nach S. 69 Anm. mindestens den Zahlenteiler \(p^{r+1-\varrho}\). Bei der hier gemachten Annahme \(r+1>2\varrho\) erfüllen sie also genau wie vorher jene Kongruenz \Go{or-eq-614-6a}{(6a)}, da ihr Produkt \(f_{1}(x)g_{1}(x)\) wieder modulo \(p^{r+2}\) fortgelassen werden kann.

Die wichtigste Anwendung dieses Satzes ergibt sich, wenn man den einen der beiden Faktoren \(f(x)=x-\xi\) als linear voraussetzt, wenn man also untersucht, unter welcher Bedingung eine vorgelegte Funktion \(F(x)\) einen \(p\)-adischen Linearfaktor \(x-\xi\) hat, oder, was dasselbe ist, wann eine gegebene Gleichung:
\[F(x)=0 \quad (p) \tag{2}\]
eine \(p\)-adische Wurzel \(x=\xi\) besitzt. Die Antwort auf diese Frage wird durch den folgenden Satz gegeben:

Kann man eine ganze positive Zahl \(\xi_{0}\) so bestimmen, daß der Quotient
\[\frac{F(\xi_{0})}{(F'(\xi_{0}))^{2}} \tag{3}\]
von positiver Ordnung ist, so besitzt die Gleichung \(F(x)=0\) eine \(p\)-adische Wurzel \(x=\xi\), deren Näherungswert gleich \(\xi_{0}\) ist, und mit jeder vorgegebenen Genauigkeit berechnet werden kann.

\noindent In der Tat, sei \(F(\xi_{0})\) genau durch \(p^{r+1}\) teilbar, dann besteht für ein variables \(x\) die Kongruenz:
\[\EqKey{or-eq-626-4}F(x)\equiv F(x)-F(\xi_{0})\equiv(x-\xi_{0})g_{0}(x) \quad \ModB{\mon{p^{r+1}}}, \tag{4}\] \NFolio{HN08}{72}d. h. \(F(x)\) zerfällt modulo \(p^{r+1}\) in das Produkt aus einem Linearfaktor und dem anderen Faktor \(g_{0}(x)\). Ist also \(p^{r+1}\) oder \(F(\xi_{0})\) von höherer Ordnung als
\[R^{2}(x-\xi_{0}, g_{0}(x))=g_{0}(\xi_{0})^{2}, \tag{5}\]
so entspricht nach dem soeben bewiesenen allgemeinen Satze der obigen Zerlegung modulo \(p^{r+1}\) eine andere
\[F(x)=(x-\xi)g(x) \quad (p)\]
in \(p\)-adische Faktoren. Dies ist aber der Fall, denn differenziert man die Kongruenz \Go{or-eq-626-4}{(4)} nach \(x\) und setzt dann \(x=\xi_{0}\), so ergibt sich
\[F'(\xi_{0})\equiv g_{0}(\xi_{0})\equiv R(x-\xi_{0}, g_{0}(x)) \quad \ModB{\mon{p^{r+1}}},\]
und da n. d. V. \(F'(\xi_{0})^{2}\) also auch \(R^{2}(x-\xi_{0}, g_{0}(x))\) von niedrigerer als der \((r+1)^{\text{ten}}\) Ordnung ist, so ist unsere Behauptung vollständig bewiesen.

So brauchbar dieser Satz in den meisten Fällen auch ist, so wollen wir ihn doch noch durch einen wesentlich schärferen ersetzen, der jetzt sehr einfach abgeleitet werden kann. Die aus ihm sich ergebende angenäherte Berechnung der \(p\)-adischen Gleichungswurzeln ist nichts anderes als die bekannte \Sp{Newton}sche Approximationsmethode, übertragen auf die \(p\)-adischen Zahlen. Es sei \(\xi_{0}\) eine \(p\)-adische Zahl, welche die gegebene Gleichung \(\nu^{\text{ten}}\) Grades \(F(x)=0\) näherungsweise befriedigt, und zwar sei \(F(\xi_{0})\) von der \(\varrho^{\text{ten}}\) Ordnung, also:
\[F(\xi_{0})=a_{\varrho}p^{\varrho}+a_{\varrho+1}p^{\varrho+1}+\cdots.\]
Wir stellen uns die Aufgabe, die \(p\)-adische Zahl \(h\) so zu bestimmen, daß \(\xi_{0}+h\) ein genauerer Näherungswert der Wurzel wird, daß also die Ordnungszahl von
\[\EqKey{or-eq-627-6}F(\xi_{0}+h)=F(\xi_{0})+F'(\xi_{0})h+\frac{F''(\xi_{0})}{2!}h^{2}+\cdots+\frac{F^{(\nu)}(\xi_{0})}{\nu!}h^{\nu} \tag{6}\]
größer als \(\varrho\), d. h. mindestens gleich \(\varrho+1\) ist. Es seien nun die Ordnungszahlen von
\[F(\xi_{0}), \quad F'(\xi_{0}), \quad \frac{F''(\xi_{0})}{2!}, \cdots \frac{F^{(\nu)}(\xi_{0})}{\nu!}\]
bzw. gleich
\[\varrho, \quad \varrho', \quad \varrho'', \quad \ldots \quad \varrho^{(\nu)}.\]

Ist dann der Näherungswert \(\xi_{0}\) genügend genau, also die Ordnungszahl \(\varrho\) von \(F(\xi_{0})\) so groß, daß das Korrektionsglied \(h\) schon von hoher Ordnungszahl ist, so wird man einen besseren Näherungswert erhalten, wenn man in der Gleichung \Go{or-eq-627-6}{(6)} die mit \(h^{2}\), \(\ldots\) \(h^{\nu}\) multiplizierten Glieder fortläßt und das Zusatzglied \(h\) aus der linearen Gleichung
\NFolio{HN08}{73}\[F(\xi_{0})+hF'(\xi_{0})=0, \quad h=-\frac{F(\xi_{0})}{F'(\xi_{0})} \quad (p)\]
berechnet. Diese Bestimmung, welche eben mit der Newtonschen Annäherungsmethode identisch ist, wird hier in der Zahl \(\xi_{0}'=\xi_{0}+h\) dann und nur dann einen genaueren Näherungswert liefern, wenn für das so bestimmte \(h\) alle Zusatzglieder
\[\frac{F''(\xi_{0})}{2!}h^{2}, \quad \frac{F'''(\xi_{0})}{3!}h^{3}, \cdots, \quad \frac{F^{(\nu)}(\xi_{0})}{\nu!}h^{\nu}\]
von höherer als der \(\varrho^{\text{ten}}\) Ordnung werden, denn dann wird ja der Koeffizient von \(p^{\varrho}\) in der Entwicklung von \(F(\xi_{0}+h)\) gleich Null, d. h. \(F(\xi_{0}+h)\) erhält mindestens die Ordnungszahl \((\varrho+1)\).

Da nun die Ordnungszahl von \(h=-\frac{F(\xi_{0})}{F'(\xi_{0})}\) gleich \(\varrho-\varrho'\), die von \(\frac{F^{(i)}(\xi_{0})}{i!}\) gleich \(\varrho^{(i)}\) ist, so muß \(\varrho\) so groß sein, daß allgemein:
\[\EqKey{or-eq-629-7}\begin{gathered} \varrho^{(i)}+i(\varrho-\varrho')>\varrho \quad (i=2, 3, \ldots\nu) \\ \varrho>\frac{i\varrho'-\varrho^{(i)}}{i-1} \end{gathered} \tag{7}\]
ist. Ist also \(\xi_{0}\) bereits ein so genauer Näherungswert für unsere Gleichungswurzel, daß für die Ordnungszahl \(\varrho\) von \(F(\xi_{0})\)
\[\varrho>\operatorname{Max.}\left(\frac{2\varrho'-\varrho''}{1}, \quad \frac{3\varrho'-\varrho'''}{2}, \cdots \frac{\nu\varrho'-\varrho^{(\nu)}}{\nu-1}\right) \tag{7a}\]
ist, so liefert die hier angegebene rationale Bestimmung von \(h\) einen genaueren Näherungswert
\[\xi_{0}'=\xi_{0}+h.\]

Ersetzt man nun den Näherungswert \(\xi_{0}\) durch den genaueren \(\xi_{0}'=\xi_{0}+h\), so muß man erst beweisen, daß man aus ihm durch dieselbe Methode eine noch größere Annäherung erhält. Es ist leicht zu zeigen, daß dies immer der Fall ist, wenn \(\varrho\) groß genug, d. h. wenn der erste Näherungswert \(\xi_{0}\) schon genau genug ist. Dies ist aber sicher der Fall, wenn man beweisen kann, daß die Ordnungszahlen \(\varrho'\), \(\varrho''\), \(\ldots\) \(\varrho^{(\nu)}\) ungeändert bleiben, wenn man \(\xi_{0}\) durch \(\xi_{0}+h\) ersetzt. Bei der wichtigen Anwendung, welche von dieser Newtonschen Näherungsmethode im achten Kapitel gemacht werden wird, folgt aus der Natur der vorgelegten Gleichung, daß die Ordnungszahlen \(\varrho'\), \(\varrho''\), \(\ldots\) \(\varrho^{(\nu)}\) ungeändert bleiben; für sie ergibt also diese Methode die Bestimmung der Wurzel \(\xi\) mit jeder vorgegebenen Genauigkeit. Den so bewiesenen Satz kann man also folgendermaßen aussprechen:

Ist \(\xi_{0}\) ein solcher Näherungswert der Gleichung \(\nu^{\text{ten}}\) Grades \(F(x)=0\), daß:
\NFolio{HN08}{74}\[F(\xi_0)\equiv 0 \Mod{p^{\varrho}}\]
und
\[\varrho > \operatorname{Max}\left(\frac{i\varrho'-\varrho^{(i)}}{i-1}\right) \quad (i=2,3,\cdots\nu)\]
ist, wo allgemein \(\varrho^{(i)}\) die Ordnungszahl von \(\frac{F^{(i)}(\xi_0)}{i!}\) ist, so besitzt die obige Gleichung eine \(p\)-adische Wurzel, für welche
\[\xi\equiv\xi_0 \Mod{p^{\varrho-\varrho'}}\]
ist, und welche mit jeder vorgegebenen Genauigkeit durch die Newtonsche Näherungsmethode gefunden werden kann, vorausgesetzt, daß die Ordnungszahlen \(\varrho'\), \(\varrho''\), \(\ldots\) \(\varrho^{(\nu)}\) bei den sukzessiven Annäherungen ungeändert bleiben.

Aus dem ersten Satze dieses Paragraphen ziehen wir jetzt noch eine wichtige Folgerung.

Ist
\[F(x)=A_{\lambda}x^{\lambda}+A_{\lambda-1}x^{\lambda-1}+\cdots+A_0\]
eine ganzzahlige primitive Funktion, welche irreduktibel ist, und ist einer ihrer äußeren Koeffizienten \(A_0\) oder \(A_{\lambda}\) durch \(p\) teilbar, so müssen auch alle inneren Koeffizienten
\[A_{\lambda-1}, A_{\lambda-2}, \ldots A_1\]
\(p\) enthalten, so daß dann also der andere äußere Koeffizient allein eine Einheit ist. In einer irreduktiblen primitiven Funktion können also nicht \Sp{beide} äußeren Koeffizienten durch \(p\) teilbar sein.

\noindent Beim Beweise dieses für das weitere wichtigen Satzes kann und will ich voraussetzen, daß \(A_0\) durch \(p\) teilbar ist; enthielte nämlich \(A_{\lambda}\) diese Primzahl, so könnte ich an Stelle von \(F(x)\) die andere Funktion
\[\overline{F}(x\Sic{99})=A_0\overline{x}^{\lambda}+A_1\overline{x}^{\lambda-1}+\cdots+A_{\lambda}\]
betrachten, welche offenbar dann und nur dann zerlegbar ist, wenn das gleiche für \(F(x)\) gilt.

Ist nun \(A_0\) ein Multiplum von \(p\), und wären, entgegen unserer Behauptung, nicht alle Koeffizienten \(A_{\lambda-1}\), \(\ldots\) \(A_1\) durch \(p\) teilbar, so sei \(A_{\mu}\) in dieser Reihe der letzte \(p\) nicht enthaltende Koeffizient. Dann besteht also für \(F(x)\) die folgende Kongruenz modulo \(p\):
\[\EqKey{or-eq-635-8}F(x)\equiv(A_{\lambda}x^{\lambda-\mu}+\cdots+A_{\mu})x^{\mu}=\varphi(x)x^{\mu} \Mod{p}, \tag{8}\]
d. h. \(F(x)\) zerfällt modulo \(p\) in zwei Faktoren \((\lambda-\mu)^{\text{ten}}\) und \(\mu^{\text{ten}}\) Grades; die Resultante:
\[R(x^{\mu}, \varphi(x))=R((x-0)^{\mu}, \varphi(x))\]
jener beiden Faktoren ist nicht durch \(p\) teilbar, denn nach dem a. S. 59 \Go{or-eq-611-4a}{(4a)} bewiesenen Satze ist sie gleich \(\varphi(0)^{\mu}=A_{\mu}^{\mu}\). Wendet man also auf die Kongruenz \Go{or-eq-635-8}{(8)} den Satz \Go{or-eq-622-1}{(1)} an, und beachtet, daß hier \(2\varrho=0\), \(r+1=1\) ist, so würde aus ihr folgen, daß \(F(x)\) in zwei \(p\)-adische \NFolio{HN08}{75}Faktoren zerfiele, was unserer Voraussetzung widerspricht; unsere Behauptung ist somit bewiesen.

Derselbe Satz besteht auch, wenn
\[F(x)=A_{\lambda}x^{\lambda}+\cdots+A_0\]
\Sp{die Potenz} einer irreduktiblen Funktion ist, also lauter gleiche irreduktible Faktoren besitzt;

\noindent denn wäre \(A_0\equiv 0 \Mod{p}\) und \(A_{\mu}\) wieder der letzte \(p\) nicht enthaltende Koeffizient, so folgte ja aus der Kongruenz \Go{or-eq-635-8}{(8)} eine Gleichung
\[F(x)=\varphi(x)\psi(x) \quad (p),\]
deren nullten Näherungswerte \(\varphi_0(x)\) und \(x^{\mu}\) wären, und diese beiden Funktionen sind teilerfremd, da ihre Resultante:
\[R(\psi(x), \varphi(x))\equiv R(x^{\mu}, \varphi_0(x))\equiv A_{\mu}^{\mu} \Mod{p}\]
durch \(p\) nicht teilbar ist; diese Folgerung widerspricht aber der Voraussetzung, daß \(F(x)\) lauter \Sp{gleiche} irreduktible Faktoren haben soll.

Es sei nun
\[F(x)=a_0x^{\lambda}+pa_1x^{\lambda-1}+\cdots+pa_{\lambda} \tag{9}\]
eine primitive Funktion, deren Koeffizienten außer dem ersten \(a_0\) alle durch \(p\) teilbar sind. Aus einem gleich anzugebenden Grunde soll eine solche Funktion eine \Sp{Eisensteinsche Funktion} genannt werden. Zerfällt eine Eisensteinsche Funktion überhaupt in \(p\)-adische Faktoren, so müssen diese wieder Eisensteinsche Funktionen sein. Besteht nämlich eine Gleichung:
\[F(x)=G(x)H(x) \quad (p),\]
in welcher \(G(x)\) und \(H(x)\) wieder als ganzzahlige Funktionen vorausgesetzt werden können, und betrachtet man sie als Kongruenz für die Primzahl \(p\) als Modul, so erhält man
\[a_0x^{\lambda}\equiv(b_0x^{\mu}+\cdots+b_{\varrho}x^{\mu-\varrho})(c_0x^{\nu}+\cdots+c_{\sigma}x^{\nu-\sigma}) \Mod{p},\]
wenn \(b_{\varrho}\) und \(c_{\sigma}\) die letzten durch \(p\) nicht teilbaren Koeffizienten von \(G(x)\) und \(H(x)\) sind. Offenbar ist diese Kongruenz nur dann möglich, wenn \(b_{\varrho}\) mit \(b_0\), \(c_{\sigma}\) mit \(c_0\) zusammenfällt, wenn also in \(G(x)\) und \(H(x)\) wirklich alle Koeffizienten außer \(b_0\) und \(c_0\) durch \(p\) teilbar sind. Derselbe Satz gilt auch natürlich bei der Zerlegung von \(F(x)\) in mehr als zwei Faktoren.

Ist die Eisensteinsche Funktion \(F(x)\) in \(h\) Faktoren zerlegbar, und ist
\[F(x)=G_1(x)G_2(x)\ldots G_h(x) \quad (p)\]
diese Zerlegung, so sind alle konstanten Glieder rechts mindestens durch \(p\), also ihr Produkt mindestens durch \(p^h\) teilbar, und da dieses \NFolio{HN08}{76}Produkt dem konstanten Gliede von \(F(x)\) gleich ist, so folgt der weitere Satz:

Eine Eisensteinsche Funktion, deren konstantes Glied genau durch \(p^h\) teilbar ist, kann höchstens in \(h\) Faktoren niedrigeren Grades zerfallen.

\noindent Ein spezieller Fall dieses Satzes ist das berühmte Theorem von Eisenstein, welches also auch in dem Bereiche der \(p\)-adischen Zahlen gilt:

Eine primitive Funktion von der Form:
\[F(x)=A_0x^{\lambda}+pA_1x^{\lambda-1}+\cdots+pA_{\lambda},\]
deren konstantes Glied durch keine höhere als die erste Potenz von \(p\) teilbar ist, ist irreduktibel.

\Head{\SecKey{B4-s5}\HeadMark{B4-h643}{§ 5. Untersuchung der ganzzahligen Funktionen modulo p}§ 5. Untersuchung der ganzzahligen Funktionen modulo \(p\).}
Die einfachen und schönen Gesetze, welche für die Teilbarkeit und Zerlegbarkeit der ganzen Funktionen mit ganzzahligen \(p\)-adischen Koeffizienten gelten, bleiben unverändert bestehen, wenn man nur ihre nullten Näherungswerte für die \Sp{erste} Potenz von \(p\) als Modul untersucht, und sie werden wörtlich ebenso bewiesen. Es wird daher genügen, wenn ich die hier sich ergebenden Sätze, welche später benutzt werden sollen, kurz zusammenstelle.

Da eine beliebige ganzzahlige \(p\)-adische Funktion, modulo \(p\) betrachtet, ihrem nullten Näherungswerte kongruent ist, so brauchen wir bei dieser Untersuchung nur die ganzzahligen Funktionen
\[f(x)=a_0x^n+a_1x^{n-1}+\cdots+a_n\]
zu betrachten, deren Koeffizienten Zahlen der Reihe \(0\), \(1\), \(\ldots\) \(p-1\) sind. Verbindet man zwei oder mehrere von diesen Funktionen durch die elementaren Rechenoperationen, so kann man die dann sich ergebenden ganzen oder gebrochenen Zahlkoeffizienten wieder modulo \(p\) auf ihren kleinsten Rest reduzieren, welcher wieder stets eine dieser \(p\) Zahlen ist.

Dividiert man eine Funktion \(f(x)\) durch eine andere \(g(x)\) und reduziert alle Zahlkoeffizienten in dieser Weise modulo \(p\) auf ihre kleinsten Reste, so erhält man eine Kongruenz
\[\EqKey{or-eq-646-1}f(x)\equiv g(x)g_1(x)+h(x) \Mod{p}, \tag{1}\]
in welcher \(h(x)\) von niedrigerem Grade ist, als \(g(x)\); \(f(x)\) \Sp{heißt modulo \(p\) durch \(g(x)\) teilbar}, wenn \(h(x)=0\) ist.

Zwei Funktionen \(f(x)\) und \(g(x)\) besitzen einen größten gemeinsamen Teiler \(d(x)\), welcher offenbar wieder durch das a. S. 53 angegebene Euklidische Verfahren mit der hier angegebenen Modifikation gefunden wird. Ist dieser Teiler \(d(x)\) eine durch \(p\) nicht teilbare \Sp{Zahl}, so heißen \(f(x)\) und \NFolio{HN08}{77}\(g(x)\) \Sp{teilerfremd modulo \(p\)}. In diesem und nur in diesem Falle kann man zwei Multiplikatoren \(f_1(x)\) und \(g_1(x)\) so bestimmen, daß:
\[f(x)g_1(x)+g(x)f_1(x)\equiv 1 \Mod{p} \tag{2}\]
ist. Aus dem a. S. 55 geführten Beweise ergibt sich nun ohne weiteres der wichtige Satz:

Zwei Funktionen \(f(x)\) und \(g(x)\) sind dann und nur dann teilerfremd modulo \(p\), wenn ihre Resultante \(R(f(x), g(x))\) durch \(p\) nicht teilbar ist.

Nur dann nämlich, wenn die die Resultante darstellende Determinante durch \(p\) nicht teilbar ist, kann man zwei Multiplikatoren \(f_1(x)\) und \(g_1(x)\) bestimmen, deren Grade niedriger sind als \(f(x)\) und \(g(x)\), und welche der Kongruenz
\[\EqKey{or-eq-649-3}f(x)g_1(x)+g(x)f_1(x)\equiv 1 \Mod{p} \tag{3}\]
genügen; denn durch Koeffizientenvergleichung erhält man aus \Go{or-eq-649-3}{(3)} ein System linearer Kongruenzen modulo \(p\), deren linke Seiten mit denjenigen der Gleichungen \Go{or-eq-653-4}{(4)} a. S. 55 übereinstimmen, und deren Determinante eben gleich \(R(f, g)\) ist.

Eine Funktion \(P(x)\) heißt \Sp{modulo \(p\) irreduktibel} oder eine \Sp{Primfunktion modulo \(p\)}, wenn sie modulo \(p\) nicht einem Produkte zweier Funktionen niedrigeren Grades kongruent ist. Da für die Funktionen modulo \(p\) auch das Euklidische Verfahren zur Bestimmung des größten gemeinsamen Teilers anwendbar ist, so gelten für die Primfunktionen modulo \(p\) die a. S. 65 angegebenen drei Fundamentaltheoreme, und daraus folgt ohne weiteres der Hauptsatz:

Jede Funktion \(f(x)\) läßt sich modulo \(p\) betrachtet auf eine und, abgesehen von Zahlenfaktoren auch nur auf eine Weise als Produkt von Primfunktionen darstellen.

Sind \(P_1(x)\) und \(P_2(x)\) zwei Primfunktionen modulo \(p\), so ist ihre Resultante \(R(P_1(x), P_2(x))\) dann und nur dann durch \(p\) teilbar, wenn beide abgesehen von einem Zahlenfaktor modulo \(p\) kongruent sind. Ist nämlich \(R(P_1, P_2)\equiv 0 \Mod{p}\), so müssen ja \(P_1(x)\) und \(P_2(x)\) modulo \(p\) einen gemeinsamen Teiler haben, und da beide Primfunktionen modulo \(p\) sind, so müssen sie für diesen Modul kongruent sein.

Eine ganze Funktion \(f(x)=a_0+a_1x+\ldots+a_{\nu}x^{\nu}\) besitzt eine Ableitung
\[f'(x)=a_1+2a_2x+\cdots+\nu a_{\nu}x^{\nu-1},\]
deren Koeffizienten im allgemeinen nicht alle durch \(p\) teilbar sind. Sollen nämlich alle Produkte \(ia_i\) die Primzahl \(p\) enthalten, so müssen alle Koeffizienten \(a_i\), deren Index \(i\) kein Multiplum von \(p\) ist, \NFolio{HN08}{78}durch \(p\) teilbar sein, d. h. es muß \(f(x)\) modulo \(p\) einer ganzen Funktion von \(x^p\) kongruent sein. Ist umgekehrt
\[\EqKey{or-eq-653-4}f(x)\equiv\alpha_0+\alpha_1x^p+\alpha_2x^{2p}+\cdots+\alpha_{\varrho}x^{\varrho p} \Mod{p}, \tag{4}\]
so ist \(f'(x)\equiv 0 \Mod{p}\). Nun besteht aber für ein variables \(x\) die Kongruenz:
\[(\alpha_0+\alpha_1x+\cdots+\alpha_{\varrho}x^{\varrho})^p\equiv\alpha_0^p+\alpha_1^px^p+\cdots+\alpha_{\varrho}^px^{p\varrho} \Mod{p},\]
denn alle übrigen Glieder können ja modulo \(p\) fortgelassen werden, weil in den zugehörigen Polynomialkoeffizienten
\[\frac{p!}{a!\, b!\cdots c!} \quad (a+b+\cdots+c=p)\]
der Zähler durch \(p\) teilbar ist, der Nenner aber nicht. Da ferner für jede ganze Zahl \(\alpha\) nach dem Fermatschen Satze \(\alpha^p\equiv\alpha \Mod{p}\) ist, so kann die obige Kongruenz auch in der Form geschrieben werden:
\[\EqKey{or-eq-653-4a}(\alpha_0+\alpha_1x+\cdots+\alpha_{\varrho}x^{\varrho})^p\equiv\alpha_0+\alpha_1x^p+\cdots+\alpha_{\varrho}x^{\varrho p} \Mod{p}. \tag{4a}\]
Wendet man diese wichtige Kongruenz auf die rechte Seite von \Go{or-eq-653-4}{(4)} an, so ergibt sich die Richtigkeit des folgenden Theoremes:

Die Ableitung einer ganzen ganzzahligen Funktion \(f(x)\) ist dann und nur dann durch die Primzahl \(p\) teilbar, wenn:
\[f(x)\equiv f_0(x)^p \Mod{p} \tag{4b}\]
ist, wo \(f_0(x)\) eine andere ganzzahlige Funktion bedeutet. Also ist die Ableitung einer Primfunktion niemals durch \(p\) teilbar.

\noindent Daraus folgt sofort, daß die Diskriminante
\[D(P(x))=R(P(x), P'(x))\]
einer Primfunktion \(P(x)\) niemals durch \(p\) teilbar sein kann. Ist nämlich \(P(x)\) eine Primfunktion, so ist \(P'(x)\) eine ganze ganzzahlige Funktion von niedrigerem Grade, deren Koeffizienten nach dem soeben bewiesenen Satze nicht sämtlich durch \(p\) teilbar sind. Wäre nun \(R(P, P')\) durch \(p\) teilbar, so müßten \(P(x)\) und \(P'(x)\) einen gemeinsamen Teiler modulo \(p\) haben, und dies steht mit der Voraussetzung im Widerspruch, daß \(P(x)\) eine Primfunktion ist.

Eine beliebige ganzzahlige Funktion \(F(x)\) kann, modulo \(p\) betrachtet, lauter verschiedene Primfaktoren enthalten, oder sie kann gewisse unter ihnen mehrfach besitzen. Das letztere ist dann und nur dann der Fall, wenn sie mit ihrer Ableitung \(F'(x)\), modulo \(p\) betrachtet, einen gemeinsamen Teiler hat, oder, was dasselbe ist, wenn ihre Diskriminante
\[D(F(x))=R(F(x), F'(x))\]
durch \(p\) teilbar ist. Ist nämlich:
\[F(x)\equiv P_1(x)P_2(x)\cdots P_{\nu}(x) \Mod{p}\] \NFolio{HN08}{79}die Zerlegung der Funktion \(F(x)\) in ihre gleichen oder verschiedenen Primfaktoren modulo \(p\), so ergibt sich durch Übergang zu den Diskriminanten nach dem Satze \Go{or-eq-629-7}{(7)} a. S. 60:
\[D(F)\equiv\pm\prod_{i=1}^{\nu}D(P_i(x))\cdot\prod_{i>k}R^2(P_i(x), P_k(x)) \Mod{p}.\]
Da nun nach dem soeben bewiesenen Satze alle Diskriminanten \(D(P_i(x))\) \(p\) nicht enthalten, und da ferner eine Resultante \(R(P_i, P_k)\) dann und nur dann durch \(p\) teilbar ist, wenn \(P_i(x)\) kongruent \(P_k(x)\) ist, so folgt, daß \(D(F(x))\) wirklich dann und nur dann durch \(p\) teilbar ist, wenn \(F(x)\) mindestens einen Primteiler mehrfach enthält.

Die soeben bewiesenen Sätze benutze ich, um eine wichtige Eigenschaft der für den Bereich von \(p\) irreduktiblen Funktionen herzuleiten. Es sei nämlich \(F(x)\) eine ganze Funktion mit ganzzahligen \(p\)-adischen Koeffizienten und \(F_0(x)\) ihr nullter Näherungswert, so daß also:
\[\EqKey{or-eq-657-5}F(x)\equiv F_0(x) \Mod{p} \tag{5}\]
ist. Hat dann \(F_0(x)\) modulo \(p\) betrachtet nicht lauter gleiche Primfaktoren, so zerfällt \(F(x)\) sicher in zwei \(p\)-adische Faktoren niedrigeren Grades, ist also reduktibel. Unter der soeben gemachten Voraussetzung kann man nämlich \(F_0(x)\) modulo \(p\) als ein Produkt \(f_0(x)g_0(x)\) zweier Funktionen darstellen, welche keinen einzigen Primfaktor modulo \(p\) gemeinsam haben, denn man braucht ja nur jeden mehrfachen Faktor \(P^{\alpha}(x)\) von \(F_0(x)\) entweder ganz zu \(f_0(x)\) oder ganz zu \(g_0(x)\) zu fügen. Dann folgt also aus \Go{or-eq-657-5}{(5)} die Kongruenz:
\[\EqKey{or-eq-657-5a}F(x)\equiv f_0(x)g_0(x) \Mod{p}, \tag{5a}\]
und es ist \(R(f_0(x), g_0(x))\) durch \(p\) nicht teilbar, weil jene Funktionen teilerfremd sind. Nach dem a. S. 71 \Go{or-eq-646-1}{(1)} bewiesenen Satze entspricht also dieser Kongruenz \Go{or-eq-653-4a}{(4a\Sic{100})} eine Zerlegung:
\[F(x)=f(x)g(x) \quad (p) \tag{5b}\]
von \(F(x)\) in zwei \(p\)-adische Faktoren \(f(x)\) und \(g(x)\), deren Näherungswerte eben jene Funktionen \(f_0(x)\) und \(g_0(x)\) sind. Hieraus ergibt sich also der wichtige Satz:

Eine ganzzahlige Funktion mit \(p\)-adischen Koeffizienten ist sicher reduktibel, wenn ihr nullter Näherungswert noch modulo \(p\) verschiedene Primfaktoren hat.

Der nullte Näherungswert einer irreduktiblen \(p\)-adischen Funktion ist also modulo \(p\) betrachtet entweder selbst irreduktibel oder die Potenz einer modulo \(p\) irreduktiblen Funktion. \NFolio{HN08}{80}So ist z. B. eine irreduktible Eisensteinsche Funktion
\[f(x)=A_0x^{\lambda}+pA_1x^{\lambda-1}+\cdots+pA_{\lambda}\]
modulo \(p\) betrachtet kongruent \(A_0x^{\lambda}\), d. h. sie ist der \(\lambda^{\text{ten}}\) Potenz des Linearfaktors \(x\) kongruent.

\Head{\SecKey{B4-s6}\HeadMark{B4-h660}{§ 6. Anwendungen. Die (p − 1)ten Wurzeln der Einheit im Gebiete der p-adischen Zahlen}§ 6. Anwendungen. Die \((p-1)^{\text{ten}}\) Wurzeln der Einheit im Gebiete der \(p\)-adischen Zahlen.}
Als Anwendung der in diesem Kapitel bewiesenen Sätze untersuche ich jetzt einige spezielle Gleichungen, welche z. T. später benutzt werden sollen. Ich betrachte zuerst die reine Gleichung:
\[\EqKey{or-eq-661-1}x^{p-1}-1=0 \quad (p) \tag{1}\]
und zeige, daß ihre linke Seite im Gebiete der \(p\)-adischen Zahlen gleich dem Produkt von \(p-1\) Linearfaktoren ist. Ihr nullter Näherungswert zerfällt nämlich, modulo \(p\) betrachtet, nach dem Fermatschen Satze in \(p-1\) Linearfaktoren; bekanntlich besteht nämlich für ein variables \(x\) die Kongruenz:
\[x^{p-1}-1\equiv(x-1)(x-2)\ldots(x-\overline{p-1}) \Mod{p}, \tag{1a}\]
und da alle diese Linearfaktoren modulo \(p\) teilerfremd sind, weil allgemein:
\[R(x-i, x-k)=i-k\]
durch \(p\) nicht teilbar ist, so folgt nach dem a. S. 79 unten bewiesenen Satze, daß \(x^{p-1}-1\) für den Bereich von \(p\) ebenfalls in \(p-1\) \(p\)-adische Linearfaktoren \((x-\omega_k)\) zerfällt, deren nullte Näherungswerte bzw. \((x-1)\), \((x-2)\), \(\ldots\) \((x-p-1\Sic{101})\) sind. Also besteht für ein variables \(x\) eine Gleichung:
\[x^{p-1}-1=(x-\omega_1)(x-\omega_2)\ldots(x-\omega_{p-1}) \quad (p), \tag{2}\]
wo allgemein:
\[\omega_k=k+pa_k \tag{2a}\]
ist, und \(a_k\) eine ganze \(p\)-adische Zahl bedeutet. Speziell ist
\[\omega_1=1,\]
d. h. es ist \(a_1=0\), da \(1^{p-1}=1\) ist. Dagegen sind die anderen Zahlen \(a_2\), \(a_3\) \(\ldots\) von Null verschieden, da zwar \(k^{p-1}\equiv 1 \Mod{p}\) aber nicht \Sp{gleich} Eins ist.

Die Gleichung
\[x^{p-1}-1=0\]
besitzt also genau \(p-1\) \(p\)-adische Wurzeln, deren Anfangsziffern bzw. gleich \(1\), \(2\), \(\ldots\) \(p-1\) sind, und welche leicht mit jeder vorgegebenen Genauigkeit berechnet werden können. Diese Zahlen heißen \Sp{die \((p-1)^{\text{ten}}\) \(p\)-adischen Wurzeln der Einheit}.

\NFolio{HN08}{81}So besitzt z. B. die Gleichung:
\[x^6-1=0 \quad (7)\]
sechs heptadische Wurzeln, welche bis zur zweiten Stelle genau die folgenden Werte haben:
\[\begin{aligned} \omega_1&=1{,}00\ldots & \omega_4&=4{,}20\ldots \\ \omega_2&=2{,}46\ldots & \omega_5&=5{,}20\ldots \\ \omega_3&=3{,}46\ldots & \omega_6&=6{,}66\ldots, \end{aligned} \quad (7)\]
und die Gleichung:
\[x^{12}-1=0 \quad (13)\]
hat die folgenden zwölf Wurzeln:
\[\begin{array}{llll} \omega_1=1,\ 0\ 0\ldots, & \omega_4=4,\ 11\ 6\ldots, & \omega_7=7,\ 11\ 3\ldots, & \omega_{10}=10,\ 1\ 6\ldots \\ \omega_2=2,\ 6\ 2\ldots, & \omega_5=5,\ 5\ 1\ldots, & \omega_8=8,\ 7\ 11\ldots, & \omega_{11}=11,\ 6\ 10\ldots \\ \omega_3=3,\ 11\ 6\ldots, & \omega_6=6,\ 1\ 9\ldots, & \omega_9=9,\ 1\ 6\ldots, & \omega_{12}=12,\ 12\ 12\ldots, \end{array} \quad (13)\]
wobei zu bemerken ist, daß bei der Grundzahl 13 die Zahlen 10, 11, 12 wieder einfache Ziffern bedeuten. Ist \(p\) eine ungerade Zahl, so ist außer \(\omega_1=1{,}00\ldots\) nur noch
\[\omega_{p-1}=p-1,\ p-1\ p-1\ldots=-1\]
periodisch, während die anderen Wurzeln offenbar nicht periodisch sind.

Es sei nun \(\omega\) irgend eine von den \(p-1\) Wurzeln unserer Gleichung; dann sind alle \(p\)-adischen Zahlen:
\[\EqKey{or-eq-664-3}1, \omega, \omega^2, \ldots \tag{3}\]
ebenfalls Wurzeln derselben Gleichung, weil allgemein:
\[(\omega^k)^{p-1}=(\omega^{p-1})^k=1 \quad (p)\]
ist. Da diese Gleichung nur \(p-1\) verschiedene Wurzeln hat, so können nicht alle Potenzen von \(\omega\) voneinander verschieden sein. Sind \(\omega^r\) und \(\omega^{r+d}\) die beiden ersten Wurzeln in dieser Reihe, welche einander gleich sind, so folgt aus der Gleichung:
\[\omega^{r+d}=\omega^r \quad (p)\]
sofort, daß \(\omega^d=1\) sein muß. Es ist also 1 die erste wiederkehrende Wurzel in der Reihe \Go{or-eq-664-3}{(3)}, und sie besteht offenbar aus dem sich stets wiederholenden Zyklus:
\[1, \omega, \omega^2, \ldots \omega^{d-1}, 1, \omega, \omega^2, \ldots \omega^{d-1}, \ldots, \tag{3a}\]
in welchem nur die ersten \(d\) Wurzeln voneinander verschieden sind. Wir sagen, die Wurzel \(\omega\) \Sp{gehört zum Exponenten \(d\)}, wenn \(\omega^d\) die kleinste Potenz von \(\omega\) ist, welche gleich Eins wird. Gehört \(\omega\) zum Exponenten \(d\), so sind die Potenzen \(1\), \(\omega^d\), \(\omega^{2d}\), \(\ldots\) die einzigen, welche gleich Eins sind, d. h. eine Potenz von \(\omega\) ist dann und nur dann gleich \NFolio{HN08}{82}Eins, wenn ihr Exponent durch \(d\) teilbar ist. Da aber alle Zahlen \(\omega\) der Gleichung \(\omega^{p-1}=1\) genügen, so folgt endlich, daß jeder der Exponenten \(d\) ein Teiler von \(p-1\) sein muß.

Jede der \(p-1\) \((p-1)^{\text{ten}}\) \(p\)-adischen Wurzeln der Einheit gehört also zu einem Exponenten, welcher ein Teiler von \(p-1\) ist.

Gehört
\[\omega_k=k+pa_k\]
zum Exponenten \(d\), so ist:
\[\omega_k^d\equiv k^d\equiv 1, \Mod{p}\]
während alle niedrigeren Potenzen von \(\omega_k\), also auch von \(k\), nicht kongruent Eins sind, da ja \(\omega\), \(\omega^2\), \(\ldots\) \(\omega^{d-1}\) andere Anfangsglieder als 1 haben. Wir können also sagen:

Eine Wurzel \(\omega_k\) gehört dann und nur dann zu einem Exponenten \(d\), wenn ihr Anfangsglied \(k\) modulo \(p\) im Sinne der elementaren Arithmetik zu demselben Exponenten gehört.

Nun gibt es bekanntlich stets \(\varphi(d)\) modulo \(p\) inkongruente Zahlen \(k\), welche zu einem gegebenen Teiler \(d\) von \(p-1\) als Exponenten gehören.

Also gibt es auch stets genau \(\varphi(d)\) verschiedene \((p-1)^{\text{te}}\) Wurzeln der Einheit, welche zu einem gegebenen Teiler \(d\) von \(p-1\) als Exponenten gehören.

Speziell gibt es also genau \(\varphi(p-1)\) s. g. \Sp{primitive} \((p-1)^{\text{te}}\) Wurzeln der Einheit, d. h. solche Wurzeln \(\omega\), welche zu dem Exponenten \(p-1\) selbst gehören. Eine Wurzel
\[\omega=g+pa_g\]
ist dann und nur dann eine primitive Einheitswurzel, wenn ihr Anfangsglied \(g\) eine primitive Kongruenzwurzel modulo \(p\) ist.

Ist \(\omega\) eine primitive Einheitswurzel, so sind die \(p-1\) Potenzen:
\[1, \omega, \omega^2, \ldots \omega^{p-2}\]
lauter voneinander verschiedene Wurzeln unserer Gleichung, und da sie nicht mehr als \(p-1\) Wurzeln besitzt, so folgt der Satz:

Ist \(\omega\) eine der \(\varphi(p-1)\) primitiven \((p-1)^{\text{ten}}\) Einheitswurzeln, so sind alle übrigen in der Reihe \(1\), \(\omega\), \(\omega^2\), \(\ldots\) \(\omega^{p-2}\) enthalten.

\noindent Natürlich hätte die Existenz der primitiven Kongruenzwurzeln \(g\) modulo \(p\) hier auch direkt hergeleitet werden können, ohne die entsprechenden Resultate der elementaren Arithmetik vorauszusetzen; dies werde jedoch dem Leser überlassen.

So ist für die sechsten Wurzeln der Einheit für den Bereich von 7:
\[\omega=3{,}46\ldots \quad (7)\] \NFolio{HN08}{83}eine primitive Wurzel, und man überzeugt sich durch einfaches Multiplizieren leicht, daß
\[\begin{aligned} 1&=1{,}00\ldots, & \omega^3&=6{,}66\ldots, \\ \omega&=3{,}46\ldots, & \omega^4&=4{,}20\ldots, \\ \omega^2&=2{,}46\ldots, & \omega^5&=5{,}20\ldots. \end{aligned} \quad (7)\]
ist. Ebenso ist für die zwölften Einheitswurzeln für den Bereich von 13:
\[\omega=2{,}62\ldots \quad (13)\]
eine primitive Wurzel, und man erhält hier alle Wurzeln in der folgenden Reihenfolge:
\[\begin{aligned} 1&=1,\ 0\ 0\ldots, & \omega^4&=3,\ 11\ 6\ldots, & \omega^8&=9,\ 1\ 6\ldots, \\ \omega&=2,\ 6\ 2\ldots, & \omega^5&=6,\ 1\ 9\ldots, & \omega^9&=5,\ 5\ 1\ldots, \\ \omega^2&=4,\ 11\ 6\ldots, & \omega^6&=12,\ 12\ 12\ldots, & \omega^{10}&=10,\ 1\ 6\ldots, \\ \omega^3&=8,\ 7\ 11\ldots, & \omega^7&=11,\ 6\ 10\ldots, & \omega^{11}&=7,\ 11\ 3\ldots. \end{aligned} \quad (13)\]

Die \(p-1\) Wurzeln \(\overline{\omega}_0\), \(\overline{\omega}_1\), \(\ldots\) \(\overline{\omega}_{p-2}\) der Kreisteilungsgleichung \Go{or-eq-661-1}{(1)} lassen sich bekanntlich \Sp{ihrer Größe nach} folgendermaßen darstellen:
\[\overline{\omega}_0=1, \quad \overline{\omega}_1=\cos\frac{2\pi}{p-1}+i\sin\frac{2\pi}{p-1}, \cdots \quad \overline{\omega}_k=\cos\frac{2k\pi}{p-1}+i\sin\frac{2k\pi}{p-1}, \cdots,\]
und schon hieraus folgt mit Hilfe des Moivreschen Satzes, daß:
\[\overline{\omega}_k=\overline{\omega}_1^k \quad (k=0, 1, \cdots p-2)\]
ist. Dasselbe kann aber genau wie vorher für die \(p\)-adischen Wurzeln so erschlossen werden: Ist \(\overline{\omega}\) irgend eine der \(p-1\) Wurzeln, so sind alle komplexen Zahlen \((1,\penalty300  \overline{\omega},\penalty300  \overline{\omega}^2,\penalty300  \ldots)\) ebenfalls Wurzeln, und hieraus folgt genau wie vorher der Satz:

Jede \((p-1)^{\text{te}}\) Wurzel der Einheit gehört zu einem Exponenten, welcher ein Teiler von \((p-1)\) ist. Ist umgekehrt \(d\) irgend ein Teiler von \(p-1\), so gibt es genau \(\varphi(d)\) \((p-1)^{\text{te}}\) Wurzeln der Einheit, welche zum Exponenten \(d\) gehören. Speziell gibt es also genau \(\sigma=\varphi(p-1)\) s. g. \Sp{primitive} \((p-1)^{\text{te}}\) Wurzeln der Einheit, welche zum Exponenten \(p-1\) gehören. Ist \(\overline{\omega}\) eine solche, so sind alle \(p-1\) Einheitswurzeln in der Reihe: \((1,\penalty300  \overline{\omega},\penalty300  \overline{\omega}^2,\penalty300  \ldots \overline{\omega}^{p-2})\) enthalten.

Eine dieser primitiven \((p-1)^{\text{ten}}\) Einheitswurzeln ist eben
\[\overline{\omega}_1=\cos\frac{2\pi}{p}+i\sin\frac{2\pi}{p}\Sic{102}.\]
Sind \(\overline{\omega}^{(1)}\), \(\overline{\omega}^{(2)}\), \(\ldots\) \(\overline{\omega}^{(\sigma)}\) alle \(\sigma=\varphi(p-1)\) primitiven \((p-1)^{\text{ten}}\) Einheitswurzeln, \NFolio{HN08}{84}so genügen diese, wie in der Algebra sehr einfach gezeigt wird\Fn{Vgl. z. B. H. Weber, Algebra Bd. I, §§ 141 und 174.}, einer Gleichung:
\[g(x)=(x-\overline{\omega}^{(1)})(x-\overline{\omega}^{(2)})\cdots(x-\overline{\omega}^{(\sigma)})=0 \tag{4}\]
mit gewöhnlichen ganzzahligen Koeffizienten, deren linke Seite natürlich ein Teiler von \(x^{p-1}-1\) und außerdem im Gebiete der rationalen Zahlen irreduktibel ist. Dieselbe Gleichung, für den Bereich von \(p\) betrachtet, enthält alle und nur die \(\varphi(p-1)\) primitiven \(p\)-adischen Wurzeln, \(\omega^{(1)}\), \(\omega^{(2)}\) \(\ldots\) \(\omega^{(\sigma)}\), d. h. es ist für den Bereich von \(p\):
\[g(x)=(x-\omega^{(1)})(x-\omega^{(2)})\cdots(x-\omega^{(\sigma)}) \quad (p). \tag{4a}\]
Der einfache Beweis dieses Satzes werde dem Leser überlassen.

Eine Verallgemeinerung der hier betrachteten Funktionen \(x^{p-1}-1\) oder, was im wesentlichen dasselbe ist, der Funktionen
\[H_1(x)=x^p-x=x(x-1)(x-\omega)\cdots(x-\omega^{p-2}) \quad (p) \tag{5}\]
sind die Funktionen:
\[H_f(x)=x^{p^f}-x, \tag{5a}\]
welche uns später in der Theorie der algebraischen Zahlen begegnen werden. Da ihre Ableitung:
\[H_f'(x)=p^fx^{p^f-1}-1\equiv-1 \Mod{p}\]
ist, so kann \(H_f(x)\) keinen Primteiler modulo \(p\) mehrfach enthalten, weil ja dieser sonst auch in \(-1\) enthalten sein müßte. Also ist die Diskriminante von \(H_f(x)\) durch \(p\) nicht teilbar (s. S. 78 letzter Absatz).

Hieraus folgt, daß die Primfaktoren modulo \(p\) von \(H_f\) alle voneinander verschieden sind, und daraus ergibt sich weiter, daß bei der Zerlegung:
\[H_f(x)=g_1(x)g_2(x)\cdots g_{\nu}(x) \quad (p)\]
von \(H_f(x)\) in irreduktible \(p\)-adische Faktoren alle Funktionen \(g_i(x)\) auch modulo \(p\) betrachtet irreduktibel und teilerfremd sind.

Während die vorher betrachteten einfachsten Funktionen
\[H_1(x)=x^p-x\]
in \(p\) \(p\)-adische Linearfaktoren zerfallen, enthalten die Funktionen \(H_f(x)\), wie wir sehen werden, lauter irreduktible \(p\)-adische Faktoren, deren Grad gleich \(f\) oder gleich einem Teiler von \(f\) ist. Schon hier zeigt sich also, daß die Wurzeln der Gleichung
\[H_f(x)=x^{p^f}-x=x(x^{p^f-1}-1)=0 \quad (p),\]
d. h. die \((p^f-1)^{\text{ten}}\) Wurzeln der Einheit, nicht sämtlich als \(p\)-adische Zahlen darstellbar sind. Wir werden später sehen, wie das Gebiet \NFolio{HN08}{85}der \(p\)-adischen Zahlen erweitert werden muß, damit auch sie darin enthalten sind.

\Head{\SecKey{B4-s7}\HeadMark{B4-h681}{§ 7. Die Auflösung der reinen Gleichungen im Gebiete der p-adischen Zahlen. Theorie der Potenzreste}§ 7. Die Auflösung der reinen Gleichungen im Gebiete der \(p\)-adischen Zahlen. Theorie der Potenzreste.}
Ich wende mich zunächst noch zu den \((p-1)^{\text{ten}}\) Einheitswurzeln, um mit ihrer Hilfe die \(p\)-adischen Zahlen in einer für ihre multiplikative Zusammensetzung besonders geeigneten Weise darzustellen. Zu diesem Zwecke führe ich den neuen Begriff \Sp{der Haupteinheit} ein und bezeichne so jede Einheit:
\[e=1,\ a_1\ a_2\cdots,\]
deren Anfangsglied gleich Eins ist. Das Produkt und der Quotient zweier Haupteinheiten ist offenbar wieder eine Haupteinheit. Jede andere Einheit
\[B_0=b_0,\ b_1\ b_2\cdots\]
unterscheidet sich von dieser Haupteinheit nur um eine \((p-1)^{\text{te}}\) Einheitswurzel als Faktor. Ist nämlich \(\omega\) eine primitive \((p-1)^{\text{te}}\) Wurzel der Einheit, und
\[\omega^{\beta}=b_0+p\overline{b}\]
die Einheitswurzel, welche dieselbe Anfangsziffer hat wie \(B_0\), so ist der Quotient
\[\frac{B_0}{\omega^{\beta}}=\frac{b_0,\ b_1\ b_2\ldots}{b_0+p\overline{b}}=1,\ a_1\ a_2\ldots \quad (p)\]
eine Haupteinheit, weil der nullte Näherungswert dieses Quotienten modulo \(p\) kongruent \(\frac{b_0}{b_0}=1\) ist. Es ergibt sich also der Satz:

Jede \(p\)-adische Einheit \(B\Sic{103}\) ist in der Form:
\[B_0=\omega^{\beta}e \tag{1}\]
darstellbar, wo \(e\) eine Haupteinheit und \(\omega\) eine primitive \((p-1)^{\text{te}}\) Wurzel der Einheit bedeutet. Allgemeiner kann also jede \(p\)-adische Zahl \(B=p^{\varrho}B_0\) in der Form:
\[B=p^{\varrho}\omega^{\beta}e \tag{1a}\]
dargestellt werden.

Zwei in dieser Form geschriebene Zahlen
\[B=p^{\varrho}\omega^{\beta}e, \quad B'=p^{\varrho'}\omega^{\beta'}e'\]
sind dann und nur dann einander gleich, wenn
\[\EqKey{or-eq-684-1b}\varrho=\varrho', \quad \beta\equiv\beta' \Mod{p-1} \text{ und } e=e' \quad (p) \tag{1b}\]
ist.

\NFolio{HN08}{86}Ehe ich mit Hilfe dieser Betrachtungen die allgemeine binomische Gleichung im Gebiete der \(p\)-adischen Zahlen auflöse, beweise ich noch den folgenden Hilfssatz:

Ist \(e=1,\ e_1\ e_2\cdots\) irgend eine Haupteinheit und \(\mu\) eine durch \(p\) nicht teilbare Zahl, so gibt es eine einzige Haupteinheit \(\varepsilon=1,\ \varepsilon_1\ \varepsilon_2\cdots\), welche gleich \(\sqrt[\mu]{e}\) ist, welche also der Gleichung:
\[\varepsilon^{\mu}=e \quad (p)\]
genügt.

Setzt man nämlich in der Gleichung:
\[f(x)=x^{\mu}-e=0\]
\(x=1\), so wird \(f(1)=1-e=-0,\ e_1\ e_2\cdots\) durch \(p\) teilbar. Da aber \(f'(1)=\mu\) n. d. V. durch \(p\) nicht teilbar, also \(\frac{f(1)}{(f'(1))^2}\) von positiver Ordnung ist, so besitzt nach dem a. S. 71 \Go{or-eq-694-3}{(3)} bewiesenen Satze, die obige Gleichung eine einzige Wurzel, deren nullter Näherungswert gleich 1 ist, d. h. es gibt eine einzige Haupteinheit \(\varepsilon=1,\ \varepsilon_1\ \varepsilon_2\cdots\), deren \(\mu^{\text{te}}\) Potenz gleich \(e\) ist.

Dieses Resultat benutze ich zur Auflösung der allgemeinen reinen Gleichung:
\[\EqKey{or-eq-688-2}x^{\mu}=B \quad (p) \tag{2}\]
im Gebiet der \(p\)-adischen Zahlen für den Fall, daß der Exponent \(\mu\) nicht durch \(p\) teilbar ist. Es sei:
\[B=p^{\varrho}\omega^{\beta}e, \tag{2a}\]
und die unbekannte Zahl \(x\) werde gleich
\[x=p^{\sigma}\omega^{\xi}\varepsilon \tag{2b}\]
gesetzt. Dann ergibt die Substitution dieser Werte in \Go{or-eq-688-2}{(2)} für die Unbekannten \(\sigma\), \(\xi\) und \(\varepsilon\) die Gleichung:
\[p^{\sigma\mu}\omega^{\xi\mu}\varepsilon^{\mu}=p^{\varrho}\omega^{\beta}e \quad (p),\]
und diese ist nach \Go{or-eq-684-1b}{(1b)} dann und nur dann erfüllt, wenn:
\[\sigma\mu=\varrho, \quad \mu\xi\equiv\beta \mon{(p-1)}, \quad \varepsilon^{\mu}=e \quad (p)\]
ist. Nach dem soeben geführten Beweise ist die dritte Gleichung stets lösbar und bestimmt die Haupteinheit \(\varepsilon\) eindeutig, die erste ergibt dann und nur dann ein ganzzahliges \(\sigma\), wenn \(\varrho\) durch \(\mu\) teilbar ist. Zur vollständigen Lösung der mittleren Kongruenz bezeichnen wir mit \(d=(\mu, p-1)\) den größten gemeinsamen Teiler von \(\mu\) und \(p-1\). Dann besitzt diese Kongruenz bekanntlich dann und nur dann eine \NFolio{HN08}{87}Lösung, wenn \(\beta\) auch durch \(d\) teilbar ist. Ist dies der Fall, und setzen wir
\[\mu=d\mu_0, \quad \beta=d\beta_0, \quad p-1=dd_0,\]
so ergibt sich nach Wegheben dieses gemeinsamen Faktors die einfache Kongruenz für \(\xi\):
\[\mu_0\xi\equiv\beta_0 \Mod{d_0},\]
wo jetzt \(\mu_0\) und \(d_0\) teilerfremd sind. Eine solche Kongruenz hat bekanntlich eine modulo \(d_0\) eindeutig bestimmte Lösung:
\[\xi_0\equiv\frac{\beta_0}{\mu_0} \Mod{d_0},\]
und aus ihr ergeben sich für die ursprüngliche Kongruenz modulo \(p-1=dd_0\) genau \(d\) inkongruente Lösungen, nämlich:
\[\xi_0, \quad \xi_0+d_0, \quad \xi_0+2d_0, \cdots \xi_0+(d-1)d_0.\]

Wir wollen eine Zahl \(B\) \Sp{einen \(\mu^{\text{ten}}\) Potenzrest für den Bereich von \(p\)} nennen, wenn sie die \(\mu^{\text{te}}\) Potenz einer \(p\)-adischen Zahl ist, wenn also die Gleichung \(x^{\mu}=B\) eine \(p\)-adische Lösung hat. Dann können wir das soeben gefundene Resultat in dem folgenden einfachen Satze aussprechen:

Ist \(\mu\) durch \(p\) nicht teilbar, so ist die Zahl \(B=p^{\varrho}\omega^{\beta}e\) dann und nur dann \(\mu^{\text{ter}}\) Potenzrest für den Bereich von \(p\), wenn ihre Ordnungszahl \(\varrho\) durch \(\mu\), und wenn zugleich der Exponent \(\beta\) durch \(d=(\mu, p-1)\) teilbar ist, und zwar besitzt dann \(\sqrt[\mu]{B}\) genau \(d\) voneinander verschiedene \(p\)-adische Werte, welche sich voneinander nur um Potenzen von \(\omega^{\frac{p-1}{d}}\) unterscheiden.

Für \(\mu=2\) und \(\mu=3\) erhält dieser allgemeine Satz die folgende einfachere Form:

Eine Zahl \(B=p^{\varrho}\omega^{\beta}e\) ist dann und nur dann quadratischer Rest für den Bereich einer ungeraden Primzahl \(p\), wenn die beiden Exponenten \(\varrho\) und \(\beta\) gerade sind.

Eine Zahl \(B=p^{\varrho}\omega^{\beta}e\) ist kubischer Rest, wenn \(\varrho\) durch 3 und \(\beta\) durch \(d=(3, p-1)\) teilbar ist, und die Gleichung
\[x^3-B=0 \quad (p)\]
besitzt in diesem Falle genau \(d\) verschiedene \(p\)-adische Wurzeln. Ist also \(p\) von der Form \(3n+1\), so ist \(d=3\), d. h. \(B\) ist kubischer Rest, wenn \(\varrho\) und \(\beta\) durch drei teilbar sind, und \(\sqrt[3]{B}\) hat drei \(p\)-adische Zahlwerte. Ist dagegen \(p=3n+2\), also \(d=1\), so ist \(B\) kubischer Rest zu \(p\), wenn \(\varrho\) ein Multiplum von 3 ist, während \(\beta\) beliebig sein kann. In diesem \NFolio{HN08}{88}Falle zerfällt \(x^3-B\) nicht in drei \(p\)-adische Linearfaktoren, sondern nur in je einen Faktor ersten und zweiten Grades.

Zum Abschluß dieser Übungsbeispiele untersuche ich noch die Frage, unter welcher Bedingung eine Zahl \(B=p^{\varrho}\omega^{\beta}e\) \(p^{\text{ter}}\) Potenzrest ist, d. h. wann die Gleichung:
\[\EqKey{or-eq-694-3}x^p-B=0 \quad (p) \tag{3}\]
eine Wurzel besitzt. Setzt man wieder \(x=p^{\sigma}\omega^{\xi}\varepsilon\), so muß auch hier
\[\sigma p=\varrho, \quad \omega^{p\xi}=\omega^{\beta}, \quad \varepsilon^p=e \tag{3a}\]
sein; da aber \(\omega^p=\omega\) ist, so muß eben \(\xi=\beta\) sein, wodurch \(\xi\) stets eindeutig bestimmt wird. Also treten hier nur die beiden Bedingungen auf, daß \(\varrho\) durch \(p\) teilbar ist, und daß die Haupteinheit \(\varepsilon\) so gewählt werden kann, daß sie die Gleichung:
\[\EqKey{or-eq-694-3b}f(x)=x^p-e=0 \quad (p) \tag{3b}\]
befriedigt, wo \(e=1,\ e_1\ e_2\ldots\) ist. Aber diese Gleichung ist hier nicht stets lösbar, sondern im allgemeinen nur dann, wenn \(e=1{,}0e_2\ldots\), wenn also \(e_1=0\) ist. Setzt man nämlich \(x=y+1\), so genügt \(y\) der Gleichung
\[(y+1)^p-1,\ e_1e_2\ldots=y^p+py^{p-1}+\frac{p(p-1)}{1\cdot 2}y^{p-2}+\cdots+py-0,\ e_1e_2\cdots=0,\]
und ihre linke Seite ist eine Eisensteinsche Funktion, da alle ihre Koeffizienten mindestens durch \(p\) teilbar sind. Ist also \(e_1>0\), so ist das konstante Glied nur durch die erste Potenz von \(p\) teilbar, also ist dann ihre linke Seite nach dem a. S. 76 oben bewiesenen Satze irreduktibel; sie besitzt mithin keinen \(p\)-adischen Linearfaktor.

Es sei also jetzt \(e=1{,}0\ e_2\ldots\), so beweise ich wieder, daß die Gleichung \Go{or-eq-694-3b}{(3b)} für jede \Sp{ungerade} Primzahl \(p\) eine einzige Haupteinheit \(\varepsilon\) als Lösung hat. In der Tat besitzt die Näherungskongruenz:
\[\EqKey{or-eq-695-4}f^{(2)}(x)=x^p-1{,}0e_2\equiv 0 \Mod{p^3} \tag{4}\]
die Lösung \(\xi_0=1,\ e_2\), denn es ist ja:
\[\begin{aligned} \xi_0^p&=(1+pe_2)^p=1+p^2e_2+\frac{p(p-1)}{1\cdot 2}p^2e_2^2+\cdots \\ &\equiv 1+p^2e_2=1{,}0\ e_2 \Mod{p^3}, \end{aligned}\]
weil alle folgenden Glieder mindestens durch \(p^3\) teilbar sind.

Also ist \(1,\ e_2=\xi_0\) eine Zahl, für welche \(f(\xi_0)\) durch \(p^3\) teilbar ist. Da aber \(f'(\xi_0)=p\xi_0^{p-1}\) genau durch \(p\) teilbar, also \(\frac{f(\xi_0)}{f'(\xi_0)^2}\) von positiver Ordnung ist, so besitzt die obige Gleichung eine einzige Wurzel \(\xi\), deren Näherungswert \(\xi_0=1,\ e_2\), welche also eine Haupteinheit ist. Da \NFolio{HN08}{89}hiernach die obige Gleichung in diesem Falle stets eine und nur eine Lösung zuläßt, so ergibt sich der folgende sog. \Sp{Ergänzungssatz in der Theorie der Potenzreste}:

Eine Zahl \(B=p^{\varrho}\omega^{\beta}e\) ist dann und nur dann \(p^{\text{ter}}\) Potenzrest zu der ungeraden Primzahl \(p\), wenn die Ordnungszahl \(\varrho=p\varrho_0\) ein Vielfaches von \(p\) ist und die Haupteinheit \(e\) die Form:
\[e=1{,}0e_2\cdots=1+p^2g\]
besitzt. In diesem Falle gibt es nur \Sp{eine} \(p\)-adische Zahl
\[p^{\varrho_0}\omega^{\beta}\cdot e^{\frac{1}{p}},\]
welche für den Bereich von \(p\) gleich \(\sqrt[p]{B}\) ist.

Eine kleine Modifikation tritt nur für \(p=2\) ein; denn in diesem Falle hat die Näherungskongruenz \Go{or-eq-695-4}{(4)}:
\[f^{(2)}(x)=x^2-1{,}0e_2\equiv 0 \Mod{2^3}\]
nur dann eine Lösung, wenn auch \(e_2=0\) ist. Setzt man nämlich \(x=1+2g\), so wird ja
\[x^2-1{,}0e_2=(1+2g)^2-1{,}0e_2=1+4g+4g^2-1{,}0e_2=4g(g+1)-4e_2,\]
und die Zahl \(4(g(g+1)-e_2)\) ist, wie auch \(g\) gewählt werde, nicht durch \(2^3\) teilbar, falls \(e_2=1\) ist; ist aber \(e_2=0\), so erhält man für \(g=0\) und \(g=1\) je einen Näherungswert unserer Kongruenz. Also muß hier auch \(e_2=0\) sein, und da für \(p=2\) jede Einheit eine Haupteinheit also \(\omega=1\) ist, erhalten wir für diese Primzahl noch den Zusatz:

Eine Zahl \(B=2^{\varrho}\cdot e\) ist in bezug auf 2 quadratischer Rest, wenn \(\varrho\) gerade ist, während die Einheit \(e\) die Form:
\[e=1{,}00e_3\cdots=1+8a\]
hat, und in diesem Falle hat \(\sqrt{B}\) zwei dyadische Werte.

Ähnliche Sätze bestehen, wenn \(\mu=p^2\) oder einer höheren Potenz von \(p\) gleich ist, doch soll auf die Herleitung derselben an dieser Stelle nicht eingegangen werden.

\Head{\SecKey{B4-s8}\HeadMark{B4-h701}{§ 8. Die Darstellung der Gleichungswurzeln für den Bereich von p und nach ihrer Größe}§ 8. Die Darstellung der Gleichungswurzeln für den Bereich von \(p\) und nach ihrer Größe.}
Im \Go{or-B4-s5}{§ 5} des zweiten Kapitels war gezeigt worden, daß und wie sich jede \Sp{rationale} Zahl auf eine einzige Weise in eine im gewöhnlichen Sinne konvergente Reihe
\[a_{\varrho}p^{\varrho}+a_{\varrho+1}p^{\varrho+1}+a_{\varrho+2}p^{\varrho+2}+\cdots\]
mit modulo \(p\) ganzen rationalen Koeffizienten so entwickeln läßt, daß sie dieser rationalen Zahl sowohl ihrer Größe nach, als auch für den Bereich \NFolio{HN08}{90}von \(p\) gleich ist. Auch für die \Sp{algebraischen} Zahlen, d. h. für die Wurzeln einer beliebigen ganzzahligen Gleichung:
\[f(x)=0, \tag{1}\]
mögen diese nun reell oder komplex sein, gilt genau derselbe Satz, aber nur unter der Voraussetzung, daß die Gleichung
\[\EqKey{or-eq-702-1a}f(x)=0 \quad (p) \tag{1a}\]
mindestens eine \(p\)-adische Wurzel besitzt, d. h. daß ihre linke Seite für den Bereich von \(p\) mindestens einen \(p\)-adischen Linearfaktor hat.

In der Tat, sei:
\[f(x)=(x-\xi)f_1(x) \quad (p), \tag{2}\]
wo
\[\xi=\xi_0+\xi_1p+\cdots \tag{2a}\]
eine \(p\)-adische reduzierte Zahl bedeutet, welche ich der Einfachheit wegen als eine modulo \(p\) ganze Zahl annehme. Es sei ferner \(\alpha\) eine der \(n\) Wurzeln, welche die irreduktible Gleichung \(f(x)=0\) ihrer Größe nach besitzt, und zwar möge \(\alpha\) zunächst eine gewöhnliche \Sp{reelle} Zahl sein. Dann folgt aus dem a. S. 43 bewiesenen Satze, daß man diese stets in eine \Sp{konvergente} Reihe:
\[\alpha=\alpha_0+\alpha_1p+\cdots\]
entwickeln kann, deren Koeffizienten \(\alpha_i\) rationale, aber modulo \(p\) ganze Zahlen, und die ferner so gewählt sind, daß für den Bereich von \(p\)
\[\alpha=\xi \quad (p) \tag{3}\]
ist, daß nämlich die Kongruenzen:
\[\begin{gathered} \alpha_0\equiv\xi_0 \Mod{p}, \\ \alpha_0+\alpha_1p\equiv\xi_0+\xi_1p \Mod{p^2}, \\ \alpha_0+\alpha_1p+\alpha_2p^2\equiv\xi_0+\xi_1p+\xi_2p^2 \Mod{p^3}, \\ \hdotsfor{1} \end{gathered} \tag{3a}\]
sämtlich erfüllt sind. Genau dasselbe ist möglich, wenn:
\[\alpha=\beta+\gamma i\]
eine komplexe Wurzel unserer Gleichung ist; auch dann kann man \(\alpha\) in eine konvergente Reihe
\[\alpha=(\beta_0+\gamma_0i)+p(\beta_1+\gamma_1i)+\cdots \tag{3b}\]
entwickeln, deren Koeffizienten modulo \(p\) ganze rationale komplexe Brüche sind, und für die der Reihe nach die Kongruenzen:
\[\begin{aligned} \beta_0+\gamma_0i&\equiv\xi_0 &&\Mod{p}, \\ (\beta_0+\gamma_0i)+p(\beta_1+\gamma_1i)&\equiv\xi_0+\xi_1p &&\Mod{p^2}, \\ \hdotsfor{4} \end{aligned} \tag{3c}\]
sämtlich erfüllt sind.

\NFolio{HN08}{91}Besitzt dagegen die Gleichung \Go{or-eq-702-1a}{(1a)} für den Bereich von \(p\) keine \(p\)-adische Wurzel \(\xi\), so ist es auch unmöglich, eine der Gleichungswurzeln \(\alpha\) in eine konvergente \(p\)-adische Reihe \(\alpha_0+\alpha_1p+\cdots\) so zu entwickeln, daß ihre Näherungswerte die Gleichung
\[\EqKey{or-eq-704-3d}f(x)=0 \quad (p) \tag{3d}\]
mit jeder vorgegebenen Annäherung befriedigen. Wäre dies nämlich für die nicht reduzierte \(p\)-adische Zahl
\[\alpha=\sum\alpha_ip^i\]
der Fall, und ist für den Bereich von \(p\)
\[\alpha=\sum\alpha_ip^i=\sum\xi_ip^i=\xi \quad (p)\]
die reduzierte Form jener Zahl, so ist auch die reduzierte Zahl \(\xi\) eine Wurzel unserer Gleichung \Go{or-eq-704-3d}{(3d)}, d. h. die Funktion \(f(x)\) würde entgegen unserer Voraussetzung für den Bereich von \(p\) den Linearfaktor \(x-\xi\) besitzen. Es besteht also der Satz:

Ist
\[f(x)=0\]
eine beliebige Gleichung \(n^{\text{ten}}\) Grades, so können ihre Wurzeln \(\alpha\) sämtlich dann und nur dann in konvergente \(p\)-adische Reihen entwickelt werden, welche auch für den Bereich von \(p\) Wurzeln jener Gleichung sind, wenn jene Gleichung für den Bereich von \(p\) mindestens eine \(p\)-adische Wurzel \(\xi\) besitzt; und zwar kann dann jede der \(n\) Gleichungswurzeln \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) so entwickelt werden, daß sie für den Bereich von \(p\) gleich \(\xi\) wird.

\noindent Die Kreisteilungsgleichung des \((p-1)^{\text{ten}}\) Grades:
\[\EqKey{or-eq-706-4}x^{p-1}-1=0 \tag{4}\]
besitzt z. B. ihrer Größe nach die \(p-1\) Wurzeln:
\[\EqKey{or-eq-706-4a}1, \overline{\omega}, \overline{\omega}^2, \ldots \overline{\omega}^{p-2}, \tag{4a}\]
wo
\[\overline{\omega}=\cos\frac{2\pi}{p-1}+i\sin\frac{2\pi}{p-1} \tag{4b}\]
ist. A. S. 82 unten wurde ferner bewiesen, daß dieselbe Gleichung für den Bereich der Primzahl \(p\) genau \(p-1\) \(p\)-adische Wurzeln hat, welche der Reihe nach gleich:
\[\EqKey{or-eq-706-4c}1, \omega, \omega^2, \cdots \omega^{p-2} \tag{4c}\]
gesetzt werden können, wenn \(\omega\) irgend eine der \(\varphi(p-1)\) primitiven \(p\)-adischen Wurzeln dieser Gleichung ist.

Das soeben gefundene Resultat läßt sich nun für unseren Fall so aussprechen:

\NFolio{HN08}{92}Die \(p-1\) \((p-1)^{\text{ten}}\) Wurzeln der Einheit
\[\omega_0, \omega_1, \ldots \omega_{p-2}\]
können stets so in konvergente \(p\)-adische Reihen entwickelt werden, daß allgemein für den Bereich von \(p\):
\[\omega_0=\omega^{i_0}, \omega_1=\omega^{i_1}, \ldots \omega_{p-2}=\omega^{i_{p-2}} \quad (p),\]
und daß ferner der Größe nach:
\[\omega_0=\overline{\omega}^{k_0}, \omega_1=\overline{\omega}^{k_1}, \cdots \omega_{p-2}=\overline{\omega}^{k_{p-2}}\]
ist, wo \((i_0, i_1, \ldots i_{p-2})\) und \((k_0, k_1, \ldots k_{p-2})\) zwei beliebige Permutationen der Zahlen \(0\), \(1\), \(\ldots\) \(p-2\) bedeuten.

Wir würden so also \((p-1)!\) verschiedene mögliche Entwicklungen der \((p-1)\) Wurzeln \(\omega_i\) in \(p\)-adische Reihen erhalten. Unter diesen können und wollen wir aber, genau, wie dies a. S. 45 unten für die rationalen Zahlen geschah, nur solche Entwicklungen von \(\omega_0\), \(\omega_1\), \(\ldots\) \(\omega_{p-2}\) als \Sp{die \(p\)-adischen Reihen für diese algebraischen Zahlen} ansehen, für welche jede rationale Gleichung:
\[\EqKey{or-eq-709-5}\varphi(\omega_0, \omega_1, \ldots \omega_{p-2})=0 \tag{5}\]
mit rationalen Koeffizienten, welche der Größe nach besteht, auch für den Bereich von \(p\) richtig bleibt und umgekehrt.

Damit dies der Fall sei, muß zunächst, wenn \(\omega_0\) der Größe nach gleich 1 ist, dieselbe Wurzel auch für den Bereich von \(p\) gleich 1 sein, da andernfalls die Gleichung \(\omega_0-1=0\) zwar der Größe nach, aber nicht für den Bereich von \(p\) erfüllt wäre. Ist zweitens der Größe nach etwa \(\omega_1\) gleich der primitiven Wurzel \(\overline{\omega}\) in \Go{or-eq-706-4a}{(4a)}, so muß für den Bereich von \(p\) \(\omega_1\) gleich einer primitiven Wurzel also etwa gleich \(\omega\) in \Go{or-eq-706-4c}{(4c)} sein; gehörte nämlich \(\omega_1\) für den Bereich von \(p\) zu einem Teiler \(d\) von \(p-1\) als Exponenten, so bestünde für den Bereich von \(p\) die ganzzahlige Gleichung:
\[\omega_1^d=1 \quad (p)\]
während diese der Größe nach nicht erfüllt wäre. Ist endlich die Bezeichnung der Wurzeln \(\omega_0\), \(\omega_1\), \(\ldots\) \(\omega_{p-2}\) von vornherein so gewählt, daß allgemein der Größe nach
\[\omega_i=\overline{\omega}^i \quad (i=0, 1\cdots p-2)\]
ist, so muß auch für den Bereich von \(p\)
\[\omega_i=\omega^i \quad (i=0, 1\cdots p-2)\]
sein, weil andernfalls die ganzzahlige Gleichung
\[\omega_i-\omega_1^i=0\]
der Größe nach, aber nicht für den Bereich von \(p\), erfüllt wäre.

Entwickelt man nun die \(p-1\) Wurzeln \((\omega_0, \omega_1, \ldots \omega_{p-1}\Sic{104})\) der Kreisteilungsgleichung so, daß allgemein die Gleichungen:
\NFolio{HN08}{93}\[\omega_i=\overline{\omega}^i, \quad \omega_i=\omega^i \quad (p) \quad (i=0, 1\cdots p-2) \tag{6}\]
erfüllt sind, wo \(\overline{\omega}\) und \(\omega\) zwei primitive Wurzeln der Kreisteilungsgleichung der Größe nach und für den Bereich von \(p\) bedeuten, so zeigt man jetzt leicht, daß wirklich jede Gleichung \Go{or-eq-709-5}{(5)} dann und nur dann der Größe nach besteht, wenn sie für den Bereich von \(p\) erfüllt ist, und umgekehrt.

Wir können zunächst die linke Seite der Gleichung \Go{or-eq-709-5}{(5)} als eine \Sp{ganze} Funktion der \(\omega_i\) voraussetzen, da wir ja den eventuell auftretenden gemeinsamen Nenner durch Multiplikation fortschaffen können. Besteht nun zwischen den \((p-1)^{\text{ten}}\) Einheitswurzeln ihrer Größe nach eine rationale Gleichung:
\[\EqKey{or-eq-712-7}\varphi(\omega_0, \omega_1, \ldots \omega_{p-2})=0 \tag{7}\]
mit rationalen Zahlkoeffizienten, und ersetzt man diese Wurzeln \(\omega_i\) durch ihre Reihenentwicklungen \(\overline{\omega}^i\), so geht dieselbe über in:
\[\varphi(1, \overline{\omega}, \overline{\omega}^2, \ldots \overline{\omega}^{p-2})=0. \tag{7a}\]
Ist nun wieder
\[g(x)=0\]
die irreduktible Gleichung \Go{or-eq-706-4}{(4)} a. S. 84, der die primitive Wurzel \(\overline{\omega}\) mit ihren \(\varphi(p-1)\) konjugierten genügt, so ist die Gleichung \Go{or-eq-712-7}{(7)} dann und nur dann erfüllt, wenn für ein variables \(x\):
\[\EqKey{or-eq-712-7b}\varphi(1, x, \ldots x^{p-2})=g(x)h(x) \tag{7b}\]
ist, wo \(h(x)\) offenbar ebenfalls eine ganze Funktion von \(x\) mit rationalen Zahlkoeffizienten ist. Betrachtet man nun diese \Sp{Identität} \Go{or-eq-712-7b}{(7b)} für den Bereich von \(p\), ersetzt \(x\) durch die primitive \(p\)-adische Wurzel \(\omega\) und beachtet dabei, daß nach der a. S. 84 gemachten Bemerkung \Go{or-eq-706-4a}{(4a)} \(g(\omega_1)=0\) \((p)\) ist, so ergibt sich in der Tat:
\[\varphi(1, \omega, \omega^2\ldots\omega^{p-2})=0 \quad (p),\]
d. h. die Gleichung \Go{or-eq-712-7}{(7)} besteht auch für den Bereich von \(p\).

Besteht umgekehrt die Gleichung \Go{or-eq-712-7}{(7)} für den Bereich von \(p\), und ersetzt man die Wurzeln \(\omega_i\) durch ihre \(p\)-adischen Entwicklungen \(\omega^i\), so erhält man die \(p\)-adische Gleichung:
\[\varphi(1, \omega, \omega^2, \ldots \omega^{p-2})=0 \quad (p),\]
d. h. die Gleichung mit rationalen Zahlkoeffizienten:
\[\varphi(1, x, \ldots x^{p-2})=0 \quad (p)\]
hat mit der ganzzahligen Gleichung
\[g(x)=0 \quad (p)\]
mindestens die eine \(p\)-adische Wurzel \(x=\omega\) gemeinsam. Daraus folgt, daß die beiden Funktionen \(g(x)\) und \(\varphi(1, x, \ldots x^{p-2})\) einen \NFolio{HN08}{94}größten gemeinsamen \(p\)-adischen Teiler mindestens vom ersten Grade haben müssen, welcher, da er durch das Euklidische Verfahren aus \(\varphi(1, x, \ldots x^{p-2})\) und \(g(x)\) gefunden werden kann, ebenfalls \Sp{rationale} Zahlkoeffizienten besitzen muß. Da aber \(g(x)\) im Körper der rationalen Zahlen irreduktibel ist, also keinen solchen Teiler haben kann, so muß jener Teiler gleich \(g(x)\) selber sein, d. h. es besteht wieder eine Identität \Go{or-eq-712-7b}{(7b)}, und wenn man jetzt in ihr \(x=\overline{\omega}\) setzt, so folgt, daß in der Tat auch der Größe nach
\[\varphi(1, \overline{\omega}, \ldots, \overline{\omega}^{p-2})=0\]
ist, und damit ist unsere Behauptung vollständig bewiesen.

Aus dem Beweise ergibt sich, daß unserer zweiten a. S. 92 Mitte aufgestellten Forderung dann und nur dann genügt wird, wenn die erste Wurzel \(\omega_1\) ihrer Größe nach einer primitiven Gleichungswurzel \(\overline{\omega}\) und für den Bereich von \(p\) irgend einer \(p\)-adischen primitiven Wurzel \(\omega\) gleichgesetzt wird. Da es genau \(\varphi(p-1)\) solche Zuordnungen gibt, so erhält man also den Satz:

Man kann die \(p-1\) \((p-1)^{\text{ten}}\) Wurzeln der Einheit auf genau \(\varphi(p-1)\) verschiedene Arten in \(p\)-adische Reihen so entwickeln, daß jede rationale Gleichung mit rationalen Koeffizienten zwischen denselben der Größe nach besteht, welche auch für den Bereich von \(p\) gilt und umgekehrt.

Aus dem soeben nur ganz kurz behandelten Beispiele folgt, daß man die Wurzeln der speziellen einfachen Kreisteilungsgleichung \Go{or-eq-706-4}{(4)} so in \(p\)-adische Reihen entwickeln kann, daß jede zwischen ihnen bestehende rationale Gleichung auch für den Bereich von \(p\) erfüllt ist, und umgekehrt. Ich werde im folgenden zeigen, daß derselbe Fundamentalsatz für alle algebraischen Zahlen gilt. Mit seiner Hilfe können dann die arithmetischen Eigenschaften aller algebraischen Zahlen in wunderbarer Einfachheit und Vollständigkeit ergründet werden, und es wird sich zeigen, daß diese zu den rationalen Zahlen in genau derselben Beziehung stehen, wie die algebraischen Funktionen zu den rationalen Funktionen.

Um aber dieses Resultat ableiten zu können, muß ich zuerst zeigen, daß sich der Bereich der \(p\)-adischen Zahlen so erweitern läßt, daß jede algebraische Zahl für den Bereich einer beliebigen Primzahl \(p\) einer einzigen \(p\)-adischen Zahl dieses erweiterten Bereiches gleich ist. Dieses Resultat soll in den nächsten Kapiteln hergeleitet werden.

\selectlanguage{german}\frenchspacing
\UnitStart{B5}{CHAPTER 5}{Algebraische Zahlen, ihre Größe}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~95--117}
\PaperTitle{\NFolio{HN08}{95}Fünftes Kapitel.\NL Untersuchung der algebraischen Zahlen in bezug auf ihre Größe.}
\Head{\SecKey{B5-s1}\HeadMark{B5-h718}{§ 1. Einleitung}§ 1. Einleitung.}
Die am Schlusse des vorigen Kapitels betrachteten Beispiele haben schon gezeigt, daß das große Gebiet der \(p\)-adischen Zahlen noch lange nicht dem Anspruche genügt, welchen die Zahlenlehre stellen muß, daß nämlich alle arithmetischen Operationen innerhalb desselben unbeschränkt ausgeführt werden können. Schon die einfache Operation der Wurzelausziehung führte ja im allgemeinen aus dem Bereiche der \(p\)-adischen Operationen heraus, denn wir sahen, daß die \(\mu^{\text{te}}\) Wurzel aus einer Zahl \(B\) nur unter sehr beschränkenden Voraussetzungen im Gebiete der \(p\)-adischen Zahlen existiert. Aber nicht bloß die reinen Gleichungen:
\[x^{\mu}-B=0\]
besitzen im Bereiche der \(p\)-adischen Zahlen im allgemeinen keine Wurzeln, sondern dasselbe gilt in viel höherem Maße von den algebraischen Gleichungen:
\[B_0x^{\mu}+B_1x^{\mu-1}+\cdots+B_{\mu}=0\]
mit beliebigen ganzzahligen Koeffizienten. Bis jetzt ist nur bewiesen worden, daß ihre linken Seiten für den Bereich von \(p\) auf eine einzige Weise in irreduktible Faktoren mit \(p\)-adischen Koeffizienten zerlegt werden können, aber im allgemeinen sind diese nicht linear, d. h. eine solche Gleichung besitzt im allgemeinen keine \(p\)-adischen Wurzeln.

Man kann aber das Gebiet der \(p\)-adischen Zahlen in höchst einfacher Weise so erweitern, daß alle für diese geltenden Gesetze in dem größeren Zahlbereiche vollständig unverändert fortbestehen, und daß in diesem jede Funktion \(\mu^{\text{ten}}\) Grades auf eine und nur eine Weise in das Produkt von \(\mu\) Linearfaktoren zerfällt; aus der dann geltenden Gleichung:
\[F(x)=B_0(x-x_1)(x-x_2)\cdots(x-x_{\mu})=0 \quad (p)\] \NFolio{HN08}{96}folgt sofort, daß in diesem größeren Gebiete jede Gleichung genau so viele Wurzeln besitzt, als ihr Grad angibt, und daß diese \(\mu\) allgemeineren \(p\)-adischen Zahlen \(x_i\) genau dieselben algebraischen Eigenschaften haben, wie die ihrer Größe nach durch reelle oder komplexe Dezimalbrüche dargestellten Gleichungswurzeln.

Im nächsten Kapitel soll diese Erweiterung des Bereiches der \(p\)-adischen Zahlen ausführlich dargelegt werden. In dem vorliegenden Kapitel will ich zunächst die algebraischen Zahlen, d. h. die Wurzeln algebraischer Gleichungen \Sp{in bezug auf ihre Größe} untersuchen, ohne sie zu einer bestimmten Primzahl \(p\) in Beziehung zu setzen.

\Head{\SecKey{B5-s2}\HeadMark{B5-h722}{§ 2. Die algebraischen Zahlen}§ 2. Die algebraischen Zahlen.}
Eine Zahl \(\alpha\), welche ihrer Größe nach einer algebraischen Gleichung:
\[F(x)=x^m+B_1x^{m-1}+\cdots+B_m=0 \tag{1}\]
mit ganzzahligen oder rational gebrochenen Zahlkoeffizienten genügt, heißt eine \Sp{algebraische Zahl}. Da sich die Wurzeln einer solchen Gleichung nicht ändern, wenn man ihre linke Seite durch eine von Null verschiedene Konstante dividiert, so kann der Koeffizient der höchsten Potenz von \(x\), wie es hier geschehen ist, gleich Eins angenommen werden. \Sp{Gauß} hat zuerst den strengen Beweis erbracht, daß eine jede solche Gleichung im Gebiete der gewöhnlichen komplexen Zahlen genau \(m\) Wurzeln besitzt. Bei unseren späteren Untersuchungen wird es sich meistens um ganz einfache Gleichungen, meistens nur um reine Gleichungen
\[x^m-B_0=0\]
handeln, deren Wurzeln explizite mittels Wurzelausziehungen dargestellt werden können. Wir wollen aber die folgenden Untersuchungen für die Wurzeln beliebiger Gleichungen durchführen und für sie also den \Sp{Gauß}schen Existenzbeweis als geführt voraussetzen.

Eine algebraische Zahl genügt nicht bloß einer, sondern unendlich vielen Gleichungen. Denn ist \(F(\alpha)=0\) und \(G(x)\) eine beliebige andere Funktion von \(x\), so ist ja \(x=\alpha\) auch eine Wurzel der Gleichung \(H(x)=F(x)G(x)=0\), weil ja \(H(\alpha)=F(\alpha)G(\alpha)=0\) ist.

Unter allen Gleichungen, denen eine algebraische Zahl genügt, muß eine existieren, deren Grad möglichst klein ist. Ist
\[f(x)=x^{\lambda}+a_1x^{\lambda-1}+\cdots+a_{\lambda}=0 \tag{2}\]
eine solche Gleichung niedrigsten Grades, so ist sie eindeutig bestimmt, denn gäbe es noch eine andere Gleichung desselben Grades:
\[\overline{f}(x)=x^{\lambda}+\overline{a}_1x^{\lambda-1}+\cdots+\overline{a}_{\lambda}=0,\] \NFolio{HN08}{97}welche ebenfalls durch \(\alpha\) befriedigt wird, so würde ihre Differenz
\[f(x)-\overline{f}(x)=(a_1-\overline{a}_1)x^{\lambda-1}+\cdots+(a_{\lambda}-\overline{a}_{\lambda})=0\]
eine Gleichung von niedrigerem als dem \(\lambda^{\text{ten}}\) Grade sein, welche ebenfalls durch \(x=\alpha\) erfüllt würde, was gegen unsere Voraussetzung verstößt.

Diese Funktion niedrigsten Grades \(f(x)\) ist im Bereiche \(K(1)\) der rationalen Zahlen irreduktibel, d. h. sie ist nicht gleich dem Produkte \(g(x)h(x)\) zweier Funktionen niedrigeren Grades. Wäre nämlich
\[f(x)=g(x)h(x), \quad \text{ also } \quad f(\alpha)=g(\alpha)h(\alpha)=0,\]
so würde ja \(\alpha\) einer der beiden Gleichungen niedrigeren Grades \(g(x)=0\), oder \(h(x)=0\) genügen. Ist \(\lambda\) der Grad der Gleichung niedrigster Ordnung für \(\alpha\), so nenne ich \(x\Sic{105}\) \Sp{eine algebraische Zahl \(\lambda^{\text{ten}}\) Grades}.

Es sei \(\alpha\) eine algebraische Zahl \(\lambda^{\text{ten}}\) Grades und \(f(x)=0\) die irreduktible Gleichung \(\lambda^{\text{ten}}\) Grades, der \(\alpha\) genügt; ist dann \(F(x)=0\) irgend eine andere Gleichung für \(\alpha\), so haben die beiden Funktionen \(f(x)\) und \(F(x)\) sicher den Linearfaktor \((x-\alpha)\) gemeinsam; sie besitzen daher einen größten gemeinsamen Teiler, den man durch das Euklidische Teilerverfahren finden kann. Da aber \(f(x)\) irreduktibel ist, so muß dieser Teiler gleich \(f(x)\) selber sein. Es besteht somit der Satz:

Ist \(\alpha\) eine algebraische Zahl, welche Wurzel der irreduktiblen Gleichung \(f(x)=0\) ist, so genügt \(\alpha\) dann und nur dann einer anderen Gleichung \(F(x)=0\), wenn ihre linke Seite durch \(f(x)\) teilbar ist.

Eine jede reduktible oder irreduktible Gleichung \(m^{\text{ten}}\) Grades besitzt stets \(m\) gleiche oder verschiedene Wurzeln \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\), und für ein variables \(x\) besteht dann die Zerlegung:
\[F(x)=x^m+B_1x^{m-1}+\cdots+B_m=(x-\alpha_1)\cdots(x-\alpha_m). \tag{3}\]
Ist \(x=\alpha_1\) eine algebraische Zahl \(\lambda^{\text{ten}}\) Grades und ist
\[f(x)=x^{\lambda}+a_1x^{\lambda-1}+\cdots+a_{\lambda}=(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_{\lambda})\]
die Zerlegung der zugehörigen irreduktiblen Gleichung in ihre Linearfaktoren, so sollen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_{\lambda}\) die \(\lambda\) zu \(\alpha_1\) \Sp{konjugierten algebraischen Zahlen} heißen.

Sind \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_{\lambda}\) die \(\lambda\) konjugierten Wurzeln einer innerhalb \(K(1)\) irreduktiblen Gleichung \(f(x)=0\) und genügt eine unter ihnen, etwa \(\alpha_1\), einer anderen Gleichung \(F(x)=0\), so muß nach dem soeben bewiesenen Satze \(F(x)=f(x)g(x)\) sein; ersetzt man in dieser Gleichung \(x\) der Reihe nach durch \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_{\lambda}\), so ergibt sich allgemein
\[F(\alpha_i)=0 \quad (i=1, 2, \cdots\lambda).\]

\NFolio{HN08}{98}Eine Gleichung des Bereiches \(K(1)\) für eine algebraische Zahl bleibt also richtig, wenn man diese durch ihre \(\lambda\) konjugierten Zahlen ersetzt.

\noindent Aus den Elementen der Algebra ergiebt sich endlich der Satz:

Jede symmetrische Funktion der Wurzeln \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\) einer Gleichung \(F(x)=0\) ist eine rationale Funktion ihrer Gleichungskoeffizienten \(B_1\), \(B_2\), \(\ldots\) \(B_m\), also eine rationale Zahl.

\Head{\SecKey{B5-s3}\HeadMark{B5-h734}{§ 3. Die ganzen algebraischen Zahlen}§ 3. Die ganzen algebraischen Zahlen.}
Eine algebraische Zahl \(\alpha\) heißt eine \Sp{ganze algebraische Zahl}, wenn sie \Sp{irgend einer} Gleichung
\[\EqKey{or-eq-735-1}\alpha^m+B_1\alpha^{m-1}+\cdots+B_m=0 \tag{1}\]
genügt, deren Koeffizienten \(B_1\), \(B_2\), \(\cdots\) \(B_m\) \Sp{ganze} rationale Zahlen sind.

Diese Definition ist deshalb besonders bequem, weil nach ihr nur eine unter den unendlich vielen Gleichungen für \(\alpha\) ganzzahlige Koeffizienten zu haben braucht.

Die ganzen algebraischen Zahlen sind eine Verallgemeinerung der ganzen rationalen Zahlen, denn eine ganze rationale Zahl \(a\) genügt ja der linearen Gleichung \(x-a=0\) mit ganzzahligen Koeffizienten. Man kann aber auch den präziseren Satz aussprechen:

Eine ganze algebraische Zahl, die zugleich rational ist, muß eine \Sp{ganze} rationale Zahl sein.

Es sei nämlich \(\alpha\) eine ganze algebraische Zahl, und es möge \Go{or-eq-735-1}{(1)} eine ganzzahlige Gleichung sein, welcher \(\alpha\) genügt. Weiß man nun ferner, daß \(\alpha=\frac{M}{N}\) ein rationaler Bruch ist, dessen Zähler und Nenner teilerfremd sind, so ergibt die Substitution dieses Wertes in \Go{or-eq-735-1}{(1)} eine Gleichung:
\[\EqKey{or-eq-739-2}M^m+B_1M^{m-1}N+\cdots+B_mN^m=0. \tag{2}\]

Enthielte nun \(N\) auch nur einen Primteiler \(p\), so folgt aus dieser Gleichung, daß derselbe auch in \(M^m\), also auch in \(M\) enthalten wäre gegen unsere Voraussetzung; also muß \(N=\pm 1\), also \(\alpha=\pm M\) eine ganze Zahl sein.

Die ganzen algebraischen Zahlen bilden nun ebenso wie die ganzen rationalen Zahlen einen Bereich, dessen Individuen sich durch die drei elementaren Operationen der Addition, Subtraktion und Multiplikation wieder erzeugen. Es besteht nämlich der Satz:

Sind \(\alpha\) und \(\beta\) zwei ganze algebraische Zahlen, so sind auch die drei Zahlen \(\alpha+\beta\), \(\alpha-\beta\) und \(\alpha\beta\) ebenfalls algebraisch ganz. \NFolio{HN08}{99}Es seien nämlich:
\[\EqKey{or-eq-742-3}\begin{aligned} F(\alpha)&=\alpha^m+A_1\alpha^{m-1}+\cdots+A_m=0, \\ G(\beta)&=\beta^n+B_1\beta^{n-1}+\cdots+B_n=0 \end{aligned} \tag{3}\]
die ganzzahligen Gleichungen, denen \(\alpha\) und \(\beta\) genügen, und es bedeute
\[\gamma=(\alpha+\beta, \quad \alpha-\beta, \quad \alpha\beta)\]
eine der drei zu untersuchenden Zahlen. Um nun zu beweisen, daß \(\gamma\) ebenfalls einer ganzzahligen Gleichung genügt, setzen wir \(mn=r\) und bezeichnen die \(r\) Produkte:
\[\alpha^i\beta^k \quad \left(\begin{aligned} i&=0, 1, \cdots m-1 \\ k&=0, 1, \cdots n-1 \end{aligned}\right) \tag{4}\]
in irgend einer Reihenfolge mit \(\gamma_1\), \(\gamma_2\), \(\ldots\) \(\gamma_r\). Bildet man dann die \(r\) Produkte:
\[\gamma\gamma_1, \gamma\gamma_2, \ldots \gamma\gamma_r, \tag{5}\]
so sind diese entweder direkt oder mit Hilfe der Gleichungen \Go{or-eq-742-3}{(3)} homogen und linear durch \(\gamma_1\), \(\gamma_2\), \(\ldots\) \(\gamma_r\) mit ganzzahligen Koeffizienten darstellbar, d. h. es bestehen \(r\) Gleichungen von der Form:
\[\begin{aligned} \gamma\gamma_1&=g_{11}\gamma_1+g_{12}\gamma_2+\cdots+g_{1r}\gamma_r, \\ \gamma\gamma_2&=g_{21}\gamma_1+g_{22}\gamma_2+\cdots+g_{2r}\gamma_r, \\ \vdots& \\ \gamma\gamma_r&=g_{r1}\gamma_1+g_{r2}\gamma_2+\cdots+g_{rr}\gamma_r, \end{aligned} \tag{6}\]
wo die \(g_{ik}\) \Sp{ganze} rationale Zahlen sind. Wenn man also aus diesen \(r\) Gleichungen \(\gamma_1\), \(\gamma_2\), \(\ldots\) \(\gamma_r\) eliminiert, so ergibt sich für \(\gamma\) die Gleichung:
\[\begin{vmatrix} g_{11}-\gamma, & g_{12} & \cdots & g_{1r} \\ g_{21}, & g_{22}-\gamma & \cdots & g_{2r} \\ \vdots & \vdots & & \vdots \\ g_{r1}, & g_{r2} & \cdots & g_{rr}-\gamma \end{vmatrix}=0, \tag{7}\]
oder entwickelt eine Gleichung:
\[\gamma^r+G_1\gamma^{r-1}+\cdots+G_r=0, \tag{7a}\]
deren Koeffizienten \(G_1\), \(G_2\), \(\ldots\) \(G_r\) offenbar \Sp{ganze} rationale Zahlen sind. Damit ist bewiesen, daß \(\gamma\) in der Tat eine \Sp{ganze} algebraische Zahl ist. Aus diesem Satze ergibt sich sofort die Folgerung:

Jede ganze rationale Funktion \(F(\alpha, \beta, \ldots k)\) von beliebig vielen \Sp{ganzen} algebraischen Zahlen mit ganzzahligen Koeffizienten ist wieder eine ganze algebraische Zahl.

Es sei nun \(\alpha_1\Sic{106}\) eine \Sp{ganze} algebraische Zahl \(\lambda^{\text{ten}}\) Grades, und
\[f(x)=x^{\lambda}+a_1x^{\lambda-1}+\cdots+a_{\lambda}=0 \tag{8}\]
sei die irreduktible Gleichung niedrigsten Grades, der \(\alpha\) genügt, so könnten diese Koeffizienten gebrochene rationale Zahlen sein, denn zunächst \NFolio{HN08}{100}ist ja nur vorausgesetzt, daß \Sp{eine} der unendlich vielen Gleichungen für \(\alpha\) ganzzahlige Koeffizienten hat. Aber man beweist jetzt leicht den Satz:

Eine Zahl \(\alpha\) ist dann und nur dann algebraisch ganz, wenn die irreduktible Gleichung \Sp{niedrigsten} Grades für \(\alpha\) ganzzahlige Koeffizienten hat.

Hat nämlich die Gleichung \(f(x)=0\) ganzzahlige Koeffizienten, so ist \(\alpha\) nach unserer Definition algebraisch ganz. Ist umgekehrt \(\alpha\) algebraisch ganz, so gibt es \Sp{eine ganzzahlige} Gleichung:
\[F(x)=x^m+A_1x^{m-1}+\cdots+A_m=0, \tag{8a}\]
der \(\alpha\) genügt. Dann besitzt also die irreduktible Funktion \(f(x)\) mit dieser Funktion \(F(x)\) eine gemeinsame Wurzel. Also ist \(F(x)\) durch \(f(x)\) teilbar, d. h. alle Wurzeln \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_{\lambda}\) von \(f(x)=0\) sind ganze algebraische Zahlen, da sie auch Wurzeln der Gleichung \(F(x)=0\) sind.

Beachtet man nun, daß die Koeffizienten \(a_1\), \(a_2\) \(\ldots\) \(a_{\lambda}\) von \(f(x)\) die elementaren symmetrischen Funktionen, also ganze ganzzahlige Funktionen der ganzen algebraischen Zahlen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_{\lambda}\) sind, so lehrt unser allgemeiner Satz S. 99 unten, daß auch diese Koeffizienten algebraisch ganz sind; und da sie außerdem rational sind, so müssen sie nach \Go{or-eq-739-2}{(2)} \Sp{ganze} rationale Zahlen sein, w. z. b. w.

Ebenso wie bei den rationalen Zahlen gilt auch hier der Satz:

Jede gebrochene algebraische Zahl läßt sich als Quotient von zwei ganzen algebraischen Zahlen darstellen.

\noindent In der Tat, sei \(\beta\) eine gebrochene algebraische Zahl und
\[\EqKey{or-eq-750-9}\beta^m+B_1\beta^{m-1}+\cdots+B_m=0 \tag{9}\]
eine Gleichung, der \(\beta\) genügt. Dann sind die Koeffizienten \(B_i\) nicht sämtlich ganze Zahlen, und es sei allgemein: \(B_i=\frac{b_i}{b_0}\), wo \(b_0\) der Generalnenner der \(m\) Zahlen \(B_i\) ist. Multipliziert man dann die ganze Gleichung \Go{or-eq-750-9}{(9)} mit \(b_0^m\) und schreibt sie in der Form:
\[\EqKey{or-eq-750-9a}\begin{aligned} &(b_0\beta)^m+B_1b_0(b_0\beta)^{m-1}+B_2b_0^2(b_0\beta)^{m-2}+\cdots+B_mb_0^m \\ =&(b_0\beta)^m+b_1(b_0\beta)^{m-1}+b_2b_0(b_0\beta)^{m-2}+\cdots+b_mb_0^{m-1}=0, \end{aligned} \tag{9a}\]
so erkennt man, daß die Zahl \(\gamma=b_0\beta\) algebraisch ganz ist, da sie der ganzzahligen Gleichung \(m^{\text{ten}}\) Grades \Go{or-eq-750-9a}{(9a)} genügt. Also ist in der Tat:
\[\beta=\frac{\gamma}{b_0}, \tag{9b}\]
und hier sind Zähler und Nenner ganze algebraische Zahlen; das letztere, weil ja \(b_0\) eine rationale ganze Zahl ist.

\NFolio{HN08}{101}Endlich werde auch noch der folgende wichtige Satz hervorgehoben, welcher im folgenden häufig angewendet werden wird:

Die Wurzeln einer Gleichung
\[h(\alpha)=\alpha^r+\gamma_1\alpha^{r-1}+\cdots+\gamma_r=0 \tag{10}\]
von beliebigem Grade, deren Koeffizienten ganze algebraische Zahlen sind, sind selbst ganze algebraische Zahlen.

Zum Beweise denke ich mir alle diejenigen Funktionen
\[h(\alpha), h_1(\alpha), h_2(\alpha)\ldots h_{\mu-1}(\alpha)\]
gebildet, welche aus \(h(\alpha)\) dadurch hervorgehen, daß die \(r\) ganzen algebraischen Zahlen \(\gamma_1\), \(\gamma_2\), \(\ldots\) \(\gamma_r\) unabhängig voneinander durch ihre Konjugierten \(\gamma_1\), \(\gamma_1'\), \(\ldots\); \(\gamma_2\), \(\gamma_2'\), \(\ldots\); \(\ldots\) ersetzt werden, welche ebenfalls \Sp{ganze} algebraische Zahlen sind. Dann genügt \(\alpha\) auch der Gleichung:
\[H(\alpha)=h(\alpha)h_1(\alpha)\ldots h_{\mu-1}(\alpha)=0, \tag{10a}\]
da ihr erster Faktor \(h(\alpha)=0\) ist. Die Koeffizienten von \(H(\alpha)\) sind nun reelle\Sic{107} \Sp{ganze} Zahlen, da das rechts stehende Produkt eine ganze ganzzahlige Funktion aller konjugierten Zahlen \(\gamma_i\), \(\gamma_i'\), \(\ldots\) ist, welche in ihnen offenbar symmetrisch ist. Also genügt \(\alpha\) auch der Gleichung \(H(\alpha)=0\) mit \Sp{reellen\Sic{108}} ganzzahligen Koeffizienten, ist also wirklich algebraisch ganz.

Eine algebraische Zahl \(\alpha\) heißt durch eine andere \(\beta\) \Sp{teilbar}, wenn der Quotient \(\frac{\alpha}{\beta}\) eine ganze algebraische Zahl ist. Diese Definition der Teilbarkeit stimmt genau mit der entsprechenden für rationale Zahlen überein.

Ist sowohl \(\alpha\) durch \(\beta\) als auch umgekehrt \(\beta\) durch \(\alpha\) teilbar, so heißen diese beiden Zahlen \Sp{äquivalent}. Sind \(\alpha\) und \(\beta\) speziell \Sp{rationale} Zahlen, so sind sie nach dieser Definition offenbar dann und nur dann äquivalent, wenn sie, abgesehen vom Vorzeichen, gleich sind, wenn also \(\alpha=\varepsilon\beta\) ist, wo \(\varepsilon=\pm 1\) ist.

Setzt man auch in unserem Falle \(\frac{\alpha}{\beta}=\varepsilon\), so ist \(\alpha\) nur dann äquivalent \(\beta\), wenn sowohl \(\varepsilon=\frac{\alpha}{\beta}\), als \(\frac{1}{\varepsilon}=\frac{\beta}{\alpha}\) algebraisch ganz ist.

Eine ganze algebraische Zahl \(\varepsilon\), deren reziproker Wert \(\frac{1}{\varepsilon}\) wieder ganz ist, heißt \Sp{eine Einheit}. Die algebraischen Einheiten sind die Verallgemeinerung der beiden rationalen Einheiten \(+1\) und \(-1\).

Daraus folgt jetzt sofort der Satz:

Zwei Zahlen \(\alpha\) und \(\beta\) sind in bezug auf ihre Teilbarkeit dann und nur dann äquivalent, wenn sie sich nur durch \NFolio{HN08}{102}eine Einheit unterscheiden, wenn also \(\beta=\alpha\varepsilon\) ist, und \(\varepsilon\) eine Einheit bedeutet.

Ist
\[f(\varepsilon)=\varepsilon^{\lambda}+g_1\varepsilon^{\lambda-1}+\cdots+g_{\lambda}=0\]
die irreduktible ganzzahlige Gleichung, welcher die Einheit \(\varepsilon\) genügt, so erkennt man sofort durch Division mit \(g_{\lambda}\varepsilon^{\lambda}\), daß \(\frac{1}{\varepsilon}\) Wurzel der irreduktiblen Gleichung
\[\left(\frac{1}{\varepsilon}\right)^{\lambda}+\frac{g_{\lambda-1}}{g_{\lambda}}\left(\frac{1}{\varepsilon}\right)^{\lambda-1}+\cdots+\frac{1}{g_{\lambda}}=0\]
ist, und diese ist dann und nur dann ebenfalls ganzzahlig, wenn \(g_{\lambda}=\pm 1\) ist. Es ergibt sich also der Satz:

Eine Zahl \(\varepsilon\) ist dann und nur dann eine algebraische Einheit, wenn in der zugehörigen ganzzahligen Gleichung niedrigsten Grades das konstante Glied gleich \(\pm 1\) ist.

\Head{\SecKey{B5-s4}\HeadMark{B5-h762}{§ 4. Die algebraischen Zahlkörper}§ 4. Die algebraischen Zahlkörper.}
Es sei nun \(\alpha\) irgend eine algebraische Zahl, \(\lambda\) sei ihr Grad, und es möge:
\[\EqKey{or-eq-763-1}f(x)=x^{\lambda}+a_1x^{\lambda-1}+\cdots+a_{\lambda}=0 \tag{1}\]
die irreduktible Gleichung des \(\lambda^{\text{ten}}\) Grades sein, der \(\alpha\) nebst ihren Konjugierten genügt. Im folgenden werden die \(\lambda\) konjugierten Wurzeln der Gleichung \Go{or-eq-763-1}{(1)} durch \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_{\lambda}\) bezeichnet, und \(\alpha\) sei eine beliebige unter diesen Zahlen.

Ich betrachte nun alle diejenigen Zahlen, welche aus \(\alpha\) durch die vier elementaren Rechenoperationen, die Addition, Subtraktion, Multiplikation und Division hervorgehen, d. h. die Gesamtheit aller rationalen Funktionen von \(\alpha\)
\[\EqKey{or-eq-764-2}\beta=\varphi(\alpha)=\frac{g(\alpha)}{h(\alpha)} \tag{2}\]
mit rationalen Zahlkoeffizienten; die Gesamtheit aller dieser rationalen Funktionen von \(\alpha\) nenne ich \Sp{den durch \(\alpha\) konstituierten Zahlkörper} und bezeichne ihn durch \(K(\alpha)\). Durch die \(\lambda\) konjugierten algebraischen Zahlen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_{\lambda}\) werden so die \(\lambda\) konjugierten Körper \(K(\alpha_1)\), \(K(\alpha_2)\), \(\ldots\) \(K(\alpha_{\lambda})\) konstituiert; ich bezeichne einen beliebigen unter ihnen durch \(K(\alpha)\).

Von den Zahlen \(\beta\) in \Go{or-eq-764-2}{(2)} sind nur diejenigen auszuschließen, welche unendlich groß sind; dies würde nur dann der Fall sein, wenn der Nenner \(h(\alpha)=0\) wäre. Nach dem a. S. 97 Mitte bewiesenen Satze ist dies nur dann der Fall, wenn die zugehörige Funktion \(h(x)\) durch die irreduktible Funktion \(f(x)\) teilbar ist, deren Wurzel \(\alpha\) ist.

\NFolio{HN08}{103}Ersetzt man in \Go{or-eq-764-2}{(2)} \(\alpha\) der Reihe nach durch \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_{\lambda}\), so erhält man die \(\lambda\) algebraischen Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\), wo allgemein
\[\beta_i=\varphi(\alpha_i) \quad (i=1, 2, \cdots\lambda) \tag{3}\]
ist. Auch diese sollen die \(\lambda\) \Sp{zu \(\beta\) konjugierten Zahlen} heißen; sie gehören den \(\lambda\) konjugierten Körpern \(K(\alpha_1)\), \(\ldots\) \(K(\alpha_{\lambda})\) an.

Jede symmetrische Funktion
\[S(\beta_1, \beta_2, \ldots \beta_{\lambda})=S(\varphi(\alpha_1), \varphi(\alpha_2), \ldots \varphi(\alpha_{\lambda}))\]
der \(\lambda\) konjugierten Zahl\Sic{109} \(\beta_i\) ist eine rationale Zahl, weil sie auch eine symmetrische Funktion von \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_{\lambda}\) ist.

\noindent Hieraus folgt unmittelbar der wichtige Satz:

Jede Zahl \(\beta_1=\varphi(\alpha_1)\) des Körpers \(K(\alpha_1)\) genügt nebst ihren Konjugierten einer Gleichung des \(\lambda^{\text{ten}}\) Grades
\[\EqKey{or-eq-769-4}g(y)=(y-\beta_1)\cdots(y-\beta_{\lambda})=y^{\lambda}+b_1y^{\lambda-1}+\cdots+b_{\lambda}=0, \tag{4}\]
mit rationalen Zahlkoeffizienten, welche entweder selbst irreduktibel, oder die Potenz einer irreduktiblen Funktion ist.

Der erste Teil unserer Behauptung folgt daraus, daß die Koeffizienten \(b_i\) symmetrische Funktionen der konjugierten Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\) sind; der zweite Teil ist eine unmittelbare Folge des weiteren Satzes:

Genügt die algebraische Zahl \(\beta_1\) irgend einer Gleichung:
\[\overline{g}(y)=0,\]
so genügen derselben Gleichung alle \(\lambda\) konjugierten Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\).

In der Tat bleibt ja die Gleichung:
\[\overline{g}(\beta_1)=\overline{g}(\varphi(\alpha_1))=0\]
nach dem a. S. 98 oben bewiesenen Satze richtig, wenn man \(\alpha_1\) durch \(\alpha_2\), \(\ldots\) \(\alpha_{\lambda}\) ersetzt, d. h. es ist allgemein \(\overline{g}(\beta_i)=0\), w. z. b. w.

Ist nun die Gleichung \(\lambda^{\text{ten}}\) Grades \(g(y)=0\) für \(\beta\) in \Go{or-eq-769-4}{(4)} reduktibel, und sind etwa \(\overline{g}(y)\) und \(\overline{\overline{g}}(y)\) zwei von den irreduktiblen Faktoren von \(g(y)\), so werden die beiden Gleichungen:
\[\overline{g}(y)=0 \text{ und } \overline{\overline{g}}(y)=0\]
nach dem soeben bewiesenen Satze durch alle konjugierten Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\) befriedigt, da ja jede von ihnen mindestens eine unter diesen Zahlen als Wurzel haben muß. Da somit die beiden irreduktiblen Funktionen \(\overline{g}(y)\) und \(\overline{\overline{g}}(y)\) einen gemeinsamen Teiler haben, so müssen sie identisch sein. Für eine jede Funktion \(g(y)\) besteht also stets eine Zerlegung
\[g(y)=(\overline{g}(y))^{\nu}=(y-\beta_1)(y-\beta_2)\cdots(y-\beta_{\lambda}),\]
wo \(\overline{g}(y)\) eine irreduktible Funktion mit rationalen Koeffizienten ist.

\NFolio{HN08}{104}Es sei nun die zu der algebraischen Zahl \(\beta\) gehörige \Sp{irreduktible} Funktion vom Grade \(\overline{\lambda}\) und es seien die \(\lambda\) konjugierten Zahlen \(\beta\) so bezeichnet, daß \(\beta_1\), \(\beta_2\), \(\cdots\) \(\beta_{\overline{\lambda}}\) die sämtlichen Wurzeln von \(\overline{g}(y)=0\) sind, daß also:
\[\overline{g}(y)=(y-\beta_1)(y-\beta_2)\cdots(y-\beta_{\overline{\lambda}})\]
ist. Dann sind alle \Sp{diese} Wurzeln voneinander verschieden. Denn wären auch nur zwei unter ihnen gleich, besäße also \(\overline{g}(y)\) auch nur einen quadratischen Faktor, so hätte ja \(\overline{g}(y)\) mit seiner Ableitung \(\overline{g}'(y)\) einen gemeinsamen Teiler, wäre also nicht irreduktibel. Andererseits ergibt sich aber aus der Gleichung:
\[g(y)=(\overline{g}(y))^{\nu}=((y-\beta_1)(y-\beta_2)\cdots(y-\beta_{\overline{\lambda}}))^{\nu},\]
daß dann unter den \(\lambda=\nu\overline{\lambda}\) konjugierten Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\) je \(\nu\) einander gleich sind. Ferner folgt ohne weiteres der wichtige Satz:

Die Gleichung \(\lambda^{\text{ten}}\) Grades für eine Zahl \(\beta\) des Körpers \(K(\alpha)\) ist dann und nur dann irreduktibel, wenn die \(\lambda\) konjugierten Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\) sämtlich voneinander verschieden sind.

Es sei \(\beta_1=\varphi(\alpha_1)\) irgend eine Zahl von \(K(\alpha_1)\), und \(\beta_2\), \(\beta_3\), \(\ldots\) \(\beta_{\lambda}\) ihre \(\lambda-1\) konjugierten Zahlen, dann wird die rationale Zahl:
\[\EqKey{or-eq-776-5}n(\beta)=\beta_1\beta_2\cdots\beta_{\lambda} \tag{5}\]
\Sp{die Norm der Zahl \(\beta\)} genannt. Später werden wir dies über \Sp{alle} konjugierten Zahlen \(\beta_i\) erstreckte Produkt auch mitunter die \Sp{volle Norm von \(\beta\)} nennen zum Unterschiede von den \Sp{Partialnormen}, bei welchen das Produkt nur über gewisse unter diesen konjugierten Zahlen erstreckt wird. Ist
\[g(y)=y^{\lambda}+b_1y^{\lambda-1}+\cdots+b_{\lambda}=0\]
die Gleichung für \(\beta\), so ist offenbar
\[n(\beta)=(-1)^{\lambda}b_{\lambda}.\]

Sind \(\beta\) und \(\gamma\) zwei Zahlen von \(K(\alpha)\), so folgt aus der Definitionsgleichung \Go{or-eq-776-5}{(5)} für \(n(\beta)\) sofort die Richtigkeit der beiden Gleichungen:
\[\begin{gathered} n(\beta\cdot\gamma)=\beta_1\cdots\beta_{\lambda}\cdot\gamma_1\cdots\gamma_{\lambda}=n(\beta)\cdot n(\gamma), \\ n\left(\frac{\beta}{\gamma}\right)=\frac{n(\beta)}{n(\gamma)}. \end{gathered}\]

Die Norm eines Produktes ist gleich dem Produkte der Normen der Faktoren. Die Norm eines Quotienten ist gleich dem Quotienten der Normen von Zähler und Nenner. \NFolio{HN08}{105}Ist \(\beta=m\) eine rationale Zahl, so sind alle \(\lambda\) konjugierten Zahlen gleich \(m\), d. h. es ist
\[N\Sic{110}(m)=m^{\lambda}. \tag{5a}\]

Ist wieder \(\beta_1\) eine beliebige Zahl von \(K(\alpha_1)\) und sind \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\) ihre \(\lambda-1\) Konjugierten, so nenne ich das Produkt
\[\EqKey{or-eq-779-6}\delta(\beta_1)=(\beta_1-\beta_2)\cdots(\beta_1-\beta_{\lambda}) \tag{6}\]
nach Hilbert \Sp{die Differente von \(\beta_1\)}. Auch diese Zahl gehört dem Körper \(K(\alpha_1)\) an, weil sie in den konjugierten Zahlen \(\beta_2\), \(\cdots\) \(\beta_{\lambda}\) symmetrisch ist. Diese letzte Tatsache folgt auch aus der Gleichung für \(\delta(\beta_1)\)
\[\delta(\beta_1)=g'(\beta_1), \tag{6a}\]
welche sich ja nach Differentiation der Gleichung \Go{or-eq-769-4}{(4)} unmittelbar ergibt, wenn man \(y=\beta_1\) setzt.

Endlich betrachte ich das Produkt
\[\EqKey{or-eq-780-7}d(\beta)=\prod_{i<k}(\beta_i-\beta_k)^2=(\beta_1-\beta_2)^2(\beta_1-\beta_3)^2(\beta_2-\beta_3)^2\cdots(\beta_{n-1}-\beta_n)^2\Sic{111} \tag{7}\]
der quadrierten Wurzeldifferenzen. Diese Zahl heißt \Sp{die Diskriminante der Zahl \(\beta\)}. Sie ist eine rationale Zahl, da sie eine symmetrische Funktion von \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\) ist. Bekanntlich läßt sie sich als Determinantenquadrat, nämlich in der Form:
\[\EqKey{or-eq-780-7a}d(\beta)=\begin{vmatrix} 1 & \beta_1 & \beta_1^2 & \ldots & \beta_1^{\lambda-1} \\ 1 & \beta_2 & \beta_2^2 & \ldots & \beta_2^{\lambda-1} \\ \vdots & & & & \\ 1 & \beta_{\lambda} & \beta_{\lambda}^2 & \ldots & \beta_{\lambda}^{\lambda-1} \end{vmatrix}^2 \tag{7a}\]
darstellen. Bildet man endlich die \(\lambda\) konjugierten Differenten \(\delta(\beta_1)\), \(\delta(\beta_2)\), \(\ldots\) \(\delta(\beta_{\lambda})\), so folgt aus \Go{or-eq-779-6}{(6)} leicht, daß \(d(\beta)\) bis auf das Vorzeichen mit dem Produkte derselben übereinstimmt, es ist nämlich offenbar:
\[d(\beta)=(-1)^{\frac{\lambda(\lambda-1)}{2}}n(\delta(\beta)). \tag{7b}\]

Ebenso ist nach \Go{or-eq-780-7}{(7)} und nach Formel \Go{or-eq-784-8a}{(8a)} a. S. 61:
\[\EqKey{or-eq-781-7c}d(\beta)=(-1)^{\frac{\lambda(\lambda-1)}{2}}D(g(y))=(-1)^{\frac{\lambda(\lambda-1)}{2}}R(g(y), g'(y)), \tag{7c}\]
d. h. die Diskriminante von \(\beta\) unterscheidet sich von der Diskriminante der Gleichung für \(\beta\) höchstens durch das Vorzeichen. Die Diskriminante \(d(\beta)\) ist dann und nur dann Null, wenn unter den konjugierten Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\) mindestens zwei einander gleich sind.

Die Diskriminante \(d(\beta)\) ist also dann und nur dann von Null verschieden, wenn die Gleichung \(\lambda^{\text{ten}}\) Grades für \(\beta\) irreduktibel ist.

\NFolio{HN08}{106}Jede Zahl \(\gamma\) des Körpers \(K(\alpha)\) kann auf eine einzige Weise in der Form
\[\EqKey{or-eq-783-8}\gamma=u_0+u_1\alpha+\cdots+u_{\lambda-1}\alpha^{\lambda-1} \tag{8}\]
dargestellt werden, wo \(u_0\), \(u_1\), \(\ldots\) \(u_{\lambda-1}\) rationale Zahlen sind.

Soll nämlich diese Gleichung bestehen, so muß sie nach dem a. S. 98 oben bewiesenen Satze richtig bleiben, wenn man \(\gamma\) und \(\alpha\) durch ihre \(\lambda\) konjugierten Werte ersetzt. So ergeben sich zur Bestimmung der unbekannten Koeffizienten \(u_0\), \(u_1\), \(\ldots\) \(u_{\lambda-1}\) die \(\lambda\) linearen Gleichungen:
\[\EqKey{or-eq-784-8a}\begin{aligned} \gamma_1&=u_0+u_1\alpha_1+\cdots+u_{\lambda-1}\alpha_1^{\lambda-1}, \\ \gamma_2&=u_0+u_1\alpha_2+\cdots+u_{\lambda-1}\alpha_2^{\lambda-1}, \\ \vdots& \\ \gamma_{\lambda}&=u_0+u_1\alpha_{\lambda}+\cdots+u_{\lambda-1}\alpha_{\lambda}^{\lambda-1}. \end{aligned} \tag{8a}\]
Aus ihnen bestimmen sich die Unbekannten \(u_r\) eindeutig, sobald die Determinante der Koeffizienten:
\[|1, \alpha, \alpha^2, \cdots \alpha^{\lambda-1}|=\begin{vmatrix} 1 & \alpha_1 & \alpha_1^2 & \cdots & \alpha_1^{\lambda-1} \\ 1 & \alpha_2 & \alpha_2^2 & \cdots & \alpha_2^{\lambda-1} \\ \vdots & & & & \\ 1 & \alpha_{\lambda} & \alpha_{\lambda}^2 & \cdots & \alpha_{\lambda}^{\lambda-1} \end{vmatrix} \tag{8b}\]
von Null verschieden ist. Dies ist aber der Fall, da ihr Quadrat nach \Go{or-eq-780-7a}{(7a)} gleich \(d(\alpha)=\Pi(\alpha_i-\alpha_k)^2\) ist, und die \(\lambda\) Wurzeln \(\alpha_i\) voneinander verschieden sind.

Also ergibt sich allgemein für \(u_r\) die Gleichung:
\[\EqKey{or-eq-785-8c}u_r=\frac{|1, \alpha_i, \cdots \alpha_i^{r-1}, \gamma_i, \alpha_i^{r+1}, \cdots \alpha_i^{\lambda-1}|}{|1, \alpha_i, \cdots \alpha_i^{r-1}, \alpha_i^r, \alpha_i^{r+1}, \cdots \alpha_i^{\lambda-1}|} \quad \left(\begin{aligned} i&=1, 2, \cdots\lambda \\ r&=0, 1, \cdots\lambda-1 \end{aligned}\right), \tag{8c}\]
wo die Zählerdeterminante aus der Nennerdeterminante dadurch hervorgeht, daß in der \(r^{\text{ten}}\) Vertikalreihe die Elemente \(\alpha_i^r\) durch \(\gamma_i\) ersetzt werden. Jeder Koeffizient ist also eine rationale Funktion von \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_{\lambda}\), welche, wie man leicht sieht, in diesen Größen symmetrisch ist, da sie bei jeder Vertauschung irgend zweier Wurzeln ungeändert bleibt. Permutiert man nämlich z. B. \(\alpha_1\) und \(\alpha_2\), so vertauschen sich sowohl im Zähler als im Nenner nur die beiden ersten Horizontalreihen der Determinanten, beide multiplizieren sich also mit \((-1)\), d. h. ihr Quotient bleibt ungeändert. Also sind die durch die Gleichungen \Go{or-eq-784-8a}{(8a)} bestimmten Koeffizienten \(u_i\) wirklich rationale Zahlen. Daß aber die Darstellung \Go{or-eq-783-8}{(8)} eine eindeutige ist, folgt unmittelbar daraus, daß die Koeffizienten \(u_i\) durch die \(\lambda\) Gleichungen \Go{or-eq-784-8a}{(8a)} eindeutig bestimmt sind.

Genau dieselbe Überlegung zeigt aber auch, daß jede Zahl \(\gamma\) des Körpers \(K(\alpha)\) nicht bloß in der Form \Go{or-eq-783-8}{(8)} durch \(\alpha\), sondern auch in \NFolio{HN08}{107}derselben Weise durch eine beliebige andere Zahl \(\beta\) des Körpers \(K(\alpha)\) darstellbar ist, falls nur die \(\lambda\) konjugierten Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\) voneinander verschieden sind, oder, was dasselbe ist, falls nur die Diskriminante \(d(\beta)\) der Zahl \(\beta\) nicht Null ist. Soll es nämlich möglich sein, die Größen \(v_0\), \(v_1\), \(\ldots\) \(v_{\lambda-1}\) als \Sp{rationale Zahlen} so zu bestimmen, daß
\[\gamma=v_0+v_1\beta+\cdots+v_{\lambda-1}\beta^{\lambda-1} \tag{9}\]
ist, so muß auch diese Gleichung richtig bleiben, wenn man \(\alpha\), d. h. also \(\beta\) und \(\gamma\) durch ihre \(\lambda\) konjugierten Werte ersetzt. Tut man dies, so erhält man auch hier durch den Übergang zu den konjugierten Zahlen für \(v_0\), \(v_1\), \(\ldots\) \(v_{\lambda-1}\) die \(\lambda\) linearen Gleichungen:
\[\EqKey{or-eq-786-9a}\gamma_k=v_0+v_1\beta_k+\cdots+v_{\lambda-1}\beta_k^{\lambda-1} \quad (k=1, 2, \cdots\lambda), \tag{9a}\]
aus denen sich die Koeffizienten \(v_i\) dann und nur dann, und zwar eindeutig, bestimmen, wenn die Determinante
\[\EqKey{or-eq-786-9b}|1, \beta, \ldots \beta^{\lambda-1}|=\sqrt{d(\beta)}\gtrless 0 \tag{9b}\]
ist. Ist das der Fall, so zeigt die vorher bei \Go{or-eq-785-8c}{(8c)} durchgeführte Betrachtung, daß die aus den Gleichungen \Go{or-eq-786-9a}{(9a)} berechneten Größen \(v_i\) wirklich rationale Zahlen sind.

Eine Zahl \(\beta\), deren \(\lambda\) konjugierte sämtlich voneinander verschieden sind, oder, was dasselbe ist, deren Bestimmungsgleichung irreduktibel ist, soll \Sp{eine primitive Zahl des Körpers \(K(\alpha)\)} genannt werden. Bei dieser Bezeichnung kann man das erlangte Resultat so aussprechen:

Jede Zahl des Körpers \(K(\alpha)\) läßt sich auf eine einzige Weise in der Form:
\[u_0+u_1\alpha+\cdots+u_{\lambda-1}\alpha^{\lambda-1}\]
mit rationalen Zahlkoeffizienten darstellen. An die Stelle von \(\alpha\) kann jede andere primitive Zahl \(\beta\) des Körpers \(K(\alpha)\) treten.

Jede primitive oder nicht primitive Zahl \(\beta\) des Körpers \(K(\alpha)\) bestimmt einen neuen Körper \(K(\beta)\), welcher aus allen rationalen Funktionen von \(\beta\) mit rationalen Zahlkoeffizienten besteht. Ist die irreduktible Gleichung \(\overline{g}(y)=0\) für \(\beta\) vom Grade \(\overline{\lambda}\), so ist, wie oben bewiesen wurde, \(\overline{\lambda}\) entweder gleich \(\lambda\) oder ein Teiler von \(\lambda\), je nachdem \(\beta\) eine primitive oder eine nicht primitive Zahl von \(K(\alpha)\) ist. Da \(\beta\), also auch jede rationale Funktion von \(\beta\), auch eine rationale Funktion von \(\alpha\) ist, so gehört jedes Element von \(K(\beta)\) auch dem Körper \(K(\alpha)\) an. Der Körper \(K(\beta)\) ist also ein sog. \Sp{Teiler} oder \Sp{Teilkörper von \(K(\alpha)\)}.

Ist der Grad \(\overline{\lambda}\) von \(K(\beta)\) nicht gleich \(\lambda\), also \(\overline{\lambda}\) ein eigentlicher Divisor von \(\lambda\), so enthält der Körper \(K(\beta)\) sicher nicht alle Zahlen \NFolio{HN08}{108}von \(K(\alpha)\), denn schon die Zahl \(\alpha\), deren Grad gleich \(\lambda\) ist, kann ja nicht in \(K(\beta)\) vorkommen; in diesem Falle heißt \(K(\beta)\) ein \Sp{eigentlicher} Teiler von \(K(\alpha)\). Ist dagegen \(\overline{\lambda}=\lambda\), so folgt aus dem obigen Satze, daß jede Zahl von \(K(\alpha)\) auch rational durch \(\beta\) darstellbar, daß also \(K(\beta)=K(\alpha)\) ist. Es besteht also der Satz:

Ist \(\beta\) eine Zahl des Körpers \(K(\alpha)\), so ist der durch \(\beta\) konstituierte Körper \(K(\beta)\) gleich \(K(\alpha)\) oder gleich einem eigentlichen Teiler von \(K(\alpha)\), je nachdem \(\beta\) eine primitive oder eine nicht primitive Zahl von \(K(\alpha)\) ist.

Durch genau dieselben Betrachtungen kommen wir nun zu einer ganz allgemeinen Darstellung aller Zahlen des Körpers \(K(\alpha)\). Es seien
\[\EqKey{or-eq-792-10}\beta^{(1)}, \beta^{(2)}\ldots\beta^{(\lambda)} \tag{10}\]
irgendwelche \(\lambda\) Zahlen des Körpers \(K(\alpha)\) und es mögen allgemein:
\[\beta_i^{(1)}, \beta_i^{(2)}, \ldots \beta_i^{(\lambda)} \quad (i=1, 2, \cdots\lambda) \tag{10a}\]
die zu ihnen konjugierten Zahlen des Körpers \(K(\alpha_i)\), d. h. die Zahlen sein, welche aus den \(\lambda\) Zahlen \Go{or-eq-792-10}{(10)} hervorgehen, wenn man in ihnen \(\alpha\) durch \(\alpha_i\) ersetzt. Bildet man dann das Determinantenquadrat:
\[d(\beta^{(1)}, \beta^{(2)}, \ldots \beta^{(\lambda)})=\begin{vmatrix} \beta_1^{(1)}, & \beta_1^{(2)}, & \ldots & \beta_1^{(\lambda)} \\ \beta_2^{(1)}, & \beta_2^{(2)}, & \ldots & \beta_2^{(\lambda)} \\ \hdotsfor{4} \\ \beta_{\lambda}^{(1)}, & \beta_{\lambda}^{(2)}, & \ldots & \beta_{\lambda}^{(\lambda)} \end{vmatrix}^2, \tag{10b}\]
so zeigt man genau wie vorher, daß \(d(\beta^{(1)}, \ldots \beta^{(\lambda)})\) eine symmetrische Funktion von \((\alpha_1, \alpha_2, \ldots \alpha_{\lambda})\), also eine rationale Zahl ist. Diese Zahl soll \Sp{die Diskriminante des Systems} \((\beta^{(1)}, \ldots \beta^{(\lambda)})\) genannt werden. Die vorher betrachtete Diskriminante \(d(\beta)\) einer Zahl \(\beta\) ist ein spezieller Fall der hier eingeführten, denn es ist ja offenbar:
\[d(\beta)=d(1, \beta, \beta^2, \ldots \beta^{\lambda-1}). \tag{10c}\]

Es gibt sicher Systeme \((\beta^{(1)}, \ldots \beta^{(\lambda)})\), deren Diskriminante von Null verschieden ist, z. B. gilt dies ja für jedes System \((1, \beta, \ldots \beta^{\lambda-1})\), wenn \(\beta\) eine primitive Zahl des Körpers \(K(\alpha)\) ist. Jedes solches System soll \Sp{eine Basis für den Körper \(K(\alpha)\)} heißen. Diese Bezeichnung wird durch den folgenden Satz gerechtfertigt, welcher genau ebenso bewiesen wird, wie dies vorher für die spezielle Basis \((1, \beta, \ldots \beta^{\lambda-1})\) geschah:

Jede Zahl \(\gamma\) des Bereiches \(K(\alpha)\) läßt sich auf eine einzige Weise homogen und linear mit rationalen Koeffizienten durch die Elemente \((\beta^{(1)}, \ldots \beta^{(\lambda)})\) einer Basis darstellen.

Bestimmt man nämlich die unbekannten Zahlen \(v_1\), \(v_2\), \(\ldots\) \(v_{\lambda}\) so, daß die \(\lambda\) linearen Gleichungen:
\NFolio{HN08}{109}\[\gamma_i=v_1\beta_i^{(1)}+v_2\beta_i^{(2)}+\cdots+v_{\lambda}\beta_i^{(\lambda)} \quad (i=1, 2, \cdots\lambda) \tag{11}\]
erfüllt sind, so haben dieselben eine eindeutig bestimmte Lösung, wenn die Determinante
\[|\beta_i^{(1)}, \beta_i^{(2)}, \ldots \beta_i^{(\lambda)}|=\sqrt{d(\beta^{(1)}, \ldots \beta^{(\lambda)})}\gtrless 0, \tag{11a}\]
wenn also das System \((\beta^{(1)}, \ldots \beta^{(\lambda)})\) eine Basis ist; und in diesem Falle ergeben sich die Koeffizienten
\[v_k=\frac{|\beta_i^{(1)}, \ldots \gamma_i, \ldots \beta_i^{(\lambda)}|}{|\beta_i^{(1)}, \ldots \beta_i^{(k)}, \ldots \beta_i^{(\lambda)}|} \quad (i, k=1, 2, \cdots\lambda) \tag{11b}\]
wieder als symmetrische Funktionen der \(\alpha_i\), d. h. als rationale Zahlen, w. z. b. w.

Es gibt unendlich viele Basen \((\beta^{(1)}, \ldots \beta^{(\lambda)})\) für einen Körper \(K(\alpha)\); jedes System \((1, \beta, \ldots \beta^{\lambda-1})\) ist eine solche, falls \(\beta\) eine primitive Zahl des Körpers \(K(\alpha)\) ist.

Es sei nun \((\beta^{(1)}, \beta^{(2)}, \ldots \beta^{(\lambda)})\) eine Basis für den Körper \(K(\alpha)\) und \((\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(\lambda)})\) sei ein beliebiges System von \(\lambda\) Zahlen desselben Körpers. Dann können die \(\lambda\) Elemente \(\gamma^{(i)}\) homogen und linear durch die Basis \((\beta^{(1)}, \ldots \beta^{(\lambda)})\) mit rationalen Koeffizienten dargestellt werden, und diese Darstellungen gelten für alle konjugierten Zahlen \(\gamma_{\iota}^{(1)}\), \(\gamma_{\iota}^{(2)}\), \(\ldots\) \(\gamma_{\iota}^{(\lambda)}\). So ergeben sich die \(\lambda^2\) linearen Gleichungen:
\[\begin{aligned} \gamma_{\iota}^{(1)}&=c_{11}\beta_{\iota}^{(1)}+c_{12}\beta_{\iota}^{(2)}+\cdots+c_{1\lambda}\beta_{\iota}^{(\lambda)}, \\ \gamma_{\iota}^{(2)}&=c_{21}\beta_{\iota}^{(1)}+c_{22}\beta_{\iota}^{(2)}+\cdots+c_{2\lambda}\beta_{\iota}^{(\lambda)} \\ \vdots& \\ \gamma_{\iota}^{(\lambda)}&=c_{\lambda 1}\beta_{\iota}^{(1)}+c_{\lambda 2}\beta_{\iota}^{(2)}+\cdots+c_{\lambda\lambda}\beta_{\iota}^{(\lambda)}. \end{aligned} \quad (\iota=1, 2\ldots\lambda) \tag{12}\]

Hieraus ergibt sich nach dem Multiplikationssatze für Determinanten die folgende wichtige Determinantenrelation:
\[\EqKey{or-eq-798-12a}\begin{vmatrix} \gamma_1^{(1)}, & \gamma_1^{(2)}, & \ldots & \gamma_1^{(\lambda)} \\ \hdotsfor{4} \\ \gamma_{\iota}^{(1)}, & \gamma_{\iota}^{(2)}, & \ldots & \gamma_{\iota}^{(\lambda)} \\ \hdotsfor{4} \\ \gamma_{\lambda}^{(1)}, & \gamma_{\lambda}^{(2)}, & \ldots & \gamma_{(\lambda)}^{(\lambda)}\Sic{112} \end{vmatrix}=\begin{vmatrix} c_{11} & c_{12} & \ldots & c_{1\lambda} \\ c_{21} & c_{22} & \ldots & c_{2\lambda} \\ \vdots & & & \\ \vdots & & & \\ c_{\lambda 1} & c_{\lambda 2} & \ldots & c_{\lambda\lambda} \end{vmatrix}\begin{vmatrix} \beta_1^{(1)}, & \beta_1^{(2)}, & \ldots & \beta_1^{(\lambda)} \\ \hdotsfor{4} \\ \beta_{\iota}^{(1)}, & \beta_{\iota}^{(2)}, & \ldots & \beta_{\iota}^{(\lambda)} \\ \vdots & & & \\ \beta_{\lambda}^{(1)}, & \beta_{\lambda}^{(2)}, & \ldots & \beta_{\lambda}^{(\lambda)} \end{vmatrix}, \tag{12a}\]
denn man erhält ja die \(\lambda\) Elemente \(\gamma_{\iota}^{(1)}\), \(\ldots\) \(\gamma_{\iota}^{(\lambda)}\) der \(\iota^{\text{ten}}\) Zeile von \(|\gamma_{\iota}^{(i)}|\), wenn man die \(\lambda\) Elemente \(\beta_{\iota}^{(1)}\), \(\ldots\) \(\beta_{\iota}^{(\lambda)}\) von \(|\beta_{\iota}^{(i)}|\) der Reihe nach mit den entsprechenden Elementen der ersten, zweiten, \(\ldots\) \(\lambda^{\text{ten}}\) Zeile der Determinante \(|c_{ik}|\) multipliziert.

Erhebt man die Gleichung \Go{or-eq-798-12a}{(12a)} zum Quadrat und führt wieder \NFolio{HN08}{110}die Diskriminanten der Systeme \((\gamma^{(i)})\) und \((\beta^{(i)})\) ein, so erhält man die Fundamentalgleichung:
\[d(\gamma^{(1)}, \ldots \gamma^{(\lambda)})=|c_{ik}|^2\cdot d(\beta^{(1)}, \ldots \beta^{(\lambda)}). \tag{12b}\]

Geht das System \((\gamma^{(1)}, \ldots \gamma^{(\lambda)})\) aus dem Basissystem \((\beta^{(1)}, \ldots \beta^{(\lambda)})\) durch eine Substitution mit den rationalen Koeffizienten \((c_{ik})\) hervor, so ist die Diskriminante desselben gleich derjenigen des Basissystemes multipliziert mit dem Quadrate der Substitutionsdeterminante.

Aus diesem Satze ergibt sich nun eine Reihe wichtiger Folgerungen:

Ein System \((\gamma^{(1)}, \ldots \gamma^{(\lambda)})\) von \(\lambda\) algebraischen Zahlen ist dann und nur dann eine Basis für den Körper \(K(\alpha)\), wenn es aus einer anderen Basis durch eine Substitution mit nicht verschwindender Determinante hervorgeht.

\noindent Denn nur in diesem Falle ist ja \(d(\gamma^{(1)}, \ldots \gamma^{(\lambda)})\) von Null verschieden.

Zweitens erwähne ich noch den folgenden Satz, welcher aber im folgenden nicht weiter gebraucht werden wird:

Ist das System \((\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(\lambda)})\) keine Basis, ist also \(d(\gamma^{(1)}, \ldots \gamma^{(\lambda)})=0\), so sind die \(\lambda\) Zahlen \(\gamma^{(1)}\), \(\gamma^{(2)}\), \(\ldots\) \(\gamma^{(\lambda)}\) \Sp{rational abhängig}, d. h. man kann \(\lambda\) nicht sämtlich verschwindende \Sp{rationale} Zahlen \(v_1\), \(v_2\), \(\ldots\) \(v_{\lambda}\) so bestimmen, daß die Gleichung besteht:
\[\EqKey{or-eq-805-13}v_1\gamma^{(1)}+v_1\Sic{113}\gamma^{(2)}+\cdots+v_{\lambda}\gamma^{(\lambda)}=0. \tag{13}\]
Es ist also in diesem Falle, wenn z. B. \(v_{\lambda}\gtrless 0\) angenommen wird:
\[\gamma^{(\lambda)}=-\left(\frac{v_1}{v_{\lambda}}\gamma^{(1)}+\cdots+\frac{v_{\lambda-1}}{v_{\lambda}}\gamma^{(\lambda-1)}\right), \tag{13a}\]
d. h. mindestens eine jener \(\lambda\) Zahlen ist durch die übrigen homogen und linear darstellbar.

Zum Beweise der Relation \Go{or-eq-805-13}{(13)} drücke ich die Elemente \(\gamma^{(i)}\) durch eine Basis \((\beta^{(1)}, \ldots \beta^{(\lambda)})\) aus. Sind dann:
\[\gamma^{(i)}=\sum_{k}c_{ik}\beta^{(k)}\]
jene Gleichungen, so ist \(|c_{ik}|=0\), weil \((\gamma^{(1)}, \ldots \gamma^{(\lambda)})\) keine Basis ist. Soll nun die Summe \Go{or-eq-805-13}{(13)}
\[\sum_{i}v_i\gamma^{(i)}=\sum_{i}\sum_{k}c_{ik}v_i\beta^{(k)}\]
gleich Null sein, so müssen die Koeffizienten \(v_i\) so gewählt werden, daß alle Koeffizienten von \(\beta^{(1)}\), \(\ldots\) \(\beta^{(\lambda)}\) auf der rechten Seite Null sind. Die so sich ergebenden \(\lambda\) homogenen linearen Gleichungen:
\NFolio{HN08}{111}\[\sum_{i}v_ic_{ik}=0 \quad (k=1, 2, \cdots\lambda) \tag{14}\]
für \(v_1\), \(\ldots\) \(v_{\lambda}\) besitzen aber stets mindestens eine Lösung außer der selbstverständlichen \(v_1=v_2=\ldots=v_{\lambda}=0\), weil die Determinante \(|c_{ik}|\) Null ist; und damit ist unsere Behauptung bewiesen.

\Head{\SecKey{B5-s5}\HeadMark{B5-h807}{§ 5. Die ganzen algebraischen Zahlen und ihre Darstellung durch ein Fundamentalsystem}§ 5. Die ganzen algebraischen Zahlen und ihre Darstellung durch ein Fundamentalsystem.}
In jedem Körper \(K(\alpha)\) bilden die ganzen algebraischen Zahlen einen Teilbereich, deren Individuen sich, wie a. S. 98 unten nachgewiesen war, durch die Operationen der Addition, Subtraktion und Multiplikation wieder erzeugen. Da sich ferner jede gebrochene Zahl von \(K(\alpha)\) nach dem a. S. 100 Mitte bewiesenen Satze als Quotient zweier ganzen Zahlen desselben Körpers darstellen läßt, so genügt es, nur die ganzen algebraischen Zahlen von \(K(\alpha)\) genauer zu untersuchen.

Ist \(\beta\) irgend eine ganze algebraische Zahl des Bereiches \(K(\alpha)\), so ist \(n(\beta)=\beta_1\beta_2\ldots\beta_{\lambda}\) eine ganze rationale Zahl, und allgemeiner ist jede ganze ganzzahlige symmetrische Funktion von \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\) ebenfalls eine \Sp{ganze} rationale Zahl. Daraus folgt sofort, daß die Diskriminante \(d(\beta)\) von \(\beta\) rational und ganz ist, und das gleiche gilt von der Diskriminante \(d(\beta^{(1)}, \beta^{(2)}, \ldots \beta^{(\lambda)})\) von irgend welchen ganzen algebraischen Zahlen. Die Diskriminante \(d(\beta)\) einer ganzen algebraischen Zahl ist eine von Null verschiedene ganze rationale Zahl oder Null, je nachdem \(\beta\) eine primitive Zahl von \(K(\alpha)\) ist oder nicht.

Man kann stets eine primitive \Sp{ganze} algebraische Zahl in dem Körper \(K(\alpha)\) finden. Ist nämlich \(\beta\) primitiv, aber nicht ganz, so kann man nach \Go{or-eq-786-9b}{(9b)} a. S. 100 \(\beta\) in der Form \(\frac{\gamma}{b}\) schreiben, wo \(\gamma\) algebraisch ganz ist und \(b\) eine ganze rationale Zahl bedeutet; dann ist \(\gamma=b\beta\) eine ganze primitive Zahl, weil die \(\lambda\) konjugierten Zahlen \(\gamma_i=b\beta_i\) offenbar alle verschieden sind.

Ehe wir nun die ganzen Zahlen von \(K(\alpha)\) genauer untersuchen, wollen wir eine Darstellung aller dieser Zahlen durch eine geeignet gewählte Basis von ganzen algebraischen Zahlen angeben, welche die Grundlage für alle folgenden Untersuchungen bildet.

Es ist sehr leicht, zuerst eine Basis anzugeben, durch welche zwar nicht alle, wohl aber unendlich viele ganze Zahlen von \(K(\alpha)\) homogen und linear mit ganzzahligen Koeffizienten dargestellt werden können. Ist nämlich \(\beta\) irgend eine primitive ganze Zahl von \(K(\alpha)\), so sind die \(\lambda\) Zahlen
\[1, \beta, \beta^2, \ldots \beta^{\lambda-1}\] \NFolio{HN08}{112}sämtlich algebraisch ganz, und hieraus folgt, daß jede Zahl
\[\EqKey{or-eq-812-1}\gamma=u_0+u_1\beta+u_2\beta^2+\cdots+u_{\lambda-1}\beta^{\lambda-1} \tag{1}\]
sicher algebraisch ganz ist, sobald die \(\lambda\) Koeffizienten \(u_0\), \(u_1\), \(\ldots\) \(u_{\lambda-1}\) \Sp{ganze} rationale Zahlen sind. Da nun jede Zahl des Körpers \(K(\alpha)\) in der Form \Go{or-eq-812-1}{(1)} mit ganzen oder mit gebrochenen rationalen Koeffizienten darstellbar ist, so ist nur noch zu untersuchen, ob es auch \Sp{ganze} algebraische Zahlen \(\gamma\) gibt, welche bei ihrer Darstellung in der Form \Go{or-eq-812-1}{(1)} \Sp{gebrochene} rationale Koeffizienten besitzen. Dies ist nun im allgemeinen stets der Fall, aber man zeigt leicht, daß bei einer solchen ganzen Zahl der Generalnenner der Koeffizienten \(u_i\) ein Teiler der Diskriminante \(d=d(\beta)\) der algebraischen Zahl \(\beta\) sein muß.

Nach dem a. S. 106 bei \Go{or-eq-785-8c}{(8c)} bewiesenen Satze ergeben sich nämlich bei der Darstellung \Go{or-eq-812-1}{(1)} einer beliebigen algebraischen Zahl für die Koeffizienten \(u_k\) die Werte:
\[\begin{aligned} u_k&=\frac{|1, \beta_i, \beta_i^2\cdots\gamma_i\cdots\beta_i^{\lambda-1}|}{|1, \beta_i, \beta_i^2\cdots\beta_i^k\cdots\beta_i^{\lambda-1}|}=\frac{|1, \beta_i\cdots\gamma_i\cdots\beta_i^{\lambda-1}||1, \beta_i\cdots\beta_i^k\cdots\beta_i^{\lambda-1}|}{|1, \beta_i\cdots\beta_i^k\cdots\beta_i^{\lambda-1}|^2} \\ &=\frac{v_k}{d}, \end{aligned}\]
wo die Zähler \(v_k\) als symmetrische Funktionen der \((\beta_1,\penalty300  \ldots \beta_{\lambda},\penalty300  \gamma_1,\penalty300  \ldots \gamma_{\lambda})\) rationale Zahlen, und \(d=d(\beta)\) die Diskriminante von \(\beta\) ist. Ist nun speziell die darzustellende Zahl \(\gamma\) ebenso wie \(\beta\) algebraisch ganz, so ist der Zähler \(v_k\) als eine ganze \Sp{ganzzahlige} symmetrische Funktion der \(\beta_i\) und \(\gamma_i\) eine \Sp{ganze} rationale Zahl, und man erhält somit wirklich das Resultat:

Eine Zahl \(\gamma\) des Körpers \(K(\alpha)\) kann nur dann algebraisch ganz sein, wenn sie durch die Basis \((1, \beta, \ldots \beta^{\lambda-1})\) in der Form:
\[\EqKey{or-eq-814-1a}\gamma=\frac{v_0+v_1\beta+v_2\beta^2+\cdots+v_{\lambda-1}\beta^{\lambda-1}}{d} \tag{1a}\]
darstellbar ist, wo die Koeffizienten \(v_i\) ganze rationale Zahlen sind und \(d=d(\beta)\) die Diskriminante von \(\beta\) ist.

\noindent In dieser Form sind natürlich auch die ganzen Zahlen \Go{or-eq-812-1}{(1)} enthalten; für sie ist eben jeder Koeffizient \(v_i=du_i\) durch \(d\) teilbar.

Nicht alle in der Form \Go{or-eq-814-1a}{(1a)} dargestellten Zahlen sind algebraisch ganz, aber für jede einzelne unter ihnen kann man durch die Bildung der zugehörigen Gleichung entscheiden, ob sie algebraisch ganz ist oder nicht. Diese letzte Untersuchung braucht man nun höchstens für die \(d^{\lambda}\) algebraischen Zahlen \(\gamma\) durchzuführen, für welche bei ihrer Darstellung \NFolio{HN08}{113}in der Form \Go{or-eq-814-1a}{(1a)} alle Koeffizienten \(v_i\) nicht negativ und kleiner als \(d\) sind. Ist dies nämlich bei einer Zahl \(\gamma\) nicht für alle Koeffizienten der Fall, und schreibt man jeden der \(\lambda\) Koeffizienten \(v_i\) in der Form:
\[v_i=du_i+v_i^{(0)},\]
wo \(v_i^{(0)}\) der kleinste nicht negative Rest von \(v_i\) bei der Division durch \(d\) ist, so stellt sich ja \(\gamma\) als die Summe von zwei algebraischen Zahlen
\[\begin{aligned} \gamma&=(u_0+u_1\beta+\cdots+u_{\lambda-1}\beta^{\lambda-1})+\frac{v_0^{(0)}+v_1^{(0)}\beta+\cdots+v_{\lambda-1}^{(0)}\beta^{\lambda-1}}{d} \\ &=\overline{\gamma}+\gamma_0 \end{aligned}\]
dar, von denen die erste \(\overline{\gamma}\) nach \Go{or-eq-812-1}{(1)} sicher algebraisch ganz ist; da sich somit die beiden Zahlen \(\gamma\) und \(\gamma_0\) um die ganze algebraische Zahl \(\overline{\gamma}\) unterscheiden, so ist die eine dann und nur dann algebraisch ganz, wenn es die andere ist.

Um also alle ganzen algebraischen Zahlen des Körpers zu kennen, braucht man nur von einer endlichen Anzahl, nämlich von den \(d^{\lambda}\) Zahlen
\[\EqKey{or-eq-817-1b}\frac{v_0+v_1\beta+\cdots+v_{\lambda-1}\beta^{\lambda-1}}{d} \quad (v_i=0, 1, \cdots d-1) \tag{1b}\]
festzustellen, ob sie algebraisch ganz sind oder nicht; dies kann für jede durch die Bildung der zugehörigen Gleichung geschehen. Ich denke mir diese Untersuchung durchgeführt und alle \Sp{ganzen} algebraischen Zahlen der Form \Go{or-eq-817-1b}{(1b)} hingeschrieben.

Mit Hilfe dieses Resultates kann man nun stets eine solche Basis von \(\lambda\) \Sp{ganzen} algebraischen Zahlen
\[\beta^{(0)}, \beta^{(1)}, \ldots \beta^{(\lambda-1)}\]
finden, daß alle und nur die ganzen algebraischen Zahlen \(\beta\) des Körpers \(K(\alpha)\) in der Form:
\[\beta=u_0\beta^{(0)}+u_1\beta^{(1)}+\cdots+u_{\lambda-1}\beta^{(\lambda-1)}\]
mit \Sp{ganzzahligen} Koeffizienten \(u_i\) dargestellt sind.

Zu diesem Zwecke betrachte ich alle diejenigen ganzen algebraischen Zahlen des Körpers \(K(\alpha)\), welche bei der Darstellung \Go{or-eq-814-1a}{(1a)} durch \(\beta\) ganze Funktionen von einem bestimmten \(s^{\text{ten}}\) Grade sind, wo \(s\) eine der Zahlen \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) ist, d. h. alle ganzen algebraischen Zahlen \(\gamma^{(s)}\) von der Form
\[\gamma^{(s)}=\frac{v_0+v_1\beta+\cdots+v_s\beta^s}{d}. \tag{1c}\]

Unter diesen suche ich diejenige oder eine von denen aus, in welcher der Koeffizient \(v_s\) der höchsten Potenz von \(\beta\) positiv und möglichst klein ist. Diese Zahl sei:
\NFolio{HN08}{114}\[\beta^{(s)}=\frac{v_0^{(s)}+v_1^{(s)}\beta+\cdots+v_s^{(s)}\beta^s}{d}; \tag{1d}\]
sie kann stets gefunden werden, da ja nur diejenigen Zahlen \Go{or-eq-817-1b}{(1b)} mit modulo \(d\) reduzierten Koeffizienten in Frage kommen, welche in \(\beta\) vom \(s^{\text{ten}}\) Grade sind. Sollte unter ihnen keine einzige algebraisch ganze vorhanden sein, so würde die Zahl:
\[\beta^s=\frac{0+0\cdot\beta+\cdots+d\beta^s}{d}\]
für \(\beta^{(s)}\) zu wählen sein. Dieser kleinste Koeffizient \(v_s^{(s)}\) ist also immer eine der Zahlen \(1\), \(2\), \(\ldots\) \(d\).

Ist nun \(\beta^{(s)}\) die so bestimmte ganze Zahl des \(s^{\text{ten}}\) Grades, und
\[\gamma^{(s)}=\frac{w_0+w_1\beta+\cdots+w_s\beta^s}{d}\]
irgend eine andere ganze Zahl \(s^{\text{ten}}\) Grades, so muß der Koeffizient \(w_s\) ein Multiplum des kleinsten Koeffizienten \(v_s^{(s)}\) sein. Ist nämlich \(\lambda\) irgend eine ganze rationale Zahl, so ist die Differenz
\[\gamma^{(s)}-\lambda\beta^{(s)}=\frac{(w_0-\lambda v_0^{(s)})+(w_1-\lambda v_1^{(s)})\beta+\cdots+(w_s-\lambda v_s^{(s)})\beta^s}{d}\]
wieder eine ganze algebraische Zahl; sie ist dann und nur dann nicht vom \(s^{\text{ten}}\) Grade, wenn \(\lambda\) so bestimmt ist, daß \(w_s-\lambda v_s^{(s)}=0\) ist, und dies ist nur dann möglich, wenn \(w_s\) ein Vielfaches von \(v_s^{(s)}\) ist. Wäre aber \(w_s\) nicht durch \(v_s^{(s)}\) teilbar, so könnte man \(\lambda\) so bestimmen, daß \(w_s-\lambda v_s^{(s)}\) positiv und kleiner als \(v_s^{(s)}\) würde, und dann wäre \(\gamma^{(s)}-\lambda\beta^{(s)}\) eine ganze algebraische Zahl \(s^{\text{ten}}\) Grades, für welche der Koeffizient von \(\beta^s\) kleiner wäre als \(v_s^{(s)}\), gegen die über \(v_s^{(s)}\) gemachte Voraussetzung; daraus folgt die Richtigkeit der über \(v_s^{(s)}\) aufgestellten Behauptung.

Es seien nun:
\[\EqKey{or-eq-822-2}\begin{aligned} \beta^{(0)}&=\frac{v_0^{(0)}}{d}, \\ \beta^{(1)}&=\frac{v_0^{(1)}+v_1^{(1)}\beta}{d}, \\ \beta^{(2)}&=\frac{v_0^{(2)}+v_1^{(2)}\beta+v_2^{(2)}\beta^2}{d}, \\ \hdotsfor{2} \\ \beta^{(\lambda-1)}&=\frac{v_0^{(\lambda-1)}+v_1^{(\lambda-1)}\beta+\cdots+v_{\lambda-1}^{(\lambda-1)}\beta^{\lambda-1}}{d} \end{aligned} \tag{2}\]
ein vollständiges System von ganzen algebraischen Zahlen nullten, ersten, \(\ldots\) \((\lambda-1)^{\text{ten}}\) Grades, in deren jeder der Koeffizient der höchsten Potenz von \(\beta\) positiv und möglichst klein ist. Dann bilden die Zahlen \((\beta^{(0)}, \beta^{(1)}, \ldots \beta^{(\lambda-1)})\) eine solche Basis für den Körper \(K(\alpha)\), daß alle \NFolio{HN08}{115}und nur die ganzen algebraischen Zahlen desselben auf eine einzige Weise in der Form:
\[\EqKey{or-eq-822-3}u_0\beta^{(0)}+u_1\beta^{(1)}+\cdots+u_{\lambda-1}\beta^{(\lambda-1)} \tag{3}\]
mit \Sp{ganzzahligen} Koeffizienten dargestellt sind.

In der Tat, sei
\[\gamma=\frac{v_0+v_1\beta+\cdots+v_{\lambda-1}\beta^{\lambda-1}}{d}\]
irgend eine ganze algebraische Zahl von \(K(\alpha)\), so muß \(v_{\lambda-1}\) nach dem soeben geführten Beweise ein Multiplum von \(v_{\lambda-1}^{(\lambda-1)}\) sein. Ist nun \(v_{\lambda-1}=u_{\lambda-1}v_{\lambda-1}^{(\lambda-1)}\), so ist die Differenz:
\[\gamma-u_{\lambda-1}\beta^{(\lambda-1)}=\frac{v_0'+v_1'\beta+\cdots+v_{\lambda-2}'\beta^{\lambda-2}}{d}\]
eine ganze algebraische Zahl vom \((\lambda-2)^{\text{ten}}\) oder einem niedrigeren Grade in \(\beta\), weil der Koeffizient von \(\beta^{\lambda-1}\) gleich Null wird. Nach demselben Satze ist also jetzt: \(v_{\lambda-2}'=u_{\lambda-2}v_{\lambda-2}^{(\lambda-2)}\) ein ganzzahliges Multiplum von \(v_{\lambda-2}^{(\lambda-2)}\); es wird also \(\gamma-(u_{\lambda-1}\beta^{(\lambda-1)}+u_{\lambda-2}\beta^{(\lambda-2)})\) wieder eine ganze algebraische Zahl sein, welche jetzt höchstens vom \((\lambda-3)^{\text{ten}}\) Grade in \(\beta\) ist, usw. Durch Fortsetzung desselben Verfahrens ergibt sich zuletzt, daß die Differenz:
\[\gamma-(u_{\lambda-1}\beta^{(\lambda-1)}+\cdots+u_1\beta^{(1)}+u_0\beta^{(0)})=0\]
ist, wo die \(u_i\) lauter ganze Zahlen sind; und damit ist bewiesen, daß jede ganze Zahl \(\gamma\) in der Form \Go{or-eq-822-3}{(3)} mit ganzzahligen Koeffizienten darstellbar ist.

Die \(\lambda\) ganzen Zahlen \((\beta^{(0)}, \beta^{(1)}, \ldots \beta^{(\lambda-1)})\) in \Go{or-eq-822-2}{(2)} bilden auch eine Basis für den Körper \(K(\alpha)\), denn sie ergeben sich aus der Basis \((1,\penalty300  \beta,\penalty300  \beta^2,\penalty300  \ldots \beta^{\lambda-1})\) durch die Substitution \Go{or-eq-822-2}{(2)} mit der Determinante:
\[\begin{vmatrix} \frac{v_0^{(0)}}{d}, & 0, & 0, & \cdots & 0 \\ \frac{v_0^{(1)}}{d}, & \frac{v_1^{(1)}}{d}, & 0, & \cdots & 0 \\ \hdotsfor{5} \\ \frac{v_0^{(\lambda-1)}}{d}, & \frac{v_1^{(\lambda-1)}}{d}, & & \cdots & \frac{v_{\lambda-1}^{(\lambda-1)}}{d} \end{vmatrix}=\frac{v_0^{(0)}v_1^{(1)}\cdots v_{\lambda-1}^{(\lambda-1)}}{d^{\lambda}}, \tag{4}\]
welche sicher von Null verschieden ist. Damit ist unsere Behauptung in allen ihren Teilen erwiesen.

\NFolio{HN08}{116}Eine Basis von \(\lambda\) ganzen algebraischen Zahlen \((\gamma^{(1)}, \gamma^{(2)}, \cdots \gamma^{(\lambda)})\) durch welche alle ganzen Zahlen von \(K(\alpha)\) auf eine einzige Weise in der Form
\[u_1\gamma^{(1)}+u_2\gamma^{(2)}+\cdots+u_{\lambda}\gamma^{(\lambda)}\]
mit ganzzahligen rationalen Koeffizienten \(u_i\) darstellbar sind, soll \Sp{ein Fundamentalsystem} für diesen Körper heißen.

Wir haben bewiesen, daß für jeden Körper \(K(\alpha)\) \Sp{ein} Fundamentalsystem existiert, nämlich das System \((\beta^{(0)}, \beta^{(1)}, \cdots \beta^{(\lambda-1)})\) in \Go{or-eq-822-2}{(2)}. Man kann jetzt leicht zeigen, daß aus einem solchen Systeme unendlich viele Fundamentalsysteme hergeleitet werden können. Es besteht nämlich der folgende Satz:

Ist \((\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(\lambda)})\) ein Fundamentalsystem, so geht jedes andere Fundamentalsystem \((\delta^{(1)}, \delta^{(2)}, \ldots \delta^{(\lambda)})\) aus diesem durch eine ganzzahlige Substitution
\[\EqKey{or-eq-827-5}\delta^{(i)}=\sum_{k}c_{ik}\gamma^{(k)} \quad (i=1, 2, \cdots\lambda) \tag{5}\]
hervor, deren Determinante \(|c_{ik}|=\pm 1\) ist.

Ist nämlich \((\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(\lambda)})\) ein Fundamentalsystem für \(K(\alpha)\) und \((\delta^{(1)}, \delta^{(2)}, \ldots \delta^{(\lambda)})\) irgend ein ganzzahliges System, so sind alle Elemente \(\delta^{(i)}\) durch das System \((\gamma^{(1)}, \ldots \gamma^{(\lambda)})\) ganzzahlig darstellbar; es bestehen also die \(\lambda\) ganzzahligen linearen Gleichungen:
\[\delta^{(i)}=\sum_{k=1}^{\lambda}c_{ik}\gamma^{(k)}. \quad (i=1, 2, \cdots\lambda)\]

Ist die Substitutionsdeterminante \(|c_{ik}|=0\), so ist auch
\[d(\delta^{(1)}, \ldots \delta^{(\lambda)})=|c_{ik}|^2d(\gamma^{(1)}, \ldots \gamma^{(\lambda)})=0, \tag{5a}\]
also ist dann das zweite System keine Basis für \(K(\alpha)\). Ist aber \(|c_{ik}|\gtrless 0\), so ergibt die Auflösung der obigen Gleichungen:
\[\EqKey{or-eq-829-5b}\gamma^{(i)}=\sum_{k=1}^{\lambda}c_{ik}'\delta^{(k)}, \quad (i=1, 2, \cdots\lambda) \tag{5b}\]
wo die Zahlen \(c_{ik}'\) die Elemente des zu \((c_{ik})\) reziproken Systems sind; sie sind bekanntlich gleich den bezüglichen Unterdeterminanten \((\lambda-1)^{\text{ter}}\) Ordnung der \(c_{ik}\), dividiert durch die Determinante \(|c_{ik}|\). Ist nun
\[|c_{ik}|=\pm 1,\]
so sind auch alle Elemente \(c_{ik}'\) ganze Zahlen; also sind die \(\lambda\) Zahlen \(\gamma^{(i)}\) ganzzahlig durch \((\delta^{(1)}, \ldots \delta^{(\lambda)})\) darstellbar, und somit ist auch jede ganze algebraische Zahl \((u_1\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)})\) mit ganzzahligen Koeffizienten \NFolio{HN08}{117}eine ganzzahlige lineare Funktion der \((\delta^{(k)})\). Ist dagegen der gemeinsame Nenner \(|c_{ik}|\) von allen \(c_{ik}'\) seinem absoluten Werte nach größer als Eins, so können nicht alle Elemente \(c_{ik}'\) in \Go{or-eq-829-5b}{(5b)} ganze Zahlen sein, denn sonst müßte ja ihre Determinante \(|c_{ik}'|\) auch ganz sein und da bekanntlich \(|c_{ik}'|=\frac{1}{|c_{ik}|}\) ist, so ist dies dann und nur dann der Fall, wenn \(|c_{ik}|=\pm 1\) ist. Nur in diesem Falle sind also die Elemente \(\gamma^{(\lambda)}\Sic{114}\) und somit auch alle ganzen Zahlen von \(K(\alpha)\) ganzzahlig durch das System \((\delta^{(1)}, \ldots \delta^{(\lambda)})\) darstellbar, und unsere Behauptung ist daher bewiesen.

Ist \((\delta^{(1)}, \delta^{(2)}, \ldots \delta^{(\lambda)})\) irgend ein ganzzahliges System von \(K(\alpha)\) und \((\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(\lambda)})\) ein Fundamentalsystem, so ist nach \Go{or-eq-798-12a}{(12a)} a. S. 109:
\[\EqKey{or-eq-830-6}d(\delta^{(1)}, \delta^{(2)}, \ldots \delta^{(\lambda)})=|c_{ik}|^2d(\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(\lambda)}), \tag{6}\]
wenn wieder \(|c_{ik}|\) die Substitutionsdeterminante der Gleichungen \Go{or-eq-827-5}{(5)} bedeutet. Da diese Determinante stets eine ganze Zahl und dann und nur dann gleich \(\pm 1\) ist, wenn auch \((\delta^{(1)}, \ldots \delta^{(\lambda)})\) ein Fundamentalsystem ist, so ist stets \(|d(\delta^{(i)})|\geqq|d(\gamma^{(i)})|\), und es ergibt sich somit der Satz:

Ein System ganzer algebraischer Zahlen \((\gamma^{(1)}, \ldots \gamma^{(\lambda)})\) ist dann und nur dann ein Fundamentalsystem, wenn seine Diskriminante absolut genommen den kleinstmöglichen Wert hat. Die Diskriminante eines Fundamentalsystems soll \Sp{die Körperdiskriminante} genannt werden.

\noindent Aus der Gleichung \Go{or-eq-830-6}{(6)} folgt endlich ohne weiteres:

Die Körperdiskriminante ist der größte gemeinsame Teiler der Diskriminanten \(d(\delta^{(1)}, \ldots \delta^{(\lambda)})\) aller ganzzahligen Systeme des Körpers \(K(\alpha)\). Speziell ist sie also auch ein gemeinsamer Teiler der Diskriminanten \(d(\beta)=d(1, \beta, \cdots \beta^{\lambda-1})\) aller ganzen Zahlen des Körpers.

Da die Diskriminanten \(d(\beta)\) nach \Go{or-eq-781-7c}{(7c)} a. S. 105 mit den Gleichungsdiskriminanten für die ganzen Zahlen \(\beta\) bis auf das Vorzeichen übereinstimmen, so ist die Körperdiskriminante auch \Sp{ein} gemeinsamer Teiler der Diskriminanten aller Gleichungen, welchen die ganzen algebraischen Zahlen von \(K(\alpha)\) genügen. Es wird sich aber zeigen, daß sie nicht der \Sp{größte} gemeinsame Teiler derselben ist, sondern daß alle Gleichungsdiskriminanten außer der Körperdiskriminante, dem s. g. \Sp{wesentlichen Teiler}, im allgemeinen noch einen anderen, den s. g. \Sp{außerwesentlichen} gemeinsamen Teiler besitzen, dessen vollständige Bestimmung früher sehr erhebliche Schwierigkeiten bereitete. Mit den hier eingeführten Methoden wird die vollständige Bestimmung auch dieser außerwesentlichen Teiler im folgenden höchst einfach ausgeführt werden.

\selectlanguage{german}\frenchspacing
\UnitStart{B6}{CHAPTER 6}{Algebraische Zahlen für den Bereich von p}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~118--152}
\PaperTitle{\NFolio{HN08}{118}Sechstes Kapitel.\NL Untersuchung der algebraischen Zahlen für den Bereich einer beliebigen Primzahl. Die \(p\)-adischen algebraischen Zahlen.}
\Head{\SecKey{B6-s1}\HeadMark{B6-h835}{§ 1. Die modulo p ganzen algebraischen Zahlen; ihre Darstellung durch ein Fundamentalsystem}§ 1. Die modulo \(p\) ganzen algebraischen Zahlen; ihre Darstellung durch ein Fundamentalsystem.}
Ich will jetzt die Zahlen eines algebraischen Körpers \(K(\alpha)\) genau ebenso für den Bereich einer beliebigen Primzahl \(p\) untersuchen, wie dies im ersten Kapitel für die Zahlen des Körpers \(K(1)\) d. h. für die rationalen Zahlen durchgeführt wurde.

Eine rationale Zahl \(a=\frac{m}{n}\) des Körpers \(K(1)\) wurde „\Sp{modulo \(p\) ganz}“ genannt, wenn ihr Nenner \(n\) durch \(p\) nicht teilbar ist, falls jener Bruch in seiner reduzierten Form geschrieben angenommen wird. Wir wollen diesen Begriff für die algebraischen Zahlen folgendermaßen verallgemeinern:

Eine algebraische Zahl \(\beta\) heißt „modulo \(p\) ganz“, wenn sie mindestens einer Gleichung:
\[\EqKey{or-eq-838-1}\beta^{m}+B_{1}\beta^{m-1}+\cdots+B_{m}=0 \tag{1}\]
mit modulo \(p\) ganzen rationalen Koffizienten\Sic{115} genügt, sie heißt „absolut ganz“ (vgl. S. 98 \Go{or-eq-838-1}{(1)}), wenn jene Koeffizienten \(B_{i}\) überhaupt keinen Nenner haben. Speziell sind also die modulo \(p\) ganzen \Sp{rationalen} Zahlen auch für diese Primzahl \Sp{algebraisch} ganz.

Ist eine algebraische Zahl absolut ganz, so ist sie in bezug auf \Sp{jede} Primzahl \(p\) eine ganze algebraische Zahl, aber das Umgekehrte ist offenbar nicht der Fall, denn die Gleichung \Go{or-eq-838-1}{(1)}, welcher eine modulo \(p\) ganze Zahl genügt, kann sehr wohl gebrochene Koeffizienten haben, nur dürfen die Nenner nicht durch \(p\) teilbar sein. Der Bereich aller modulo \(p\) ganzen algebraischen Zahlen enthält also den der absolut ganzen Zahlen als Teilbereich, und für diesen größeren Bereich gelten \NFolio{HN08}{119}alle diejenigen Sätze und Beweise, welche wir im \Go{or-B6-s3}{§ 3} des fünften Kapitels für die absolut ganzen algebraischen Zahlen gefunden hatten. Es mögen diese daher hier nur noch einmal kurz angegeben werden.

I) Eine modulo \(p\) ganze algebraische Zahl, welche zugleich rational ist, muß eine modulo \(p\) ganze rationale Zahl sein.

Genügt nämlich der rationale reduzierte Bruch \(\beta=\frac{M}{N}\) der Gleichung \Go{or-eq-838-1}{(1)} mit modulo \(p\) ganzen Koeffizienten, so folgt wieder durch Substitution von \(\beta\) die Gleichung:
\[M^{m}+B_{1}M^{m-1}N+\cdots+B_{m}N^{m}=0, \tag{2}\]
und aus ihr ergibt sich, daß der Nenner \(N\) die Primzahl \(p\) nicht enthalten kann, da sonst \(M^{m}\) also auch \(M\) selbst durch \(p\) teilbar sein müßte, während doch \(M\) und \(N\) teilerfremd sind.

II) Sind \(\alpha\) und \(\beta\) zwei modulo \(p\) ganze algebraische Zahlen, so sind auch die Zahlen \(\alpha+\beta\), \(\alpha-\beta\) und \(\alpha\beta\) modulo \(p\) algebraisch ganz.

Der Beweis wird wörtlich ebenso wie a. S. 99 geführt. Ebenso wie a. S. 100 ergibt sich als unmittelbare Folgerung aus II) der weitere Satz:

III) Eine Zahl \(\beta\) ist dann und nur dann modulo \(p\) algebraisch ganz, wenn die (irreduktible) Gleichung \Sp{niedrigsten Grades}, der \(\beta\) genügt, modulo \(p\) ganzzahlige Koeffizienten hat.

IV) Jede modulo \(p\) gebrochene Zahl \(\beta\) läßt sich in der Form
\[\EqKey{or-eq-845-3}\beta=\frac{\gamma}{p^{\varrho}} \tag{3}\]
darstellen, wo der Zähler \(\gamma\) modulo \(p\) ganz ist und \(p^{\varrho}\) eine Potenz von \(p\) mit positivem ganzzahligen Exponenten bedeutet.

Ist nämlich \(\beta\) eine modulo \(p\) gebrochene algebraische Zahl, und
\[\beta^{m}+B_{1}\beta^{m-1}+\cdots+B_{m}=0 \tag{4}\]
eine der Gleichungen, welcher \(\beta\) genügt, so sind sicher nicht alle Koeffizienten \(B_{i}\) modulo \(p\) ganz. Schreibt man dann diese Koeffizienten \(B_{i}\) in der Form:
\[B_{i}=\frac{b_{i}}{p^{\varrho}}, \tag{5}\]
wo jetzt alle \(b_{i}\) modulo \(p\) ganz sind, so zeigt man genau wie a. S. 100, daß die algebraische Zahl \(\gamma=p^{\varrho}\beta\) modulo \(p\) ganz, daß also wirklich \(\beta\) in der Form \Go{or-eq-845-3}{(3)} darstellbar ist.

Endlich werde noch der folgende Satz erwähnt, welcher genau wie der entsprechende a. S. 101 oben bewiesen wird:

\NFolio{HN08}{120}V) Die Wurzeln einer Gleichung:
\[\alpha^{r}+\gamma_{1}\alpha^{r-1}+\cdots+\gamma_{r}=0,\]
deren Koeffizienten modulo \(p\) ganze algebraische Zahlen sind, sind selbst modulo \(p\) ganze algebraische Zahlen.

\noindent Ist der Quotient \(\frac{\alpha}{\beta}=\gamma\) zweier Zahlen modulo \(p\) algebraisch ganz, so heißt \Sp{die Zahl \(\alpha\) für den Bereich von \(p\) durch \(\beta\) teilbar}.

Ich betrachte nun die Zahlen eines Körpers \(K(\alpha)\) vom \(\lambda^{\text{ten}}\) Grade und suche die modulo \(p\) ganzen Zahlen desselben durch ein sog. „Fundamentalsystem modulo \(p\)“ darzustellen. Auch die \Sp{modulo} \(p\) ganzen Zahlen von \(K(\alpha)\) bilden einen Teilbereich dieses Körpers, dessen Individuen sich nach II. durch Addition, Subtraktion und Multiplikation wiedererzeugen. Sind also \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) \(\lambda\) modulo \(p\) ganze algebraische Zahlen, welche eine Basis für den Körper \(K(\alpha)\) bilden, so ist jede Zahl \(\gamma\) des Körpers auf eine einzige Weise in der Form
\[\EqKey{or-eq-850-6}\gamma=u_{1}\gamma^{(1)}+u_{2}\gamma^{(2)}+\cdots+u_{\lambda}\gamma^{(\lambda)} \tag{6}\]
darstellbar. Sind die Koeffizienten \(u_{i}\) \Sp{modulo \(p\) ganze} rationale Zahlen, so ist \(\gamma\) modulo \(p\) algebraisch ganz; es könnte aber \(\gamma\) auch für \(p\) algebraisch ganz sein, wenn die Zahlen \(u_{i}\) modulo \(p\) gebrochen sind. Jedoch kann man die Basis \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) auch hier stets so wählen, daß diese zweite Eventualität nicht eintreten kann.

Ist die Zahl \(\gamma\) modulo \(p\) ganz, so lehrt die Form der a. S. 109 (11b) für die Koeffizienten \(u_{i}\) gefundenen Ausdrücke wieder, daß diese höchstens den gemeinsamen Nenner \(d(\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) haben können, d. h. daß die modulo \(p\) ganzen algebraischen Zahlen in der Form darstellbar sind
\[\frac{v_{1}\gamma^{(1)}+v_{2}\gamma^{(2)}+\cdots+v_{\lambda}\gamma^{(\lambda)}}{d}, \tag{7}\]
wo die \(v_{i}\) modulo \(p\) ganze rationale Zahlen bedeuten und \(d=d(\gamma^{(i)})\) ist. Ist also speziell \(d\) durch \(p\) nicht teilbar, d. h. eine Einheit modulo \(p\), so sind auch die Zahlen \(\frac{v_{i}}{d}\) modulo \(p\) ganz, und es ergibt sich so der spezielle Satz:

VI) Jedes System \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) von modulo \(p\) ganzen algebraischen Zahlen, dessen Diskriminante \(d(\gamma^{(1)},\ldots\gamma^{(\lambda)})\) durch \(p\) nicht teilbar ist, ist ein Fundamentalsystem für die modulo \(p\) ganzen algebraischen Zahlen.

Ist speziell \(\beta\) eine modulo \(p\) ganze algebraische Zahl, deren Diskriminante \(d(\beta)=d(1,\beta,\ldots\beta^{\lambda-1})\) durch \(p\) nicht teilbar ist, so bilden die \(\lambda\) Zahlen \((1,\beta,\ldots\beta^{\lambda-1})\) ein solches Fundamentalsystem modulo \(p\), d. h. es besteht der Satz:

\NFolio{HN08}{121}VII) Ist \(\beta\) eine modulo \(p\) ganze Zahl von \(K(\alpha)\), deren Diskriminante \(p\) nicht enthält, so sind alle modulo \(p\) ganzen algebraischen Zahlen und nur sie in der Form:
\[u_{0}+u_{1}\beta+\cdots+u_{\lambda-1}\beta^{\lambda-1}\]
mit modulo \(p\) ganzen rationalen Koeffizienten auf eine einzige Art darstellbar.

Wir werden aber sehr bald zeigen, daß für gewisse Primzahlen \(p\) eben eine solche ganze Zahl \(\beta\) in dem Bereiche \(K(\alpha)\) nicht existiert, daß sogar allgemeiner jede Diskriminante \(d(\gamma^{(1)},\ldots\gamma^{(\lambda)})\) von irgendwelchen modulo \(p\) ganzen Zahlen durch \(p\) teilbar ist. Auch in diesem Falle kann man durch die Anwendung der a. S. 113 auseinandergesetzten Methode stets ein Fundamentalsystem modulo \(p\) erhalten. Man kann aber hierzu auch jedes absolute Fundamentalsystem gebrauchen. Es gilt nämlich der Satz:

VIII) Jedes absolute Fundamentalsystem ist auch ein Fundamentalsystem für eine beliebige Primzahl \(p\).

Ist nämlich \((\gamma^{(1)},\gamma^{(2)}\ldots\gamma^{(\lambda)})\) ein absolutes Fundamentalsystem, so sind ja seine Elemente auch modulo \(p\) ganze Zahlen, und daher ist zunächst auch jede Zahl
\[\gamma=u_{1}\gamma^{(1)}+u_{2}\gamma^{(2)}+\cdots+u_{\lambda}\gamma^{(\lambda)}\]
modulo \(p\) ganz, wenn die Koeffizienten \(u_{i}\) modulo \(p\) ganze rationale Zahlen sind.

Dagegen zeigt man leicht, daß eine Zahl
\[\delta=\frac{v_{1}\gamma^{(1)}+v_{2}\gamma^{(2)}+\cdots+v_{\lambda}\gamma^{(\lambda)}}{p}\]
mit modulo \(p\) ganzen Koeffizienten \(v_{i}\), welche auch nur die erste Potenz von \(p\) im Nenner hat, nur dann ganz sein kann, wenn alle Koeffizienten \(v_{i}\) durch \(p\) teilbar sind, wenn sich also \(p\) einfach forthebt. Ist nämlich \(v_{i}\) irgend eine der \(\lambda\) rationalen, aber modulo \(p\) ganzen Zahlen, so kann man sie in der Form schreiben:
\[v_{i}=v_{i}^{(0)}+p\overline{v}_{i}, \quad (i=1,2,\cdots\lambda)\]
wo \(v_{i}^{(0)}\) der kleinste ganzzahlige positive Rest von \(v_{i}\) modulo \(p\), also eine der \(p\) \Sp{ganzen} Zahlen \(0\), \(1\), \(\ldots\) \(p-1\), und \(\overline{v}_{i}=v_{i}-v_{i}^{(0)}\Sic{116}\) ein modulo \(p\) ganzer rationaler Bruch ist. Setzt man diese Werte für die \(v_{i}\) ein, so ergibt sich für die Zahl \(\delta\) die Zerlegung:
\[\begin{aligned}\delta&=\frac{v_{1}^{(0)}\gamma^{(1)}+\cdots+v_{\lambda}^{(0)}\gamma^{(\lambda)}}{p}+\overline{v}_{1}\gamma^{(1)}+\cdots+\overline{v}_{\lambda}\gamma^{(\lambda)}\\&=\delta^{(0)}+\overline{\delta},\end{aligned}\] \NFolio{HN08}{122}und hier ist \(\overline{\delta}\), wie soeben gezeigt wurde, modulo \(p\) ganz; da sich somit die beiden Zahlen \(\delta\) und \(\delta^{(0)}\) um die modulo \(p\) ganze Zahl \(\overline{\delta}\) unterscheiden, so sind sie entweder beide ganz oder beide gebrochen modulo \(p\). Aber die reduzierte Zahl
\[\delta^{(0)}=\frac{v_{1}^{(0)}\gamma^{(1)}+\cdots+v_{\lambda}^{(0)}\gamma^{(\lambda)}}{p}\]
mit den absolut ganzen Koeffizienten \(v_{i}^{(0)}\) kann nur dann modulo \(p\) ganz sein, wenn alle ihre Koeffizienten gleich Null sind. Ist dies nämlich nicht der Fall, so ist \(\delta^{(0)}\) nicht absolut ganz, weil \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) ein absolutes Fundamentalsystem ist; also müssen die Koeffizienten der Gleichung für \(\delta^{(0)}\) mindestens \Sp{einen} Nenner haben, und dieser kann wegen der Form von \(\delta^{(0)}\) kein anderer als \(p\) sein. Also ist \(\delta^{(0)}\) nur dann modulo \(p\) ganz, wenn \(\delta^{(0)}=0\), wenn also \(\delta=\overline{\delta}\) ist; und damit ist unser Beweis geführt.

Es ist somit bewiesen, daß man in jedem Körper \(K(\alpha)\) für eine beliebige Primzahl \(p\) ein Fundamentalsystem \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) finden kann. Ist \((\delta^{(1)},\delta^{(2)},\ldots\delta^{(\lambda)})\) wieder irgend ein anderes System modulo \(p\) ganzer Zahlen, so hängt dieses mit dem Fundamentalsysteme \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) durch eine rationale Substitution:
\[\EqKey{or-eq-859-8}\delta^{(i)}=\sum_{k}c_{ik}\gamma^{(k)} \quad (i=1,2,\cdots\lambda) \tag{8}\]
zusammen, deren Koeffizienten jetzt nicht mehr \Sp{absolut} ganze Zahlen zu sein brauchen, wohl aber \Sp{modulo \(p\) ganze} rationale Zahlen sein müssen, weil \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) ein Fundamentalsystem modulo \(p\) ist.

Die Determinante \(|c_{ik}|\) ist also auch eine modulo \(p\) ganze rationale Zahl, und aus der Auflösung der \(\lambda\) Gleichungen \Go{or-eq-859-8}{(8)}
\[\gamma^{(i)}=\sum_{k}c_{ik}'\delta^{(k)}, \quad (i=1,2,\cdots\lambda) \tag{8a}\]
wo die \(c_{ik}'\) wieder die Elemente des reziproken Systems zu \((c_{ik})\) sind, ergibt sich genau wie a. S. 116 der Satz:

IX) Ist \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) irgend ein Fundamentalsystem modulo \(p\), so geht jedes andere Fundamentalsystem für dieselbe Primzahl aus diesem durch eine lineare Substitution mit modulo \(p\) ganzen Koeffizienten
\[\delta^{(i)}=\sum_{k}c_{ik}\gamma^{(k)}\]
hervor, deren Determinante \(|c_{ik}|\) eine Einheit modulo \(p\) ist.

\noindent Aus der Gleichung \Go{or-eq-850-6}{(6)} a. S. 117 ergibt sich genau wie a. a. O. der Satz:

X) Ein System modulo \(p\) ganzer algebraischer Zahlen ist dann und nur dann ein Fundamentalsystem modulo \(p\), wenn seine Diskriminante durch eine möglichst niedrige Potenz dieser \NFolio{HN08}{123}Primzahl teilbar ist; sie ist also der größte gemeinsame Teiler modulo \(p\) der Diskriminanten von allen modulo \(p\) ganzzahligen Systemen \((\delta^{(1)},\delta^{(2)},\ldots\delta^{(\lambda)})\).

\Head{\SecKey{B6-s2}\HeadMark{B6-h864}{§ 2. Die Darstellung der Zahlen des Körpers K(α) für den Bereich von p. Die Zahlen des Bereiches K(p,α)}§ 2. Die Darstellung der Zahlen des Körpers \(K(\alpha)\) für den Bereich von \(p\). Die Zahlen des Bereiches \(K(p,\alpha)\).}
Es sei jetzt
\[\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)} \tag{1}\]
irgend ein Fundamentalsystem von \(K(\alpha)\) für den Bereich von \(p\). Dann gilt der folgende einfache Satz über die Bedingungen für die Teilbarkeit einer Zahl durch eine Potenz von \(p\) mit ganzzahligem Exponenten:

Eine Zahl
\[\EqKey{or-eq-866-2}\gamma=u_{1}\gamma^{(1)}+u_{2}\gamma^{(2)}+\cdots+u_{\lambda}\gamma^{(\lambda)} \tag{2}\]
ist dann und nur dann durch eine ganzzahlige Potenz \(p^{\delta}\) von \(p\) algebraisch teilbar, wenn alle ihre Koeffizienten \(u_{i}\) durch \(p^{\delta}\) teilbar sind.

Soll nämlich \(\gamma=p^{\delta}\overline{\gamma}\) sein, wo \(\overline{\gamma}=\overline{u}_{1}\gamma^{(1)}+\cdots+\overline{u}_{\lambda}\gamma^{(\lambda)}\) modulo \(p\) ganz ist, also ganze Koeffizienten \(\overline{u}_{i}\) hat, so folgt aus der Gleichung:
\[u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}=p^{\delta}(\overline{u}_{1}\gamma^{(1)}+\cdots+\overline{u}_{\lambda}\gamma^{(\lambda)}),\]
daß allgemein \(\overline{u}_{i}\Sic{117}=p^{\delta}\overline{u}_{i}\) sein muß, w. z. b. w. Dieser Beweis gilt auch für Potenzen \(p^{\delta}\) von \(p\) mit negativen Exponenten.

Zwei Zahlen \(\gamma\) und \(\gamma'\) heißen \Sp{modulo \(p^{\delta}\) kongruent}, wenn ihre Differenz \(\gamma-\gamma'\) durch \(p^{\delta}\) algebraisch teilbar ist.

Ist
\[\gamma=u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}, \quad \gamma'=u_{1}'\gamma^{(1)}+\cdots+u_{\lambda}'\gamma^{(\lambda)}, \tag{3}\]
so ist also \(\gamma-\gamma'\) nur dann durch \(p^{\delta}\) teilbar, wenn das gleiche für alle Differenzen \(u_{i}-u_{i}'\) gilt, wenn also die \(\lambda\) Kongruenzen
\[u_{i}\equiv u_{i}' \quad \ModB{\mon{p^{\delta}}} \tag{3a}\]
erfüllt sind.

Eine ganze Zahl:
\[\varepsilon=e_{1}\gamma^{(1)}+e_{2}\gamma^{(2)}+\cdots+e_{\lambda}\gamma^{(\lambda)},\]
deren \(\lambda\) Koeffizienten modulo \(p\) reduzierte ganze Zahlen, also Zahlen der Reihe \(0\), \(1\), \(\ldots\) \(p-1\) sind, soll \Sp{eine modulo \(p\) reduzierte ganze Zahl des Bereiches} \(K(\alpha)\) heißen. Zwei solche reduzierte Zahlen \(\varepsilon\) und
\[\varepsilon'=e_{1}'\gamma^{(1)}+e_{2}'\gamma^{(2)}+\cdots+e_{\lambda}'\gamma^{(\lambda)}\]
sind nur dann modulo \(p\) kongruent, wenn sie gleich sind, weil jede Kongruenz \(e_{i}\equiv e_{i}' \ModB{\mon{p}}\) nur erfüllt ist, wenn \(e_{i}=e_{i}'\) ist. Da jede der Zahlen \(e_{i}\) unabhängig von den anderen die Werte \(0\), \(1\), \(\ldots\) \(p-1\) \NFolio{HN08}{124}annehmen kann, so gibt es genau \(p^{\lambda}\) verschiedene modulo \(p\) reduzierte ganze Zahlen.

Jede modulo \(p\) ganze algebraische Zahl ist einer und nur einer reduzierten Zahl modulo \(p\) kongruent.

Ist nämlich \(\gamma=u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}\), wo die \(u_{i}\) modulo \(p\) ganze rationale Zahlen sind, so besteht ja für jeden Koeffizienten \(u_{i}\) eine Gleichung:
\[u_{i}=e_{i}^{(0)}+pu_{i}', \quad (i=1,2,\cdots\lambda)\]
wo \(e_{i}^{(0)}\) eine der Zahlen \(0\), \(1\), \(\ldots\) \(p-1\), und \(u_{i}'\) modulo \(p\) ganz ist. Also ergibt sich durch Multiplikation dieser Gleichungen mit \(\gamma^{(i)}\) und Addition aller \(\lambda\) Gleichungen:
\[u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}=e_{1}^{(0)}\gamma^{(1)}+\cdots+e_{\lambda}^{(0)}\gamma^{(\lambda)}+p(u_{1}'\gamma^{(1)}+\cdots+u_{\lambda}'p\Sic{118})\]
oder
\[\EqKey{or-eq-872-4}\gamma=\varepsilon^{(0)}+p\gamma', \tag{4}\]
wo
\[\varepsilon^{(0)}=\sum_{i}e_{i}^{(0)}\gamma^{(i)}\]
eine eindeutig bestimmte reduzierte und \(\gamma'\) eine modulo \(p\) ganze Zahl ist.

Mit Hilfe dieses Resultates leite ich nun eine Darstellung der modulo \(p\) ganzen algebraischen Zahlen her, welche eine direkte Verallgemeinerung der in \Go{or-eq-866-2}{(2)} a. S. 5 gegebenen Darstellung aller ganzen rationalen Zahlen im \(p\)-adischen Zahlensysteme ist.

Stellt man nämlich jetzt \(\gamma'\) in \Go{or-eq-872-4}{(4)} in derselben Weise dar, wie vorher \(\gamma\) und fährt so fort, so erhält man eine Reihe von Gleichungen:
\[\EqKey{or-eq-874-4a}\begin{aligned}\gamma'&=\varepsilon^{(1)}+p\gamma'',\\ \gamma''&=\varepsilon^{(2)}+p\gamma''',\\ \vdots&\\ \gamma^{(\nu)}&=\varepsilon^{(\nu)}+p\gamma^{(\nu+1)}.\end{aligned} \tag{4a}\]
Multipliziert man nun die Gleichungen \Go{or-eq-872-4}{(4)} und \Go{or-eq-874-4a}{(4a)} der Reihe nach mit \(1\), \(p\), \(p^{2}\ldots p^{\nu}\), addiert sie und läßt die sich auf beiden Seiten forthebenden Glieder fort, so ergibt sich für jedes beliebige \(\nu\) eine Gleichung:
\[\gamma=\varepsilon^{(0)}+p\varepsilon^{(1)}+p^{2}\varepsilon^{(2)}+\cdots+p^{\nu}\varepsilon^{(\nu)}+p^{\nu+1}\gamma^{(\nu+1)}, \tag{5}\]
wo die Koeffizienten \(\varepsilon^{(0)}\), \(\varepsilon^{(1)}\ldots\) eindeutig bestimmte reduzierte Zahlen sind, und \(\gamma^{(\nu+1)}\) eine modulo \(p\) ganze algebraische Zahl bedeutet.

Eine beliebige modulo \(p\) ganze algebraische Zahl \(\gamma\) ist also für jede noch so hohe Potenz \(p^{\nu+1}\) von \(p\) einer Zahl
\[\varepsilon^{(0)}+\varepsilon^{(1)}p+\varepsilon^{(2)}p^{2}+\cdots+\varepsilon^{(\nu)}p^{\nu}\]
kongruent, deren Koeffizienten \(\varepsilon^{(i)}\) eindeutig bestimmte reduzierte Zahlen von \(K(\alpha)\) sind.

\NFolio{HN08}{125}Da jede gebrochene Zahl \(\delta=\frac{\gamma}{p^{\varrho}}\) ist, wo \(\gamma\) algebraisch ganz ist, so erhält man für jede gebrochene Zahl ohne weiteres eine Gleichung:
\[\delta=\frac{\varepsilon^{(-\varrho)}}{p^{\varrho}}+\frac{\varepsilon^{-(\varrho-1)}}{p^{\varrho-1}}+\cdots+\frac{\varepsilon^{(-1)}}{p}+\varepsilon^{(0)}+\cdots+\varepsilon^{(\nu)}p^{\nu}+\gamma^{(\nu+1)}p^{\nu+1}. \tag{5a}\]
Also ergibt sich der folgende Satz:

Jede Zahl von \(K(\alpha)\) ist für eine beliebig hohe Potenz \(p^{\nu+1}\) von \(p\) als Modul einer Reihe
\[\varepsilon^{(r)}p^{r}+\varepsilon^{(r+1)}p^{r+1}+\cdots+\varepsilon^{(\nu)}p^{\nu}\]
kongruent, deren Koeffizienten eindeutig bestimmte reduzierte Zahlen von \(K(\alpha)\) sind, und diese Reihe beginnt dann und nur dann mit einer endlichen Anzahl negativer Potenzen von \(p\), wenn die zu untersuchende Zahl modulo \(p\) gebrochen ist.

\noindent Entwickelt man die \(\lambda\) rationalen Koeffizienten \(u_{i}\) einer Zahl von \(K(\alpha)\):
\[\gamma=u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}, \tag{6}\]
nach Potenzen von \(p\), so daß also:
\[\EqKey{or-eq-878-6a}u_{i}=e_{i}^{(r)}p^{r}+e_{i}^{(r+1)}p^{r+1}+\cdots \quad (p) \quad (i=1,2,\cdots\lambda) \tag{6a}\]
ist, und faßt dann die mit denselben Potenzen \(p^{r}\), \(p^{r+1}\ldots\) von \(p\) multiplizierten Glieder zusammen, so erhält man eine Reihe:
\[\EqKey{or-eq-878-7}\varepsilon^{(r)}p^{r}+\varepsilon^{(r+1)}p^{r+1}+\cdots+\varepsilon^{(\nu)}p^{\nu}+\cdots \tag{7}\]
mit eindeutig bestimmten modulo \(p\) reduzierten Koeffizienten, welche im allgemeinen ins Unendliche fortgeht, und man erkennt sofort, daß für jede Potenz \(p^{\nu+1}\) von \(p\)
\[\EqKey{or-eq-878-7a}\gamma\equiv\varepsilon^{(r)}p^{r}+\varepsilon^{(r+1)}p^{r+1}+\cdots+\varepsilon^{(\nu)}p^{\nu} \quad \ModB{\mon{p^{\nu+1}}} \tag{7a}\]
ist, wo auf der rechten Seite derjenige Teil unserer Reihe \Go{or-eq-878-7}{(7)} steht, welchen man bei Fortlassung aller mit \(p^{\nu+1}\), \(p^{\nu+2}\), \(\ldots\) multiplizierten Glieder erhält.

Da die Koeffizienten \(u_{i}\) von \(\gamma\) rationale Zahlen sind, so ergeben ihre Entwicklungen \Go{or-eq-878-6a}{(6a)}, lauter rein oder gemischt periodische \(p\)-adische Reihen. Hieraus folgt leicht, daß auch die modulo \(p\) reduzierten algebraischen Zahlen \(\varepsilon^{(r)}\), \(\varepsilon^{(r+1)}\), \(\ldots\) eine reine oder gemischt periodische Reihe ergeben. Jede algebraische Zahl \(\gamma\) von \(K(\alpha)\) steht also zu einer einzigen solchen periodischen Reihe in der durch die Kongruenzen \Go{or-eq-878-7a}{(7a)} angegebenen Beziehung, und umgekehrt würde man sich sehr leicht überzeugen, daß durch jede periodische Reihe
\[\varepsilon^{(r)}p^{r}+\varepsilon^{(r+1)}p^{r+1}+\cdots\] \NFolio{HN08}{126}eine algebraische Zahl des Bereiches \(K(\alpha)\) eindeutig bestimmt wird, für welche die Kongruenzen \Go{or-eq-878-7a}{(7a)} in bezug auf jede noch so hohe Potenz \(p^{\nu+1}\) von \(p\) als Modul erfüllt sind.

Von dieser Tatsache ausgehend, erweiterten wir im zweiten Kapitel den Bereich \(K(1)\) der \Sp{rationalen} Zahlen in der Weise, daß wir die Gesamtheit aller Reihen:
\[e^{(r)}p^{r}+e^{(r+1)}p^{r+1}+\cdots\]
mit modulo \(p\) reduzierten ganzen \Sp{rationalen} Koeffizienten \(e^{(i)}\) als sog. \(p\)-adische Zahlen, d. h. Zahlgrößen eines größeren Bereiches \(K(p)\) definierten, für diese den Begriff der Gleichheit zweier Zahlgrößen definierten und auf Grund dieser Definition die elementaren Rechenoperationen einwandsfrei und so definierten, daß sie für den engeren Bereich \(K(1)\) der rationalen Zahlen gültig bleiben.

Genau in derselben Weise will ich nun den Bereich \(K(\alpha)\) der rationalen Funktionen von \(\alpha\) erweitern: Es sei \(\alpha\) wie vorher eine algebraische Zahl \(\lambda^{\text{ter}}\) Ordnung, \(K(\alpha)\) der durch \(\alpha\) konstituierte Körper, \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) ein ein- für allemal fest gewähltes Fundamentalsystem modulo \(p\); es werde durch
\[\varepsilon=e_{1}\gamma^{(1)}+e_{2}\gamma^{(2)}+\cdots+e_{\lambda}\gamma^{(\lambda)} \quad (e_{i}=0,1,\cdots p-1)\]
allgemein jede modulo \(p\) reduzierte algebraische Zahl bezeichnet. Ich betrachte dann den Bereich aller Zahlgrößen:
\[\EqKey{or-eq-881-8}\gamma=\varepsilon^{(r)}p^{r}+\varepsilon^{(r+1)}p^{r+1}+\cdots, \tag{8}\]
deren Koeffizienten \(\varepsilon^{(i)}\) modulo \(p\) reduzierte Zahlen von \(K(\alpha)\) sind, welche nach einem gegebenen Bildungsgesetze beliebig weit berechnet werden können. Die Gesamtheit aller dieser Zahlgrößen nenne ich \Sp{die \(p\)-adischen algebraischen Zahlen des Körpers} \(K(\alpha)\) oder kürzer \Sp{die Zahlen des Körpers \(K(p,\alpha)\)}. Diese algebraischen \(p\)-adischen Zahlen unterscheiden sich von den im zweiten Kapitel allein betrachteten rationalen \(p\)-adischen Zahlen
\[e^{(r)}p^{r}+e^{(r+1)}p^{r+1}+\cdots \quad (e^{(k)}=0,1,\cdots p-1)\]
allein dadurch, daß bei jenen die Koeffizienten \(e^{(k)}\) wohl definierte modulo \(p\) reduzierte ganze \Sp{rationale} Zahlen waren, während die jetzt auftretenden Koeffizienten \(\varepsilon^{(k)}\) wohl definierte modulo \(p\) reduzierte ganze \Sp{algebraische} Zahlen des Körpers \(K(\alpha)\) sind. Es wird sich aber zeigen, daß alle für die rationalen \(p\)-adischen Zahlen geltenden Rechnungsgesetze für die algebraischen \(p\)-adischen Zahlen unverändert gültig bleiben.

Eine \(p\)-adische algebraische Zahl \(\gamma\) heißt \Sp{gebrochen} oder \Sp{ganz}, je nachdem ihre Entwicklung \Go{or-eq-881-8}{(8)} mit einer negativen Potenz von \(p\) beginnt oder nicht. Der Einfachheit wegen betrachte ich im folgenden zunächst nur ganze Zahlen
\NFolio{HN08}{127}\[\gamma=\varepsilon^{(0)}+\varepsilon^{(1)}p+\varepsilon^{(2)}p^{2}+\cdots+\varepsilon^{(k)}p^{k}+\cdots \quad (p),\]
von deren Anfangskoeffizienten \(\varepsilon^{(0)}\), \(\varepsilon^{(1)}\), \(\ldots\) auch gewisse Null sein können; ich bemerke aber, daß alle Definitionen und Sätze wörtlich ebenso für modulo \(p\) gebrochene Zahlen gelten. Ich schreibe diese Zahlgrößen abgekürzt in der Form:
\[\gamma=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots \tag{8a}\]
und nenne wieder die reduzierten algebraischen Zahlen \(\varepsilon^{(0)}\), \(\varepsilon^{(1)}\), \(\ldots\) die \Sp{Ziffern} der Zahl \(\gamma\). Die gebrochenen Zahlen:
\[\delta=\varepsilon^{(-\varrho)}\ldots\varepsilon^{(-1)}\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots, \tag{8b}\]
unterscheiden sich nur dadurch von den ganzen \(p\)-adischen Zahlen, daß vor dem Komma noch mehr als eine Ziffer steht.

Ich nenne die gewöhnliche algebraische Zahl des Bereiches \(K(\alpha)\):
\[\gamma^{(k)}=\varepsilon^{(0)}+\varepsilon^{(1)}p+\cdots+\varepsilon^{(k)}p^{k}=\varepsilon^{(0)},\varepsilon^{(1)}\cdots\varepsilon^{(k)},\]
welche aus der \(p\)-adischen Zahl \(\gamma\) entsteht, wenn man alle durch \(p^{k+1}\) teilbaren Glieder fortläßt, den \(k^{\text{ten}}\) \Sp{Näherungswert von \(\gamma\)}. Diese Näherungswerte:
\[\gamma^{(0)}=\varepsilon^{(0)}, \quad \gamma^{(1)}=\varepsilon^{(0)},\varepsilon^{(1)}, \quad \gamma^{(2)}=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)},\cdots \tag{9}\]
bilden dann eine eindeutig bestimmte Reihe von wohldefinierten ganzen algebraischen Zahlen des Bereiches \(K(\alpha)\), für welche allgemein
\[\gamma^{(k)}=\gamma^{(k-1)}+\varepsilon^{(k)}p^{k}\]
oder
\[\gamma^{(k)}\equiv\gamma^{(k-1)} \quad \ModB{\mon{p^{k}}} \tag{9a}\]
ist. Ist \(\delta=\varepsilon^{(-r)}\ldots\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots\) eine gebrochene Zahl, so besitzt sie auch von Null verschiedene Näherungswerte negativer Ordnung:
\[\delta^{(-r)}=\frac{\varepsilon^{(-r)}}{p^{r}}, \quad \delta^{-(r-1)}=\frac{\varepsilon^{-(r)}}{p^{r}}\Sic{119}+\frac{\varepsilon^{-(r-1)}}{p^{r-1}},\cdots, \tag{9b}\]
und man erkennt sofort die Richtigkeit des Satzes:

Eine \(p\)-adische algebraische Zahl ist gebrochen oder ganz, je nachdem alle ihre Näherungswerte gebrochene oder ganze Zahlen des Bereiches \(K(\alpha)\) sind.

Zwei Zahlen des Bereiches \(K(p,\alpha)\)
\[\gamma=\varepsilon^{(0)},\varepsilon^{(1)}\ldots\varepsilon^{(k)}\varepsilon^{(k+1)}\ldots; \quad \gamma'=\varepsilon^{(0)},\varepsilon^{(1)}\ldots\varepsilon^{(k)}\overline{\varepsilon}^{(k+1)}\ldots\]
heißen \Sp{kongruent modulo \(p^{k+1}\)}, wenn ihre \(k^{\text{ten}}\) Näherungswerte \(\gamma^{(k)}\) und \(\gamma'^{(k)}\) noch gleich sind, während \(\gamma^{(k+1)}\) und \(\gamma'^{(k+1)}\) schon verschieden sein können. Dies ist dann und nur dann der Fall, wenn die Ziffern \(\varepsilon^{(0)}\), \(\varepsilon^{(1)}\), \(\ldots\) bis \(\varepsilon^{(k)}\) in beiden Zahlen dieselben sind.

\NFolio{HN08}{128}Zwei Zahlen \(\gamma\) und \(\gamma'\) des Bereiches \(K(p,\alpha)\) sollen \Sp{gleich für den Bereich von \(p\)} heißen, wenn ihre Näherungswerte
\[\gamma^{(0)},\gamma^{(1)},\gamma^{(2)},\ldots; \quad \gamma'^{(0)},\gamma'^{(1)},\gamma'^{(2)},\ldots\]
von genügend hoher Ordnung für jede noch so hohe Potenz von \(p\) als Modul kongruent sind, und dies ist wieder offenbar nur dann der Fall, wenn ihre Entwicklungskoeffizienten \(\varepsilon^{(r)}\) und \(\varepsilon'^{(r)}\) für jeden Index \(r\) gleich sind. Eine Zahl \(\gamma\) ist speziell gleich Null wenn ihre Näherungswerte \(\gamma^{(r)}\) durch jede noch so hohe Potenz von \(p\) teilbar sind, falls man nur den Index \(r\) groß genug wählt.

Bei dieser Definition der Gleichheit kann eine Zahl \(\gamma=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots\) mit den Näherungswerten \(\gamma^{(0)}\), \(\gamma^{(1)}\), \(\ldots\) auch als der Grenzwert ihrer Näherungswerte, d. h. durch die Gleichung:
\[\gamma=\lim_{k=\infty}\gamma^{(k)} \quad (p)\]
definiert werden.

Wir werden mitunter von der Beschränkung absehen, daß die Ziffern \(\varepsilon^{(i)}\) modulo \(p\) \Sp{reduzierte} ganze Zahlen sind, und auch Zahlen
\[\gamma=\overline{\varepsilon}^{(0)}+\overline{\varepsilon}^{(1)}p+\cdots\]
in den Kreis unserer Betrachtung ziehen, deren Koeffizienten beliebige, aber wohldefinierte modulo \(p\) ganze Zahlen des Bereiches \(K(\alpha)\) sind. Durch die a. S. 21 flgde. angewandten Methoden beweist man dann auch hier die Richtigkeit des Satzes:

Jede nicht reduzierte Zahl ist einer eindeutig bestimmten reduzierten Zahl für den Bereich von \(p\) gleich.

Ebenso wie innerhalb des Bereiches \(K(p)\) definieren wir auch hier die Summe, die Differenz und das Produkt zweier \(p\)-adischen algebraischen Zahlen
\[\gamma=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots \quad \delta=\delta^{(0)},\delta^{(1)}\delta^{(2)}\Sic{120}\ldots \quad (p)\]
durch die Gleichungen:
\[\begin{aligned}\gamma\pm\delta&=\lim_{k=\infty}(\gamma^{(k)}\pm\delta^{(k)})\\ \gamma\delta&=\lim_{k=\infty}(\gamma^{(k)}\delta^{(k)})\end{aligned} \quad (p), \tag{10}\]
und wir beweisen, wie a. a. O. a. S. 24 flgde., daß jede dieser drei elementaren Operationen zu einer eindeutig bestimmten \(p\)-adischen Zahl hinführt.

In der Tat ergibt sich aus diesen Definitionen, daß sich die Summe, die Differenz und das Produkt zweier Zahlen des Bereiches \(K(p,\alpha)\)
\[\gamma=\varepsilon^{(0)}+\varepsilon^{(1)}p+\varepsilon^{(2)}p^{2}+\cdots; \quad \delta=\delta^{(0)}+\delta^{(1)}p\Sic{121}+\cdots \quad (p)\] \NFolio{HN08}{129}in ihrer nicht reduzierten Form folgendermaßen darstellt:
\[\begin{aligned}\gamma\pm\delta&=(\varepsilon^{(0)}\pm\xi^{(0)})+p(\varepsilon^{(1)}\pm\xi^{(1)})+\cdots\\ \gamma\delta&=\varepsilon^{(0)}\xi^{(0)}+p(\varepsilon^{(0)}\xi^{(1)}+\varepsilon^{(1)}\xi^{(0)})+\cdots,\end{aligned}\]
aus denen sich ihre reduzierte Form eindeutig bestimmt.

\Head{\SecKey{B6-s3}\HeadMark{B6-h892}{§ 3. Der Körper K(p,α), dessen Grundgleichung für den Bereich von p unzerlegbar ist}§ 3. Der Körper \(K(p,\alpha)\), dessen Grundgleichung für den Bereich von \(p\) unzerlegbar ist.}
Für die eingehendere Untersuchung der \(p\)-adischen algebraischen Zahlen, zu der ich jetzt übergehe, ist die folgende andere Darstellung derselben von besonderer Wichtigkeit: Im vorigen Paragraphen zeigte ich, daß alle \(p\)-adischen algebraischen Zahlen in der Form:
\[\EqKey{or-eq-893-1}\gamma=u_{1}\gamma^{(1)}+u_{2}\gamma^{(2)}+\cdots+u_{\lambda}\gamma^{(\lambda)} \quad (p) \tag{1}\]
darstellbar sind, wo \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) die Elemente eines Fundamentalsystems für den Körper \(K(\alpha)\), und die Koeffizienten \(u_{i}\) beliebige rationale \(p\)-adische Zahlen sind. Da nun jede der \(\lambda\) algebraischen Zahlen \(\gamma^{(i)}\) eine rationale Funktion von \(\alpha\) mit gewöhnlichen rationalen Koeffizienten ist, so sieht man, daß jede \(p\)-adische Zahl des Bereiches in der Form:
\[\EqKey{or-eq-893-2}\gamma=\varphi(\alpha) \tag{2}\]
darstellbar ist, wo \(\varphi(\alpha)\) eine rationale Funktion von \(\alpha\) mit rationalen \Sp{\(p\)-adischen} Koeffizienten bedeutet. Aber auch umgekehrt ist jede solche rationale Funktion, deren Nenner von Null verschieden ist, wie ich a. S. 133 zeigen werde, gleich einer \(p\)-adischen Zahl \Go{or-eq-893-1}{(1)}. Da somit die Untersuchung der Zahlen \Go{or-eq-893-2}{(2)} mit derjenigen der \(p\)-adischen algebraischen Zahlen \Go{or-eq-893-1}{(1)} völlig zusammenfällt, so will ich bei den weiteren Betrachtungen von der Darstellung \Go{or-eq-893-2}{(2)} der Zahlen des Bereiches \(K(p,\alpha)\) ausgehen.

Diese Untersuchung der \(p\)-adischen algebraischen Zahlen \Go{or-eq-893-2}{(2)} des Bereiches \(K(p,\alpha)\), d. h. der rationalen Funktionen von \(\alpha\) mit \(p\)-\Sp{adischen} Koeffizienten führt nun im wesentlichen zu denselben Resultaten, wie die im fünften Kapitel durchgeführte Untersuchung der algebraischen Zahlen des Körpers \(K(\alpha)\), d. h. der rationalen Funktionen von \(\alpha\) mit gewöhnlichen \Sp{rationalen} Koeffizienten. Der einzige, aber allerdings sehr wichtige Unterschied besteht darin, daß wir a. a. O. von vornherein die Grundgleichung für \(\alpha\):
\[\EqKey{or-eq-894-3}f(x)=x^{\lambda}+a_{1}x^{\lambda-1}+\cdots+a_{\lambda}=0 \tag{3}\]
im Bereiche \(K(1)\) der rationalen Zahlen irreduktibel annahmen; denn hieraus folgt ja im allgemeinen noch keineswegs, daß diese Gleichung auch für den größeren Bereich \(K(p)\) der \(p\)-adischen Zahlen ebenfalls \NFolio{HN08}{130}unzerlegbar sein muß. Auch dieser Unterschied fällt aber fort, wenn wir voraussetzen können, daß \(f(x)\) nicht bloß innerhalb des Körpers \(K(1)\), sondern auch innerhalb des Körpers \(K(p)\) nicht in Faktoren niedrigeren Grades zerlegt werden kann.

Wir können und wollen für die weitere Untersuchung diese Annahme machen, denn einmal sind wir nach den Ergebnissen des vierten Kapitels mstande\Sic{122}, zu entscheiden, ob eine vorgelegte Funktion \(f(x)\) innerhalb \(K(p)\) irreduktibel ist oder nicht, und zweitens wird sich zeigen, daß alle später zur Untersuchung gelangenden Grundgleichungen \Go{or-eq-894-3}{(3)} wirklich auch für den Bereich von \(p\) unzerlegbar sind.

Es sei also jetzt die Grundgleichung \Go{or-eq-894-3}{(3)} auch für den Bereich von \(p\) irreduktibel; \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\lambda}\) seien wieder ihre Wurzeln, und \(\alpha\) bezeichne irgend eine unter ihnen. Der Grund, warum nun alle Sätze über die Zahlen des Körpers \(K(p,\alpha)\) mit den entsprechenden für den Körper \(K(\alpha)\) übereinstimmen, ist der, daß unter der soeben gemachten Voraussetzung auch für den Bereich \(K(p,\alpha)\) der Fundamentalsatz besteht:

Eine Wurzel \(\alpha\) der irreduktiblen Gleichung \Go{or-eq-894-3}{(3)} genügt dann und nur dann für den Bereich von \(p\) einer anderen Gleichung:
\[\EqKey{or-eq-897-4}g(x)=g_{0}x^{m}+g_{1}x^{m-1}+\cdots+g_{m}=0 \quad (p), \tag{4}\]
deren Koeffizienten rationale \(p\)-adische Zahlen sind, wenn ihre linke Seite für den Bereich von \(p\) durch \(f(x)\) teilbar, wenn also
\[g(x)=f(x)h(x) \quad (p)\]
ist.

Hier werde aber noch einmal darauf aufmerksam gemacht, daß die Aussage, \(\alpha\) sei \Sp{für den Bereich von \(p\)} eine Wurzel der Gleichung \Go{or-eq-897-4}{(4)} mit \(p\)-adischen Koeffizienten, etwas völlig anderes bedeutet als die, daß \(\alpha\) \Sp{der Größe nach} einer Gleichung mit rationalen Koeffizienten genügt; nach der a. S. 128 oben angegebenen Definition ist nämlich
\[g(\alpha)=0, \quad (p)\]
wenn die Näherungswerte genügend hoher Ordnung von \(g(\alpha)\) durch jede noch so hohe Potenz von \(p\) \Sp{algebraisch} teilbar sind.

Der Beweis dieses Satzes ist sehr einfach; angenommen \(g(x)\) wäre durch \(f(x)\) nicht teilbar, so sind die beiden Funktionen \(f(x)\) und \(g(x)\) wegen der Irreduktibilität von \(f(x)\) teilerfremd; man kann also durch das Euklidische Verfahren zwei Multiplikatoren \(f_{1}(x)\) und \(g_{1}(x)\) so bestimmen, daß
\[f(x)f_{1}(x)+g(x)g_{1}(x)=1 \quad (p)\]
ist. Setzt man aber in dieser Gleichung \(x=\alpha\), so würde sich \(0=1\) ergeben; da unsere letzte Annahme somit auf einen Widerspruch führt, so ist der Satz bewiesen. Hieraus folgen sofort die beiden Sätze:

\NFolio{HN08}{131}Eine Gleichung:
\[\EqKey{or-eq-900-5}g(\alpha_{1})=0 \quad (p) \tag{5}\]
mit rationalen \(p\)-adischen Koeffizienten bleibt richtig, wenn man \(\alpha_{1}\) der Reihe nach durch die konjugierten Zahlen \(\alpha_{2}\), \(\ldots\) \(\alpha_{\lambda}\) ersetzt.

Eine Gleichung von niedrigerem als dem \(\lambda^{\text{ten}}\) Grade:
\[g(x)=g_{1}x^{\lambda-1}+\cdots+g_{\lambda}=0 \quad (p)\]
mit \(p\)-adischen Koeffizienten kann nur dann die Wurzel \(x=\alpha\) haben, wenn alle Koeffizienten \(g_{i}\) für den Bereich von \(p\) gleich Null sind.

Ich betrachte nun die Gesamtheit aller rationalen Funktionen von \(\alpha\)
\[\beta=\varphi(\alpha) \quad (p) \tag{6}\]
mit beliebigen \(p\)-adischen Koeffizienten und zeige, daß für sie wörtlich dieselben Gesetze bestehen wie für den Körper \(K(\alpha)\) der rationalen Funktionen von \(\alpha\) mit gewöhnlichen rationalen Koeffizienten.

Zu jeder Zahl \(\beta_{1}=\varphi(\alpha_{1})\) gehören die \(\lambda\) konjugierten Zahlen \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) \(\beta_{\lambda}\), wo allgemein:
\[\beta_{i}=\varphi(\alpha_{i}) \quad (p) \tag{6a}\]
ist, und diese genügen der Gleichung \(\lambda^{\text{ten}}\) Grades:
\[g(y)=(y-\beta_{1})(y-\beta_{2})\cdots(y-\beta_{\lambda})=y^{\lambda}+b_{1}y^{\lambda-1}+\cdots+b_{\lambda}=0 \quad (p), \tag{6b}\]
deren Koeffizienten als symmetrische Funktionen von \((\alpha_{1},\alpha_{2},\ldots\alpha_{\lambda})\) mit rationalen \(p\)-adischen Koeffizienten offenbar ebenfalls rationale \(p\)-adische Zahlen sind (vgl. S. 98 oben).

Die linke Seite \(g(y)\) dieser Gleichung ist für den Bereich der rationalen \(p\)-adischen Zahlen entweder selbst irreduktibel oder sie ist eine Potenz einer irreduktiblen Funktion desselben Bereiches. Zerfällt nämlich \(g(y)\) in mehrere Faktoren, wovon man sich nach dem soeben erwähnten Satze a. S. 68 oben durch eine endliche Anzahl von Versuchen überzeugen kann, und ist \(g_{1}(y)\) etwa derjenige unter den irreduktiblen Faktoren, welcher für \(y=\beta_{1}=\varphi(\alpha_{1})\) für den Bereich von \(p\) gleich Null wird, so folgt aus dem soeben bewiesenen Satze \Go{or-eq-900-5}{(5)}, daß die Gleichung \(g_{1}(\beta_{1})=g_{1}(\varphi(\alpha_{1}))=0\) richtig bleibt, wenn man in ihr \(\alpha_{1}\) durch \(\alpha_{2}\), \(\ldots\) \(\alpha_{\lambda}\) ersetzt; die irreduktible Funktion \(g_{1}(y)\) besitzt also jede der Wurzeln \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) \(\beta_{\lambda}\), und da dasselbe für alle irreduktiblen Faktoren gilt, so sind diese sämtlich gleich, d. h. es ist
\[\EqKey{or-eq-904-6c}g(y)=(g_{1}(y))^{\nu} \quad (p), \tag{6c}\]
wo \(g_{1}(y)\) eine für den Bereich von \(p\) irreduktible Funktion des \(\mu^{\text{ten}}\) Grades und \(\mu\nu=\lambda\) ist.

\NFolio{HN08}{132}Eine \(p\)-adische Zahlgröße \(\beta=\varphi(\alpha)\) heißt wieder \Sp{algebraisch ganz}, wenn die Koeffizienten der Gleichung \(g(y)=0\) oder, was dasselbe ist, die Koeffizienten der irreduktiblen Gleichung \(g_{1}(y)=0\) in \Go{or-eq-904-6c}{(6c)}, der \(\beta\) nebst ihren konjugierten genügt, \Sp{ganze} \(p\)-adische Zahlen sind. Ist speziell \(\beta\) eine modulo \(p\) ganze Zahl des Bereiches \(K(\alpha)\), (vgl. S. 119 (III)), so ist sie offenbar auch nach der hier aufgestellten Definition algebraisch ganz. Endlich ergibt sich durch die a. S. 99 ausgeführten Betrachtungen, daß die Summe, die Differenz und das Produkt von algebraisch ganzen Zahlen wieder algebraisch ganz ist.

Man kann auch hier alle ganzen algebraischen Zahlgrößen durch ein Fundamentalsystem darstellen. Ist nämlich wieder
\[\EqKey{or-eq-906-7}\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)} \tag{7}\]
ein Fundamentalsystem modulo \(p\) für die ganzen algebraischen Zahlen des Bereiches \(K(\alpha)\), so sind diese ja auch nach der soeben gegebenen Definition algebraisch ganz, und daher ist auch jede Zahl
\[u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}\]
algebraisch ganz, wenn ihre Koeffizienten \(u_{i}\) ganze rationale \(p\)-adische Zahlen sind. Andererseits zeigt man genau ebenso, wie a. S. 121 Mitte, daß eine Zahlgröße:
\[\frac{v_{1}\gamma^{(1)}+\cdots+v_{\lambda}\gamma^{(\lambda)}}{p}\]
mit ganzen \(p\)-adischen Koeffizienten \(v_{i}\) nur dann algebraisch ganz sein kann, wenn alle Koeffizienten \(v_{i}\) durch \(p\) teilbar sind, und damit ist unsere Behauptung bewiesen.

Ebenso beweist man genau, wie a. S. 122 unten, daß ein System \((\delta^{(1)},\delta^{(2)},\ldots\delta^{(\lambda)})\) von \(\lambda\) ganzen \(p\)-adischen Zahlen des Bereiches \(K(p,\alpha)\) dann und nur dann ein Fundamentalsystem ist, wenn die Determinante \(|c_{ik}|\) der ganzzahligen Substitution
\[\delta^{(i)}=\sum_{k}c_{ik}\gamma^{(k)} \quad (p) \quad (i=1,2,\cdots\lambda)\]
durch welche das System \((\delta^{(i)})\) mit dem Fundamentalsystem \((\gamma^{(i)})\) zusammenhängt, eine Einheit für den Bereich von \(p\) ist.

Es sei nun \(\beta=\varphi(\alpha)\) irgend eine rationale Funktion von \(\alpha\) mit Koeffizienten des Bereiches \(K(p)\). Ist dann \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) das oben in \Go{or-eq-906-7}{(7)} eingeführte Fundamentalsystem, so ist nach dem soeben geführten Beweise die Größe \(\beta\) durch dieses in der Form:
\[\beta=u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}\]
darstellbar, wo die Koeffizienten
\[u_{i}=e_{i}^{(r)}p^{r}+e_{i}^{(r+1)}p^{r+1}+\cdots \quad (i=1,2,\cdots\lambda)\] \NFolio{HN08}{133}ganze oder gebrochene Zahlen von \(K(p)\) sind, und \(r\) die niedrigste Ordnungszahl der \(\lambda\) Koeffizienten \(u_{i}\) ist. Setzt man diese Werte ein und faßt die mit \(p^{r}\), \(p^{r+1}\), \(\ldots\) multiplizierten Glieder zusammen, so ergibt sich für \(\beta\) die Darstellung:
\[\EqKey{or-eq-908-8}\beta=\varepsilon^{(r)}p^{r}+\varepsilon^{(r+1)}p^{r+1}+\cdots \quad (p), \tag{8}\]
wo die Koeffizienten \(\varepsilon^{(r)}\), \(\varepsilon^{(r+1)}\ldots\) eindeutig bestimmte modulo \(p\) reduzierte Zahlen sind. Jede rationale Funktion \(\beta=\varphi(\alpha)\) läßt sich also nach Potenzen von \(p\) so entwickeln, daß die Koeffizienten modulo \(p\) reduzierte Zahlen von \(K(\alpha)\) sind. Jede solche rationale Funktion von \(\alpha\) mit \(p\)-adischen Koeffizienten ist also einer eindeutig bestimmten \(p\)-adischen algebraischen Zahl \(\sum\varepsilon^{(i)}p^{i}\) gleich.

Umgekehrt ist aber, wie a. S. 129 bei \Go{or-eq-893-1}{(1)} bewiesen wurde, jede \(p\)-adische algebraische Zahl \(\sum\varepsilon^{(i)}p^{i}\) des Bereiches \(K(p,\alpha)\) einer rationalen Funktion \(\varphi(\alpha)\) von \(\alpha\) mit rationalen \(p\)-adischen Koeffizienten gleich. Also ergibt sich der bereits a. S. 129 angekündigte Satz:

Der Körper \(K(p,\alpha)\) aller \(p\)-adischen algebraischen Zahlen \(\sum\varepsilon^{(k)}p^{k}\) ist mit der Gesamtheit \(\beta=\varphi(\alpha)\) aller rationalen Funktionen von \(\alpha\) mit rationalen \(p\)-adischen Koeffizienten identisch.

\noindent Der Bereich \(K(\alpha)\) aller rationalen Funktionen von \(\alpha\) mit rationalen Zahlkoeffizienten des Bereiches \(K(1)\) bildet einen Teilbereich von \(K(p,\alpha)\), nämlich denjenigen, bei welchem alle Zahlkoeffizienten periodisch sind.

Beachtet man ferner, daß die Gleichung \Go{or-eq-908-8}{(8)} für \(\beta\) richtig bleibt, wenn man in ihr \(\alpha\) der Reihe nach durch \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\lambda}\) ersetzt, und daß bei diesen Substitutionen \(\beta\) und die \(\varepsilon^{(k)}\) bzw. durch die konjugierten Zahlen \(\beta_{1}\), \(\ldots\) \(\beta_{\lambda}\) und \(\varepsilon_{1}^{(k)}\), \(\ldots\) \(\varepsilon_{\lambda}^{(k)}\) ersetzt werden, so ergibt sich schließlich das Resultat:

Ist \(\beta=\varphi(\alpha)\) irgend eine rationale Funktion von \(\alpha\), deren Koeffizienten rationale \(p\)-adische Zahlen sind, so lassen sich die \(\lambda\) konjugierten Zahlen \(\beta_{i}\) in einen Zyklus konjugierter Reihen:
\[\beta_{i}=\varepsilon_{i}^{(r)}p^{r}+\varepsilon_{i}^{(r+1)}p^{r+1}+\cdots \quad (i=1,2,\cdots\lambda) \tag{9}\]
entwickeln, welche nach ganzen Potenzen von \(p\) fortschreiten und deren Koeffizienten eindeutig bestimmte modulo \(p\) reduzierte Zahlen von \(K(\alpha)\Sic{123}\) sind.

\Head{\SecKey{B6-s4}\HeadMark{B6-h914}{§ 4. Die Einheiten des algebraischen Körpers K(p,α)}§ 4. Die Einheiten des algebraischen Körpers \(K(p,\alpha)\).}
Die Untersuchung der \(p\)-adischen algebraischen Zahlen \(\beta=\varphi(\alpha)\) des Körpers \(K(p,\alpha)\) in bezug auf die Primzahl \(p\) gestaltet sich nun wunderbar einfach:

\NFolio{HN08}{134}Jede Zahl \(\beta\) genügt nebst ihren \(\lambda\) konjugierten einer Gleichung \(\lambda^{\text{ten}}\) Grades, welche ich jetzt in ihrer primitiven Form schreibe:
\[\EqKey{or-eq-916-1}G(y)=B_{0}y^{\lambda}+B_{1}y^{\lambda-1}+\cdots+B_{\lambda}=0 \quad (p); \tag{1}\]
ihre Koeffizienten \(B_{i}\) sind also ganze Zahlen von \(K(p)\), welche nicht alle durch \(p\) teilbar sind. Die Funktion \(G(y)\) ist entweder irreduktibel oder die Potenz einer irreduktiblen Funktion. Die reziproke Zahl \(\beta'=\frac{1}{\beta}\) genügt der Gleichung:
\[G'(z)=B_{\lambda}z^{\lambda}+B_{\lambda-1}z^{\lambda-1}+\cdots+B_{0}=0 \quad (p), \tag{1a}\]
in welcher die Reihenfolge der Koeffizienten die entgegengesetzte ist.

Die Zahl \(\beta\) ist nun dann und nur dann algebraisch ganz, wenn der Koeffizient \(B_{0}\) eine Einheit ist, denn nur dann besitzt die Gleichung für \(\beta\):
\[\EqKey{or-eq-917-1b}y^{\lambda}+\frac{B_{1}}{B_{0}}y^{\lambda-1}+\cdots+\frac{B_{\lambda}}{B_{0}}=0 \tag{1b}\]
lauter modulo \(p\) ganze Koffizienten\Sic{124}; die Zahl \(\frac{1}{\beta}\) ist algebraisch ganz oder gebrochen, je nachdem \(B_{\lambda}\) eine Einheit ist oder nicht.

Nach dem a. S. 74 Mitte bewiesenen Satze kann aber \(G(y)\) nur dann selbst irreduktibel oder die Potenz einer irreduktiblen Funktion sein, wenn von den beiden äußeren Koeffizienten \(B_{0}\) und \(B_{\lambda}\) mindestens einer eine Einheit modulo \(p\) ist. Hieraus in Verbindung mit den soeben gemachten Bemerkungen folgt also der einfache und höchst wichtige Satz:

I) Von zwei beliebigen reziproken algebraischen Zahlen \(\beta\) und \(\frac{1}{\beta}\) ist stets mindestens eine für den Bereich von \(p\) algebraisch ganz.

Dieser Satz gilt auch für jede rationale \(p\)-adische Zahl, denn von zwei reziproken rationalen Zahlen:
\[\EqKey{or-eq-920-2}B=p^{b}\cdot E, \quad \frac{1}{B}=p^{-b}\cdot\frac{1}{E}=p^{-b}\cdot\overline{E} \tag{2}\]
ist ja diejenige ganz, für welche der Exponent von \(p\) nicht negativ ist. Im Bereiche der gewöhnlichen Zahlen gilt dagegen dieser Satz nicht mehr, falls wir eine Zahl durch eine andere teilbar nennen, wenn der Quotient eine ganze rationale Zahl ist. So sind in diesem Sinne die \Sp{beiden} reziproken Zahlen \(\frac{4}{9}\) und \(\frac{9}{4}\) gebrochen. Dagegen ist für den Bereich der Primzahl 3 die erste gebrochen und die zweite ganz, für den Bereich von 2 die erste ganz und die zweite gebrochen.

Nur aus dem Grunde gilt auch für den hier betrachteten Bereich \(K(p,\alpha)\) derselbe einfache Satz wie für den Bereich \(K(p)\), weil wir \NFolio{HN08}{135}die Grundgleichung für \(\alpha\) \Sp{auch für den Bereich von \(p\)} als irreduktibel annehmen konnten.

Genügt die Zahl \(\beta\) der Gleichung \Go{or-eq-916-1}{(1)}, so ist
\[n(\beta)=\beta_{1}\beta_{2}\cdots\beta_{\lambda}=(-1)^{\lambda}\cdot\frac{B_{\lambda}}{B_{0}}, \tag{2a}\]
und diese Zahl ist ganz oder gebrochen, jenachdem \(B_{\lambda}\Sic{125}\) eine Einheit oder durch \(p\) teilbar ist, jenachdem also \(\beta\) algebraisch ganz ist oder nicht. Wir können daher den folgenden einfachen Satz aussprechen:

II) Eine algebraische \(p\)-adische Zahl \(\beta\) des Bereiches \(K(p,\alpha)\) ist dann und nur dann ganz, wenn ihre Norm \(n(\beta)\) eine \Sp{ganze} \(p\)-adische Zahl ist\Fn{Die Gleichung \Go{or-eq-917-1b}{(1b)} für \(\beta\) hat also stets und nur dann lauter ganzzahlige Koeffizienten, wenn ihr konstantes Glied \(n(\beta)\) ganz ist.}.

Mit Hilfe dieser Sätze können wir nun die algebraischen genau ebenso wie die rationalen \(p\)-adischen Zahlen in zwei Klassen einteilen, nämlich in \Sp{Einheiten} und \Sp{Nichteinheiten}.

III) Eine \(p\)-adische algebraische Zahl \(\varepsilon\) heißt eine \Sp{Einheit}, wenn sowohl sie, als ihr reziproker Wert \(\frac{1}{\varepsilon}\) ganz ist.

\noindent Dieselbe Definition gilt auch für den Bereich der rationalen \(p\)-adischen Zahlen; denn die Zahlen \(B\) und \(\frac{1}{B}\) in \Go{or-eq-920-2}{(2)} sind dann und nur dann beide ganz, wenn \(b=0\), also \(B=E\) ist.

Nach den soeben bewiesenen Sätzen II) und III) ist \(\varepsilon\) dann und nur dann eine algebraische Einheit, wenn
\[n(\varepsilon)\text{ und }n\left(\frac{1}{\varepsilon}\right)=\frac{1}{n(\varepsilon)}\]
beide ganze \(p\)-adische Zahlen sind, und dies ist stets und nur dann der Fall, wenn \(n(\varepsilon)=e_{0}+e_{1}p+\cdots\) eine Einheit ist.

IV) Alle und nur die Zahlen \(\varepsilon\) sind also algebraische Einheiten, deren Normen rationale Einheiten sind.

Sind \(\varepsilon\) und \(\varepsilon'\) zwei algebraische Einheiten, sind also \(n(\varepsilon)=E\) und \(n(\varepsilon')=E'\) rationale Einheiten, so sind
\[\begin{gathered}n(\varepsilon\varepsilon')=n(\varepsilon)n(\varepsilon')=EE',\\ n\left(\frac{\varepsilon}{\varepsilon'}\right)=\frac{n(\varepsilon)}{n(\varepsilon')}=\frac{E}{E'}\end{gathered}\]
wieder Einheiten, und es gilt somit der Satz:

V) Das Produkt beliebig vieler Einheiten ist wieder eine Einheit, der Quotient zweier Einheiten ist wieder eine solche. Speziell folgt hieraus, daß jede positive oder negative Potenz einer Einheit wieder eine Einheit ist.

Ist irgend eine Potenz \(\varepsilon^{\nu}\) einer algebraischen Zahl \(\varepsilon\) eine Einheit, so ist \(\varepsilon\) selbst eine Einheit; denn ist
\NFolio{HN08}{136}\[n(\varepsilon^{\nu})=(n(\varepsilon))^{\nu}\]
eine Einheit von \(K(p)\), so kann ja \(n(\varepsilon)\) auch nur eine Einheit desselben Bereiches sein.

Von zwei \(p\)-adischen algebraischen Zahlen \(\alpha\) und \(\beta\) heißt \Sp{die erste durch die zweite teilbar}, wenn der Quotient \(\gamma=\frac{\alpha}{\beta}\) algebraisch ganz ist\Fn{Wir drücken diese Tatsache wieder folgendermaßen aus: \[\alpha\equiv 0 \quad \ModB{\mon{\beta}}.\]}. Da, wie wir oben zeigten, von den beiden Zahlen
\[\gamma=\frac{\alpha}{\beta}\text{ und }\frac{1}{\gamma}=\frac{\beta}{\alpha}\]
mindestens eine algebraisch ganz ist, so ergibt sich der Satz:

VI) Von zwei \(p\)-adischen Zahlen \(\alpha\) und \(\beta\) ist mindestens eine durch die andere teilbar.

Ist \(\alpha\) durch \(\beta\) teilbar, also \(\gamma=\frac{\alpha}{\beta}\) algebraisch ganz, so muß
\[n(\gamma)=\frac{n(\alpha)}{n(\beta)}\]
eine \Sp{ganze} rationale Zahl sein; es muß also \(n(\alpha)\) von höherer oder mindestens von der gleichen Ordnung in bezug auf \(p\) sein, wie \(n(\beta)\). Dann und nur dann ist auch \(\frac{\beta}{\alpha}=\frac{1}{\gamma}\) eine ganze Zahl, also nicht bloß \(\alpha\) durch \(\beta\), sondern auch \(\beta\) durch \(\alpha\) teilbar, wenn auch \(\frac{n(\beta)}{n(\alpha)}\) ganz ist, wenn also \(n(\beta)\) und \(n(\alpha)\) dieselbe Ordnungszahl haben. Nur in diesem Falle ist \(\frac{\alpha}{\beta}=\varepsilon\) eine Einheit, d. h. \(\alpha=\beta\varepsilon\).

VII) Zwei \(p\)-adische Zahlen, welche sich nur um eine Einheit unterscheiden, von denen also jede durch die andere teilbar ist, sollen \Sp{äquivalente Zahlen} genannt werden.

\noindent Dann gilt also der Satz:

VIII) Von zwei Zahlen \(\alpha\) und \(\beta\) ist stets diejenige durch die andere teilbar, deren Norm von höherer Ordnung ist; sie sind dann und nur dann äquivalent, wenn ihre Normen von gleicher Ordnung sind.

Zwei Zahlen \(\alpha\) und \(\alpha'\) des Körpers \(K(p,\alpha)\) heißen \Sp{kongruent} modulo einer dritten Zahl \(\beta\), wenn \(\alpha-\alpha'\) durch \(\beta\) teilbar, wenn also \(n(\alpha-\alpha')\) durch \(n(\beta)\) teilbar ist. Schreiben wir jene Kongruenz wieder in der Form:
\[\EqKey{or-eq-938-3}\alpha\equiv\alpha' \quad \ModB{\mon{\beta}}, \tag{3}\]
so kann diese auch durch die Kongruenz:
\[n(\alpha-\alpha')\equiv 0 \quad \ModB{\mon{n(\beta)}} \tag{3a}\]
vollständig ersetzt werden. Da \(n(\beta\varepsilon)=n(\beta)E\) dieselbe Ordnungszahl hat wie \(n(\beta)\), so ergibt sich:

\NFolio{HN08}{137}IX) Eine jede Kongruenz \Go{or-eq-938-3}{(3)} bleibt richtig, wenn man den Modul \(\beta\) durch irgend eine äquivalente Zahl \(\beta\varepsilon\) ersetzt. Natürlich bleibt sie a fortiori richtig, wenn \(\beta\) durch irgend einen Teiler von \(\beta\) ersetzt wird.

Meistens werden wir als Modul eine Potenz der Primzahl \(p\) betrachten. Sind zwei ganze Zahlen \(\beta_{1}\) und \(\beta_{1}'\) des Körpers \(K(p,\alpha_{1})\) für eine Potenz \(p^{h}\) von \(p\) mit ganzzahligem positivem Exponenten kongruent, so vertritt die Kongruenz:
\[\beta_{1}\equiv\beta_{1}' \quad \ModB{\mon{p^{h}}}\]
eine Gleichung:
\[\beta_{1}=\beta_{1}'+p^{h}\gamma_{1},\]
wo \(\gamma_{1}\) eine ganze Zahl von \(K(p,\alpha_{1})\) ist. Diese Gleichung bleibt richtig, wenn man zu den \(\lambda\) konjugierten Werten übergeht, es bestehen also die \(\lambda\) Gleichungen:
\[\beta_{i}=\beta_{i}'+p^{h}\gamma_{i} \quad (i=1,2,\cdots\lambda),\]
und durch Multiplikation dieser \(\lambda\) Gleichungen ergibt sich:
\[n(\beta)=n(\beta')+p^{h}g_{1}+p^{2h}g_{2}+\cdots,\]
wo die Zahlen \(g_{1}\), \(g_{2}\), \(\ldots\) ganze ganzzahlige symmetrische Funktionen von \((\beta_{1}',\penalty300 \ldots\beta_{\lambda}',\penalty300 \gamma_{1},\penalty300 \ldots\gamma_{\lambda})\), also ganze Zahlen von \(K(p)\) sind.

X) Sind also zwei ganze algebraische Zahlen modulo \(p^{h}\) kongruent, so sind auch ihre Normen mindestens für denselben Modul kongruent.

Ich will nun untersuchen, welche unter den Zahlen des Körpers \(K(p,\alpha)\) Einheiten sind. Schreibt man die zu untersuchende Zahl in der Form:
\[\beta=p^{\varrho}(\varepsilon^{(0)}+\varepsilon^{(1)}p+\cdots)=p^{\varrho}\gamma,\]
so erkennt man zunächst, daß \(\varrho=0\) sein muß, denn einmal darf \(\varrho\) nicht negativ sein, da ja dann \(\beta\) nicht algebraisch ganz sein würde. Aber \(\varrho\) darf auch nicht positiv sein, denn sonst wäre ja
\[n(\beta)=n(p^{\varrho})n(\gamma)=p^{\lambda\varrho}\cdot G\]
keine rationale Einheit von \(K(p)\), weil die Norm \(G\) der ganzen algebraischen Zahl \(\gamma\) auch ganz ist. Nur dann kann also die Zahl \(\beta\) eine Einheit sein, wenn sie die Form hat:
\[\beta=\varepsilon^{(0)}+\varepsilon^{(1)}p+\varepsilon^{(2)}p^{2}+\cdots \quad (p)\]
und die reduzierte Zahl \(\varepsilon^{(0)}\) nicht Null ist. Aber nicht jede Zahl von dieser Form braucht eine Einheit zu sein. Da aber
\[\beta\equiv\varepsilon^{(0)} \quad \ModB{\mon{p}}\]
ist, so folgt nach dem soeben bewiesenen Satze X):
\[n(\beta)\equiv n(\varepsilon^{(0)}) \quad \ModB{\mon{p}},\] \NFolio{HN08}{138}d. h. \(n(\beta)\) ist dann und nur dann nicht durch \(p\) teilbar, wenn dasselbe für \(n(\varepsilon^{(0)})\) gilt. Daraus folgt der Satz:

XI) Eine Zahl \(\beta=\varepsilon^{(0)}+\varepsilon^{(1)}p+\cdots\) ist dann und nur dann eine Einheit, wenn ihr Anfangsglied \(\varepsilon^{(0)}\) eine Einheit ist.

Wir haben also, um alle algebraischen Einheiten zu finden, nur unter den \(p^{\lambda}\) reduzierten Zahlen
\[\varepsilon=e_{1}\gamma^{(1)}+e_{2}\gamma^{(2)}+\cdots+e_{\lambda}\gamma^{(\lambda)} \quad (e_{k}=0,1,\cdots p-1) \tag{4}\]
diejenigen auszusuchen, welche Einheiten sind, was durch die Bildung der Normen geschehen kann. Wir erhalten so ein vollständiges System modulo \(p\) inkongruenter Einheiten, und jede andere Einheit ist einer einzigen unter diesen modulo \(p\) kongruent.

\Head{\SecKey{B6-s5}\HeadMark{B6-h945}{§ 5. Die Primzahl des algebraischen Körpers K(p,α)}§ 5. Die Primzahl des algebraischen Körpers \(K(p,\alpha)\).}
Ich will nun diejenigen algebraischen Zahlen \(\beta\) untersuchen, welche keine Einheiten sind. Da von den beiden Zahlen \(\beta\) und \(\frac{1}{\beta}\) mindestens eine algebraisch ganz ist, so kann ich \(\beta\) als algebraisch ganz annehmen und voraussetzen, daß sie keine Einheit, daß also \(n(\beta)\) durch \(p\) teilbar ist.

Zu diesen Zahlen \(\beta\) gehört auch die Primzahl \(p\) selber, da \(n(p)=p^{\lambda}\) durch \(p\) teilbar ist. Aber im allgemeinen verliert die Zahl \(p\) in dem Bereiche der \(p\)-adischen algebraischen Zahlen die charakteristische Primzahleigenschaft, daß sie außer sich selbst und der Einheit keinen Teiler hat. Ist nämlich \(\beta\) irgend eine Zahl, deren Norm \(n(\beta)=p^{b}E\) von niedrigerer Ordnung ist, als \(\lambda\), so ist \(\frac{p}{\beta}\) algebraisch ganz, also \(\beta\) ein Teiler von \(p\); aber \(\beta\) ist ein \Sp{eigentlicher} Teiler von \(p\), d. h. nicht äquivalent \(p\), weil ja \(\frac{\beta}{p}\) nicht ganz ist.

An die Stelle von \(p\) tritt nun, wie gleich gezeigt werden wird, als Primzahl diejenige ganze algebraische Zahl \(\pi\), für welche
\[n(\pi)=p^{f}E \tag{1}\]
von möglichst niedriger aber \Sp{positiver} Ordnung \(f\) ist. Eine solche Zahl \(\pi\) muß es geben, denn die Ordnungszahl von \(n(\beta)\) ist für jede ganze algebraische Zahl \(\beta\) eine positive ganze Zahl oder Null und unter den positiven Ordnungszahlen muß eine die kleinste sein. Nun gibt es zwar außer \(\pi\) unendlich viele algebraische Zahlen, deren Norm diese kleinste positive Ordnungszahl hat, aber jede andere derartige Zahl \(\pi'\) ist, wie wir sahen, mit \(\pi\) äquivalent, unterscheidet sich also von ihr nur um eine Einheit, und umgekehrt ist auch für jede zu \(\pi\) äquivalente Zahl \(\pi'=\pi\varepsilon\):
\[n(\pi')=n(\pi)n(\varepsilon)=p^{f}\overline{E}. \tag{1a}\]

\NFolio{HN08}{139}Wir wollen eine solche Zahl \(\pi\) oder jede mit ihr äquivalente \(\pi'\) \Sp{die Primzahl des Bereiches} \(K(p,\alpha)\) nennen, wobei eben eine jede zu \(\pi\) äquivalente Primzahl \(\pi'\) als nicht verschieden von \(\pi\) angesehen wird. Die Berechtigung zu dieser Bezeichnung liefern die folgenden sehr leicht zu beweisenden Sätze:

I) Die Primzahl \(\pi\) besitzt im Bereiche der ganzen algebraischen Zahlen keinen eigentlichen Teiler außer den Einheiten.

\noindent Ist nämlich \(\beta\) eine ganze Zahl, aber keine Einheit, so ist \(n(\beta)\) von höherer oder von gleicher Ordnung wie \(n(\pi)\); im ersten Falle ist \(\pi\) ein eigentlicher Teiler von \(\beta\), im zweiten Falle ist \(\beta=\pi\varepsilon\).

Hieraus folgt unmittelbar der Satz:

II) Jede ganze algebraische Zahl ist entweder eine Einheit oder sie ist durch \(\pi\) teilbar.

Ferner besteht der Fundamentalsatz, durch welchen die charakteristische Primzahleigenschaft der Zahl \(\pi\) in Evidenz gesetzt wird:

III) Das Produkt zweier ganzen Zahlen ist dann und nur dann durch die Primzahl \(\pi\) teilbar, wenn mindestens einer der Faktoren ein Multiplum von \(\pi\) ist.

Ist nämlich keine der beiden ganzen Zahlen \(\gamma\) und \(\gamma'\) durch \(\pi\) teilbar, so sind sie nach dem vorigen Satze beide Einheiten und ihr Produkt \(\gamma\gamma'\) ist mithin ebenfalls eine Einheit.

Sieht man also von den zu \(\pi\) äquivalenten Zahlen ab, so gibt es in dem Bereiche der algebraischen \(p\)-adischen Zahlen nur eine einzige Primzahl; nur ist diese nicht gleich \(p\), wie dies in dem Bereiche der rationalen \(p\)-adischen Zahlen der Fall war, sondern im allgemeinen eine Zahl \(\pi\), welche ein Teiler von \(p\) ist. Aber diese Primzahl \(\pi\) besitzt innerhalb \(K(p,\alpha)\) genau dieselben Eigenschaften, wie sie \(p\) in dem Bereiche \(K(p)\) zukommen. Vor allen Dingen besteht auch hier der Fundamentalsatz:

IV) Jede ganze oder gebrochene algebraische Zahl \(\beta\) läßt sich auf eine einzige Weise in der Form:
\[\beta=\varepsilon\pi^{\varrho} \tag{2}\]
darstellen, wo \(\varrho\) eine ganze positive oder negative Zahl oder Null und \(\varepsilon\) eine Einheit unseres Bereiches bedeutet.

\noindent In der Tat, sei
\[n(\beta)=p^{b}\cdot E,\]
so kann man den Exponenten \(b\) stets in der Form schreiben:
\[b=\varrho f+f_{0},\]
wo \(f_{0}\) entweder Null oder eine der Zahlen \(1\), \(2\), \(\cdots\) \(f-1\) ist. Dann \NFolio{HN08}{140}sieht man sofort, daß \(f_{0}=0\), also \(b\) ein Multiplum von \(f\) sein muß. Bildet man nämlich die Zahl:
\[\pi'=\frac{\beta}{\pi^{\varrho}},\]
so ist ja
\[n(\pi')=\frac{n(\beta)}{(n(\pi))^{\varrho}}=p^{b-\varrho f}\cdot E_{0}=p^{f_{0}}E_{0};\]
wäre also \(f_{0}>0\), so wäre \(\pi'\) eine ganze Zahl unseres Bereiches, deren Norm die Ordnungszahl \(f_{0}\), also eine kleinere Ordnungszahl als \(\pi\) hätte, und dies steht mit der über \(\pi\) gemachten Voraussetzung im Widerspruch. Also muß \(f_{0}=0\) also
\[\pi'=\frac{\beta}{\pi^{\varrho}}=\varepsilon\]
eine Einheit sein. Es ist mithin in der Tat
\[\beta=\varepsilon\pi^{\varrho},\]
w. z. b. w.

Auch hier will ich den ganzzahligen Exponenten \(\varrho\) \Sp{die Ordnungszahl von \(\beta\)} nennen. Ist \(\varrho\) positiv oder Null, so ist \(\beta\) algebraisch ganz, ist \(\varrho\) negativ, so ist \(\beta\) eine gebrochene Zahl. Eine Zahl \(\beta'\) ist dann und nur dann durch \(\beta\) teilbar, wenn ihre Ordnungszahl \(\varrho'\geqq\varrho\) ist; beide Zahlen sind äquivalent, wenn ihre Ordnungszahlen gleich sind. Eine Zahl \(\pi'\) ist also nur dann ebenfalls eine Primzahl des Bereiches \(K(p,\alpha)\), wenn sie die Ordnungszahl Eins hat. Ist speziell \(\varrho=0\), so ist \(\beta\) eine Einheit. Aus der Gleichung:
\[n(\beta)=n(\pi^{\varrho}\varepsilon)=p^{\varrho f}.E\]
folgt der Satz:

V) Hat die Norm der Primzahl \(\pi\) die Ordnungszahl \(f\), so hat die Norm jeder \(p\)-adischen algebraischen Zahl \(\beta\) eine Ordnungszahl \(\varrho f\), welche gleich dem \(f\)-fachen der Ordnungszahl \(\varrho\) von \(\beta\) ist.

Auch die Zahl \(p\) selbst ist durch eine gewisse Potenz \(\pi^{e}\) von \(\pi\) genau teilbar. Aus der Gleichung:
\[p=\pi^{e}\varepsilon \tag{3}\]
folgt durch Übergang zur Norm, daß \(n(p)=p^{\lambda}=p^{ef}\), also
\[ef=\lambda \tag{3a}\]
sein muß.

VI) Der Bereich \(K(p,\alpha)\) der \(p\)-adischen algebraischen Zahlen unterscheidet sich also von dem Bereiche \(K(p)\) der rationalen \(p\)-adischen Zahlen nur dadurch, daß in dem ersten \(p\) im \NFolio{HN08}{141}allgemeinen nicht selbst eine Primzahl, sondern die \(e^{\text{te}}\) Potenz einer Primzahl \(\pi\) ist, deren Exponent \(e\) ein genauer Teiler des Grades \(\lambda\) des Körpers \(K(\alpha)\) ist.

Wählt man an Stelle der Primzahl \(\pi\) eine andere \(\pi'\) und beachtet, daß sich beide nur um eine Einheit unterscheiden, so erkennt man, daß die hier eingeführten Ordnungszahlen der Zahlen \(\beta\), sowie die Zahl \(e\) unabhängig von der Wahl von \(\pi\) sind.

Da das Produkt und der Quotient zweier Einheiten wieder eine Einheit ist, so folgen aus der Multiplikation und der Division zweier Zahlen:
\[\beta=\varepsilon\pi^{\varrho}, \quad \beta'=\varepsilon'\pi^{\varrho'} \tag{4}\]
von den Ordnungen \(\varrho\) und \(\varrho'\) die Gleichungen:
\[\beta\beta'=\overline{\varepsilon}\pi^{\varrho+\varrho'}, \quad \frac{\beta}{\beta'}=\overline{\overline{\varepsilon}}\pi^{\varrho-\varrho'}, \tag{4a}\]
wo \(\overline{\varepsilon}\) und \(\overline{\overline{\varepsilon}}\) wieder Einheiten sind.

VII) Die Ordnungszahl des Produktes bzw. des Quotienten zweier Zahlen unseres Bereiches ist also gleich der Summe bzw. gleich der Differenz der Ordnungen jener Zahlen.

Da die Zahl Null die Ordnungszahl Unendlich hat, so gilt auch für das Gebiet der \(p\)-adischen algebraischen Zahlen der Fundamentalsatz der multiplikativen Zahlentheorie:

VIII) Das Produkt zweier Zahlen ist dann und nur dann gleich Null, wenn mindestens einer der Faktoren Null ist.

Es ist nun sehr leicht, durch eine endliche Anzahl von Versuchen einen Primteiler \(\pi\) des Bereiches \(K(p,\alpha)\) auszuwählen, \Sp{und zwar kann man ihn, wenn man will, so aussuchen, daß er eine ganze algebraische Zahl des engeren Bereiches \(K(\alpha)\) ist}.

Eine ganze Zahl des Bereiches \(K(p,\alpha)\) ist ja nämlich dann und nur dann eine solche Primzahl, wenn sie in allen denjenigen ganzen algebraischen Zahlen
\[\EqKey{or-eq-970-5}\gamma=\varepsilon^{(0)}+\varepsilon^{(1)}p+\cdots \tag{5}\]
desselben Bereiches enthalten ist, welche nicht Einheiten sind, d. h. in allen denen, für welche das Anfangsglied \(\varepsilon^{(0)}\) keine Einheit ist.

Sind nun zuerst alle \(p^{\lambda}-1\) modulo \(p\) reduzierten Zahlen
\[\varepsilon^{(0)}=e_{1}\gamma^{(1)}+e_{2}\gamma^{(2)}+\cdots+e_{\lambda}\gamma^{(\lambda)} \quad (e_{i}=0,1,\cdots p-1) \tag{6}\]
außer der Zahl Null Einheiten, und davon kann man sich durch die Bildung der Normen \(n(\varepsilon^{(0)})\) überzeugen, so ist \(p\) selbst in dem Körper \(K(p,\alpha)\) eine Primzahl, denn für jede Zahl \(\gamma\) in \Go{or-eq-970-5}{(5)} ist ja
\[\gamma\equiv\varepsilon^{(0)} \quad \ModB{\mon{p}} \tag{7}\] \NFolio{HN08}{142}d. h. \(p\) ist in jeder ganzen Zahl \(\gamma\) enthalten, für welche das Anfangsglied gleich Null, welche also keine Einheit ist.

Sind dagegen nicht alle reduzierten Zahlen \(\varepsilon^{(0)}\) Einheiten, und ist \(\pi^{(0)}\) unter ihnen so gewählt, daß ihre Norm eine möglichst kleine aber \Sp{positive} Ordnungszahl hat, so ist, eben wegen dieser Eigenschaft, \(\pi^{(0)}\) ein Teiler aller modulo \(p\) reduzierten Zahlen \(\varepsilon^{(0)}\), welche keine Einheiten sind; außerdem ist \(\pi^{(0)}\) aber auch ein Teiler von \(p\), denn von den beiden Zahlen \(\frac{\pi^{(0)}}{p}\) und \(\frac{p}{\pi^{(0)}}\) muß ja nach (I) a. S. 134 eine ganz sein, und die erste könnte nur ganz sein, wenn die \Sp{reduzierte} Zahl \(\pi^{(0)}\) durch \(p\) teilbar wäre, wenn also alle Koeffizienten \(e_{i}\) von \(\pi^{(0)}\) gleich Null sind.

Somit besteht also auch modulo \(\pi^{(0)}\) für jede Zahl \(\gamma\) in \Go{or-eq-970-5}{(5)} die Kongruenz:
\[\gamma\equiv\varepsilon^{(0)}, \quad \ModB{\mon{\pi^{(0)}}},\]
und da, falls \(\varepsilon^{(0)}\) keine Einheit ist, \(\varepsilon^{(0)}\) ein Multiplum von \(\pi^{(0)}\) ist, so ist wirklich jede Zahl \(\gamma\), welche keine Einheit ist, ein Multiplum von \(\pi^{(0)}\), d. h. \(\pi^{(0)}\) ist wirklich die Primzahl unseres Bereiches.

IX) In dem Körper \(K(p,\alpha)\) ist also diejenige modulo \(p\) reduzierte Zahl
\[\pi^{(0)}=e_{1}\gamma^{(1)}+e_{2}\gamma^{(2)}+\cdots+e_{\lambda}\gamma^{(\lambda)}\]
eine Primzahl, deren Norm von der niedrigsten aber positiven Ordnung ist. Sind aber alle diese reduzierten Zahlen Einheiten, so ist \(p\) selbst auch in dem Bereiche \(K(p,\alpha)\) eine Primzahl.

\noindent Man kann also die Primzahl \(\pi\) in dem Bereiche \(K(p,\alpha)\) stets durch eine endliche Anzahl von Versuchen finden, und zwar so, daß sie eine absolut ganze algebraische Zahl des engeren Bereiches \(K(\alpha)\) ist.

\Head{\SecKey{B6-s6}\HeadMark{B6-h976}{§ 6. Der Primteiler p des Körpers K(p,α)}§ 6. Der Primteiler \(\mathfrak{p}\) des Körpers \(K(p,\alpha)\).}
In dem Bereiche \(K(p,\alpha)\) existieren unendlich viele Primzahlen \(\pi\), \(\pi'\), \(\ldots\), aber sie können für alle Fragen der Division durch eine unter ihnen ersetzt werden, da sich ja alle anderen von dieser nur durch je eine Einheit unterscheiden, welche (wegen S. 137 (IX)) für alle Fragen der Teilbarkeit vollständig unwesentlich ist, deren geeignete Wahl aber bei den späteren eingehenderen Untersuchungen von Wichtigkeit sein wird.

Um nun nicht immer von diesen verschiedenen aber äquivalenten Primzahlen sprechen zu müssen, will ich dem Bereiche \(K(p,\alpha)\) von vorn herein einen einzigen Primdivisor oder Primteiler \(\mathfrak{p}\) zuordnen, \NFolio{HN08}{143}und ich will die Teilbarkeit einer Zahl durch eine Potenz von \(\mathfrak{p}\) folgendermaßen einfach definieren:

Eine ganze oder gebrochene Zahl \(\beta\) ist durch die \(\varrho^{\text{te}}\) Potenz \(\mathfrak{p}^{\varrho}\) von \(\mathfrak{p}\) \Sp{genau teilbar}, wenn \(\beta\) die Ordnungszahl \(\varrho\) besitzt, wenn also für jede der äquivalenten Primzahlen \(\pi\) des Bereiches \(K(p,\alpha)\):
\[\beta=\varepsilon\pi^{\varrho}\]
ist, wo \(\varepsilon\) eine Einheit bedeutet.

Allgemeiner heißt eine Zahl \(\beta\) durch \(\mathfrak{p}^{\varrho_{0}}\) \Sp{teilbar}, wenn ihre Ordnungszahl \(\varrho\geqq\varrho_{0}\) ist, wenn also \(\beta\) durch die \(\varrho_{0}^{\text{te}}\), aber eventuell auch durch eine höhere Potenz irgend einer Primzahl \(\pi\) algebraisch teilbar ist. Wir wollen diese letzte Tatsache durch die Kongruenz
\[\beta\equiv 0 \quad \ModB{\mon{\mathfrak{p}^{\varrho_{0}}}}\]
ausdrücken. Sie vertritt die Kongruenz:
\[\beta\equiv 0, \quad \ModB{\mon{\pi^{\varrho_{0}}}},\]
wo \(\pi\) jede der äquivalenten Primzahlen bezeichnen kann.

Allgemeiner heißen zwei Zahlen \(\beta\) und \(\beta'\) \Sp{modulo \(\mathfrak{p}^{\varrho_{0}}\) kongruent}, wenn ihre Differenz durch \(\mathfrak{p}^{\varrho_{0}}\) teilbar ist; wir drücken diese Tatsache durch die Kongruenz:
\[\beta\equiv\beta' \quad \ModB{\mon{\mathfrak{p}^{\varrho_{0}}}}\]
aus.

Jede Zahl \(\beta\) ist durch eine bestimmte Potenz \(\mathfrak{p}^{\varrho}\) von \(\mathfrak{p}\) genau teilbar, deren Exponent gleich der Ordnungszahl von \(\beta\) ist. Sind \(\beta\) und \(\beta'\) genau durch \(\mathfrak{p}^{\varrho}\) und \(\mathfrak{p}^{\varrho'}\) teilbar, so ist ihr Produkt \(\beta\beta'\) und ihr Quotient \(\frac{\beta}{\beta'}\) genau bzw. durch \(\mathfrak{p}^{\varrho+\varrho'}\) und \(\mathfrak{p}^{\varrho-\varrho'}\) genau teilbar\Sic{126}.

Unter der \Sp{Norm des Divisors} \(\mathfrak{p}\) will ich die Potenz \(p^{f}\) der Primzahl \(p\) verstehen, durch welche die Norm \(n(\pi)\) einer jeden Primzahl \(\pi\) von \(K(p,\alpha)\) genau teilbar ist. Ich nenne dann \(f\) den \Sp{Grad des Divisors \(\mathfrak{p}\)}. Allgemeiner setze ich
\[n(\mathfrak{p}^{\varrho})=(n(\mathfrak{p}))^{\varrho}=p^{\varrho f} \tag{1}\]
gleich der in den Normen der Potenzen \(\pi^{\varrho}\) aller Primzahlen \(\pi\) enthaltenen Potenz von \(p\). Ist dann eine Zahl \(\beta\) genau durch \(\mathfrak{p}^{\varrho}\) teilbar, so ist ihre Norm genau durch \(n(\mathfrak{p}^{\varrho})\) teilbar.

Ist die reelle Primzahl \(p\) genau durch \(\mathfrak{p}^{e}\) teilbar, wie wir dies vorher angenommen haben, so soll \(e\) \Sp{die Ordnung des Primdivisors} \(\mathfrak{p}\) genannt werden. Da \(ef=\lambda\) ist, so ist stets das Produkt aus dem Grade \NFolio{HN08}{144}und der Ordnung eines Primdivisors \(\mathfrak{p}\) gleich dem Grade des Körpers \(K(p,\alpha)\).

Ich wende mich jetzt zu einer genaueren Untersuchung der Zahlen des Bereiches \(K(p,\alpha)\) für eine beliebige Potenz des zugehörigen Primteilers \(\mathfrak{p}\) als Modul, und ich betrachte da zuerst die ganzen algebraischen Zahlen dieses Bereiches für den Modul \(\mathfrak{p}\) selbst.

Jede ganze Zahl \(\gamma=\varepsilon^{(0)}+\varepsilon^{(1)}p+\ldots\) ist modulo \(p\) einer einzigen reduzierten Zahl \(\varepsilon^{(0)}\), d. h. einer unter den \(p^{\lambda}\) ganzen algebraischen Zahlen
\[\EqKey{or-eq-986-2}\varepsilon^{(0)}=e_{1}\gamma^{(1)}+e_{2}\gamma^{(2)}+\cdots+e_{\lambda}\gamma^{(\lambda)} \quad (e_{i}=0,1,\cdots p-1) \tag{2}\]
kongruent, und da \(p\) genau durch \(\mathfrak{p}^{e}\) teilbar ist, so bleibt die Kongruenz
\[\gamma\equiv\varepsilon^{(0)} \quad \ModB{\mon{\mathfrak{p}^{e}}} \tag{2a}\]
auch bestehen, wenn man den Modul \(\mathfrak{p}^{e}\) durch seinen Teiler \(\mathfrak{p}\) ersetzt. Aber die \(p^{\lambda}\) modulo \(p\), oder, was dasselbe ist, modulo \(\mathfrak{p}^{e}\) reduzierten Zahlen \(\varepsilon^{(0)}\) brauchen modulo \(\mathfrak{p}\) nicht alle inkongruent zu sein, obwohl sie es modulo \(\mathfrak{p}^{e}\) sind. Jedoch kann man aus diesen \(p^{\lambda}\) Zahlen \Go{or-eq-986-2}{(2)} sehr leicht ein vollständiges System modulo \(\mathfrak{p}\) inkongruenter Zahlen dadurch herleiten, daß man von allen untereinander modulo \(\mathfrak{p}\) kongruenten Zahlen \(\varepsilon^{(0)}\), \(\varepsilon^{(0)\prime}\), \(\ldots\), dieser Reihe immer nur je eine beibehält.

Es mögen nun die \(\sigma\) ganzen algebraischen Zahlen
\[\EqKey{or-eq-987-2b}\overset{(0)}{\varepsilon},\overset{(1)}{\varepsilon},\ldots\overset{(\sigma-1)}{\varepsilon} \tag{2b}\]
diejenigen unter jenen \(p^{\lambda}\) modulo \(p\) reduzierten Zahlen sein, welche ein vollständiges System modulo \(\mathfrak{p}\) inkongruenter Zahlen bilden. Dann ist nur eine unter ihnen durch \(\pi\) teilbar, und für sie kann die Zahl Null gewählt werden; alle \(\sigma-1\) anderen sind Einheiten modulo \(\mathfrak{p}\). Irgend eine ganze Zahl \(\beta\) ist dann modulo \(\mathfrak{p}\) einer und nur einer dieser \(\sigma\) Zahlen kongruent. Ich sage dann, die \(\sigma\) \Sp{Zahlen \Go{or-eq-987-2b}{(2b)} bilden ein vollständiges Restsystem modulo \(\mathfrak{p}\)}.

Es sei nun \(\pi\) irgend eine beliebig, aber fest gewählte Primzahl des Bereiches \(K(p,\alpha)\); dann ergibt sich für eine beliebige ganze Zahl \(\beta\) die Kongruenz:
\[\beta\equiv\varepsilon^{(0)} \quad \ModB{\mon{\mathfrak{p}}} \tag{3}\]
und diese vertritt eine Gleichung:
\[\beta=\varepsilon^{(0)}+\pi\beta^{(1)}, \tag{3a}\]
wo \(\varepsilon^{(0)}\) eine der obigen \(\sigma\) Zahlen \Go{or-eq-987-2b}{(2b)} und \(\beta^{(1)}\) wieder eine bestimmte ganze Zahl bedeutet. Schreibt man \(\beta^{(1)}\) in derselben Weise und fährt so fort, so erhält man wie a. S. 124 \Go{or-eq-989-4}{(4)} und \Go{or-eq-989-4a}{(4a)} eine beliebig weit auszudehnende Reihe linearer Gleichungen:
\NFolio{HN08}{145}\[\begin{array}{rcl}\beta&=&\varepsilon^{(0)}+\pi\beta^{(1)},\\ \beta^{(1)}&=&\varepsilon^{(1)}+\pi\beta^{(2)},\\ \hdotsfor{3}\\ \hdotsfor{3}\\ \beta^{(k)}&=&\varepsilon^{(k)}+\pi\beta^{(k+1)},\\ \hdotsfor{3}\end{array} \tag{3b}\]

Multipliziert man nun diese Gleichungen der Reihe nach mit \(1\), \(\pi\), \(\ldots\), \(\pi^{k}\ldots\), addiert sie und läßt die rechts und links gleichzeitig auftretenden Glieder \(\beta^{(i)}\pi^{i}\) weg, so erhält man für \(\beta\) die folgende eindeutig bestimmte Darstellung für den Bereich von \(\mathfrak{p}\):
\[\EqKey{or-eq-989-4}\beta=\varepsilon^{(0)}+\varepsilon^{(1)}\pi+\varepsilon^{(2)}\pi^{2}+\cdots \quad (p), \tag{4}\]
oder wenn wir jetzt für die nach Potenzen von \(\pi\) fortschreitende Reihe die abgekürzte Schreibweise anwenden:
\[\EqKey{or-eq-989-4a}\beta=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots \quad (p). \tag{4a}\]

Die beiden letzten Gleichungen sind wieder so aufzufassen, daß \(\beta\) durch die beliebig weit fortgesetzte Reihe auf der rechten Seite mit jeder vorgegebenen Genauigkeit bestimmt werden kann in dem Sinne, daß die \Sp{Näherungswerte}
\[\beta^{(k)}=\varepsilon^{(0)},\varepsilon^{(1)}\ldots\varepsilon^{(k)}\]
für jedes noch so große \(k\) der Zahl \(\beta\) kongruent sind modulo \(\mathfrak{p}^{k+1}\).

Um allgemeiner eine Zahl \(\beta=\pi^{\varrho}\varepsilon\) von der positiven oder negativen Ordnung \(\varrho\) darzustellen, habe ich nur noch jedes Glied der obigen Entwicklung mit \(\pi^{\varrho}\) zu multiplizieren, d. h. das Komma um \(\varrho\) Stellen nach rechts oder links zu verschieben, je nachdem \(\varrho\) positiv oder negativ ist. Es ergibt sich also der folgende wichtige Satz:

Jede \(p\)-adische Zahl des Körpers \(K(p,\alpha)\), also auch speziell jede algebraische Zahl des Körpers \(K(\alpha)\) läßt sich für den Bereich von \(p\) auf eine einzige Weise in der Form darstellen:
\[\beta=\varepsilon^{(\varrho)}\pi^{\varrho}+\varepsilon^{(\varrho+1)}\pi^{\varrho+1}+\cdots \quad (p),\]
wo die Koeffizienten \(\varepsilon^{(i)}\) eindeutig bestimmte Zahlen des Systems \((\overset{(0)}{\varepsilon},\overset{(1)}{\varepsilon},\cdots\overset{(\sigma-1)}{\varepsilon})\) sind, und \(\pi\) einen Primfaktor von \(p\) für den Bereich \(K(\alpha)\) bedeutet.

Es ist jetzt leicht, die Anzahl \(\sigma\) der modulo \(\mathfrak{p}\) inkongruenten reduzierten ganzen Zahlen \(\overset{(i)}{\varepsilon}\) in \Go{or-eq-987-2b}{(2b)} zu finden. Zu diesem Zwecke bilde ich auf zwei verschiedene Weisen ein vollständiges System von modulo \(p\sim\mathfrak{p}^{e}\) inkongruenten ganzen algebraischen Zahlen des Körpers \(K(\alpha)\). Erstens ist ein solches gegeben durch die \(p^{\lambda}\) Zahlen:
\[l_{1}\gamma^{(1)}+l_{2}\gamma^{(2)}+\cdots+l_{\lambda}\gamma^{(\lambda)} \quad (l_{i}=0,1,\cdots p-1),\]
(s. S. 124 oben), zweitens bilden auch die Zahlen:
\NFolio{HN08}{146}\[\varepsilon^{(0)}+\varepsilon^{(1)}\pi+\cdots+\varepsilon^{(e-1)}\pi^{e-1}\]
ein vollständiges System modulo \(\mathfrak{p}^{e}\sim p\) inkongruenter ganzer Zahlen, wenn man jede der Zahlen \(\varepsilon^{(i)}\) ein vollständiges Restsystem \((\overset{(0)}{\varepsilon},\overset{(1)}{\varepsilon},\cdots\overset{(\sigma-1)}{\varepsilon})\) modulo \(\mathfrak{p}\) durchlaufen läßt. Da die Anzahl der inkongruenten Zahlen in beiden Systemen dieselbe ist, so muß
\[\sigma^{e}=p^{\lambda}=p^{ef},\text{ d. h. }\sigma=p^{f}=n(\mathfrak{p})\]
sein. Es besteht also der Satz:

Die Anzahl aller modulo \(\mathfrak{p}\) inkongruenten Zahlen des Körpers \(K(\alpha)\) ist der Norm jenes Primteilers \(\mathfrak{p}\) gleich.

Beachtet man ferner, daß offenbar die \(p^{\varrho f}\) Zahlen
\[\varepsilon^{(0)}+\varepsilon^{(1)}\pi+\cdots+\varepsilon^{(\varrho-1)}\pi^{\varrho-1}\]
ein vollständiges System von modulo \(\mathfrak{p}^{\varrho}\) inkongruenten ganzen algebraischen Zahlen bilden, wenn man jeden der \(\varrho\) Koeffizienten \(\varepsilon^{(i)}\) unabhängig von den anderen das vollständige Restsystem \Go{or-eq-987-2b}{(2b)} durchlaufen läßt, so ergibt sich der allgemeinere Satz:

Die Anzahl aller modulo \(\mathfrak{p}^{\varrho}\) inkongruenten ganzen algebraischen Zahlen des Körpers \(K(\alpha)\) ist gleich der Norm \(n(\mathfrak{p}^{\varrho})\) dieses Divisors.

\Head{\SecKey{B6-s7}\HeadMark{B6-h997}{§ 7. Die konjugierten Körper und die konjugierten Entwicklungen für den Bereich von p}§ 7. Die konjugierten Körper und die konjugierten Entwicklungen für den Bereich von \(\mathfrak{p}\).}
Bei den bis jetzt durchgeführten Untersuchungen wurde ein beliebiger Körper \(K(\alpha)\) unter den \(\lambda\) konjugierten:
\[K(\alpha_{1}),K(\alpha_{2}),\ldots K(\alpha_{\lambda})\]
zu Grunde gelegt. Man erkennt aber, daß die für ihn gefundenen Resultate ohne jede Änderung für alle diese konjugierten Körper gültig bleiben.

Eine ganze Zahl \(\pi_{1}\) in dem Körper \(K(\alpha_{1})\) ist ja dadurch als Primzahl charakterisiert, daß ihre Norm:
\[n(\pi)=\pi_{1}\pi_{2}\cdots\pi_{\lambda}=p^{f}E \tag{1}\]
keine Einheit und von möglichst niedriger Ordnung in \(p\) ist. Ebenso ist eine Einheit \(\varepsilon_{1}\) von \(K(\alpha_{1})\) allein dadurch charakterisiert, daß ihre Norm eine Einheit modulo \(p\) ist. Ist also eine Zahl von \(K(\alpha_{1})\) eine Primzahl, bzw. eine Einheit, so gilt das Entsprechende für alle ihre Konjugierten. Allgemeiner bleibt jede Kongruenz:
\[\beta_{1}\equiv\beta_{1}' \quad \ModB{\mon{\pi_{1}^{\delta}}} \tag{2}\]
für eine beliebige Potenz von \(\pi_{1}\) als Modul richtig, wenn man zu den konjugierten Körpern übergeht; aus ihr folgen also die \(\lambda\) konjugierten Kongruenzen:
\NFolio{HN08}{147}\[\beta_{i}\equiv\beta_{i}' \quad \ModB{\mon{\pi_{i}^{\delta}}} \quad (i=1,2,\cdots\lambda), \tag{2a}\]
denn sie vertreten ja die Gleichungen:
\[\beta_{i}=\beta_{i}'+\pi_{i}^{\delta}\gamma_{i} \quad (i=1,2,\cdots\lambda), \tag{2b}\]
in denen die \(\gamma_{i}\) \Sp{ganze} algebraische Zahlen der Körper \(K(\alpha_{i})\) sind, und von diesen \(\lambda\) Gleichungen ist ja jede eine notwendige Folge der anderen. Wir erhalten also den folgenden Satz:

Ist \(\pi_{1}\) in dem Körper \(K(\alpha_{1})\) eine Primzahl, so sind die \(\lambda\) konjugierten Zahlen \(\pi_{1}\), \(\pi_{2}\), \(\ldots\) \(\pi_{\lambda}\) in den \(\lambda\) konjugierten Körpern \(K(\alpha_{1})\), \(K(\alpha_{2})\), \(\ldots\) \(K(\alpha_{\lambda})\) bzw. ebenfalls Primzahlen. Alle diese konjugierten Primzahlen haben dieselbe Ordnung \(e\) und denselben Grad \(f\). Ist \(\beta_{1}\) irgend eine Zahl von \(K(\alpha_{1})\), deren Ordnungszahl \(\varrho\) ist, so besitzen alle konjugierten Zahlen \(\beta_{i}\) dieselbe Ordnungszahl. Bilden
\[\overset{(0)}{\varepsilon}_{1},\overset{(1)}{\varepsilon}_{1},\ldots\overset{(\sigma-1)}{\varepsilon}_{1}\]
ein vollständiges System modulo \(\pi_{1}\) inkongruenter ganzer Zahlen des Bereiches \(K(\alpha_{1})\), so bilden allgemein die \(\sigma\) konjugierten Zahlen des Bereiches \(K(\alpha_{i})\)
\[\overset{(0)}{\varepsilon}_{i},\overset{(1)}{\varepsilon}_{i},\ldots\overset{(\sigma-1)}{\varepsilon}_{i}\]
ein vollständiges System modulo \(\pi_{i}\) inkongruenter Zahlen für diesen Bereich.

Ist \(\beta_{1}\) irgend eine Zahl des Körpers \(K(\alpha_{1})\), so besteht nach dem a. S. 145 bewiesenen Satze eine Darstellung von der folgenden Form:
\[\beta_{1}=\varepsilon_{1}^{(\varrho)}\pi_{1}^{\varrho}+\varepsilon_{1}^{(\varrho+1)}\pi_{1}^{\varrho+1}+\cdots \quad (p), \tag{3}\]
und da jede Gleichung innerhalb dieses Bereiches beim Übergang zu den konjugierten Zahlen richtig bleibt, so ergeben sich aus ihr die folgenden \(\lambda\) Darstellungen der konjugierten Zahlen \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) \(\beta_{\lambda}\):
\[\EqKey{or-eq-1001-3a}\beta_{i}=\varepsilon_{i}^{(\varrho)}\pi_{i}^{\varrho}+\varepsilon_{i}^{(\varrho+1)}\pi_{i}^{\varrho+1}+\cdots \quad (p) \quad (i=1,2,\cdots\lambda). \tag{3a}\]
Diese konjugierten Wurzeln bilden also einen Zyklus von \(\lambda\) konjugierten \(p\)-adischen algebraischen Zahlen, welche nach ganzen Potenzen der konjugierten Primzahlen \(\pi_{i}\) fortschreiten.

Wir werden nun sehr bald sehen, daß im allgemeinen die gemeinsame Ordnung \(e\) dieser Primzahlen \(\pi_{i}\) gleich Eins ist, d. h. daß im allgemeinen
\[\pi_{1}=\pi_{2}=\cdots=\pi_{\lambda}=p\]
angenommen werden kann; dann bilden also die \(\lambda\) konjugierten Zahlen \(\beta_{i}\) einen Zyklus \(p\)-adischer Zahlen, welche alle nach \Sp{ganzen} Potenzen der \NFolio{HN08}{148}Primzahl \(p\) fortschreiten; diese unterscheiden sich also allein dadurch von den \Sp{rationalen} \(p\)-adischen Zahlen
\[e^{(\varrho)}p^{\varrho}+e^{(\varrho+1)}p^{\varrho+1}+\cdots,\]
daß die Koeffizienten \(\varepsilon_{i}^{(r)}\) eindeutig bestimmte Zahlen aus der Reihe \((\overset{(0)}{\varepsilon}_{i},\overset{(1)}{\varepsilon}_{i},\ldots\overset{(\sigma-1)}{\varepsilon}_{i})\) aller \(p^{f}\) modulo \(\mathfrak{p}\) inkongruenten ganzen Zahlen des Bereiches \(K(\alpha_{i})\) sind, während die \(e^{(r)}\) eindeutig bestimmte Zahlen aus der Reihe \((0,1,\ldots p-1)\) aller \(p\) modulo \(p\) inkongruenten ganzen Zahlen des Bereiches \(K(1)\) waren. Nur in gewissen, besonderen Fällen, welche aber stets auftreten können, sind diese \(\lambda\) konjugierten Primzalhen\Sic{127} \(\pi_{i}\) nicht gleich \(p\), sondern es ist dann:
\[p=\pi_{i}^{e}\overline{\varepsilon}_{i}, \tag{4}\]
wo \(\overline{\varepsilon}_{i}\) eine Einheit bedeutet, oder also es sind die \(\lambda\) konjugierten Primzahlen \(\pi_{1}\), \(\pi_{2}\), \(\ldots\) \(\pi_{\lambda}\) Wurzeln der Gleichungen \(e^{\text{ten}}\) Grades
\[\pi_{i}^{e}=p\varepsilon_{i}, \tag{4a}\]
wenn allgemein \(\varepsilon_{i}=\frac{1}{\overline{\varepsilon}_{i}}\) wieder eine Einheit von \(K(\alpha_{i})\) ist.

Also ist in diesem allgemeinsten Falle:
\[\EqKey{or-eq-1003-4b}\pi_{i}=p^{\frac{1}{e}}\overset{(0)}{\varepsilon}_{i} \tag{4b}\]
wo \(\overset{(0)}{\varepsilon}_{i}=\sqrt[e]{\varepsilon_{i}}\) zwar im allgemeinen nicht mehr dem Körper \(K(p,\alpha_{i})\) angehört, aber doch eine algebraische Einheit modulo \(p\) ist, weil ja ihre \(e^{\text{te}}\) Potenz gleich \(\varepsilon_{i}\), also eine Einheit ist (vgl. d. Bem. a. S. 135 unten). Aber man sieht, daß auch allgemeiner die konjugierten Primzahlen \(\pi_{1}\), \(\pi_{2}\), \(\ldots\) \(\pi_{\lambda}\) alle untereinander äquivalent sind, da sie sich nur um Einheiten unterscheiden, welche allerdings im allgemeinen keinem der Körper \(K(\alpha_{i})\) angehören. In der Tat folgt ja aus den Gleichungen:
\[\pi_{i}^{e}=p\varepsilon_{i}, \quad \pi_{k}^{e}=p\varepsilon_{k},\]
daß
\[\left(\frac{\pi_{i}}{\pi_{k}}\right)^{e}=\frac{\varepsilon_{i}}{\varepsilon_{k}}=\varepsilon_{ik}\]
ist, wo auch \(\varepsilon_{ik}\) als Quotient der beiden Einheiten \(\varepsilon_{i}\) und \(\varepsilon_{k}\) eine Einheit sein muß; also ist
\[\frac{\pi_{i}}{\pi_{k}}=\sqrt[e]{\varepsilon_{ik}}=\overset{(0)}{\varepsilon}_{ik},\]
und \(\overset{(0)}{\varepsilon}_{ik}\) ist wieder eine Einheit. Also ist
\[\pi_{i}=\pi_{k}\overset{(0)}{\varepsilon}_{ik}, \tag{5}\]
beide Primteiler sind also wirklich äquivalent, und beide sind nach \Go{or-eq-1003-4b}{(4b)} äquivalent \(p^{\frac{1}{e}}\).

\NFolio{HN08}{149}In diesem Falle sind demnach die \(\lambda\) konjugierten Primzahlen \(\pi_{i}\) nicht gleich \(p\), sondern, abgesehen von Einheiten, gleich \(p^{\frac{1}{e}}\), und die konjugierten Reihenentwicklungen \Go{or-eq-1001-3a}{(3a)} schreiten also nicht nach ganzen Potenzen der Primzahl \(p\) selbst, sondern nach ganzen Potenzen von \(p^{\frac{1}{e}}\) fort. Der hier auftretende Zyklus konjugierter \(p\)-adischer Zahlen hat also ganz ähnlichen Charakter wie der Zyklus der konjugierten Potenzreihen:
\[u=\varepsilon^{(\varrho)}(z-\alpha)^{\frac{\varrho}{e}}+\varepsilon^{(\varrho+1)}(z-\alpha)^{\frac{\varrho+1}{e}}+\cdots\]
für die Wurzeln \(u\) einer algebraischen Gleichung \(f(u,z)=0\) in der Umgebung eines \(e\)-blättrigen Verzweigungspunktes \((z=\alpha)\). Daß dieses Entsprechen keine bloße Analogie ist, sondern daß jene beiden Theorieen auch hier in Wahrheit völlig identisch sind, wird später gezeigt werden.

Wir wollen aber mit Rücksicht auf diese Beziehung die Zahl \(p\) eine \Sp{Verzweigungszahl \(e^{\text{ter}}\) Ordnung} für den Körper \(K(\alpha)\) nennen, wenn \(p\) die \(e^{\text{te}}\) Potenz einer Primzahl \(\pi\) ist. Ist \(e=1\), also \(p\) selbst eine Primzahl innerhalb \(K(\alpha)\), so soll \(p\) eine \Sp{Verzweigungszahl erster Ordnung} oder \Sp{eine reguläre Primzahl} für den Bereich \(K(\alpha)\) genannt werden.

Da alle Resultate, welche sich auf die Teilbarkeit der Zahlen \(\beta_{i}\) durch eine Potenz einer Primzahl \(\pi_{i}\) des Körpers \(K(\alpha_{i})\) beziehen, eine notwendige Folge der entsprechenden Tatsachen innerhalb eines dieser Körper \(K(\alpha_{1})\) sind, und da alle konjugierten Primzahlen \(\pi_{1}\), \(\pi_{2}\), \(\ldots\) \(\pi_{\lambda}\) untereinander äquivalent sind, so will ich im folgenden den Ausdruck der hier auftretenden Teilbarkeitsbeziehungen dadurch erleichtern, daß ich \Sp{allen \(\lambda\) konjugierten Körpern denselben Primteiler \(\mathfrak{p}\)} zuordne, und ich will jetzt die Teilbarkeit einer algebraischen Zahl durch eine Potenz von \(\mathfrak{p}\) folgendermaßen definieren:

Eine Zahl \(\beta\) des Bereiches \(K(\alpha)\) ist durch \(\mathfrak{p}^{\varrho}\) \Sp{genau} teilbar, wenn \Sp{jede} der \(\lambda\) konjugierten Zahlen \(\beta_{i}\) genau die Ordnungszahl \(\varrho\) besitzt, wenn also
\[\beta_{i}=\varepsilon_{i}\pi_{i}^{\varrho} \quad (i=1,2,\cdots\lambda)\]
ist, wo \(\pi_{i}\) eine Primzahl von \(K(\alpha_{i})\) bedeutet, und \(\varepsilon_{i}\) eine Einheit jenes Körpers ist.

Eine Zahl \(\beta\) ist allgemeiner durch \(\mathfrak{p}^{\varrho_{0}}\) teilbar, oder sie genügt der Kongruenz:
\[\beta\equiv 0 \quad \ModB{\mon{\mathfrak{p}^{\varrho_{0}}}}. \tag{5}\]
wenn jede der \(\lambda\) konjugierten Zahlen \(\beta_{i}\) durch die \(\varrho_{0}^{\text{te}}\), aber eventuell auch durch eine höhere Potenz einer Primzahl \(\pi_{i}\) \NFolio{HN08}{150}des zugehörigen Körpers \(K(\alpha_{i})\) teilbar ist. Sie vertritt also jede der \(\lambda\) Kongruenzen:
\[\beta_{i}\equiv 0 \quad \ModB{\mon{\pi_{i}^{\varrho_{0}}}} \quad (i=1,2,\cdots\lambda). \tag{5a}\]
Die vorher gegebenen Definitionen der Ordnung, des Grades und der Norm des Primteilers \(\mathfrak{p}\) behalten ihre Gültigkeit. Zwei Zahlen \(\beta\) und \(\beta'\) heißen \Sp{kongruent modulo \(\mathfrak{p}^{\varrho}\)}, wenn die Kongruenz:
\[\beta_{i}\equiv\beta_{i}' \quad \ModB{\mon{\pi_{i}^{\varrho}}}\]
für einen der \(\lambda\) konjugierten Körper \(K(\alpha_{1})\), \(\ldots\) \(K(\alpha_{\lambda})\) und somit auch für alle besteht. Zwei Zahlen \(\beta\) und \(\beta'\) sollen \Sp{gleich für den Bereich von \(\mathfrak{p}\)} (oder für den Bereich von \(p\)) heißen, wenn sie für jede noch so hohe Potenz von \(\mathfrak{p}\) (oder, was dasselbe ist, von \(p\)) kongruent sind (s. S. 128 oben). Diese Beziehung werde durch die Gleichung
\[\beta=\beta' \quad (\mathfrak{p})\]
ausgedrückt.

Die \(\lambda\) konjugierten \(p\)-adischen algebraischen Zahlen
\[\beta_{1},\beta_{2},\ldots\beta_{\lambda}\]
lassen sich für den Bereich von \(\mathfrak{p}\) in konjugierte Reihen
\[\beta_{i}=\sum_{\nu=\varrho}^{\infty}\varepsilon_{i}^{(\nu)}\pi_{i}^{\nu} \quad (\mathfrak{p}) \quad (i=1,2,\cdots\lambda)\]
entwickeln, welche nach ganzen Potenzen irgendwelcher konjugierten Primzahlen \(\pi_{i}\) der Bereiche \(K(\alpha_{i})\) fortschreiten; ich will diese \(\lambda\) Entwicklungen gemeinsam \Sp{die dem Primteiler \(\mathfrak{p}\) zugeordneten \(p\)-adischen Darstellungen von} \(\beta\) nennen.

Sind allgemeiner:
\[\beta_{1}=\varepsilon_{1}\pi_{1}^{\varrho}, \quad \gamma_{2}=\zeta_{2}\pi_{2}^{\sigma} \tag{6}\]
zwei Zahlen der beiden konjugierten Körper \(K(\alpha_{1})\) und \(K(\alpha_{2})\), welche bzw. genau durch \(\mathfrak{p}^{\varrho}\) und \(\mathfrak{p}^{\sigma}\) teilbar sind, und beachtet man, daß die beiden konjugierten Primzahlen \(\pi_{1}\) und \(\pi_{2}\) äquivalent sind, daß also:
\[\pi_{2}=\varepsilon_{12}\pi_{1} \tag{6a}\]
ist, wo \(\varepsilon_{12}\) auch eine Einheit bedeutet, so folgt aus den Gleichungen:
\[\begin{aligned}\beta_{1}\gamma_{2}&=\varepsilon_{1}\zeta_{2}\cdot\pi_{1}^{\varrho}\pi_{2}^{\sigma}=(\varepsilon_{1}\zeta_{2}\varepsilon_{12}^{\sigma})\pi_{1}^{\varrho+\sigma},\\ \frac{\beta_{1}}{\gamma_{2}}&=\frac{\varepsilon_{1}}{\zeta_{2}\varepsilon_{12}^{\sigma}}\pi_{1}^{\varrho-\sigma},\\ \beta_{1}\pm\gamma_{2}&=\pi_{1}^{\varrho}(\varepsilon_{1}\pm\zeta_{2}\varepsilon_{12}^{\sigma}\pi_{1}^{\sigma-\varrho}),\end{aligned} \tag{6b}\]
daß das Produkt und der Quotient jener Zahlen bzw. genau durch \(\mathfrak{p}^{\varrho+\sigma}\) und \(\mathfrak{p}^{\varrho-\sigma}\) teilbar ist; ferner folgt aus der dritten Gleichung, daß die Summe oder die Differenz zweier Zahlen von den Ordnungen \(\varrho\) und \(\sigma\) \NFolio{HN08}{151}mindestens durch \(\mathfrak{p}^{\varrho}\) teilbar ist, wenn \(\varrho\leqq\sigma\) ist. Also behält auch für diejenigen \(p\)-adischen algebraischen Zahlen, welche aus Zahlen \Sp{verschiedener} konjugierter Körper durch die elementaren Rechenoperationen zusammengesetzt sind, \(\mathfrak{p}\) ebenfalls den Charakter eines Primteilers.

Ich will diese Resultate benutzen, um gleich hier einen der wichtigsten Sätze unserer Theorie zu beweisen. Bis jetzt hat sich nämlich ergeben, daß die einem Primteiler \(\mathfrak{p}\) zugeordneten Reihen nach ganzen Potenzen der konjugierten algebraischen Zahlen
\[\pi_{i}=p^{\frac{1}{e}}\varepsilon_{i},\]
d. h. im allgemeinen nach gebrochenen Potenzen der Primzahl \(p\) fortschreiten. In den allermeisten Fällen ist aber wie bereits a. S. 147 unten erwähnt wurde, der Nenner \(e\) des Exponenten gleich Eins, d. h. es ist
\[\pi_{1}=\pi_{2}=\cdots=\pi_{\lambda}=p,\]
und jene konjugierten algebraischen Zahlen \(\beta_{i}\) schreiten ebenso wie die rationalen \(p\)-adischen Zahlen nach ganzen Potenzen von \(p\) fort, allerdings mit algebraischen Koeffizienten. Es besteht nämlich der Satz:

Ist die Körperdiskriminante \(d(\gamma^{(1)},\ldots\gamma^{(\lambda)})\) von \(K(\alpha)\) durch \(p\) nicht teilbar, so ist \(p\) selber in diesem Körper eine Primzahl.

\noindent Dieser Satz ist offenbar vollständig bewiesen, wenn die Richtigkeit des folgenden Theorems dargetan ist:

Ist \((\gamma_{1}^{(1)},\gamma_{1}^{(2)},\ldots\gamma_{1}^{(\lambda)})\) ein Fundamentalsystem für den Körper \(K(\alpha_{1})\), dessen Diskriminante durch \(p\) nicht teilbar ist, so ist eine ganze Zahl
\[\EqKey{or-eq-1014-7}\beta_{1}=c_{1}\gamma_{1}^{(1)}+c_{2}\gamma_{1}^{(2)}+\cdots+c_{\lambda}\gamma_{1}^{(\lambda)} \tag{7}\]
dann und nur dann durch den Primteiler \(\mathfrak{p}\) teilbar, wenn sie durch die reelle Primzahl \(p\) teilbar ist.

\noindent Aus diesem Satze folgt nämlich, daß eine ganze Zahl \(\pi_{1}\), deren Norm von positiver, aber möglichst niedriger Ordnung ist, genau durch \(p\) selbst teilbar sein muß.

Soll nun \(\beta_{1}\) in \Go{or-eq-1014-7}{(7)} durch \(\mathfrak{p}\) teilbar sein, so gilt dasselbe auch für die konjugierten Zahlen \(\beta_{2}\), \(\ldots\) \(\beta_{\lambda}\). Also müssen \(c_{1}\), \(c_{2}\), \(\ldots\) \(c_{\lambda}\) so bestimmt werden, daß sie den \(\lambda\) linearen Kongruenzen:
\[\begin{aligned}&c_{1}\gamma_{1}^{(1)}+\cdots+c_{\lambda}\gamma_{1}^{(\lambda)}\equiv 0\\ &c_{1}\gamma_{2}^{(1)}+\cdots+c_{\lambda}\gamma_{2}^{(\lambda)}\equiv 0\\ &\vdots\\ &c_{1}\gamma_{\lambda}^{(1)}+\cdots+c_{\lambda}\gamma_{\lambda}^{(\lambda)}\equiv 0\end{aligned} \quad \ModB{\mon{\mathfrak{p}}} \tag{7a}\]
genügen, deren Auflösung die \(\lambda\) Bedingungen:
\[\EqKey{or-eq-1016-7b}c_{h}\cdot\left|\gamma_{k}^{(i)}\right|\equiv 0 \quad \ModB{\mon{\mathfrak{p}}} \quad (h=1,2,\cdots\lambda) \tag{7b}\] \NFolio{HN08}{152}ergibt. Ist nun, wie vorausgesetzt wurde, die Diskriminante
\[d(\gamma^{(1)},\ldots\gamma^{(\lambda)})=\left|\gamma_{k}^{(i)}\right|^{2}\]
eine Einheit modulo \(p\), so müssen wegen \Go{or-eq-1016-7b}{(7b)} alle Koeffizienten \(c_{1}\), \(c_{2}\), \(\ldots\) \(c_{\lambda}\) durch \(\mathfrak{p}\) teilbar sein; da diese aber rationale ganze Zahlen sind, so können sie nur dann \(\mathfrak{p}\) enthalten, wenn sie alle durch \(p\) teilbar sind, wenn also allgemein \(c_{h}=p\overline{c}_{h}\), mithin:
\[\beta=p(\overline{c}_{1}\gamma^{(1)}+\cdots+\overline{c}_{\lambda}\gamma^{(\lambda)})\]
ist. Dann ist aber \(\beta\) algebraisch durch \(p\) teilbar, unsere Behauptung ist also vollständig bewiesen. Erst später werde ich zeigen, daß auch umgekehrt, falls die Körperdiskriminante durch \(p\) teilbar ist, \(p\) in diesem Körper den Primzahlcharakter verliert; es wird eine besonders wichtige Aufgabe sein, die Ordnungszahl der Körperdiskriminante zu bestimmen, wenn die Ordnungszahl \(e\) des Primfaktors \(\pi\sim p^{\frac{1}{e}}\) gegeben ist.

Der hier betrachtete einfachste Fall tritt sicher ein, wenn die Diskriminante \(d(\alpha)\) der den Körper \(K(\alpha)\) bestimmenden Gleichung
\[f(x)=(x-\alpha_{1})(x-\alpha_{2})\ldots(x-\alpha_{\lambda})=0 \tag{8}\]
durch \(p\) nicht teilbar ist. Denn in diesem Falle ist schon die Basis:
\[1,\alpha,\ldots\alpha^{\lambda-1} \tag{8a}\]
ein Fundamentalsystem modulo \(p\) für den Körper \(K(\alpha)\), weil die Diskriminante:
\[d(\alpha)=\left|1,\alpha_{i},\alpha_{i}^{2},\ldots\alpha_{i}^{\lambda-1}\right|^{2} \quad (i=1,2,\cdots\lambda) \tag{8b}\]
n. d. V. durch \(p\) nicht teilbar ist; also ist in dem Körper \(K(\alpha)\) \(p\) selbst eine Primzahl, und jede \(p\)-adische Zahl desselben ist auf eine einzige Weise in der Form darstellbar:
\[\beta=\varepsilon^{(0)}+\varepsilon^{(1)}p+\cdots=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\cdots.\]
Hier sind die Koeffizienten bestimmte modulo \(p\) reduzierte ganze algebraische Zahlen
\[\varepsilon=e_{0}+e_{1}\alpha+\cdots+e_{\lambda-1}\alpha^{\lambda-1},\]
deren Koeffizienten \(e_{i}\) Zahlen der Reihe \(0\), \(1\), \(\ldots\) \(p-1\) sind.

\selectlanguage{german}\frenchspacing
\UnitStart{B7}{CHAPTER 7}{Auflösung der Gleichungen, Divisoren}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~153--179}
\PaperTitle{\NFolio{HN08}{153}Siebentes Kapitel.\NL Die Auflösung der ganzzahligen Gleichungen für den Bereich einer beliebigen Primzahl. Theorie der algebraischen Divisoren.}
\Head{\SecKey{B7-s1}\HeadMark{B7-h1018}{§ 1. Die p-adischen algebraischen Zahlen eines Körpers K(α) und die ganzen Funktionen mit p-adischen algebraischen Koeffizienten}§ 1. Die \(p\)-adischen algebraischen Zahlen eines Körpers \(K(\alpha)\) und die ganzen Funktionen mit \(p\)-adischen algebraischen Koeffizienten.}
Durch die Ergebnisse des vorigen Kapitels sind wir dazu geführt worden, die \(p\)-adischen algebraischen Zahlen:
\[\EqKey{or-eq-1019-1}\beta=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots=\varepsilon^{(0)}+\varepsilon^{(1)}\pi+\varepsilon^{(2)}\pi^{2}+\cdots \tag{1}\]
eines bestimmten Körpers \(K(\alpha)\) in genau derselben Weise zu betrachten, wie wir früher die rationalen \(p\)-adischen Zahlen
\[B=e^{(0)},e^{(1)}e^{(2)}\ldots=e^{(0)}+e^{(1)}p+e^{(2)}p^{2}+\cdots \tag{1a}\]
untersucht hatten. Das Hauptresultat war, daß die \(p\)-adischen algebraischen Zahlen wörtlich denselben Gesetzen gehorchen, wie die \(p\)-adischen rationalen Zahlen, nur tritt eben an die Stelle der rationalen Primzahl \(p\) die algebraische Primzahl \(\pi\) oder, was dasselbe ist, der algebraische Primdivisor \(\mathfrak{p}\). Dann ergeben aber alle elementaren Rechenoperationen, bei ihrer Anwendung auf beliebige \(p\)-adische algebraische Zahlen wieder eindeutig bestimmte algebraische Zahlen als Resultate, welche nach genau denselben Regeln gefunden werden, wie in dem Gebiete der rationalen Zahlen.

Hieraus folgt, daß alle Sätze, welche wir für die rationalen \(p\)-adischen Zahlen bewiesen hatten, auch für die algebraischen \(p\)-adischen Zahlen eines bestimmten Körpers \(K(\alpha)\) gültig bleiben, und daß dasselbe auch für die ganzen rationalen Funktionen:
\[\EqKey{or-eq-1020-2}f(x)=A_{0}x^{n}+A_{1}x^{n-1}+\cdots+A_{n} \tag{2}\]
gilt, deren Koeffizienten jetzt nicht rationale, sondern algebraische \(p\)-adische Zahlen eines ein für allemale fest gewählten Körpers \(K(\alpha)\) sind. Ich gebe daher hier nur jene Resultate an, und verweise auf die im dritten und vierten Kapitel gegebenen Beweise.

\NFolio{HN08}{154}Ich nenne die gewöhnlichen ganzen algebraischen Zahlen
\[\beta^{(0)}=\varepsilon^{(0)}; \quad \beta^{(1)}=\varepsilon^{(0)},\varepsilon^{(1)}=\varepsilon^{(0)}+\varepsilon^{(1)}\pi; \quad \beta^{(2)}=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}=\varepsilon^{(0)}+\varepsilon^{(1)}\pi+\varepsilon^{(2)}\pi^{2};\cdots\]
den \Sp{nullten, ersten, zweiten Näherungswert der ganzen \(p\)-adischen algebraischen Zahl} \(\beta\) in \Go{or-eq-1019-1}{(1)} für den Bereich von \(\mathfrak{p}\), und stelle die analoge Definition auch für die gebrochenen \(p\)-adischen algebraischen Zahlen auf. Diese präzisere Definition der Näherungswerte unterscheidet sich nur dadurch von der a. S. 127 gegebenen, daß dort die Entwicklung der \(p\)-adischen Zahlen noch nach Potenzen von \(p\sim\pi^{e}\) erfolgen mußte; offenbar geht die Entwicklung von \(\beta\) nach Potenzen von \(\pi\) in die a. a. O. gegebene Entwicklung nach Potenzen von \(p\sim\pi^{e}\) über, wenn man in \Go{or-eq-1019-1}{(1)} immer je \(e\) aufeinander folgende Glieder zu einem einzigen zusammenfasst.

Jede Funktion \(f(x)\) in \Go{or-eq-1020-2}{(2)} kann man durch Division mit einer geeignet gewählten Zahl \(\varepsilon\pi^{\delta}\) in der Form darstellen:
\[f(x)=\varepsilon\pi^{\delta}f_{0}(x), \tag{3}\]
wo
\[f_{0}(x)=\pi^{\varrho}x^{n}+C_{1}x^{n-1}+\cdots+C_{n} \tag{3a}\]
eine primitive Funktion ist, d. h. eine Funktion, deren Koeffizienten \(\pi^{\varrho}\), \(C_{1}\), \(\ldots\) \(C_{n}\) ganze algebraische Zahlen sind, von denen mindestens eine eine Einheit ist, und in welcher der Koeffizient der höchsten Potenz eine reine Potenz \(\pi^{\varrho}\) von \(\pi\) ist. Auch jetzt wollen wir die Funktion \(f_{0}(x)\) \Sp{primär} nennen. Dann heißt \(\pi^{\delta}\) \Sp{der Zahlenteiler} von \(f(x)\). Da das Produkt von zwei primären Funktionen auch hier wieder primär ist, so besteht der Satz:

(I) Der Zahlenteiler eines Produktes zweier Funktionen ist dem Produkte der Zahlenteiler seiner Faktoren gleich.

Die ganze Funktion:
\[f^{(k)}(x)=A_{0}^{(k)}x^{n}+A_{1}^{(k)}x^{n-1}+\cdots+A_{n}^{(k)}, \tag{4}\]
welche aus \(f(x)\) in \Go{or-eq-1020-2}{(2)} dadurch hervorgeht, daß dort jeder Koeffizient \(A=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots\) durch seinen \(k^{\text{ten}}\) Näherungswert \(A^{(k)}=\varepsilon^{(0)},\varepsilon^{(1)}\ldots\varepsilon^{(k)}\) ersetzt wird, nenne ich \Sp{den \(k^{\text{ten}}\) Näherungswert jener Funktion}. Dann bilden die Näherungswerte nullter, erster \(\ldots\) Ordnung von \(f(x)\):
\[f^{(0)}(x), \quad f^{(1)}(x), \quad f^{(2)}(x),\ldots\]
eine Reihe wohldefinierter ganzer Funktionen mit gewöhnlichen algebraischen Koeffizienten. Ich nenne zwei Funktionen \(f(x)\) und \(\overline{f}(x)\) mit \(p\)-adischen algebraischen Koeffizienten \Sp{kongruent modulo \(\mathfrak{p}^{k+1}\)}, \NFolio{HN08}{155}wenn ihre \(k^{\text{ten}}\) Näherungswerte \(f^{(k)}(x)\) und \(\overline{f}^{(k)}(x)\) noch gleich sind, und ich bezeichne diese Beziehung folgendermaßen:
\[f(x)\equiv\overline{f}(x) \quad \ModB{\mon{\mathfrak{p}^{k+1}}}.\]
Dagegen sollen die beiden Funktionen \Sp{gleich für den Bereich von \(\mathfrak{p}\)} heißen, wenn ihre Näherungswerte von genügend hoher Ordnung für jede noch so hohe Potenz von \(\mathfrak{p}\) kongruent sind; dies ist dann und nur dann der Fall, wenn beide Funktionen gleiche Koeffizienten haben, also identisch sind.

Da das Euklidische Verfahren zur Bestimmung des größten gemeinsamen Teilers auf die Funktionen mit algebraischen Koeffizienten anwendbar bleibt, so gelten auch für diese die folgenden Sätze, welche nur Konsequenzen jener Tatsache sind:

(II) Zwei Funktionen \(f(x)\) und \(g(x)\) mit algebraischen Koeffizienten besitzen stets einen größten gemeinsamen Teiler, welcher auf rationalem Wege, nämlich mit Hilfe des Euklididischen\Sic{128} Verfahrens gefunden werden kann. Ist dieser Teiler eine Konstante, so heißen \(f(x)\) und \(g(x)\) \Sp{teilerfremd}. Dies letztere ist dann und nur dann der Fall, wenn ihre Resultante \(R(f(x),g(x))\) von Null verschieden ist.

Eine Funktion \(P(x)\) mit \(p\)-adischen algebraischen Koeffizienten des Bereiches \(K(\alpha)\), welche sich nicht in solche Faktoren niedrigeren Grades zerlegen läßt, deren Koeffizienten demselben Bereiche \(K(p,\alpha)\) angehören, heißt eine \Sp{irreduktible oder Primfunktion}. Auch hier beweist man genau ebenso, wie dies a. S. 66 flgde. geschehen ist, die Richtigkeit des Fundamentalsatzes:

(III) Jede Funktion \(F(x)\) läßt sich auf eine einzige Weise in Primfunktionen zerlegen, und es gibt ein endliches Verfahren, um diese Zerlegung mit jeder vorgegebenen Genauigkeit durchzuführen.

Die Frage, ob eine vorgelegte Funktion \(F(x)\) dieses Bereiches in Faktoren zerfällt, und welches diese sind, wird durch den folgenden Satz beantwortet, der genau ebenso, wie das entsprechende Theorem a. S. 68--70 bewiesen wird:

\LineKey{or-eq-1030-IV}\Go{or-eq-1030-IV}{(IV)} Ist die Diskriminante
\[D(F(x))=R(F(x),F'(x))=\pi^{\delta}E \quad (\mathfrak{p})\]
von \(F(x)\) genau durch \(\mathfrak{p}^{\delta}\) teilbar, so zerfällt die Funktion \(F(x)\) dann und nur dann in Faktoren niedrigeren Grades, wenn ihr \(\delta^{\text{ter}}\) Näherungswert \(F^{(\delta)}(x)\) modulo \(\mathfrak{p}^{\delta+1}\) zerfällt; die Frage, ob dies letztere der Fall ist oder nicht, kann durch eine endliche Anzahl von Versuchen gelöst werden (s. S. 67 oben).

\NFolio{HN08}{156}Jeder Zerlegung von \(F^{(\delta)}(x)\) modulo \(\mathfrak{p}^{\delta+1}\):
\[F^{(\delta)}(x)\equiv\overline{f}(x)\overline{g}(x) \quad \ModB{\mon{\mathfrak{p}^{\delta+1}}}\]
in zwei Faktoren niedrigeren Grades \(\overline{f}(x)\) und \(\overline{g}(x)\) entspricht dann eine Zerlegung:
\[F(x)=f(x)g(x) \quad (\mathfrak{p})\]
der vorgelegten Funktion in zwei Faktoren der gleichen Grade, wie \(\overline{f}\) bzw. \(\overline{g}\) in der Weise, daß \(\overline{f}(x)\) und \(\overline{g}(x)\) bzw. die Näherungswerte von \(f(x)\) und \(g(x)\) sind. Diese Faktoren können sukzessive mit jeder vorgegebenen Genauigkeit berechnet werden.

Selbstverständlich bleiben alle Sätze über die Zerlegung einer Funktion innerhalb eines Körpers \(K(\alpha)\) bestehen, wenn die zu untersuchende Funktion \(F(x)\) \Sp{rationale} \(p\)-adische Koeffizienten hat, denn ihr Bereich bildet ja einen Teilbereich der algebraischen \(p\)-adischen Zahlen eines jeden Körpers \(K(\alpha)\). Jede solche Funktion ist also innerhalb eines beliebigen algebraischen Körpers \(K(p,\alpha)\) auf eine einzige Art in irreduktible Faktoren zerlegbar.

\Head{\SecKey{B7-s2}\HeadMark{B7-h1033}{§ 2. Die Zerlegung der ganzen Funktionen in ihre p-adischen Linearfaktoren. Das Gaußsche Fundamentaltheorem für den Bereich der p-adischen Zahlen}§ 2. Die Zerlegung der ganzen Funktionen in ihre \(p\)-adischen Linearfaktoren.\NL Das Gaußsche Fundamentaltheorem für den Bereich der \(p\)-adischen Zahlen.}
Die im vorigen Paragraphen bewiesenen Sätze benutze ich nun zur Lösung der folgenden Fundamentalaufgabe:

Eine beliebig gegebene Funktion
\[f(x)=x^{\lambda}+a_{1}x^{\lambda-1}+\cdots+a_{\lambda}\]
mit \Sp{rationalen} \(p\)-adischen Koeffizienten soll in einem geeignet gewählten algebraischen Körper in ein Produkt von \(\lambda\) Linearfaktoren \(x-\xi_{i}\) so zerlegt werden, daß die Gleichung:
\[f(x)=(x-\xi_{1})(x-\xi_{2})\ldots(x-\xi_{\lambda}) \quad (p)\]
für ein variables \(x\) identisch erfüllt ist.

Ich werde diese Aufgabe vollständig lösen und zeigen, daß sie nur auf eine Weise gelöst werden kann. Ist das geschehen, so ist zugleich bewiesen, daß jede Gleichung \(f(x)=0\) für den Bereich einer beliebigen Primzahl \(p\), stets genau so viele \(p\)-adische algebraische Wurzeln \((\xi_{1},\xi_{2},\ldots\xi_{\lambda})\) besitzt, als ihr Grad angibt, d. h. es ist damit das \Sp{Gauß}ische Fundamentaltheorem in der Theorie der Gleichungen auch für den Bereich der \(p\)-adischen Zahlen bewiesen, wenn \(p\) irgend eine Primzahl bedeutet.

Ich brauche diese Aufgabe nur unter der Voraussetzung zu lösen, daß \(f(x)\) für den Bereich der rationalen \(p\)-adischen Zahlen irreduktibel \NFolio{HN08}{157}ist, denn jede reduktible Funktion zerfällt ja eindeutig in irreduktible Faktoren; ist man also imstande, jede irreduktible Funktion in Linearfaktoren zu zerlegen, so gilt für die reduktiblen Funktionen dasselbe.

Zweitens braucht man nur einen der \(\lambda\) Linearfaktoren einer solchen Funktion zu bestimmen; ist dies nämlich geschehen, so ergeben sich, wie gleich gezeigt werden wird, die \(\lambda-1\) übrigen Faktoren aus diesem auf höchst einfache Weise.

Drittens wollen und können wir die Koeffizienten \(a_{1}\), \(\ldots\) \(a_{\lambda}\) der zu zerlegenden irreduktiblen Funktion \(f(x)\) als \Sp{ganze} \(p\)-adische Zahlen voraussetzen; wären sie nämlich gebrochen und wäre \(p^{\varrho}\) ihr gemeinsamer Nenner, so führt die Substitution
\[x=\frac{y}{p^{\varrho}},\]
wie a. S. 119 unten bewiesen wurde, die irreduktible Funktion \(f(x)\) in eine andere \(g(y)\) über, in welcher der Koeffizient von \(y^{\lambda}\) ebenfalls gleich Eins ist und alle anderen \Sp{ganze} \(p\)-adische Zahlen sind, und aus der Zerlegung von \(g(y)\) in Linearfaktoren ergibt sich ja diejenige von \(f(x)\) ohne weiteres.

Ich stelle also jetzt die folgende Aufgabe:

Wie muß die algebraische Zahl \(\alpha\) gewählt werden, damit die irreduktible ganzzahlige Funktion:
\[\EqKey{or-eq-1041-1}f(x)=x^{\lambda}+a_{1}x^{\lambda-1}+\cdots+a_{\lambda} \tag{1}\]
innerhalb des Körpers \(K(\alpha)\) einen \(p\)-adischen Linearfaktor \(x-\xi\) besitzt?

Es sei
\[\EqKey{or-eq-1042-2}D(f)=p^{\delta}E \tag{2}\]
die Diskriminante von \(f(x)\), und die ganze Funktion:
\[f^{(\delta)}(x)=x^{\lambda}+a_{1}^{(\delta)}x^{\lambda-1}+\cdots+a_{\lambda}^{(\delta)}\]
mit den nicht negativen ganzzahligen Koeffizienten \(a_{i}^{(\delta)}\) sei der \(\delta^{\text{te}}\) Näherungswert von \(f(x)\); dann ist:
\[f(x)\equiv f^{(\delta)}(x), \quad D(f)\equiv D(f^{(\delta)}) \quad \ModB{\mon{p^{\delta+1}}},\]
und \(f^{(\delta)}(x)\) ist ebenfalls modulo \(p^{\delta+1}\), also auch für den Bereich der rationalen \(p\)-adischen Zahlen, irreduktibel, da ja sonst auch \(f(x)\) wegen \Go{or-eq-1030-IV}{(IV)} a. S. 155 zerlegbar sein müßte.

Soll nun \(f(x)\) für den Bereich \(K(\alpha)\) einen Linearfaktor besitzen, so muß nach dem soeben erwähnten Satze a. S. 155 \(\alpha\) so gewählt werden, daß die ganzzahlige Funktion \(f^{(\delta)}(x)\) modulo \(p^{\delta+1}\) einen solchen Linearfaktor \NFolio{HN08}{158}erhält. Dies geschieht aber am einfachsten, wenn man für \(\alpha\) eine der \(\lambda\) Wurzeln \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\lambda}\) der irreduktiblen Gleichung:
\[f^{(\delta)}(x)=0,\]
etwa \(\alpha_{1}\), wählt, denn dann ist ja identisch
\[f^{(\delta)}(x)=(x-\alpha_{1})\overline{f}^{(\delta)}(x),\]
also besteht natürlich auch modulo \(p^{\delta+1}\) die Kongruenz:
\[f(x)\equiv(x-\alpha_{1})\overline{f}^{(\delta)}(x) \quad \ModB{\mon{p^{\delta+1}}},\]
und aus ihr folgt nach dem bereits erwähnten Satze \Go{or-eq-1030-IV}{(IV)} eine Zerlegung:
\[f(x)=(x-\xi_{1})\overline{f}(x) \quad (p),\]
in welcher \(\xi_{1}\) eine eindeutig bestimmte \(p\)-adische Zahl des durch \(\alpha_{1}\) konstituierten Körpers \(K(\alpha_{1})\) ist, deren Näherungswert eben jene Wurzel \(\alpha_{1}\) selbst ist.

Ist also \(\alpha_{1}\) eine der \(\lambda\) Wurzeln der irreduktiblen Gleichung
\[f^{(\delta)}(x)=0,\]
ist \(\pi_{1}\) die zugehörige Primzahl des Körpers \(K(\alpha_{1})\) und ist:
\[\alpha_{1}=\varepsilon_{1}^{(0)},\overline{\varepsilon}_{1}^{(1)}\overline{\varepsilon}_{1}^{(2)}\cdots=\varepsilon_{1}^{(0)}+\overline{\varepsilon}_{1}^{(1)}\pi_{1}+\overline{\varepsilon}_{1}^{(2)}\pi_{1}^{2}+\cdots\]
die Darstellung jener Wurzel \(\alpha_{1}\) als \(p\)-adische Zahl von \(K(\alpha_{1})\), dann gibt es eine eindeutig bestimmte \(p\)-adische Zahl desselben Körpers
\[\xi_{1}=\varepsilon_{1}^{(0)},\varepsilon_{1}^{(1)}\varepsilon_{1}^{(2)}\ldots,\]
welche dasselbe Anfangsglied besitzt wie \(\alpha_{1}\), aber in ihren späteren Ziffern von \(\alpha_{1}\) abweicht, und welche eine \(p\)-adische Wurzel der irreduktiblen Gleichung \(f(x)=0\) ist.

Hiermit ist die Aufgabe, \Sp{eine} Wurzel der irreduktiblen Gleichung \Go{or-eq-1041-1}{(1)} zu bestimmen, vollständig gelöst. Dasselbe Verfahren liefert aber auf einmal alle \(\lambda\) Wurzeln jener Gleichung und damit die vollständige Zerlegung ihrer linken Seite in Linearfaktoren. Ersetzt man nämlich die zuerst gewählte Wurzel \(\alpha_{1}\) von \(f^{(\delta)}(x)=0\) der Reihe nach durch ihren\Sic{129} konjugierten \(\alpha_{2}\), \(\alpha_{3}\), \(\ldots\) \(\alpha_{\lambda}\), so entsprechen diesen die \(\lambda\) konjugierten \(p\)-adischen algebraischen Zahlen
\[\xi_{1},\xi_{2},\ldots\xi_{\lambda},\]
wo allgemein:
\[\xi_{i}=\varepsilon_{i}^{(0)}+\varepsilon_{i}^{(1)}\pi_{i}+\varepsilon_{i}^{(2)}\pi_{i}^{2}+\cdots=\varepsilon_{i}^{(0)},\varepsilon_{i}^{(1)}\varepsilon_{i}^{(2)}\cdots \quad (p)\]
ist, und von denen wir vorläufig nur wissen, daß die erste \(\xi_{1}\) eine Wurzel der Gleichung \(f(x)=0\) ist. Sehr leicht zeigt man aber, \NFolio{HN08}{159}daß alle diese \(\lambda\) Zahlen voneinander verschieden sind und die Gleichung \(f(x)=0\) befriedigen. Bildet man nämlich die Funktion \(\lambda^{\text{ten}}\) Grades:
\[\overline{f}(x)=(x-\xi_{1})(x-\xi_{2})\cdots(x-\xi_{\lambda})=x^{\lambda}+\overline{a}_{1}x^{\lambda-1}+\cdots+\overline{a}_{\lambda},\]
deren Wurzeln die Zahlen \(\xi_{i}\) sind, so ist diese nach dem a. S. 131 mitte bewiesenen Satze entweder irreduktibel oder die Potenz einer irreduktiblen Funktion mit rationalen \(p\)-adischen Koeffizienten, je nachdem alle \(\xi_{i}\) verschieden oder gewisse unter ihnen gleich sind. Andererseits haben die beiden Funktionen \(f(x)\) und \(\overline{f}(x)\) mindestens die eine Wurzel \(\xi_{1}\) gemeinsam; da aber \(f(x)\) nach der Voraussetzung irreduktibel ist, so muß \(\overline{f}(x)=f(x)\) sein; also sind alle jene \(\lambda\) konjugierten algebraischen Zahlen \(\xi_{i}\) voneinander verschieden, und es besteht für ein variables \(x\) die identische Gleichung:
\[\EqKey{or-eq-1045-3}f(x)=(x-\xi_{1})(x-\xi_{2})\cdots(x-\xi_{\lambda}) \quad (p). \tag{3}\]
Endlich erkennt man genau wie a. S. 52, daß die Gleichung \(f(x)=0\) keine weitere Wurzel \(\xi_{0}\) haben kann, welche eine rationale oder algebraische \(p\)-adische Zahl ist. Setzt man nämlich in der Identität \Go{or-eq-1045-3}{(3)} \(x=\xi_{0}\), so folgt aus der Gleichung:
\[(\xi_{0}-\xi_{1})(\xi_{0}-\xi_{2})\ldots(\xi_{0}-\xi_{\lambda})=0 \quad (p),\]
daß mindestens einer dieser Faktoren gleich Null ist, d. h. daß seine Näherungswerte genügend hoher Ordnung durch jede noch so hohe Potenz von \(p\) teilbar sein müssen; und damit ist unsere Behauptung in ihrem vollen Umfange bewiesen.

Es ergibt sich so die folgende einfache Vorschrift für die vollständige Auflösung einer irreduktiblen Gleichung mit beliebigen \Sp{rationalen \(p\)-adischen} Koeffizienten.

Um die irreduktible Gleichung \(\lambda^{\text{ten}}\) Grades:
\[\EqKey{or-eq-1047-4}f(x)=0 \quad (p) \tag{4}\]
für den Bereich der \(p\)-adischen Zahlen vollständig aufzulösen, bilde man zuerst ihre Diskriminante. Ist \(\delta\) die Ordnungszahl derselben, so löse man die Gleichung \(\lambda^{\text{ten}}\) Grades
\[f^{(\delta)}(x)=0 \tag{4a}\]
auf, deren linke Seite der \(\delta^{\text{te}}\) Näherungswert von \(f(x)\) ist, welche also gewöhnliche positive ganzzahlige Koeffizienten besitzt. Ist dann:
\[f^{(\delta)}(x)=(x-\alpha_{1})(x-\alpha_{2})\ldots(x-\alpha_{\lambda}) \tag{4b}\]
die Zerlegung von \(f^{(\delta)}(x)\) in die konjugierten Linearfaktoren, so entspricht ihr die Zerlegung:
\NFolio{HN08}{160}\[f(x)=(x-\xi_{1})(x-\xi_{2})\ldots(x-\xi_{\lambda}) \quad (p), \tag{4c}\]
wo \(\xi_{1}\), \(\xi_{2}\), \(\ldots\) \(\xi_{\lambda}\) eindeutig bestimmte konjugierte \(p\)-adische Zahlen der Körper \(K(\alpha_{1})\), \(\ldots\) \(K(\alpha_{\lambda})\) sind, so daß also allgemein:
\[\xi_{i}=\varepsilon_{i}^{(\varrho)}\pi_{i}^{\varrho}+\varepsilon_{i}^{(\varrho+1)}\pi_{i}^{\varrho+1}+\cdots \quad (p) \tag{4d}\]
ist, und daß \(\alpha_{i}\) ein Näherungswert von \(\xi_{i}\) ist.

Jede im Bereich der rationalen \(p\)-adischen Zahlen irreduktible Gleichung \(\lambda^{\text{ten}}\) Grades besitzt also genau \(\lambda\) konjugierte \(p\)-adische Wurzeln, welche einen einzigen Zyklus bilden. Es ist auch klar, daß eine solche Gleichung \(\lambda^{\text{ten}}\) Grades \Go{or-eq-1047-4}{(4)} keine \(p\)-adische algebraische Zahl von niedrigerer als der \(\lambda^{\text{ten}}\) Ordnung als Wurzel haben kann. In der Tat, sei etwa
\[\eta_{1}=\zeta_{1}^{(0)}+\zeta_{1}^{(1)}\varrho_{1}+\zeta_{1}^{(2)}\varrho_{1}^{2}+\cdots\]
eine Wurzel unserer Gleichung \(f(x)=0\), wo jetzt \(\varrho_{1}\) der zu \(p\) gehörige Primfaktor ist, und sei diese Zahl nur von einer Ordnung \(\mu<\lambda\). Sind dann
\[\eta_{1},\eta_{2},\cdots\eta_{\mu}\]
die \(\mu\) zu \(\eta_{1}\) konjugierten \(p\)-adischen Zahlen, und ist
\[h(x)=(x-\eta_{1})(x-\eta_{2})\cdots(x-\eta_{\mu})\]
die Gleichung \(\mu^{\text{ten}}\) Grades mit rationalen \(p\)-adischen Koeffizienten, der \(\eta_{1}\), \(\ldots\) \(\eta_{\mu}\) genügen, so hätten \(h(x)\) und \(f(x)\) wieder den Linearfaktor \((x-\eta_{1})\) gemeinsam, also müßte die irreduktible Funktion \(f(x)\) ein Teiler von \(h(x)\) sein, was mit der oben gemachten Annahme \(\mu<\lambda\) im Widerspruche steht.

Ich benutze dieses Resultat, um die allgemeinste in der Theorie der Gleichungen sich darbietende Aufgabe zu lösen. Es sei:
\[\EqKey{or-eq-1049-5}F(x)=A_{0}x^{n}+A_{1}x^{n-1}+\cdots+A_{n}=0 \tag{5}\]
eine beliebige Gleichung \(n^{\text{ten}}\) Grades mit \Sp{gewöhnlichen ganzzahligen positiven oder negativen Zahlkoeffizienten}, und es sei \(p\) irgend eine reelle Primzahl. Wir stellen uns die Aufgabe, diese Gleichung im Bereich der \(p\)-adischen rationalen oder algebraischen Zahlen vollständig aufzulösen. Ich zerlege zu diesem Zwecke die Funktion \(F(x)\) in ihre irreduktiblen Faktoren mit rationalen \(p\)-adischen Koeffizienten. Wir wollen der Einfachheit wegen annehmen, \(F(x)\) zerfalle in drei solche Faktoren. Es sei:
\[\EqKey{or-eq-1049-6}F(x)=f\Sic{130}(x)g(x)h(x) \quad (p) \tag{6}\]
jene Zerlegung, und es mögen
\NFolio{HN08}{161}\[\lambda,\mu,\nu\]
die Grade jener drei Faktoren sein, so daß \(\lambda+\mu+\nu=n\) ist.

Dann besitzt die Gleichung:
\[f(x)=0\]
innerhalb der \(\lambda\) konjugierten geeignet gewählten Körper
\[K(\alpha_{1}),K(\alpha_{2}),\ldots K(\alpha_{\lambda})\]
die \(\lambda\) konjugierten Wurzeln \(\xi_{1}\), \(\xi_{2}\), \(\ldots\) \(\xi_{\lambda}\), und es besteht die Identität:
\[f(x)=(x-\xi_{1})(x-\xi_{2})\ldots(x-\xi_{\lambda}) \quad (p). \tag{7}\]
Es mögen in derselben Weise:
\[\eta_{1},\eta_{2}\cdots\eta_{\mu}; \quad \zeta_{1},\zeta_{2},\cdots\zeta_{\nu}\]
die Wurzeln der beiden anderen irreduktiblen Gleichungen \(g(x)=0\) und \(h(x)=0\) im Gebiete der \(p\)-adischen Zahlen sein; auch diese bilden je einen Zyklus von \(\mu\) bzw. \(\nu\) konjugierten \(p\)-adischen algebraischen Zahlen, und es ist identisch:
\[g(x)=(x-\eta_{1})(x-\eta_{2})\ldots(x-\eta_{\mu}) \quad (p) \tag{7a}\]
\[h(x)=(x-\zeta_{1})(x-\zeta_{2})\ldots(x-\zeta_{\nu}). \quad (p) \tag{7b}\]
Setzt man diese Werte von \(f(x)\), \(g(x)\) und \(h(x)\) in die Gleichung \Go{or-eq-1049-6}{(6)} ein, so ergibt sich die folgende Zerlegung von \(F(x)\) in Linearfaktoren:
\[F(x)=A_{0}(x-\xi_{1})\ldots(x-\xi_{\lambda})\cdot(x-\eta_{1})\ldots(x-\eta_{\mu})\cdot(x-\zeta_{1})\ldots(x-\zeta_{\nu}) \quad (p). \tag{8}\]
Es besteht also der Fundamentalsatz:

Jede ganzzahlige Gleichung \(F(x)=0\) besitzt für den Bereich einer beliebigen Primzahl \(p\) genau so viele Wurzeln, als ihr Grad angibt, und diese ordnen sich in genau so viele Zyklen konjugierter \(p\)-adischer algebraischer Zahlen an, als die Anzahl der für den Bereich von \(p\) irreduktiblen Faktoren von \(F(x)\) beträgt.

Die Wurzeln eines jeden Zyklus schreiten nach ganzen oder nach gebrochenen Potenzen der Primzahl \(p\) fort. Der letztere Fall kann aber nach dem a. S. 151 bewiesenen Satze nur dann eintreten, wenn die dem betreffenden irreduktiblen Faktor \(f(x)\), \(g(x)\) oder \(h(x)\) entsprechende Körperdiskriminante durch \(p\) teilbar ist. Hieraus folgt leicht, daß überhaupt nur für eine endliche Anzahl von reellen Primzahlen gewisse Wurzelzyklen nach gebrochenen Potenzen derselben fortschreiten können. Bildet man nämlich die Diskriminante \(D(F)\) der \NFolio{HN08}{162}vorgelegten Gleichung \Go{or-eq-1042-2}{(2\Sic{131})}, so ist sie eine gewöhnliche positive oder negative ganze Zahl; sie enthält also nur eine endliche Anzahl:
\[q, r, \ldots s\]
von reellen Primzahlen als Teiler. Ist nun \(p\) eine nicht in \(D(F)\) enthaltene Primzahl, so ergibt sich aus der Gleichung:
\[D(F)=D(f(x)g(x)h(x))=\pm D\Sic{132}(f)D(g)D(h)R^{2}(f,g)R^{2}(g,h)R^{2}(h,f),\]
daß keine einzige der Diskriminanten \(D(f)\), \(D(g)\) und \(D(h)\) durch \(p\) teilbar ist. Nach dem soeben erwähnten Satze folgt also, daß die Wurzeln von allen drei hier auftretenden Zyklen nach ganzen Potenzen von \(p\) fortschreiten. Ist dagegen \(D(F)\) durch \(p\) teilbar, so folgt aus der obigen Gleichung nur, daß gewisse unter den Diskriminanten
\[D(f), D(g), D(h)\]
\(p\) enthalten \Sp{können}, daß aber auch sehr wohl die Resultanten durch die links auftretende Potenz von \(p\) teilbar sein können. Aber selbst, wenn eine der drei Diskriminanten etwa \(D(f(x))\) durch \(p\) teilbar ist, brauchen deshalb die \(\lambda\) Wurzeln des zugehörigen Zyklus noch nicht nach gebrochenen Potenzen von \(p\) fortzuschreiten, denn die zu \(f(x)=0\) gehörige \Sp{Körper}diskriminante braucht ja nicht durch \(p\) teilbar zu sein, wenn die \Sp{Gleichungs}diskriminante \(p\) enthält.

Wir wollen eine Primzahl \(p\) eine \Sp{Verzweigungszahl} für die Gleichung \(F(x)=0\) nennen, wenn mindestens ein Zyklus ihrer Wurzeln nach gebrochenen Potenzen von \(p\) fortschreitet. Dann kann das soeben erlangte Resultat in dem folgenden Satze ausgesprochen werden:

Ist \(p\) eine beliebige Primzahl, so schreiten die \(n\) \(p\)-adischen Wurzeln der Gleichung \(n^{\text{ten}}\) Grades \(F(x)=0\) im allgemeinen nach ganzen Potenzen von \(p\) fort; nur für eine endliche Anzahl von Primzahlen, die sog. Verzweigungszahlen der Gleichung schreiten gewisse unter ihnen nach gebrochenen Potenzen von \(p\) fort; die Verzweigungszahlen sind gewisse unter den Diskriminantenteilern von \(F(x)\).

\Head{\SecKey{B7-s3}\HeadMark{B7-h1055}{§ 3. Die zu einer reellen Primzahl gehörigen algebraischen Primteiler}§ 3. Die zu einer reellen Primzahl gehörigen algebraischen Primteiler.}
Ich benutze jetzt die Resultate des vorigen Paragraphen, um die Zahlen eines Körpers \(K(\alpha)\) in ihrer Beziehung zu einer Primzahl \(p\) unter der allgemeineren Voraussetzung zu untersuchen, daß die Grundgleichung für \(\alpha\):
\[\EqKey{or-eq-1056-1}F(x)=x^{n}+a_{1}x^{n-1}+\cdots+a_{n}=0 \tag{1}\] \NFolio{HN08}{163}zwar für den Bereich \(K(1)\) der gewöhnlichen rationalen Zahlen irreduktibel ist, dagegen für den Bereich der \(p\)-adischen rationalen Zahlen in irreduktible Faktoren niedrigeren Grades zerfällt. Und zwar will ich wieder annehmen, daß:
\[\EqKey{or-eq-1056-2}F(x)=f(x)g(x)h(x)\quad (p) \tag{2}\]
diese Zerlegung von \(F(x)\) ist. Ich hatte dann bewiesen, daß die Gleichung \Go{or-eq-1056-1}{(1)} genau \(n\) algebraische \(p\)-adische Wurzeln:
\[\EqKey{or-eq-1056-3}\alpha_{1}, \alpha_{2}, \ldots \alpha_{\lambda};\quad \alpha_{\lambda+1}, \alpha_{\lambda+2}, \ldots \alpha_{\lambda+\mu};\quad \alpha_{\lambda+\mu+1}, \ldots \alpha_{n} \tag{3}\]
besitzt, deren Entwicklung nach ganzen oder gebrochenen Potenzen von \(p\) fortschreitet, und welche drei Zyklen konjugierter Reihen bilden, entsprechend den drei irreduktiblen Faktoren, in welche \(F(x)\) in \Go{or-eq-1056-2}{(2)} zerfällt. Es mögen jene Reihen in \Go{or-eq-1056-3}{(3)} so bezeichnet sein, daß die \(\lambda\) ersten unter ihnen die Wurzeln der Gleichung \(f(x)=0\), die \(\mu\) folgenden die Wurzeln von \(g(x)=0\) sind, so daß die \(\nu\) letzten die sämtlichen Wurzeln von \(h(x)=0\) sind. Es sei wieder \(\alpha\) irgend eine von diesen \(n\) Wurzeln.

Alle Sätze, welche über die \(n\) konjugierten Wurzeln, die eine irreduktible Gleichung ihrer Größe nach besitzt, und über die Eigenschaften aller rationalen Funktionen derselben im fünften Kapitel bewiesen wurden, gründen sich allein auf die Tatsache, daß für variable Werte von \(x\) die Identität
\[x^{n}+a_{1}x^{n-1}+\cdots+a_{n}=(x-\alpha_{1})(x-\alpha_{2})\cdots(x-\alpha_{n})\]
besteht, und auf den Fundamentalsatz, daß ein Produkt dann und nur dann seiner Größe nach Null ist, wenn einer seiner Faktoren verschwindet. Da aber, wie wir gesehen haben, sowohl die obige Gleichung als auch jener Fundamentalsatz für die \(p\)-adischen algebraischen Zahlen erfüllt ist, so bleiben auch alle a. a. O. bewiesenen Folgerungen für den Bereich von \(p\) bestehen. Ich werde sie daher im folgenden benutzen und nun zeigen, in welcher Weise sie uns einen deutlichen Einblick in die Natur der algebraischen Zahlen gewähren.

Ich betrachte die Gesamtheit:
\[\beta=\psi(\alpha) \tag{4}\]
aller rationalen Funktionen von \(\alpha\) mit \Sp{gewöhnlichen} rationalen Koeffizienten, d. h. den durch \(\alpha\) konstituierten algebraischen Zahlkörper \(K(\alpha)\). Da die rationalen Zahlkoeffizienten von \(\varphi\Sic{133}(\alpha)\) für den Bereich von \(p\) gleich \Sp{periodischen} \(p\)-adischen Zahlen sind, so ist dieser Körper \(K(\alpha)\) ein Teilbereich derjenigen \(p\)-adischen Zahlen
\[\EqKey{or-eq-1058-4a}\gamma=\varphi(\alpha), \tag{4a}\] \NFolio{HN08}{164}welche rationale Funktionen von \(\alpha\) mit beliebigen, auch nicht periodischen rationalen \(p\)-adischen Koeffizienten sind. Diese Zahlen bilden den Bereich aller zum Körper \(K(p,\alpha)\) gehörigen \Sp{\(p\)-adischen} algebraischen Zahlen und haben genau dieselben algebraischen Eigenschaften wie die Zahlen des Körpers \(K(\alpha)\); daher sollen von vornherein diese \(p\)-adischen Zahlen genauer untersucht werden.

Ersetzt man in der Gleichung \Go{or-eq-1058-4a}{(4a)} die Zahl \(\alpha\) der Reihe nach durch \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{n}\), so erhält man entsprechend die \(n\) \(p\)-adischen algebraischen Zahlen:
\[\EqKey{or-eq-1059-5}\gamma_{1}, \ldots \gamma_{\lambda};\quad \gamma_{\lambda+1}, \ldots \gamma_{\lambda+\mu};\quad \gamma_{\lambda+\mu+1}, \ldots \gamma_{n}, \tag{5}\]
wo allgemein:
\[\gamma_{k}=\varphi(\alpha_{k}) \tag{5a}\]
ist. Nach dem a. S. 103 bei Nr. 4 bewiesenen Satze genügen diese ebenfalls einer Gleichung \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-1059-5b}G(x)=x^{n}+c_{1}x^{n-1}+\cdots+c_{n}=(x-\gamma_{1})\cdots(x-\gamma_{n})=0\quad (p) \tag{5b}\]
mit rationalen \(p\)-adischen Koeffizienten, und man zeigt jetzt leicht, daß \(G(x)\) ebenso wie \(F(x)\) selbst in drei \(p\)-adische Faktoren \(\lambda^{\text{ten}}\), \(\mu^{\text{ten}}\) und \(\nu^{\text{ten}}\) Grades zerfällt, welche entweder selbst irreduktibel oder Potenzen irreduktibler Funktionen sind. Jede dieser rationalen Funktionen \(\gamma_{k}=\varphi(\alpha_{k})\) läßt sich nämlich genau wie \(\alpha_{k}\) auf eindeutig bestimmte Weise in eine Reihe entwickeln, welche nach ganzen Potenzen von \(p\) oder von dem zu \(\alpha_{k}\) gehörigen \(\pi_{k}\sim p^{\frac{1}{e_{k}}}\) fortschreitet, und deren Koeffizienten eindeutig bestimmte modulo \(\pi_{k}\) reduzierte ganze algebraische Zahlen sind. Also sind auch die \(\lambda\) ersten Wurzeln \(\gamma_{1}\), \(\ldots\) \(\gamma_{\lambda}\) ebenso wie \(\alpha_{1}\), \(\ldots\) \(\alpha_{\lambda}\) konjugierte \(p\)-adische Zahlen, und das Produkt:
\[\overline{f}(x)=(x-\gamma_{1})\cdots(x-\gamma_{\lambda})=x^{\lambda}+d_{1}x^{\lambda-1}+\cdots+d_{\lambda}\]
ist eine ganze Funktion mit rationalen \(p\)-adischen Koeffizienten, welche selbst irreduktibel oder die Potenz einer irreduktiblen Funktion ist, je nachdem alle konjugierten Zahlen \(\gamma_{1}\), \(\ldots\) \(\gamma_{\lambda}\) von einander verschieden sind oder nicht.

In derselben Weise sieht man, daß die \(\mu\) folgenden Wurzeln
\[\gamma_{\lambda+1}, \ldots \gamma_{\lambda+\mu}\]
einen zweiten Zyklus konjugierter algebraischer \(p\)-adischer Zahlen bilden, und daß das gleiche für die \(\nu\) letzten Wurzeln gilt. Hieraus ergibt sich auch für \(G(x)\) die folgende Zerlegung in drei \(p\)-adische Faktoren des \(\lambda^{\text{ten}}\), \(\mu^{\text{ten}}\) und \(\nu^{\text{ten}}\) Grades:
\[\EqKey{or-eq-1060-6}G(x)=\overline{f}(x)\cdot\overline{g}(x)\cdot\overline{h}(x)\quad (p), \tag{6}\] \NFolio{HN08}{165}wo \(\overline{g}(x)\) und \(\overline{h}(x)\) aus den zum zweiten bzw. dritten Wurzelzyklus gehörigen Linearfaktoren bestehen.

Eine jede \(p\)-adische algebraische Zahl \(\gamma\) des Körpers \(K(\alpha)\) genügt also nebst ihren \(n\) konjugierten einer Gleichung \(n^{\text{ten}}\) Grades mit rationalen \(p\)-adischen Koeffizienten, und deren linke Seite zerfällt in ebensoviele Faktoren mit rationalen Koeffizienten und vom gleichen Grade wie die entsprechende Grundgleichung. Jeder von diesen Faktoren ist entweder irreduktibel oder die Potenz einer irreduktiblen Funktion, und die \(n\) konjugierten Zahlen \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) \(\gamma_{n}\) zerfallen in genau ebensoviele Zyklen konjugierter Zahlen wie die Zahlen \(\alpha_{1}\), \(\ldots\) \(\alpha_{n}\), so daß jeder Wurzelzyklus die sämtlichen Wurzeln \(\gamma\) eines rationalen \(p\)-adischen Faktors bildet.

Ich betrachte nun die Wurzeln eines einzelnen, etwa des ersten Zyklus, d. h. die \(\lambda\) ersten Zahlen
\[\gamma_{1}, \gamma_{2}, \ldots \gamma_{\lambda} \tag{6a}\]
der Reihe \Go{or-eq-1059-5}{(5)} etwas genauer. Sie alle stellen sich in der Form dar:
\[\EqKey{or-eq-1062-6b}\gamma_{i}=\pi_{i}^{\varrho}\cdot\varepsilon_{i}=\varepsilon_{i}^{(\varrho)}\pi_{i}^{\varrho}+\varepsilon_{i}^{(\varrho+1)}\pi_{i}^{\varrho+1}+\cdots\quad (i=1,2,\cdots\lambda), \tag{6b}\]
wo \(\pi_{i}\) die zu dem Körper \(K(\alpha_{i})\) gehörige Primzahl, und \(\varepsilon_{i}\) eine Einheit dieses Körpers bezeichnet; alle \(\lambda\) konjugierten Zahlen \Go{or-eq-1062-6b}{(6b)} sind dann von derselben Ordnungszahl.

Ich ordne nun diesem ersten, den \(\lambda\) Wurzeln \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\lambda}\) des ersten Faktors in \Go{or-eq-1056-2}{(2)}:
\[f(x)=(x-\alpha_{1})\cdots(x-\alpha_{\lambda})\quad (p)\]
entsprechenden Wurzelzyklus einen ersten Primteiler \(\mathfrak{p}_{f}\) zu, und sage, die \(p\)-adische Zahl \(\gamma\) ist genau durch \(\mathfrak{p}_{f}^{\varrho}\) teilbar, wenn die Wurzeln \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) \(\gamma_{\lambda}\) genau die Ordnungszahl \(\varrho\) besitzen, also genau durch \(\pi_{i}^{\varrho}\) teilbar sind.

In derselben Weise ordne ich dem zweiten und dem dritten Wurzelzyklus:
\[\alpha_{\lambda+1}, \ldots \alpha_{\lambda+\mu}\text{ und }\alpha_{\lambda+\mu+1}, \ldots \alpha_{n}\]
oder dem zugehörigen zweiten und dritten Faktor in der Zerlegung \Go{or-eq-1056-2}{(2)}:
\[g(x)=(x-\alpha_{\lambda+1})\cdots(x-\alpha_{\lambda+\mu})\text{ und }h(x)=(x-\alpha_{\lambda+\mu+1})\cdots(x-\alpha_{n})\]
je einen Primfaktor
\[\mathfrak{p}_{g}\text{ und }\mathfrak{p}_{h}\]
zu und sage, die algebraische Zahl \(\gamma\) ist genau durch
\[\mathfrak{p}_{g}^{\sigma}\text{ bzw. }\mathfrak{p}_{h}^{\tau}\] \NFolio{HN08}{166}teilbar, wenn die \(\mu\) Wurzeln \(\gamma_{\lambda+1}\), \(\ldots\) \(\gamma_{\lambda+\mu}\) des zweiten Zyklus die gemeinsame Ordnungszahl \(\sigma\), bzw. wenn die \(\nu\) Wurzeln \(\gamma_{\lambda+\mu+1}\), \(\ldots\) \(\gamma_{n}\) des letzten Zyklus die gemeinsame Ordnungszahl \(\tau\) haben.

Dann entsprechen also der reellen Primzahl \(p\) drei voneinander verschiedene Primfaktoren \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), \(\mathfrak{p}_{h}\), die den drei irreduktiblen Faktoren \(f(x)\), \(g(x)\) und \(h(x)\) oder den drei Wurzelzyklen \Go{or-eq-1056-3}{(3)} eindeutig zugeordnet sind, in welche die \(n\) Wurzeln der Grundgleichung, oder was dasselbe ist, in welche die \(n\) Wurzeln jeder Gleichung desselben Körpers zerfallen.

Jede Zahl \(\gamma\) des Körpers \(K(\alpha)\) ist dann durch eine eindeutig bestimmte Potenz eines jeden unter diesen Primfaktoren genau teilbar, deren Exponent die Ordnungszahl der Wurzeln des diesem Divisor entsprechenden Zyklus ist.

Es sei nun \(\beta\) irgend eine andere Zahl unseres Körpers, welche genau durch \(\mathfrak{p}_{f}^{\varrho'}\) teilbar ist, so daß also für die \(\lambda\) Zahlen \(\beta_{1}\), \(\ldots\) \(\beta_{\lambda}\) und \(\gamma_{1}\), \(\ldots\) \(\gamma_{\lambda}\) des ersten zu \(\mathfrak{p}_{f}\) gehörigen Wurzelzyklus für \(\beta\) und \(\gamma\) die Darstellungen bestehen:
\[\beta_{i}=\pi_{i}^{\varrho'}\varepsilon_{i}',\quad \gamma_{i}=\pi_{i}^{\varrho}\varepsilon_{i}.\quad (i=1,2,\cdots\lambda)\]
Dann gelten für den ersten zu demselben Primteiler gehörigen Wurzelzyklus von \(\beta\gamma\) und \(\frac{\beta}{\gamma}\Sic{134}\) bzw. die Gleichungen:
\[\begin{aligned}(\beta\gamma)_{i}&=\beta_{i}\gamma_{i}=\pi_{i}^{\varrho+\varrho'}\varepsilon_{i}\varepsilon_{i}'=\pi_{i}^{\varrho+\varrho'}\overline{\varepsilon}_{i},\\ \left(\frac{\gamma}{\beta}\right)_{i}&=\frac{\gamma_{i}}{\beta_{i}}=\pi_{i}^{\varrho-\varrho'}\frac{\varepsilon_{i}}{\varepsilon_{i}'}=\pi_{i}^{\varrho-\varrho'}\overline{\overline{\varepsilon}}_{i},\end{aligned}\]
d. h. \(\beta\gamma\) und \(\frac{\gamma}{\beta}\) sind genau durch \(\mathfrak{p}_{f}^{\varrho+\varrho'}\) bzw. \(\mathfrak{p}_{f}^{\varrho-\varrho'}\) teilbar, und die entsprechenden Resultate gelten natürlich für jeden der drei zu \(p\) gehörigen Primteiler \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), \(\mathfrak{p}_{h}\).

Ist eine Zahl \(\gamma\) genau durch \(\mathfrak{p}_{f}^{\varrho}\), durch \(\mathfrak{p}_{g}^{\sigma}\) und durch \(\mathfrak{p}_{h}^{\tau}\) teilbar, so wollen wir sagen, diese Zahl sei genau durch das Produkt
\[\mathfrak{p}_{f}^{\varrho}\mathfrak{p}_{g}^{\sigma}\mathfrak{p}_{h}^{\tau}\]
teilbar. Jede Zahl unseres Körpers ist durch ein solches eindeutig bestimmtes Potenzenprodukt genau teilbar, dessen Exponenten \(\varrho\), \(\sigma\) und \(\tau\) gleich den Ordnungszahlen der den Divisoren \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), \(\mathfrak{p}_{h}\) zugehörigen Wurzelzyklen sind.

Sind die beiden Zahlen \(\gamma\) und \(\beta\) bzw. genau durch die Produkte
\[\mathfrak{p}_{f}^{\varrho}\mathfrak{p}_{g}^{\sigma}\mathfrak{p}_{h}^{\tau}\text{ und }\mathfrak{p}_{f}^{\varrho'}\mathfrak{p}_{g}^{\sigma'}\mathfrak{p}_{h}^{\tau'}\]
teilbar, so folgt aus den soeben durchgeführten Betrachtungen, daß ihr Produkt \(\gamma\beta\) und ihr Quotient \(\frac{\gamma}{\beta}\) bzw. genau durch:
\NFolio{HN08}{167}\[\mathfrak{p}_{f}^{\varrho+\varrho'}\mathfrak{p}_{g}^{\sigma+\sigma'}\mathfrak{p}_{h}^{\tau+\tau'}\text{ und }\mathfrak{p}_{f}^{\varrho-\varrho'}\mathfrak{p}_{g}^{\sigma-\sigma'}\mathfrak{p}_{h}^{\tau-\tau'}\]
oder, was dasselbe ist, durch:
\[(\mathfrak{p}_{f}^{\varrho}\mathfrak{p}_{g}^{\sigma}\mathfrak{p}_{h}^{\tau})(\mathfrak{p}_{f}^{\varrho'}\mathfrak{p}_{g}^{\sigma'}\mathfrak{p}_{h}^{\tau'})\text{ und }\frac{\mathfrak{p}_{f}^{\varrho}\mathfrak{p}_{g}^{\sigma}\mathfrak{p}_{h}^{\tau}}{\mathfrak{p}_{f}^{\varrho'}\mathfrak{p}_{g}^{\sigma'}\mathfrak{p}_{h}^{\tau'}}\]
teilbar ist.

Eine Zahl \(\gamma\) hieß algebraisch ganz für den Bereich von \(p\), wenn die Gleichung \(n^{\text{ten}}\) Grades \Go{or-eq-1059-5b}{(5b)}, welcher sie genügt, lauter modulo \(p\) ganze Koeffizienten \(c_{i}\) hat. Aus der Zerlegung \Go{or-eq-1060-6}{(6)} für \(G(x)\) folgt aber sofort, daß auch die drei Faktoren \(\overline{f}(x)\), \(\overline{g}(x)\) und \(\overline{h}(x)\) dann und nur dann sämtlich modulo \(p\) ganze Koeffizienten haben, wenn für \(G(x)\) dasselbe gilt. Zerfällt nämlich die primäre Funktion \(G(x)\) (s. S. 64 \Go{or-eq-1056-1}{(1)}), in welcher der Koeffizient von \(x^{n}\) gleich 1 ist, in das Produkt \(\overline{f}(x)\overline{g}(x)\overline{h}(x)\), so ist sie nach S. 64 \Go{or-eq-1056-2}{(2)} auch gleich dem Produkte \(\overline{\overline{f}}(x)\overline{\overline{g}}(x)\overline{\overline{h}}(x)\) von drei \Sp{primären} Faktoren, welche sich von den vorigen höchstens um Zahlenfaktoren unterscheiden könnten; da sie aber ebenso wie diese als Koeffizienten der höchsten Potenz von \(x\) die Eins haben müssen, so sind sie mit jenen identisch, unsere Behauptung ist also bewiesen. Andererseits besitzt nach S. 140 Mitte z. B. der erste Faktor:
\[\overline{f}(x)=x^{\lambda}+a_{1}x^{\lambda-1}+\cdots+a_{\lambda}\]
dann und nur dann modulo \(p\) gebrochene Koeffizienten, wenn die zu \(\overline{f}(x)\) gehörigen Wurzeln \(\gamma_{1}\), \(\ldots\) \(\gamma_{\lambda}\) von negativer Ordnung sind, wenn also \(\gamma\) den diesem Zyklus zugehörigen Primteiler \(\mathfrak{p}_{f}\) in negativer Potenz enthält und das Entsprechende gilt für die Primteiler \(\mathfrak{p}_{g}\) und \(\mathfrak{p}_{h}\). Hieraus folgt also der wichtige Satz:

Eine algebraische Zahl \(\gamma\) ist dann und nur dann modulo \(p\) algebraisch ganz, wenn alle konjugierten Zahlen \(\gamma_{1}\), \(\ldots\) \(\gamma_{n}\) für den Bereich von \(p\) von nicht negativer Ordnung sind, oder was dasselbe ist, wenn \(\gamma\) in bezug auf jeden der zu \(p\) gehörigen Primteiler eine nicht negative Ordnungszahl besitzt.

Es sei \(\gamma\) eine algebraische Zahl unseres Körpers und es seien \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) \(\gamma_{n}\) die \(n\) konjugierten \(p\)-adischen Zahlen, welchen \(\gamma\) für den Bereich von \(p\) gleich ist. Dann folgt aus \Go{or-eq-1059-5b}{(5b)}:
\[\gamma_{1}\gamma_{2}\cdots\gamma_{n}=(-1)^{n}c_{n}\quad (p). \tag{7}\]
Ich nannte diese rationale Zahl \Sp{die volle Norm der algebraischen Zahl \(\gamma\)} (vgl. S. 104 \Go{or-eq-1059-5}{(5)}) und bezeichnete sie durch
\[n(\gamma)=(-1)^{n}c_{n}. \tag{7a}\] \NFolio{HN08}{168}Für den Bereich einer jeden Primzahl \(p\) ist \(n(\gamma)\) also gleich dem Produkte aller konjugierten \(p\)-adischen Wurzeln. Zum Unterschiede wollen wir, wie a. a. O. schon erwähnt wurde, das entsprechende, aber nur über die Wurzeln des einen etwa zu \(\mathfrak{p}_{f}\) gehörigen Zyklus erstreckte Produkt
\[\gamma_{1}\gamma_{2},\Sic{135}\cdots\gamma_{\lambda}=n_{\mathfrak{p}_{f}}(\gamma) \tag{8}\]
die \Sp{in bezug auf \(\mathfrak{p}_{f}\) gebildete Norm oder Partialnorm} von \(\gamma\) nennen. Dann folgt aus der Definition der Partialnormen für \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\) und \(\mathfrak{p}_{h}\) sofort die Gleichung:
\[\EqKey{or-eq-1072-8a}n(\gamma)=n_{\mathfrak{p}_{f}}(\gamma)\cdot n_{\mathfrak{p}_{g}}(\gamma)\cdot n_{\mathfrak{p}_{h}}(\gamma)\quad (p). \tag{8a}\]
Die volle Norm einer Zahl \(\gamma\) ist für den Bereich von \(p\) gleich dem Produkte ihrer Partialnormen in bezug auf alle zu \(p\) gehörigen Primfaktoren.

Ist nun \(\gamma\) genau durch das Produkt \(\mathfrak{p}_{f}^{\varrho}\mathfrak{p}_{g}^{\sigma}\mathfrak{p}_{h}^{\tau}\) teilbar, und sind die Grade von \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\) und \(\mathfrak{p}_{h}\) bzw. gleich \(f_{0}\), \(g_{0}\) und \(h_{0}\), so ist in \Go{or-eq-1072-8a}{(8a)} das Produkt rechts genau durch
\[\EqKey{or-eq-1073-9}p^{\varrho f_{0}+\sigma g_{0}+\tau h_{0}} \tag{9}\]
teilbar. Hieraus folgt speziell, daß die Norm einer \Sp{ganzen} algebraischen Zahl \(\gamma\) dann und nur dann überhaupt durch die Primzahl \(p\) teilbar sein kann, wenn mindestens einer der drei Exponenten \(\varrho\), \(\sigma\) oder \(\tau\) positiv ist, wenn also \(\gamma\) mindestens durch einen der drei zu \(p\) gehörigen Primteiler \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), \(\mathfrak{p}_{h}\) in einer positiven Potenz teilbar ist. Ist nämlich \(\gamma\) modulo \(p\) algebraisch ganz, so kann keiner der drei Exponenten \(\varrho\), \(\sigma\) und \(\tau\) negativ sein, und sind sie alle drei Null, so ist nach \Go{or-eq-1073-9}{(9)} auch die volle Norm von \(\gamma\) genau durch \(p^{0}\) teilbar.

\Head{\SecKey{B7-s4}\HeadMark{B7-h1074}{§ 4. Der zu einer algebraischen Zahl gehörige Divisor}§ 4. Der zu einer algebraischen Zahl gehörige Divisor.}
Ist \(q\) eine beliebige reelle Primzahl, so besitzt die unseren Untersuchungen zu Grunde gelegte für den Bereich \(K(1)\) der rationalen Zahlen irreduktible Gleichung:
\[F(x)=x^{n}+a_{1}x^{n-1}+\cdots+a_{n}=0 \tag{1}\]
für den Bereich von \(q\) genau \(n\) Wurzeln, welche sämtlich algebraische \(q\)-adische Zahlen sind. Diese Wurzeln ordnen sich in soviele Zyklen konjugierter \(q\)-adischer Zahlen, als die Anzahl \(h\) der irreduktiblen Faktoren mit rationalen \(q\)-adischen Koeffizienten beträgt, in welche \(F(x)\) zerfällt.

Es sei nun:
\[F(x)=k_{1}(x)k_{2}(x)\cdots k_{h}(x)\quad (q) \tag{2}\] \NFolio{HN08}{169}jene Zerlegung, ferner:
\[k(x)=x^{r}+d_{1}x^{r-1}+\cdots+d_{r}=(x-\beta_{1})(x-\beta_{2})\cdots(x-\beta_{r})\quad (q) \tag{3}\]
einer dieser \(h\) irreduktiblen Faktoren, und
\[\EqKey{or-eq-1076-3a}\beta_{1}, \beta_{2}, \cdots \beta_{r} \tag{3a}\]
sei der zu ihm gehörige Wurzelzyklus; diese \(r\) konjugierten \(q\)-adischen Zahlen schreiten dann nach ganzen Potenzen von \(\varkappa_{1}\), \(\varkappa_{2}\), \(\ldots\) \(\varkappa_{r}\) fort, wenn allgemein \(\varkappa_{i}\) der zu \(K(\beta_{i})\) gehörige Primteiler von \(q\) ist. Jedem dieser \(h\) Faktoren \(k(x)\), oder, was dasselbe ist, jedem dieser \(h\) Zyklen \Go{or-eq-1076-3a}{(3a)} ordnen wir einen Primteiler zu. Es seien
\[\mathfrak{q}_{1}, \mathfrak{q}_{2}, \ldots \mathfrak{q}_{h} \tag{4}\]
diese \(h\) Primteiler, und mit \(\mathfrak{q}\) werde der zu \(k(x)\) bzw. zu dem Zyklus \((\beta_{1}, \ldots \beta_{r})\) gehörige Primteiler bezeichnet. Ist der zu \(K(\beta_{i})\) gehörige Primteiler \(\varkappa_{i}\sim q^{\frac{1}{e}}\), so ist \(e\), die Ordnung des Primteilers \(\mathfrak{q}\), ein Teiler von \(r\), und es werde wieder:
\[r=ef \tag{5}\]
gesetzt.

Ist
\[\gamma=\varphi(\beta) \tag{6}\]
irgend eine algebraische Zahl des Körpers \(K(\beta)\) d. h. eine rationale Funktion von \(\beta\) mit \Sp{gewöhnlichen} rationalen Koeffizienten, so entspricht diesem Primteiler \(\mathfrak{q}\) von \(q\) wieder ein Zyklus
\[\EqKey{or-eq-1077-7}\gamma_{1}, \gamma_{2}, \ldots \gamma_{r} \tag{7}\]
konjugierter \(q\)-adischer Zahlen, welche mit den Zahlen des Zyklus \Go{or-eq-1076-3a}{(3a)} durch die Gleichungen
\[\gamma_{i}=\varphi(\beta_{i})\]
zusammenhängen. Jede dieser \(r\) Zahlen \(\gamma_{i}\) ist durch dieselbe eindeutig bestimmte Potenz \(\mathfrak{q}^{\varrho}\) von \(\mathfrak{q}\) teilbar, deren Exponent die Ordnungszahl des zu \(\mathfrak{q}\) gehörigen Wurzelzyklus \Go{or-eq-1077-7}{(7)} angibt.

Man erkennt so, daß wir zu jeder reellen Primzahl \(q\) eine Anzahl \(h\) von Primteilern \(\mathfrak{q}\) zugeordnet erhalten, welche jedesmal mit der Anzahl der irreduktiblen rationalen Faktoren der Grundgleichung für den Bereich von \(q\) übereinstimmt. Bei jeder algebraischen Zahl \(\gamma\) können wir angeben, wie oft ein jeder unter diesen Primteilern in \(\gamma\) enthalten ist; dieser Exponent ist nämlich gleich der gemeinsamen Ordnungszahl aller Wurzeln des zu \(\mathfrak{q}\) gehörigen Wurzelzyklus.

\NFolio{HN08}{170}Ist \(\gamma\) speziell eine \Sp{ganze} algebraische Zahl, d. h. besitzt die Gleichung \(n^{\text{ten}}\) Grades, der sie genügt, gar keine gebrochenen Koeffizienten, so ist sie auch in bezug auf jede reelle Primzahl \(q\) algebraisch ganz, d. h. sie ist durch keinen einzigen Primteiler \(\mathfrak{q}\) in einer negativen Potenz genau teilbar. Ist dagegen \(\gamma\) nicht algebraisch ganz, so ist sie in bezug auf mindestens eine reelle Primzahl \(q\) nicht ganz, sie muß also mindestens einen der zu \(q\) gehörigen Primteiler \(\mathfrak{q}\) in einer negativen Potenz enthalten. Wir erhalten somit die folgende charakteristische Eigenschaft aller ganzen algebraischen Zahlen, welche mit der entsprechenden Eigenschaft aller ganzen rationalen Zahlen vollkommen übereinstimmt.

Eine algebraische Zahl \(\gamma\) ist dann und nur dann algebraisch ganz, wenn sie keinen einzigen Primteiler in einer negativen Potenz enthält, oder, was dasselbe ist, wenn ihre Entwicklungen für den Bereich einer jeden Primzahl \(q\) von nicht negativer Ordnung sind\Fn{Dieses Theorem ist auch das vollständige Analogon zu dem bekannten Satze der Funktionentheorie, nach dem eine rationale oder eine algebraische Funktion einer Variablen dann und nur dann ganz ist, wenn ihre Entwicklung in der Umgebung einer jeden \Sp{endlichen} Stelle von nicht negativer Ordnung ist, wenn sie also im Endlichen keine Pole besitzt.}.

\noindent Hieraus folgt leicht der Fundamentalsatz:

Eine beliebige ganze oder gebrochene algebraische Zahl \(\gamma\) ist nur durch eine endliche Anzahl von Primfaktoren in einer positiven oder negativen Potenz teilbar.

\noindent Dies folgt zunächst für \Sp{ganze} algebraische Zahlen unmittelbar aus dem am Schluß des \Go{or-B7-s3}{§ 3} bewiesenen Satze: Nach diesem enthält nämlich die ganze Zahl \(\gamma\) dann und nur dann mindestens einen der zu \(q\) gehörigen Primteiler \(\mathfrak{q}\), wenn ihre volle Norm \(n(\gamma)=(-1)^{n}c_{n}\) mindestens einmal durch \(q\) teilbar ist. Da aber \(n(\gamma)\) eine ganze rationale Zahl ist, also überhaupt nur eine endliche Anzahl reeller Primzahlen \(q\) als Teiler enthält, so ist \(\gamma\) wirklich nur durch eine endliche Anzahl von Primteilern \(\mathfrak{q}\) teilbar, und durch Bildung der sämtlichen zu \(q\) gehörigen Wurzelzyklen kann man sich stets überzeugen, welche Primfaktoren \(\mathfrak{q}\) in \(\gamma\) überhaupt auftreten und welche Potenz derselben in \(\gamma\) enthalten ist.

Es seien nun:
\[\mathfrak{p}^{h}, \mathfrak{q}^{k}, \mathfrak{r}^{l}, \ldots \mathfrak{t}^{m}\]
die sämtlichen voneinander verschiedenen Primdivisorenpotenzen, welche in einer ganzen algebraischen Zahl \(\beta\) genau enthalten sind --- mögen diese nun zu lauter verschiedenen reellen Primzahlen gehören, oder \NFolio{HN08}{171}mögen gewisse unter ihnen nur verschiedene Primfaktoren derselben reellen Primzahl \(q\) sein, --- so will ich diese Tatsache durch die Äquivalenz:
\[\EqKey{or-eq-1084-8}\beta\sim\mathfrak{p}^{h}\mathfrak{q}^{k}\mathfrak{r}^{l}\cdots\mathfrak{t}^{m} \tag{8}\]
ausdrücken; diese Äquivalenz bedeutet also, daß die zu \(\mathfrak{p}\), \(\mathfrak{q}\), \(\mathfrak{r}\), \(\ldots\) \(\mathfrak{t}\) gehörigen Wurzelzyklen von \(\beta\) bzw. die positiven Ordnungszahlen \(h\), \(k\), \(l\), \(\ldots\) \(m\) besitzen, während alle unendlich vielen übrigen Wurzelzyklen die Ordnungszahl Null haben, also Einheiten sind. Aus dieser Erklärung geht von selbst hervor, daß das auf der rechten Seite dieser Äquivalenz stehende Divisorenprodukt eindeutig bestimmt ist.

Dieselbe Darstellung im Sinne der Äquivalenz besteht natürlich auch für jede ganze \Sp{rationale} Zahl \(m\), speziell für jede Primzahl \(q\), und zwar ist:
\[q\sim\mathfrak{q}_{1}^{e_{1}}\mathfrak{q}_{2}^{e_{2}}\cdots\mathfrak{q}_{h}^{e_{h}}, \tag{8a}\]
wenn allgemein in dem zum Primdivisor \(\mathfrak{q}_{i}\) gehörigen Wurzelzyklus die zugehörige Primzahl \(\varkappa_{i}\sim q^{\frac{1}{e_{i}}}\) ist, denn in diesem Falle sind ja alle \(n\) zu \(q\) konjugierten Zahlen gleich \(q\) selbst, und es ist eben \(q=\varepsilon_{i}\varkappa_{i}^{e_{i}}\).

Zur Abkürzung will ich im folgenden das auf der rechten Seite der Äquivalenz \Go{or-eq-1084-8}{(8)} stehende Divisorenprodukt durch einen Buchstaben \(\mathfrak{d}_{\beta}\) bezeichnen und \(\mathfrak{d}_{\beta}\) \Sp{den zu \(\beta\) gehörigen Divisor} nennen, so daß also
\[\EqKey{or-eq-1086-9}\beta\sim\mathfrak{d}_{\beta}=\mathfrak{p}^{h}\mathfrak{q}^{k}\mathfrak{r}^{l}\cdots\mathfrak{t}^{m} \tag{9}\]
ist. Dann gehört also zu jeder ganzen algebraischen Zahl \(\beta\) ein eindeutig bestimmter Divisor \(\mathfrak{d}_{\beta}\). Ich nenne \(\mathfrak{d}_{\beta}\) ferner einen \Sp{ganzen} Divisor, weil er keinen einzigen der in ihm auftretenden Primteiler in einer negativen Potenz enthält.

Jede ganze algebraische Zahl \(\beta\) ist also einem eindeutig bestimmten ganzen algebraischen Divisor äquivalent.

\noindent Ein ganzer Divisor \(\mathfrak{d}_{\beta}\) bleibt im Sinne der Äquivalenz ungeändert, wenn man ihm irgend einen Primfaktor \(\mathfrak{n}\) zur nullten Potenz erhoben hinzufügt; denn die Äquivalenz:
\[\beta\sim\mathfrak{n}^{0}\mathfrak{p}^{h}\mathfrak{q}^{k}\cdots\mathfrak{t}^{m} \tag{9a}\]
besagt vollkommen dasselbe, wie die Äquivalenz \Go{or-eq-1086-9}{(9)}, nur wird in der zweiten Äquivalenz noch explizite hervorgehoben, daß der zum Primdivisor \(\mathfrak{n}\) gehörige Wurzelzyklus die Ordnungszahl Null besitzt, was aber auch aus \Go{or-eq-1086-9}{(9)} hervorgeht.

\NFolio{HN08}{172}Es seien nun:
\[\beta\sim\mathfrak{d}_{\beta}=\mathfrak{p}^{h}\mathfrak{q}^{k}\cdots\mathfrak{t}^{m},\quad \beta'\sim\mathfrak{d}_{\beta'}=\mathfrak{p}^{h'}\mathfrak{q}^{k'}\cdots\mathfrak{t}^{m'} \tag{10}\]
zwei beliebige ganze algebraische Zahlen, \(\mathfrak{d}_{\beta}\) und \(\mathfrak{d}_{\beta'}\) die zu ihnen gehörigen Divisoren, und wir nehmen diese der Einfachheit wegen als aus denselben Primteilern bestehend an, was ja auch erlaubt ist, da ja z. B. falls \(\mathfrak{p}\) in \(\mathfrak{d}_{\beta}\) nicht vorkommt, während dieser Primteiler in \(\mathfrak{d}_{\beta'}\) enthalten ist, eben \(h=0\) anzunehmen ist. Dann gehört zu dem Produkte \(\beta\beta'\) der Divisor:
\[\EqKey{or-eq-1089-10a}\mathfrak{d}_{(\beta\beta')}=\mathfrak{p}^{h+h'}\mathfrak{q}^{k+k'}\cdots\mathfrak{t}^{m+m'}, \tag{10a}\]
d. h. das Produkt der den Faktoren entsprechenden Divisoren; denn besitzen z. B. die zu \(\mathfrak{p}\) gehörigen beiden Wurzelzyklen von \(\beta\) und \(\beta'\) bzw. die Ordnungszahlen \(h\) und \(h'\), so besitzt nach dem a. S. 166 unten bewiesenen Satze der zu \(\mathfrak{p}\) gehörige Zyklus von \(\beta\beta'\) die Ordnungszahl \(h+h'\) und das Entsprechende gilt für die übrigen Primteiler \(\mathfrak{q}\), \(\ldots\) \(\mathfrak{t}\).

Da ferner unter den obigen Voraussetzungen der zu \(\mathfrak{p}\) gehörige Wurzelzyklus von \(\frac{\beta}{\beta'}\) die Ordnungszahl \(h-h'\) besitzt, usw., so entspricht dem Quotienten \(\frac{\beta}{\beta'}\) der Divisor:
\[\EqKey{or-eq-1090-10b}\mathfrak{d}_{\frac{\beta}{\beta'}}=\mathfrak{p}^{h-h'}\cdot\mathfrak{q}^{k-k'}\cdots\mathfrak{t}^{m-m'}. \tag{10b}\]

Ist keine der Ordnungszahlen \(h\), \(k\), \(\ldots\) \(m\) kleiner als die entsprechende \(h'\), \(k'\), \(\ldots\) \(m'\), so gehört also auch zu dem Quotienten \(\frac{\beta}{\beta'}\) ein ganzer Divisor; dieser Quotient ist eine ganze algebraische Zahl, d. h. \(\beta\) ist nach der a. S. 101 Mitte gegebenen Definition algebraisch durch \(\beta'\) teilbar. Ist dagegen auch nur einer der Exponenten von \(\beta\) kleiner als der entsprechende von \(\beta'\), so ist \(\frac{\beta}{\beta'}\) eine gebrochene algebraische Zahl, und zu ihr gehört ein Divisor, welcher mindestens einen Primteiler in negativer Potenz enthält. Wir wollen auch solche Divisoren in den Kreis unserer Betrachtungen ziehen und sie als \Sp{gebrochene Divisoren} bezeichnen.

Da wir jede gebrochene algebraische Zahl \(\beta\) nach dem a. S. 100 (9b) bewiesenen Satze immer als den Quotienten:
\[\beta=\frac{\gamma}{b_{0}}\]
zweier ganzen algebraischen Zahlen darstellen können, von denen der Nenner sogar, was aber hier unwesentlich ist, eine ganze \Sp{rationale} Zahl ist, so entspricht auch jeder gebrochenen algebraischen Zahl \(\beta\) \NFolio{HN08}{173}eindeutig ein, und zwar ein gebrochener Divisor \(\mathfrak{d}_{\beta}\), und wir erhalten ihn, wenn wir die zu \(\gamma\) und \(b_{0}\) zugehörigen ganzen Divisoren \(\mathfrak{d}_{\gamma}\) und \(\mathfrak{d}_{b_{0}}\) bilden und nach \Go{or-eq-1090-10b}{(10b)} ihren Quotienten:
\[\frac{\mathfrak{d}_{\gamma}}{\mathfrak{d}_{b_{0}}}=\mathfrak{d}_{\frac{\gamma}{b_{0}}}=\mathfrak{d}_{\beta}\]
aufsuchen. Da auch jetzt der zu der gebrochenen Zahl \(\beta\) gehörige Divisor die Ordnungszahlen der zu den einzelnen Primteilern gehörigen Wurzelzyklen von \(\beta\) bestimmt, so ist auch in diesem Falle der Divisor \(\mathfrak{d}_{\beta}\) eindeutig bestimmt, und wir erhalten den folgenden Fundamentalsatz:

Jede algebraische Zahl ist einem eindeutig bestimmten algebraischen Divisor äquivalent, und dieser ist ganz oder gebrochen, jenachdem die zugehörige Zahl eine ganze oder eine gebrochene algebraische Zahl ist.

\Head{\SecKey{B7-s5}\HeadMark{B7-h1094}{§ 5. Theorie der algebraischen Divisoren}§ 5. Theorie der algebraischen Divisoren.}
Im vorigen Paragraphen ist bewiesen worden, daß jede algebraische Zahl einem eindeutig bestimmten Divisor
\[\mathfrak{d}=\mathfrak{p}^{h}\mathfrak{q}^{k}\cdots\mathfrak{t}^{m}\]
zugeordnet ist. Im allgemeinen ist das Umgekehrte nicht richtig; wird der Divisor \(\mathfrak{d}\) als ein Produkt von Primteilerpotenzen beliebig gegeben, so gibt es im allgemeinen keine Zahl \(\beta\) unseres Körpers, der \(\mathfrak{d}\) äquivalent ist, für welche also die den Primteilern \(\mathfrak{p}\), \(\mathfrak{q}\), \(\ldots\) \(\mathfrak{t}\) zugeordneten Wurzelzyklen die Ordnungszahlen \(h\), \(k\), \(\ldots\) \(m\) haben, während alle übrigen Wurzeln Einheiten für die betreffenden Primteiler sind. Es wird eine Hauptaufgabe unserer späteren Untersuchungen sein, festzustellen, zu welchen Divisoren algebraische Zahlen gehören, zu welchen nicht.

Hierin liegt ein wesentlicher Unterschied zwischen den rationalen und den algebraischen Zahlen: Ist \(b\) eine beliebige rationale Zahl, so ist sie, abgesehen von einer Einheit, auf eine einzige Weise als Produkt von rationalen Primfaktoren, nämlich in der Form
\[b=ep^{h}q^{k}\cdots t^{m}\quad (e=\pm 1)\]
darstellbar; und damit ist ausgedrückt, daß die der Zahl \(b\) gleiche rationale \(p\)-adische Zahl die Ordnungszahl \(h\), die entsprechende \(q\)-adische Zahl die Ordnungszahl \(k\) hat usw., während \(b\) für den Bereich aller Primzahlen außer \(p\), \(q\), \(\ldots\) \(t\) eine Einheit ist.

Umgekehrt gehört aber auch zu jedem beliebig gebildeten Divisorenprodukte
\[\mathfrak{d}=p^{h}q^{k}\cdots t^{m},\] \NFolio{HN08}{174}abgesehen vom Vorzeichen stets eine rationale Zahl \(b\), welche gerade diesen Divisor besitzt.

Ebenso nun, wie es in der Arithmetik der rationalen Zahlen vorteilhaft ist, jede Zahl als Produkt ihrer Primteiler darzustellen, also statt der Zahl \(b\) ihren Divisor \(p^{h}q^{k}\cdots t^{m}\) zu betrachten, wollen wir hier auch bei allen Fragen der Teilbarkeit durch eine algebraische Zahl \(\beta\) lieber von dem dieser Zahl zugeordneten Divisor \(\mathfrak{d}_{\beta}\) als von \(\beta\) selbst ausgehen. Dabei ist es nun in den meisten Fällen ganz gleichgültig, ob es eine Zahl \(\beta\) gibt, welcher der Divisor \(\mathfrak{d}_{\beta}\) äquivalent ist, oder nicht. Wir wollen daher, um die Untersuchung der Teilbarkeit der algebraischen Zahlen durch gegebene Divisoren zu erleichtern, von vornherein diese Divisoren als selbständige Größen in unsere Betrachtungen aufnehmen, wie dies in der Arithmetik der rationalen Zahlen von selbst geschieht, weil hier alle jene rationalen Divisoren dem Körper der rationalen Zahlen angehören.

Die Elemente unserer Divisoren sind nach wie vor die sämtlichen zu den reellen Primzahlen gehörigen algebraischen Primteiler unseres Körpers \(K(\alpha)\) und ihre positiven oder negativen Potenzen. Auch die nullten Potenzen \(\mathfrak{p}^{0}\) eines beliebigen Divisors will ich mit hinzunehmen und hierunter, wie in der gewöhnlichen Arithmetik, die Zahl Eins verstehen.

Ich nenne dann jedes Produkt:
\[\mathfrak{d}=\mathfrak{p}^{h}\mathfrak{q}^{k}\cdots\mathfrak{t}^{m}\]
von beliebigen positiven oder negativen Potenzen beliebiger Primteiler einen \Sp{algebraischen Divisor des Körpers \(K(\alpha)\)}, indem ich jetzt ganz davon absehe, ob er einer Zahl dieses Körpers äquivalent ist, oder nicht. Ich werde zuerst die Grundregeln über das Rechnen mit diesen Divisoren angeben, und bemerke dabei gleich, daß sie wörtlich mit den Vorschriften der elementaren Arithmetik über das Rechnen mit den in ihre Primfaktoren zerlegten ganzen und gebrochenen Zahlen übereinstimmen. Wir werden dann sehen, wie sehr sich die Resultate und Methoden der ganzen Theorie durch die Einführung der algebraischen Divisoren vereinfachen.

Es seien:
\[\mathfrak{d}=\mathfrak{p}^{h}\mathfrak{q}^{k}\cdots\mathfrak{r}^{m},\quad \mathfrak{d}'=\mathfrak{p}^{h'}\mathfrak{q}^{k'}\cdots\mathfrak{r}^{m'} \tag{1}\]
zwei beliebige aus denselben Primfaktoren \(\mathfrak{p}\), \(\mathfrak{q}\), \(\ldots\) \(\mathfrak{r}\) bestehende Divisoren; dann definiere ich genau wie in der elementaren Arithmetik, ihr Produkt und ihren Quotienten durch die Gleichungen:
\[\begin{aligned}\mathfrak{d}\mathfrak{d}'&=\mathfrak{p}^{h+h'}\mathfrak{q}^{k+k'}\cdots\mathfrak{r}^{m+m'},\\ \frac{\mathfrak{d}}{\mathfrak{d}'}&=\mathfrak{p}^{h-h'}\mathfrak{q}^{k-k'}\cdots\mathfrak{r}^{m-m'}.\end{aligned} \tag{1a}\] \NFolio{HN08}{175}Ist einer der beiden Divisoren etwa \(\mathfrak{d}'=\mathfrak{p}^{0}\mathfrak{q}^{0}\cdots\mathfrak{r}^{0}=1\), so will ich, wie in der elementaren Arithmetik, festsetzen, daß \(\mathfrak{d}\cdot 1=\mathfrak{d}\) ist, d. h. daß ein Divisor ungeändert bleibt, wenn man ihn mit der nullten Potenz einer oder mehrerer Primteiler multipliziert. Somit gilt unsere Definition des Produktes und des Quotienten zweier Divisoren auch dann, wenn sie nicht aus denselben Primteilern bestehen, da man ja wie vorher (a. S. 172 oben) z. B. zu \(\mathfrak{d}\) die Potenz \(\mathfrak{p}^{0}\) hinzufügen kann, falls der Primteiler \(\mathfrak{p}\) nicht in \(\mathfrak{d}\) vorkommen sollte.

Ein Divisor:
\[\mathfrak{g}=\mathfrak{p}^{g}\mathfrak{q}^{g'}\cdots\mathfrak{t}^{g^{(\mu)}}\]
heißt \Sp{ganz}, wenn kein einziger seiner Exponenten \(g\), \(g'\), \(\ldots\) \(g^{(\mu)}\) negativ ist; ist dagegen auch nur einer dieser Exponenten negativ, so heißt er \Sp{ein gebrochener Divisor}.

\noindent Jeder gebrochene Divisor \(\mathfrak{d}\) kann als der Quotient zweier ganzen Divisoren, nämlich in der Form:
\[\mathfrak{d}=\frac{\mathfrak{p}^{g}\mathfrak{q}^{g'}\ldots\mathfrak{t}^{g^{(\mu)}}}{\overline{\mathfrak{p}}^{h}\overline{\mathfrak{q}}^{h'}\ldots\overline{\mathfrak{r}}^{h^{(\nu)}}}=\frac{\mathfrak{z}}{\mathfrak{n}} \tag{2}\]
geschrieben werden, wo der Zähler \(\mathfrak{z}\) alle Primfaktoren mit positiven, der Nenner \(\mathfrak{n}\) alle Primfaktoren mit negativen Exponenten enthält.

Einen solchen Bruch \(\mathfrak{d}=\frac{\mathfrak{z}}{\mathfrak{n}}\) können wir uns in seiner \Sp{reduzierten Form} geschrieben denken, in welcher Zähler und Nenner keinen gemeinsamen Teiler, d. h. keinen gemeinsamen Primfaktor \(\mathfrak{p}\) zugleich enthalten; aber \(\mathfrak{d}\) bleibt auch ungeändert, wenn man den Bruch \(\frac{\mathfrak{z}}{\mathfrak{n}}\) mit einem beliebigen ganzen Divisor \(\mathfrak{g}\) „erweitert“; es ist nämlich identisch:
\[\mathfrak{d}=\frac{\mathfrak{z}}{\mathfrak{n}}=\frac{\mathfrak{z}\mathfrak{g}}{\mathfrak{n}\mathfrak{g}}, \tag{2a}\]
weil die Multiplikation mit dem Quotienten \(\frac{\mathfrak{g}}{\mathfrak{g}}=1\) den Divisor \(\mathfrak{d}\) ungeändert läßt.

Ein Divisor \(\mathfrak{d}\) heißt durch einen anderen \(\mathfrak{d}'\) \Sp{teilbar}, wenn der Quotient:
\[\frac{\mathfrak{d}}{\mathfrak{d}'}=\mathfrak{g} \tag{3}\]
ein ganzer Divisor ist, wenn also \(\mathfrak{d}\) jeden Primfaktor \(\mathfrak{p}\) ebenso oft oder öfter enthält als \(\mathfrak{d}'\).

Sind \(\mathfrak{d}\) und \(\mathfrak{d}'\) zwei beliebige ganze oder auch gebrochene Divisoren, so nennen wir den Divisor:
\[\mathfrak{D}=(\mathfrak{d},\mathfrak{d}')\] \NFolio{HN08}{176}ihren \Sp{größten gemeinsamen Teiler}, welcher jeden einzelnen Primteiler \(\mathfrak{p}\) so oft enthält, als er \Sp{mindestens} in \(\mathfrak{d}\) und \(\mathfrak{d}'\) auftritt. Ist \(\mathfrak{D}\) so bestimmt, so sind \(\mathfrak{d}\) und \(\mathfrak{d}'\) offenbar beide durch \(\mathfrak{D}\) teilbar, d. h. es ist:
\[\mathfrak{d}=\mathfrak{D}\mathfrak{g},\quad \mathfrak{d}'=\mathfrak{D}\mathfrak{g}', \tag{3a}\]
wo \(\mathfrak{g}\) und \(\mathfrak{g}'\) \Sp{ganze} Divisoren sind, welche keinen einzigen Primteiler \(\mathfrak{p}\) gemeinsam haben, und die daher \Sp{teilerfremde oder relativ prime} ganze Divisoren genannt werden können. Ist z. B.:
\[\mathfrak{d}=\frac{\mathfrak{p}^{7}\mathfrak{r}^{13}\mathfrak{t}^{2}}{\mathfrak{q}^{3}\mathfrak{s}^{9}},\quad \mathfrak{d}'=\frac{\mathfrak{p}^{3}\mathfrak{q}^{4}}{\mathfrak{r}^{9}\mathfrak{v}^{5}},\]
so findet man \(\mathfrak{D}\), indem man jeden der sechs in \(\mathfrak{d}\) und \(\mathfrak{d}'\) auftretenden Primteiler, mit dem kleineren von den beiden zugehörigen Exponenten versehen, zu einem Produkt vereinigt. So erhält man:
\[\mathfrak{D}=\frac{\mathfrak{p}^{3}}{\mathfrak{q}^{3}\mathfrak{r}^{9}\mathfrak{s}^{9}\mathfrak{v}^{5}},\]
ferner ist:
\[\mathfrak{d}=\mathfrak{D}(\mathfrak{p}^{4}\mathfrak{r}^{22}\mathfrak{v}^{5}\mathfrak{t}^{2}),\quad \mathfrak{d}'=\mathfrak{D}(\mathfrak{q}^{7}\mathfrak{s}^{9}),\]
und man erkennt, daß die beiden ganzen Divisoren
\[\mathfrak{g}=\mathfrak{p}^{4}\mathfrak{r}^{22}\mathfrak{v}^{5}\mathfrak{t}^{2},\quad \mathfrak{g}'=\mathfrak{q}^{7}\mathfrak{s}^{9}\]
in der Tat teilerfremd sind.

In gleicher Weise kann man auch den größten gemeinsamen Teiler:
\[\mathfrak{D}=(\mathfrak{d}_{1}, \mathfrak{d}_{2}, \cdots \mathfrak{d}_{\nu}) \tag{4}\]
mehrerer Divisoren definieren und in jedem einzelnen Falle direkt hinschreiben. Sind die \(\nu\) Divisoren \(\mathfrak{d}_{i}\) sämtlich ganz, also alle Exponenten ihrer Primteiler \(\mathfrak{p}\), \(\mathfrak{q}\), \(\ldots\) positiv oder Null, so ist auch \(\mathfrak{D}\) ein ganzer Divisor, da er jeden einzelnen Primteiler so oft enthält, als er \Sp{mindestens} in allen Divisoren \(\mathfrak{d}_{i}\) auftritt; sind dagegen nicht alle Divisoren \(\mathfrak{d}_{i}\) ganz, enthält also auch nur einer einen Primteiler etwa \(\mathfrak{p}\) in der negativen Potenz \(\mathfrak{p}^{-h}\), so besitzt \(\mathfrak{D}\) ebenfalls einen Faktor \(\mathfrak{p}^{-\overline{h}}\), dessen Exponent \(\overline{h}\geqq h\) ist, d. h. auch \(\mathfrak{D}\) ist ein gebrochener Divisor. Also gilt der Satz:

Der größte gemeinsame Teiler beliebig vieler Divisoren ist dann und nur dann ganz, wenn das Gleiche für alle jene Divisoren gilt.

Jedem Primteiler \(\mathfrak{p}\) entspricht eindeutig eine reelle Primzahl \(p\), nämlich diejenige, welche durch \(\mathfrak{p}\) teilbar ist. Ist \(f\) der Grad von \(\mathfrak{p}\), so setzen wir:
\[\EqKey{or-eq-1109-5}n(\mathfrak{p})=p^{f}. \tag{5}\] \NFolio{HN08}{177}Sind \(\pi_{1}\), \(\pi_{2}\), \(\ldots\) \(\pi_{\lambda}\) konjugierte Primzahlen der \(\lambda\) zu \(\mathfrak{p}\) gehörigen Körper, so ist \(p^{f}\) gleich der in dem Produkte \(\pi_{1}\pi_{2}\ldots\pi_{\lambda}\) enthaltenen Potenz von \(p\). Ich will \(p^{f}\) \Sp{die zu dem Primteiler \(\mathfrak{p}\) gehörige Primzahlpotenz} nennen.

Ich erweitere nun den Begriff der Norm auf zusammengesetzte Divisoren, und zwar durch die Festsetzung, daß für zwei beliebige Divisoren \(\mathfrak{d}\) und \(\mathfrak{d}'\), mögen dieselben ganz oder gebrochen sein, stets:
\[n(\mathfrak{d}\cdot\mathfrak{d}')=n(\mathfrak{d})n(\mathfrak{d}') \tag{5a}\]
sein soll. Hierdurch in Verbindung mit der Definitionsgleichung \Go{or-eq-1109-5}{(5)} für die Norm eines Primteilers ist die Norm eines beliebigen Divisors vollständig erklärt, denn zunächst ist für eine Primteilerpotenz:
\[n(\mathfrak{p}^{h})=(n(\mathfrak{p}))^{h}=p^{fh}, \tag{5b}\]
und für einen beliebig zusammengesetzten Divisor:
\[\EqKey{or-eq-1110-5c}n(\mathfrak{p}^{h}\mathfrak{q}^{k}\cdots\mathfrak{r}^{t})=p^{fh}q^{gk}\cdots r^{lt}, \tag{5c}\]
wenn \(p^{f}\), \(q^{g}\), \(\cdots\) \(r^{l}\) die zu den Primteilern \(\mathfrak{p}\), \(\mathfrak{q}\), \(\cdots\) \(\mathfrak{r}\) gehörigen Primzahlpotenzen bedeuten. So ergibt sich also die folgende allgemeine Definition:

Zu jedem algebraischen Divisor \(\mathfrak{d}\) gehört eine eindeutig bestimmte rationale Zahl \(n(\mathfrak{d})\), welche dadurch aus \(\mathfrak{d}\) hervorgeht, daß man jeden in \(\mathfrak{d}\) auftretenden Primteiler \(\mathfrak{p}\), \(\mathfrak{q}\), \(\ldots\) durch die zugehörige Primzahlpotenz \(p^{f}\), \(q^{g}\), \(\ldots\) ersetzt.

\noindent Hieraus folgt, daß die Norm eines ganzen Divisors eine ganze rationale Zahl sein muß; dagegen kann auch die Norm eines gebrochenen Divisors \(\mathfrak{d}=\frac{\mathfrak{z}}{\mathfrak{n}}\) ganz sein, denn im Zähler und im Nenner von \(\mathfrak{d}\) können ja Primteiler \(\mathfrak{p}_{1}\) und \(\mathfrak{p}_{2}\) auftreten, welche zu derselben reellen Primzahl \(p\) gehören, und die zugehörigen Normen \(p^{f_{1}}\) und \(p^{f_{2}}\) können sich ganz oder zum Teile fortheben.

Ich wende diese Resultate jetzt auf die Zahlen \(\beta\) des Körpers \(K(\alpha)\) und die speziellen ihnen zugehörigen Divisoren \(\mathfrak{d}_{\beta}\) an. Aus dem a. S. 171 flgde. gefundenen Resultate ergibt sich sofort der wichtige Satz:

Jeder Zahl \(\beta\) entspricht eindeutig ein ihr äquivalenter algebraischer Divisor. Sind
\[\beta\sim\mathfrak{d}_{\beta},\quad \beta'\sim\mathfrak{d}_{\beta'}\]
zwei beliebige Zahlen, so ist
\[\beta\beta'\sim\mathfrak{d}_{\beta}\mathfrak{d}_{\beta'},\quad \frac{\beta}{\beta'}\sim\frac{\mathfrak{d}_{\beta}}{\mathfrak{d}_{\beta}}\Sic{136}.\] \NFolio{HN08}{178}In der Tat sind ja die a. S. 172 \Go{or-eq-1089-10a}{(10a)} und \Go{or-eq-1090-10b}{(10b)} gefundenen zu \(\beta\beta'\) und \(\frac{\beta}{\beta'}\) äquivalenten Divisoren bzw. gleich \(\mathfrak{d}_{\beta}\mathfrak{d}_{\beta'}\) und \(\frac{\mathfrak{d}_{\beta}}{\mathfrak{d}_{\beta'}}\).

Eine Zahl ist dann und nur dann algebraisch ganz, wenn der ihr äquivalente Divisor ebenfalls ganz ist. Jede gebrochene Zahl \(\beta\) ist äquivalent einem gebrochenen Divisor:
\[\beta\sim\frac{\mathfrak{z}_{\beta}}{\mathfrak{n}_{\beta}},\]
dessen Zähler und Nenner ganze teilerfremde Divisoren sind.

Zwei beliebige ganze oder gebrochene algebraische Zahlen \(\beta\) und \(\beta'\) haben stets einen größten gemeinsamen Teiler
\[\delta_{(\beta,\beta')}=(\beta,\beta')=(\mathfrak{d}_{\beta},\mathfrak{d}_{\beta'});\]
derselbe ist gleich dem größten gemeinsamen Teiler der beiden zugehörigen Divisoren. Dieser größte gemeinsame Teiler ist dann und nur dann ein ganzer Divisor, wenn \(\beta\) und \(\beta'\) beide algebraisch ganz sind.

\noindent Ist nämlich auch nur eine dieser Zahlen gebrochen, so enthält ihr Divisor ja mindestens einen Primteiler in negativer Potenz, und dasselbe gilt dann, wie a. S. 176 unten gezeigt wurde, auch für den größten gemeinsamen Teiler.

Im allgemeinen werden wir uns nur mit dem größten gemeinsamen Teiler von zwei oder mehreren \Sp{ganzen} algebraischen Zahlen beschäftigen. Zwei \Sp{ganze} Zahlen heißen \Sp{relativ prim} oder \Sp{teilerfremd}, wenn die zugehörigen Divisoren teilerfremd sind, oder, was dasselbe ist, wenn sie keinen einzigen Primteiler gemeinsam haben.

Von zwei Zahlen \(\beta\) und \(\gamma\) heißt die erste durch die zweite teilbar, wenn der Quotient \(\frac{\beta}{\gamma}\) algebraisch ganz ist, wenn also \(\mathfrak{d}_{\beta}\) durch \(\mathfrak{d}_{\gamma}\) teilbar ist. Ist auch umgekehrt \(\gamma\) durch \(\beta\) teilbar, so heißen sie äquivalent; dies ist dann und nur dann der Fall, wenn ihre Divisoren \(\mathfrak{d}_{\beta}\) und \(\mathfrak{d}_{\gamma}\) gleich sind. Sind \(\beta\) und \(\gamma\) äquivalent, so ist \(\beta=\gamma\varepsilon\), und \(\varepsilon\) ist eine algebraische Einheit. Wir nannten eine algebraische Zahl \(\varepsilon\) eine Einheit, wenn sowohl sie selbst als ihr reziproker Wert \(\frac{1}{\varepsilon}\) algebraisch ganz ist. Dies ist dann und nur dann der Fall, wenn der ihr zugehörige Divisor \(\mathfrak{d}_{\varepsilon}\) und der zu \(\frac{1}{\varepsilon}\) gehörige \(\frac{1}{\mathfrak{d}_{\varepsilon}}\) ganz, wenn also \(\mathfrak{d}_{\varepsilon}\sim 1\) ist.

Eine Zahl \(\varepsilon\) ist also stets und nur dann eine Einheit, wenn der zugehörige Divisor \(\mathfrak{d}_{\varepsilon}\sim 1\) ist.

\NFolio{HN08}{179}Es sei nun \(\beta\) eine beliebige algebraische Zahl, und
\[n(\beta)=(-1)^{n}b_{n}\]
ihre Norm, also \(b_{n}\) das konstante Glied der zu \(\beta\) gehörigen Gleichung \(G(y)=0\). Ist dann \(\mathfrak{d}_{\beta}\) der \(\beta\) äquivalente Divisor, und \(n(\mathfrak{d}_{\beta})\) die nach der soeben gegebenen Regel gebildete Norm desselben, so folgt aus dem a. S. 168 geführten Beweise sofort, daß
\[n(\beta)=\pm n(\mathfrak{d}_{\beta})\]
ist, daß also jene beiden Normen abgesehen vom Vorzeichen gleich sind. In der Tat, gehören zu irgend einer reellen Primzahl \(p\) etwa drei Primteiler \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), \(\mathfrak{p}_{h}\), und ist \(\beta\) genau durch das Produkt
\[\mathfrak{p}_{f}^{\varrho}\mathfrak{p}_{g}^{\sigma}\mathfrak{p}_{h}^{\tau}\]
teilbar, so ist nach dem a. a. O. gegebenen Beweise \(n(\beta)=\beta_{1}\beta_{2}\cdots\beta_{n}\) genau durch:
\[p^{f_{0}\varrho+g_{0}\sigma+h_{0}\tau}\]
teilbar, wenn \(p^{f_{0}}\), \(p^{g_{0}}\), \(p^{h_{0}}\) die zu den Divisoren \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), \(\mathfrak{p}_{h}\) gehörigen Primzahlpotenzen sind. Genau dieselbe Potenz von \(p\) enthält aber nach dem a. S. 177 Mitte gegebenen Bildungsgesetze \Go{or-eq-1110-5c}{(5c)} auch \(n(\mathfrak{d}_{\beta})\), und da dasselbe für jede einzelne reelle Primzahl gilt, so ist unsere Behauptung vollständig bewiesen. Hieraus folgt noch speziell der a. S. 102 bereits anderweitig bewiesene Satz, daß die Norm einer algebraischen Einheit stets gleich \(\pm 1\) ist, weil ja der zu einer Einheit gehörige Divisor gleich Eins ist.

\selectlanguage{german}\frenchspacing
\UnitStart{B8}{CHAPTER 8}{Der Bereich eines Primdivisors}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~180--213}
\PaperTitle{\NFolio{HN08}{180}Achtes Kapitel.\NL Untersuchung der algebraischen Zahlen eines Körpers für den Bereich eines Primdivisors.}
\Head{\SecKey{B8-s1}\HeadMark{B8-h1122}{§ 1. Die äquivalenten Fundamentalsysteme und die äquivalenten Primzahlen für den Bereich von p}§ 1. Die äquivalenten Fundamentalsysteme und die äquivalenten Primzahlen für den Bereich von \(\mathfrak{p}\).}
Die allgemeinste Aufgabe, auf die sich alle Teilbarkeitsfragen zurückführen lassen, kann folgendermaßen gefaßt werden:

Es soll ein vollständiges System aller algebraischen Zahlen eines Körpers \(K(\alpha)\) gefunden werden, welche durch einen gegebenen Divisor \(\mathfrak{d}\) teilbar sind.

\noindent Wir werden leicht zeigen, daß diese allgemeine Aufgabe auf den einfachen Fall zurückgeführt werden kann, daß \(\mathfrak{d}=\mathfrak{p}^{\alpha}\) die Potenz eines Primteilers ist. Diese spezielle Frage läßt sich nun höchst einfach lösen, wenn wir das Verhalten der Zahlen des Körpers für den Bereich dieses Primteilers überhaupt genauer kennen gelernt haben.

Ich gehe daher zunächst zu dieser Untersuchung über, und werde jetzt zeigen, daß die algebraischen \(p\)-adischen Zahlen für den Bereich eines Primteilers \(\mathfrak{p}\) genau dieselben einfachen Eigenschaften haben, wie sie den rationalen \(p\)-adischen Zahlen in bezug auf die reelle Primzahl \(p\) zukommen.

Es sei also \(\mathfrak{p}\) ein beliebiger Primteiler des Körpers \(K(\alpha)\), welcher zu der reellen Primzahl \(p\) gehört, \(e\) sei die Ordnung, \(f\) der Grad dieses Divisors, so daß also
\[n(\mathfrak{p})=p^{f} \tag{1}\]
ist; endlich werde wieder
\[ef=\lambda \tag{2}\]
gesetzt. Ich untersuche nun alle rationalen Funktionen:
\[\beta=\varphi(\alpha) \tag{3}\] \NFolio{HN08}{181}der algebraischen Zahl \(n^{\text{ter}}\) Ordnung \(\alpha\) mit beliebigen rationalen \(p\)-adischen Koeffizienten. In diesem größeren Bereiche bilden die Zahlen des Körpers \(K(\alpha)\), d. h. die Funktionen von \(\alpha\) mit gewöhnlichen ganzzahligen oder rational gebrochenen Koeffizienten einen Teilbereich; denn diese sind ja für den Bereich von \(p\) allen und nur den Funktionen \(\beta=\varphi(\alpha)\) gleich, deren Koeffizienten lauter \Sp{periodische} \(p\)-adische Zahlen sind. Alle hier abzuleitenden Resultate gelten somit auch für die Zahlen von \(K(\alpha)\) und auf sie werden sie dann angewendet werden.

Zu dem Divisor \(\mathfrak{p}\) gehören nun \(ef=\lambda\) konjugierte \(p\)-adische algebraische Zahlen
\[\EqKey{or-eq-1128-4}\beta_{1}, \beta_{2}, \ldots \beta_{\lambda}, \tag{4}\]
die einen Zyklus konjugierter Wurzeln derjenigen Gleichung \(n^{\text{ten}}\) Grades
\[G(y)=0\quad (\mathfrak{p})\]
bilden, welcher die Zahl \(\beta\) für den Bereich von \(\mathfrak{p}\) genügt. Es sei \(\beta\) eine von diesen \(\lambda\) algebraischen Zahlen \Go{or-eq-1128-4}{(4)}, dann läßt sie sich folgendermaßen darstellen:
\[\beta=\varepsilon^{(0)}+\varepsilon^{(1)}\pi+\varepsilon^{(2)}\pi^{2}+\cdots\quad (\mathfrak{p}), \tag{5}\]
wo die Koeffizienten eindeutig bestimmte Zahlen eines vollständigen Restsystems
\[\EqKey{or-eq-1128-6}\overset{(0)}{\varepsilon}, \overset{(1)}{\varepsilon}, \overset{(2)}{\varepsilon}, \ldots \overset{(\sigma-1)}{\varepsilon}\quad (\sigma=p^{f}) \tag{6}\]
für den Primdivisor \(\mathfrak{p}\) sind, und wo
\[\EqKey{or-eq-1128-6a}\pi\sim p^{\frac{1}{e}} \tag{6a}\]
irgend eine Primzahl für den Bereich von \(\mathfrak{p}\), d. h. eine Zahl ist, welche einmal und nur einmal durch den Primteiler \(\mathfrak{p}\) teilbar ist.

Bei der Auswahl der \(\sigma\) Zahlen des vollständigen Restsystems \Go{or-eq-1128-6}{(6)} hat man nun eine sehr große Freiheit: Ist nämlich
\[\EqKey{or-eq-1129-6b}\overset{(0)}{\eta}, \overset{(1)}{\eta}, \overset{(2)}{\eta}, \ldots \overset{(\sigma-1)}{\eta} \tag{6b}\]
irgend ein anderes vollständiges Restsystem für den Körper \(K(\alpha)\) in bezug auf den Primdivisor \(\mathfrak{p}\), dessen Elemente der Einfachheit wegen gleich so geordnet sein mögen, daß allgemein:
\[\overset{(i)}{\eta}\equiv\overset{(i)}{\varepsilon} \Mod{\mathfrak{p}}\quad (i=0,1,\cdots\sigma-1) \tag{7}\]
ist, so kann man jede Zahl \(\beta\) auch nach Potenzen von \(\pi\), aber so entwickeln, daß bei der Darstellung:
\[\EqKey{or-eq-1129-8}\beta=\eta^{(0)}+\eta^{(1)}\pi+\eta^{(2)}\pi^{2}+\cdots\quad (\mathfrak{p}) \tag{8}\] \NFolio{HN08}{182}von \(\beta\) die Koeffizienten \(\eta^{(i)}\) nun eindeutig bestimmte Zahlen des Systems \Go{or-eq-1129-6b}{(6b)} sind. Da nämlich jede ganze Zahl unseres Bereiches modulo \(\mathfrak{p}\) betrachtet einer und nur einer Zahl der Reihe \Go{or-eq-1129-6b}{(6b)} kongruent ist, so kann man ja, falls \(\beta\) algebraisch ganz ist, auch jetzt, wie a. S. 145 (3b), ein System von Gleichungen aufstellen:
\[\begin{aligned}\beta&=\eta^{(0)}+\pi\beta^{(1)},\\ \beta^{(1)}&=\eta^{(1)}+\pi\beta^{(2)},\\ \vdots\end{aligned}\]
aus dem sich genau ebenso wie a. a. O. die Entwicklung \Go{or-eq-1129-8}{(8)} von \(\beta\) ergibt; und das Entsprechende gilt, wenn \(\beta\) in bezug auf \(\mathfrak{p}\) von negativer Ordnung sein sollte.

Von dieser Freiheit in der Wahl der Restsysteme werde ich nun Gebrauch machen, um die Entwicklungen der algebraischen Zahlen für den Bereich von \(p\) möglichst einfach zu gestalten. Auch schon bei den rationalen \(p\)-adischen Zahlen
\[A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots=a_{0},a_{1}a_{2}\cdots\quad (p),\]
wo die Ziffern \(a_{i}\) Zahlen des vollständigen Restsystems
\[\EqKey{or-eq-1130-9}0, 1, 2, \cdots p-1 \tag{9}\]
für den Modul \(p\) sind, braucht dieses keineswegs immer das passendste System zu sein. Für viele Untersuchungen, speziell für diejenigen, welche sich auf die Theorie der quadratischen Reste und auf das Reziprozitätsgesetz beziehen, ist es z. B. einfacher, statt des obigen Systems das folgende:
\[-\frac{p-1}{2}, \cdots -1, 0, +1, \cdots +\frac{p-1}{2} \tag{9a}\]
zu wählen. In vielen Fällen erweist sich das System
\[\EqKey{or-eq-1130-9b}0, 1, \omega, \omega^{2}, \ldots \omega^{p-2} \tag{9b}\]
als noch viel geeigneter, wo \(\omega\) eine primitive \((p-1)^{\text{te}}\) Einheitswurzel, d. h. eine primitive Wurzel der Gleichung
\[x^{p-1}-1=0\quad (p)\]
ist, welche ja eine bestimmte rationale \(p\)-adische Zahl ist; denn wir hatten im \Go{or-B8-s6}{§ 6} des vierten Kapitels bewiesen, daß auch diese Zahlen, modulo \(p\) betrachtet, den Zahlen \Go{or-eq-1130-9}{(9)}, abgesehen von ihrer Reihenfolge, kongruent sind, also ebenfalls ein vollständiges Restsystem modulo \(p\) bilden. So ergibt sich also der Satz:

Jede rationale \(p\)-adische Zahl läßt sich auf eine einzige Weise in der Form
\NFolio{HN08}{183}\[A=\omega^{(r)}p^{r}+\omega^{(r+1)}p^{r+1}+\cdots\]
darstellen, in welcher die Koeffizienten \(\omega^{(k)}\) entweder \((p-1)^{\text{te}}\) Einheitswurzeln oder Null sind, also eindeutig bestimmte Zahlen aus der Reihe \Go{or-eq-1130-9b}{(9b)} der sämtlichen Wurzeln der Gleichung:
\[x^{p}-x=0\quad (p). \tag{10}\]
Alle Sätze der elementaren Zahlentheorie sind einfache Folgerungen gerade aus dieser Darstellung der Zahlen für den Bereich von \(p\). Ich werde zeigen, daß eine unmittelbare Verallgemeinerung dieser Entwicklung für die Darstellung der algebraischen Zahlen für den Bereich eines beliebigen Primteilers \(\mathfrak{p}\) besteht und zu einer wunderbar einfachen Herleitung der arithmetischen Eigenschaften aller algebraischen Zahlen führt.

Neben der zweckmäßigen Wahl des Restsystemes \Go{or-eq-1128-6}{(6)} für den Modul \(\mathfrak{p}\) kann man die Darstellung der Zahlen \(\beta\) auch durch die Auswahl der Entwicklungszahl \(\pi\) in \Go{or-eq-1128-6a}{(6a)} ganz wesentlich vereinfachen. In der Tat ist jene Zahl \(\pi\) nur durch die Forderung beschränkt, daß sie für den Bereich von \(\mathfrak{p}\) eine Primzahl sein muß; jede andere Zahl
\[\EqKey{or-eq-1132-11}\pi'=\varepsilon^{(1)}\pi+\varepsilon^{(2)}\pi^{2}+\cdots, \tag{11}\]
in welcher nur \(\varepsilon^{(1)}\) eine Einheit sein muß, kann also an Stelle von \(\pi\) als Entwicklungszahl gewählt werden. Diese Tatsache werde ich im folgenden benutzen, um für \(\pi\) die einfachste unter allen diesen äquivalenten Primzahlen \Go{or-eq-1132-11}{(11)} aufzusuchen.

\Head{\SecKey{B8-s2}\HeadMark{B8-h1133}{§ 2. Die Fundamentalsysteme modulo p}§ 2. Die Fundamentalsysteme modulo \(\mathfrak{p}\).}
Ich will zunächst zeigen, wie man in dem Bereiche aller \(p\)-adischen algebraischen Zahlen des Körpers \(K(p,\alpha)\) ein ebenso einfaches vollständiges Restsystem modulo \(\mathfrak{p}\) finden kann, wie es für den Bereich der rationalen \(p\)-adischen Zahlen und die Primzahl \(p\) das System \((0,\penalty300  1,\penalty300  \omega,\penalty300  \omega^{2},\penalty300  \ldots \omega^{p-2})\) der \((p-1)^{\text{ten}}\) Einheitswurzeln ist.

Zu diesem Zwecke leite ich zunächst eine allen Einheiten modulo \(\mathfrak{p}\) von \(K(p,\alpha)\) gemeinsame Eigenschaft her, welche eine direkte Verallgemeinerung des für die ganzen rationalen Zahlen geltenden s. g. \Sp{kleinen Fermatschen Satzes} ist. Es sei wieder
\[\EqKey{or-eq-1135-1}\overset{(1)}{\varepsilon}, \overset{(2)}{\varepsilon}, \ldots \overset{(\sigma-1)}{\varepsilon}\quad (\sigma=p^{f}) \tag{1}\]
ein vollständiges System modulo \(\mathfrak{p}\) inkongruenter Einheiten von \(K(p,\alpha)\), und \(\varepsilon\) irgend eine Einheit desselben Bereiches. Dann bilden die \(\sigma-1\) Produkte
\NFolio{HN08}{184}\[\EqKey{or-eq-1135-1a}\varepsilon\overset{(1)}{\varepsilon}, \varepsilon\overset{(2)}{\varepsilon}, \ldots \varepsilon\overset{(\sigma-1)}{\varepsilon} \tag{1a}\]
ebenfalls ein vollständiges System modulo \(\mathfrak{p}\) inkongruenter Einheiten; denn einmal sind diese \(\sigma-1\) Zahlen sämtlich Einheiten, und zweitens können nicht zwei unter ihnen kongruent sein, da aus einer Kongruenz
\[\varepsilon\overset{(i)}{\varepsilon}\equiv\varepsilon\overset{(k)}{\varepsilon} \ModB{\mon{\mathfrak{p}}},\quad \overset{(i)}{\varepsilon}\equiv\overset{(k)}{\varepsilon} \ModB{\mon{\mathfrak{p}}}\]
folgen würde, was unserer Voraussetzung über das System \Go{or-eq-1135-1}{(1)} widerstreitet. Da somit die Einheiten der beiden Reihen \Go{or-eq-1135-1}{(1)} und \Go{or-eq-1135-1a}{(1a)}, abgesehen von ihrer Reihenfolge, modulo \(\mathfrak{p}\) kongruent sind, so muß das Produkt der Einheiten \Go{or-eq-1135-1a}{(1a)} dem der Einheiten \Go{or-eq-1135-1}{(1)} kongruent sein, und aus der Kongruenz:
\[\varepsilon^{\sigma-1}\left(\overset{(1)}{\varepsilon}\overset{(2)}{\varepsilon}\ldots\overset{(\sigma-1)}{\varepsilon}\right)\equiv\left(\overset{(1)}{\varepsilon}\overset{(2)}{\varepsilon}\ldots\overset{(\sigma-1)}{\varepsilon}\right) \ModB{\mon{\mathfrak{p}}}\]
ergibt sich durch Division mit \(\left(\overset{(1)}{\varepsilon}\ldots\overset{(\sigma-1)}{\varepsilon}\right)\) die Richtigkeit des folgenden Satzes:

Jede Einheit modulo \(\mathfrak{p}\) des Bereiches \(K(p,\alpha)\) genügt der Kongruenz:
\[\varepsilon^{p^{f}-1}\equiv 1 \ModB{\mon{\mathfrak{p}}}. \tag{2}\]
Die Kongruenz:
\[\EqKey{or-eq-1136-2a}x^{p^{f}-1}-1\equiv 0 \ModB{\mon{\mathfrak{p}}} \tag{2a}\]
besitzt also innerhalb des Bereiches \(K(p,\alpha)\) genau so viele modulo \(\mathfrak{p}\) inkongruente Wurzeln als ihr Grad angibt, nämlich alle \(\sigma-1=p^{f}-1\) modulo \(\mathfrak{p}\) inkongruenten Einheiten \Go{or-eq-1135-1}{(1)} dieses Bereiches.

\noindent Ebenso, wie die Kongruenz \Go{or-eq-1136-2a}{(2a)} besitzt auch die Kongruenz:
\[\EqKey{or-eq-1137-2b}H_{f}(x)=x^{p^{f}}-x\equiv 0 \ModB{\mon{\mathfrak{p}}}, \tag{2b}\]
deren linke Seite aus der von \Go{or-eq-1136-2a}{(2a)} durch Multiplikation mit \(x\) hervorgeht, genau \(p^{f}\) inkongruente Lösungen, nämlich alle Zahlen
\[\overset{(0)}{\varepsilon}, \overset{(1)}{\varepsilon}, \ldots \overset{(\sigma-1)}{\varepsilon}\]
eines vollständigen Restsystemes modulo \(\mathfrak{p}\); denn zu den Einheiten \Go{or-eq-1135-1}{(1)} ist nur noch die eine Zahl \(\overset{(0)}{\varepsilon}\equiv 0 \ModB{\mon{\mathfrak{p}}}\) hinzugekommen, welche ja der Kongruenz \Go{or-eq-1137-2b}{(2b)} offenbar auch genügt. Da somit:
\[H_{f}(x)=H_{f}\left(\overset{(i)}{\varepsilon}\right)+\left(x-\overset{(i)}{\varepsilon}\right)\overline{H}_{i}(x)\equiv\left(x-\overset{(i)}{\varepsilon}\right)\overline{H}_{i}(x) \Mod{\mathfrak{p}}\]
ist, also \(H_{f}(x)\) modulo \(\mathfrak{p}\) betrachtet jeden der \(\sigma\) inkongruenten Linearfaktoren \(\left(x-\overset{(i)}{\varepsilon}\right)\) enthält, so besteht der Satz:

\NFolio{HN08}{185}Ist \(\left(\overset{(0)}{\varepsilon}, \overset{(1)}{\varepsilon}, \overset{(2)}{\varepsilon}, \ldots \overset{(\sigma-1)}{\varepsilon}\right)\) irgend ein vollständiges Restsystem für den Körper \(K(\alpha)\) und den Primteiler \(\mathfrak{p}\), so besteht modulo \(\mathfrak{p}\) für ein variables \(x\) die Zerlegung:
\[H_{f}(x)=x^{p^{f}}-x\equiv\left(x-\overset{(0)}{\varepsilon}\right)\left(x-\overset{(1)}{\varepsilon}\right)\cdots\left(x-\overset{(\sigma-1)}{\varepsilon}\right) \ModB{\mon{\mathfrak{p}}}. \tag{2c}\]
Aus diesem Satze ziehe ich jetzt eine Folgerung, welche viel wichtiger ist, als dieses Theorem selbst, und welche uns sofort das einfachste vollständige Restsystem modulo \(\mathfrak{p}\) ergibt. Es gilt nämlich der folgende Satz:

Die \Sp{Gleichung}:
\[\EqKey{or-eq-1139-3}H_{f}(x)=x^{p^{f}}-x=0\quad (\mathfrak{p}) \tag{3}\]
besitzt innerhalb der \(p\)-adischen algebraischen Zahlen von \(K(\alpha)\) stets \(p^{f}\) voneinander verschiedene Wurzeln
\[\EqKey{or-eq-1139-3a}\overset{(0)}{\eta}, \overset{(1)}{\eta}, \ldots \overset{(\sigma-1)}{\eta}\quad (\sigma=p^{f}), \tag{3a}\]
d. h. es ist identisch:
\[x^{p^{f}}-x=\left(x-\overset{(0)}{\eta}\right)\left(x-\overset{(1)}{\eta}\right)\cdots\left(x-\overset{(\sigma-1)}{\eta}\right)\quad (\mathfrak{p});\]
diese Zahlen \(\left(\overset{(0)}{\eta}, \overset{(1)}{\eta}, \ldots \overset{(\sigma-1)}{\eta}\right)\) bilden modulo \(\mathfrak{p}\) betrachtet ebenfalls ein und zwar das einfachste vollständige Restsystem für den Körper \(K(p,\alpha)\).

\noindent Um diesen Satz zu beweisen, zeige ich, daß zu jeder Zahl \(\varepsilon=\overset{(i)}{\varepsilon}\) des vollständigen Restsystemes \(\left(\overset{(0)}{\varepsilon}, \ldots \overset{(\sigma-1)}{\varepsilon}\right)\) eine ihr modulo \(\mathfrak{p}\) kongruente \(\eta=\overset{(i)}{\eta}\) d. h. eine Zahl
\[\EqKey{or-eq-1140-4}\eta=\varepsilon+\varepsilon'\pi+\varepsilon''\pi^{2}+\cdots \tag{4}\]
unseres Bereiches gefunden werden kann, welche der algebraischen \Sp{Gleichung} \Go{or-eq-1139-3}{(3)} genügt. In der Tat ist \(\varepsilon\) eine Wurzel der Kongruenz
\[H_{f}(x)\equiv 0 \ModB{\mon{\mathfrak{p}}},\]
d. h. es ist \(H_{f}(\varepsilon)\) mindestens durch \(\mathfrak{p}\) teilbar; andererseits ist aber
\[H_{f}'(x)=p^{f}x^{p^{f}-1}-1\equiv -1 \ModB{\mon{\mathfrak{p}}},\]
also \(H_{f}'(\varepsilon)\) ist sicher nicht durch \(\mathfrak{p}\) teilbar. Somit ist der Quotient
\[\frac{H_{f}(\varepsilon)}{(H_{f}'(\varepsilon))^{2}}\] \NFolio{HN08}{186}mindestens von der ersten, jedenfalls von positiver Ordnung modulo \(\mathfrak{p}\). Nach dem a. S. 71 \Go{or-eq-1139-3}{(3)} bewiesenen Satze kann man also wirklich innerhalb des Bereiches \(K(p,\alpha)\) eine Zahl \(\eta=\overset{(i)}{\eta}\) von der Form \Go{or-eq-1140-4}{(4)} finden, welche der \Sp{Gleichung} \Go{or-eq-1139-3}{(3)} genügt, und die zu \(\varepsilon=\overset{(i)}{\varepsilon}\) modulo \(\mathfrak{p}\) kongruent ist; und da dasselbe für jede der \(p^{f}\) Zahlen \(\overset{(i)}{\varepsilon}\) gilt, so ist unsere Behauptung vollständig bewiesen.

Da
\[x^{p^{f}}-x=x(x^{p^{f}-1}-1)\]
ist, so ist eine der Wurzeln \(\overset{(i)}{\eta}\) von \Go{or-eq-1139-3}{(3)} gleich Null; wir wollen \(\overset{(0)}{\eta}=0\) annehmen. Dann sind die übrigen Zahlen \(\left(\overset{(1)}{\eta}, \overset{(2)}{\eta}, \ldots \overset{(\sigma-1)}{\eta}\right)\) unseres vollständigen Restsystemes modulo \(\mathfrak{p}\) die sämtlichen Wurzeln der reinen Gleichung:
\[x^{p^{f}-1}=1\quad (\mathfrak{p}),\]
sie sind also alle \((p^{f}-1)^{\text{te}}\) Wurzeln der Einheit für den Bereich von \(p\).

Dieses Resultat scheint mir merkwürdig genug, um einen Augenblick bei ihm zu verweilen. Es zeigt nämlich, daß, wie auch der zu untersuchende Körper \(K(\alpha)\) beschaffen sein mag, und welche reelle Primzahl \(p\) auch gewählt werde, die Koeffizienten \(\eta^{(i)}\) aller \(p\)-adischen algebraischen Zahlen dieses Körpers
\[\beta=\eta^{(r)}\pi^{r}+\eta^{(r+1)}\pi^{r+1}+\cdots\quad (\mathfrak{p}), \tag{5}\]
falls sie nicht Null sind, immer als Einheitswurzeln gewählt werden können, und daß ihr Grad \((p^{f}-1)\) allein von dem \Sp{Grade} \(f\) des betreffenden Primteilers \(\mathfrak{p}\) abhängt. Nur diese Einheitswurzeln sind also als neue Irrationalitäten dem Bereiche der \(p\)-adischen Zahlen zu adjungieren, um die Koeffizienten aller überhaupt existierenden algebraischen \(p\)-adischen Zahlen zu erhalten.\Fn{Besitzt dieselbe Primzahl \(p\) für einen anderen Körper \(K(\gamma)\) einen Primteiler desselben Grades \(f\), so besitzt die Gleichung \Go{or-eq-1139-3}{(3)} innerhalb des Bereiches \(K(p,\gamma)\) ebenfalls \(\sigma=p^{f}-1\Sic{137}\) Wurzeln \(\left(\overset{(0)}{\zeta}, \overset{(1)}{\zeta}, \ldots \overset{(\sigma-1)}{\zeta}\right)\), welche den Zahlen \Go{or-eq-1139-3a}{(3a)} abgesehen von der Reihenfolge für den Bereich von \(p\) \Sp{gleich} sind.} Aus diesem Grunde sollen im nächsten Paragraphen die sehr einfachen Eigenschaften dieser neu einzuführenden algebraischen Zahlen \(\eta\) genauer untersucht werden.

\Head{\SecKey{B8-s3}\HeadMark{B8-h1143}{§ 3. Die Eigenschaften der Wurzeln der allgemeinen Gleichung x\textasciicircum{}(p\textasciicircum{}f − 1) = 1}§ 3. Die Eigenschaften der Wurzeln der allgemeinen Gleichung \(x^{p^{f}-1}=1\).}
Es sei \(\eta\) eine der \((p^{f}-1)\) Wurzeln der Gleichung:
\[\EqKey{or-eq-1144-1}x^{\sigma-1}=x^{p^{f}-1}=1\quad (p). \tag{1}\] \NFolio{HN08}{187}Dann folgt genau ebenso, wie a. S. 81 \Go{or-eq-1147-3}{(3)}, daß alle Potenzen \((1,\penalty300  \eta,\penalty300  \eta^{2},\penalty300  \ldots)\) jene Gleichung ebenfalls befriedigen, weil allgemein
\[(\eta^{k})^{\sigma-1}=(\eta^{\sigma-1})^{k}=1\quad (p)\]
ist; und da die Gleichung \Go{or-eq-1144-1}{(1)} überhaupt nur \((\sigma-1)\) Wurzeln hat, so ergibt sich genau wie a. a. O., daß es einen kleinsten Exponenten \(d\) gibt, für welchen
\[\eta^{d}=1\quad (p) \tag{1a}\]
ist, und daß die \(d-1\Sic{138}\) ersten Potenzen von \(\eta\)
\[\EqKey{or-eq-1144-1b}1, \eta, \eta^{2}, \ldots \eta^{d-1} \tag{1b}\]
voneinander verschiedene Wurzeln der Gleichung \Go{or-eq-1144-1}{(1)} sind. Ich sage wieder, daß die Wurzel \(\eta\) zu diesem Exponenten \(d\) \Sp{gehört}, wenn \(\eta^{d}\) die kleinste Potenz von \(\eta\) ist, welche gleich Eins ist. Dann erkennt man, daß eine Potenz \(\eta^{k}\) von \(\eta\) dann und nur dann gleich Eins ist, wenn \(k\) ein Multiplum von \(d\) ist. Da aber wegen \Go{or-eq-1144-1}{(1)} für jede Wurzel \(\eta\) \(\eta^{\sigma-1}=1\) ist, so muß der Exponent \(\sigma-1=p^{f}-1\) durch jeden Exponenten \(d\) teilbar sein, zu dem eine Wurzel \(\eta\) gehört. Es ergibt sich also der Satz:

Jede der \((p^{f}-1)\) Einheiten \(\overset{(1)}{\eta}\), \(\overset{(2)}{\eta}\), \(\ldots\) \(\overset{(\sigma-1)}{\eta}\) gehört zu einem Exponenten \(d\), welcher ein Teiler von \((p^{f}-1)\) oder gleich \((p^{f}-1)\) selbst ist.

Es sei nun für jeden der Divisoren \(d\) von \((p^{f}-1)\) \(\psi(d)\) die Anzahl der Wurzeln \(\eta\), welche gerade zu diesem Exponenten \(d\) gehören, so daß also \(\psi(d)=0\) zu setzen wäre, wenn etwa zu dem Exponenten \(d\) keine einzige Wurzel \(\eta\) gehören sollte. Da jede dieser \((p^{f}-1)\) Wurzeln zu einem und nur einem Teiler \(d\) von \((p^{f}-1)\) gehören muß, so ergibt sich ohne weiteres, daß die über alle Teiler \(d\) von \(p^{f}-1\) erstreckte Summe:
\[\sum_{(d)}\psi(d)=p^{f}-1 \tag{2}\]
ist.

Es sei nun \(d\) irgend ein Teiler von \((p^{f}-1)\), und ich nehme an, es existiere wenigstens eine Wurzel \(\eta\), welche gerade zu diesem Exponenten \(d\) gehört. Dann ist \(\eta^{d}=1\), d. h. \(\eta\) ist eine Wurzel der Gleichung:
\[\EqKey{or-eq-1147-3}x^{d}-1=0\quad (p); \tag{3}\]
aber auch die \(d\) Potenzen
\[\EqKey{or-eq-1147-3a}1, \eta, \eta^{2}, \ldots \eta^{d-1} \tag{3a}\]
welche nach \Go{or-eq-1144-1b}{(1b)} alle von einander verschieden sind, genügen derselben Gleichung, weil ja für jede Potenz \(\eta^{k}\) offenbar \((\eta^{k})^{d}=(\eta^{d})^{k}=1\) ist. \NFolio{HN08}{188}Da die Gleichung \(d^{\text{ten}}\) Grades \Go{or-eq-1147-3}{(3)} nicht mehr als \(d\) Wurzeln haben kann, so gibt es auch keine andere Wurzel von \Go{or-eq-1144-1}{(1)}, deren \(d^{\text{te}}\) Potenz gleich Eins ist. Man findet also die Anzahl \(\psi(d)\) aller zum Exponenten \(d\) gehörigen \((p^{f}-1)^{\text{ten}}\) Einheitswurzeln, wenn man die Anzahl der Potenzen \(\eta^{k}\) in \Go{or-eq-1147-3a}{(3a)} aufsucht, welche zum Exponenten \(d\) gehören, für welche also keine niedrigere Potenz
\[(\eta^{k})^{d'}=\eta^{kd'}=1\quad (p)\quad (d'<d)\]
ist. Soll aber für einen bestimmten Exponenten \(k\) \(\eta^{kd'}=1\) sein, so muß der Exponent \(kd'\) durch \(d\) teilbar sein. Da nun die kleinste Zahl \(d'\), für welche
\[kd'\equiv 0 \ModB{\mon{d}}\]
ist, bekanntlich gleich
\[\frac{d}{(k,d)}\]
ist, wo \((k,d)\) den größten gemeinsamen Teiler von \(k\) und \(d\) bedeutet, so erkennt man, daß alle und nur die \(\varphi(d)\) Potenzen \(\eta^{k}\) von \(\eta\) zum Exponenten \(d\) selbst gehören, für welche \((k,d)=1\), d. h. der Exponent \(k\) zu \(d\) teilerfremd ist. Existiert also wenigstens eine zum Exponenten \(d\) gehörige Einheitswurzel \(\eta\), so gibt es im ganzen genau \(\varphi(d)\) Einheitswurzeln, welche dieselbe Eigenschaft haben. Die Anzahl \(\psi(d)\) aller zu einem gegebenen Teiler \(d\) von \((p^{f}-1)\) als Exponenten gehörigen Einheitswurzeln ist mithin stets entweder gleich \(\varphi(d)\) oder gleich Null.

Diese zweite Möglichkeit kann nun für keinen Divisor eintreten; denn da für die arithmetische Funktion \(\varphi(d)\) bekanntlich dieselbe Gleichung
\[\sum_{(d)}\varphi(d)=p^{f}-1\]
besteht, wie für die Zahlen \(\psi(d)\), so kann keine einzige Zahl \(\psi(d)=0\) sein, da sonst mindestens eine andere Zahl \(\psi(d')>\varphi(d')\) sein müßte. Es ergibt sich also der wichtige Satz:

Es gibt genau \(\varphi(d)\) Einheitswurzeln, welche zu einem gegebenen Teiler \(d\) von \((p^{f}-1)\) als Exponenten gehören; da \(\varphi(d)\) stets mindestens gleich Eins ist, so gibt es also zu jedem Teiler \(d\) mindestens eine zum Exponenten \(d\) gehörige Einheitswurzel.

Von besonderer Wichtigkeit sind die s. g. \Sp{primitiven \((p^{f}-1)^{\text{ten}}\) Wurzeln der Einheit}, nämlich diejenigen, welche zu dem Exponenten \((p^{f}-1)\) selbst gehören; ich will diese primitiven Einheitswurzeln auch \Sp{primitive Einheiten modulo \(\mathfrak{p}\) des Bereiches \(K(p,\alpha)\)} nennen. Welchen Wert auch \(f\) habe, immer existieren solche primitiven Wurzeln. \NFolio{HN08}{189}Ist \(\eta\) speziell eine primitive \((p^{f}-1)^{\text{te}}\) Einheitswurzel, so sind also die \((p^{f}-1)\) Potenzen
\[1, \eta, \eta^{2}, \ldots \eta^{p^{f}-2} \tag{4}\]
voneinander verschiedene Wurzeln der Gleichung \Go{or-eq-1144-1}{(1)}, und da diese nur \((p^{f}-1)\) Wurzeln haben kann, so stellen sich alle Wurzeln dieser Gleichung als Potenzen von \(\eta\) dar. Es gilt also der Satz:

Ist \(\eta\) eine der \(\varphi(p^{f}-1)\) primitiven \((p^{f}-1)^{\text{ten}}\) Einheitswurzeln, so ist jede andere \((p^{f}-1)^{\text{te}}\) Einheitswurzel als Potenz von \(\eta\) darstellbar, und für die Funktion \(H_{f}(x)=x^{p^{f}}-x\) besteht also die folgende identische Zerlegung in ihre Linearfaktoren:
\[H_{f}(x)=x^{p^{f}}-x=x(x-1)(x-\eta)(x-\eta^{2})\cdots(x-\eta^{p^{f}-2}).\quad (p)\]
Da hiernach bei der a. S. 186 \Go{or-eq-1151-5}{(5)} angegebenen Darstellung
\[\EqKey{or-eq-1151-5}\beta=\eta^{(r)}\pi^{r}+\eta^{(r+1)}\pi^{r+1}+\cdots\quad (\mathfrak{p}) \tag{5}\]
der algebraischen Zahlen von \(K(\alpha)\) für den Bereich von \(\mathfrak{p}\) alle Koeffizienten \(\eta^{(k)}\) entweder Null oder Potenzen von \(\eta\) sind, so ergibt sich endlich der Satz:

Jede algebraische Zahl \(\beta\) des Bereiches \(K(\alpha)\) läßt sich für den Bereich eines beliebigen Primteilers \(\mathfrak{p}\) auf eine einzige Weise in der Form \Go{or-eq-1151-5}{(5)} darstellen, und die hier auftretenden Koeffizienten \(\eta^{(k)}\) sind entweder Null oder Potenzen einer primitiven \((p^{f}-1)^{\text{ten}}\) Einheitswurzel, wenn \(\mathfrak{p}\) vom \(f^{\text{ten}}\) Grade ist.

\noindent Aus diesem Grunde soll der Körper \(K(\eta)\) der primitiven \((p^{f}-1)^{\text{ten}}\) Einheitswurzeln \Sp{der zu dem Primteiler \(\mathfrak{p}\) gehörige Koeffizientenkörper} genannt werden; dieser ist allein durch den Grad \(f\) von \(\mathfrak{p}\) und die zugehörige Primzahl \(p\) völlig bestimmt.

\Head{\SecKey{B8-s4}\HeadMark{B8-h1154}{§ 4. Die innerhalb K(p) irreduktiblen Gleichungen für die (p\textasciicircum{}f − 1)ten Einheitswurzeln}§ 4. Die innerhalb \(K(p)\) irreduktiblen Gleichungen für die \((p^{f}-1)^{\text{ten}}\) Einheitswurzeln.}
Wie jede andere Zahl des Bereiches \(K(p,\alpha)\) genügt auch die primitive Einheit \(\eta\) des Koeffizientenkörpers einer Gleichung des \(\lambda=ef^{\text{ten}}\) Grades mit rationalen \(p\)-adischen Koeffizienten, deren linke Seite entweder selbst irreduktibel oder die Potenz einer irreduktiblen Funktion derselben Art ist. Ich will jetzt zeigen, daß diese Einheit \(\eta\) nebst den \(f\) Potenzen
\[\eta, \eta^{p}, \eta^{p^{2}}, \ldots \eta^{p^{f-1}} \tag{1}\]
einer irreduktiblen Gleichung \(f^{\text{ten}}\) Grades
\[g(x)=(x-\eta)(x-\eta^{p})\cdots(x-\eta^{p^{f-1}})=0\quad (\mathfrak{p}) \tag{2}\]
mit rationalen \(p\)-adischen Koeffizienten genügt.

\NFolio{HN08}{190}Zum Beweise denke ich mir die den Körper \(K(\eta)\) bestimmende Funktion \(H_{f}(x)\) in ihre irreduktiblen \(p\)-adischen Faktoren zerlegt; es sei:
\[\EqKey{or-eq-1156-3}H_{f}(x)=x^{p^{f}}-x=g(x)g_{1}(x)\cdots g_{\nu-1}(x)\quad (p) \tag{3}\]
diese Zerlegung. Da \(D(H_{f}(x))\) durch \(p\) nicht teilbar ist, so sind auch die nullten Näherungswerte
\[\EqKey{or-eq-1156-3a}g^{(0)}(x), g_{1}^{(0)}(x), \cdots g_{\nu-1}^{(0)}(x) \tag{3a}\]
dieser Funktionen modulo \(p\) betrachtet irreduktibel und alle voneinander verschieden (vgl. S. 84\Fn{Endlich folgt aus \Go{or-eq-1156-3}{(3)} durch Übergang zu den Diskriminanten, daß auch die Diskriminanten aller \(\nu\) Gleichungen \(g_{i}(x)=0\) \(p\) nicht enthalten, daß also in dem Koeffizientenkörper \(K(\eta)\) \(p\) selbst eine Primzahl ist (s. S. 152 Mitte).}). Es sei nun \(\eta^{k}\) eine bestimmte Wurzel der Gleichung \(H_{f}(x)=0\); dann folgt aus der Zerlegung \Go{or-eq-1156-3}{(3)}, daß \(\eta^{k}\) auch eine und nur eine der Gleichungen \(g_{i}(x)=0\) befriedigen muß. Ist nun etwa:
\[g(\eta^{k})=0\quad (\mathfrak{p}), \tag{4}\]
so folgt durch Übergang zum nullten Näherungswerte, daß auch
\[\EqKey{or-eq-1156-4a}g^{(0)}(\eta^{k})\equiv 0 \ModB{\mon{\mathfrak{p}}} \tag{4a}\]
sein muß. Da aber die Diskriminante \(D(g(x))\) durch \(p\) nicht teilbar ist, so ergibt sich auch umgekehrt aus \Go{or-eq-1156-4a}{(4a)}, daß \(\eta^{k}\) die Gleichung \(g(x)=0\) befriedigt; denn aus dieser Kongruenz folgt n. S. 155 unten für \(\delta=0\), daß die Gleichung \(g(x)=0\) eine Wurzel besitzen muß, welche modulo \(\mathfrak{p}\) kongruent \(\eta^{k}\) ist; da aber diese Gleichung überhaupt nur Wurzeln \(\eta^{l}\) besitzt, und da alle diese modulo \(\mathfrak{p}\) inkongruent sind, so besitzt in der Tat die Gleichung \(g(x)=0\) dann und nur dann eine bestimmte unter den Potenzen \(\eta^{k}\) als Wurzel, wenn \(g^{(0)}(\eta^{k})\) oder, was dasselbe besagt, wenn \(g(\eta^{k})\) selbst auch nur durch die erste Potenz von \(\mathfrak{p}\) teilbar ist.

Hiernach ist es sehr leicht, diejenigen Einheitswurzeln aufzufinden, welche zu irgend einer Einheit \(\eta_{0}\) für den Bereich von \(\mathfrak{p}\) konjugiert sind. Es sei
\[\EqKey{or-eq-1157-5}g(x)=0 \tag{5}\]
diejenige irreduktible Gleichung, deren Wurzel \(\eta_{0}\) ist. Erhebt man dann die aus \(g(\eta_{0})=0\) folgende Kongruenz:
\[\EqKey{or-eq-1157-5a}g^{(0)}(\eta_{0})\equiv 0 \ModB{\mon{\mathfrak{p}}} \tag{5a}\]
der Reihe nach zur \(p^{\text{ten}}\), \((p^{2})^{\text{ten}}\), \(\ldots\) Potenz und beachtet den a. S. 78 \Go{or-eq-1156-4a}{(4a)} bewiesenen Satz, so ergeben sich die Kongruenzen:
\[g^{(0)}(\eta_{0}^{p})\equiv g^{(0)}(\eta_{0}^{p^{2}})\equiv\cdots\equiv g^{(0)}(\eta_{0}^{p^{f-1}})\equiv 0 \ModB{\mon{\mathfrak{p}}}; \tag{5b}\]
die folgende Kongruenz fällt wieder mit der ersten \Go{or-eq-1157-5a}{(5a)} zusammen, weil \(\eta_{0}^{p^{f}}=\eta_{0}\) ist.

\NFolio{HN08}{191}Ist also \(\eta_{0}\) die Wurzel einer der irreduktiblen Gleichungen \(g(x)=0\), so besitzt diese zugleich die Wurzeln \((\eta_{0}, \eta_{0}^{p}, \eta_{0}^{p^{2}}\ldots)\), und da sie keine mehrfachen Wurzeln haben kann, so sind alle diejenigen unter den obigen Einheitswurzeln, welche voneinander verschieden sind, \Sp{einfache} Wurzeln dieser Gleichung.

Es sei nun in der Reihe:
\[\EqKey{or-eq-1159-6}\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{k}}, \ldots \eta_{0}^{p^{k+f_{0}}}, \ldots \tag{6}\]
\(\eta_{0}^{p^{k}}\) die erste Einheitswurzel, welche einer späteren \(\eta_{0}^{p^{k+f_{0}}}\) gleich ist. Erhebt man dann in der Gleichung:
\[\eta_{0}^{p^{k}}=\eta_{0}^{p^{k+f_{0}}}\quad (\mathfrak{p})\]
beide Seiten zur \((p^{f-k})^{\text{ten}}\) Potenz und beachtet, daß \(\eta_{0}^{p^{f}}=\eta_{0}\) ist, so ergibt sich:
\[\eta_{0}=\eta_{0}^{p^{f_{0}}}\quad (\mathfrak{p}), \tag{6a}\]
d. h. in der obigen Reihe \Go{or-eq-1159-6}{(6)} sind nur die ersten \(f_{0}\) Potenzen voneinander verschieden, während
\[\eta_{0}^{p^{f_{0}}}=\eta_{0},\quad \eta^{p^{f_{0}+1}}\Sic{139}=\eta_{0}^{p}, \cdots \eta_{0}^{p^{f_{0}+l}}=\eta_{0}^{p^{l}}, \cdots \tag{6b}\]
ist. In der unbegrenzten Reihe \Go{or-eq-1159-6}{(6)} wiederholen sich also die Elemente
\[\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{f_{0}-1}} \tag{6c}\]
in derselben Reihenfolge immer wieder, und diese sind alle verschieden. Hieraus folgt, daß eine Potenz \(\eta_{0}^{p^{\overline{f}}}\) dann und nur dann gleich \(\eta_{0}\) ist, wenn der Exponent \(\overline{f}\) durch \(f_{0}\) teilbar ist. Da nun für jedes \(\eta_{0}\) \(\eta_{0}^{p^{f}}=\eta_{0}\) ist, so muß jener kleinste Exponent \(f_{0}\) stets ein Teiler von \(f\) sein.

Ich will nach einer von Herrn P. \Sp{Bachmann} herrührenden Bezeichnung sagen, eine Einheitswurzel \(\eta_{0}\) \Sp{paßt} zum Exponenten \(f_{0}\), wenn \(f_{0}\) der kleinste Exponent ist, für den \(\eta_{0}^{p^{f_{0}}}=\eta_{0}\) ist. Dann gilt also der Satz:

Jede Einheitswurzel \(\eta_{0}\) paßt zu einem Exponenten \(f_{0}\), welcher ein Teiler von \(f\) ist. Ist dann
\[\EqKey{or-eq-1161-7}g_{0}(x)=0 \tag{7}\]
die irreduktible Gleichung mit rationalen \(p\)-adischen Koeffizienten, welcher \(\eta_{0}\) genügt, so besitzt dieselbe Gleichung auch die konjugierten Wurzeln:
\[\eta_{0}, \eta_{0}^{p}, \eta_{0}^{p^{2}}, \ldots \eta_{0}^{p^{f_{0}-1}}, \tag{7a}\]
ihre linke Seite ist also durch das Produkt:
\[\EqKey{or-eq-1161-7b}\overline{g}(x)=(x-\eta_{0})(x-\eta_{0}^{p})\cdots(x-\eta_{0}^{p^{f_{0}-1}})=x^{f_{0}}+S_{f_{0}-1}x^{f_{0}-1}+\cdots+S_{0} \tag{7b}\]
teilbar. \NFolio{HN08}{192}Man kann aber noch weiter gehen und beweisen, daß \(g(x)=\overline{g}(x)\) sein muß, d. h. daß jene irreduktible Gleichung \Go{or-eq-1161-7}{(7)} nur den einen Wurzelzyklus \((\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{f_{0}-1}})\) hat. Betrachtet man nämlich das entwickelte Produkt \(\overline{g}(x)\) in \Go{or-eq-1161-7b}{(7b)} nur modulo \(\mathfrak{p}\), und beachtet dabei, daß jeder der hier auftretenden Koeffizienten \(S_{i}\) von \(x^{i}\) eine ganzzahlige symmetrische Funktion der \(f_{0}\) Zahlen \(\eta_{0}^{p^{k}}\) ist, so sieht man, daß jeder beliebige unter diesen Koeffizienten:
\[S_{i}=S_{i}(\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{f_{0}-1}})\]
modulo \(\mathfrak{p}\) einer der Zahlen \(0\), \(1\), \(\cdots\) \(p-1\) kongruent sein muß. In der Tat ist ja nach dem polynomischen Lehrsatze ebenso wie in \Go{or-eq-1156-4a}{(4a)} a. S. 78:
\[S_{i}(\eta_{0}, \eta_{0}^{p}, \cdots \eta_{0}^{p^{f_{0}-1}})^{p}\equiv S_{i}(\eta_{0}^{p}, \eta_{0}^{p^{2}}, \ldots \eta_{0})\equiv S_{i}(\eta_{0}, \ldots \eta_{0}^{p^{f_{0}-1}}) \ModB{\mon{\mathfrak{p}}},\]
d. h. es genügt jene Zahl \(S_{i}\) der Kongruenz:
\[S_{i}^{p}-S_{i}\equiv S_{i}(S_{i}-1)\cdots(S_{i}-\overline{p-1})\equiv 0 \ModB{\mon{\mathfrak{p}}},\]
woraus die Richtigkeit der letzten Behauptung unmittelbar hervorgeht. Also hat der nullte Näherungswert modulo \(\mathfrak{p}\) von \(\overline{g}(x)\) in \Go{or-eq-1161-7b}{(7b)}:
\[\overline{g}^{(0)}(x)=x^{f_{0}}+S_{f_{0}-1}^{(0)}x^{f_{0}-1}+\cdots+S_{0}^{(0)}\]
nur Zahlen der Reihe \(0\), \(1\), \(\cdots\) \(p-1\) als Koeffizienten. Enthielte nun \(g(x)\) noch mehr Linearfaktoren als \(\overline{g}(x)\), wäre also:
\[g(x)=\overline{g}(x)\overline{h}(x)\quad (\mathfrak{p}),\]
so ergäbe sich durch Übergang zu den nullten Näherungswerten:
\[g^{(0)}(x)\equiv\overline{g}^{(0)}(x)\overline{h}^{(0)}(x) \ModB{\mon{\mathfrak{p}}},\]
also wegen S. 190 Anm. auch modulo \(p\); d. h. auch \(g^{(0)}(x)\) besäße modulo \(p\) betrachtet den ganzzahligen Faktor \(g^{(0)}\Sic{140}(x)\) von niedrigerem Grade, was nach der bei \Go{or-eq-1156-3a}{(3a)} gemachten Bemerkung unmöglich ist.

Jede \((p^{f}-1)^{\text{te}}\) Einheitswurzel \(\eta_{0}\) genügt also nebst ihren \(f_{0}\) konjugierten \((\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{f_{0}-1}})\) einer irreduktiblen \(p\)-adischen rationalen Gleichung, deren Grad \(f_{0}\) gleich dem Exponenten ist, zu dem \(\eta_{0}\) paßt, und der stets gleich \(f\) oder gleich einem Teiler von \(f\) ist. Jede symmetrische Funktion dieser \(f_{0}\) Einheitswurzeln ist eine rationale \(p\)-adische Zahl. Die Funktion \(H_{f}(x)\) zerfällt für den Bereich von \(p\) in lauter Faktoren \(g_{i}(x)\), deren Grad gleich \(f\) oder gleich einem Teiler von \(f\) ist.

\noindent Aus der Irreduktibilität der Gleichung mit den Wurzeln \(\eta_{0}\), \(\eta_{0}^{p}\), \(\ldots\) \(\eta_{0}^{p^{f_{0}-1}}\) für den Bereich von \(p\) folgt nach dem a. S. 131 \Go{or-eq-1157-5}{(5)} bewiesenen Satze:

Jede Gleichung von beliebigem Grade:
\[G(\eta_{0})=A_{0}\eta_{0}^{\varrho}+A_{1}\eta_{0}^{\varrho-1}+\cdots+A_{\varrho}=0\quad (\mathfrak{p})\] \NFolio{HN08}{193}mit rationalen \(p\)-adischen Koeffizienten bleibt richtig, wenn man \(\eta_{0}\) der Reihe nach durch die konjugierten Zahlen
\[\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{f_{0}-1}}\]
ersetzt.

\noindent Ist \(\eta_{0}=\eta\) speziell eine \Sp{primitive} Einheitswurzel, so paßt sie erst zum Exponenten \(f\) selber; denn wäre schon \(\eta^{p^{f_{0}}}=\eta\) und wäre \(f_{0}<f\), so genügte ja \(\eta\) bereits der Gleichung \(\eta^{p^{f_{0}}-1}=1\), gehörte also sicher nicht zum Exponenten \((p^{f}-1)\).

Jede \((p^{f}-1)^{\text{te}}\) Einheitswurzel \(\eta_{0}\) \Sp{gehört} zu einem Exponenten \(d_{0}\), einem Teiler von \((p^{f}-1)\), nämlich dem kleinsten Exponenten, für den
\[\EqKey{or-eq-1166-8}\eta_{0}^{d_{0}}=1 \tag{8}\]
ist; ferner \Sp{paßt} \(\eta_{0}\) zu einem Exponenten \(f_{0}\), einem Teiler von \(f\) nämlich dem kleinsten Exponenten, für den
\[\EqKey{or-eq-1166-8a}\eta_{0}^{p^{f_{0}}}=\eta_{0}\text{ also }\eta_{0}^{p^{f_{0}}-1}=1 \tag{8a}\]
ist. Diese beiden Exponenten stehen in einer sehr einfachen Beziehung: offenbar folgt nämlich aus \Go{or-eq-1166-8}{(8)} und \Go{or-eq-1166-8a}{(8a)}, daß \(f_{0}\) der kleinste Exponent sein muß für den:
\[p^{f_{0}}\equiv 1 \ModB{\mon{d_{0}}} \tag{8b}\]
ist, d. h. es besteht der Satz:

Sind \(d_{0}\) und \(f_{0}\) die beiden Exponenten zu denen eine und dieselbe Einheitswurzel \(\eta_{0}\) gehört, bzw. paßt, so ist \(f_{0}\) der Exponent, zu dem die Primzahl \(p\) modulo \(d_{0}\) gehört.

Ich wende die bisher gefundenen Resultate auf den einfachsten Fall an, daß die den Körper \(K(\alpha)\) definierende ganzzahlige Gleichung \(n^{\text{ten}}\) Grades \(F(x)=0\) für den Primzahlmodul \(p\) irreduktibel ist, d. h, daß der nullte Näherungswert \(F^{(0)}(x)\) modulo \(p\) nicht in Faktoren niedrigeren Grades zerfällt. Alsdann ist \(F(x)\) nach S. 79 unten auch \Sp{für den Bereich dieser Primzahl} also a fortiori auch absolut irreduktibel; es ist also in diesem Falle \(n=\lambda=ef\). Ferner ist die Gleichungsdiskriminante durch \(p\) nicht teilbar, also ist nach dem a. S. 152 Mitte bewiesenen Satze \(p\) für den Körper \(K(\alpha)\) selbst eine Primzahl, d. h. es ist \(e=1\), mithin \(n=f\). Die \(f\) Wurzeln \(\varepsilon\), \(\varepsilon_{1}\), \(\ldots\) \(\varepsilon_{f-1}\) dieser Gleichung
\[\EqKey{or-eq-1168-9}F(x)=x^{f}+a_{1}x^{f-1}+\cdots+a_{f}=0\quad (p) \tag{9}\]
für den Bereich von \(p\) bilden also einen einzigen Wurzelzyklus. Es sei:
\[\varepsilon=\eta_{0}+\eta_{1}p+\eta_{2}p^{2}+\cdots\]
die eine von diesen \(f\) Wurzeln; dann sind die Koeffizienten \(\eta_{i}\) entweder Null oder eindeutig bestimmte \((p^{f}-1)^{\text{te}}\) Einheitswurzeln, welche alle in der Form:
\[\eta_{i}=\eta^{k_{i}}\] \NFolio{HN08}{194}dargestellt werden können, wenn \(\eta\) eine primitive \((p^{f}-1)^{\text{te}}\) Einheitswurzel ist, und die \(k_{i}\) ganzzahlige Exponenten bedeuten. Also läßt sich \(\varepsilon\) auch in der Form schreiben:
\[\varepsilon=\varphi(\eta),\]
wo \(\varphi(\eta)\) eine ganze Funktion von \(\eta\) mit ganzzahligen \(p\)-adischen Koeffizienten bedeutet. Da nun die Gleichung
\[0=F(\varepsilon)=F(\varphi(\eta))\]
nach dem a. S. 193 oben bewiesenen Satze richtig bleibt, wenn man \(\eta\) durch \(\eta^{p}\), \(\eta^{p^{2}}\), \(\ldots\) \(\eta^{p^{f-1}}\) ersetzt, so besitzt die Gleichung \Go{or-eq-1168-9}{(9)} außer \(\varepsilon\) auch alle Wurzeln, welche aus \(\varepsilon\) dadurch hervorgehen, daß man in den Koeffizienten \(\eta_{i}=\eta^{k_{i}}\) \(\eta\) allgemein durch \(\eta^{p^{r}}\) ersetzt. Da aber durch diese Substitution
\[\eta_{i}=\eta^{k_{i}}\text{ übergeht in }\eta^{p^{r}\cdot k_{i}}=\eta_{i}^{p^{r}},\]
so ergibt sich, daß die Gleichung \Go{or-eq-1168-9}{(9)} den folgenden Zyklus von \(p\)-adischen Wurzeln besitzt:
\[\EqKey{or-eq-1168-10}\begin{array}{llllll}\varepsilon&=\eta_{0}&+\eta_{1}p&+\eta_{2}p^{2}&+\cdots,&\\ \varepsilon_{1}&=\eta_{0}^{p}&+\eta_{1}^{p}p&+\eta_{2}^{p}p^{2}&+\cdots,&\\ \varepsilon_{2}&=\eta_{0}^{p^{2}}&+\eta_{1}^{p^{2}}p&+\eta_{2}^{p^{2}}p^{2}&+\cdots,&\quad (p)\\ \vdots&&&&&\\ \varepsilon_{f-1}&=\eta_{0}^{p^{f-1}}&+\eta_{1}^{p^{f-1}}p&+\eta_{2}^{p^{f-1}}p^{2}&+\cdots.&\end{array} \tag{10}\]
Da ferner die aus diesen Zahlen gebildete Funktion
\[(x-\varepsilon)(x-\varepsilon_{1})\cdots(x-\varepsilon_{f-1})\]
als symmetrische Funktion der konjugierten Einheitswurzeln
\[(\eta, \eta^{p}, \ldots \eta^{p^{f-1}})\]
rationale \(p\)-adische Koeffizienten besitzt und mit der für den Bereich von \(p\) irreduktiblen Funktion \(F(x)\) in \Go{or-eq-1168-9}{(9)} einen gemeinsamen Teiler hat, nämlich den Linearfaktor \(x-\varepsilon\), so muß
\[F(x)=(x-\varepsilon)(x-\varepsilon_{1})\cdots(x-\varepsilon_{f-1}) \tag{11}\]
sein; jene \(f\) \(p\)-adischen Zahlen sind also sämtlich voneinander verschieden und bilden eben den zu \(p\) gehörigen Wurzelzyklus der Gleichung \Go{or-eq-1168-9}{(9)}. Es ergibt sich also der Satz:

Die Wurzeln einer jeden Gleichung \(f^{\text{ten}}\) Grades:
\[F(x)=0\quad (p),\]
deren linke Seite auch modulo \(p\) irreduktibel ist, können allein durch \((p^{f}-1)^{\text{te}}\) Einheitswurzeln vollständig dargestellt werden.

Für den zugehörigen Körper \(K(\varepsilon)\) ist also \(p\) selbst eine Primzahl, und der Körper \(K(p,\varepsilon)\) ist mit dem Koeffizientenkörper \(K(p,\eta)\) identisch.

\NFolio{HN08}{195}In Zukunft will ich die zu:
\[\varepsilon=\eta_{0}+\eta_{1}p+\eta_{2}p^{2}+\cdots\]
konjugierten Reihen \Go{or-eq-1168-10}{(10)}
\[\eta_{0}^{p^{k}}+\eta_{1}^{p^{k}}p+\eta_{2}^{p^{k}}p^{2}+\cdots\quad (k=1,2,\cdots f-1),\]
welche aus \(\varepsilon\) dadurch hervorgehen, daß man jeden der Koeffizienten \(\eta_{i}\) durch seine \(p^{k\text{-te}}\) Potenz ersetzt, mitunter durch \(\varepsilon^{(p^{k})}\) bezeichnen. Dann besitzt also die Gleichung \Go{or-eq-1168-9}{(9)} die folgenden \(f\) konjugierten Wurzeln:
\[\varepsilon, \varepsilon^{(p)}, \varepsilon^{(p^{2})}, \ldots \varepsilon^{(p^{f-1})}, \tag{12}\]
und es ist stets \(\varepsilon^{(p^{f})}=\varepsilon\).

Die \(f\) Wurzeln einer solchen Gleichung sind modulo \(p\) betrachtet kongruent den Anfangsgliedern:
\[\EqKey{or-eq-1172-13}\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{f-1}} \tag{13}\]
der Reihen \Go{or-eq-1168-10}{(10)}, und zwar paßt hier \(\eta_{0}\) zum Exponenten \(f\) selbst und nicht zu einem Teiler von \(f\), weil anderenfalles zwei unter den Zahlen \Go{or-eq-1172-13}{(13)} modulo \(p\) kongruent wären, was mit der Irreduktibilität von \(F(x)\) modulo \(p\) im Widerspruch stehen würde. Hieraus folgt nach S. 190 oben, daß der nullte Näherungswert der Grundgleichung:
\[F^{(0)}(x)\equiv(x-\eta_{0})(x-\eta_{0}^{p})\cdots(x-\eta_{0}^{p^{f-1}}) \ModB{\mon{p}}, \tag{13a}\]
d. h. modulo \(p\) kongruent einem der irreduktiblen Faktoren \(f^{\text{ten}}\) Grades ist, in welche die Funktion \(x^{p^{f}}-x\) modulo \(p\) zerfällt; und da nur vorausgesetzt war, daß \(F^{(0)}(x)\) irgend eine modulo \(p\) irreduktible Funktion \(f^{\text{ten}}\) Grades sein sollte, so folgt, daß \(x^{p^{f}}-x\) modulo \(p\) betrachtet durch \Sp{alle} für diesen Modul irreduktiblen Funktionen vom \(f^{\text{ten}}\) Grade teilbar ist. Ist aber ferner \(f_{0}\) irgend ein Teiler von \(f=f_{0}\overline{f}_{1}\), und
\[\overline{g}(x)=x^{f_{0}}+g_{1}x^{f_{0}-1}+\cdots+g_{f_{0}}\]
irgend eine modulo \(p\) irreduktible Funktion des \(f_{0}^{\text{ten}}\) Grades, so ist aus demselben Grunde \(\overline{g}(x)\) modulo \(p\) betrachtet ein einfacher Teiler von \(x^{p^{f_{0}}}-x\); und da \(x^{p^{f}}-x\) wiederum durch \(x^{p^{f_{0}}}-x\) teilbar ist, weil ja \((p^{f_{0}}-1)\) ein Teiler von \(p^{f}-1\), also jede \((p^{f_{0}}-1)^{\text{te}}\) Wurzel der Einheit auch eine \((p^{f}-1)^{\text{te}}\) Einheitswurzel ist, so folgt, daß \(\overline{g}(x)\) modulo \(p\) betrachtet auch ein einfacher Teiler von \(x^{p^{f}}-x\) ist. Da endlich \(x^{p^{f}}-x\) modulo \(p\) betrachtet nach dem a. S. 192 unten bewiesenen Satze auch keine anderen irreduktiblen Faktoren enthält, als solche, deren Grad gleich \(f\) oder gleich einem Teiler von \(f\) ist, so ergibt sich der folgende merkwürdige Satz:

\NFolio{HN08}{196}Die Funktion \(x^{p^{f}}-x\) ist modulo \(p\) kongruent dem Produkte aller und nur der modulo \(p\) irreduktiblen ganzzahligen Funktionen, deren Grad gleich \(f\) oder gleich einem Teiler von \(f\) ist.

So besteht z. B. für \(f=1\) die Zerlegung:
\[x^{p}-x\equiv x(x-1)\cdots(x-\overline{p-1}) \Mod{p},\]
und die rechts stehenden Linearfaktoren sind ja in der Tat alle modulo \(p\) inkongruenten Funktionen ersten Grades. Ferner ist für \(f=2\), \(p=2\):
\[x^{2^{2}}-x=x^{4}-x\equiv(x^{2}+x+1)(x+1)x \Mod{2},\]
d. h. \(x^{2}+x+1\) ist die einzige modulo 2 irreduktible Funktion zweiten Grades. Für \(f=3\), \(p=2\) ergibt sich leicht:
\[x^{2^{3}}-x=x^{8}-x\equiv(x^{3}+x^{2}+1)(x^{3}+x+1)(x+1)x \ModB{\mon{2}}.\]
Endlich erhält man für \(f=4\), \(p=2\) die Zerlegung:
\[\begin{gathered}x^{2^{4}}-x=x^{16}-x\equiv(x^{4}+x^{3}+x^{2}+x+1)(x^{4}+x^{3}+1)(x^{4}+x+1)\\ (x^{2}+x+1)(x+1)x \Mod{2},\end{gathered}\]
und die sechs rechts stehenden Faktoren sind die einzigen modulo 2 inkongruenten irreduktiblen Funktionen vierten, zweiten und ersten Grades.

\Head{\SecKey{B8-s5}\HeadMark{B8-h1175}{§ 5. Die für den Bereich von p äquivalenten Primzahlen π von K(α)}§ 5. Die für den Bereich von \(\mathfrak{p}\) äquivalenten Primzahlen \(\pi\) von \(K(\alpha)\).}
Die soeben durchgeführten Betrachtungen zeigen, daß der Körper \(K(\eta)\) der \((p^{f}-1)^{\text{ten}}\) Wurzeln der Einheit nebst den zu ihm gehörigen \(p\)-adischen Zahlen:
\[\varepsilon=\eta_{0}+\eta_{1}p+\cdots\]
genügt, um alle auch modulo \(p\) irreduktiblen Gleichungen für den Bereich von \(p\) zu lösen, deren Grad gleich \(f\) oder gleich einem Teiler von \(f\) ist. Aber auch für die Untersuchung eines algebraischen Körpers \(K(\alpha)\) vom \(n^{\text{ten}}\) Grade in bezug auf einen beliebigen Primteiler \(\mathfrak{p}\) von \(p\) von der \(e^{\text{ten}}\) Ordnung und vom \(f^{\text{ten}}\) Grade ist jener Koeffizientenkörper \(K(\eta)\) von fundamentaler Bedeutung.

Ich beweise jetzt nämlich, daß jede zu \(\mathfrak{p}\) gehörige Primzahl \(\pi\) für den Bereich von \(\mathfrak{p}\) einer irreduktiblen Eisensteinschen Gleichung \(e^{\text{ten}}\) Grades
\[\EqKey{or-eq-1177-1}\psi(\pi)=\pi^{e}+pc_{e-1}\pi^{e-1}+\cdots+pc_{0}=0\quad (\mathfrak{p}) \tag{1}\]
genügt, deren Koeffizienten \(c_{i}\) ganze \(p\)-adische Zahlen des Koeffizientenkörpers \(K(\eta)\) sind, und deren letzter Koeffizient \(c_{0}\) durch \(p\) nicht mehr teilbar ist.

\NFolio{HN08}{197}Dies folgt unmittelbar daraus, daß \(\pi^{e}=p\varepsilon\) für den Bereich von \(\mathfrak{p}\) gleich einer genau durch \(p\) teilbaren Zahl von \(K(\alpha)\) ist, daß also für \(\pi\) eine Gleichung
\[\pi^{e}=p(\eta_{0}+\eta_{1}\pi+\cdots+\eta_{e-1}\pi^{e-1}+p\varepsilon_{1})\quad (\mathfrak{p}) \tag{2}\]
besteht, in welcher alle Koeffizienten \(\eta_{i}\) Einheitswurzeln bedeuten, und wo \(\eta_{0}\gtrless 0\) ist; hier wird eben das Aggregat aller auf \(\eta_{e-1}\pi^{e-1}\) folgenden Glieder, welche ja alle \(p\) enthalten, durch \(p\varepsilon_{1}\) bezeichnet. Schreibt man nun wieder \(\varepsilon_{1}\) in derselben Form
\[\varepsilon_{1}=\eta_{0}'+\eta_{1}'\pi+\cdots+\eta_{e-1}'\pi^{e-1}+p\varepsilon_{2}\]
und fährt so fort, so erhält man eine Reihe von Gleichungen:
\[\begin{array}{rl}\pi^{e}=&p\eta_{e-1}\pi^{e-1}+p\eta_{e-2}\pi^{e-2}+\cdots+p\eta_{0}+p^{2}\varepsilon_{1},\\ p^{2}\varepsilon_{1}=&p^{2}\eta_{e-1}'\pi^{e-1}+p^{2}\eta_{e-2}'\pi^{e-2}+\cdots+p^{2}\eta_{0}'+p^{3}\varepsilon_{2},\\ p^{3}\varepsilon_{2}=&p^{3}\eta_{e-1}''\pi^{e-1}+p^{3}\eta_{e-2}''\pi^{e-2}+\cdots+p^{3}\eta_{0}''+p^{4}\varepsilon_{3},\\ \hdotsfor{2}\end{array} \tag{3}\]
Addiert man diese Gleichungen, läßt dann die links und rechts stehenden Glieder \(p^{i}\varepsilon_{i-1}\) fort, und bezeichnet die dann sich ergebenden Koeffizienten von \(\pi^{e-1}\), \(\pi^{e-2}\), \(\ldots\) \(1\), welche ja offenbar sämtlich \(p\)-adische Zahlen von \(K(\eta)\) und Multipla von \(p\) sind, bzw. durch \(-pc_{e-1}\), \(-pc_{e-2}\), \(\cdots\) \(-pc_{0}\), so ergibt sich für \(\pi\) in der Tat die obige Gleichung \Go{or-eq-1177-1}{(1)}. In ihr ist das letzte Glied
\[pc_{0}=-p(\eta_{0}+\eta_{0}'p+\cdots)\]
eine \Sp{genau} durch \(p\) teilbare \(p\)-adische Zahl von \(K(\eta)\), da das Anfangsglied \(\eta_{0}\) sicher eine Einheit ist.

Die Gleichung \Go{or-eq-1177-1}{(1)} für \(\pi\) ist für den Bereich der \(p\)-adischen Zahlen von \(K(\eta)\) irreduktibel, da ihre linke Seite eine Eisensteinsche Funktion ist und ihr konstantes Glied nur die erste Potenz von \(p\) als Teiler besitzt. (S. S. 76 oben).

Umgekehrt wird durch jede Eisensteinsche Gleichung
\[\EqKey{or-eq-1180-4}\psi(x)=x^{e}+pc_{e-1}x^{e-1}+\cdots+pc_{0}=0\quad (p), \tag{4}\]
deren Koeffizienten \(c_{i}\) ganze Zahlen eines beliebigen Koeffizientenkörpers \(K(\eta)\) sind, und deren konstantes Glied \(pc_{0}\) nur durch die erste Potenz von \(p\) teilbar ist, stets eine \(e^{\text{te}}\) Wurzel aus \(p\) definiert; denn setzt man \(x=p^{\frac{1}{e}}\varepsilon\) in \(\psi(x)\) ein und dividiert die linke Seite durch \(p\), so findet man, daß die algebraische Größe \(\varepsilon\) der Gleichung:
\[\EqKey{or-eq-1180-4a}\varepsilon^{e}+p^{\frac{e-1}{e}}c_{e-1}\varepsilon^{e-1}+p^{\frac{e-2}{e}}c_{e-2}\varepsilon^{e-2}+\cdots+p^{\frac{1}{e}}c_{1}\varepsilon+c_{0}=0\quad (p) \tag{4a}\]
genügt, d. h. \(\varepsilon\) ist wirklich eine algebraische Einheit modulo \(p\), da alle Gleichungskoeffizienten in \Go{or-eq-1180-4a}{(4a)} ganze algebraische Zahlen sind, \NFolio{HN08}{198}und das konstante Glied \(c_{0}\) eine Einheit ist. Wählt man in der Gleichung \Go{or-eq-1180-4}{(4)} für \(x\) \Sp{irgend eine} genau durch \(\mathfrak{p}\sim p^{\frac{1}{e}}\) teilbare Zahl, so ist jedes Glied \(p^{k}\eta_{i}^{(k)}x^{i}\) von \(\psi(x)\) genau durch die Potenz \(\mathfrak{p}^{ke+i}\sim p^{k+\frac{i}{e}}\) von \(\mathfrak{p}\) teilbar, deren Exponent \Sp{die Ordnungszahl dieses Gliedes} heißen soll. Alle diese Ordnungszahlen sind voneinander verschieden mit Ausnahme der beiden Glieder \(x^{e}\) und des Anfangsgliedes \(pc_{0}^{(0)}\) von \(pc_{0}\), welche beide die niedrigste Ordnungszahl \(e\) besitzen.

Unter einem Näherungswerte der \((\varrho^{(0)})^{\text{ten}}\) Ordnung von \(\psi(x)\) verstehe ich die Funktion \(\psi_{0}(x)\), welche aus allen Gliedern von \(\psi(x)\) besteht, deren Ordnungszahlen gleich oder kleiner als \(\varrho^{(0)}\) sind, so daß also für jedes \(x\sim p^{\frac{1}{e}}\)
\[\EqKey{or-eq-1181-5}\psi(x)\equiv\psi_{0}(x) \ModB{\mon{\mathfrak{p}^{\varrho^{(0)}+1}}} \tag{5}\]
ist.

Auch hier will ich nun die Wurzeln der irreduktiblen Gleichung \Go{or-eq-1177-1}{(1)} mit \(p\)-adischen Koeffizienten von \(K(\eta)\) dadurch mit jeder vorgegebenen Genauigkeit berechnen, daß ich an ihrer Stelle eine Näherungsgleichung:
\[\EqKey{or-eq-1182-6}\psi_{0}(x)=x^{e}+pc_{e-1}^{(0)}x^{e-1}+\cdots+pc_{1}^{(0)}x+pc_{0}^{(0)}=0 \tag{6}\]
betrachte, deren linke Seite ein Näherungswert von \(\psi(x)\) von einer gleich anzugebenden genügend hohen Ordnung \(\varrho^{(0)}\) ist. Ich benutze dazu die a. S. 72 flgde. auseinandergesetzte Newtonsche Annäherungsmethode für \(p\)-adische Gleichungen. Der dort geführte Beweis bezog sich zwar zunächst nur auf Gleichungen mit \Sp{rationalen} \(p\)-adischen Zahlkoeffizienten und ebensolchen Wurzeln, aber ein Blick auf ihn läßt erkennen, daß er ohne jede Änderung auch für den hier betrachteten Fall anwendbar ist, wo die Koeffizienten und Wurzeln \Sp{algebraische} \(p\)-adische Zahlen des Körpers \(K(\alpha)\) sind; nur tritt hier natürlich an die Stelle der Primzahl \(p\) der zu \(K(\alpha)\) gehörige Primdivisor \(\mathfrak{p}\).

Um nun die Newtonsche Näherungsmethode auf die Gleichung \Go{or-eq-1177-1}{(1)} anzuwenden, definiere ich den ersten Näherungswert \(\pi_{0}\) von \(\pi\) als eine Wurzel der algebraischen Gleichung \Go{or-eq-1182-6}{(6)}. Dann besteht also für ein variables \(x\sim p^{\frac{1}{e}}\) die Kongruenz \Go{or-eq-1181-5}{(5)}. Ich wähle nun zunächst \(\varrho^{(0)}\geqq e\); dann ist auch in \(\psi_{0}(x)\) das Endglied \(pc_{0}^{(0)}\) von Null verschieden und genau durch \(p\sim\mathfrak{p}^{e}\) teilbar; also ist auch \(\psi_{0}(x)\) in \Go{or-eq-1182-6}{(6)} eine Eisensteinsche Funktion, und der durch die Näherungsgleichung \Go{or-eq-1182-6}{(6)} definierte Näherungswert \(\pi_{0}\) von \(\pi\) ist sicher ebenfalls äquivalent \(p^{\frac{1}{e}}\). Setzt \NFolio{HN08}{199}man ferner in der Kongruenz \Go{or-eq-1181-5}{(5)} \(x=\pi_{0}\), wodurch die rechte Seite verschwindet, so wird sicher:
\[\psi(\pi_{0})\equiv 0 \ModB{\mon{\mathfrak{p}^{\varrho^{(0)}+1}}}. \tag{6a}\]

Ich will nun die noch zur Verfügung stehende Zahl \(\varrho^{(0)}\) so groß wählen daß das Newtonsche Annäherungsverfahren anwendbar wird. Zu diesem Zwecke bilde ich nach der a. S. 72 unten gegebenen Vorschrift die Ableitungen:
\[\psi'(x), \frac{\psi''(x)}{2!}, \frac{\psi'''(x)}{3!}, \cdots \frac{\psi^{(e)}(x)}{e!}, \tag{7}\]
setze in ihnen \(x=\pi_{0}\sim p^{\frac{1}{e}}\) und bestimme ihre Ordnungszahlen
\[\EqKey{or-eq-1184-7a}\varrho', \varrho'', \varrho''', \ldots \varrho^{(e)}. \tag{7a}\]
Diese Ordnungszahlen können hier sehr leicht gefunden werden. Es ist nämlich:
\[\begin{aligned}\psi'(\pi_{0})&=e\pi_{0}^{e-1}+(e-1)pc_{e-1}\pi_{0}^{e-2}+\cdots+pc_{1},\\ \frac{\psi''(\pi_{0})}{1\cdot 2}&=e_{2}\pi_{0}^{e-2}+(e-1)_{2}pc_{e-1}\pi_{0}^{e-3}+\cdots+pc_{2},\\ \vdots\\ \frac{\psi^{(e)}(\pi_{0})}{e!}&=1,\end{aligned} \tag{7b}\]
wo allgemein \(r_{k}\) den \(k^{\text{ten}}\) Binomialkoeffizienten von \(r\) bedeutet.

Alle rechtsstehenden Summen sind so beschaffen, daß keine zwei Summanden einer und derselben Zahl \(\frac{\psi^{(i)}(\pi_{0})}{i!}\) die gleiche Ordnungszahl haben, da alle diese Ableitungen ganze Funktionen von \(\pi_{0}\sim p^{\frac{1}{e}}\) von niedrigerem als dem \(e^{\text{ten}}\) Grade sind, deren Koeffizienten nur \Sp{ganzzahlige} Potenzen von \(p\) enthalten. Niemals können sich also in einer solchen Summe zwei Summanden aufheben, da sie alle mit verschiedenen Potenzen von \(p^{\frac{1}{e}}\) beginnen. Jede dieser \(e\) Zahlen \(\frac{\psi^{(i)}(\pi_{0})}{i!}\) besitzt also in bezug auf den Primteiler \(\mathfrak{p}\sim p^{\frac{1}{e}}\) die Ordnungszahl \(\varrho^{(i)}\) ihres niedrigsten Gliedes; diese ist mithin sehr leicht festzustellen. Ferner folgt aus derselben Überlegung, daß die Ordnungszahlen \(\varrho'\), \(\varrho''\), \(\ldots\) \(\varrho^{(e)}\) ungeändert bleiben, wenn man den ersten Näherungswert \(\pi_{0}\) durch einen folgenden \(\pi_{0}'\) ersetzt, da ja auch dieser äquivalent \(p^{\frac{1}{e}}\) ist. Speziell ist die letzte Ordnungszahl \(\varrho^{(e)}\) offenbar gleich Null, während für alle übrigen Ordnungszahlen \(\varrho^{(i)}\) die Ungleichungen:
\[\EqKey{or-eq-1185-8}\varrho^{(i)}\geqq e-i\quad (i=1,2,\cdots e-1) \tag{8}\] \NFolio{HN08}{200}erfüllt sind, da ja allgemein das Anfangsglied \(e_{i}\pi_{0}^{e-i}\) von \(\frac{\psi^{(i)}(\pi_{0})}{i!}\) mindestens durch \(\mathfrak{p}^{e-i}\), alle anderen Glieder aber mindestens durch \(p\sim\mathfrak{p}^{e}\) teilbar sind.

Ich wähle nun als Ordnungszahl \(\varrho^{(0)}\) des Näherungswertes \(\psi_{0}(x)\) von \(\psi(x)\) die kleinste ganze Zahl, welche die beiden Bedingungen erfüllt:
\[\EqKey{or-eq-1186-9}\varrho^{(0)}\geqq e, \tag{9}\]
\[\EqKey{or-eq-1186-10}\varrho^{(0)}+1>\operatorname{Max}\left(\frac{2\varrho'-\varrho''}{1}, \frac{3\varrho'-\varrho'''}{2}, \cdots \frac{e\varrho'-\varrho^{(e)}}{e-1}\right). \tag{10}\]
Dann folgt aus der ersten Bedingung, daß der Näherungswert \(\pi_{0}\sim p^{\frac{1}{e}}\) ist, und aus der zweiten, nach \Go{or-eq-1184-7a}{(7a)} a. S. 73, (wobei zu beachten ist, daß hier \(\varrho^{(0)}+1\) an die Stelle von \(\varrho\) getreten ist), daß die Anwendung des Newton'schen Verfahrens einen \Sp{genaueren} Näherungswert
\[\pi_{0}'=\pi_{0}+h\]
liefert, wo
\[h=-\frac{\psi_{0}(\pi_{0})}{\psi_{0}'(\pi_{0})}\Sic{141}\]
mindestens die Ordnungszahl \(\varrho^{(0)}+1-\varrho'\) hat, und diese ist sicher größer als 1, also mindestens gleich 2. In der Tat liefert ja die letzte Bedingung von \Go{or-eq-1186-10}{(10)} unter Berücksichtigung von \Go{or-eq-1185-8}{(8)} die Ungleichung:
\[\varrho^{(0)}+1>\frac{e\varrho'}{e-1},\text{ also }\varrho^{(0)}+1-\varrho'>\frac{\varrho'}{e-1}\geqq 1.\]
Die Fortsetzung dieses Verfahrens liefert also für \(\pi\) eine Entwicklung von der Form:
\[\pi=\pi_{0}+\eta_{2}\pi_{0}^{2}+\eta_{3}\pi_{0}^{3}+\cdots\quad (\mathfrak{p}),\]
und die Auflösung dieser Gleichung nach \(\pi_{0}\) eine Darstellung:
\[\pi_{0}=\pi+\overline{\eta}_{2}\pi^{2}+\overline{\eta}_{3}\pi^{3}+\cdots\quad (\mathfrak{p}),\]
von \(\pi_{0}\) durch \(\pi\), in welcher \(\overline{\eta}_{2}\), \(\overline{\eta}_{3}\), \(\ldots\) wohlbestimmte \((p^{f}-1)^{\text{te}}\) Wurzeln der Einheit oder Null sind; also ist die durch die Gleichung \(\psi_{0}(x)=0\) definierte \Sp{gewöhnliche} algebraische Zahl \(\pi_{0}\) in der Tat eine zu \(\pi\) äquivalente Primzahl des Körpers \(K(p,\alpha)\). Den so gewonnenen wichtigen Satz spreche ich in der folgenden Form aus:

Ist
\[\EqKey{or-eq-1187-11}\psi(x)=0\quad (\mathfrak{p}) \tag{11}\]
die Gleichung, welcher irgend eine Primzahl des Körpers \(K(\alpha)\) genügt, und besitzen die \(e\) Zahlen:
\[\frac{\psi'(\pi)}{1}, \frac{\psi''(\pi)}{2!}, \cdots \frac{\psi^{(e)}(\pi)}{e!} \tag{11a}\] \NFolio{HN08}{201}bzw. die Ordnungszahlen \(\varrho'\), \(\varrho''\), \(\ldots\) \(\varrho^{(e)}\), so kann man an Stelle der Gleichung \Go{or-eq-1187-11}{(11)} ihren \(\varrho^{(0)\text{-ten}}\) Näherungswert
\[\psi^{(0)}(x)=0 \tag{11b}\]
zur Definition der Primzahl jenes Bereiches benutzen, wenn die Ordnungszahl \(\varrho^{(0)}\) die kleinste ganze Zahl ist, für welche
\[\EqKey{or-eq-1187-11c}\varrho^{(0)}+1>\operatorname{Max}\left(\frac{2\varrho'-\varrho''}{1}, \frac{3\varrho'-\varrho'''}{2}, \cdots \frac{e\varrho'-\varrho^{(e)}}{e-1}\right) \tag{11c}\]
ist.

In diesem Satze konnte die erste Bedingung \(\varrho^{(0)}\geqq e\) in \Go{or-eq-1186-9}{(9)} fortgelassen werden, da sie in der zweiten enthalten ist; in der Tat folgt sie aus
\[\varrho^{(0)}+1>\frac{e\varrho'-\varrho^{(e)}}{e-1},\]
da \(\varrho^{(e)}=0\), \(\varrho'\geqq e-1\) ist.

\Head{\SecKey{B8-s6}\HeadMark{B8-h1189}{§ 6. Die einfachsten Gleichungen für die Primzahlen π innerhalb des Koeffizientenkörpers K(η)}§ 6. Die einfachsten Gleichungen für die Primzahlen \(\pi\) innerhalb des Koeffizientenkörpers \(K(\eta)\).}
Im allgemeinen wird nun die Gleichung:
\[\psi_{0}(x)=x^{e}+pc_{e-1}^{(0)}x^{e-1}+\cdots+pc_{0}^{(0)}=0,\]
welche wir zur Definition der Primzahl \(\pi_{0}\) wählen können, ganz außerordentlich einfach; sie reduziert sich nämlich auf eine reine Gleichung:
\[x^{e}-p\eta_{0}=0, \tag{1}\]
wo \(\eta_{0}\) eine von der Natur des betreffenden Primteilers abhängige \((p^{f}-1)^{\text{te}}\) Einheitswurzel ist. Und zwar ist diese äußerste Vereinfachung der Gleichung für \(\pi_{0}\) nur in dem ganz singulären Falle nicht möglich, wenn \(e\), d. h. die Ordnung des Primteilers \(\mathfrak{p}\) durch die Primzahl \(p\) selbst teilbar ist. Da \(ef=\lambda\leqq n\) ist, so kann dieser Ausnahmefall überhaupt nur für sehr wenige Primzahlen vorkommen, welche kleiner als der Grad der Grundgleichung sind. Aber gerade diese ganz singulären Fälle zeigten bisher bei der Untersuchung Anomalieen, welche mit Hilfe der früheren Theorieen nicht zu beseitigen waren, während bei dem hier befolgten Verfahren niemals eine Ausnahme für die später abzuleitenden Resultate vorkommen wird.

Von der größten Wichtigkeit ist aber der zunächst zu betrachtende Normalfall, daß \(e\) durch \(p\) nicht teilbar ist. Es sei in der Gleichung für \(\pi\):
\[\psi(x)=x^{e}+pc_{e-1}x^{e-1}+\cdots+pc_{0}=0\]
\(e\) kein Multiplum von \(p\); dann ist zunächst die Ordnungszahl \(\varrho'\) der ersten Ableitung:
\NFolio{HN08}{202}\[\psi'(\pi)=e\pi^{e-1}+pc_{e-1}(e-1)\pi^{e-2}+\cdots+pc_1\]
genau gleich \(e-1\), da das erste Glied diese Ordnungszahl hat und alle folgenden mindestens durch \(p\sim\mathfrak{p}^{e}\) teilbar sind. Genau ebenso folgt allgemein, daß die Ordnungszahl \(\varrho^{(i)}\) von
\[\frac{\psi^{(i)}(\pi)}{i!}=e_i\pi^{e-i}+pc_{e-1}(e-1)_i\pi^{e-i-1}+\cdots\]
gleich oder größer als \(e-i\) ist.

Also ist in diesem Falle allgemein:
\[\frac{i\varrho'-\varrho^{(i)}}{i-1}\leqq\frac{i(e-1)-(e-i)}{i-1}=e.\]
Wählt man also für \(\psi_0(x)\) den \(e^{\text{ten}}\) Näherungswert von \(\psi(x)\), so folgt aus \Go{or-eq-1187-11c}{(11c)} a. vor. S., daß die durch die Gleichung \(\psi_0(x)=0\) definierte Zahl \(\pi_0\) ebenfalls eine Primzahl modulo \(\mathfrak{p}\) für den Bereich von \(K(\alpha)\) ist. Nun sind aber in \(\psi(x)\) alle Koeffizienten außer dem von \(x^{e}\) und dem Anfangsglied von \(pc_0\) von höherer als der \(e^{\text{ten}}\) Ordnung; bezeichnet man also dieses letztere Glied mit \(-p\eta_0\), wo \(\eta_0\) eine eindeutig bestimmte \((p^{f}-1)^{\text{te}}\) Einheitswurzel ist, so genügt in diesem Falle wirklich die Entwicklungszahl \(\pi_0\) der reinen Gleichung:
\[\pi_0^{e}-p\eta_0=0\quad (p)\]
w. z. b. w.

Auch die \((p^{f}-1)^{\text{te}}\) Einheitswurzel \(\eta_0\), welche in dieser reinen Gleichung als Koeffizient von \(p\) auftritt, kann noch wesentlich reduziert werden. Es sei \(\eta\) eine primitive \((p^{f}-1)^{\text{te}}\) Einheitswurzel und
\[\eta_0=\eta^{k_0}.\]
Ersetzt man dann \(\pi_0\) durch die äquivalente Primzahl:
\[\overline{\pi}=\eta^{k}\pi_0,\]
so genügt \(\overline{\pi}\) offenbar der reinen Gleichung:
\[\EqKey{or-eq-1193-2}\overline{\pi}^{e}=\eta^{k_0+ek}p=\eta^{k_0+ek+(p^{f}-1)k'}\cdot p,\tag{2}\]
wo \(k\) und \(k'\) ganz beliebig angenommen werden können, da \(\eta^{(p^{f}-1)k'}\) stets gleich \(1\) ist. Es sei nun
\[e_0=(e,p^{f}-1)\]
der größte gemeinsame Teiler von \(e\) und \((p^{f}-1)\), dann kann man \(k\) und \(k'\) stets so bestimmen, daß \(ek+(p^{f}-1)k'=\mu e_0\) ein beliebiges Multiplum von \(e_0\) wird. Wir können nun diesen Multiplikator \(\mu\) auf eine einzige Art so wählen, daß der Exponent von \(\eta\) in \Go{or-eq-1193-2}{(2)} nicht negativ und kleiner als \(e_0\) wird. Bezeichnen wir diese eindeutig bestimmte Primzahl \(\overline{\pi}\) jetzt durch \(\pi\), so ergibt sich der folgende interessante Satz:

\NFolio{HN08}{203}Ist \(\mathfrak{p}\) ein Primteiler einer reellen Primzahl \(p\) vom Grade \(f\) und der Ordnung \(e\), und ist \(e\) durch \(p\) nicht teilbar, so existiert in dem Körper \(K(\alpha)\) stets eine zu \(\mathfrak{p}\) gehörige Primzahl \(\pi\), welche der reinen Gleichung:
\[\EqKey{or-eq-1194-3}\pi^{e}=\eta^{k_0}p\tag{3}\]
genügt; hier bedeutet \(\eta\) eine primitive \((p^{f}-1)^{\text{te}}\) Einheitswurzel, ferner \(k_0\) eine der Zahlen \((0,\penalty300 1,\penalty300 2,\penalty300 \ldots e_0-1)\), und endlich ist:
\[e_0=(e,p^{f}-1).\tag{3a}\]

Im wesentlichen ist also \(\pi\) gleich \(p^{\frac{1}{e}}\), aber im allgemeinen tritt eben noch jene Einheitswurzel \(\eta^{k_0}\) hinzu, welche durch eine veränderte Wahl von \(\pi\), wie wir sehen, nicht fortzuschaffen ist. Nur dann wird jene Einheit immer fehlen, wenn \(e\) und \((p^{f}-1)\) teilerfremd, wenn also \(e_0=1\) ist. Die Anzahl der in diesem Sinne nicht aufeinander reduzierbaren Körper \(K(p,\alpha)\) ist also gleich dem größten gemeinsamen Teiler von \(e\) und \(p^{f}-1\), falls \(e\) durch \(p\) nicht teilbar ist.

Ich betrachte jetzt den allgemeinsten Fall, daß die Ordnung \(e\) des Primteilers \(\mathfrak{p}\) durch eine beliebig hohe Potenz von \(p\) teilbar ist; es sei:
\[e=p^{s}e_0.\tag{4}\]
Dann zeige ich, daß man die Gleichung des \((p^{s}e_0)^{\text{ten}}\) Grades für \(\pi\) auf die Auflösung einer \Sp{reinen} Gleichung des Grades \(e_0\) in dem Körper \(K(\eta)\) und einer Gleichung vom \((p^{s})^{\text{ten}}\) Grade reduzieren kann. Zu diesem Zwecke betrachte ich neben der Primzahl \(\pi\) ihre \((p^{s})^{\text{te}}\) Potenz:
\[\pi^{p^{s}}=\Pi.\tag{5}\]
Führt man dann in die Gleichung für \(\pi\):
\[\EqKey{or-eq-1196-6}\psi(\pi)=\pi^{e}+pc_{e-1}\pi^{e-1}+\cdots+pc_0=0\tag{6}\]
diese Primzahlpotenz \(\Pi\) ein, so läßt sich jede in ihr auftretende Potenz von \(\pi\) in der Form schreiben:
\[\pi^{k}=\pi^{p^{s}k_0+l_0}=\Pi^{k_0}\pi^{l_0},\]
wo \(k_0\leqq e_0\), \(l_0<p^{s}\) ist. Ordnet man die so sich ergebende Gleichung nach Potenzen von \(\Pi\), so erhält man für \(\Pi\) eine Gleichung:
\[\Psi(\Pi)=\Pi^{e_0}+pC_{e_0-1}\Pi^{e_0-1}+\cdots+pC_1\Pi+pC_0=0,\tag{6a}\]
wo die Koeffizienten \(C_i\) offenbar die folgende Form haben:
\[C_i=c_0^{(i)}+c_1^{(i)}\pi+\cdots+c_{p^{s}-1}^{(i)}\pi^{p^{s}-1},\tag{6b}\] \NFolio{HN08}{204}und wo \(C_0\) wieder eine Einheit ist, da ihr Anfangsglied gleich \(c_0\) in der Gleichung \Go{or-eq-1196-6}{(6)} für \(\pi\) ist. Also genügt \(\Pi=\pi^{p^{s}}\) zunächst der Eisensteinschen Gleichung vom Grade \(e_0\):
\[\Psi(X)=X^{e_0}+pC_{e_0-1}X^{e_0-1}+\cdots+pC_0=0,\tag{6c}\]
deren sämtliche Koeffizienten \(C_i\) ganze algebraische Zahlen des Körpers \(K(\varepsilon,\pi)\) sind, und in deren letztem Gliede \(C_0\) eine Einheit modulo \(\mathfrak{p}\) ist.

Ich führe nun zur Auflösung dieser Gleichung eine Wurzel \(\Pi_0\) der Näherungsgleichung:
\[\Psi^{(0)}(X)=X^{e_0}+pc_0^{(0)}=0\tag{7}\]
ein, wo \(c_0^{(0)}\) den nullten Näherungswert von \(C_0\), also das Anfangsglied von \(c_0\) in \(\psi(x)\) bedeutet. Dann ist auch \(\Pi_0\sim\Pi\sim p^{\frac{1}{e_0}}\), und man zeigt genau wie vorher, daß man durch das Newtonsche Näherungsverfahren \(\Pi\) in der Form
\[\EqKey{or-eq-1197-8}\Pi=\Pi_0(1+\eta'\pi+\eta''\pi^{2}+\cdots)\quad (\mathfrak{p}),\tag{8}\]
also auch umgekehrt
\[\begin{aligned}\Pi_0&=\Pi(1+\eta_1\pi+\eta_2\pi^{2}+\cdots)\\&=\pi^{p^{s}}(1+\eta_1\pi+\cdots)\quad (\mathfrak{p})\end{aligned}\tag{8a}\]
darstellen kann, wo \(\eta_1\), \(\eta_2\), \(\ldots\) wohlbestimmte \((p^{f}-1)^{\text{te}}\) Einheitswurzeln bedeuten.

Daß das Newtonsche Näherungsverfahren in diesem Falle anwendbar ist, erkennt man sofort: Von den sukzessiven Ableitungen:
\[\begin{array}{rl}\Psi'(\Pi_0)=&e_0\Pi_0^{e_0-1}+p(e_0-1)C_{e_0-1}\Pi_0^{e_0-2}+\cdots+pC_1,\\ \frac{\Psi''(\Pi_0)}{1\cdot 2}=&(e_0)_2\Pi_0^{e_0-2}+p(e_0-1)_2C_{e_0-1}\Pi_0^{e_0-3}+\cdots+pC_2\\ \hdotsfor{2}\end{array}\tag{9}\]
ist nämlich die erste, da \(e_0\) \(p\) nicht enthält, genau durch \(\Pi_0^{e_0-1}\) teilbar, während von den späteren allgemein \(\frac{\Psi^{(i)}(\Pi_0)}{i!}\) mindestens \(\Pi_0^{e_0-i}\) enthält. Da endlich
\[\Psi(\Pi_0)=(\Pi_0^{e_0}+pc_0^{(0)})+pC_{e_0-1}\Pi_0^{e_0-1}+\cdots+pC_1\Pi_0+p(C_0-c_0^{(0)})\tag{9a}\]
offenbar mindestens durch \(p\pi\) teilbar ist, so ergeben sich in diesem Falle für die Ordnungszahlen \(\varrho^{(i)}\) die Werte:
\NFolio{HN08}{205}\[\begin{array}{rcl}\varrho^{(0)}+1&\geqq&e_0p^{s}+1,\\ \varrho'&=&(e_0-1)p^{s},\\ \vdots&&\vdots\\ \varrho^{(i)}&\geqq&(e_0-i)p^{s}\\ \vdots&&\vdots\quad ;\end{array}\tag{10}\]
da somit allgemein: \(\frac{i\varrho'-\varrho^{(i)}}{i-1}\leqq e_0p^{s}\) ist, so ist ersichtlich:
\[\EqKey{or-eq-1198-10a}\varrho^{(0)}+1>\operatorname{Max}\left(\frac{i\varrho'-\varrho^{(i)}}{i-1}\right),\tag{10a}\]
und damit ist die Anwendbarkeit des Newtonschen Approximationsverfahrens erwiesen.

Es sei nun \(\Pi_0\) eine der \(e_0\) Wurzeln der reinen Gleichung:
\[\Pi_0^{e_0}+pc_0^{(0)}=0;\tag{11}\]
dann folgt aus \Go{or-eq-1197-8}{(8)}, daß für \(\pi^{p^{s}}=\Pi\) die folgende Darstellung besteht:
\[\pi^{P}=\Pi_0(1+\eta'\pi+\eta''\pi^{2}+\cdots+\eta^{(P-1)}\pi^{P-1}+\Pi_0\varepsilon_1),\]
wo zur Abkürzung
\[p^{s}=P\tag{12}\]
gesetzt ist, und wo \(\Pi_0\varepsilon_1\) genau wie in \Go{or-eq-1193-2}{(2)} a. S. 197 das Aggregat aller auf \(\eta^{(P-1)}\pi^{P-1}\) folgenden Glieder bezeichnet. Schreibt man nun wieder \(\varepsilon_1\) wie a. a. O. in derselben Form:
\[\eta_1^{(0)}+\eta_1'\pi+\cdots+\eta_1^{(P-1)}\pi^{P-1}+\Pi_0\varepsilon_2\]
und fährt so fort, so erhält man genau die a. a. O. mit \Go{or-eq-1194-3}{(3)} bezeichneten Gleichungen, in welchen nur \(\Pi_0\) an die Stelle von \(p\) getreten ist; aus ihnen ergibt sich also, daß \(\pi\) jetzt einer Eisensteinschen Gleichung von der folgenden Form genügt:
\[\psi_0(\pi)=\pi^{P}+\Pi_0c_{P-1}\pi^{P-1}+\cdots+\Pi_0c_1\pi+\Pi_0c_0=0,\]
in welcher die Koeffizienten \(c_i=\sum\limits_{k}\eta_k^{(i)}\Pi_0^{k-1}\Sic{142}\) ganze \(p\)-adische Zahlen des Körpers \(K(\eta,\Pi_0)\) sind, und wo \(c_0\) eine Einheit modulo \(p\) ist.

Ist also \(e=p^{s}e_0\) durch eine beliebig hohe Potenz von \(p\) teilbar, so genügt jede Primzahl des Bereiches \(K(\alpha)\) einer Eisensteinschen Gleichung des \(P=p^{s\text{-ten}}\) Grades von der Form:
\[\psi_0(x)=x^{P}+\Pi_0c_{P-1}x^{P-1}+\cdots+\Pi_0c_1x+\Pi_0c_0=0,\tag{13}\]
in welcher \(\Pi_0\) eine der \(e_0\) Wurzeln der reinen Gleichung:
\[X^{e_0}=p\eta_0\tag{13a}\]
und \(\eta_0\) eine \((p^{f}-1)^{\text{te}}\) Einheitswurzel bedeutet.

\NFolio{HN08}{206}Nur diese Gleichungen des \(p^{s\text{-ten}}\) Grades sind jetzt also noch nach der im \Go{or-B8-s5}{§ 5} dargelegten Methode zu vereinfachen. Ich betrachte zunächst den einfachsten Fall, daß die Ordnungszahl \(e\) des Primteilers \(\mathfrak{p}\) gleich \(e_0p\) ist, daß also die Gleichung für die algebraische Primzahl \(\pi\) die Form hat:
\[\psi(x)=x^{p}+\Pi_0c_{p-1}x^{p-1}+\cdots+\Pi_0c_kx^{k}+\cdots+\Pi_0c_0=0,\tag{14}\]
wo \(\Pi_0\sim p^{\frac{1}{e_0}}\sim\pi^{p}\) ist. Es sei nun \(\Pi_0c_kx^{k}\) das Glied des niedrigsten positiven Grades, dessen Koeffizient \(c_k\) nicht mehr durch \(\Pi_0\) teilbar ist. Bildet man dann die Ableitungen
\[\begin{array}{rll}\psi'(\pi)&=p\pi^{p-1}+\cdots+\Pi_0c_kk\pi^{k-1}+\cdots+\Pi_0p\Sic{143}c_1,&\\ \hdotsfor{3}\\ \frac{\psi^{(i)}(\pi)}{i!}&=p_i\pi^{p-i}+\cdots+\Pi_0c_kk_i\pi^{k-i}+\cdots,&(i=2,\cdots p-1)\\ \hdotsfor{3}\\ \frac{\psi^{(p)}(\pi)}{p!}&=1,&\end{array}\tag{14a}\]
so beweist man leicht die Richtigkeit der folgenden Behauptungen:

Erstens ist die Ordnungszahl von \(\psi'(\pi)\)
\[\varrho'=p+k-1,\tag{15}\]
weil das Glied \(\Pi_0c_k\cdot k\pi^{k-1}\) genau durch \(\mathfrak{p}^{p+k-1}\) teilbar ist, während alle vorhergehenden Glieder eine höhere Potenz von \(\mathfrak{p}\) enthalten und alle folgenden sogar mindestens durch \(\Pi_0^{2}\sim\mathfrak{p}^{2p}\) teilbar sind.

Zweitens ist allgemein für die Ordnungszahlen \(\varrho^{(i)}\) aller Ableitungen \(\frac{\psi^{(i)}(\pi)}{i!}\) bei \(i=2,3,\cdots p-1\):
\[\varrho^{(i)}\geqq p+k-i,\tag{15a}\]
da in dem mit \(\Pi_0\pi^{k-i}\) multiplizierten Element niedrigster Ordnung der Binomialkoeffizient \(k_i\) nur dann durch \(p\) teilbar ist, wenn er gleich Null, wenn also \(i>k\) ist; ist dies aber der Fall, so tritt an die Stelle dieses Gliedes ein anderes \(\Pi_0c_{k'}\pi^{k'-i}\) von kleinster Ordnung, für welches \(k'>k\) ist, während alle vorhergehenden und folgenden Glieder wieder höhere Ordnungszahlen haben.

Drittens ist für die \(p^{\text{te}}\) Ableitung offenbar:
\[\varrho^{(p)}=0.\tag{15b}\]
Also ist in diesem Falle
\[\begin{array}{ll}\frac{i\varrho'-\varrho^{(i)}}{i-1}\leqq p+k,&(i=2,3,\cdots p-1)\\ \frac{p\varrho'-\varrho^{(p)}}{p-1}=\frac{p}{p-1}\varrho'=p+k+\frac{k}{p-1}.&\end{array}\tag{15c}\] \NFolio{HN08}{207}In diesem Falle muß also für die Ordnungszahl \(\varrho^{(0)}\) des Näherungswertes die kleinste ganze Zahl gewählt werden, für welche:
\[\EqKey{or-eq-1204-15d}\varrho^{(0)}+1>p+k+\frac{k}{p-1}.\tag{15d}\]
ist. --- Ich unterscheide jetzt folgende drei Fälle:
\[k<p-1\quad \frac{k}{p-1}<1.\tag*{I)}\]
Dann ist jene kleinste Zahl offenbar \(\varrho^{(0)}=p+k\); läßt man in \(\psi(\pi)\) alle Glieder fort, deren Ordnungszahl größer ist als die von \(\Pi_0\pi^{k}\), so ergibt sich die reduzierte Gleichung:
\[\psi_0(x)=x^{p}+\Pi_0\eta_kx^{k}+\Pi_0\eta_0=0,\tag{16}\]
wo \(\eta_k\) und \(\eta_0\) \((p^{f}-1)^{\text{te}}\) Einheitswurzeln sind.

\noindent II) \(k=p-1\), dann folgt aus \Go{or-eq-1204-15d}{(15d)}: \(\varrho^{(0)}+1>2p\), also \(\varrho^{(0)}=2p\). Also wird in diesem Falle die reduzierte Gleichung:
\[\psi_0(x)=x^{p}+\Pi_0\eta_{p-1}x^{p-1}+\Pi_0(\eta_0+\Pi_0\eta_0')=0.\tag{16a}\]
III) \(k=p\), dann muß \(\varrho^{(0)}+1>2p+1+\frac{1}{p-1}\), also \(\varrho^{(0)}=2p+1\) sein. Also wird jetzt
\[\psi_0(x)=x^{p}+{\Pi_0}^{2}\eta_1x+\Pi_0(\eta_0+\Pi_0\eta_0')=0.\tag{16b}\]
In allen Fällen wird also \(\pi\) hier durch eine sehr einfache trinomische Gleichung definiert.

Ich betrachte jetzt den allgemeinsten Fall, daß:
\[e=p^{s}e_0\tag{17}\]
durch die \(s^{\text{te}}\) Potenz von \(p\) genau teilbar ist. Dann genügt also \(\pi\) der Eisensteinschen Gleichung des \(e^{\text{ten}}\) Grades:
\[\EqKey{or-eq-1206-18}\psi(x\Sic{144})=\pi^{e}+pc_{e-1}\pi^{e-1}+pc_{e-2}\pi^{e-2}+\cdots+pc_0=0,\tag{18}\]
welche wir durch eine reine Gleichung des \({e_0}^{\text{ten}}\) Grades und eine neue Eisensteinsche Gleichung des \(\frac{e}{e_0}=(p^{s})^{\text{ten}}\) Grades ersetzen könnten. Da aber die nun anzugebende Reduktion unabhängig von dem Grade der zu reduzierenden Gleichung ist, so will ich gleich für die vorliegende Gleichung \Go{or-eq-1206-18}{(18)} untersuchen, von welcher Ordnung \(\varrho^{(0)}\) die Näherungsgleichung \(\psi_0(x)=0\) gewählt werden muß, damit die Primzahl \(\pi\) durch die ihr äquivalente Wurzel \(\pi_0\) jener Näherungsgleichung ersetzt werden kann.

\NFolio{HN08}{208}In diesem allgemeinsten Falle ist nun die Ordnungszahl von:
\[\psi'(\pi)=e\pi^{e-1}+p(e-1)c_{e-1}\pi^{e-2}+\cdots+pc_1\tag{18a}\]
höchstens gleich der des Anfangsgliedes \(e\pi^{e-1}\), da dieses sicher in \(\psi'(\pi)\) auftritt und sich nicht fortheben kann, d. h. es ist:
\[\varrho'\leqq se+e-1,\tag{19}\]
während für alle folgenden Ordnungszahlen:
\[\varrho^{(i)}\geqq e-i\tag{19a}\]
ist, da in jeder Ableitung: \(\frac{\psi^{(i)}(\pi)}{i!}=e_i\pi^{e-i}+\cdots\) das Anfangsglied mindestens durch \(\mathfrak{p}^{e-i}\), alle folgenden aber mindestens durch \(p\sim\mathfrak{p}^{e}\) teilbar sind. Also ist in diesem Falle:
\[\begin{aligned}\frac{i\varrho'-\varrho^{(i)}}{i-1}&\leqq\frac{i(se+e-1)-(e-i)}{i-1}=e\left(\frac{i}{i-1}s+1\right)\\&\leqq e(2s+1).\end{aligned}\tag{19b}\]
Wählt man also hier:
\[\varrho^{(0)}\geqq e(2s+1),\tag{20}\]
so geschieht der Bedingung \Go{or-eq-1198-10a}{(10a)} für \(\varrho^{(0)}\) sicher Genüge. Man erhält sicher die \(\varrho^{(0)\text{te}}\) Näherungsfunktion \(\psi_0(x)\), wenn man in den Koeffizienten \(pc_i\Sic{145}\) von \(\psi(x)\) alle Glieder fortläßt, welche mit \(p^{2s+1}\) multipliziert sind. Es ergibt sich also in diesem allgemeinsten Falle der Satz:

Ist die Ordnungszahl \(e=p^{s}e_0\) des Primteilers \(\mathfrak{p}\) durch \(p\) teilbar, so kann man eine zu \(\mathfrak{p}\) gehörige Primzahl \(\pi\) innerhalb des Körpers \(K(\alpha)\) stets so auswählen, daß sie durch eine Gleichung:
\[\psi_0(x)=x^{e}+pc_{e-1}x^{e-1}+\cdots+pc_1x+pc_0=0\]
definiert sind\Sic{146}, deren Koeffizienten
\[c_i=\eta_0^{(i)}+\eta_1^{(i)}p+\cdots+\eta_{2s}^{(i)}p^{2s}\]
solche ganze Zahlen des Koeffizientenkörpers \(K(\eta)\) sind, daß ihre Entwickelung nach Potenzen von \(p\) höchstens bis zum \(2s^{\text{ten}}\) Grade ansteigt.

\noindent Ich bemerke noch, daß in dem allgemeinsten Falle, wo \(e=e_0p^{s}\) ist, die Gleichung für \(\pi\) nicht bloß durch zwei Gleichungen vom \({e_0}^{\text{ten}}\) und vom \((p^{s})^{\text{ten}}\) Grade, sondern durch eine völlig bestimmte Kette von mehreren einfachen Gleichungen ersetzt werden kann, und daß gerade diese Zerlegung jener Gleichungen einen sehr wichtigen Einblick in die algebraische Natur des betrachteten Körpers gewährt. Doch soll hierauf erst an einer späteren Stelle genauer eingegangen werden.

\NFolio{HN08}{209}\Head{\SecKey{B8-s7}\HeadMark{B8-h1210}{§ 7. Der zu einem Primteiler p gehörige Wurzelzyklus}§ 7. Der zu einem Primteiler \(\mathfrak{p}\) gehörige Wurzelzyklus.}
Mit Hilfe der bis jetzt gefundenen Resultate untersuche ich nun das Verhalten der Zahlen eines algebraischen Körpers \(K(\alpha)\) in bezug auf einen beliebigen Primdivisor \(\mathfrak{p}\). Es sei \(e\) die Ordnung und \(f\) der Grad von \(\mathfrak{p}\), und es werde wieder \(\lambda=ef\) gesetzt. Ist dann \(\beta=\varphi(\alpha)\) irgend eine Zahl des Körpers \(K(\alpha)\), so genügt diese für den Bereich von \(\mathfrak{p}\) einer Gleichung \(\lambda^{\text{ten}}\) Grades.
\[\EqKey{or-eq-1211-1}G(y)=0,\quad (\mathfrak{p})\tag{1}\]
mit rationalen \(p\)-adischen Koeffizienten, deren linke Seite im allgemeinen irreduktibel ist, und falls sie reduktibel sein sollte, einer Potenz einer irreduktiblen Funktion gleich ist. Es sei speziell \(\beta\) eine eigentliche Zahl von \(K(\alpha)\), dann ist jene Gleichung irreduktibel.

Ist \(\beta_1\) eine der \(\lambda\) zu \(\mathfrak{p}\) gehörigen algebraischen \(p\)-adischen Zahlen, denen \(\beta\) gleich ist, so besteht für diese eine Darstellung von der folgenden Form:
\[\beta_1^{(0)}=\eta_0+\eta_1\pi_1^{(0)}+\eta_2{\pi_1^{(0)}}^{2}+\cdots\quad (\mathfrak{p}),\tag{2}\]
wo \(\pi_1^{(0)}\sim p^{\frac{1}{e}}\) eine zu \(\mathfrak{p}\) gehörige Primzahl von \(K(\alpha_1)\) ist, und die Koeffizienten \(\eta_i\) eindeutig bestimmte \((p^{f}-1)^{\text{te}}\) Einheitswurzeln bedeuten. Die Primzahl \(\pi_1^{(0)}\) genügt nebst ihren \(e\) konjugierten:
\[\EqKey{or-eq-1212-3}\pi_1^{(0)},\pi_2^{(0)},\cdots\pi_e^{(0)}\tag{3}\]
einer im vorigen Abschnitte näher bestimmten reduzierten Eisensteinschen Gleichung:
\[\EqKey{or-eq-1212-4}\psi(x,\eta)=x^{e}+pc_{e-1}^{(0)}x^{e-1}+\cdots+pc_0^{(0)}=0,\tag{4}\]
deren Koeffizienten \(c_i^{(0)}\) ganze Zahlen des Koeffizientenkörpers \(f^{\text{-ten}}\) Grades \(K(\eta)\) sind, und diese Gleichung ist innerhalb jenes Körpers \(K(\eta)\) irreduktibel. Daraus folgt wörtlich ebenso, wie bei dem Satze \Go{or-eq-1212-5}{(5)} a. S. 131, daß jede Gleichung für \(\pi_1^{(0)}\) mit rationalen \(p\)-adischen Koeffizienten oder aber auch mit \(p\)-adischen Koeffizienten des Körpers \(K(\eta)\) richtig bleibt, wenn \(\pi_1^{(0)}\) durch die konjugierten Zahlen \Go{or-eq-1212-3}{(3)} ersetzt wird. Da nun die Gleichung \Go{or-eq-1211-1}{(1)} die eine Wurzel \(y=\beta_1^{(0)}\) hat, so ist \(G(\beta_1^{(0)})=0\), und diese Gleichung bleibt richtig, wenn \(\beta_1^{(0)}\) durch die \(e\) konjugierten Zahlen
\[\EqKey{or-eq-1212-5}\left.\begin{aligned}\beta_1^{(0)}&=\eta_0+\eta_1\pi_1^{(0)}+\eta_2{\pi_1^{(0)}}^{2}+\cdots\\ \beta_2^{(0)}&=\eta_0+\eta_1\pi_2^{(0)}+\eta_2{\pi_2^{(0)}}^{2}+\cdots\\ \vdots\\ \beta_e^{(0)}&=\eta_0+\eta_1\pi_e^{(0)}+\eta_2{\pi_e^{(0)}}^{2}+\cdots\end{aligned}\right.\quad (\mathfrak{p})\tag{5}\] \NFolio{HN08}{210}ersetzt wird. Da ferner jede symmetrische Funktion
\[S(\beta_1^{(0)},\beta_2^{(0)},\cdots\beta_e^{(0)})\]
dieser \(e\) konjugierten Zahlen auch eine symmetrische Funktion von \((\pi_1^{(0)},\cdots\pi_e^{(0)})\), also eine \(p\)-adische Zahl des Koeffizientenkörpers \(K(\eta)\) ist, so genügt die Zahl \(\beta_1^{(0)}\) nebst ihren konjugierten \(\beta_2^{(0)}\), \(\cdots\) \(\beta_e^{(0)}\) einer Gleichung \(e^{\text{ten}}\) Grades:
\[g(y,\eta)=(y-\beta_1^{(0)})(y-\beta_2^{(0)})\cdots(y-\beta_e^{(0)})\tag{6}\]
mit \(p\)-adischen Koeffizienten des Koeffizientenkörpers \(K(\eta)\), deren linke Seite ein Teiler der rationalen \(p\)-adischen Funktion \(ef^{\text{ten}}\) Grades \(G(y)\) in \Go{or-eq-1211-1}{(1)} ist.

Die so sich ergebende Gleichung:
\[G(y)=g(y,\eta)\overline{G}(y,\eta)\tag{7}\]
bleibt nun nach dem a. S. 192 unten bewiesenen Satze richtig, wenn man in ihr die Einheitswurzel \(\eta\) durch ihre \(f\) modulo \(\mathfrak{p}\) konjugierten \(\eta\), \(\eta^{p}\), \(\eta^{p^{2}}\), \(\cdots\) \(\eta^{p^{f-1}}\) ersetzt, und aus den so sich ergebenden \(f\) Gleichungen:
\[G(y)=g\left(y,\eta^{p^{k}}\right)\overline{G}\left(y,\eta^{p^{k}}\right)\quad (k=0,1,\cdots f-1)\tag{7a}\]
folgt, daß \(G(y)\) auch durch jede der \(f\) konjugierten Funktionen \(e^{\text{ten}}\) Grades:
\[g(y,\eta),g(y,\eta^{p}),\cdots g\left(y,\eta^{p^{f-1}}\right)\]
teilbar sein muß. Nun ist endlich das Produkt jener \(f\) Funktionen:
\[\overline{G}(y)=g(y,\eta)\cdot g(y,\eta^{p})\cdots g\left(y,\eta^{p^{f-1}}\right)\]
als symmetrische Funktion der \(f\) konjugierten Zahlen \(\eta^{p^{k}}\) eine ganze Funktion des \(\lambda=ef^{\text{ten}}\) Grades von \(y\) mit \Sp{rationalen} \(p\)-adischen Koeffizienten, und diese hat mit der irreduktiblen Funktion \(\lambda^{\text{ten}}\) Grades \(G(y)\) den Teiler \(g(y,\eta)\) gemeinsam; also muß \(G(y)=\overline{G}(y)\) sein, wenn man noch hinzunimmt, daß in beiden Funktionen die Koeffizienten von \(y^{\lambda}\) gleich Eins sind. Es besteht somit die Gleichung:
\[G(y)=g(y,\eta)\cdot g(y,\eta^{p})\cdots g\left(y,\eta^{p^{f-1}}\right),\tag{8}\]
d. h. die \(\lambda\) konjugierten \(p\)-adischen Zahlen \(\beta_1\), \(\beta_2\), \(\cdots\) \(\beta_{\lambda}\) sind identisch mit den Wurzeln der \(f\) Gleichungen \(e^{\text{ten}}\) Grades:
\[\EqKey{or-eq-1213-9}g\left(y,\eta^{p^{k}}\right)=0\quad (k=0,1,\cdots f-1).\tag{9}\]

\NFolio{HN08}{211}Alle diese \(ef\) Wurzeln sind voneinander verschieden, weil dasselbe von den ihnen gleichen Zahlen \(\beta_1\), \(\cdots\) \(\beta_{\lambda}\) gilt. Hieraus folgt leicht, daß die \(f\) Gleichungen \(e^{\text{ten}}\) Grades \Go{or-eq-1213-9}{(9)} innerhalb des Koeffizientenkörpers \(K(\eta)\) irreduktibel sind. Diese Tatsache braucht nur für eine dieser \(f\) Gleichungen, etwa für die erste bewiesen zu werden; denn zerfiele z. B. die letzte in zwei Faktoren niedrigeren Grades, so würde aus der Gleichung:
\[g\left(y,\eta^{p^{f-1}}\right)=g_1(y,\eta)g_2(y,\eta)\]
durch die erlaubte Verwandlung von \(\eta\) in \(\eta^{p}\)
\[g(y,\eta)=g_1(y,\eta^{p})g_2(y,\eta^{p})\]
folgen, \(g(y,\eta)\) wäre also ebenfalls zerlegbar.

Angenommen nun, \(g(y,\eta)\) sei zerlegbar und
\[g(y,\eta)=h(y,\eta)\cdot k(y,\eta)\]
sei eine Zerlegung dieser Funktion in zwei Faktoren niedrigeren Grades; ist dann \(\beta_1^{(0)}\) eine Wurzel der Gleichung \(h(y,\eta)=0\), so muß die Gleichung \(h(\beta_1^{(0)},\eta)=0\) richtig bleiben, wenn man \(\beta_1^{(0)}\) durch die \(e\) konjugierten Wurzeln \(\beta_2^{(0)}\), \(\cdots\) \(\beta_e^{(0)}\) ersetzt, und da diese alle voneinander verschieden sind, so ist die Annahme, daß \(g(y,\eta)\) einen Teiler niedrigeren Grades besitzt, falsch. Es ergibt sich also zunächst der Satz:

Die irreduktible Funktion \(\lambda^{\text{ten}}\) Grades \(G(y)\) mit rationalen \(p\)-adischen Koeffizienten, der eine beliebige Zahl \(\beta\) des Körpers \(K(\alpha)\) für den Bereich eines Primteilers \(\mathfrak{p}\) von \(p\) genügt, zerfällt unter Adjunktion des Koeffizientenkörpers \(K(\eta)\) in \(f\) irreduktible konjugierte Faktoren \(e^{\text{ten}}\) Grades.

Es seien nun allgemein:
\[\beta_1^{(k)},\beta_2^{(k)},\cdots\beta_e^{(k)}\]
die \(e\) Wurzeln der irrduktiblen\Sic{147} Gleichung
\[g\left(y,\eta^{p^{k}}\right)=(y-\beta_1^{(k)})(y-\beta_2^{(k)})\cdots(y-\beta_e^{(k)})=0.\]
Da sich die linke Seite dieser Gleichung aus
\[g(y,\eta)=(y-\beta_1^{(0)})(y-\beta_2^{(0)})\cdots(y-\beta_e^{(0)})\]
durch die Verwandlung von \(\eta\) in \(\eta^{p^{k}}\) ergibt, so gehen ihre Wurzeln aus den Reihen \(\beta_i^{(0)}\) durch dieselbe Substitution hervor. Macht man \NFolio{HN08}{212}diese Substitution bei den Wurzeln \(\beta_1^{(0)}\), \(\cdots\) \(\beta_e^{(0)}\) in \Go{or-eq-1212-5}{(5)}, so erhält man für den zu \(g\left(y,\eta^{p^{k}}\right)\) gehörigen Unterzyklus die folgende Darstellung:
\[\EqKey{or-eq-1217-10}\left.\begin{aligned}\beta_1^{(k)}&=\eta_0^{p^{k}}+\eta_1^{p^{k}}\pi_1^{(k)}+\eta_2^{p^{k}}{\pi_1^{(k)}}^{2}+\cdots\\ \beta_2^{(k)}&=\eta_0^{p^{k}}+\eta_1^{p^{k}}\pi_2^{(k)}+\eta_2^{p^{k}}{\pi_2^{(k)}}^{2}+\cdots\\ \vdots\\ \beta_e^{(k)}&=\eta_0^{p^{k}}+\eta_1^{p^{k}}\pi_e^{(k)}+\eta_2^{p^{k}}{\pi_e^{(k)}}^{2}+\cdots,\end{aligned}\right.\quad (\mathfrak{p})\tag{10}\]
und hier sind die zugehörigen Primzahlen \(\pi_1^{(k)}\), \(\pi_2^{(k)}\), \(\cdots\) \(\pi_e^{(k)}\) die \(e\) konjugierten Wurzeln der Gleichung:
\[\EqKey{or-eq-1217-11}\psi\left(x,\eta^{p^{k}}\right)=x^{e}+pc_{e-1}^{(k)}x^{e-1}+\cdots+pc_0^{(k)}=0,\tag{11}\]
deren linke Seite aus \Go{or-eq-1212-4}{(4)} dadurch hervorgeht, daß \(\eta\) durch \(\eta^{p^{k}}\) ersetzt wird. Es ergibt sich also der folgende Satz:

Ist \(\mathfrak{p}\) ein Primteiler einer reellen Primzahl \(p\) für den Körper \(K(\alpha)\), dessen Ordnung \(e\) und dessen Grad \(f\) ist, und \(\beta\) eine Zahl dieses Körpers, so zerfällt der \(ef\)-gliedrige Zyklus der zu \(\mathfrak{p}\) gehörigen konjugierten \(p\)-adischen algebraischen Zahlen unter Adjunktion des Koeffizientenkörpers \(K(\eta)\) in \(f\) Unterzyklen:
\[\EqKey{or-eq-1218-12}\begin{array}{lll}\beta_1^{(0)},&\beta_2^{(0)},&\cdots\beta_e^{(0)}\\ \beta_1^{(1)},&\beta_2^{(1)},&\cdots\beta_e^{(1)}\\ \vdots&&\\ \beta_1^{(f-1)},&\beta_2^{(f-1)},&\cdots\beta_e^{(f-1)}\end{array}\tag{12}\]
von je \(e\) für den Bereich von \(K(\eta)\) konjugierten \(p\)-adischen Zahlen. Die \(e\) Zahlen \(\beta_1^{(k)}\), \(\cdots\) \(\beta_e^{(k)}\) eines solchen Unterzyklus gehen aus der ersten \(\beta_1^{(k)}\) dadurch hervor, daß die Entwicklungszahl \(\pi_1^{(k)}\) durch ihre für den Bereich von \(K(\eta)\) konjugierten \(\pi_2^{(k)}\), \(\cdots\) \(\pi_e^{(k)}\) ersetzt wird, und die Zahlen aller \(f\) Unterzyklen ergeben sich aus den entsprechenden des ersten Zyklus dadurch, daß für \(\eta\) der Reihe nach die konjugierten Zahlen \(\eta^{p}\), \(\eta^{p^{2}}\), \(\cdots\) \(\eta^{p^{f-1}}\) substituiert werden.

Die Entwicklungen \Go{or-eq-1217-10}{(10)} der \(e\) Wurzeln \((\beta_1^{(k)},\beta_2^{(k)},\cdots\beta_e^{(k)})\) gehen dadurch aus den entsprechenden Reihen \Go{or-eq-1212-5}{(5)} für \((\beta_1^{(0)},\beta_2^{(0)},\cdots\beta_e^{(0)})\) hervor, daß in den letzteren die Koeffizienten \(\eta_0\), \(\eta_1\), \(\eta_2\), \(\cdots\) durch ihre \((p^{k})^{\text{ten}}\) Potenzen ersetzt und zugleich die Wurzeln \((\pi_1^{(0)},\cdots\pi_e^{(0)})\) der Gleichung \(\psi(x,\eta)=0\) in \Go{or-eq-1212-4}{(4)} durch die Wurzeln \((\pi_1^{(k)},\cdots\pi_e^{(k)})\) derjenigen Gleichung \(\psi\left(x,\eta^{p^{k}}\right)=0\) in \Go{or-eq-1217-11}{(11)} ersetzt werden, deren linke \NFolio{HN08}{213}Seite aus der vorigen durch dieselbe Vertauschung der Einheiten \(\eta\) mit ihren \((p^{k})^{\text{ten}}\) Potenzen hervorgeht. Aus diesem Grunde will ich in konsequenter Erweiterung der a. S. 195 oben eingeführten Bezeichnung die \(ef\) konjugierten \(p\)-adischen Reihen \Go{or-eq-1218-12}{(12)} auch mitunter durch:
\[\begin{array}{lll}\beta_1,&\beta_2,&\cdots\beta_e,\\ \beta_1^{(p)},&\beta_2^{(p)},&\cdots\beta_e^{(p)},\\ \vdots&&\\ \beta_1^{(p^{f-1})},&\beta_2^{(p^{f-1})},&\cdots\beta_e^{(p^{f-1})}\end{array}\tag{12a}\]
bezeichnen.

\selectlanguage{german}\frenchspacing
\UnitStart{B9}{CHAPTER 9}{Fundamentalsystem und Diskriminante}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~214--260}
\PaperTitle{\NFolio{HN08}{214}Neuntes Kapitel.\NL Die Darstellung der ganzen algebraischen Zahlen durch ein Fundamentalsystem und die Bestimmung der Körperdiskriminante. Das zu einem Divisor gehörige Ideal.}
\Head{\SecKey{B9-s1}\HeadMark{B9-h1220}{§ 1. Vereinfachung der Aufgabe}§ 1. Vereinfachung der Aufgabe.}
Ich wende mich jetzt zu einer genaueren Untersuchung der ganzen algebraischen Zahlen eines Körpers \(K(\alpha)\), insbesondere zu ihrer Darstellung durch ein Fundamentalsystem, um dann die Eigenschaften dieser Fundamentalsysteme und die Zusammensetzung der zugehörigen Körperdiskriminanten darzulegen.

Da eine algebraische Zahl des Körpers \(K(\alpha)\) dann und nur dann algebraisch ganz ist, wenn sie in bezug auf jeden Primteiler \(\mathfrak{p}\) dieses Körpers ganz ist, so reduziert sich die vorliegende Aufgabe auf die einfachere, alle für den Bereich eines Primfaktors \(\mathfrak{p}\) ganzen algebraischen Zahlen von \(K(\alpha)\) durch ein Fundamentalsystem modulo \(\mathfrak{p}\) darzustellen.

Es sei wieder \(\mathfrak{p}\) ein zu der reellen Primzahl \(p\) gehöriger Primteiler von der Ordnung \(e\) und vom Grade \(f\), und es sei \(ef=\lambda\). Ist dann \(\beta\) eine beliebige Zahl des Körpers \(K(\alpha)\), und sind: \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\) die \(\lambda\) zu \(\mathfrak{p}\) gehörigen konjugierten \(p\)-adischen algebraischen Zahlen, so genügen diese stets einer algebraischen Gleichung \(\lambda^{\text{ten}}\) Grades mit rationalen \(p\)-adischen Koeffizienten, deren linke Seite entweder selbst irreduktibel oder die Potenz einer irreduktiblen Funktion ist. Nach dem a. S. 132 bewiesenen Satze kann man dann stets ein solches System von \(\lambda\) ganzen algebraischen Zahlen
\[\EqKey{or-eq-1223-1}\eta^{(1)},\eta^{(2)},\ldots\eta^{(\lambda)}\tag{1}\]
des Körpers \(K(\alpha)\) bestimmen, daß jede andere ganze Zahl \(\gamma\) auf eine einzige Weise in der Form:
\[\gamma=u_1\eta^{(1)}+u_2\eta^{(2)}+\cdots+u_{\lambda}\eta^{(\lambda)}\tag{1a}\]
mit \Sp{ganzen} rationalen \(p\)-adischen Koeffizienten darstellbar ist. Ein solches System werde \Sp{ein Fundamentalsystem für den Bereich} \NFolio{HN08}{215}\Sp{von \(\mathfrak{p}\)} genannt. Ein System von \(\lambda\) ganzen algebraischen Zahlen ist dann und nur dann ein solches Fundamentalsystem für den Bereich von \(\mathfrak{p}\), wenn die aus seinen Konjugierten gebildete Diskriminante:
\[D(\eta^{(1)},\eta^{(2)},\cdots\eta^{(\lambda)})=\begin{vmatrix}\eta_1^{(1)},&\eta_1^{(2)},&\ldots&\eta_1^{(\lambda)}\\ \eta_2^{(1)},&\eta_2^{(2)},&\ldots&\eta_2^{(\lambda)}\\ \vdots&&&\\ \eta_{\lambda}^{(1)},&\eta_{\lambda}^{(2)},&\ldots&\eta_{\lambda}^{(\lambda)}\end{vmatrix}^{2}\]
durch eine möglichst niedrige Potenz von \(p\) teilbar ist. Die in \(D(\eta^{(1)},\eta^{(2)},\ldots\eta^{(\lambda)})\) enthaltene Potenz von \(p\) soll \Sp{der zu \(\mathfrak{p}\) gehörige Diskriminantenteiler des Körpers \(K(\alpha)\)} genannt und, vorbehaltlich einer später anzugebenden kleinen Änderung, durch \(D(\mathfrak{p})\) bezeichnet werden. Zu einem jeden Primteiler \(\mathfrak{p}\) gehört ein solcher Diskriminantenteiler. Es wird sich nun zeigen, daß die Körperdiskriminante, deren Bestimmung die Hauptaufgabe dieses Kapitels ist, abgesehen vom Vorzeichen gleich dem Produkte \(\Pi D(\mathfrak{p})\) der zu allen Primfaktoren \(\mathfrak{p}\) gehörigen Diskriminantenteiler ist. Aus diesem Grunde soll in den beiden nächsten Paragraphen zu einem Primdivisor \(\mathfrak{p}\) ein Fundamentalsystem \Go{or-eq-1223-1}{(1)} bestimmt, und aus ihm der zu \(\mathfrak{p}\) gehörige Diskriminantenteiler \(D(\mathfrak{p})\) gefunden werden

\Head{\SecKey{B9-s2}\HeadMark{B9-h1224}{§ 2. Bestimmung des Diskriminantenteilers D(p), wenn der Grad f oder wenn die Ordnung e des Primteilers p gleich Eins ist}§ 2. Bestimmung des Diskriminantenteilers \(D(\mathfrak{p})\), wenn der Grad \(f\) oder wenn die Ordnung \(e\) des Primteilers \(\mathfrak{p}\) gleich Eins ist.}
Ich betrachte zuerst den einfachsten Fall, daß der Primteiler \(\mathfrak{p}\) kein Verzweigungsteiler, daß also seine Ordnung \(e=1\), mithin \(\lambda=f\) ist. In diesem Falle ist also \(p\) selbst für den Bereich von \(\mathfrak{p}\) eine Primzahl, und die \(f\) für den Bereich von \(\mathfrak{p}\) zu einer Zahl \(\beta\) konjugierten \(p\)-adischen algebraischen Zahlen
\[\begin{array}{llll}\beta_1&=\eta_0&+\eta_1p&+\eta_2p^{2}+\cdots,\\ \beta_2&=\eta_0^{p}&+\eta_1^{p}p&+\eta_2^{p}p^{2}+\cdots,\\ \vdots&&&\\ \beta_f&=\eta_0^{p^{f-1}}&+\eta_1^{p^{f-1}}p&+\eta_2^{p^{f-1}}p^{2}+\cdots\end{array}\tag{1}\]
schreiten nach ganzen Potenzen von \(p\) fort mit Koeffizienten, welche konjugierte \((p^{f}-1)^{\text{te}}\) Einheitswurzeln sind.

Ist nun \(\eta\) eine primitive \((p^{f}-1)^{\text{te}}\) Einheitswurzel, deren \(f\) konjugierte \(\eta\), \(\eta^{p}\), \(\eta^{p^{2}}\), \(\ldots\) \(\eta^{p^{f-1}}\) also alle voneinander verschieden, mithin auch modulo \(p\) inkongruent sind, so bilden die \(f\) Potenzen \((1,\penalty300 \eta,\penalty300 \eta^{2},\penalty300 \ldots\eta^{f-1})\) ein Fundamentalsystem modulo \(\mathfrak{p}\); denn ihre Diskriminante:
\NFolio{HN08}{216}\[D(\eta)=\begin{vmatrix}1,&\eta,&\eta^{2},&\ldots&\eta^{f-1}\\ 1,&\eta^{p},&\eta^{2p},&\ldots&\eta^{(f-1)p}\\ \vdots&&&&\\ 1,&\eta^{p^{f-1}},&\eta^{2p^{f-1}},&\ldots&\eta^{(f-1)p^{f-1}}\end{vmatrix}^{2}=\pm\prod\limits_{i\gtrless k}\left(\eta^{p^{i}}-\eta^{p^{k}}\right)\]
ist ja sicher durch eine möglichst niedrige Potenz von \(p\) teilbar, da sie \(p\) überhaupt nicht enthält. Es ergibt sich also der Satz:

Ist \(\mathfrak{p}\) ein Primteiler von \(K(\alpha)\) vom Grade \(f\) und von der Ordnung Eins, und ist \(\eta\) eine primitive \((p^{f}-1)^{\text{te}}\) Einheitswurzel, so bilden die \(f\) ganzen algebraischen Zahlen:
\[1,\eta,\ldots\eta^{f-1}\tag{2}\]
stets ein Fundamentalsystem modulo \(\mathfrak{p}\) für den Körper \(K(\alpha)\), d. h. jede ganze algebraische Zahl \(\gamma\) von \(K(\alpha)\) ist auf eine einzige Weise in der Form:
\[\gamma=u_0+u_1\eta+u_2\eta^{2}+\cdots+u_{f-1}\eta^{f-1}\tag{2a}\]
mit ganzzahligen \(p\)-adischen Koeffizienten \(u_i\) darstellbar. Die Diskriminante \(D(\eta)\) des Fundamentalsystems ist durch den Primfaktor \(\mathfrak{p}\) gar nicht teilbar, d. h. der zu \(\mathfrak{p}\) gehörige Diskriminantenteiler \(D(\mathfrak{p})\) ist in diesem Falle gleich Eins.

Im \Go{or-B9-s7}{§ 7} des sechsten Kapitels war a. S. 151 bewiesen worden, daß \(\mathfrak{p}\) kein Verzweigungsteiler vom Körper \(K(\alpha)\) ist, wenn der zugehörige Diskriminantenteiler \(D(\mathfrak{p})\) gleich Eins ist; wir haben soeben die a. S. 152 angekündigte Umkehrung dieses Satzes bewiesen und können somit jetzt den wichtigen Satz aussprechen:

Ein Divisor \(\mathfrak{p}\) ist dann und nur dann kein Verzweigungsteiler innerhalb des Körpers \(K(\alpha)\), wenn der zugehörige Diskriminantenteiler \(D(\mathfrak{p})\) gleich Eins ist.

Ich betrachte jetzt den zweiten speziellen Fall, daß die Ordnung \(e\) des Divisors \(\mathfrak{p}\) beliebig, aber sein Grad \(f=1\) ist. Dann ist der Koeffizientenkörper \(K(\eta)\) einfach der Körper der rationalen Zahlen, und die \(\lambda=e\) für den Bereich von \(\mathfrak{p}\) zu einer ganzen algebraischen Zahl \(\beta\) konjugierten \(p\)-adischen Zahlen haben die folgende Form:
\[\begin{aligned}\beta_1&=b_0+b_1\pi_1+b_2\pi_1^{2}+\cdots,\\ \beta_2&=b_0+b_1\pi_2+b_2\pi_2^{2}+\cdots,\\ \vdots\\ \beta_e&=b_0+b_1\pi_e+b_2\pi_e^{2}+\cdots.\end{aligned}\]
Hier sind die Koeffizienten \(b_i\) entweder Zahlen der Reihe \(0\), \(1\), \(\cdots\) \(p-1\), oder auch, wenn man will, eindeutig bestimmte \((p-1)^{\text{te}}\) Wurzeln \NFolio{HN08}{217}der Einheit oder Null, und \(\pi_1\), \(\pi_2\), \(\ldots\) \(\pi_e\) sind die \(e\) konjugierten Wurzeln einer bestimmten reduzierten Gleichung:
\[\EqKey{or-eq-1230-3}\psi(x)=x^{e}+pc_{e-1}x^{e-1}+\cdots+pc_0=0\tag{3}\]
mit rationalen ganzzahligen Koeffizienten \(c_i\). In diesem Falle beweist man leicht die Richtigkeit des folgenden wichtigen Satzes:

Ist \(\mathfrak{p}\) ein Primteiler von \(K(\alpha)\) vom Grade Eins und \(\pi\sim p^{\frac{1}{e}}\) eine zu \(\mathfrak{p}\) gehörige Primzahl von \(K(\alpha)\), so bilden die \(e\) ganzen algebraischen Zahlen
\[\EqKey{or-eq-1231-4}1,\pi,\pi^{2},\ldots\pi^{e-1}\tag{4}\]
ein Fundamentalsystem modulo \(\mathfrak{p}\) für \(K(\alpha)\), d. h. jede modulo \(\mathfrak{p}\) ganze algebraische Zahl \(\beta\) dieses Körpers ist auf eine einzige Weise in der Form:
\[\EqKey{or-eq-1231-4a}\beta=u_0+u_1\pi+u_2\pi^{2}+\cdots+u_{e-1}\pi^{e-1}\tag{4a}\]
mit ganzen rationalen \(p\)-adischen Koeffizienten \(u_i\) darstellbar.

Da \(\pi\) die Wurzel der für den Bereich von \(p\) irreduktiblen Gleichung \(e^{\text{ten}}\) Grades \Go{or-eq-1230-3}{(3)} ist, so ist zunächst jede ganze oder gebrochene Zahl \(\beta\) auf eine einzige Weise in der Form \Go{or-eq-1231-4a}{(4a)} mit rationalen \(p\)-adischen Koeffizienten \(u_i\) darstellbar; es ist also nur noch zu zeigen, daß diese Koeffizienten dann und nur dann ganz sind, wenn \(\beta\) algebraisch ganz, also durch eine nicht negative Potenz von \(\mathfrak{p}\) teilbar ist. Dies erkennt man aber sehr leicht. Sei nämlich für eine bestimmte Zahl \(\beta\) etwa \(u_i\pi^{i}\) derjenige unter den \(e\) Summanden von \(\beta\), dessen Ordnungszahl \(\varrho_i\) die kleinste ist. Dann besitzt auch \(\beta\) dieselbe Ordnungszahl; denn da die \(e\) Produkte \(u_k\pi^{k}\) ebenso, wie a. S. 199 in \Go{or-eq-1308-7b}{(7b)}, verschiedene Ordnungszahlen besitzen, so kann sich das Anfangsglied von \(u_i\pi^{i}\) nicht gegen ein anderes fortheben. Also ist \(\beta\) dann und nur dann modulo \(\mathfrak{p}\) algebraisch ganz, wenn die Ordnungszahl \(\varrho_i\) dieses Gliedes \(u_i\pi^{i}\) Null oder positiv ist, und dies ist nur dann der Fall, wenn der Koeffizient \(u_i\) in bezug auf \(p\) von nicht negativer Ordnung ist. Denn wenn \(u_i=\frac{v_i}{p}\) auch nur durch die erste Potenz von \(p\) teilbar\Sic{148} wäre, so besäße ja das Produkt
\[u_i\pi^{i}=\frac{v_i\pi^{i}}{p}\sim\frac{v_i}{\pi^{e-i}}\]
sicher eine negative Ordnungszahl. Ebenso folgt nun, daß auch alle Koeffizienten \(u_k\) der anderen Potenzen von \(\pi\) in \Go{or-eq-1231-4a}{(4a)} ganze \(p\)-adische \NFolio{HN08}{218}Zahlen sein müssen, und damit ist unsere Behauptung vollständig bewiesen.

Ich stelle nun auch hier die Frage, wie groß der zugehörige Diskriminantenteiler \(D(\mathfrak{p})\) ist, d. h. durch welche Potenz von \(p\) die Diskriminante:
\[D(\pi)=\begin{vmatrix}1,&\pi_1,&\pi_1^{2},&\ldots&\pi_1^{e-1}\\ 1,&\pi_2,&\pi_2^{2},&\ldots&\pi_2^{e-1}\\ \vdots&&&&\\ 1,&\pi_e,&\pi_e^{2},&\ldots&\pi_e^{e-1}\end{vmatrix}^{2}=\pm\prod\limits_{i\gtrless k}(\pi_i-\pi_k)\tag{5}\]
des Fundamentalsystems \Go{or-eq-1231-4}{(4)} genau teilbar ist. Da jede der \(e(e-1)\) Differenzen \((\pi_i-\pi_k)\) mindestens durch die erste Potenz von \(\mathfrak{p}\) teilbar ist, so enthält \(D(\pi)\) mindestens die Potenz
\[\mathfrak{p}^{e(e-1)}\sim p^{e-1},\tag{5a}\]
und man zeigt leicht, daß dies, falls \(e\) nicht durch \(p\) teilbar ist, auch die höchste in \(D(\pi)\) enthaltene Potenz von \(p\) ist.

In der Tat ist nach \Go{or-eq-1308-7b}{(7b)} und \Go{or-eq-1246-6a}{(6a)} a. S. 105
\[\EqKey{or-eq-1234-6}D(\pi)=(-1)^{\frac{e(e-1)}{2}}n_{\mathfrak{p}}(\psi'(\pi_1)).\tag{6}\]
Ist nun \(e\) durch \(p\) nicht teilbar, so kann man \(\psi(x)\) in der reduzierten Form annehmen:
\[\EqKey{or-eq-1234-7}\psi(x)=x^{e}-\omega p,\tag{7}\]
wo \(\omega\) eine bestimmte \((p-1)^{\text{te}}\) Wurzel der Einheit bedeutet. Also ist:
\[n_{\mathfrak{p}}(\psi'(\pi_1))=n_{\mathfrak{p}}(e\pi_1^{e-1})=e^{e}(n(\pi_1))^{e-1},\]
und da aus der Gleichung \Go{or-eq-1234-7}{(7)} für \(\pi_1\)
\[n(\pi_1)=(-1)^{e-1}\omega p\]
folgt, so ergibt sich schließlich leicht:
\[D(\pi)=(-1)^{\frac{(e-1)(e-2)}{2}}e^{e}\omega^{e-1}p^{e-1},\tag{8}\]
also
\[D(\mathfrak{p})=p^{e-1},\]
und damit ist unsere Behauptung vollständig bewiesen.

Die in \Go{or-eq-1234-6}{(6)} gefundene Gleichung:
\[D(\pi)=(-1)^{\frac{e(e-1)}{2}}n_{\mathfrak{p}}(\psi'(\pi_1))\] \NFolio{HN08}{219}ergibt aber auch, falls \(e\) durch eine Potenz von \(p\) teilbar ist, die vollständige Bestimmung der Körperdiskriminante. Zu diesem Zwecke bilde ich die Ableitung:
\[\psi'(\pi_1)=e{\pi_1}^{e-1}+p(e-1)c_{e-1}\pi_1^{e-2}+\cdots\Sic{149} pic_i\pi_1^{i-1}+\cdots+pc_1\tag{9}\]
und entwickele sie nach steigenden Potenzen von \(\pi_1\). Da die \(e\) einzelnen Glieder von \(\psi'(\pi_1)\) wieder alle von verschiedener Ordnung in Bezug auf \(\mathfrak{p}\) sind, so können sich keine Glieder niedrigster Ordnung fortheben. Setzt man also:
\[\psi'(\pi_1)=c_{\overline{e}-1}\pi_1^{\overline{e}-1}+c_{\overline{e}}\pi_1^{\overline{e}}+\cdots,\tag{9a}\]
so ist das Anfangsglied von \(\psi'(\pi_1)\) einfach das Anfangsglied des Summanden niedrigster Ordnung:
\[pic_i\pi_1^{i-1}\]
in \(\psi'(\pi_1)\), welches in jedem Falle unmittelbar angegeben werden kann. Bildet man nun die Norm von \(\psi'(\pi_1)\) und beachtet dabei, daß
\[n_{\mathfrak{p}}(\pi_1)=(-1)^{e}pc_0\]
ist, so erhält man für \(D(\pi)\) und somit für \(D(\mathfrak{p})\) die Werte:
\[D(\pi)=(-1)^{\frac{e(e-1)}{2}}c_{\overline{e}-1}^{e}((-1)^{e}pc_0)^{\overline{e}-1}+\cdots,\]
\[D(\mathfrak{p})=p^{\overline{e}-1}.\tag{10}\]

Die Zahl \(\overline{e}\), d. h. die um Eins vermehrte Ordnungszahl von \(\psi'(\pi)\) soll \Sp{die Verzweigungsordnung des Divisors \(\mathfrak{p}\)} genannt werden. Im allgemeinen ist \(\overline{e}\) gleich der Ordnung \(e\) des Primteilers \(\mathfrak{p}\); dies ist nämlich stets und nur dann der Fall, wenn \(e\) durch \(p\) nicht teilbar ist. Dann ist nämlich \(\psi'(\pi_1)=e\pi_1^{e-1}\) also genau durch \(\mathfrak{p}^{e-1}\) teilbar. Enthält dagegen \(e=p^{s}e_0\) eine Potenz von \(p\) als Teiler, so ist \(\overline{e}>e\) und zwar zeigt man leicht, daß die ganze Zahl \(\overline{e}\) stets zwischen den beiden Grenzen:
\[e+1\text{ und }(s+1)e\]
liegen muß. In der Tat ergibt sich ja der größte Wert, den die Verzweigungsordnung \(\overline{e}\) annehmen kann, wenn in \(\psi'(\pi_1)\) das Anfangsglied \(e\pi_1^{e-1}=p^{s}e_0\pi_1^{e-1}\) das Glied niedrigster Ordnung ist; alsdann ist:
\[\overline{e}=(s+1)e.\]
Der kleinste Wert wird erhalten, wenn in dem Endglied \(pc_1\) von \(\psi'(\pi_1)\) der Koeffizient \(c_1\) eine Einheit ist. Dann ist wirklich \(\overline{e}-1=e\) also \(\overline{e}=e+1\). So ergibt sich also hier das Schlußresultat:

\NFolio{HN08}{220}Ist \(\mathfrak{p}\) ein Primteiler von \(K(\alpha)\) vom Grade Eins und von der Ordnung \(e\), so ist der zu \(\mathfrak{p}\) gehörige Diskriminantenteiler \(D(\mathfrak{p})\) stets gleich \(p^{\overline{e}-1}\), wenn \(\overline{e}\) die Verzweigungsordnung von \(\mathfrak{p}\) bedeutet. Die Verzweigungsordnung \(\overline{e}\) ist stets und nur dann gleich der Ordnung \(e\) von \(\mathfrak{p}\), wenn \(e\) durch \(p\) nicht teilbar ist. Ist dagegen \(e=p^{s}e_0\), so ist \(\overline{e}\) eine zwischen den beiden Grenzen \(e+1\) und \((s+1)e\) liegende ganze Zahl, welche aus der Gleichung für \(\pi\) in jedem Falle leicht bestimmt werden kann.

\Head{\SecKey{B9-s3}\HeadMark{B9-h1238}{§ 3. Bestimmung des Diskriminantenteilers D(p) für einen beliebigen Primdivisor p}§ 3. Bestimmung des Diskriminantenteilers \(D(\mathfrak{p})\) für einen beliebigen Primdivisor \(\mathfrak{p}\).}
Ich untersuche nun den allgemeinsten Fall, daß die Ordnung \(e\) und der Grad \(f\) von \(\mathfrak{p}\) beliebige ganze Zahlen sind. Dann genügt jede Zahl des Körpers \(K(\alpha)\) für den Bereich von \(\mathfrak{p}\) einer Gleichung des \(e^{\text{ten}}\) Grades
\[g(x,\eta)=0\quad (\mathfrak{p}),\tag{1}\]
deren Koeffizienten \(p\)-adische Zahlen des Koeffizientenkörpers \(K(\eta)\) sind. Man kann also zunächst genau nach der a. S. 111 flgde. dargelegten Methode ein Fundamentalsystem für den Bereich von \(\mathfrak{p}\) \Sp{in bezug auf} \(K(\eta)\), d. h. ein System von \(e\) ganzen Zahlen von \(K(\alpha)\)
\[\xi^{(1)},\xi^{(2)},\cdots\xi^{(e)}\tag{2}\]
so auswählen, daß alle modulo \(\mathfrak{p}\) ganzen Zahlen dieses Körpers auf eine einzige Weise in der Form:
\[U_1\xi^{(1)}+U_2\xi^{(2)}+\cdots+U_e\xi^{(e)}\tag{2a}\]
mit ganzen Koeffizienten von \(K(\eta)\) darstellbar ist\Sic{150}. Auch hier findet man leicht ein derartiges System; ist nämlich \(\pi\) eine Primzahl modulo \(\mathfrak{p}\), so ist wieder:
\[\EqKey{or-eq-1239-2b}1,\pi,\pi^{2},\cdots\pi^{e-1}\tag{2b}\]
ein solches Fundamentalsystem. Da nämlich \(\pi\) innerhalb \(K(\eta)\) einer irreduktiblen Gleichung des \(e^{\text{ten}}\) Grades genügt, so ist jede ganze oder gebrochene Zahl \(\beta\) von \(K(\alpha)\) auf eine einzige Weise in der Form:
\[\EqKey{or-eq-1239-2c}\beta=U_0+U_1\pi+\cdots+U_{e-1}\pi^{e-1}\tag{2c}\]
mit ganzen oder gebrochenen \(p\)-adischen Koeffizienten von \(K(\eta)\) darstellbar, und da auch hier alle \(e\) Produkte \(U_i\pi^{i}\) verschiedene Ordnungszahlen \NFolio{HN08}{221}haben, so ist die Ordnungszahl von \(\beta\) wieder gleich der niedrigsten Ordnung jener \(e\) Produkte. Soll also \(\beta\) algebraisch ganz sein, so darf keins dieser Produkte eine negative Ordnungszahl haben, d. h. \(\beta\) ist dann und nur dann algebraisch ganz, wenn alle Koeffizienten \(U_i\) \Sp{ganze} \(p\)-adische Zahlen von \(K(\eta)\) sind; das System \Go{or-eq-1239-2b}{(2b)} ist somit wirklich ein Fundamentalsystem in bezug auf den Koeffizientenkörper \(K(\eta)\).

Es sei nun:
\[\EqKey{or-eq-1240-3}\begin{aligned}\psi(x,\eta)&=x^{e}+pc_{e-1}^{(0)}x^{e-1}+\cdots+pc_0^{(0)}\\&=(x-\pi_1^{(0)})(x-\pi_2^{(0)})\cdots(x-\pi_e^{(0)})\quad (\mathfrak{p})\end{aligned}\tag{3}\]
die Gleichung, der \(\pi=\pi_1^{(0)}\) nebst seinen konjugierten genügt. Dann ist wieder die Diskriminante
\[D(\pi^{(0)})=\left|1,\pi_i^{(0)},{\pi_i^{(0)}}^{2},\cdots{\pi_i^{(0)}}^{e-1}\right|^{2}\quad (i=1,2,\cdots e)\tag{3a}\]
dieses Fundamentalsystems genau durch
\[p^{\overline{e}-1},\]
teilbar, wenn \(\overline{e}\) die Verzweigungsordnung von \(\mathfrak{p}\), d. h. \(\overline{e}-1\) die Ordnungszahl von \(\psi'(\pi,\eta)\) in bezug auf \(\mathfrak{p}\) ist. Auch hier ist dann \(\overline{e}-1\) einfach die Ordnungszahl des Elementes \(pic_i^{(0)}\pi^{i-1}\) niedrigster Ordnung von \(\psi'(\pi,\eta)\). Ist allgemeiner:
\[\psi\left(x,\eta^{p^{k}}\right)=x^{e}+pc_{e-1}^{(k)}x^{e-1}+\cdots+pc_0^{(k)}=(x-\pi_1^{(k)})\cdots(x-\pi_e^{(k)})=0\]
die zu \Go{or-eq-1240-3}{(3)} konjugierte Gleichung, der die \(e\) konjugierten Primzahlen des \(k^{\text{ten}}\) Unterzyklus genügen, und
\[D(\pi^{(k)})=\left|1,\pi_i^{(k)},{\pi_i^{(k)}}^{2},\cdots{\pi_i^{(k)}}^{e-1}\right|^{2}\tag{3b}\]
ihre Diskriminante, so ist auch sie genau durch \(p^{\overline{e}-1}\) teilbar, da ja auch das zu \(pic_i^{(0)}{\pi^{(0)}}^{i-1}\) konjugierte Glied \(pic_i^{(k)}{\pi^{(k)}}^{i-1}\) die niedrigste Ordnungszahl unter den \(e\) Summanden von \(\psi'\left(\pi^{(k)},\eta^{p^{k}}\right)\) besitzt, und da seine Ordnungszahl ebenfalls gleich \(\overline{e}-1\) ist.

Aus dem Fundamentalsystem \((1,\pi,\cdots\pi^{e-1})\) für den Koeffizientenkörper \(K(\eta)\) findet man nun leicht ein Fundamentalsystem für den Bereich der rationalen \(p\)-adischen Zahlen, wenn man beachtet, daß jeder der ganzen algebraischen Koeffizienten \(U_i\) in \Go{or-eq-1239-2c}{(2c)} eindeutig in der Form
\[U=u_0+u_1\eta+\cdots+u_{f-1}\eta^{f-1}\] \NFolio{HN08}{222}mit ganzen rationalen \(p\)-adischen Koeffizienten \(u_k\) darstellbar ist, wenn \(\eta\) eine primitive \((p^{f}-1)^{\text{te}}\) Einheitswurzel bedeutet. Stellt man also in \Go{or-eq-1239-2c}{(2c)} alle \(e\) Koeffizienten \(U_i\) in dieser Form dar, so folgt sofort, daß alle ganzen algebraischen Zahlen und nur sie eindeutig als homogene lineare Funktionen der \(ef=\lambda\) Zahlen
\[\EqKey{or-eq-1241-4}1,\eta,\cdots\eta^{f-1};\pi,\pi\eta,\cdots\pi\eta^{f-1};\cdots\pi^{e-1},\pi^{e-1}\eta,\cdots\pi^{e-1}\eta^{f-1}\tag{4}\]
mit ganzen rationalen \(p\)-adischen Koeffizienten darstellbar sind. Diese Zahlen bilden also ein Fundamentalsystem modulo \(\mathfrak{p}\) für den Körper \(K(\alpha)\).

Es ist nun leicht, auch in diesem allgemeinen Falle die Potenz von \(\mathfrak{p}\) zu ermitteln, welche in der Körperdiskriminante enthalten ist. Zu diesem Zwecke bilde ich die Determinante aus den \(\lambda^{2}\) zu den Elementen \Go{or-eq-1241-4}{(4)} konjugierten algebraischen Zahlen, deren Quadrat ja die Körperdiskriminante in bezug auf \(\mathfrak{p}\) ist. Sind allgemein \((\pi_1^{(i)},\pi_2^{(i)},\cdots\pi_e^{(i)})\) für \((i=0,1,\cdots f-1)\) die zu \(\pi\) konjugierten Zahlen und bezeichnet man zur Abkürzung die konjugierten Zahlen \(\left(\eta,\eta^{p},\cdots\eta^{p^{f-1}}\right)\) durch \((\eta^{(0)},\eta^{(1)},\ldots\eta^{(f-1)})\), so erhält man die folgende Determinante:
\[\EqKey{or-eq-1242-4a}\Delta(\eta,\pi)=\left|\left({\eta^{(i)}}^{l}\cdot{\pi_k^{(i)}}^{m}\right)\right|=\begin{vmatrix}\ldots&{\eta^{(0)}}^{l}{\pi_1^{(0)}}^{m}&\ldots\\ \hdotsfor{3}\\ \ldots&{\eta^{(0)}}^{l}{\pi_e^{(0)}}^{m}&\ldots\\ \ldots&{\eta^{(1)}}^{l}{\pi_1^{(1)}}^{m}&\ldots\\ \hdotsfor{3}\\ \ldots&{\eta^{(1)}}^{l}{\pi_e^{(1)}}^{m}&\ldots\\ \hdotsfor{3}\\ \hdotsfor{3}\\ \ldots&{\eta^{(f-1)}}^{l}{\pi_1^{(f-1)}}^{m}&\ldots\\ \hdotsfor{3}\\ \ldots&{\eta^{(f-1)}}^{l}{\pi_e^{(f-1)}}^{m}&\ldots\end{vmatrix}\begin{array}{l}\left.\begin{matrix}\\ \\ \\ \end{matrix}\right\}e\text{ Zeilen}\\ \left.\begin{matrix}\\ \\ \\ \end{matrix}\right\}e\text{ Zeilen}\\ \\ \\ \left.\begin{matrix}\\ \\ \\ \end{matrix}\right\}e\text{ Zeilen}\end{array}\quad \begin{pmatrix}i,l=0,1,\cdots f-1\\ m=0,1,\cdots e-1\\ k=1,2,\cdots e\end{pmatrix}\tag{4a}\]
Diese Determinante zerfällt in \(f\) Partialsysteme von je \(e\) Horizontalreihen. Betrachtet man irgend eins von diesen Systemen, etwa das erste, so erkennt man ohne weiteres, daß zwei seiner Horizontalreihen, etwa die \(i^{\text{te}}\) und die \(k^{\text{te}}\) einander gleich werden, sobald man das zugehörige \(\pi_i^{(0)}=\pi_k^{(0)}\) setzt. Hieraus folgt, daß jede aus diesem ersten Partialsystem gebildete Determinante \(f^{\text{ter}}\Sic{151}\) Ordnung dieselbe Eigenschaft besitzt und daher durch jede der Differenzen \(\pi_i^{(0)}-\pi_k^{(0)}\) und somit auch durch ihr Produkt:
\NFolio{HN08}{223}\[\pm\prod\limits_{i>k}(\pi_i^{(0)}-\pi_k^{(0)})=\begin{vmatrix}1,&\pi_1^{(0)},&\ldots&{\pi_1^{(0)}}^{e-1}\\ 1,&\pi_2^{(0)},&\ldots&{\pi_2^{(0)}}^{e-1}\\ \hdotsfor{4}\\ 1,&\pi_e^{(0)},&\ldots&{\pi_e^{(0)}}^{e-1}\end{vmatrix}=\left|{\pi_k^{(0)}}^{m}\right|\tag{4b}\]
teilbar ist.

Da nun nach dem Laplaceschen Determinantensatze \(\Delta(\eta,\pi)\) als homogene lineare Funktion aller Determinanten \(e^{\text{ter}}\) Ordnung dargestellt werden kann, welche aus jenem ersten Partialsysteme gebildet werden können, so ist auch \(\Delta(\eta,\pi)\) selbst durch jenes Differenzenprodukt teilbar.

Die gleiche Überlegung, auf das zweite Partialsystem von \(\Delta(\eta,\pi)\) angewendet, zeigt, daß die Körperdiskriminante\Sic{152} auch durch die Determinante
\[\left|{\pi_k^{(1)}}^{m}\right|\tag{4c}\]
teilbar ist, und durch analoges Weiterschließen ergibt sich die folgende Determinantenidentität:
\[\EqKey{or-eq-1244-5}\left|{\eta^{(i)}}^{l}\cdot{\pi_k^{(i)}}^{m}\right|=G(\eta^{(i)})\cdot\left|{\pi_k^{(0)}}^{m}\right|\cdot\left|{\pi_k^{(1)}}^{m}\right|\cdots\left|{\pi_k^{(f-1)}}^{m}\right|,\tag{5}\]
wo \(G(\eta^{(i)})\) eine ganze ganzzahlige Funktion der \(\eta^{(i)}\) allein sein muß, wie die Vergleichung des Grades in bezug auf irgend ein Element \(\pi_k^{(i)}\) lehrt; denn die links stehende Determinante enthält jedes Element \(\pi_k^{(i)}\) offenbar höchstens im \((e-1)^{\text{ten}}\) Grade, und in den Determinanten \(\left|{\pi_k^{(i)}}^{m}\right|\) tritt ja jedes ihrer Elemente genau in der \((e-1)^{\text{ten}}\) Potenz auf.

Um nun noch den Faktor \(G(\eta^{(0)},\eta^{(1)},\cdots\eta^{(f-1)})\) in \Go{or-eq-1244-5}{(5)} zu bestimmen, welcher von den Elementen \(\pi_k^{(i)}\) ganz unabhängig ist, kann ich diesen letzteren Elementen ganz beliebige spezielle Werte geben, nur müssen diese so gewählt werden, daß die rechts stehenden Determinanten \(\left|{\pi_k^{(i)}}^{m}\right|\) nicht Null werden. Dieser Bedingung wird genügt, wenn ich die \(f\) Zyklen
\[(\pi_1^{(0)},\ldots\pi_e^{(0)}),(\pi_1^{(1)},\ldots\pi_e^{(1)}),\ldots(\pi_1^{(f-1)},\ldots\pi_e^{(f-1)})\]
als gleich annehme, so daß nur ein einziger Zyklus
\[(\pi_1,\pi_2,\ldots\pi_e)\]
von \(e\) verschiedenen Elementen \(f\) Male auftritt.

Ich setze nun in der Determinante \Go{or-eq-1242-4a}{(4a)} allgemein: \(\pi_k^{(i)}=\pi_k\) und ordne ihre Horizontalreihen so um, daß ich die \(\pi_1\) enthaltenden \(f\) Zeilen zuerst schreibe, hierauf die \(\pi_2\) enthaltenden Zeilen u. s. f. Dann ergibt sich für die höchstens dem Vorzeichen nach veränderte Determinante eine neue Darstellung:
\NFolio{HN08}{224}\[\EqKey{or-eq-1246-6}\pm\left|{\eta^{(i)}}^{l}{\pi_k}^{m}\right|=\begin{vmatrix}1,&\eta^{(0)},&\ldots{\eta^{(0)}}^{f-1};&\pi_1,\ldots\pi_1{\eta^{(0)}}^{f-1};&\ldots\\ 1,&\eta^{(1)},&\ldots{\eta^{(1)}}^{f-1};&\pi_1,\ldots\pi_1{\eta^{(1)}}^{f-1};&\ldots\\ \vdots&&&&\\ 1,&\eta^{(f-1)},&\ldots{\eta^{(f-1)}}^{f-1};&\pi_1,\ldots\pi_1{\eta^{(f-1)}}^{f-1};&\ldots\\ 1,&\eta^{(0)},&\ldots{\eta^{(0)}}^{f-1};&\pi_2,\ldots\pi_2{\eta^{(0)}}^{f-1};&\ldots\\ \vdots&&&&\\ 1,&\eta^{(f-1)},&\ldots{\eta^{(f-1)}}^{f-1};&\pi_2,\ldots\pi_2{\eta^{(f-1)}}^{f-1};&\ldots\\ \hdotsfor{5}\end{vmatrix}\begin{array}{l}\left.\begin{matrix}\\ \\ \\ \\ \end{matrix}\right\}f\text{ Zeilen.}\\ \left.\begin{matrix}\\ \\ \\ \\ \end{matrix}\right\}f\text{ Zeilen.}\end{array}\tag{6}\]
Betrachtet man nun wieder eins unter diesen neuen Partialsystemen von je \(f\) Zeilen, etwa das erste, und beachtet, daß jetzt in diesem die \(i^{\text{te}}\) Zeile gleich der \(k^{\text{ten}}\) wird, wenn man die bezüglichen Elemente \(\eta^{(i)}\) und \(\eta^{(k)}\) einander gleichsetzt, und daß dasselbe also für jede Determinante \(f^{\text{ter}}\) Ordnung der Fall ist, welche man aus diesem ersten Partialsystem bilden kann, so findet man wieder, daß jede dieser Determinanten durch die Diskriminante\Sic{153}:
\[\EqKey{or-eq-1246-6a}\pm\prod\limits_{i>k}(\eta^{(i)}-\eta^{(k)})=\begin{vmatrix}1,&\eta^{(0)},&\ldots{\eta^{(0)}}^{f-1}\\ 1,&\eta^{(1)},&\ldots{\eta^{(1)}}^{f-1}\\ \vdots&&\\ 1,&\eta^{(f-1)},&\ldots{\eta^{(f-1)}}^{f-1}\end{vmatrix}=\left|{\eta^{(i)}}^{l}\right|\tag{6a}\]
der \(f\) Elemente \((\eta^{(0)},\ldots\eta^{(f-1)})\) teilbar ist. Das gleiche gilt aber auch für jede Determinante \(f^{\text{ter}}\) Ordnung des zweiten, dritten, \(\ldots\) \(e^{\text{ten}}\) Partialsystemes. Entwickelt man nun die Determinante \Go{or-eq-1246-6}{(6)}, dem \Sp{Laplace}schen Satze gemäß zuerst nach den Determinanten des ersten Partialsystems, so stellt sie sich als eine Summe dar:
\[\left|{\eta^{(i)}}^{l}{\pi_k}^{m}\right|=\sum\Delta_1\overline{\Delta}_1,\]
deren Elemente \(\Delta_1\) alle jene Determinanten \(f^{\text{ten}}\) Grades des ersten Systemes bedeuten, und wo \(\overline{\Delta}_1\) jedesmal die zugehörige komplementäre Determinante \((\lambda-f)^{\text{ten}}\) Grades ist, welche aus den \(\lambda-f\) letzten Horizontalreihen gebildet wird. Entwickelt man nun jede dieser komplementären Determinanten \(\overline{\Delta}_1\) in gleicher Weise nach den Determinanten des zweiten Partialsystems und fährt so fort, so ergibt sich schließlich für unsere Determinante die folgende Darstellung:
\[\left|{\eta^{(i)}}^{l}{\pi_k}^{m}\right|=\sum\varepsilon\Delta_1\Delta_2\ldots\Delta_e,\]
wo \(\Delta_1\) alle Determinanten \(f^{\text{ter}}\) Ordnung des ersten Partialsystemes, \(\Delta_2\) alle Determinanten des zweiten, \(\ldots\) \(\Delta_e\) endlich alle Determinanten des \NFolio{HN08}{225}\(e^{\text{ten}}\) Partialsystemes durchläuft, und die \(\varepsilon\) gewisse Zahlkoeffizienten sind. Da nun, wie soeben bewiesen wurde, jede dieser Determinanten \(\Delta_i\) durch die Determinante \(\left|{\eta^{(i)}}^{l}\right|\) teilbar ist, so folgt, daß die zu untersuchende Determinante durch \(\left|{\eta^{(i)}}^{l}\right|^{e}\) teilbar ist, daß also eine Gleichung besteht:
\[\left|{\eta^{(i)}}^{l}{\pi_k}^{m}\right|=\left|{\eta^{(i)}}^{l}\right|^{e}\cdot H(\pi_k),\tag{7}\]
und eine Vergleichung der Grade beider Seiten in bezug auf die \(\eta^{(i)}\) lehrt wieder, daß der zweite Koeffizient \(H(\pi^{(k)}\Sic{154})\) kein \(\eta^{(i)}\) mehr enthalten kann, da nur dann beide Seiten in bezug auf jedes \(\eta^{(i)}\) vom \(e(f-1)^{\text{ten}}\) Grade sind. Also ergibt sich für die noch zu bestimmende ganze Funktion \(G(\eta^{(i)})\) in \Go{or-eq-1244-5}{(5)} der Wert \(\varepsilon\cdot\left|{\eta^{(i)}}^{l}\right|^{e}\), wo \(\varepsilon\) eine noch unbekannte ganze Zahl bedeutet; so erhält man die folgende interessante Determinantenidentität:
\[\sqrt{D}=\left|{\eta^{(i)}}^{l}{\pi_k^{(i)}}^{m}\right|=\varepsilon\left|{\eta^{(i)}}^{l}\right|^{e}\cdot\prod_{i=0}^{f-1}\left|{\pi_k^{(i)}}^{m}\right|,\tag{8}\]
und die Vergleichung z. B. der Diagonalglieder auf beiden Seiten lehrt endlich, daß \(\varepsilon=\pm 1\) sein muß.

Diese wichtige Identität ergibt nun sofort die in der Körperdiskriminante \(D\) enthaltene Potenz von \(\mathfrak{p}\): Zunächst enthält weder \(\varepsilon\) noch die Determinante:
\[\left|{\eta^{(i)}}^{l}\right|=\pm\prod\limits_{i>k}\left(\eta^{p^{i}}-\eta^{p^{k}}\right)\]
den Divisor \(\mathfrak{p}\), weil ja die \(f\) konjugierten Einheitswurzeln
\[\left(\eta,\eta^{p},\ldots\eta^{p^{f-1}}\right)\]
modulo \(\mathfrak{p}\) inkongruent sind. Ferner ist jedes der \(f\) Determinantenquadrate
\[\left|{\pi_k^{(i)}}^{m}\right|^{2}=\pm\prod(\pi_g^{(i)}-\pi_k^{(i)})=\pm n(\psi'(\pi^{(i)},\eta^{(i)}))\]
nach dem a. S. 221 bewiesenen Satze durch dieselbe Potenz von \(\mathfrak{p}\), nämlich durch
\[\mathfrak{p}^{e\cdot(\overline{e}-1)}\sim p^{\overline{e}-1}\]
teilbar, wenn wieder \(\overline{e}\) die Verzweigungsordnung von \(\mathfrak{p}\) bedeutet. Also ist die in \(D\) enthaltene Potenz von \(p\) d. h. der zu \(\mathfrak{p}\) gehörige Diskriminantenteiler:
\[D(\mathfrak{p})=p^{f(\overline{e}-1)}=n(\mathfrak{p}^{\overline{e}-1}).\tag{9}\]

Im allgemeinen ist die Verzweigungsordnung \(\overline{e}\) gleich der Ordnung \(e\) des Primteilers \(\mathfrak{p}\); sie ist dann und nur dann größer als \(e\), wenn
\NFolio{HN08}{226}\[e=p^{s}e_0\]
durch \(p\) teilbar ist; und zwar liegt sie dann zwischen \(e+1\) und \((s+1)e\). Da also stets \(\overline{e}\geqq e\) ist, so ist die Körperdiskriminante modulo \(\mathfrak{p}\) dann und nur dann durch \(\mathfrak{p}\) garnicht teilbar, wenn \(\overline{e}\), also auch die Ordnung \(e\) gleich Eins, d. h. wenn \(\mathfrak{p}\) kein Verzweigungsteiler von \(K(\alpha)\) ist. Hierdurch wird der a. S. 216 ausgesprochene Satz neu bewiesen.

Ich spreche die wichtigen Ergebnisse dieser letzten Betrachtung in dem folgenden Satze aus:

Ist \(\mathfrak{p}\) ein beliebiger Primteiler der reellen Primzahl \(p\) für den Körper \(K(\alpha)\), und sind \(f\), \(e\) und \(\overline{e}\) der Grad, die Ordnung und die Verzweigungsordnung von \(\mathfrak{p}\), so kann man stets ein Fundamentalsystem modulo \(\mathfrak{p}\) von \(\lambda=ef\) modulo \(\mathfrak{p}\) ganzen algebraischen Zahlen:
\[\EqKey{or-eq-1250-10}\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)}\tag{10}\]
finden, und seine Diskriminante:
\[D=\left|\gamma_k^{(i)}\right|^{2}\]
ist genau durch \(D(\mathfrak{p})=n(\mathfrak{p}^{\overline{e}-1})\) teilbar.

Ich benutze dieses Resultat, um eine sehr viel allgemeinere Folgerung herzuleiten. Ich betrachte den Bereich aller algebraischen Zahlen von \(K(\alpha)\), welche durch \(\mathfrak{p}^{r}\) teilbar sind, wo \(r\) eine beliebige ganze Zahl bedeutet. Ist \(r=0\), so ist das in \Go{or-eq-1250-10}{(10)} gefundene Fundamentalsystem:
\[\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)}\]
ein Fundamentalsystem für alle durch \(\mathfrak{p}^{0}\) teilbaren Zahlen. Ist dagegen \(r\gtrless 0\), so bildet offenbar dasjenige System
\[\overline{\gamma}^{(1)},\overline{\gamma}^{(2)},\ldots\overline{\gamma}^{(\lambda)}\tag{11}\]
in gleichem Sinne ein Fundamentalsystem für alle Multipla von \(\mathfrak{p}^{r}\), dessen Elemente
\[\EqKey{or-eq-1251-11a}\overline{\gamma}^{(i)}=\pi^{r}\gamma^{(i)}\tag{11a}\]
sind. In der Tat ist ja jede durch \(\mathfrak{p}^{r}\) teilbare Zahl \(\overline{\gamma}\) auf eine einzige Weise in der Form \(\pi^{r}\gamma\) darstellbar, wo \(\gamma\) algebraisch ganz ist, d. h. es ist:
\[\overline{\gamma}=\pi^{r}\gamma=\pi^{r}(u_1\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)})=u_1\overline{\gamma}^{(1)}+\cdots+u_{\lambda}\overline{\gamma}^{(\lambda)},\]
wo die \(u_i\) ganze rationale \(p\)-adische Zahlen sind; unsere Behauptung ist also vollständig bewiesen.

In jedem Körper \(K(\alpha)\) kann man also stets ein Fundamentalsystem für die Vielfachen von \(\mathfrak{p}^{r}\) finden, wenn \(\mathfrak{p}\) irgend einen Primteiler, \NFolio{HN08}{227}und \(r\) einen beliebigen positiven, negativen oder verschwindenden Exponenten bedeutet. Ist \((\overline{\delta}^{(1)},\overline{\delta}^{(2)},\ldots\overline{\delta}^{(\lambda)})\) irgend ein anderes System von Vielfachen von \(\mathfrak{p}^{r}\), so sind seine Elemente \(\overline{\delta}^{(i)}\) durch das Fundamentalsystem \((\overline{\gamma}^{(1)},\ldots\overline{\gamma}^{(\lambda)})\) in der Form:
\[\EqKey{or-eq-1252-12}\overline{\delta}^{(i)}=\sum c_{ik}\overline{\gamma}^{(k)}\tag{12}\]
mit ganzzahligen \(p\)-adischen Koeffizienten darstellbar; und hieraus folgt genau ebenso, wie a. S. 116, daß das System \((\overline{\delta}^{(1)},\ldots\overline{\delta}^{(\lambda)})\) dann und nur dann ebenfalls ein Fundamentalsystem für die Multipla von \(\mathfrak{p}^{r}\) ist, wenn die Substitutionsdeterminante \(|c_{ik}|\) durch \(p\) nicht teilbar ist. Beachtet man ferner, daß die Gleichungen \Go{or-eq-1252-12}{(12)} richtig bleiben, wenn man zu den \(\lambda\) konjugierten Zahlen übergeht; so ergeben sich die \(\lambda^{2}\) Gleichungen
\[\overline{\delta}_l^{(i)}=\sum\limits_{k}c_{ik}\overline{\gamma}_l^{(k)},\]
und durch Übergang zu den Determinanten erhält man genau wie a. S. 117 \Go{or-eq-1246-6}{(6)} die Relation:
\[\left|\overline{\delta}_l^{(i)}\right|^{2}=\left|c_{ik}\right|^{2}\left|\overline{\gamma}_l^{(k)}\right|^{2}.\Sic{155}\tag{11a}\]

Ist also \((\overline{\gamma}^{(1)},\ldots\overline{\gamma}^{(\lambda)})\) irgend ein Fundamentalsystem für die Multipla von \(\mathfrak{p}^{r}\) und \((\overline{\delta}^{(1)},\ldots\overline{\delta}^{(\lambda)})\) irgend ein anderes System von Vielfachen von \(\mathfrak{p}^{r}\), so ist dasselbe dann und nur dann ebenfalls ein Fundamentalsystem für die Multipla von \(\mathfrak{p}^{r}\), wenn seine Diskriminante keine höhere Potenz von \(\mathfrak{p}\) enthält als die Diskriminante des ersten Systemes. Ein System von \(\lambda\) Vielfachen von \(\mathfrak{p}^{r}\) ist also dann und nur dann ein Fundamentalsystem für diese Multipla, wenn seine Diskriminante eine möglichst niedrige Potenz von \(\mathfrak{p}\) enthält.

\noindent Ich nenne die in dieser Diskriminante enthaltene Potenz von \(p\) \Sp{den zu \(\mathfrak{p}^{r}\) gehörigen Diskriminantenteiler} und bezeichne ihn durch \(D(\mathfrak{p}^{r})\). Hiernach ist der a. S. 215 eingeführte Diskriminantenteiler \(D(\mathfrak{p})=p^{f(\overline{e}-1)}\) in Zukunft durch \(D(\mathfrak{p}^{0})\) zu bezeichnen, weil er ja dem Exponenten \(r=0\) entspricht.

Es ist jetzt sehr leicht, die in der Diskriminante:
\[\begin{vmatrix}\overline{\gamma}_1^{(1)},&\overline{\gamma}_1^{(2)},&\ldots\overline{\gamma}_1^{(\lambda)},\\ \overline{\gamma}_2^{(1)},&\overline{\gamma}_2^{(2)},&\ldots\overline{\gamma}_2^{(\lambda)},\\ \vdots&&\\ \overline{\gamma}_{\lambda}^{(1)},&\overline{\gamma}_{\lambda}^{(2)},&\ldots\overline{\gamma}_{\lambda}^{(\lambda)},\end{vmatrix}^{2}=\begin{vmatrix}\gamma_1^{(1)}\pi_1^{r},&\gamma_1^{(2)}\pi_1^{r},&\ldots\gamma_1^{(\lambda)}\pi_1^{r},\\ \gamma_2^{(1)}\pi_2^{r},&\gamma_2^{(2)}\pi_2^{r},&\ldots\gamma_2^{(\lambda)}\pi_2^{r},\\ \vdots&&\\ \gamma_{\lambda}^{(1)}\pi_{\lambda}^{r},&\gamma_{\lambda}^{(2)}\pi_{\lambda}^{r},&\ldots\gamma_{\lambda}^{(\lambda)}\pi_{\lambda}^{r}\end{vmatrix}^{2}\]
enthaltene Potenz \(D(\mathfrak{p}^{r})\) von \(p\) zu bestimmen. Zieht man nämlich aus der ersten, zweiten, \(\ldots\) \(\lambda^{\text{ten}}\) Zeile der zweiten Determinante der Reihe nach \(\pi_1^{r}\), \(\pi_2^{r}\), \(\ldots\) \(\pi_{\lambda}^{r}\) heraus, so geht sie in die Determinante des Fundamentalsystemes \NFolio{HN08}{228}\((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) für die modulo \(\mathfrak{p}\) ganzen Zahlen über, dessen Diskriminante soeben bestimmt und äquivalent \(n(\mathfrak{p}^{\overline{e}-1})\) gefunden wurde. Beachtet man ferner, daß das herausgezogene Produkt
\[((\pi_1\pi_2\ldots\pi_{\lambda})^{r})^{2}\sim n(\mathfrak{p}^{r})^{2}\sim n(\mathfrak{p}^{2r})\]
ist, so ergibt sich der wichtige Satz:

Für den zu einer beliebigen Divisorenpotenz \(\mathfrak{p}^{r}\) gehörenden Diskriminantenteiler \(D(\mathfrak{p}^{r})\) besteht die Gleichung:
\[D(\mathfrak{p}^{r})=n(\mathfrak{p}^{2r+\overline{e}-1})=p^{f(2r+\overline{e}-1)};\tag{13}\]
oder da für \(r=0\), d. h. für den Diskriminantenteiler \(D(\mathfrak{p}^{0})\) eines Fundamentalsystemes für die modulo \(\mathfrak{p}\) ganzen algebraischen Zahlen:
\[D(\mathfrak{p}^{0})=n(\mathfrak{p}^{\overline{e}-1})\tag{13a}\]
ist, so kann die obige Gleichung auch in der Form:
\[D(\mathfrak{p}^{r})=(n(\mathfrak{p}^{r}))^{2}\cdot D(\mathfrak{p}^{0})\tag{13b}\]
geschrieben werden.

\Head{\SecKey{B9-s4}\HeadMark{B9-h1257}{§ 4. Bestimmung derjenigen Potenz einer beliebigen Primzahl p, welche in der Körperdiskriminante enthalten ist}§ 4. Bestimmung derjenigen Potenz einer beliebigen Primzahl \(p\), welche in der Körperdiskriminante enthalten ist.}
Die im vorigen Abschnitte gefundenen Ergebnisse können nun benutzt werden, um aus den Fundamentalsystemen für die einzelnen Primteiler einer reellen Primzahl \(p\) ein Fundamentalsystem für diese Primzahl \(p\) selbst zusammenzusetzen.

Ich nehme der Einfachheit wegen wieder, wie a. S. 160, an, \(p\) besitze nur drei voneinander verschiedene Primteiler \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\), so daß die linke Seite der Grundgleichung \(n^{\text{ten}}\) Grades für den Bereich der rationalen \(p\)-adischen Zahlen in drei irreduktible Faktoren zerfällt. Es sei:
\[\EqKey{or-eq-1259-1}F(x)=f(x)\cdot g(x)\cdot h(x)\quad (p)\tag{1}\]
diese Zerlegung, und \(\lambda\), \(\mu\) und \(\nu\) seien wieder die Grade jener Faktoren, so daß \(\lambda+\mu+\nu=n\) ist. Die \(n\) Wurzeln dieser Gleichung für den Bereich von \(p\) zerfallen dann in die drei Zyklen von konjugierten \(p\)-adischen Zahlen
\[\alpha_1,\ldots\alpha_{\lambda};\alpha_{\lambda+1},\ldots\alpha_{\lambda+\mu};\alpha_{\lambda+\mu+1},\ldots\alpha_n,\tag{1a}\]
welche bzw. den Primteilern \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\) entsprechen. Dann besteht der folgende wichtige Satz:

Es seien
\[\gamma_1,\gamma_2,\cdots\gamma_{\lambda};\delta_1,\delta_2,\cdots\delta_{\mu};\varepsilon_1,\varepsilon_2,\cdots\varepsilon_{\nu}\]
drei beliebige Zyklen von je \(\lambda\), \(\mu\) und \(\nu\) konjugierten algebraischen \(p\)-adischen Zahlen für den Bereich von \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\). \NFolio{HN08}{229}Dann kann man stets eine \(p\)-adische Zahl \(\beta\) innerhalb \(K(\alpha)\) so bestimmen, daß ihre \(n\) Konjugierten
\[\beta_1,\beta_2,\cdots\beta_{\lambda};\beta_{\lambda+1}\cdots\beta_{\lambda+\mu};\beta_{\lambda+\mu+1}\cdots\beta_n\]
für den Bereich von \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\) bzw. gleich
\[\gamma_1,\gamma_2,\cdots\gamma_{\lambda};\delta_1,\cdots\delta_{\mu};\varepsilon_1,\cdots\varepsilon_{\nu}\]
werden, d. h. daß ihre drei Wurzelzyklen beliebig vorgegebene konjugierte Entwicklungen haben.

Zum Beweise genügt es, wie gleich gezeigt werden wird, \(\gamma=1\), \(\delta=\varepsilon=0\) anzunehmen. Bezeichnen wir nun das Produkt \(g(x)h(x)\) in \Go{or-eq-1259-1}{(1)} durch \(f_1(x)\), so sind die beiden Funktionen \(f(x)\) und \(f_1(x)\) teilerfremd; man kann also durch das Euklidische Verfahren zwei komplementäre Faktoren \(\overline{f}(x)\) und \(\overline{f}_1(x)\) so bestimmen, daß:
\[f(x)\overline{f}(x)+f_1(x)\overline{f}_1(x)=1\quad (p)\]
ist. Setzt man dann:
\[\EqKey{or-eq-1261-2}G(x)=f_1(x)\overline{f}_1(x)=1-f(x)\overline{f}(x),\tag{2}\]
so ist \(G(x)\) eine ganze Funktion von \(x\) mit rationalen \(p\)-adischen Koeffizienten, welche die gesuchte Eigenschaft besitzt. Ersetzt man nämlich \(x\) durch eine der Zahlen \(\alpha_1\), \(\ldots\) \(\alpha_{\lambda}\), so folgt aus der zweiten Darstellung von \(G(x)\) in \Go{or-eq-1261-2}{(2)}, daß:
\[G(\alpha_1)=G(\alpha_2)=\cdots=G(\alpha_{\lambda})=1\tag{3}\]
ist. Setzt man dagegen \(x\) gleich einer der Wurzeln \(\alpha_{\lambda+r}\) von:
\[f_1(x)=g(x)h(x)=0,\]
so folgt aus der ersten Darstellung von \(G(x)\) in \Go{or-eq-1261-2}{(2)}, daß:
\[G(\alpha_{\lambda+1})=\cdots=G(\alpha_n)=0\tag{3a}\]
ist; unsere Behauptung ist also bewiesen.

In derselben Weise denke ich mir nun drei \(p\)-adische algebraische Zahlen \(d_{100}\), \(d_{010}\), \(d_{001}\) von \(K(\alpha)\) so bestimmt, daß für \(d_{100}\) der zu \(\mathfrak{p}_1\) gehörige Wurzelzyklus gleich Eins ist, und ebenso für \(d_{010}\) der zu \(\mathfrak{p}_2\), für \(d_{001}\) der zu \(\mathfrak{p}_3\) gehörige Zyklus gleich Eins wird, während jedesmal die beiden übrigen Zyklen gleich Null sind. Sind dann \(\gamma\), \(\delta\) und \(\varepsilon\) drei ganz beliebige Zahlen von \(K(\alpha)\), so ist die Zahl:
\[\beta=\gamma d_{100}+\delta d_{010}+\varepsilon d_{001}\tag{4}\]
so beschaffen, daß ihr zu \(\mathfrak{p}_1\) gehöriger Wurzelzyklus mit dem entsprechenden von \(\gamma\), der zu \(\mathfrak{p}_2\) bzw. \(\mathfrak{p}_3\) gehörige Zyklus mit dem entsprechenden \NFolio{HN08}{230}von \(\delta\) bzw. \(\varepsilon\) übereinstimmt. Damit ist also unser Fundamentalsatz in seiner allgemeinsten Form bewiesen.

Es sei nun
\[\EqKey{or-eq-1263-5}\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)};\delta^{(1)},\delta^{(2)},\ldots\delta^{(\mu)};\varepsilon^{(1)},\varepsilon^{(2)},\ldots\varepsilon^{(\nu)}\tag{5}\]
je ein Fundamentalsystem für die ganzen algebraischen Zahlen von \(K(\alpha)\) in bezug auf die drei Primteiler \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) und \(\mathfrak{p}_3\). Dann bleiben diese drei Systeme Fundamentalsysteme, wenn ich die Elemente \(\gamma^{(i)}\) des ersten mit \(d_{100}\), die Elemente \(\delta^{(i)}\) und \(\varepsilon^{(i)}\) bzw. mit \(d_{010}\) und \(d_{001}\) multipliziere, denn jene drei Multiplikatoren \(d_{100}\), \(d_{010}\), \(d_{001}\) sind ja für den Bereich von \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\) bzw. gleich Eins, für die beiden anderen Divisoren aber immer gleich Null. Nach erfolgter Multiplikation mit jenen drei Zahlen will ich dieselben wieder durch die gleichen Buchstaben bezeichnen. Dann behaupte ich, daß die so gewonnenen Zahlen \Go{or-eq-1263-5}{(5)} zusammengenommen ein Fundamentalsystem modulo \(p\) bilden, d. h. daß eine Summe mit rationalen \(p\)-adischen Koeffizienten:
\[\EqKey{or-eq-1263-6}\beta=u_1\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}+v_1\delta^{(1)}+\cdots+v_{\mu}\delta^{(\mu)}+w_1\varepsilon^{(1)}+\cdots+w_{\nu}\varepsilon^{(\nu)}\tag{6}\]
dann und nur dann algebraisch ganz ist, wenn die \(n\) Koeffizienten \(u_i\), \(v_k\), \(w_l\) sämtlich \Sp{ganze} rationale \(p\)-adische Zahlen sind. Man erkennt zunächst, daß die Determinante dieses Systemes von Null verschieden, daß also jenes System eine Basis modulo \(p\) für den Körper \(K(\alpha)\) ist. Diese Determinante ist nämlich gleich:
\[\EqKey{or-eq-1263-7}\begin{vmatrix}\gamma_1^{(1)}&\ldots&\gamma_1^{(\lambda)}&0&\ldots&0&0&\ldots&0\\ \vdots&&&&&&&&\\ \gamma_{\lambda}^{(1)}&\ldots&\gamma_{\lambda}^{(\lambda)}&0&\ldots&0&0&\ldots&0\\ 0&\ldots&0&\delta_1^{(1)}&\ldots&\delta_1^{(\mu)}&0&\ldots&0\\ \vdots&&&\vdots&&&&&\\ 0&\ldots&0&\delta_{\mu}^{(1)}&\ldots&\delta_{\mu}^{(\mu)}&0&\ldots&0\\ 0&\ldots&0&0&\ldots&0&\varepsilon_1^{(1)}&\ldots&\varepsilon_1^{(\nu)}\\ \vdots&&\vdots&\vdots&&&\vdots&&\\ 0&\ldots&0&0&\ldots&0&\varepsilon_{\nu}^{(1)}&\ldots&\varepsilon_{\nu}^{(\nu)}\end{vmatrix}=\left|\gamma_{k_1}^{(i_1)}\right|\left|\delta_{k_2}^{(i_2)}\right|\left|\varepsilon_{k_3}^{(i_3)}\right|,\tag{7}\]
weil die zu \(\mathfrak{p}_2\) bzw. \(\mathfrak{p}_3\) gehörigen Entwicklungen für \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) gleich Null sind usw.

Also ist jede Zahl \(\beta\) von \(K(\alpha)\) für den Bereich von \(p\) auf eine einzige Weise in der Form \Go{or-eq-1263-6}{(6)} mit rationalen \(p\)-adischen Koeffizienten darstellbar, und diese Zahl ist dann und nur dann modulo \(p\) algebraisch ganz, wenn sie für den Bereich von \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) und \(\mathfrak{p}_3\) ganz ist. Da nun \NFolio{HN08}{231}z. B. für den Bereich von \(\mathfrak{p}_1\) die Zahlen \(\delta^{(i)}\) und \(\varepsilon^{(k)}\) gleich Null sind, so besteht für die \(\lambda\) zu \(\mathfrak{p}_1\) gehörigen konjugierten Zahlen \(\beta_1\), \(\ldots\) \(\beta_{\lambda}\) für diesen Bereich die Darstellung:
\[\beta_i=u_1\gamma_i^{(1)}+\cdots+u_{\lambda}\gamma_i^{(\lambda)}\quad (\mathfrak{p}_1)\quad (i=1,2,\cdots\lambda),\]
und da \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) n. d. V. ein Fundamentalsystem ist, so ist \(\beta\) dann und nur dann modulo \(\mathfrak{p}_1\) ganz, wenn \(u_1\), \(\ldots\) \(u_{\lambda}\) \Sp{ganze} \(p\)-adische Zahlen sind. Genau ebenso zeigt man, daß \(\beta\) nur dann modulo \(\mathfrak{p}_2\) bzw. \(\mathfrak{p}_3\) algebraisch ganz ist, wenn alle Koeffizienten \(v_1\), \(\ldots\) \(v_{\mu}\) bzw. \(w_1\), \(\ldots\) \(w_{\nu}\) ganze \(p\)-adische Zahlen sind; damit ist also unsere Behauptung vollständig bewiesen.

Nun kann man leicht die in der Körperdiskriminante von \(K(\alpha)\) enthaltene Potenz \(D(p)\) der Primzahl \(p\) bestimmen: Erhebt man nämlich die Determinantenrelation \Go{or-eq-1263-7}{(7)} zum Quadrate, so ergibt sich links die Diskriminante des Fundamentalsystemes \Go{or-eq-1263-5}{(5)} modulo \(p\), rechts das Produkt der Körperdiskriminanten modulo \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\). Man erhält also den Satz, welchen ich gleich für den Fall ausspreche, daß \(p\) \(h\) verschiedene Primteiler innerhalb \(K(\alpha)\) besitzt:

Die in der Körperdiskriminante von \(K(\alpha)\) enthaltene Potenz einer beliebigen Primzahl \(p\) ist stets gleich dem Produkte aller zu den verschiedenen Primfaktoren von \(p\) gehörigen Diskriminantenteilern\Sic{156}, d. h. es ist:
\[\EqKey{or-eq-1266-8}D(p)=\prod\limits_{\mathfrak{p}_i|p}D(\mathfrak{p}_i^{0})=\prod p^{f_i(\overline{e}_i-1)}=n(\Pi\mathfrak{p}_i^{\overline{e}_i-1}),\tag{8}\]
wenn:
\[p=\prod_{i=1}^{h}\mathfrak{p}_i^{e_i}\tag{8a}\]
ist, und allgemein \(f_i\) den Grad, \(\overline{e}_i\) die Verzweigungsordnung des Primteilers \(\mathfrak{p}_i\) bedeutet.

Umgekehrt ist ein System von modulo \(p\) ganzen algebraischen Zahlen, dessen Diskriminante genau durch \(p^{\Sigma f_i(\overline{e}_i-1)}\) teilbar ist, stets ein Fundamentalsystem modulo \(p\).

Ist speziell die Primzahl \(p\) in keiner der Ordnungszahlen \(e_i\) ihrer Primteiler \(\mathfrak{p}_i\) als Divisor enthalten, so ist allgemein:
\[\overline{e}_i=e_i,\]
und da \(e_1f_1+\cdots+e_hf_h=n\) ist, so folgt daß in diesem Falle \(D(p)\) genau gleich:
\[p^{n-f}\]
ist, wo:
\[f=f_1+f_2+\cdots+f_h\tag{8b}\] \NFolio{HN08}{232}die Summe der Grade aller verschiedenen Primteiler von \(p\) bedeutet. Ist dagegen auch nur eine der Ordnungszahlen \(e_i\) durch \(p\) teilbar, so ist \(D(p)\) sicher größer als \(p^{n-f}\).

Endlich enthält die Körperdiskriminante die Primzahl \(p\) dann und nur dann garnicht, wenn jeder der \(h\) Primteiler \(\mathfrak{p}_i\) von der Ordnung \(e_i=1\), wenn also kein einziger unter ihnen ein Verzweigungsteiler ist.

Dann und nur dann ist also \(p\) kein Teiler der Körperdiskriminante von \(K(\alpha)\), wenn alle für den Bereich von \(p\) konjugierten \(p\)-adischen Zahlen dieses Körpers nach \Sp{ganzen} Potenzen von \(p\) fortschreiten.

Es seien nun wieder \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\) die in der Primzahl \(p\) enthaltenen von einander verschiedenen Primteiler, dann will ich jetzt allgemeiner alle diejenigen Zahlen von \(K(\alpha)\) betrachten, welche durch ein beliebiges Produkt
\[\mathfrak{d}=\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\tag{9}\]
von Potenzen dieser Divisoren teilbar sind, welche also in bezug auf \(\mathfrak{p}_1\) bzw. \(\mathfrak{p}_2\) und \(\mathfrak{p}_3\) mindestens die Ordnungszahlen \(r_1\) bzw. \(r_2\) und \(r_3\) besitzen. Auch für diese Zahlen können wir sehr leicht ein Fundamentalsystem aus den Fundamentalsystemen für die Divisoren \(\mathfrak{p}_1^{r_1}\), \(\mathfrak{p}_2^{r_2}\), \(\mathfrak{p}_3^{r_3}\) zusammensetzen. In der Tat, seien die \(n=\lambda+\mu+\nu\) Zahlen:
\[\EqKey{or-eq-1271-10}\overline{\gamma}^{(1)},\ldots\overline{\gamma}^{(\lambda)};\overline{\delta}^{(1)},\ldots\overline{\delta}^{(\mu)};\overline{\varepsilon}^{(1)},\ldots\overline{\varepsilon}^{(\nu)}\tag{10}\]
wieder Fundamentalsysteme bzw. für die Multipla der drei Divisorenpotenzen
\[\mathfrak{p}_1^{r_1},\quad \mathfrak{p}_2^{r_2},\quad \mathfrak{p}_3^{r_3},\]
wie sie a. S. 226 flgde. bestimmt wurden, und zwar seien sie wieder wie a. S. 230 von vornherein so angenommen, daß die \(\mu+\nu\) für den Bereich von \(\mathfrak{p}_2\) und \(\mathfrak{p}_3\) zu \(\overline{\gamma}^{(1)}\), \(\ldots\) \(\overline{\gamma}^{(\lambda)}\) konjugierten Zahlen gleich Null sind, und daß das entsprechende für die beiden anderen Partialsysteme \((\overline{\delta}^{(1)},\ldots\overline{\delta}^{(\mu)})\) und \((\overline{\varepsilon}^{(1)},\ldots\overline{\varepsilon}^{(\nu)})\) gilt. Dann beweist man wörtlich ebenso, wie für das System \Go{or-eq-1263-5}{(5)} a. S. 230, daß auch die \(n\) Zahlen \Go{or-eq-1271-10}{(10)} für den Divisor \(\mathfrak{d}\) ein Fundamentalsystem bilden, daß nämlich eine Zahl:
\[\EqKey{or-eq-1271-11}\overline{\beta}=u_1\overline{\gamma}^{(1)}+\cdots+u_{\lambda}\overline{\gamma}^{(\lambda)}+v_1\overline{\delta}^{(1)}+\cdots+v_{\mu}\overline{\delta}^{(\mu)}+w_1\overline{\varepsilon}^{(1)}+\cdots+w_{\nu}\overline{\varepsilon}^{(\nu)}\tag{11}\]
dann und nur dann durch \(\mathfrak{d}\) teilbar ist, wenn die \(n\) Koeffizienten \(u_i\), \(v_k\), \(w_l\) sämtlich ganze rationale \(p\)-adische Zahlen sind. Auch hier ist nämlich die Determinante dieses Systemes genau wie in \Go{or-eq-1263-7}{(7)} a. S. 230
\[\EqKey{or-eq-1271-12}\left|\overline{\gamma}_m^{(i)},\overline{\delta}_m^{(k)},\overline{\varepsilon}_m^{(i)}\Sic{157}\right|=\left|\overline{\gamma}_{k_1}^{(i_1)}\right|\cdot\left|\overline{\delta}_{k_2}^{(i_2)}\right|\cdot\left|\overline{\varepsilon}_{k_3}^{(i_3)}\right|,\tag{12}\] \NFolio{HN08}{233}also von Null verschieden; daher ist jede Zahl \(\overline{\beta}\) sicher in der Form \Go{or-eq-1271-11}{(11)} mit ganzen oder gebrochenen Koeffizienten \(u_i\) darstellbar. Soll aber \(\overline{\beta}\) durch \(\mathfrak{p}_1^{r_1}\) teilbar sein, und beachtet man, daß auch jetzt für den Bereich von \(\mathfrak{p}_1\) die Zahlen \(\overline{\delta}^{(i)}\) und \(\overline{\varepsilon}^{(k)}\) Null sind, so folgt, daß wieder:
\[\overline{\beta}\equiv u_1\overline{\gamma}^{(1)}+\cdots+u_{\lambda}\overline{\gamma}^{(\lambda)}\equiv 0\quad \left(\mon{\mathfrak{p}_1^{r_1}}\right),\]
sein muß, was dann und nur dann möglich ist, wenn die Koeffizienten \(u_1\), \(\ldots\) \(u_{\lambda}\) \Sp{ganze} \(p\)-adische Zahlen sind; und da genau das Entsprechende für die Koeffizienten \(v_k\) und \(w_l\) gilt, so ist unsere Behauptung vollständig bewiesen.

Erhebt man die Determinantenrelation \Go{or-eq-1271-12}{(12)} zum Quadrat, so folgt genau wie in \Go{or-eq-1266-8}{(8)} die Gleichung:
\[\EqKey{or-eq-1272-13}D(\mathfrak{d})=D\left(\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\right)=D\left(\mathfrak{p}_1^{r_1}\right)D\left(\mathfrak{p}_2^{r_2}\right)D\left(\mathfrak{p}_3^{r_3}\right),\tag{13}\]
wo \(D(\mathfrak{d})\) wieder die in der Diskriminante \Go{or-eq-1271-12}{(12)} des Fundamentalsystemes für den Divisor \(\mathfrak{d}\) enthaltene Potenz von \(p\) bedeutet; und da nach der a. S. 228 bewiesenen Gleichung \Go{or-eq-1272-13b}{(13b)}:
\[\EqKey{or-eq-1272-13a}D\left(\mathfrak{p}_i^{r_i}\right)=n\left(\mathfrak{p}_i^{r_i}\right)^{2}\cdot D\left(\mathfrak{p}_i^{0}\right)\tag{13a}\]
ist, so ergibt sich die Gleichung:
\[\EqKey{or-eq-1272-13b}D(\mathfrak{d})=n(\mathfrak{d}^{2})D(p),\tag{13b}\]
wenn \(D(p)\) wieder die Potenz von \(p\) bedeutet, welche in der Diskriminante des Fundamentalsystems für die modulo \(p\) ganzen algebraischen Zahlen enthalten ist.

Ist \((\xi^{(1)},\ldots\xi^{(n)})\) irgend ein Fundamentalsystem für die Multipla von \(\mathfrak{d}\), etwa das in \Go{or-eq-1271-10}{(10)} betrachtete \((\overline{\gamma}^{(i)},\overline{\delta}^{(k)},\overline{\varepsilon}^{(l)})\), und sind \((\eta^{(1)},\ldots\eta^{(n)})\) \(n\) andere Multipla von \(\mathfrak{d}\), so sind die Elemente \(\eta^{(i)}\) durch das System \((\xi^{(1)},\ldots\xi^{(n)})\) in der Form:
\[\eta^{(i)}=\sum c_{ik}\xi^{(k)}\]
mit ganzzahligen \(p\)-adischen Koeffizienten darstellbar, und man zeigt genau ebenso wie a. S. 116, daß das System \((\eta^{(1)},\ldots\eta^{(n)})\) dann und nur dann ebenfalls ein Fundamentalsystem für denselben Divisor ist, wenn die ganzzahlige Determinante \(|c_{ik}|\) eine Einheit modulo \(p\) ist. Da nun die Diskriminanten jener beiden Systeme durch die Gleichung:
\[D(\eta^{(i)})=|c_{ik}|^{2}\cdot D(\xi^{(i)})\]
zusammenhängen, so folgt, daß je zwei Fundamentaldiskriminanten für denselben Divisor \(\mathfrak{d}\) dieselbe Potenz \(D(\mathfrak{d})\) von \(p\) enthalten. Es gilt also der Satz:

\NFolio{HN08}{234}Ein System von \(n\) Vielfachen von \(\mathfrak{d}=\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\) ist dann und nur dann ein Fundamentalsystem für diesen Divisor, wenn seine Diskriminante durch die kleinstmögliche Potenz von \(p\), nämlich genau durch
\[\EqKey{or-eq-1274-13b}D(\mathfrak{d})=n(\mathfrak{d}^{2})D(p)=n(\mathfrak{d}^{2})n(\Pi(\mathfrak{p}_i^{\overline{e}_i-1}))\tag{13b}\]
teilbar ist.

\Head{\SecKey{B9-s5}\HeadMark{B9-h1275}{§ 5. Die vollständige Bestimmung der Körperdiskriminante}§ 5. Die vollständige Bestimmung der Körperdiskriminante.}
Die im vorigen Abschnitte vollständig durchgeführte Untersuchung der Fundamentalsysteme für den Bereich einer beliebigen Primzahl \(p\) gibt uns nun das Mittel, auch die absoluten Fundamentalsysteme für die ganzen Zahlen des Körpers \(K(\alpha)\) genau kennen zu lernen und die Konstitution der Körperdiskriminante, eines der Hauptprobleme der ganzen Theorie, vollständig anzugeben.

Im \Go{or-B9-s5}{§ 5} des fünften Kapitels wurde gezeigt, daß man in dem Körper \(K(\alpha)\) vom \(n^{\text{ten}}\) Grade durch eine endliche Anzahl von Versuchen stets ein System \((\eta^{(1)},\eta^{(2)},\ldots\eta^{(n)})\) von \(n\) ganzen algebraischen Zahlen so bestimmen kann, daß alle und nur die \Sp{ganzen} algebraischen Zahlen von \(K(\alpha)\) in der Form:
\[u_1\eta^{(1)}+u_1\Sic{158}\eta^{(2)}+\cdots+u_n\eta^{(n)}\tag{1}\]
mit ganzzahligen reellen Koeffizienten \(u_i\) darstellbar sind. Ein solches System nannten wir ein Fundamentalsystem für den Körper \(K(\alpha)\). Wir bewiesen nun a. S. 121, VIII und S. 122 IX, daß ein System \((\eta^{(1)},\ldots\eta^{(n)})\) dann und nur dann ein Fundamentalsystem ist, wenn es dieselbe Eigenschaft für den Bereich einer \Sp{jeden} reellen Primzahl \(p\), \(q\), \(\ldots\) besitzt. Nach dem im vorigen Paragraphen bewiesenen Satze kommt diese letzte Eigenschaft einem System \((\eta^{(i)})\) von ganzen Zahlen dann und nur dann in bezug auf die Primzahl \(p\) zu, wenn seine Diskriminante genau durch das über alle Primteiler \(\mathfrak{p}_i\) von \(p\) erstreckte Produkt:
\[n(\Pi(\mathfrak{p}_i^{\overline{e}_i-1}))\]
teilbar ist. Da nun genau derselbe\Sic{159} für jede der unendlich vielen reellen Primzahlen \(p\), \(q\), \(\ldots\) gilt, so folgt jetzt, daß ein System von \(n\) ganzen algebraischen Zahlen \((\eta^{(1)},\eta^{(2)},\cdots\eta^{(n)})\), dann und nur dann ein absolutes Fundamentalsystem für den Körper \(K(\alpha)\), daß also seine Diskriminante:
\[D(\eta^{(1)},\eta^{(2)},\ldots\eta^{(n)})=\left|\eta_k^{(i)}\right|^{2}\]
dann und nur dann die Körperdiskriminante ist, wenn dieselbe abgesehen vom Vorzeichen gleich
\NFolio{HN08}{235}\[\EqKey{or-eq-1277-2}n\left(\prod\limits_{\mathfrak{p}}\mathfrak{p}^{\overline{e}-1}\right)=\prod\limits_{(\mathfrak{p})}p^{f(\overline{e}-1)}\tag{2}\]
ist, wo das Produkt über \Sp{alle unendlich vielen} Primteiler \(\mathfrak{p}\) des ganzen Körpers \(K(\alpha)\) erstreckt wird, und jedesmal \(p\) die zu \(\mathfrak{p}\) gehörige Primzahl, \(\overline{e}\) die Verzweigungsordnung von \(\mathfrak{p}\) bedeutet.

Die Diskriminante eines jeden Systems von \(n\) linear unabhängigen ganzen algebraischen Zahlen ist eine von Null verschiedene ganze rationale Zahl, und ist also stets gleich dem Produkte \Sp{einer endlichen Anzahl} gleicher oder verschiedener Primteiler \(\mathfrak{p}\). Hieraus folgt, daß das obige Produkt \Go{or-eq-1277-2}{(2)} auch nur eine endliche Anzahl von Primteilern \(\mathfrak{p}\) enthalten, d. h. daß nur für eine endliche Anzahl derselben \(\overline{e}>1\) sein kann. Es ergibt sich also der wichtige Satz:

In jedem Körper \(K(\alpha)\) gibt es nur eine endliche Anzahl von Verzweigungsteilern.

\noindent Ich nenne nun das über alle Primdivisoren \(\mathfrak{p}\) von \(K(\alpha)\), oder, was nach der soeben gemachten Bemerkung dasselbe ist, das nur über die Verzweigungsteiler von \(K(\alpha)\) erstreckte Produkt
\[\mathfrak{Z}=\prod\mathfrak{p}^{\overline{e}-1}\tag{3}\]
den \Sp{Verzweigungsdivisor oder den Verzweigungsteiler von} \(K(\alpha)\). Dann ergibt sich jetzt das folgende schöne und für die ganze Theorie der algebraischen Zahlen grundlegende Resultat:

Die Körperdiskriminante eines beliebigen Körpers \(K(\alpha)\) ist durch die Gleichung
\[D(\alpha)=\pm n(\mathfrak{Z})\tag{4}\]
bis auf das Vorzeichen vollständig bestimmt.

\noindent Im allgemeinen enthält der Verzweigungsdivisor \(\mathfrak{Z}\) jeden Primteiler \(\mathfrak{p}\) in der \((e-1)^{\text{ten}}\) Potenz, wenn \(e\) die Ordnung von \(\mathfrak{p}\) ist. Nur für diejenigen Primteiler, deren Ordnung durch die zugehörige Primzahl \(p\) teilbar ist, ist \(\overline{e}>e\). Da die Ordnung \(e\) eines Primteilers höchstens gleich \(n\) sein kann, so kann \(\mathfrak{Z}\) höchstens die Primteiler derjenigen Primzahlen \(p\), welche gleich oder kleiner als \(n\) sind, in höherer als der \((e-1)^{\text{ten}}\) Potenz enthalten, aber auch diese nur, wenn dann \(e\) durch \(p\) teilbar ist. So tritt für einen Körper \(K(\alpha)\) stets nur eine ganz kleine Anzahl von solchen höheren Potenzen von Primfaktoren in dem Verzweigungsteiler auf; aber diese kommen auch wirklich vielfach vor, und es erscheint als ein wesentlicher Vorzug der hier auseinandergesetzten Theorie, daß diese hier keine Ausnahmestellung einnehmen, und der Untersuchung auch nicht die geringste Schwierigkeit bieten.

\NFolio{HN08}{236}Durch die vorige Untersuchung ist die Körperdiskriminante nur bis auf das Vorzeichen bestimmt worden. Aber auch dieses läßt sich leicht angeben und zwar mit Hilfe einer Methode, welche die volle Analogie zwischen der bis jetzt durchgeführten Untersuchung der Teilbarkeit der algebraischen Zahlen mit den später zu gebenden Betrachtungen über die Größe der algebraischen Zahlen deutlich hervortreten läßt.

Zunächst ist klar, daß alle von Null verschiedenen Diskriminanten in dem Körper \(K(\alpha)\) dasselbe Vorzeichen haben, da je zwei sich nur um das Quadrat einer rationalen Zahl, nämlich der Substitutionsdeterminante unterscheiden. Also braucht man nur festzustellen, welches Vorzeichen z. B. das Produkt \(d(f(x))=\Pi(\alpha_i-\alpha_k)^{2}\) der quadrierten Wurzeldifferenzen der Grundgleichung:
\[f(x)=0\]
besitzt, welches ja nach \Go{or-eq-1338-7c}{(7c)} a. S. 105 mit der Diskriminante \(D(f(x))\) jener Gleichung durch die Relation:
\[\EqKey{or-eq-1284-5}d(f(x))=(-1)^{\frac{n(n-1)}{2}}D(f(x))\tag{5}\]
zusammenhängt.

Ist nun:
\[\EqKey{or-eq-1285-6}f(x)=f_1(x)f_2(x)\ldots f_h(x)\tag{6}\]
die Zerlegung der Funktion \(f(x)\) in ihre reellen irreduktiblen Faktoren, d. h. in ihre reellen Linearfaktoren, bzw. in die reellen Faktoren zweiten Grades:
\[(x-(a-bi))(x-(a+bi))=x^{2}-2ax+(a^{2}+b^{2}),\tag{6a}\]
deren Linearfaktoren immer je zwei konjugierten komplexen Wurzeln entsprechen, so ergibt sich aus der Gleichung \Go{or-eq-1285-6}{(6)}, wenn man auf beiden Seiten zu den quadrierten Wurzeldifferenzen übergeht\Fn{Diese Gleichung folgt entweder direkt, oder aus der entsprechenden Diskriminantengleichung in \Go{or-eq-1285-7}{(7)} a. S. 60, wenn man dort nach \Go{or-eq-1284-5}{(5)} \(D(h(x))\), \(D(k(x))\) und \(D(h(x)k(x))\) durch \(d(h(x))\), \(d(k(x))\) und \(d(h(x)k(x))\) ersetzt und beachtet, daß dann das Vorzeichen \((-1)^{\alpha\beta}\) fortfällt.}:
\[\EqKey{or-eq-1285-7}d(f(x))=\prod\limits_{i}d(f_i)\cdot\prod\limits_{i>k}R^{2}(f_i,f_k),\tag{7}\]
und da die reellen Quadratzahlen \(R^{2}(f_i,f_k)\) alle positiv sind, so erhält man durch Übergang zu den Vorzeichen:
\[\operatorname{sgn}d(f(x))=\prod\limits_{i}\operatorname{sgn}d(f_i(x)),\] \NFolio{HN08}{237}wenn allgemein \(\operatorname{sgn}(a)\) das Vorzeichen der Zahl \(a\) bedeutet. Nun ist aber für einen reellen Linearfaktor, bzw. für einen irreduktiblen reellen Faktor zweiten Grades:
\[d(x-\alpha)=\alpha^{2},\quad d\left((x-(a-bi))(x-(a+bi))\right)=(2bi)^{2}=-4b^{2},\]
d. h. ihre Vorzeichen sind bzw. positiv und negativ. Ist also allgemein der irreduktible Faktor \(f_i(x)\) vom Grade \(\mathfrak{f}_i\), wo \(\mathfrak{f}_i\) gleich \(1\) oder gleich \(2\) sein kann, so ist
\[\operatorname{sgn}d(f_i(x))=(-1)^{\mathfrak{f}_i-1},\]
und hieraus folgt sofort, wenn man noch beachtet, daß offenbar
\[\mathfrak{f}_1+\mathfrak{f}_2+\cdots+\mathfrak{f}_h=n\]
ist:
\[\operatorname{sgn}d(f(x))=\prod(-1)^{\mathfrak{f}_i-1}=(-1)^{n-h}.\tag{8}\]

Die sämtlichen Diskriminanten der\Sic{160} Körpers \(K(\alpha)\) sind also positiv oder negativ, je nachdem die Differenz \(n-h\) aus dem Grade des Körpers und der Anzahl \(h\) der irreduktiblen reellen Faktoren der Grundgleichung gerade oder ungerade ist.

Hierdurch ergibt sich also für die Körperdiskriminante \(D(\alpha)\) die folgende auch dem Vorzeichen nach bestimmte Darstellung:
\[D(\alpha)=(-1)^{n-h}n(\mathfrak{Z})\tag{9}\]

\Head{\SecKey{B9-s6}\HeadMark{B9-h1288}{§ 6. Die Ideale J(d) des Körpers K(α). Die Fundamentalsysteme für ein Ideal und ihre Diskriminanten}§ 6. Die Ideale \(J(\mathfrak{d})\) des Körpers \(K(\alpha)\). Die Fundamentalsysteme für ein Ideal und ihre Diskriminanten.}
Die Fundamentalaufgabe für alle Teilbarkeitsfragen in der Theorie der algebraischen Zahlen hatte ich bereits am Anfang des achten Kapitels einfach formuliert; mit Hilfe der soeben durchgeführten Betrachtungen kann sie jetzt ohne Schwierigkeit gelöst werden. Ich sprach diese Aufgabe folgendermaßen aus:

Es sei:
\[\mathfrak{d}=\mathfrak{p}^{h}\mathfrak{q}^{k}\mathfrak{r}^{l}\ldots\mathfrak{t}^{m}\]
ein beliebiger algebraischer Divisor des Körpers \(K(\alpha)\); es sollen alle Vielfachen von \(\mathfrak{d}\) innerhalb \(K(\alpha)\) gefunden werden.

Ist speziell \(\mathfrak{d}=1\), so sind alle Multipla von \(\mathfrak{d}\) die sämtlichen \Sp{ganzen} algebraischen Zahlen von \(K(\alpha)\); wir haben bewiesen, daß sie alle durch ein Fundamentalsystem \((\zeta^{(1)},\cdots\zeta^{(n)})\) homogen und ganzzahlig darstellbar sind, welches durch eine endliche Anzahl von Versuchen gefunden werden kann, und dessen Diskriminante \((-1)^{n-h}n(\mathfrak{Z})\) wir im vorigen Abschnitte genau bestimmt haben. Genau die entsprechenden \NFolio{HN08}{238}Resultate gelten nun für den Bereich aller Vielfachen von \(\mathfrak{d}\).

Alle Multipla von \(\mathfrak{d}\) bilden einen durch diesen Divisor vollständig charakterisierten Bereich, welcher durch \(\mathfrak{J}(\mathfrak{d})\) bezeichnet, und falls einmal ein Name erwünscht sein sollte, nach \Sp{Dedekind} \Sp{das zu \(\mathfrak{d}\) gehörige Ideal} genannt werden soll.

Für die dem Bereiche \(\mathfrak{J}(\mathfrak{d})\) zugehörigen Multipla von \(\mathfrak{d}\) bestehen dann offenbar die folgenden Sätze:

1. Sind \(\zeta^{(1)}\), \(\ldots\) \(\zeta^{(r)}\) Multipla von \(\mathfrak{d}\), so ist auch jede Zahl
\[\eta=u_1\zeta^{(1)}+u_2\zeta^{(2)}+\cdots+u_r\zeta^{(r)}\]
ein Vielfaches von \(\mathfrak{d}\), falls die Koeffizienten \(u_i\) \Sp{ganze} rationale Zahlen sind.

2. Jede Zahl \(\eta\) des Körpers \(K(\alpha)\) kann mit einer solchen ganzen rationalen Zahl \(g\) multipliziert werden, daß das Produkt:
\[\zeta=g\eta\]
ein Multiplum von \(\mathfrak{d}\) wird, also dem Bereiche \(\mathfrak{J}(\mathfrak{d})\) angehört.

Ist nämlich \(\eta\) kein Multiplum von \(\mathfrak{d}\), ist also
\[\frac{\eta}{\mathfrak{d}}=\frac{\mathfrak{z}}{\mathfrak{n}}\]
in der reduzierten Form noch nicht ein ganzer Divisor, und ist \(g\) die kleinste ganze rationale Zahl, welche durch den reduzierten Nenner \(\mathfrak{n}\) von \(\frac{\eta}{\mathfrak{d}}\) teilbar ist, so ist \(g\eta\) durch \(\mathfrak{d}\) teilbar und gehört also dem Bereiche \(\mathfrak{J}(\mathfrak{d})\) an.

3. Aus dem vorigen Satze folgt, daß man stets ein System von \(n\) linear unabhängigen Vielfachen von \(\mathfrak{d}\) in dem Körper \(K(\alpha)\) finden kann.

Ist nämlich \((\eta^{(1)},\ldots\eta^{(n)})\) irgend ein System von \(n\) linear unabhängigen Zahlen von \(K(\alpha)\), dessen Diskriminante \(D(\eta^{(i)})\) also nicht Null ist, und sind nicht alle seine Elemente Multipla von \(\mathfrak{d}\), so kann man sie mit solchen ganzen Zahlen \(g_1\), \(\ldots\) \(g_n\) multiplizieren, daß die \(n\) Zahlen \(\zeta^{(i)}=g_i\eta^{(i)}\) alle \(\mathfrak{d}\) enthalten, und da die Determinante:
\[\left|\zeta_i^{(1)},\ldots\zeta_i^{(n)}\right|=\left|g_1\eta_i^{(1)},g_2\eta_i^{(2)},\ldots g_n\eta_i^{(n)}\right|=g_1g_2\ldots g_n\left|\eta_i^{(1)},\ldots\eta_i^{(n)}\right|\]
offenbar ebenfalls von Null verschieden ist, so ist unsere Behauptung bewiesen.

Ist nun \((\zeta^{(1)},\zeta^{(2)},\ldots\zeta^{(n)})\) irgend ein System von Vielfachen von \(\mathfrak{d}\) mit nicht verschwindender Diskriminante, so ist jede Zahl \(\zeta\) von \(K(\alpha)\) auf eine einzige Weise in der Form:
\NFolio{HN08}{239}\[\zeta=u_1\zeta^{(1)}+\cdots+u_n\zeta^{(n)}\]
mit rationalen Koeffizienten darstellbar, und \(\zeta\) ist sicher ebenfalls ein Multiplum von \(\mathfrak{d}\), wenn alle Koeffizienten \(u_i\) ganze Zahlen sind. Dagegen kann \(\zeta\) auch durch \(\mathfrak{d}\) teilbar sein, wenn nicht alle \(u_i\) ganze Zahlen sind, aber man beweist genau ebenso wie a. S. 112--115 die Richtigkeit des folgenden Satzes:

Man kann für einen beliebigen Divisor \(\mathfrak{d}\) stets ein \Sp{Fundamentalsystem} \((\xi^{(1)},\ldots\xi^{(n)})\), d. h. ein System von \(n\) solchen Vielfachen von \(\mathfrak{d}\) finden, daß jedes Multiplum \(\xi\) auf eine einzige Weise in der Form:
\[\xi=u_1\xi^{(1)}+\cdots+u_n\xi^{(n}\Sic{161}\]
mit \Sp{ganzzahligen} Koeffizienten darstellbar ist.

Beim Beweise dieses Satzes können wir den Divisor \(\mathfrak{d}\) als ganz annehmen; denn ist \(\mathfrak{d}\) gebrochen, und \(g\) eine solche ganze rationale Zahl, daß
\[\mathfrak{d}_0=g\mathfrak{d}\]
ein ganzer Divisor ist, und ist dann:
\[\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)}\]
ein Fundamentalsystem für den ganzen Divisor \(\mathfrak{d}_0\), so ist offenbar
\[\frac{\xi^{(1)}}{g},\frac{\xi^{(2)}}{g},\ldots\frac{\xi^{(n)}}{g}\]
ein Fundamentalsystem für den gebrochenen Divisor \(\frac{\mathfrak{d}_0}{g}=\mathfrak{d}\); denn eine Zahl \(\xi\) enthält ja dann und nur dann den Divisor \(\mathfrak{d}_0\), wenn \(\frac{\xi}{g}\) den Teiler \(\frac{\mathfrak{d}_0}{g}\) besitzt.

Ist nun \(\mathfrak{d}\) ein beliebiger ganzer Teiler, und ist \((\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) ein linear unabhängiges System von \(n\) ganzen algebraischen durch \(\mathfrak{d}\) teilbaren Zahlen, so beweist man genau wie a. S. 112 den Satz:

Eine Zahl:
\[\xi=\frac{v_1\xi^{(1)}+v_2\xi^{(2)}+\cdots+v_n\xi^{(n)}}{d}\tag{1}\]
kann nur dann ein Multiplum von \(\mathfrak{d}\) sein, wenn bei ihrer Darstellung durch das System \((\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) der Nenner \(d\) gleich der Diskriminante des Systems \((\xi^{(1)},\ldots\xi^{(n)})\) ist.

Es sei nun \(s\) eine der Zahlen \(1\), \(2\), \(\ldots\) \(n\); ich betrachte dann ebenso wie a. a. O. alle diejenigen Multipla von \(\mathfrak{d}\):
\NFolio{HN08}{240}\[\gamma^{(s)}=\frac{v_1\xi^{(1)}+\cdots+v_s\xi^{(s)}}{d},\tag{1a}\]
in deren Zähler die Koeffizienten nicht negativ und höchstens gleich \(d\) sind; unter diesen sei
\[\beta^{(s)}=\frac{v_1^{(s)}\xi^{(1)}+\cdots+v_s^{(s)}\xi^{(s)}}{d}\tag{1b}\]
diejenige oder eine von denen, bei welchen der Koeffizient \(v_s^{(s)}\) von \(\xi^{(s)}\) möglichst klein, aber nicht Null ist. Dann beweist man genau wie a. S. 114 daß für jede andere Zahl \(\gamma^{(s)}\) der entsprechende Koeffizient \(v_s\) durch diesen kleinsten Koeffizienten \(v_s^{(s)}\) teilbar sein muß. Sind also wieder die \(n\) Zahlen:
\[\EqKey{or-eq-1304-2}\begin{aligned}\beta^{(1)}&=\frac{v_1^{(1)}\xi^{(1)}}{d},\\ \beta^{(2)}&=\frac{v_1^{(2)}\xi^{(1)}+v_2^{(2)}\xi^{(2)}}{d},\\ \beta^{(3)}&=\frac{v_1^{(3)}\xi^{(1)}+v_2^{(3)}\xi^{(2)}+v_3^{(3)}\xi^{(3)}}{d},\\ \vdots\\ \beta^{(n)}&=\frac{v_1^{(n)}\xi^{(1)}+v_2^{(n)}\xi^{(2)}+\cdots+v_n^{(n)}\xi^{(n)}}{d}\end{aligned}\tag{2}\]
ein vollständiges System von \(n\) Vielfachen von \(\mathfrak{d}\), in welchen bzw. die Koeffizienten \(v_1^{(1)}\), \(v_2^{(2)}\), \(\ldots\) \(v_n^{(n)}\) positiv und möglichst klein sind, so beweist man wörtlich ebenso, wie a. S. 115, daß alle und nur die Multipla von \(\mathfrak{d}\) auf eine einzige Weise in der Form
\[u_1\beta^{(1)}+\cdots+u_n\beta^{(n)}\tag{3}\]
mit \Sp{ganzzahligen} Koeffizienten darstellbar sind, daß also diese \(n\) Zahlen \Go{or-eq-1304-2}{(2)} wirklich ein Fundamentalsystem für den Divisor \(\mathfrak{d}\) bilden.

Jedes andere Fundamentalsystem \((\gamma^{(1)},\ldots\gamma^{(n)})\) für denselben Divisor geht aus \Sp{einem} solchen, etwa aus dem soeben gefundenen \((\beta^{(1)},\ldots\beta^{(n)})\) durch eine ganzzahlige Substitution
\[\EqKey{or-eq-1305-4}\gamma^{(i)}=\sum\limits_{k}c_{ik}\beta^{(k)}\tag{4}\]
hervor, deren Determinante \(|c_{ik}|=\pm 1\) ist.

Dies folgt ohne jede Änderung aus dem für die absoluten Fundamentalsysteme a. S. 116--117 geführten Beweise; und durch Übergang zu den Diskriminanten ergibt sich auch hier aus \Go{or-eq-1305-4}{(4)} die Gleichung:
\[d(\gamma^{(1)},\ldots\gamma^{(n)})=|c_{ik}|^{2}\cdot d(\beta^{(1)},\ldots\beta^{(n)}).\tag{5}\] \NFolio{HN08}{241}Da das System der \(n\) Vielfachen \(\gamma^{(i)}\) von \(\mathfrak{d}\) dann und nur dann ein Fundamentalsystem für diesen Divisor ist, wenn die ganzzahlige Determinante \(|c_{ik}|=\pm 1\) ist, so gilt auch hier der Satz:

Ein System von \(n\) Vielfachen von \(\mathfrak{d}\) ist dann und nur dann ein Fundamentalsystem für \(\mathfrak{d}\), wenn seine Diskriminante möglichst klein ist.

Unter Benutzung des am Schlusse von \Go{or-B9-s4}{§ 4} hergeleiteten Resultates ist es nun leicht, die s. g. \Sp{Fundamentaldiskriminante für einen Divisor \(\mathfrak{d}\)}, d. h. die Diskriminante des zu \(\mathfrak{d}\) gehörigen Fundamentalsystemes zu bestimmen. Es sei nämlich \(p\) irgend eine reelle Primzahl, welche wieder der Einfachheit wegen innerhalb \(K(\alpha)\) nur die drei voneinander verschiedenen Primfaktoren \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\), jeden einzelnen aber ev. auch mehr als einmal enthalten möge. Ferner sei
\[\mathfrak{d}_p=\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\tag{6}\]
das Produkt der in \(\mathfrak{d}\) enthaltenen Potenzen von \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) und \(\mathfrak{p}_3\); dann sind die Exponenten \(r_i\) im allgemeinen gleich Null und nur dann von Null verschieden, wenn der bezügliche Primteiler \(\mathfrak{p}_i\) wirklich in \(\mathfrak{d}\) vorkommt. Ist dann \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(n)})\) ein Fundamentalsystem für den Divisor \(\mathfrak{d}\), so ist dasselbe System auch ein Fundamentalsystem für das in \(\mathfrak{d}\) enthaltene Produkt \(\mathfrak{d}_p=\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\); denn einmal sind in der Form
\[\EqKey{or-eq-1308-7}u_1\gamma^{(1)}+u_2\gamma^{(2)}+\cdots+u_n\gamma^{(n)}\tag{7}\]
mit \Sp{ganzen \(p\)-adischen} Koeffizienten nur Multipla von \(\mathfrak{d}_p\) enthalten, weil ja alle Elemente \(\gamma^{(i)}\) durch \(\mathfrak{d}\), also auch durch \(\mathfrak{d}_p\) teilbar sind. Wäre andererseits auch nur eine solche Zahl mit gebrochenen \(p\)-adischen Koeffizienten
\[\frac{v_1\gamma^{(1)}+v_2\gamma^{(2)}+\cdots+v_n\gamma^{(n)}}{p}\tag{7a}\]
durch \(\mathfrak{d}_p\) teilbar, so zeigt man genau wie a. S. 121 Mitte, daß dann auch ihr nullter Näherungswert, d. h. die \Sp{gewöhnliche} algebraische Zahl:
\[\EqKey{or-eq-1308-7b}\beta_0=\frac{v_1^{(0)}\gamma^{(1)}+v_2^{(0)}\gamma^{(2)}+\cdots+v_n^{(0)}\gamma^{(n)}}{p}\tag{7b}\]
durch \(\mathfrak{d}_p\) divisibel sein muß, weil der fortgelassene Teil nach \Go{or-eq-1308-7}{(7)} sicher ein Multiplum von \(\mathfrak{d}_p\) ist. Da aber dieser Quotient \(\beta_0\) alle nicht in \(p\) enthaltenen Primteiler von \(\mathfrak{d}\) ebenso oft enthält, als \(\mathfrak{d}\) selbst, und da soeben bewiesen wurde, daß dasselbe auch für \(\mathfrak{p}_1^{r_1}\), \(\mathfrak{p}_2^{r_2}\) und \(\mathfrak{p}_3^{r_3}\) gilt, so wäre dieser Quotient eine algebraische durch \(\mathfrak{d}\) teilbare Zahl; das System \((\gamma^{(1)},\ldots\gamma^{(n)})\) wäre also entgegen unserer Annahme noch kein Fundamentalsystem für \(\mathfrak{d}\); damit ist unsere Behauptung bewiesen.

\NFolio{HN08}{242}Wir wissen aber nach dem Satze \Go{or-eq-1272-13}{(13)} a. S. 233, welche Potenz von \(p\) die Diskriminante eines Fundamentalsystems für einen Divisor \(\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\) enthält; da nun dieselbe Potenz von \(p\) in der Diskriminante von \((\gamma^{(1)},\ldots\gamma^{(n)})\) auftreten muß, und da dasselbe für eine jede reelle Primzahl gilt, so ergibt sich die wichtige Gleichung:
\[\EqKey{or-eq-1309-8}D(\mathfrak{d})=\pm\prod\limits_{(\mathfrak{p})}D(\mathfrak{p}^{r}),\tag{8}\]
wo sich das Produkt rechts auf alle unendlich vielen Primteiler \(\mathfrak{p}\) von \(K(\alpha)\) erstreckt, und wo \(\mathfrak{p}^{r}\) jedesmal diejenige Potenz von \(\mathfrak{p}\) bedeutet welche in \(\mathfrak{d}\) enthalten ist. Nach dem a. S. 228 \Go{or-eq-1272-13a}{(13a)} und \Go{or-eq-1274-13b}{(13b)} bewiesenen Satze besteht endlich die Gleichung:
\[D(\mathfrak{p}^{r})=n((\mathfrak{p}^{r})^{2})n(\mathfrak{p}^{\overline{e}-1}),\tag{8a}\]
also ergibt die Substitution dieses Wertes in \Go{or-eq-1309-8}{(8)}:
\[D(\mathfrak{p}^{r}\Sic{162})=n\left(\left(\prod\limits_{\mathfrak{p}}\mathfrak{p}^{r}\right)^{2}\right)\cdot n\left(\prod\limits_{\mathfrak{p}}\mathfrak{p}^{\overline{e}-1}\right);\]
oder da nach unserer Definition:
\[\begin{gathered}\prod\mathfrak{p}^{r}=\mathfrak{d},\\ \prod\mathfrak{p}^{\overline{e}-1}=\mathfrak{Z}\end{gathered}\]
ist, weil ja jeder Exponent \(r\) angibt, wie oft der zugehörige Divisor \(\mathfrak{p}\) in \(\mathfrak{d}\) enthalten ist, so folgt endlich bei Berücksichtigung des auch hier auftretenden Vorzeichens die Fundamentalgleichung:
\[\EqKey{or-eq-1309-9}D(\mathfrak{d})=(-1)^{n-f}\Sic{163}n(\mathfrak{d}^{2}\mathfrak{Z}).\tag{9}\]

\Head{\SecKey{B9-s7}\HeadMark{B9-h1310}{§ 7. Charakteristische Eigenschaften der Fundamentalsysteme für einen Divisor}§ 7. Charakteristische Eigenschaften der Fundamentalsysteme für einen Divisor.}
Das soeben gefundene Resultat liefert leicht eine notwendige und hinreichende Bedingung dafür, daß ein vorgelegtes System:
\[\EqKey{or-eq-1311-1}(\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\tag{1}\]
ein Fundamentalsystem für ein Ideal \(I(\mathfrak{D})\) ist, und läßt uns, falls dies der Fall sein sollte, auch sofort den Divisor \(\mathfrak{D}\) erkennen, für welchen die \(n\) Zahlen \Go{or-eq-1311-1}{(1)} ein Fundamentalsystem bilden. Es gilt nämlich der folgende merkwürdige Satz:

Ist \((\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) ein beliebiges System von ganzen oder gebrochenen algebraischen Zahlen, und
\NFolio{HN08}{243}\[\mathfrak{D}=(\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\tag{1a}\]
der größte gemeinsame Teiler seiner \(n\) Elemente, so ist dieses System dann und nur dann ein Fundamentalsystem für einen Divisor, wenn die Gleichung besteht:
\[\EqKey{or-eq-1312-1b}d(\xi^{(i)})=|\xi_k^{(i)}|^{2}=\pm n(\mathfrak{D}^{2}\mathfrak{Z}),\tag{1b}\]
und zwar ist in diesem Falle jener Divisor genau gleich \(\mathfrak{D}\).

In der Tat, ist der Divisor \(\mathfrak{D}=(\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) der größte gemeinsame Teiler der \(n\) Elemente \(\xi^{(i)}\), so sind offenbar alle algebraischen Zahlen:
\[w=u_1\xi^{(1)}+\cdots+u_n\xi^{(n)}\]
mit ganzzahligen Koeffizienten \(u_i\) Multipla von \(\mathfrak{D}\), und zwar ist \(\mathfrak{D}\) der \Sp{größte} gemeinsame Teiler aller dieser unendlich vielen Zahlen \(w\), denn man kann ja die \(u_k\) stets so wählen, daß das zugehörige \(w\) einen beliebigen Primteiler \(\mathfrak{p}\) genau so oft enthält, als \(\mathfrak{D}\) selbst; ist nämlich \(\xi^{(i)}\) ein Element jenes Systemes, welches genau durch die in \(\mathfrak{D}\) enthaltene Potenz von \(\mathfrak{p}\) teilbar ist, so setze man \(u_i=1\) und alle anderen \(u_l=0\). Ist also \((\xi^{(1)},\ldots\xi^{(n)})\) überhaupt ein Fundamentalsystem für einen Divisor, so muß dieser gleich \(\mathfrak{D}\) sein.

Es sei nun \((\eta^{(1)},\ldots\eta^{(n)})\) ein Fundamentalsystem für diesen Divisor \(\mathfrak{D}\), so ist nach dem im vorigen Paragraphen bewiesenen Satze \Go{or-eq-1309-9}{(9)}:
\[|\eta_k^{(i)}|^{2}=\pm n(\mathfrak{D}^{2}\mathfrak{Z}).\]
Da ferner alle \(n\) Zahlen \(\xi^{(i)}\) auch \(\mathfrak{D}\) enthalten, also durch das System \((\eta^{(1)},\ldots\eta^{(n)})\) darstellbar sind, so bestehen die \(n\) Gleichungen mit ganzzahligen Koeffizienten:
\[\xi^{(i)}=\sum\limits_{k}c_{ik}\eta^{(k)},\]
d. h. es ist:
\[\EqKey{or-eq-1314-1c}d(\xi^{(i)})=|c_{ik}|^{2}\cdot d(\eta^{(k)})=\pm|c_{ik}|^{2}\cdot n(\mathfrak{D}^{2}\mathfrak{Z}).\tag{1c}\]
Dann und nur dann, wenn \(|c_{ik}|^{2}=1\) ist, ist auch umgekehrt das System \((\eta^{(k)})\) durch \((\xi^{(i)})\) ganzzahlig ausdrückbar, nur dann ist also \((\xi^{(1)},\ldots\xi^{(n)})\) ein Fundamentalsystem für den Divisor \(\mathfrak{D}\); und da dann \Go{or-eq-1314-1c}{(1c)} in \Go{or-eq-1312-1b}{(1b)} übergeht, so ist damit der verlangte Beweis erbracht.

Ich will jetzt einen anderen Ausdruck für die notwendige und hinreichende Bedingung dafür angeben, daß ein System \((\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) ein Fundamentalsystem für einen Divisor ist; zu diesem Zwecke schreibe ich die obige Gleichung \Go{or-eq-1312-1b}{(1b)} in einer anderen, aber völlig äquivalenten Form: Es seien nämlich \(\mathfrak{D}_p\), \(\mathfrak{Z}_p\) und \(d(\xi^{(1)}\ldots\xi^{(n)})_p\) diejenigen Potenzen der zu \(p\) gehörigen Primteiler bzw. von \(p\) selbst, welche in \(\mathfrak{D}\), \(\mathfrak{Z}\) \NFolio{HN08}{244}und \(d(\xi^{(1)},\ldots\xi^{(n)})\) enthalten sind. Ziehen wir dann aus der Gleichung \Go{or-eq-1312-1b}{(1b)} links und rechts den auf die\Sic{164} Primzahl \(p\) gehörigen Teil heraus, so ergibt sich die speziellere Gleichung:
\[d(\xi^{(1)},\ldots\xi^{(n)})_p=n(\mathfrak{D}_p^{2}\mathfrak{Z}_p);\tag{1d}\]
da aber das über alle Primzahlen \(p\) erstreckte Produkt der beiden Seiten dieser Gleichung wieder die vorige Gleichung \Go{or-eq-1312-1b}{(1b)} ergibt, so sind beide Bedingungen einander äquivalent. Wir können also das jetzt erlangte Resultat folgendermaßen aussprechen:

Ein System \((\xi^{(1)},\ldots\xi^{(n)})\) ist dann und nur dann ein Fundamentalsystem für die Multipla eines Divisors \(\mathfrak{D}\), wenn dasselbe für den Bereich einer jeden Primzahl \(p\) ein Fundamentalsystem für die Multipla des zugehörigen Divisors \(\mathfrak{D}_p\) ist. Ist dies umgekehrt der Fall, und ist für den Bereich einer jeden Primzahl \(p\) \(\mathfrak{D}_p\) derjenige Divisor, für welchen \((\xi^{(i)})\) ein Fundamentalsystem ist, so ist der zu diesem Systeme gehörige Divisor \(\mathfrak{D}\) gleich dem über alle reellen Primzahlen \(p\) erstreckten Produkte:
\[\EqKey{or-eq-1316-2}\mathfrak{D}=\prod\limits_{(p)}\mathfrak{D}_p.\tag{2}\]
Da man den zu einem Fundamentalsysteme \((\xi^{(1)},\ldots\xi^{(n)})\) zugehörigen Divisor \(\mathfrak{D}_p\), wie jetzt gezeigt werden wird, sehr leicht bestimmen kann, so liefert die Gleichung \Go{or-eq-1316-2}{(2)} ein höchst einfaches Mittel, den zu einem Fundamentalsystem gehörigen Divisor \(\mathfrak{D}\) zu finden.

Es sei nämlich \((\xi^{(i)})\) ein Fundamentalsystem für die Multipla eines Divisors \(\mathfrak{D}\) und es sei wieder wie a. S. 241:
\[\mathfrak{D}_p=\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\tag{3}\]
der zu einer beliebigen Primzahl
\[\EqKey{or-eq-1317-4}p=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\mathfrak{p}_3^{e_3}\tag{4}\]
gehörige Divisor von \(\mathfrak{D}\). Dann ist dieses System \((\xi^{(i)})\) dann und nur dann ein Fundamentalsystem für die Multipla von \(\mathfrak{D}_p\), wenn es für den Bereich von \(p\) äquivalent ist einem Systeme:
\[\gamma^{(1)},\ldots\gamma^{(\lambda)};\delta^{(1)},\ldots\delta^{(\mu)};\varepsilon^{(1)}\ldots\varepsilon^{(\nu)},\]
dessen drei Teile \((\gamma^{(i)})\), \((\delta^{(k)})\), \((\varepsilon^{(l)})\) bzw. Fundamentalsysteme für die Multipla von \(\mathfrak{p}_1^{r_1}\), \(\mathfrak{p}_2^{r_2}\), \(\mathfrak{p}_3^{r_3}\) sind, und die wieder so gewählt werden können, daß die zu \(\mathfrak{p}_2\) und \(\mathfrak{p}_3\) gehörigen Entwicklungen der Zahlen \((\gamma^{(i)})\) gleich Null sind usw. Ich will das aus \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) und seinen \(\lambda\) für den Bereich von \(\mathfrak{p}_1\) Konjugierten gebildete System:
\NFolio{HN08}{245}\[(\Gamma_{r_1}^{(1)})=\begin{pmatrix}\gamma_1^{(1)},&\cdots&\gamma_1^{(\lambda)}\\ \vdots&&\\ \gamma_{\lambda}^{(1)},&\cdots&\gamma_{\lambda}^{(\lambda)}\end{pmatrix}\tag{5}\]
\Sp{ein Partialsystem der \({r_1}^{\text{ten}}\) Ordnung} nennen, wenn es ein Fundamentalsystem für die Vielfachen von \(\mathfrak{p}_1^{r_1}\) ist, und die entsprechende Bezeichnung soll für die anderen Systeme:
\[(\Gamma_{r_2}^{(2)})=(\delta_{k_2}^{(i_2)}),\quad (\Gamma_{r_3}^{(3)})=(\varepsilon_{k_3}^{(i_3)})\tag{5a}\]
gelten. Dann kann man das bisher erlangte Resultat folgendermaßen aussprechen:

Ein System \((\xi_k^{(1)},\xi_k^{(2)},\ldots\xi_k^{(n)})\) ist dann und nur dann ein Fundamentalsystem für die Multipla eines Divisors, wenn dasselbe für den Bereich einer jeden reellen Primzahl \(p\) äquivalent einem Systeme
\[\EqKey{or-eq-1318-6}\begin{pmatrix}\Gamma_{r_1}^{(1)},&0,&0\\ 0,&\Gamma_{r_2}^{(2)},&0\\ 0,&0,&\Gamma_{r_3}^{(3)}\end{pmatrix}\tag{6}\]
ist, welches entsprechend den Primfaktoren \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\) von \(p\) in Partialsysteme zerfällt. Ist ferner jedesmal \(r\) die Ordnung des zu einem Primteiler \(\mathfrak{p}\) gehörigen Partialsystems \((\Gamma_r)\), so ist der zu dem Fundamentalsystem \((\xi_k^{(i)})\) gehörige Divisor \(\mathfrak{D}\) durch das über alle Primteiler \(\mathfrak{p}\) erstreckte Produkt:
\[\mathfrak{D}=\prod\limits_{(\mathfrak{p})}\mathfrak{p}^{r}\tag{7}\]
eindeutig bestimmt.

Zwei Systeme sind einander für den Bereich einer Primzahl \(p\) dann und nur dann äquivalent, wenn sie ineinander durch eine umkehrbare Transformation mit rationalen ganzzahligen \(p\)-adischen Koeffizienten übergehen. Alle wesentlichen Eigenschaften in bezug auf ihr Verhalten zu dieser Primzahl \(p\) sind äquivalenten Systemen gemeinsam. Hier können daher statt der Fundamentalsysteme \((\xi_k^{(i)})\) die ihnen äquivalenten zerfallenden Systeme \Go{or-eq-1318-6}{(6)} untersucht werden, und für die in ihnen auftretenden Partialsysteme \(r^{\text{ter}}\) Ordnung \((\Gamma_r)\) können die ihnen äquivalenten einfachsten derartigen Systeme, z. B. diejenigen betrachtet werden, welche aus den \(ef=\lambda\) konjugierten zu einem Systeme
\[\begin{gathered}(\eta^{i}\pi^{r+k})=(\pi^{r},\eta\pi^{r},\ldots\eta^{f-1}\pi^{r};\pi^{r+1},\eta\pi^{r+1},\ldots\eta^{f-1}\pi^{r+1};\ldots;\pi^{r+e-1},\ldots\eta^{f-1}\pi^{r+e-1})\\ \begin{pmatrix}i=0,1,\cdots f-1\\ k=0,1,\cdots e-1\end{pmatrix}\end{gathered}\tag{8}\] \NFolio{HN08}{246}gebildet sind; denn dieses geht ja aus dem Fundamentalsysteme \Go{or-eq-1317-4}{(4)} a. S. 222 für den Divisor \(\mathfrak{p}^{0}\) durch Multiplikation mit \(\pi^{r}\) hervor, ist also nach \Go{or-eq-1271-11}{(11)} und \Go{or-eq-1251-11a}{(11a)} a. S. 226 ein Fundamentalsystem für den Divisor \(\mathfrak{p}^{r}\). Bei Einführung dieser reduzierten Fundamentalsysteme statt der allgemeinen werden nun die meisten ihrer sonst ziemlich verborgenen Eigenschaften so evident, daß sie ohne weiteres abgelesen werden können. Dies soll im nächsten Paragraphen an dem interessanten Beispiel der s. g. \Sp{komplementären Divisoren} deutlich gemacht werden.

\Head{\SecKey{B9-s8}\HeadMark{B9-h1320}{§ 8. Komplementäre Systeme und komplementäre Divisoren}§ 8. Komplementäre Systeme und komplementäre Divisoren.}
Zu einem beliebigen Systeme
\[\EqKey{or-eq-1321-1}(\eta_{k}^{(i)})=\begin{pmatrix} \eta_{1}^{(1)}, & \ldots & \eta_{1}^{(n)} \\ \vdots & & \\ \eta_{n}^{(1)}, & \ldots & \eta_{n}^{(n)} \end{pmatrix} \tag{1}\]
mit von Null verschiedener Determinante:
\[\mathrm{H}=|\eta_{k}^{(i)}| \tag{1a}\]
gehört bekanntlich ein eindeutig bestimmtes, \Sp{das} s. g. \Sp{reziproke System}\Fn{Die wenigen allein für diesen Paragraphen nötigen Hülfssätze aus der Lehre von den Determinanten sind hier nur kurz bewiesen. Sie finden sich ausführlich dargestellt z. B. in den Vorlesungen über die Theorie der Determinanten von Kronecker, XX. Vorlesung.}:
\[\EqKey{or-eq-1321-2}(\overline{\eta}_{k}^{(i)})=\begin{pmatrix} \overline{\eta}_{1}^{(1)}, & \ldots & \overline{\eta}_{1}^{(n)} \\ \vdots & & \\ \overline{\eta}_{n}^{(1)}, & \ldots & \overline{\eta}_{n}^{(n)} \end{pmatrix}=\begin{pmatrix} \frac{\mathrm{H}_{1}^{(1)}}{\mathrm{H}}, & \ldots & \frac{\mathrm{H}_{n}^{(1)}}{\mathrm{H}} \\ \vdots & & \\ \frac{\mathrm{H}_{1}^{(n)}}{\mathrm{H}}, & \ldots & \frac{\mathrm{H}_{n}^{(n)}}{\mathrm{H}} \end{pmatrix}, \tag{2}\]
in welchem jedes Element
\[\EqKey{or-eq-1321-2a}\overline{\eta}_{k}^{(i)}=\frac{\mathrm{H}_{i}^{(k)}}{\mathrm{H}} \tag{2a}\]
gleich der zu \(\eta_{i}^{(k)}\) (nicht zu \(\eta_{k}^{(i)}\)) gehörigen Unterdeterminante \(\mathrm{H}_{i}^{(k)}\) von \Go{or-eq-1321-1}{(1)} dividiert durch die Determinante ist.

Aus der Natur dieser beiden Systeme folgen nun bekanntlich sofort die \(n^{2}\) Gleichungen:
\[\EqKey{or-eq-1322-3}\overline{H}_{i}V_{l}=\overline{\eta}_{i}^{(1)}\eta_{1}^{(l)}+\overline{\eta}_{i}^{(2)}\eta_{2}^{(l)}+\cdots+\overline{\eta}_{i}^{(n)}\eta_{n}^{(l)}=\delta_{i}^{(l)}, \tag{3}\]
wo das symbolische Produkt \(\overline{H}_{i}V_{l}\) die Summe der aus den Elementen \((\overline{\eta}_{i}^{(1)}, \ldots \overline{\eta}_{i}^{(n)})\) der \(i^{\text{ten}}\) Horizontalreihe \(\overline{H}_{i}\) von \Go{or-eq-1321-2}{(2)} und den entsprechenden \NFolio{HN08}{247}Elementen der \(l^{\text{ten}}\) Vertikalreihe \(V_{l}=(\eta_{1}^{(l)}, \ldots \eta_{n}^{(l)})\) von \Go{or-eq-1321-1}{(1)} gebildeten Produkte bedeutet und \(\delta_{i}^{(l)}\) gleich Null oder Eins ist, jenachdem \(i\gtrless l\) oder \(i=l\) ist.

Nach der bekannten Definition für das Produkt zweier Systeme können diese \(n^{2}\) Gleichungen durch die eine Systemgleichung:
\[\EqKey{or-eq-1323-3a}(\overline{\eta}_{k}^{(i)})(\eta_{k}^{(i)})=(\overline{H}_{i}V_{l})=(\delta_{k}^{(i)})=(1) \tag{3a}\]
vollständig ersetzt werden, in welcher das System \((\delta_{k}^{(i)})=(1)\) \Sp{das} s. g. \Sp{Einheitssystem}, d. h. das Diagonalsystem bedeutet, dessen sämtliche Diagonalelemente gleich Eins, alle übrigen aber Null sind.

Aus der Gleichung \Go{or-eq-1323-3a}{(3a)} folgt nun leicht die allgemeinere Relation:
\[(\overline{\eta}_{k}^{(i)})(\eta_{k}^{(i)})=(\eta_{k}^{(i)})(\overline{\eta}_{k}^{(i)})=(1), \tag{3b}\]
d. h. jedes System ist mit seinem reziproken Systeme vertauschbar.

Ist also \((\overline{\eta}_{k}^{(i)})\) reziprok zu \((\eta_{k}^{(i)})\), so ist auch umgekehrt \((\eta_{k}^{(i)})\) zu \((\overline{\eta}_{k}^{(i)})\) reziprok.

\noindent Durch Übergang zu den Determinanten ergibt sich ferner aus \Go{or-eq-1323-3a}{(3a)}
\[|\overline{\eta}_{k}^{(i)}||\eta_{k}^{(i)}|=1, \tag{3c}\]
d. h. die Determinanten reziproker Systeme sind reziproke Zahlen.

Ist
\[(\zeta_{k}^{(i)})=(\eta_{k}^{(i)})(a_{k}^{(i)}) \tag{4}\]
ein System, welches aus \((\eta_{k}^{(i)})\) durch hintere Multiplikation mit einem Systeme \((a_{k}^{(i)})\) von nicht verschwindender Determinante hervorgeht, so ergiebt sich für das reziproke System \((\overline{\zeta}_{k}^{(i)})\) die Darstellung:
\[(\overline{\zeta}_{k}^{(i)})=(\overline{a}_{k}^{(i)})(\overline{\eta}_{k}^{(i)}), \tag{4a}\]
denn in der Tat besteht ja für dieses System die Gleichung:
\[(\overline{\zeta}_{k}^{(i)})(\zeta_{k}^{(i)})=(\overline{a}_{k}^{(i)})(\overline{\eta}_{k}^{(i)})(\eta_{k}^{(i)})(a_{k}^{(i)})=(\overline{a}_{k}^{(i)})(1)(a_{k}^{(i)})=(1\Sic{165} \tag{4b}\]

Das reziproke System eines Produktes aus zwei (oder auch aus mehr als zwei) Faktoren ist gleich dem Produkte der reziproken Systeme der Faktoren, aber in umgekehrter Reihenfolge.

Vertauscht man in einem Systeme \((\eta_{k}^{(i)})\) irgend zwei Vertikalreihen, etwa \(V_{1}\) und \(V_{2}\) und zugleich in dem reziproken Systeme \((\overline{\eta}_{k}^{(i)})\) die beiden entsprechenden Horizontalreihen \(\overline{H}_{1}\) und \(\overline{H}_{1}\Sic{166}\), so bestehen offenbar für die so sich ergebenden Systeme ebenfalls die \NFolio{HN08}{248}Gleichungen \Go{or-eq-1323-3a}{(3a)}, da bei dieser Vertauschung nur die Reihenfolge jener Gleichungen geändert wird; die so geänderten Systeme sind also ebenfalls reziprok.

Anstatt der reziproken Systeme will ich nun die von ihnen nicht wesentlich verschiedenen s. g. \Sp{komplementären Systeme} betrachten, welche mit jenen durch die folgende Definition zusammenhängen:

Das zu einem Systeme \((\eta_{k}^{(i)})\) gehörige komplementäre System \((\breve{\eta}_{k}^{(i)})\) geht aus dem reziproken Systeme \((\overline{\eta}_{k}^{(i)})\) durch Vertauschung der Horizontalreihen mit den Vertikalreihen hervor.

\noindent Nach \Go{or-eq-1321-2a}{(2a)} ist also allgemein:
\[\breve{\eta}_{k}^{(i)}=\overline{\eta}_{i}^{(k)}=\frac{\mathrm{H}_{k}^{(i)}}{\mathrm{H}}, \tag{5}\]
d. h. \(\breve{\eta}_{k}^{(i)}\) ist gleich der zu dem \Sp{entsprechenden} Elemente \(\eta_{k}^{(i)}\) gehörigen Unterdeterminante \(\mathrm{H}_{k}^{(i)}\), dividiert durch die Determinante.

Übertragen wir nun die für das reziproke System gefundenen Resultate auf das komplementäre System, so ergeben sich die folgenden Sätze:

Zu jedem Systeme \((\eta_{k}^{(i)})\) von nicht verschwindender Determinante \(\mathrm{H}\) gehört ein einziges komplementäres System
\[(\breve{\eta}_{k}^{(i)})=\left(\frac{\mathrm{H}_{k}^{(i)}}{\mathrm{H}}\right), \tag{5}\]
dessen Elemente mit denjenigen von \((\eta_{k}^{(i)})\) durch die \(n^{2}\) Gleichungen
\[\EqKey{or-eq-1334-5a}\breve{V}_{i}V_{l}=\sum_{k=1}^{n}\breve{\eta}_{k}^{(i)}\eta_{k}^{(l)}=\breve{\eta}_{1}^{(i)}\eta_{1}^{(l)}+\cdots+\breve{\eta}_{n}^{(i)}\eta_{n}^{(l)}=\delta_{il}, \tag{5a}\]
oder auch durch die entsprechenden Gleichungen für die Horizontalreihen:
\[\breve{H}_{i}H_{l}=\sum_{k}\breve{\eta}_{i}^{(k)}\eta_{l}^{(k)}=\delta_{il} \tag{5b}\]
zusammenhängen. Ist \((\breve{\eta}_{k}^{(i)})\) komplementär zu \((\eta_{k}^{(i)})\), so ist auch umgekehrt das zweite System komplementär zum ersten. Komplementäre Systeme haben reziproke Determinanten.

\noindent Vertauscht man endlich in zwei komplementären Systemen dieselben beiden Parallelreihen miteinander, etwa \(H_{1}\) und \(H_{2}\) und \(\breve{H}_{1}\) und \(\breve{H}_{2}\), so bleiben die entstehenden Systeme komplementär.

Ist
\[\EqKey{or-eq-1336-6}(\zeta_{k}^{(i)})=(\eta_{k}^{(i)})(a_{k}^{(i)}) \tag{6}\] \NFolio{HN08}{249}das Produkt zweier Systeme von nicht verschwindenden Determinanten, so ergab sich durch Übergang zu den reziproken Systemen:
\[\EqKey{or-eq-1336-6a}(\overline{\zeta}_{k}^{(i)})=(\overline{a}_{k}^{(i)})(\overline{\eta}_{k}^{(i)}). \tag{6a}\]
Vertauscht man nun links und rechts in den reziproken Systemen die Zeilen und die Kolonnen, wodurch sie in die komplementären Systeme übergehen, so gehen die \(n^{2}\) aus \Go{or-eq-1322-3}{(3)}\Sic{167} folgenden Kompositionsgleichungen:
\[\overline{\zeta}_{i}^{(l)}=\sum_{k}\overline{a}_{i}^{(k)}\overline{\eta}_{k}^{(l)}=H_{i}(\overline{a})V_{l}(\overline{\eta}) \tag{6b}\]
über in die folgenden:
\[\breve{\zeta}_{l}^{(i)}=\sum_{k}\breve{a}_{k}^{(i)}\breve{\eta}_{l}^{(k)}, \tag{6c}\]
oder wenn man noch beiderseits die Index\Sp{bezeichnungen} \(i\) und \(l\) vertauscht:
\[\breve{\zeta}_{i}^{(l)}=\sum_{k}\breve{\eta}_{i}^{(k)}\breve{a}_{k}^{(l)}=H_{i}(\breve{\eta})V_{l}(\breve{a}), \tag{6d}\]
d. h. es besteht die Systemgleichung:
\[\EqKey{or-eq-1336-6e}(\breve{\zeta}_{k}^{(i)})=(\breve{\eta}_{k}^{(i)})(\breve{a}_{k}^{(i)}). \tag{6e}\]

Das zu einem Produkte von zwei (oder mehreren) Systemen komplementäre System ist gleich dem Produkte der Komplemente der Faktoren in \Sp{ungeänderter} Reihenfolge.

Ich nehme jetzt speziell an, das System \((\eta_{k}^{(i)})\) zerfalle folgendermaßen in Teilsysteme:
\[\EqKey{or-eq-1338-7}(\eta_{k}^{(i)})=\begin{pmatrix} \mathrm{H}^{(1)}, & 0 \\ 0, & \mathrm{H}^{(2)} \end{pmatrix}=\begin{pmatrix} \eta_{1}^{(1)} & \ldots & \eta_{1}^{(\lambda)} & 0 & \ldots & 0 \\ \vdots & & & & & \\ \eta_{\lambda}^{(1)} & \ldots & \eta_{\lambda}^{(\lambda)} & 0 & \ldots & 0 \\ 0 & \ldots & 0 & \eta_{\lambda+1}^{(\lambda+1)} & \ldots & \eta_{\lambda+1}^{(n)} \\ \vdots & & \vdots & \vdots & & \\ 0 & & 0 & \eta_{n}^{(\lambda+1)} & \ldots & \eta_{n}^{(n)} \end{pmatrix}, \tag{7}\]
und es sei seine Determinante
\[|\eta_{k}^{(i)}|=|\mathrm{H}^{(1)}|\cdot|\mathrm{H}^{(2)}| \tag{7a}\]
von Null verschieden. Dann besitzen auch die Teilsysteme \((\mathrm{H}^{(1)})\) und \((\mathrm{H}^{(2)})\) von Null verschiedene Determinanten. Also gehört zu jedem dieser beiden kleineren Systeme je ein komplementäres System \((\breve{\mathrm{H}}^{(1)})\) und \((\breve{\mathrm{H}}^{(2)})\) bzw. von der \(\lambda^{\text{ten}}\) und der \((n-\lambda)^{\text{ten}}\) Ordnung, und man \NFolio{HN08}{250}zeigt leicht, daß sich das zu \((\eta_{k}^{(i)})\) komplementäre System folgendermaßen aus diesen zusammensetzt:
\[\EqKey{or-eq-1338-7b}(\breve{\eta}_{k}^{(i)})=\begin{pmatrix} \breve{\mathrm{H}}^{(1)}, & 0 \\ 0, & \breve{\mathrm{H}}^{(2)} \end{pmatrix}=\begin{pmatrix} \breve{\eta}_{1}^{(1)} & \ldots & \breve{\eta}_{1}^{(\lambda)} & 0 & \ldots & 0 \\ \vdots & & & & & \\ \breve{\eta}_{\lambda}^{(1)} & \ldots & \breve{\eta}_{\lambda}^{(\lambda)} & 0 & \ldots & 0 \\ 0 & \ldots & 0 & \breve{\eta}_{\lambda+1}^{(\lambda+1)} & \ldots & \breve{\eta}_{\lambda+1}^{(n)} \\ \vdots & & \vdots & \vdots & & \\ 0 & & 0 & \breve{\eta}_{n}^{(\lambda+1)} & \ldots & \breve{\eta}_{n}^{(n)} \end{pmatrix}. \tag{7b}\]
In der Tat bestehen ja die für die komplementären Systeme charakteristischen Gleichungen:
\[\EqKey{or-eq-1338-7c}V_{i}(\eta)V_{l}(\breve{\eta})=\delta_{il} \tag{7c}\]
für die beiden Systeme \Go{or-eq-1338-7}{(7)} und \Go{or-eq-1338-7b}{(7b)}; denn gehören \(i\) und \(l\) entweder beide der Reihe \((1, 2, \ldots \lambda)\) oder beide der Reihe \((\lambda+1, \ldots n)\) an, so ist die Gleichung \Go{or-eq-1338-7c}{(7c)} erfüllt, weil \(\mathrm{H}^{(1)}\) und \(\breve{\mathrm{H}}^{(1)}\), oder weil \(\mathrm{H}^{(2)}\) und \(\breve{\mathrm{H}}^{(2)}\) komplementär sind; gehört dagegen von den Indizes \(i\) und \(l\) der eine der ersten, der andere der zweiten Zahlenreihe an, so ist
\[V_{i}(\eta)V_{l}(\breve{\eta})=0,\]
da in jedem der links stehenden \(n\) Produkte mindestens ein Faktor Null ist. Da genau der entsprechende Satz besteht, wenn \((\eta_{k}^{(i)})\) in mehr als zwei Teilsysteme zerfällt, so ergibt sich das folgende Resultat:

Ist das System \((\eta_{k}^{(i)})\) von nicht verschwindender Determinante aus Teilsystemen zusammengesetzt, so ist das komplementäre System aus den komplementären Teilsystemen in gleicher Weise zusammengesetzt.

Ich benutze diese Resultate jetzt zur Untersuchung der algebraischen Systeme: Es sei \((\eta^{(1)}, \eta^{(2)}, \ldots \eta^{(n)})\) ein beliebiges algebraisches System des Körpers \(K(\alpha)\), und \((\eta_{k}^{(i)})\) sei die aus den \(n^{2}\) zu \((\eta^{(1)}, \ldots \eta^{(n)})\) konjugierten algebraischen Zahlen gebildete Matrix, deren Horizontalreihen \(H_{i}\) also die zu jenem Systeme in dem Körper \(K(\alpha_{i})\) konjugierten Zahlen enthalten.

Ist dann, wie wir annehmen wollen, die Determinante \(\mathrm{H}=|\eta_{k}^{(i)}|\) von Null verschieden, so gehört zu dem Systeme \((\eta_{k}^{(i)})\) ein eindeutig bestimmtes komplementäres System:
\[\EqKey{or-eq-1341-8}(\breve{\eta}_{k}^{(i)})=\left(\frac{\mathrm{H}_{k}^{(i)}}{\mathrm{H}}\right), \tag{8}\]
dessen Elemente \((\breve{\eta}_{k}^{(i)})\) also ebenfalls rationale Funktionen von \((\alpha_{1}, \alpha_{2}, \ldots \alpha_{n})\) sind. Ich zeige zunächst leicht, daß auch hier die Elemente einer, etwa der ersten Horizontalreihe \(\breve{H}_{1}\) rationale Funktionen von \(\alpha_{1}\) \Sp{allein}, d. h. \NFolio{HN08}{251}Zahlen des Körpers \(K(\alpha_{1})\) sind, und daß die Elemente der anderen Horizontalreihen die konjugierten zu den entsprechenden Elementen von \(\breve{H}_{1}\) für die Körper \(K(\alpha_{2})\), \(\ldots\) \(K(\alpha_{n})\) sind. Vertauscht man nämlich irgend zwei Wurzeln \(\alpha_{i}\) und \(\alpha_{k}\) der Grundgleichung miteinander, so vertauschen sich in dem Systeme \((\eta_{k}^{(i)})\) nur die beiden zugehörigen Horizontalreihen \(H_{i}\) und \(H_{k}\), während die übrigen ungeändert bleiben; nach dem soeben bewiesenen Satze a. S. 248 unten vertauschen sich dann in dem komplementären Systeme dieselben Horizontalreihen \(\breve{H}_{i}\) und \(\breve{H}_{k}\). Hieraus folgt also daß z. B. die Elemente \((\breve{\eta}_{1}^{(1)}, \ldots \breve{\eta}_{1}^{(n)})\) der ersten Horizontalreihe \(H_{1}\Sic{168}\) von \((\breve{\eta}_{k}^{(i)})\) solche rationale Funktionen von \((\alpha_{1}, \alpha_{2}, \ldots \alpha_{n})\) sind, daß sie ungeändert bleiben, wenn man zwei Wurzeln \(\alpha_{i}\) und \(\alpha_{k}\) der Reihe \((\alpha_{2}, \ldots \alpha_{n})\) permutiert; sie sind also symmetrische Funktionen von \(\alpha_{2}\), \(\ldots\) \(\alpha_{n}\), d. h. sie sind rational durch \(\alpha_{1}\) allein ausdrückbar. Da aber endlich z. B. \(H_{1}\Sic{169}\) in \(\breve{H}_{i}\) übergeht, wenn \(\alpha_{1}\) mit \(\alpha_{i}\) vertauscht wird, so folgt, daß z. B. die Elemente \((\eta_{i}^{(1)}, \ldots \eta_{i}^{(n)}\Sic{170})\) von \(\breve{H}_{i}\) dieselben rationalen Funktionen von \(\alpha_{i}\) sind, wie es die entsprechenden Elemente der Reihe \(\breve{H}_{1}\) von \(\alpha_{1}\) waren. Damit ist der verlangte Beweis erbracht.

Zu jedem algebraischen Systeme \((\eta^{(1)}, \ldots \eta^{(n)})\) des Körpers \(K(\alpha)\) von nicht verschwindender Determinante gehört also ein eindeutig bestimmtes komplementäres System \((\breve{\eta}^{(1)}, \breve{\eta}^{(2)}, \ldots \breve{\eta}^{(n)})\) desselben Körpers.

Sind \((\eta^{(i)})\) und \((\breve{\eta}^{(i)})\) zwei komplementäre Systeme, \((\eta_{k}^{(i)})\) und \((\breve{\eta}_{k}^{(i)})\) die zugehörigen komplementären Matrizen, so stehen diese nach \Go{or-eq-1334-5a}{(5a)} in der Beziehung zueinander, daß allgemein die \(n^{2}\) Gleichungen:
\[\EqKey{or-eq-1343-9}V^{(i)}\breve{V}^{(l)}=\sum_{k=1}^{n}\eta_{k}^{(i)}\breve{\eta}_{k}^{(l)}=\delta_{i}\Sic{171} \tag{9}\]
erfüllt sind, und durch diese ist das komplementäre System eindeutig bestimmt. Für die algebraischen Systeme sind nun die in einer Vertikalreihe \(V^{(i)}\) bzw. \(\breve{V}^{(l)}\) stehenden Zahlen alle die bzw. zu \(\eta^{(i)}\) und \(\breve{\eta}^{(l)}\) konjugierten algebraischen Zahlen.

Ich will nun im folgenden stets die Summe der \(n\) zu einer algebraischen Zahl \(n^{\text{ter}}\) Ordnung \(\zeta\) konjugierten Zahlen \(\zeta_{1}\), \(\zeta_{2}\), \(\ldots\) \(\zeta_{n}\) nach Dedekind \Sp{die Spur von} \(\zeta\) nennen und sie durch
\[\EqKey{or-eq-1344-9a}S(\zeta)=\zeta_{1}+\zeta_{2}+\cdots+\zeta_{n} \tag{9a}\]
bezeichnen. Dann kann ich jene \(n^{2}\) charakteristischen Gleichungen \Go{or-eq-1343-9}{(9)} durch die einfacheren:
\[\EqKey{or-eq-1344-9b}S(\eta^{(i)}\breve{\eta}^{(l)})=\delta_{il} \tag{9b}\] \NFolio{HN08}{252}ersetzen. Diese Gleichungen will ich nun mit Hilfe der folgenden Überlegung in eine einzige zusammenziehen:

Ist \((\eta^{(1)}, \ldots \eta^{(n)})\) ein beliebiges algebraisches System, so will ich die Linearform mit unbestimmten Koeffizienten:
\[w=u_{1}\eta^{(1)}+u_{2}\eta^{(2)}+\cdots+u_{n}\eta^{(n)} \tag{10}\]
\Sp{die zu jenem Systeme gehörige Linearform} nennen. Zu jeder solchen Linearform \(w\) gehören dann \(n\) konjugierte Formen:
\[w_{i}=u_{1}\eta_{i}^{(1)}+\cdots+u_{n}\eta_{i}^{(n)}, \quad (i=1, 2, \cdots n) \tag{10a}\]
welche aus \(w\) dadurch hervorgehen, daß \(\alpha\) der Reihe nach durch \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{n}\) ersetzt wird.

Es seien nun \((\eta^{(i)})\) und \((\breve{\eta}^{(i)})\) zwei komplementäre Systeme,
\[w=\sum_{i}u_{i}\eta^{(i)}, \quad \breve{w}=\sum_{i}\breve{u}_{i}\breve{\eta}^{(i)} \tag{11}\]
die zugehörigen Linearformen, welche \Sp{komplementäre Linearformen} genannt werden sollen. Bildet man dann das Produkt:
\[w\breve{w}=\sum_{i}\sum_{l}u_{i}\breve{u}_{l}\eta^{(i)}\breve{\eta}^{(l)} \tag{11a}\]
und addiert die \(n\) konjugierten Produkte \(w_{i}\breve{w}_{i}\), so folgt aus den Gleichungen \Go{or-eq-1344-9b}{(9b)} sofort die merkwürdige und einfache Beziehung:
\[\EqKey{or-eq-1346-11b}S(ww\Sic{172})=\sum_{i}\sum_{l}u_{i}\breve{u}_{l}\delta_{il}=u_{1}\breve{u}_{1}+u_{2}\breve{u}_{2}+\cdots+u_{n}\breve{u}_{n}, \tag{11b}\]
und umgekehrt ergeben sich die \(n^{2}\) Gleichungen \Go{or-eq-1344-9b}{(9b)} für jede Indexkombination \((i, l)\), indem man in \Go{or-eq-1346-11b}{(11b)} \(u_{i}=\breve{u}_{l}=1\), alle anderen Unbestimmten gleich Null setzt. So erhält man den Satz:

Zwei algebraische Linearformen \(w\) und \(\breve{w}\) sind dann und nur dann komplementär, wenn die Spur \(S(w\breve{w})\) ihres Produktes gleich der s. g. \Sp{Einheitsform} \(\sum u_{i}\breve{u}_{i}\) ist.

Ich gebe nun einige elementare Eigenschaften der komplementären algebraischen Systeme an, welche uns den Beweis des gleich aufzustellenden Fundamentalsatzes wesentlich erleichtern werden. Es sei \((\eta^{(1)}, \ldots \eta^{(n)})\) ein beliebiges algebraisches System von nicht verschwindender Determinante. Ist dann \((\zeta^{(1)}, \ldots \zeta^{(n)})\) irgend ein anderes algebraisches System desselben Körpers, so hängen seine Elemente mit denen des Systemes \((\eta^{(i)})\) durch eine Substitution:
\[\EqKey{or-eq-1348-12}\zeta^{(i)}=\sum_{k=1}^{n}a_{k}^{(i)}\eta^{(k)} \tag{12}\] \NFolio{HN08}{253}mit rationalen Koeffizienten zusammen, deren Determinante \(|a_{k}^{(i)}|\) von Null verschieden ist, wenn, was wir annehmen wollen, auch das System \((\zeta^{(i)})\) eine von Null verschiedene Determinante besitzt. Aus den Gleichungen \Go{or-eq-1348-12}{(12)} folgt aber die Systemgleichung:
\[(\zeta_{k}^{(i)})=(\eta_{k}^{(i)})(a_{k}^{(i)}). \tag{12a}\]
Geht man hier zu den komplementären Systemen über, so besteht nach \Go{or-eq-1336-6e}{(6e)} die Gleichung:
\[(\breve{\zeta}_{k}^{(i)})=(\breve{\eta}_{k}^{(i)})(\breve{a}_{k}^{(i)}), \tag{12b}\]
und aus ihr folgt also, daß die Elemente \((\breve{\zeta}^{(i)})\) und \((\breve{\eta}^{(i)})\) der beiden komplementären Systeme durch die Gleichungen:
\[\breve{\zeta}^{(i)}=\sum\breve{a}_{k}^{(i)}\breve{\eta}^{(k)} \tag{12c}\]
zusammenhängen. Es ergibt sich also der Satz:

Geht ein algebraisches System \((\zeta^{(i)})\) aus einem anderen \((\eta^{(i)})\) durch die Substitution \((a_{k}^{(i)})\) hervor, so hängt das komplementäre System \((\breve{\zeta}^{(i)})\) mit dem komplementären \((\breve{\eta}^{(i)})\) durch die komplementäre Substitution \((\breve{a}_{k}^{(i)})\) zusammen.

\noindent Ist speziell das Substitutionssystem \((a_{k}^{(i)})\) ganzzahlig und unimodular, so gilt dasselbe auch von dem komplementären Systeme \((\breve{a}_{k}^{(i)})\), da ja der einzige bei letzterem auftretende Nenner die Determinante \(|a_{k}^{(i)}|\) ist. Das entsprechende ist für den Bereich einer Primzahl \(p\) der Fall, wenn die Elemente \(a_{k}^{(i)}\) modulo \(p\) ganz, d. h. ganze \(p\)-adische Zahlen und die Determinante eine Einheit modulo \(p\) ist. Nennen wir zwei Systeme \(\eta^{(i)})\Sic{173}\) und \((\zeta^{(i)})\) \Sp{absolut oder für den Bereich von \(p\) äquivalent}, wenn jedes von ihnen mit dem anderen durch eine absolut oder modulo \(p\) ganzzahlige Substitution zusammenhängt, so können wir das soeben gefundene Resultat so aussprechen:

\LineKey{or-eq-1351-12d}\Go{or-eq-1351-12d}{(12d)} Sind zwei Systeme \((\eta^{(i)})\) und \((\zeta^{(i)})\) absolut bzw. für den Bereich von \(p\) äquivalent, so gilt das gleiche für die beiden komplementären Systeme \((\breve{\eta}^{(i)})\) und \((\breve{\zeta}^{(i)})\).

Sind \((\eta^{(i)})\) und \((\breve{\eta}^{(i)})\) zwei komplementäre Systeme eines Körpers \(K(\alpha)\) und ist \(\xi\) eine beliebige Zahl desselben Körpers, so sind
\[\EqKey{or-eq-1352-13}(\xi\eta^{(1)}, \ldots \xi\eta^{(n)}) \text{ und } \left(\frac{\breve{\eta}^{(1)}}{\xi}, \cdots \frac{\breve{\eta}^{(n)}}{\xi}\right) \tag{13}\]
ebenfalls komplementäre Systeme.

\noindent Sind nämlich \(w\) und \(\breve{w}\) die zu den ersten komplementären Systemen \NFolio{HN08}{254}gehörigen Linearformen, so entsprechen den beiden letzten die Formen \(\xi w\) und \(\frac{\breve{w}}{\xi}\); es ist somit wirklich:
\[S\left((\xi w)\cdot\left(\frac{\breve{w}}{\xi}\right)\right)=S(w\breve{w})=\sum u_{i}\breve{u}_{i}. \tag{14}\]

Es sei nun speziell \(\eta\) eine beliebige algebraische Zahl \(\nu^{\text{ter}}\) Ordnung, und
\[g(x)=x^{\nu}+a_{\nu-1}x^{\nu-1}+a_{\nu-2}x^{\nu-2}+\cdots+a_{0}=0 \tag{15}\]
sei die irreduktible Gleichung, der die \(\nu\) konjugierten Zahlen \(\eta_{1}\), \(\eta_{2}\), \(\ldots\) \(\eta_{\nu}\) genügen. Es soll das zu
\[(1, \eta, \eta^{2}, \ldots \eta^{\nu-1}) \tag{16}\]
komplementäre System \((\breve{\eta}^{(0)}, \breve{\eta}^{(1)}, \ldots \breve{\eta}^{(\nu-1)})\) bestimmt werden.

Entwickelt man den Quotienten:
\[\frac{g(x)}{(x-\eta)g'(\eta)}=\frac{1}{g'(\eta)}\cdot\frac{g(x)-g(\eta)}{x-\eta}=\breve{\eta}^{(0)}+\breve{\eta}^{(1)}x+\cdots+\breve{\eta}^{(\nu-1)}x^{\nu-1} \tag{17}\]
nach Potenzen von \(x\), so erhält man eine ganze Funktion vom \((\nu-1)^{\text{ten}}\) Grade in \(x\), deren Koeffizienten rationale Funktionen von \(\eta\) d. h. Zahlen des Körpers \(K(\eta)\) sind, und zwar ist, wie die Ausführung der Division lehrt:
\[\EqKey{or-eq-1355-17a}\begin{aligned} \breve{\eta}^{(0)} &=\frac{\eta^{\nu-1}+a_{\nu-1}\eta^{\nu-2}+a_{\nu-2}\eta^{\nu-3}+\cdots+a_{1}}{g'(\eta)}, \\ \breve{\eta}^{(1)} &=\frac{\eta^{\nu-2}+a_{\nu-1}\eta^{\nu-3}+\cdots+a_{2}}{g'(\eta)}, \\ \vdots & \\ \breve{\eta}^{(\nu-1)} &=\frac{1}{g'(\eta)}; \end{aligned} \tag{17a}\]
dann bilden diese \(\nu\) Zahlen \((\breve{\eta}^{(i)})\) das komplementäre System zu \((\eta^{i})\). Bildet man nämlich die Summe:
\[\begin{aligned} & S((u_{0}+u_{1}\eta+\cdots+u_{\nu-1}\eta^{\nu-1})(\breve{\eta}^{(0)}+\breve{\eta}^{(1)}x+\cdots+\breve{\eta}^{(\nu-1)}x^{\nu-1})) \\ & \quad =S\left((u_{0}+u_{1}\eta+\cdots+u_{\nu-1}\eta^{\nu-1})\frac{g(x)}{(x-\eta)g'(\eta)}\right), \end{aligned} \tag{18}\]
so ist sie eine ganze Funktion vom \((\nu-1)^{\text{ten}}\) Grade in \(x\), welche nach der Lagrangeschen Interpolationsformel gleich:
\[\EqKey{or-eq-1355-18a}u_{0}+u_{1}x+\cdots+u_{\nu-1}x^{\nu-1} \tag{18a}\]
ist. In der Tat ist ja die Summe:
\NFolio{HN08}{255}\[\sum_{i=1}^{n}\Sic{174}(u_{0}+u_{1}\eta_{i}+\cdots+u_{\nu-1}\eta_{i}^{\nu-1})\frac{g(x)}{(x-\eta_{i})g'(\eta_{i})} \tag{18b}\]
gleich der Funktion \Go{or-eq-1355-18a}{(18a)}, weil sie eine ganze Funktion des \((\nu-1)^{\text{ten}}\) Grades in \(x\) ist, welche für die \(\nu\) Werte \(x=\eta_{i}\) mit jener Funktion übereinstimmt. Setzt man also in der so bewiesenen Identität:
\[\begin{gathered} S((u_{0}+u_{1}\eta+\cdots+u_{\nu-1}\eta^{\nu-1})(\breve{\eta}^{(0)}+\breve{\eta}^{(1)}x+\cdots+\breve{\eta}^{(\nu-1)}x^{\nu-1})) \\ =u_{0}+u_{1}x+\cdots+u_{\nu-1}x^{\nu-1} \end{gathered}\]
die Koeffizienten aller Produkte \(u_{i}x^{l}\) auf beiden Seiten einander gleich, so folgen die \(\nu^{2}\) Gleichungen
\[S(\eta^{i}\breve{\eta}^{(l)})=\delta_{il}, \tag{18c}\]
welche aussagen, daß die beiden Systeme \((\eta^{i})\) und \((\breve{\eta}^{(i)})\) in der Tat komplementär sind.

Aus den Gleichungen \Go{or-eq-1355-17a}{(17a)} folgt, daß das System
\[\EqKey{or-eq-1356-19}(\breve{\eta}^{(0)}, \breve{\eta}^{(1)}, \ldots \breve{\eta}^{(\nu-1)}) \tag{19}\]
aus dem Systeme:
\[\EqKey{or-eq-1356-19a}\left(\frac{\eta^{\nu-1}}{g'(\eta)}, \frac{\eta^{(\nu-2)}}{g'(\eta)}\Sic{175}, \cdots \frac{1}{g'(\eta)}\right) \tag{19a}\]
durch die lineare Substitution:
\[\EqKey{or-eq-1356-19b}(a_{k}^{(i)})=\begin{pmatrix} 1, & a_{\nu-1}, & a_{\nu-2}, & \ldots & a_{1} \\ 0, & 1, & a_{\nu-1}, & \ldots & a_{2} \\ 0, & 0, & 1, & \ldots & a_{3} \\ \vdots & & & & \\ 0, & 0, & 0, & \ldots & 1 \end{pmatrix} \tag{19b}\]
mit der Determinante \(|a_{k}^{(i)}|=1\) hervorgeht. Ist also \(\eta\) algebraisch ganz, so sind die Gleichungskoeffizienten \(a_{i}\) ebenfalls ganze Zahlen; in diesem Falle sind somit die beiden Systeme \Go{or-eq-1356-19}{(19)} und \Go{or-eq-1356-19a}{(19a)} äquivalent, weil sie durch die unimodulare ganzzahlige Substitution \Go{or-eq-1356-19b}{(19b)} zusammenhängen. Es gilt also der Satz:

Ist \(\eta\) eine beliebige ganze algebraische Zahl \(\nu^{\text{ter}}\) Ordnung, welche der Gleichung \(g(x)=0\) genügt, so ist das zu
\[(1, \eta, \ldots \eta^{\nu-1})\]
komplementäre System äquivalent dem Systeme
\[\EqKey{or-eq-1357-19c}\left(\frac{1}{g'(\eta)}, \frac{\eta}{g'(\eta)}, \cdots \frac{\eta^{\nu-1}}{g'(\eta)}\right). \tag{19c}\]

\NFolio{HN08}{256}Ich wende dieses Resultat an, um das System zu bestimmen, welches zu dem a. S. 245, \Go{or-eq-1341-8}{(8)} aufgestellten Partialsysteme \(r^{\text{ter}}\) Ordnung:
\[\EqKey{or-eq-1358-20}\eta^{i}\pi^{k+r} \quad \begin{pmatrix} i=0, 1, \cdots f-1 \\ k=0, 1, \cdots e-1 \end{pmatrix} \tag{20}\]
komplementär ist. Da sich dieses von einem Partialsysteme nullter Ordnung:
\[\eta^{i}\pi^{k} \quad \begin{pmatrix} i=0, 1, \cdots f-1 \\ k=0, 1, \cdots e-1 \end{pmatrix} \tag{20a}\]
nur durch den gemeinsamen Faktor \(\pi^{r}\) unterscheidet, so genügt es, zu diesem Systeme das komplementäre zu bestimmen, da sich aus ihm das komplementäre System zu \Go{or-eq-1358-20}{(20)} nach \Go{or-eq-1352-13}{(13)} einfach durch Division mit \(\pi^{r}\) ergibt.

Es seien nun:
\[\EqKey{or-eq-1359-21}\begin{aligned} \varphi(x) &=x^{f}+a_{f-1}x^{f-1}+\cdots+a_{0}=(x-\eta_{1})(x-\eta_{2})\cdots(x-\eta_{f})=0, \\ \psi(y, \eta_{i}) &=y^{e}+pC_{e-1}y^{e-1}+\cdots+pC_{0}=(y-\pi_{1}^{(i)})(y-\pi_{2}^{(i)})\cdots(y-\pi_{e}^{(i)})=0 \end{aligned} \tag{21}\]
die Gleichungen, denen die \(f\) zu \(\eta\) und die \(ef\) zu \(\pi^{(i)}\) konjugierten Zahlen für \(i=1, 2, \cdots f\) genügen. Bildet man nun wieder die beiden Quotienten:
\[\EqKey{or-eq-1359-21a}\begin{aligned} \frac{\varphi(x)}{(x-\eta)\varphi'(\eta)} &=\breve{\eta}^{(0)}+\breve{\eta}^{(1)}x+\cdots+\breve{\eta}^{(f-1)}x^{f-1}, \\ \frac{\psi(y, \eta)}{(y-\pi)\psi'(\pi)} &=\breve{\pi}^{(0)}+\breve{\pi}^{(1)}y+\cdots+\breve{\pi}^{(e-1)}y^{e-1}, \end{aligned} \tag{21a}\]
wo die Koeffizienten \(\breve{\eta}^{(i)}\) und \(\breve{\pi}^{(k)}\) die aus \Go{or-eq-1355-17a}{(17a)} folgende Bedeutung haben:
\[\begin{aligned} \breve{\eta}^{(i)} &=\frac{\eta^{f-i-1}+a_{f-1}\eta^{f-i-2}+\cdots+a_{i+1}}{\varphi'(\eta)}, \\ \breve{\pi}^{(k)} &=\frac{\pi^{e-k-1}+pC_{e-1}\pi^{e-k-2}+\cdots+pC_{k+1}}{\psi'(\pi, \eta)}, \end{aligned} \tag{22}\]
so behaupte ich, daß das aus diesen Zahlen gebildete System:
\[(\breve{\eta}^{(i)}\breve{\pi}^{(k)}) \quad \begin{pmatrix} i=0, 1, \cdots f-1 \\ k=0, 1, \cdots e-1 \end{pmatrix} \tag{22a}\]
das zu \((\eta^{i}\pi^{k})\) komplementäre System ist.

Der Beweis dieses Satzes ergibt sich wieder sofort aus der Identität:
\[\begin{aligned} & \sum_{l=1}^{f}\sum_{m=1}^{e}(u_{0}+u_{1}\eta_{l}+\cdots+u_{f-1}\eta_{l}^{f-1})(v_{0}+v_{1}\pi_{m}^{(l)}+\cdots+v_{e-1}{\pi_{m}^{(l)}}^{e-1}) \\ & \quad \times\frac{\varphi(x)}{(x-\eta_{l})\varphi'(\eta)}\Sic{176}\frac{\psi(y, \eta_{l})}{(y-\pi_{m}^{(l)})\psi'(\pi_{m}^{(l)}, \eta_{l})} \\ & \quad =(u_{0}+u_{1}x+\cdots+u_{f-1}x^{f-1})(v_{0}+v_{1}y+\cdots+v_{e-1}y^{e-1}), \end{aligned} \tag{23}\] \NFolio{HN08}{257}welche auch hier nichts anderes als ein spezieller Fall der Lagrangeschen Interpolationsformel ist; denn die ganze Funktion auf der rechten Seite, welche in \(x\) vom \((f-1)^{\text{ten}}\), in \(y\) vom \((e-1)^{\text{ten}}\) Grade ist, stimmt ja für die \(ef\) Wertsysteme \((x=\eta_{l}, y=\pi_{m}^{(l)})\) mit der Summe auf der linken Seite überein, ist also mit dieser identisch. Ersetzt man aber in der Summe links die beiden letzten Faktoren jedesmal durch ihre Entwicklungen \Go{or-eq-1359-21a}{(21a)} und multipliziert dann auf beiden Seiten aus, so geht jene Gleichung über in:
\[S\left(\left(\sum_{i, k}u_{i}v_{k}\eta^{i}\pi^{k}\right)\left(\sum_{i', k'}x^{i'}y^{k'}\breve{\eta}^{(i')}\breve{\pi}^{(k')}\right)\right)=\sum_{i, k}u_{i}v_{k}x^{i}y^{k}, \tag{23a}\]
und aus ihr ergeben sich durch Koeffizientenvergleichung die folgenden \(ef\Sic{177}\) Gleichungen:
\[S((\eta^{i}\pi^{k})(\breve{\eta}^{(i')}\breve{\pi}^{(k')}))=\left\{\begin{aligned} & 1 \\ & 0 \end{aligned}\right., \tag{23b}\]
je nachdem die beiden Indexsysteme \((i, k)\) und \((i', k')\) gleich oder verschieden sind. Diese Gleichungen sagen aber in der Tat aus, daß die beiden Systeme:
\[(\eta^{i}\pi^{k}) \text{ und } (\breve{\eta}^{(i)}\breve{\pi}^{(k)})\]
komplementär sind. Endlich folgt, wie oben bereits erwähnt wurde, daß zu dem allgemeinen Partialsysteme \(r^{\text{ter}}\) Ordnung
\[(\eta^{i}\pi^{r+k}) \text{ das System } \left(\frac{\breve{\eta}^{(i)}\breve{\pi}^{(k)}}{\pi^{r}}\right) \tag{24}\]
komplementär ist.

Das Partialsystem \(r^{\text{ter}}\) Ordnung \((\eta^{i}\pi^{r+k})\) war nun, wie wir a. S. 245 \Go{or-eq-1341-8}{(8)} bewiesen hatten, ein Fundamentalsystem für alle Multipla von \(\mathfrak{p}^{r}\), wenn \(\mathfrak{p}\) der zugehörige Primteiler ist. Es ist nun eine besonders wichtige und merkwürdige Tatsache, daß auch das komplementäre System \(\left(\frac{\breve{\eta}^{(i)}\breve{\pi}^{(k)}}{\pi^{r}}\right)\) ebenfalls ein Fundamentalsystem für die Multipla einer anderen Potenz \(\mathfrak{p}^{\breve{r}}\) desselben Primteilers ist, und zwar derjenigen, für welche:
\[\EqKey{or-eq-1361-25}\mathfrak{p}^{r+\breve{r}}=\frac{1}{\mathfrak{p}^{\overline{e}-1}} \tag{25}\]
ist, wo wieder \(\overline{e}\) die Verzweigungsordnung von \(\mathfrak{p}\) bedeutet.

Ich brauche zu diesem Zwecke nur zu zeigen, daß das zu \((\eta^{i}\pi^{r+k})\) komplementäre System:
\[\left(\frac{\breve{\eta}^{(i)}\breve{\pi}^{(k)}}{\pi^{r}}\right)\] \NFolio{HN08}{258}äquivalent dem Partialsysteme
\[(\eta^{i}\pi^{\breve{r}+k})\]
ist, wo \(\breve{r}\) durch die Gleichung \Go{or-eq-1361-25}{(25)} definiert ist, daß sich also die \(ef\) Elemente jenes komplementären Systemes homogen und linear mit modulo \(p\) ganzen Koeffizienten durch diejenigen des Partialsystemes \((\eta^{i}\pi^{\breve{r}+k})\) darstellen lassen und daß auch das umgekehrte der Fall ist.

Nun folgt aber aus dem Satze \Go{or-eq-1357-19c}{(19c)}, daß das System
\[(\breve{\eta}^{(0)}, \breve{\eta}^{(1)}, \ldots \breve{\eta}^{(f-1)})\]
äquivalent
\[\left(\frac{1}{\varphi'(\eta)}, \frac{\eta}{\varphi'(\eta)}, \cdots \frac{\eta^{f-1}}{\varphi'(\eta)}\right)\]
ist, d. h. daß die Zahlen \(\eta^{(i)}\Sic{178}\) homogen linear und ganzzahlig durch die Elemente \(\frac{\eta^{i}}{\varphi'(\eta)}\) darstellbar sind und umgekehrt. Aus demselben Satze folgt auch, daß die Elemente der Systeme:
\[(\breve{\pi}^{(0)}, \breve{\pi}^{(1)}, \ldots \breve{\pi}^{(e-1)}) \text{ und } \left(\frac{1}{\psi'(\pi)}, \frac{\pi}{\psi'(\pi)}, \cdots \frac{\pi^{e-1}}{\psi'(\pi)}\right)\]
gegenseitig durch einander homogen, linear und ganzzahlig darstellbar sind, wo hier allerdings die Substitutionskoeffizienten nach \Go{or-eq-1356-19}{(19)} und \Go{or-eq-1359-21}{(21)} nicht ganze rationale, sondern \Sp{ganze} algebraische Zahlen von \(K(\eta)\) sind; dies ist aber für das weitere unwesentlich. Hieraus folgt, daß auch jedes Element des Systemes: \((\breve{\eta}^{(i)}\breve{\pi}^{(k)})\) homogen und linear mit ganzzahligen Koeffizienten durch die Elemente des Systemes
\[\left(\frac{\eta^{i}\pi^{k}}{\varphi'(\eta)\psi'(\pi)}\right)\]
darstellbar ist, und daß auch das Umgekehrte gilt; denn ich brauche ja nur jede der linearen Gleichungen für \(\breve{\eta}^{(0)}\), \(\breve{\eta}^{(1)}\), \(\ldots\) \(\breve{\eta}^{(f-1)}\) mit jeder Gleichung für \(\breve{\pi}^{(0)}\), \(\breve{\pi}^{(1)}\), \(\ldots\) \(\breve{\pi}^{(e-1)}\) zu multiplizieren, um jene Gleichungen für alle Produkte \(\breve{\eta}^{(i)}\breve{\pi}^{(k)}\) zu erhalten, und das entsprechende für die Umkehrungsgleichungen auszuführen. Dividiert man also noch beide Systeme durch \(\pi^{r}\), so folgt, daß die beiden Systeme
\[\left(\frac{\breve{\eta}^{(i)}\breve{\pi}^{(k)}}{\pi^{r}}\right) \text{ und } \left(\frac{\eta^{i}\pi^{k-r}}{\varphi'(\eta)\psi'(\pi)}\right)\]
äquivalent sind; es ist also nur noch zu untersuchen, ob das zweite System ein Partialsystem ist, und falls dies der Fall sein sollte, welches seine Ordnung \(\breve{r}\) ist. Nun ist aber \(\varphi'(\eta)\) eine Einheit modulo \(\mathfrak{p}\), weil \(\eta\) zum Exponenten \(f\) gehört, und \(\psi'(\pi)=\pi^{\overline{e}-1}\varepsilon\), wo auch \(\varepsilon\) eine Einheit ist (vgl. S. 219 \Go{or-eq-1344-9a}{(9a)}). Also ist dieses zweite System äquivalent
\[(\eta^{i}\pi^{-(r-k+\overline{e}-1)})=(\eta^{i}\pi^{\breve{r}+k}),\] \NFolio{HN08}{259}wenn
\[-(r+\overline{e}-1)=\breve{r} \text{ also } r+\breve{r}=-(\overline{e}-1)\]
gesetzt wird. Und hieraus in Verbindung mit dem Theorem \Go{or-eq-1351-12d}{(12d)} folgt also wirklich der Satz:

Ist ein System ein Fundamentalsystem für alle Multipla einer Primteilerpotenz \(\mathfrak{p}^{r}\), so ist das komplementäre System ebenfalls ein Fundamentalsystem für die Multipla einer Potenz \(\mathfrak{p}^{\breve{r}}\) desselben Primteilers, und zwar besteht zwischen jenen Potenzen stets die Gleichung:
\[\EqKey{or-eq-1364-26}\mathfrak{p}^{r}\mathfrak{p}^{\breve{r}}=\frac{1}{\mathfrak{p}^{\overline{e}-1}}. \tag{26}\]

Mit Hilfe dieser Resultate beweise ich nun den Fundamentalsatz in der Theorie der komplementären Systeme, welcher folgendermaßen ausgesprochen werden kann:

Ist \((\eta^{(1)}, \eta^{(2)}, \ldots \eta^{(n)})\) ein Fundamentalsystem für alle Multipla eines beliebig gegebenen Divisors \(\mathfrak{D}\), so ist das komplementäre System \((\breve{\eta}^{(1)}, \breve{\eta}^{(2)}, \ldots \breve{\eta}^{(n)})\) ebenfalls ein Fundamentalsystem für die Multipla eines anderen, des s. g. \Sp{komplementären Divisors} \(\breve{\mathfrak{D}}\). --- Je zwei komplementäre Divisoren \(\mathfrak{D}\) und \(\breve{\mathfrak{D}}\) sind miteinander stets durch die Gleichung:
\[\mathfrak{D}\breve{\mathfrak{D}}=\frac{1}{\mathfrak{Z}} \tag{27}\]
verbunden, wo \(\mathfrak{Z}\) den Verzweigungsteiler des Körpers bedeutet.

Die beiden komplementären Systeme \((\eta^{(i)})\) und \((\breve{\eta}^{(i)})\) sind dann und nur dann Fundamentalsysteme bzw. für die beiden komplementären Divisoren \(\mathfrak{D}\) und \(\breve{\mathfrak{D}}\), wenn dieselben Systeme für den Bereich einer jeden Primzahl \(p\) Fundamentalsysteme für die Multipla der auf \(p\) bezüglichen Teile \(\mathfrak{D}_{p}\) und \(\breve{\mathfrak{D}}_{p}\) jener komplementären Divisoren sind; diese sind also miteinander durch die Gleichung:
\[\EqKey{or-eq-1367-27a}\mathfrak{D}_{p}\cdot\breve{\mathfrak{D}}_{p}=\frac{1}{\mathfrak{Z}_{p}} \tag{27a}\]
verbunden, wo \(\mathfrak{Z}_{p}\) den auf \(p\) bezüglichen Bestandteil des Verzweigungsteilers bedeutet. Ich brauche hiernach den obigen Satz nur für den Bereich einer reellen Primzahl \(p\) zu beweisen.

Es sei also \(p=\mathfrak{p}_{1}^{e_{1}}\mathfrak{p}_{2}^{e_{2}}\mathfrak{p}_{3}^{e_{3}}\) eine beliebige Primzahl, und \((\eta^{(i)})\) sei für den Bereich von \(p\) ein Fundamentalsystem für die Multipla des Divisors
\[\mathfrak{D}_{p}=\mathfrak{p}_{1}^{r_{1}}\mathfrak{p}_{2}^{r_{2}}\mathfrak{p}_{3}^{r_{3}}.\]
Nach dem a. S. 245 bewiesenen Satze \Go{or-eq-1336-6}{(6)} ist dies dann und nur dann der Fall, wenn
\NFolio{HN08}{260}\[\EqKey{or-eq-1368-28}(\eta_{k}^{(i)})\sim\begin{pmatrix} \Gamma_{r_{1}}^{(1)}, & 0, & 0 \\ 0, & \Gamma_{r_{2}}^{(2)}, & 0 \\ 0, & 0, & \Gamma_{r_{3}}^{(3)} \end{pmatrix} \quad (p) \tag{28}\]
ist, wo allgemein \(\Gamma_{r_{i}}^{(i)}\) das zu \(\mathfrak{p}_{i}^{r_{i}}\) gehörige Partialsystem der \(r_{i}^{\text{ten}}\) Ordnung bedeutet.

Nach dem a. S. 250 Mitte bewiesenen Satze ist aber dann:
\[(\breve{\eta}_{k}^{(i)})\sim\begin{pmatrix} \breve{\Gamma}^{(1)}, & 0, & 0 \\ 0, & \breve{\Gamma}^{(2)}, & 0 \\ 0, & 0, & \breve{\Gamma}^{(3)} \end{pmatrix} \quad (p), \tag{28a}\]
wo allgemein \(\breve{\Gamma}^{(i)}\) das zu \(\Gamma_{r_{i}}^{(i)}\) komplementäre System bedeutet. Da nun nach dem Theoreme \Go{or-eq-1364-26}{(26)} jedes solches komplementäre System \(\breve{\Gamma}^{(i)}\) ebenfalls einem Partialsysteme \(\breve{\Gamma}_{\breve{r}_{i}}^{(i)}\) äquivalent ist, dessen Ordnung \(\breve{r}_{i}\) mit \(r_{i}\) durch die Gleichung
\[\EqKey{or-eq-1369-28b}r_{i}+\breve{r}_{i}=-(\overline{e}_{i}-1) \tag{28b}\]
zusammenhängt, so ergibt sich unter Voraussetzung der Äquivalenz \Go{or-eq-1368-28}{(28)} für das komplementäre System:
\[(\breve{\eta}_{k}^{(i)})\sim\begin{pmatrix} \breve{\Gamma}_{\breve{r}_{1}}^{(1)}, & 0, & 0 \\ 0, & \breve{\Gamma}_{\breve{r}_{2}}^{(2)}, & 0 \\ 0, & 0, & \breve{\Gamma}_{\breve{r}_{3}}^{(3)} \end{pmatrix} \quad (p); \tag{28c}\]
das rechts, mithin auch das links stehende System ist also ein Fundamentalsystem und zwar für den Divisor
\[\breve{\mathfrak{D}}_{p}=\mathfrak{p}_{1}^{\breve{r}_{1}}\mathfrak{p}_{2}^{\breve{r}_{2}}\mathfrak{p}_{3}^{\breve{r}_{3}},\]
dessen Exponenten \(\breve{r}_{i}\) durch die Gleichungen \Go{or-eq-1369-28b}{(28b)} bestimmt sind. Aus ihnen ergibt sich daher die Gleichung:
\[\mathfrak{D}_{p}\breve{\mathfrak{D}}_{p}=\mathfrak{p}_{1}^{r_{1}+\breve{r}_{1}}\mathfrak{p}_{2}^{r_{2}+\breve{r}_{2}}\mathfrak{p}_{3}^{r_{3}+\breve{r}_{3}}=\frac{1}{\mathfrak{p}_{1}^{\overline{e}_{1}-1}\mathfrak{p}_{2}^{\overline{e}_{2}-1}\mathfrak{p}_{3}^{\overline{e}_{3}-1}}=\frac{1}{\mathfrak{Z}_{p}},\]
und hierdurch ist die Gleichung \Go{or-eq-1367-27a}{(27a)} und damit auch unser ganzes Fundamentaltheorem vollständig bewiesen.

\selectlanguage{german}\frenchspacing
\UnitStart{B10}{CHAPTER 10}{Die Fundamentalform}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~261--297}
\PaperTitle{\NFolio{HN08}{261}Zehntes Kapitel.\NL Die ganzen algebraischen Zahlen. Die Fundamentalform, die Fundamentalgleichung und die Fundamentaldiskriminante eines Körpers. Die wesentlichen und außerwesentlichen Diskriminantenteiler. Die gemeinsamen außerwesentlichen Diskriminantenteiler.}
\Head{\SecKey{B10-s1}\HeadMark{B10-h1370}{§ 1. Die Fundamentalform, die Fundamentalgleichung und die Fundamentaldiskriminante}§ 1. Die Fundamentalform, die Fundamentalgleichung und die Fundamentaldiskriminante.}
Ich gehe nun zu einer eingehenden Untersuchung der ganzen Zahlen eines Körpers \(K(\alpha)\) über; gerade bei der Ergründung der tiefer liegenden Eigenschaften dieser Zahlen wird sich zeigen, wie naturgemäß die hier dargelegte Betrachtung der algebraischen Zahlen ist; stimmen doch die nun abzuleitenden Resultate fast wörtlich mit den entsprechenden Ergebnissen der Kurventheorie überein.

Es sei wieder \(K(\alpha)\) ein beliebiger Körper \(n^{\text{ter}}\) Ordnung, und
\[(\xi^{(1)}, \xi^{(2)}, \ldots \xi^{(n)}) \tag{1}\]
ein beliebiges Fundamentalsystem für seine ganzen algebraischen Zahlen, so daß alle ganzen Zahlen von \(K(\alpha)\) durch die zugehörige Linearform:
\[\EqKey{or-eq-1372-1a}w=u_{1}\xi^{(1)}+u_{2}\xi^{(2)}+\cdots+u_{n}\xi^{(n)} \tag{1a}\]
auf eine einzige Weise dargestellt werden, wenn man \(u_{1}\), \(u_{2}\), \(\ldots\) \(u_{n}\) unabhängig voneinander alle rationalen ganzen Zahlen durchlaufen läßt. Aus diesem Grunde nennt man die Linearform \Go{or-eq-1372-1a}{(1a)} mit unbestimmten Koeffizienten \(u_{i}\) \Sp{die zu \(K(\alpha)\) gehörige Fundamentalform}.

Eine andere algebraische Linearform desselben Körpers
\[\overline{w}=v_{1}\eta^{(1)}+v_{2}\eta^{(2)}+\cdots+v_{n}\eta^{(n)} \tag{1b}\]
ist dann und nur dann gleichfalls eine Fundamentalform, wenn das System \((\eta^{(k)})\) auch ein Fundamentalsystem ist, wenn also seine Elemente \NFolio{HN08}{262}mit denjenigen des Systemes \((\xi^{(i)})\) durch eine unimodulare ganzzahlige Substitution zusammenhängen. Ist dies der Fall, und ist:
\[\EqKey{or-eq-1373-1c}\eta^{(k)}=\sum_{i}c_{ki}\xi^{(i)} \tag{1c}\]
jene Substitution, so geht durch sie die Form \(\overline{w}\) über in:
\[\overline{w}=\sum_{k}v_{k}\eta^{(k)}=\sum_{k, i}v_{k}c_{ki}\xi^{(i)}=\sum_{i}u_{i}\xi^{(i)}=w, \tag{1d}\]
wenn in \(w\) die Koeffizienten
\[u_{i}=\sum_{k}c_{ki}v_{k} \tag{1e}\]
gesetzt werden, wenn also auf die Koeffizienten \(u_{i}\) die \Sp{transponierte Substitution} zu \Go{or-eq-1373-1c}{(1c)}, d. h. diejenige angewendet wird, in welcher die Horizontal- und Vertikalreihen miteinander vertauscht sind. Da diese ebenfalls unimodular ist, wenn es die ursprüngliche Substitution war, so ergibt sich der Satz:

\LineKey{or-eq-1374-1f}\Go{or-eq-1374-1f}{(1f)} Alle Fundamentalformen des Körpers \(K(\alpha)\) gehen aus einer von ihnen durch eine beliebige unimodulare ganzzahlige Transformation ihrer Unbestimmten hervor.

Ist allgemeiner \((\zeta^{(1)}, \zeta^{(2)}, \ldots \zeta^{(n)})\) ein Fundamentalsystem des Körpers \(K(\alpha)\) für den Bereich einer Primzahl \(p\), so nenne ich die zugehörige Linearform:
\[\EqKey{or-eq-1375-1g}\overline{w}=v_{1}\zeta^{(1)}+v_{2}\zeta^{(2)}+\cdots+v_{n}\zeta^{(n)} \tag{1g}\]
\Sp{eine Fundamentalform für den Bereich dieser Primzahl}; und da in diesem und nur in diesem Falle das System \((\zeta^{(i)})\) aus dem absoluten Fundamentalsystem \((\xi^{(i)})\) durch eine Substitution \((c_{ik})\) hervorgeht, deren Koeffizienten modulo \(p\) ganze Zahlen sind, und deren Determinante eine Einheit modulo \(p\) ist, so ergibt sich genau wie vorher der Satz, daß alle und nur die Fundamentalformen \Go{or-eq-1375-1g}{(1g)} für den Bereich von \(p\) aus einer unter ihnen durch eine beliebige modulo \(p\) unimodulare und ganzzahlige Transformation der Unbestimmten \((u_{1}, u_{2}, \ldots u_{n})\) hervorgehen.

Die \(n\) zu einer Fundamentalform konjugierten:
\[\EqKey{or-eq-1376-2}\begin{aligned} w_{1} &=u_{1}\xi_{1}^{(1)}+u_{2}\xi_{1}^{(2)}+\cdots+u_{n}\xi_{1}^{(n)}, \\ w_{2} &=u_{1}\xi_{2}^{(1)}+u_{2}\xi_{2}^{(2)}+\cdots+u_{n}\xi_{2}^{(n)}, \\ \vdots & \\ w_{n} &=u_{1}\xi_{n}^{(1)}+u_{2}\xi_{n}^{(2)}+\cdots+u_{n}\xi_{n}^{(n)} \end{aligned} \tag{2}\]
sind Fundamentalformen für die \(n\) konjugierten Körper
\[K(\alpha_{1}), K(\alpha_{2}), \ldots K(\alpha_{n});\] \NFolio{HN08}{263}aus ihnen erhält man alle konjugierten ganzen algebraischen Zahlen von \(K(\alpha)\) und nur sie, wenn man in \Go{or-eq-1376-2}{(2)} den Unbestimmten \(u_{i}\) alle ganzzahligen Werte beilegt.

Die \(n\) konjugierten Fundamentalformen genügen für unbestimmte \(u_{1}\), \(\ldots\) \(u_{n}\) einer Gleichung des \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-1377-3}F(w; u_{1}, \ldots u_{n})=w^{n}+U^{(1)}w^{n-1}+\cdots+U^{(n)}=0, \tag{3}\]
deren Koeffizienten \(U^{(1)}\), \(U^{(2)}\), \(\ldots\) \(U^{(n)}\) offenbar homogene Funktionen des ersten, zweiten, \(\ldots\) \(n^{\text{ten}}\) Grades von \(u_{1}\), \(\ldots\) \(u_{n}\) mit ganzzahligen Koeffizienten sind. Legt man hier den Größen \(u\) alle möglichen ganzzahligen Werte bei, so erhält man die Gleichungen für alle ganzen Zahlen des Körpers \(K(\alpha)\) und nur diese, während man \Sp{alle} Gleichungen jenes Körpers erhalten würde, wenn man für die Unbestimmten \(u_{i}\) überhaupt alle rationalen ganzen oder gebrochenen Zahlen setzen würde. Aus diesem Grunde wird jene Gleichung \Go{or-eq-1377-3}{(3)} nach \Sp{Kronecker die Fundamentalgleichung jenes Körpers} genannt. Diese Gleichung ist offenbar im Gebiete der rationalen Zahlen unzerlegbar, d. h. sie zerfällt für unbestimmte \(u_{i}\) nicht in rationale ganzzahlige Faktoren niedrigeren Grades; denn dann würden ja auch alle Gleichungen, denen die Zahlen von \(K(\alpha)\) genügen, in gleicher Weise zerfallen, dieser Körper wäre also nicht von der \(n^{\text{ten}}\) Ordnung.

\Sp{Die Diskriminante der Fundamentalgleichung} (s. S. 105 \Go{or-eq-1389-7}{(7)}) \Sp{oder die Fundamentaldiskriminante}:
\[\EqKey{or-eq-1378-4}\mathfrak{D}(u_{1}, u_{2}, \ldots u_{n})=\prod_{i>k}(w_{i}-w_{k})^{2}=\begin{vmatrix} 1, & 1, & \ldots & 1 \\ w_{1}, & w_{2}, & \ldots & w_{n} \\ \vdots & & & \\ w_{1}^{n-1}, & w_{2}^{n-1}, & \ldots & w_{n}^{n-1} \end{vmatrix}^{2}, \tag{4}\]
d. h. das Quadrat der Differenzen aller konjugierten Fundamentalformen \(w_{i}\), ist offenbar eine homogene ganzzahlige Funktion des \(n(n-1)^{\text{ten}}\) Grades von \(u_{1}\), \(\ldots\) \(u_{n}\), welche alle und nur die Gleichungsdiskriminanten \(d(1, \beta, \ldots \beta^{n-1})\) für die ganzen algebraischen Zahlen \(\beta\) des Körpers \(K(\alpha)\) darstellt, wenn den \(u_{i}\) alle ganzzahligen Werte beigelegt werden.

Alle diese Gleichungsdiskriminanten enthalten, wie bereits a. S. 117 Ende hervorgehoben wurde, die Körperdiskriminante \(D=|\xi_{k}^{(i)}|^{2}\) als gemeinsamen Teiler, weil diese ja in jeder Diskriminante einer Basis von ganzen algebraischen Zahlen enthalten ist. Eine einfache Überlegung lehrt aber genauer, daß die Form \(\mathfrak{D}(u_{1}, u_{2}, \ldots u_{n})\) \Sp{für unbestimmte} \(u_{i}\) die Körperdiskriminante \(D\) als Zahlenteiler enthalten muß. Bildet man nämlich für unbestimmte \(u_{i}\) die homogenen Formen der nullten, ersten, \(\ldots\) \((n-1)^{\text{ten}}\) Dimension \(1\), \(w\), \(w^{2}\), \(\ldots\) \(w^{n-1}\), so besitzen diese \NFolio{HN08}{264}\Sp{ganze} algebraische Zahlkoeffizienten, welche also alle durch das Fundamentalsystem \((\xi^{(1)}, \ldots \xi^{(n)})\) homogen linear und ganzzahlig ausgedrückt werden können. Tut man das, so ergeben sich \(n\) Gleichungen von der Form:
\[\begin{aligned} 1 &=U_{1}^{(0)}\xi^{(1)}+U_{2}^{(0)}\xi^{(2)}+\cdots+U_{n}^{(0)}\xi^{(n)}, \\ w &=U_{1}^{(1)}\xi^{(1)}+U_{2}^{(1)}\xi^{(2)}+\cdots+U_{n}^{(1)}\xi^{(n)}, \\ \vdots & \\ w^{n-1} &=U_{1}^{(n-1)}\xi^{(1)}+U_{2}^{(n-1)}\xi^{(2)}+\cdots+U_{n}^{(n-1)}\xi^{(n)}, \end{aligned} \tag{5}\]
in denen jedes \(U_{k}^{(i)}\) eine ganze ganzzahlige homogene Funktion der \(u_{1}\), \(\ldots\) \(u_{n}\) von der \(i^{\text{ten}}\) Dimension ist. Beachtet man weiter, daß dieselben Gleichungen für die \(n\) konjugierten Körper \(K(\alpha_{i})\) bestehen, so ergibt sich für die Fundamentaldiskriminante \Go{or-eq-1378-4}{(4)} die folgende Darstellung:
\[\EqKey{or-eq-1379-5a}\mathfrak{D}(u_{1}, \ldots u_{n})=|w_{i}^{k-1}|^{2}=|U_{m}^{(l)}|^{2}|\xi_{k}^{(i)}|^{2}=D\cdot|U_{m}^{(l)}|^{2}. \tag{5a}\]
Die Diskriminante der Fundamentalgleichung ist also gleich der ganzzahligen Form \(|U_{m}^{(l)}|^{2}\) multipliziert mit der Körperdiskriminante \(D\).

Hiermit ist aber erst eine untere Grenze für den größten gemeinsamen Teiler aller Gleichungsdiskriminanten von \(K(\alpha)\) gegeben, denn die ganzzahlige Form \(|U_{m}^{(l)}|^{2}\) kann ja \Sp{für unbestimmte} \(u_{1}\), \(\ldots\) \(u_{n}\) sehr wohl noch einen weiteren Zahlenteiler enthalten. Im folgenden Paragraphen soll jene Frage vollständig untersucht und beantwortet werden, und zwar wird sich das grundlegende Resultat ergeben, daß die Diskriminante der Fundamentalgleichung für unbestimmte \(u_{i}\) außer der Körperdiskriminante keinen Zahlenteiler enthält. Jede Gleichungsdiskriminante einer ganzen algebraischen Zahl
\[\beta=a_{1}\xi^{(1)}+\cdots+a_{n}\xi^{(n)}\]
des Körpers \(K(\alpha)\) läßt sich also folgendermaßen darstellen:
\[d(1, \beta, \cdots \beta^{n-1})=D\cdot|A_{m}^{(l)}|^{2},\]
wo \(|A_{m}^{(l)}|^{2}\) der Wert ist, den die primitive Form \(|U_{m}^{(l)}|^{2}\) für \(u_{i}=a_{i}\) annimmt. Der allen jenen Gleichungsdiskriminanten \(d(\beta)\) gemeinsame Zahlenteiler \(D\), welcher also gleich der Körperdiskriminante ist, soll nun nach \Sp{Kronecker} der \Sp{wesentliche Teiler dieser Diskriminanten} genannt werden, während die primitive Form \(|U_{m}^{(l)}|^{2}\) in \Go{or-eq-1379-5a}{(5a)} \Sp{der außerwesentliche Bestandteil der Fundamentaldiskriminante} heißen soll; entsprechend soll auch für jede Diskriminante \(d(\beta)\) die Zahl \(|A_{m}^{(l)}|^{2}\) ihr \Sp{außerwesentlicher Teiler} genannt werden.

Während nun der wesentliche Teiler \(D\) für alle Diskriminanten \(d(\beta)\) derselbe ist, wird der außerwesentliche Teiler \(|A_{m}^{(l)}|^{2}\) für jede Diskriminante \NFolio{HN08}{265}einen anderen Wert besitzen; aber obwohl der außerwesentliche Bestandteil \(|U_{m}^{(l)}|^{2}\) der Körperdiskriminante\Sic{179} primitiv, also für unbestimmte \(u_{i}\) durch keine einzige Primzahl \(p\) teilbar ist, könnte jene Form doch sehr wohl so beschaffen sein, daß alle ganzen Zahlen \(|A_{m}^{(l)}|^{2}\), denen sie für beliebige ganzzahlige Werte der Unbestimmten gleich wird, eine und dieselbe Primzahl \(p\) als Teiler enthalten. Auch diese zweite Frage wird im \Go{or-B10-s4}{§ 4} dieses Kapitels sehr einfach gelöst werden, und es zeigt sich, daß im allgemeinen jeder Körper \(K(\alpha)\) solche s. g. \Sp{außerwesentliche Diskriminantenteiler \(p\) hat}, welche also neben der Körperdiskriminante \(D\) in allen Gleichungsdiskriminanten \(d(\beta)\) des Körpers enthalten sind, ohne doch in der Diskriminante der Fundamentalgleichung für unbestimmte \(u_{i}\) als Zahlenteiler vorzukommen. --- Ich wende mich zuerst zur vollständigen Bestimmung des Zahlenteilers der Körperdiskriminante\Sic{180} \(\mathfrak{D}(u_{1}, u_{2}, \ldots u_{n})\).

\Head{\SecKey{B10-s2}\HeadMark{B10-h1382}{§ 2. Beweis der Äquivalenz der Körperdiskriminante und der Diskriminante der Fundamentalgleichung}§ 2. Beweis der Äquivalenz der Körperdiskriminante und der Diskriminante der Fundamentalgleichung.}
Es sei nun \(\mathfrak{D}\) der Zahlenteiler der Diskriminante einer Fundamentalgleichung für den Körper \(K(\alpha)\), so daß also
\[\EqKey{or-eq-1383-1}\mathfrak{D}(u_{1}, \ldots u_{n})=\mathfrak{D}\cdot\mathfrak{E}(u_{1}, \ldots u_{n}) \tag{1}\]
ist, wo \(\mathfrak{E}(u_{i})\) eine \Sp{primitive oder Einheitsform} d. h. eine ganzzahlige Form mit teilerfremden Koeffizienten bedeutet. Dann ist \(\mathfrak{D}\) sicher ein Vielfaches der Körperdiskriminante \(D\), und es soll jetzt bewiesen werden, daß stets \(\mathfrak{D}=D\) sein muß. Ersetzt man die zu \Go{or-eq-1383-1}{(1)} gehörige Fundamentalform \(\sum u_{i}\xi^{(i)}\) durch irgend eine andere \(\sum v_{i}\eta^{(i)}\), und ist
\[\EqKey{or-eq-1383-1a}\overline{\mathfrak{D}}(v_{1}, \ldots v_{n})=\overline{\mathfrak{D}}\overline{\mathfrak{E}}(v_{1}, \ldots v_{n}) \tag{1a}\]
die entsprechende Zerlegung ihrer Diskriminante, so muß \(\mathfrak{D}=\overline{\mathfrak{D}}\) sein; denn da die beiden Fundamentalformen, also auch die beiden Diskriminanten \Go{or-eq-1383-1}{(1)} und \Go{or-eq-1383-1a}{(1a)} nach \Go{or-eq-1374-1f}{(1f.)} a. S. 262 durch zwei ganzzahlige Transformationen
\[u_{i}=\sum_{k}c_{ik}v_{k}, \quad v_{i}=\sum_{k}c_{ik}'u_{k} \tag{1b}\]
ineinander übergehen, so folgt durch die Anwendung der ersten Transformation auf \Go{or-eq-1383-1}{(1)}, daß \(\overline{\mathfrak{D}}\) ein Vielfaches von \(\mathfrak{D}\) ist, während die Ausführung der zweiten Transformation in \Go{or-eq-1383-1a}{(1a)} ergibt, daß \(\mathfrak{D}\) ein Multiplum von \(\overline{\mathfrak{D}}\) sein muß.

\NFolio{HN08}{266}Um nun den Zahlenteiler von \(\mathfrak{D}(u_{i})\) zu finden, braucht man nur die Potenz einer beliebigen Primzahl \(p\) zu bestimmen, welche in \(\mathfrak{D}\) enthalten ist. Es werde diese Potenz wieder durch \(\mathfrak{D}_{p}\) bezeichnet, so daß:
\[\EqKey{or-eq-1384-2}\mathfrak{D}(u_{1}, \ldots u_{n})=\mathfrak{D}_{p}\cdot\mathfrak{E}_{p}(u_{1}, \ldots u_{n}) \tag{2}\]
ist, wo \(\mathfrak{E}_{p}(u_{i})\) jetzt eine \Sp{primitive Form für den Bereich von \(p\)}, d. h. eine ganzzahlige Form bezeichnet, deren Koeffizienten nur keine Potenz von \(p\) als gemeinsamen Teiler enthalten. Ist dann \(\sum v_{i}\eta^{(i)}\) irgend eine andere Fundamentalform für den Bereich von \(p\), so folgt aus den Bemerkungen bei \Go{or-eq-1375-1g}{(1g)} a. S. 262 genau wie vorher, daß ihre Diskriminante \(\overline{\mathfrak{D}}(v_{1}, \ldots v_{n})\) genau denselben Teiler \(\mathfrak{D}_{p}\) besitzt wie die Diskriminante \Go{or-eq-1384-2}{(2)}. Zur Bestimmung dieses Teilers können wir also von vornherein ein beliebiges Fundamentalsystem für den Bereich von \(p\) zu Grunde legen.

Es sei nun \(K(\alpha_{1})\) einer der \(n\) konjugierten Körper und
\[\EqKey{or-eq-1385-3}w_{1}=u_{1}\xi_{1}^{(1)}+\cdots+u_{n}\xi_{1}^{(n)} \tag{3}\]
eine Fundamentalform von \(K(\alpha_{1})\) für den Bereich von \(p\). Ist dann wieder \(\mathfrak{p}\) der zu \(K(\alpha_{1})\) gehörige Primteiler, \(e\) seine Ordnung und \(f\) sein Grad, so lassen sich alle Zahlen \(\xi_{1}^{(i)}\) nach steigenden Potenzen einer zu \(\mathfrak{p}\) gehörigen Primzahl \(\pi_{1}\) entwickeln, deren Koeffizienten sämtlich \((p^{f}-1)^{\text{te}}\) Einheitswurzeln oder Null sind. Substituiert man diese Reihen in \Go{or-eq-1385-3}{(3)} und ordnet dann nach den Potenzen von \(\pi_{1}\), so ergibt sich für die Form \(w_{1}\) eine Entwicklung
\[\EqKey{or-eq-1385-3a}w_{1}=U_{0}+U_{1}\pi_{1}+U_{2}\pi_{1}^{2}+\cdots, \tag{3a}\]
deren Koeffizienten \(U_{i}\) homogene Linearformen der \((u_{i})\) multipliziert mit \((p^{f}-1)^{\text{ten}}\) Einheitswurzeln sind. Zu dieser Form sind nun für den Bereich des Koeffizientenkörpers \(K(\eta)\) zunächst die \(e\) Formen \(w_{1}\), \(w_{2}\), \(\ldots\) \(w_{e}\) konjugiert, welche aus \(w_{1}\) dadurch hervorgehen, daß man in ihnen \(\pi_{1}\) der Reihe nach durch die \(e-1\) zu \(\pi_{1}\) für den Bereich von \(\eta\) konjugierten Primzahlen \(\pi_{2}\), \(\pi_{3}\), \(\ldots\) \(\pi_{e}\) ersetzt, welche der zugehörigen Eisensteinschen Gleichung:
\[\EqKey{or-eq-1385-4}\psi(x, \eta)=x^{e}+pc_{e-1}x^{e-1}+\cdots+pc_{0}=0 \tag{4}\]
genügen. Für sie ist allgemein:
\[w_{i}=U_{0}+U_{1}\pi_{i}+U_{2}\pi_{i}^{2}+\cdots \quad (i=1, 2, \cdots e). \tag{5}\]
Ersetzt man in diesen \(e\) konjugierten Reihen überall die in den Koeffizienten \(U_{k}\) auftretenden Einheitswurzeln durch ihre \((p)^{\text{ten}}\), \((p^{2})^{\text{ten}}\) \(\ldots\) \((p^{f-1})^{\text{ten}}\) \NFolio{HN08}{267}Potenzen, so erhält man alle \(ef=\lambda\) für den Bereich dieses Primteilers \(\mathfrak{p}\) konjugierten Fundamentalformen, welche man jetzt nach der a. S. 213 in (12a) angegebenen Bezeichnung folgendermaßen schreiben kann:
\[\EqKey{or-eq-1385-5a}\begin{array}{llll} w_{1}, & w_{2}, & \ldots & w_{e}, \\ w_{1}^{(p)}, & w_{2}^{(p)}, & \ldots & w_{e}^{(p)}, \\ \vdots & & & \\ w_{1}^{(p^{f-1})}, & w_{2}^{(p^{f-1})}, & \ldots & w_{e}^{(p^{f-1})}. \end{array} \tag{5a}\]
Hier ist allgemein:
\[w_{i}^{(p^{k})}=U_{0}^{(p^{k})}+U_{1}^{(p^{k})}\pi_{i}^{(p^{k})}+U_{2}^{(p^{k})}(\pi_{i}^{(p^{k})})^{2}+\cdots, \tag{5b}\]
und man erhält die Koeffizienten \(U_{h}^{(p^{k})}\) dadurch aus den entsprechenden Linearformen \(U_{h}\), daß dort alle Koffizienten\Sic{181} durch ihre \((p^{k})^{\text{ten}}\) Potenzen ersetzt werden, während entsprechend die Primzahlen \(\pi_{i}^{(p^{k})}\) die Wurzeln derjenigen Eisensteinschen Gleichung \(\psi(x, \eta^{p^{k}})=0\) sind, deren linke Seite aus derjenigen von \Go{or-eq-1385-4}{(4)} durch dieselben Substitutionen hervorgeht.

Alle diese \(\lambda=ef\) konjugierten Fundamentalformen genügen nun für den Bereich von \(\mathfrak{p}\) einer Gleichung des \(\lambda^{\text{ten}}\) Grades:
\[\EqKey{or-eq-1386-6}F_{0}(w)=\prod_{i=1}^{e}\prod_{k=0}^{f-1}(w-w_{i}^{(p^{k})})=w^{\lambda}+U_{1}^{(0)}w^{\lambda-1}+\cdots+U_{\lambda}^{(0)}=0 \quad (\mathfrak{p}), \tag{6}\]
deren Koeffizienten \(U_{1}^{(0)}\), \(U_{2}^{(0)}\), \(\ldots\) \(U_{\lambda}^{(0)}\) homogene Funktionen des ersten, zweiten, \(\ldots\) \(\lambda^{\text{ten}}\) Grades von \(u_{1}\), \(\ldots\) \(u_{n}\) mit \Sp{rationalen} \(p\)-adischen Koeffizienten sind. Legt man hier den Unbestimmten \(u_{i}\) alle möglichen modulo \(p\) ganzen bzw. alle gebrochenen rationalen Zahlwerte bei, so erhält man die Gleichungen, denen alle ganzen bzw. alle gebrochenen algebraischen Zahlen von \(K(\alpha)\) für den Bereich von \(\mathfrak{p}\) genügen. Aus diesem Grunde will ich die Gleichung \Go{or-eq-1386-6}{(6)} \Sp{die Fundamentalgleichung des Körpers \(K(\alpha)\) für den Bereich des Primteilers} \(\mathfrak{p}\) nennen. Diese Gleichung ist offenbar im Bereiche der rationalen \(p\)-adischen Zahlen unzerlegbar, d. h. sie zerfällt für unbestimmte \(u_{i}\) nicht in rationale \(p\)-adische Faktoren niedrigeren Grades, denn sonst würden ja auch alle Gleichungen, denen die Zahlen von \(K(\alpha)\) für den Bereich von \(\mathfrak{p}\) genügen, ebenfalls zerfallen, während schon die den Körper definierende Zahl \(\alpha\) selbst für den Bereich von \(\mathfrak{p}\) primitiv ist, d. h. einer irreduktiblen Gleichung des \(\lambda^{\text{ten}}\) Grades genügt.

Wendet man das soeben gefundene Resultat auf alle Primteiler \(\mathfrak{p}_{i}\) von \(p\) an, so ergibt sich der Satz:

\NFolio{HN08}{268}Zu jedem Primteiler \(\mathfrak{p}_{i}\) von \(p\) vom Grade \(f_{i}\) und der Ordnung \(e_{i}\) gehört eine für den Bereich von \(p\) irreduktible Fundamentalgleichung
\[\EqKey{or-eq-1388-6a}F_{i}(w)=0 \quad (i=1, 2, \cdots h) \tag{6a}\]
des Grades \(e_{i}f_{i}=\lambda_{i}\) mit rationalen \(p\)-adischen Koeffizienten, der die \(\lambda_{i}\) für diesen Primteiler konjugierten Fundamentalformen für unbestimmte \(u_{1}\), \(u_{2}\), \(\ldots\) \(u_{n}\) genügen.

\noindent Ist also:
\[p=\mathfrak{p}_{1}^{e_{1}}\mathfrak{p}_{2}^{e_{2}}\cdots\mathfrak{p}_{h}^{e_{h}}\]
die Zerlegung der Primzahl \(p\) in ihre Primteiler für den Körper \(n^{\text{ter}}\) Ordnung \(K(\alpha)\), und \(F(w)=0\) die Fundamentalgleichung \(n^{\text{ten}}\) Grades, so ergibt die Zusammenfassung der bzw. zu \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\) \(\mathfrak{p}_{h}\) gehörigen konjugierten Linearfaktoren die folgende Zerlegung der Funktion \(F(w)\) in irreduktible Faktoren für den Bereich von \(p\):
\[\EqKey{or-eq-1389-7}F(w)=F_{1}(w)F_{2}(w)\cdots F_{h}(w) \quad (p), \tag{7}\]
wo allgemein \(F_{i}(w)=0\) die zu dem Primteiler \(\mathfrak{p}_{i}\) gehörige Fundamentalgleichung \Go{or-eq-1388-6a}{(6a)} ist.

Um nun die Potenz von \(p\) zu bestimmen, welche in der Diskriminante der Fundamentalgleichung
\[\mathfrak{D}(F)=\prod_{k>l}(w_{k}-w_{l})^{2} \quad (k, l=1, 2, \cdots n)\]
enthalten ist, brauche ich nur zu untersuchen, durch welche Potenz von \(p\) jede einzelne Differenz \(w_{k}-w_{l}\) von je zwei konjugierten Fundamentalformen für unbestimmte \((u_{1}, \ldots u_{n})\) genau teilbar ist. Ist nun eine bestimmte Differenz etwa \(w_{1}-w_{2}\) genau durch \(p^{\varrho}\) teilbar, so ist auch die entsprechende Differenz \(\gamma_{1}-\gamma_{2}\) von je zwei konjugierten ganzen Zahlen \Sp{mindestens} durch dieselbe Potenz von \(p\) teilbar, da jede ganze algebraische Zahl nebst ihren konjugierten aus den konjugierten Fundamentalformen durch eine ganzzahlige Spezialisierung \((u_{i}=a_{i})\) der Unbestimmten hervorgeht; umgekehrt ist \(w_{1}-w_{2}\) \Sp{höchstens} durch \(p^{\sigma}\) teilbar, wenn eine ganze Zahl \(\gamma\) existiert, für welche \(\gamma_{1}-\gamma_{2}\) genau durch \(p^{\sigma}\) teilbar ist.

Mit Hilfe dieser einfachen Bemerkung kann nun die vorliegende Aufgabe überraschend leicht gelöst werden: Gehören zunächst die beiden konjugierten Fundamentalformen \(w_{k}\) und \(w_{l}\) zu zwei verschiedenen Primteilern von \(p\), so ist die Differenz \(w_{k}-w_{l}\) für unbestimmte \(u_{1}\), \(\ldots\) \(u_{n}\) durch \(p\) gar nicht teilbar, denn wir hatten ja a. S. 228 unten \NFolio{HN08}{269}gezeigt, daß man eine ganze \(p\)-adische Zahl \(\gamma\) so finden kann, daß z. B. \(\gamma_{k}=1\) und \(\gamma_{l}=0\) wird und dann ist ja \(\gamma_{k}-\gamma_{l}=1\) also durch \(p\) nicht teilbar.

Es mögen nun zweitens \(w_{k}\) und \(w_{l}\) zu demselben Primteiler \(\mathfrak{p}\) von \(p\) gehören. Ist wieder \(e\) die Ordnung und \(f\) der Grad von \(\mathfrak{p}\), so sollen also \(w_{k}\) und \(w_{l}\) irgend zwei unter den \(\lambda=ef\) konjugierten Fundamentalformen sein, welche wir in \Go{or-eq-1385-5a}{(5a)} so angeordnet hatten:
\[\EqKey{or-eq-1392-8}\begin{array}{llll} w_{1}, & w_{2}, & \ldots & w_{e}, \\ w_{1}^{(p)}, & w_{2}^{(p)}, & \ldots & w_{e}^{(p)}, \\ \vdots & & & \\ w_{1}^{(p^{f-1})}, & w_{2}^{(p^{f-1})}, & \ldots & w_{e}^{(p^{f-1})}, \end{array} \tag{8}\]
Gehören nun \(w_{k}\) und \(w_{l}\) zwei verschiedenen Zeilen dieses Systemes an, so ist \(w_{k}-w_{l}\) wieder für unbestimmte \(u_{i}\) nicht durch \(p\) teilbar. In der Tat, setzt man speziell: \(w_{1}=\eta\), wo \(\eta\) eine Zahl des Koeffizientenkörpers ist, welche zum Exponenten \(f\) selber paßt, so wird ja:
\[w_{1}=w_{2}=\cdots=w_{e}=\eta,\]
und entsprechend werden alle Zahlen der zweiten, dritten, \(\ldots\) \(f^{\text{ten}}\) Reihe einander gleich und zwar bzw. gleich \(\eta^{p}\), \(\eta^{p^{2}}\), \(\ldots\) \(\eta^{p^{f-1}}\); da nun diese \(f\) Potenzen nach der über \(\eta\) gemachten Voraussetzung alle verschieden sind, so kann auch keine Differenz \(w_{k}-w_{l}\) für unbestimmte \(u_{h}\) \(p\) enthalten, wenn \(w_{k}\) und \(w_{l}\) verschiedenen Reihen unseres Schemas angehören.

Es mögen jetzt endlich die konjugierten Formen \(w_{k}\) und \(w_{l}\) beide derselben etwa der ersten Horizontalreihe unseres Schemas angehören. Dann sind sie also für den zugehörigen Koeffizientenkörper \(K(\eta)\) konjugiert, und ihre Entwicklungen haben die Form:
\[\begin{aligned} w_{k} &=U_{0}+U_{1}\pi_{k}+U_{2}\pi_{k}^{2}+\cdots, \\ w_{l} &=U_{0}+U_{1}\pi_{l}+U_{2}\pi_{l}^{2}+\cdots, \end{aligned} \tag{9}\]
wo die \(U_{i}\) \(p\)-adische Formen des Koeffizientenkörpers \(K(\eta)\) sind. Dann folgt aus der Gleichung:
\[w_{k}-w_{l}=(\pi_{k}-\pi_{l})(U_{1}+U_{2}(\pi_{k}+\pi_{l})+\cdots), \tag{9a}\]
daß die Differenz \(w_{k}-w_{l}\) für variable \(u_{1}\), \(\ldots\) \(u_{n}\) mindestens durch \(\pi_{k}-\pi_{l}\) teilbar ist; sie kann aber auch keine höhere Potenz von \(\mathfrak{p}\) enthalten als in \((\pi_{k}-\pi_{l})\) enthalten ist; setzt man nämlich, was ja stets möglich ist, \(w_{k}=\pi_{k}\) also \(w_{l}=\pi_{l}\), so wird \(w_{k}-w_{l}=\pi_{k}-\pi\Sic{182}\) \NFolio{HN08}{270}selbst, d. h. \(w_{k}-w_{l}\) kann wirklich keine höhere Potenz von \(\mathfrak{p}\) enthalten. Wir können also den folgenden wichtigen Satz aussprechen:

\LineKey{or-eq-1394-10}\Go{or-eq-1394-10}{(10)} Sind \(w_{1}\), \(w_{2}\), \(\ldots\) \(w_{n}\) die \(n\) konjugierten Fundamentalformen eines Körpers \(n^{\text{ter}}\) Ordnung, und ist \(p\) eine beliebige Primzahl, so sind von den Differenzen \(w_{k}-w_{l}\) alle und nur diejenigen durch eine Potenz von \(p\) mit positivem Exponenten teilbar, in welchen \(w_{k}\) und \(w_{l}\) zu demselben Primteiler \(\mathfrak{p}\) von \(p\) gehören und außerdem für den zugehörigen Koeffizientenkörper \(K(\eta)\) konjugiert sind. Ist das der Fall, so ist \(w_{k}-w_{l}\) für unbestimmte \(u_{1}\), \(\ldots\) \(u_{n}\) genau durch diejenige Potenz von \(\mathfrak{p}\) teilbar, welche in der Differenz \(\pi_{i}-\pi_{k}\Sic{183}\) der zugehörigen konjugierten Primzahlen enthalten ist.

\noindent Hieraus folgt zunächst, daß die Diskriminante der in der ersten Reihe von \Go{or-eq-1392-8}{(8)} stehenden Zahlen \(w_{1}\), \(w_{2}\), \(\ldots\) \(w_{e}\) genau durch die in
\[\prod_{i, k=1}^{e}\Sic{184}(\pi_{i}-\pi_{k})^{2}=|\pi_{1}^{h}, \pi_{2}^{h}, \cdots \pi_{e}^{h}|^{2}\]
enthaltene Potenz von \(p\), also nach \Go{or-eq-1394-10}{(10)} a. S. 219 genau durch \(p^{\overline{e}-1}\) teilbar ist, und wörtlich dasselbe gilt für die Diskriminanten der in der zweiten, dritten, \(\ldots\) \(f^{\text{ten}}\) Zeile stehenden Formen. Also ist die Diskriminante aller \(ef\) zu \(\mathfrak{p}\) gehörigen Fundamentalformen in \Go{or-eq-1392-8}{(8)} genau durch
\[p^{f(\overline{e}-1)}=n(\mathfrak{p}^{\overline{e}-1})\]
teilbar. Da endlich dasselbe für jeden der \(h\) zu \(p\) gehörigen Primteiler gilt, und außerdem die Differenz \(w_{k}-w_{l}\) zweier zu verschiedenen Primteilern gehörigen Fundamentalformen \(p\) gar nicht enthält, so folgt, daß die ganze Fundamentaldiskriminante genau durch
\[n(\mathfrak{p}_{1}^{\overline{e}_{1}-1}\ldots\mathfrak{p}_{h}^{\overline{e}_{h}-1})\]
teilbar ist, also \(p\) genau so oft enthält als die Körperdiskriminante. Da aber \(p\) ganz beliebig gewählt war, so ist hiermit der Fundamentalsatz bewiesen:

(11) Die Diskriminante der Fundamentalgleichung \(\mathfrak{D}(u_{1}, \ldots u_{n})\) ist eine homogene Form der Unbestimmten \(u_{1}\), \(u_{2}\), \(\ldots\) \(u_{n}\), deren Zahlenteiler genau gleich der Körperdiskriminante ist.

\NFolio{HN08}{271}\Head{\SecKey{B10-s3}\HeadMark{B10-h1397}{§ 3. Die gemeinsamen außerwesentlichen Teiler der Gleichungsdiskriminanten eines Körpers}§ 3. Die gemeinsamen außerwesentlichen Teiler der Gleichungsdiskriminanten eines Körpers.}
Aus den Resultaten des vorigen Abschnittes folgt, daß die Diskriminante der Fundamentalgleichung:
\[\EqKey{or-eq-1398-1}d(1, w, w^{2}, \cdots w^{n-1})=|1, w_{i}, w_{i}^{2}, \cdots w_{i}^{n-1}|^{2}=D\cdot|U_{k}^{(i)}|^{2} \tag{1}\]
gleich der Körperdiskriminante \(D\) multipliziert mit einer \Sp{primitiven} Form \(|U_{k}^{(i)}|^{2}\) ist, daß sie also außer jener Körperdiskriminante keinen einzigen Zahlenteiler besitzt. Legt man nun in der Fundamentalform:
\[w=u_{1}\eta^{(1)}+u_{2}\eta^{(2)}+\cdots+u_{n}\eta^{(n)} \tag{1a}\]
den Unbestimmten alle möglichen ganzzahligen Werte \(u_{i}=a_{i}\) bei, so erhält man alle ganzen Zahlen
\[\gamma=a_{1}\eta^{(1)}+a_{2}\eta^{(2)}+\cdots+a_{n}\eta^{(n)} \tag{1b}\]
jenes Körpers, und durch die gleichen Substitutionen ergeben sich aus \Go{or-eq-1398-1}{(1)} alle zu diesen ganzen Zahlen gehörigen Gleichungsdiskriminanten:
\[\EqKey{or-eq-1398-2}d(1, \gamma, \gamma^{2}, \cdots \gamma^{n-1})=|1, \gamma_{i}, \gamma_{i}^{2}, \cdots \gamma_{i}^{n-1}|^{2}=D|A_{k}^{(i)}|^{2}. \tag{2}\]
Könnte man nun \(\gamma\) so auswählen, daß die ganze Zahl \(|A_{k}^{(i)}|^{2}\) gleich Eins würde, so bildeten die \(n\) Potenzen \((1, \gamma, \ldots \gamma^{n-1})\) ein Fundamentalsystem für den Körper \(K(\alpha)\), d. h. alle ganzen Zahlen \(\overline{\gamma}\) dieses Körpers wären in der Form:
\[\EqKey{or-eq-1398-3}\overline{\gamma}=b_{0}+b_{1}\gamma+\cdots+b_{n-1}\gamma^{n-1} \tag{3}\]
mit ganzzahligen Koeffizienten darstellbar; und dann würde die arithmetische Theorie dieser algebraischen Zahlen nicht die geringste Schwierigkeit bieten. In der Tat könnte man dann die zu einer beliebigen Primzahl \(p\) gehörigen Primteiler \(\mathfrak{p}\), ihre Ordnung und ihren Grad, sowie auch die zu jedem dieser Teiler gehörigen Primzahlen \(\pi\) auf höchst einfache Weise direkt herleiten, wie im \Go{or-B10-s1}{§ 1} des elften Kapitels näher dargelegt werden wird.

Nun zeigte sich bald, daß es im allgemeinen nicht möglich ist, für jeden Körper \(K(\alpha)\) eine dieser Forderung genügende ganze Zahl \(\gamma\) zu finden. Man würde aber genau dieselbe Vereinfachung der ganzen Theorie erhalten, wenn man für jede einzelne reelle Primzahl \(p\) eine ganze Zahl \(\gamma\) so bestimmen könnte, daß die \(n\) Potenzen \((1,\penalty300  \gamma,\penalty300  \gamma^{2},\penalty300  \ldots \gamma^{n-1})\) nur ein Fundamentalsystem \Sp{für diese Primzahl} bildeten, so daß alle modulo \(p\) ganzen Zahlen in der Form \Go{or-eq-1398-3}{(3)} mit \NFolio{HN08}{272}modulo \(p\) ganzen Koeffizienten darstellbar wären. Hierzu wäre nur erforderlich, die Koeffizienten \(u_{i}\) in \Go{or-eq-1398-1}{(1)} durch solche ganzen Zahlen \(a_{i}\) zu ersetzen, daß die ganze Zahl \(|A_{k}^{(i)}|^{2}\) nur nicht durch \(p\) teilbar wäre, während sie sehr wohl andere Teiler besitzen könnte; denn dann folgt ja aus \Go{or-eq-1398-2}{(2)} daß die Diskriminante \(d(1, \gamma, \ldots \gamma^{n-1})\) \Sp{diese} Primzahl nicht öfter enthält als die Körperdiskriminante \(D\), daß also diese \(n\) Potenzen \((1, \gamma, \ldots \gamma^{n-1})\) wirklich ein Fundamentalsystem modulo \(p\) bilden.

Ehe man die eigentümlichen Schwierigkeiten dieser Theorie genauer erkannt hatte, erschien es beinahe als selbstverständlich, daß für eine jede Primzahl \(p\) eine solche Zahl \(\gamma\) bestimmt werden könnte, und so hat es auch nicht an Versuchen gefehlt, auf dieser Grundlage eine allgemeine Theorie der algebraischen Zahlen aufzubauen. Aber wunderbarer Weise zeigte sich, daß es für gewisse Primzahlen \(p\) nicht möglich war, ein solches Fundamentalsystem \((1, \gamma, \ldots \gamma^{n-1})\) zu finden.

Das erste Beispiel dieser Art hatte Herr \Sp{Dedekind} bei dem durch die irreduktible kubische Gleichung
\[\EqKey{or-eq-1401-4}F(x)=x^{3}-x^{2}-2x-8=0 \tag{4}\]
definierten Körper \(K(\overline{\alpha})\) gefunden. Für die Diskriminante der allgemeinen kubischen Gleichung
\[x^{3}+a_{1}x^{2}+a_{2}x+a_{3}=(x-\overline{\alpha}_{1})(x-\overline{\alpha}_{2})(x-\overline{\alpha}_{3})=0\]
gilt die folgende Darstellung (vgl. z. B. Webers Algebra Bd. I, S. 169 \Go{or-eq-1394-10}{(10)}):
\[d(1, \overline{\alpha}, \overline{\alpha}^{2})=a_{1}^{2}a_{2}^{2}+18a_{1}a_{2}a_{3}-4a_{2}^{3}-4a_{1}^{3}a_{3}-27a_{3}^{2}, \tag{5}\]
und hieraus ergibt sich in unserem Falle:
\[d(1, \overline{\alpha}, \overline{\alpha}^{2})=-2012=-2^{2}\cdot 503. \tag{5a}\]
Hiernach ist die Körperdiskriminante entweder \(-503\) oder \(-4\cdot 503\), weil die zur ersten Potenz erhobene Primzahl 503 nicht in dem quadratischen außerwesentlichen Teiler vorkommen kann. Wir werden nun leicht beweisen, nicht nur daß die Primzahl 2 in der Tat ein außerwesentlicher Diskriminantenteiler ist, sondern auch, daß sie als gemeinsamer außerwesentlicher Divisor in allen Gleichungsdiskriminanten dieses kubischen Körpers enthalten ist.

Hier, wie bei den anderen später gefundenen speziellen Körpern erschien aber zunächst das Auftreten dieser \Sp{gemeinsamen außerwesentlichen Teiler} als eine sehr seltene Anomalie, welche allerdings deshalb besonders unbequem und störend empfunden wurde, weil ür\Sic{185} sie und für sie allein die Theorie der Primteiler in völlig anderer \NFolio{HN08}{273}Weise entwickelt werden mußte. Außerdem war bei jenen ersten Betrachtungen der innere Grund, warum diese gemeinsamen außerwesentlichen Teiler auftraten, keineswegs klar.

Die vorher durchgeführten Betrachtungen zeigen nun sofort, daß das Auftreten solcher gemeinsamen außerwesentlichen Diskriminantenteiler eigentlich keine Ausnahme, sondern die Regel ist, und sie enthüllen zugleich den höchst einfachen Grund dieser scheinbar wunderbaren Tatsache. Um diese Einsicht zunächst möglichst deutlich zu geben, betrachte ich den einfachen Fall, daß die den Körper \(n^{\text{ter}}\) Ordnung \(K(\alpha)\) definierende Grundgleichung für den Bereich einer Primzahl \(p\) in \(n\) rationale \(p\)-adische Linearfaktoren zerfällt, daß also für den Bereich von \(p\) die folgende Zerlegung dieser Grundgleichung besteht:
\[f(x)=(x-\alpha_{1})(x-\alpha_{2})\cdots(x-\alpha_{n}) \quad (p), \tag{6}\]
wo die Wurzeln
\[\alpha_{i}=a_{0}^{(i)}+a_{1}^{(i)}p+a_{2}^{(i)}p^{2}+\cdots \quad (p) \tag{6a}\]
ganze \(p\)-adische Zahlen, ihre Koeffizienten \(a^{(i)}\) also Zahlen der Reihe \(0, 1, \cdots p-1\) sind. Dann zerfällt also \(p\) innerhalb \(K(\alpha)\) in \(n\) voneinander verschiedene Primteiler \(\mathfrak{p}_{i}\), deren Grad \(f_{i}\) und deren Ordnung \(e_{i}\) gleich Eins ist. Endlich ist nach dem Satze auf S. 232 die Körperdiskriminante durch \(p\) nicht teilbar.

Ist nun \(\gamma=\varphi(\alpha)\) irgend eine ganze Zahl des Körpers \(K(\alpha)\), so sind die \(n\) konjugierten Zahlen \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) \(\gamma_{n}\) in derselben Weise für den Bereich von \(p\) darstellbar, d. h. es bestehen \(n\) Gleichungen:
\[\begin{array}{l} \gamma_{1}=b_{0}^{(1)}+b_{1}^{(1)}p+b_{2}^{(1)}p^{2}+\cdots, \\ \gamma_{2}=b_{0}^{(2)}+b_{1}^{(2)}p+b_{2}^{(2)}p^{2}+\cdots, \\ \hdotsfor{1} \\ \gamma_{n}=b_{0}^{(n)}+b_{1}^{(n)}p+b_{2}^{(n)}p^{2}+\cdots, \end{array} \quad (p) \tag{6b}\]
in denen alle Koeffizienten \(b^{(i)}\) ebenfalls Zahlen der Reihe \(0, 1, \cdots p-1\) sind. Also gilt für die Diskriminante von \(\gamma\), d. h. für das Differenzenprodukt dieser konjugierten Zahlen \((\gamma_{1}, \gamma_{2}, \ldots \gamma_{n})\) die Kongruenz:
\[\EqKey{or-eq-1404-6c}d(1, \gamma, \cdots \gamma^{n-1})=\prod_{i>k}(\gamma_{i}-\gamma_{k})^{2}\equiv\prod_{i>k}(b_{0}^{(i)}-b_{0}^{(k)})^{2} \quad \ModB{\mon{p}}. \tag{6c}\]
Nehmen wir nun weiter an, daß \(p\) kleiner ist als der Grad \(n\) der Grundgleichung, so ist das Differenzenprodukt der \(n\) Anfangsglieder \(b_{0}^{(1)}\), \(b_{0}^{(2)}\), \(\ldots\) \(b_{0}^{(n)}\) stets durch \(p\) teilbar, wie diese Anfangsglieder auch gewählt sein mögen; in der Tat können ja diese \(n\) Zahlen \(b_{0}^{(i)}\) nur die \(p\) Werte \(0, 1, \ldots p-1\) haben, und da \(p\) kleiner als \(n\) ist, so müssen mindestens \NFolio{HN08}{274}zwei unter ihnen gleich sein. Es ergibt sich also zunächst der merkwürdige Satz:

Ist \(p\) eine Primzahl, welche kleiner ist als der Grad \(n\) des Körpers \(K(\alpha)\), und welche im Bereiche dieses Körpers in \(n\) verschiedene Primteiler zerfällt, so ist \(p\) ein gemeinsamer außerwesentlicher Diskriminantenteiler dieses Körpers.

Die Primzahl \(p\) muß hier also einfach aus dem Grunde in allen Gleichungsdiskriminanten als Teiler auftreten, weil die Anzahl der modulo \(p\) inkongruenten Zahlen kleiner ist als die Anzahl der konjugierten Zahlen. Dieser Satz ist also nur eine einfache Verallgemeinerung jener bekannten trivialen Tatsachen, welche in der elementaren Zahlenlehre z. B. in den Sätzen ausgesprochen werden:

Das Differenzenprodukt
\[(u_{1}-u_{2})(u_{2}-u_{3})(u_{3}-u_{1})\]
von drei beliebigen ganzen Zahlen ist stets eine gerade Zahl, das Differenzenprodukt
\[(u_{1}-u_{2})(u_{2}-u_{3})(u_{3}-u_{4})(u_{4}-u_{1})(u_{1}-u_{3})(u_{2}-u_{4})\]
von vier beliebigen ganzen Zahlen ist stets ein Multiplum von sechs, usw.

Aus dem soeben bewiesenen Satze folgt bereits, daß bei der \Sp{Dedekind}schen Gleichung \Go{or-eq-1401-4}{(4)} die Primzahl 2 gemeinsamer außerwesentlicher Teiler aller Gleichungsdiskriminanten des zugehörigen Körpers ist. Die linke Seite dieser Gleichung zerfällt nämlich für den Bereich von 2 in drei rationale dyadische Linearfaktoren; denn da die Gleichungsdiskriminante \(-2^{2}\cdot 503\) für den Bereich von 2 die Ordnungszahl \(\delta=2\) besitzt, so braucht man nach dem a. S. 68 oben bewiesenen Satze nur zu zeigen, daß jene Funktion modulo \(2^{\delta+1}=8\) betrachtet drei inkongruente Linearfaktoren besitzt. Aus der Kongruenz:
\[x^{3}-x^{2}-2x-8\equiv x(x+1)(x-2) \quad \ModB{\mon{8}}\]
folgt also, daß für den Bereich von 2 eine Zerlegung besteht
\[x^{3}-x^{2}-2x-8=(x-\alpha_{1})(x-\alpha_{2})(x-\alpha_{3}) \quad (2),\]
in welcher \(\alpha_{1}\), \(\alpha_{2}\), \(\alpha_{3}\) ganze dyadische Zahlen sind, welche modulo 4 betrachtet bzw. kongruent \(0\), \(-1\), \(2\) sind. Also zerfällt 2 innerhalb \(K(\alpha)\) in drei verschiedene Primfaktoren ersten Grades, und somit ist diese Primzahl nach dem soeben bewiesenen Satze wirklich ein gemeinsamer außerwesentlicher Teiler aller Gleichungsdiskriminanten dieses Körpers.

\NFolio{HN08}{275}\Head{\SecKey{B10-s4}\HeadMark{B10-h1409}{§ 4. Die notwendigen und hinreichenden Bedingungen dafür, daß eine Primzahl p gemeinsamer außerwesentlicher Diskriminantenteiler eines Körpers K(α) ist}§ 4. Die notwendigen und hinreichenden Bedingungen dafür, daß eine Primzahl \(p\) gemeinsamer außerwesentlicher Diskriminantenteiler eines Körpers \(K(\alpha)\) ist.}
Ich wende mich nun zur vollständigen Beantwortung der Frage, unter welcher Bedingung eine gegebene Primzahl \(p\) \Sp{nicht} gemeinsamer außerwesentlicher Teiler der Gleichungsdiskriminanten aller ganzen Zahlen eines Körpers \(K(\alpha)\) ist. Dies ist dann und nur dann der Fall, wenn man innerhalb dieses Körpers eine ganze Zahl \(\gamma\) so auswählen kann, daß ihre Diskriminante:
\[d(\gamma)=\prod_{i>k}(\gamma_{i}-\gamma_{k})^{2}\]
diese Primzahl nicht öfter enthält als die Diskriminante
\[\mathfrak{D}(u_{1}\cdots u_{n})=\prod_{i>k}(w_{i}-w_{k})^{2}\]
der Fundamentalgleichung, oder, was ganz dasselbe ist, wenn man \(\gamma\) so auswählen kann, daß jede der \(\frac{n(n-1)}{2}\) Differenzen \(\gamma_{i}-\gamma_{k}\) keine höhere Potenz von \(p\) als Teiler enthält, als die Differenz \(w_{i}-w_{k}\) der entsprechenden konjugierten Fundamentalformen. Eine solche ganze algebraische Zahl soll \Sp{für den Bereich von \(p\) regulär heißen}.

Nach dem a. S. 270 oben bewiesenen Satze ist nun \(\gamma\) dann und nur dann für den Bereich von \(p\) regulär, wenn allein diejenigen Differenzen \(\gamma_{i}-\gamma_{k}\) eine Potenz von \(p\) mit positivem Exponenten als Teiler enthalten, für welche \(\gamma_{i}\) und \(\gamma_{k}\) zu demselben Primteiler \(\mathfrak{p}\) von \(p\) gehören und außerdem für den zugehörigen Koeffizientenkörper \(K(\eta)\) konjugiert sind; und zwar muß dann \(\gamma_{i}-\gamma_{k}\) genau durch die in der Differenz \(\pi_{i}-\pi_{k}\) enthaltene Potenz von \(p\) teilbar sein. Kann man keine solche Zahl \(\gamma\) finden, so ist \(p\) außerwesentlicher Teiler aller Gleichungsdiskriminanten von \(K(\alpha)\).

Ich untersuche zunächst, wie eine Zahl \(\gamma\) gewählt werden muß, damit sie sich nur in bezug auf \Sp{einen} Primteiler \(\mathfrak{p}\) von \(p\) regulär verhalte, d. h. daß nur die Differenzen \(\gamma_{i}-\gamma_{k}\) der zu \(\mathfrak{p}\) gehörigen konjugierten Zahlen dieselbe Potenz von \(p\) enthalten, wie die entsprechenden Differenzen \(w_{i}-w_{k}\) der konjugierten Fundamentalformen. Sind wieder \(e\) und \(f\) die Ordnung und der Grad von \(\mathfrak{p}\), so bilden nach (12a) a. S. 213 die \(ef\) zu \(\mathfrak{p}\) gehörigen konjugierten Zahlen das folgende Schema:
\[\EqKey{or-eq-1412-1}\begin{array}{llll} \gamma_{1}, & \gamma_{2}, & \cdots & \gamma_{e}, \\ \gamma_{1}^{(p)}, & \gamma_{2}^{(p)}, & \ldots & \gamma_{e}^{(p)}, \\ \vdots & & & \\ \gamma_{1}^{(p^{f-1})}, & \gamma_{2}^{(p^{f-1})}, & \ldots & \gamma_{e}^{(p^{f-1})}, \end{array} \tag{1}\] \NFolio{HN08}{276}von denen immer die in derselben Horizontalreihe stehenden für den Bereich des zugehörigen Koeffizientenkörpers \(K(\eta)\) konjugiert sind. Dann lassen sich die \(e\) konjugierten Zahlen \(\gamma_{i}\) der ersten Reihe nach \Go{or-eq-1418-5}{(5)} a. S. 209 folgendermaßen nach Potenzen einer Primzahl \(\pi_{i}\) entwickeln:
\[\EqKey{or-eq-1412-2}\gamma_{i}=\eta_{0}+\eta_{1}\pi_{i}+\eta_{2}\pi_{i}^{2}+\cdots \quad (i=1, 2, \cdots e), \tag{2}\]
wo \(\eta_{0}\), \(\eta_{1}\), \(\eta_{2}\), \(\ldots\) bestimmte \((p^{f}-1)^{\text{te}}\) Wurzeln der Einheit oder Null bedeuten, also im ganzen \(p^{f}\) verschiedene Werte haben können; und man kann nach dem a. S. 228 unten bewiesenen Satze die \(p\)-adische Zahl \(\gamma\) stets so wählen, daß jene Entwicklungskoeffizienten \(\eta_{k}\) beliebig gegebene Werte aus der Reihe jener \(p^{f}\) möglichen erhalten. Allgemein haben dann die entsprechenden Zahlen der \((h+1)^{\text{ten}}\) Horizontalreihe in \Go{or-eq-1412-1}{(1)} die folgenden Entwicklungen:
\[\gamma_{i}^{(p^{h})}=\eta_{0}^{p^{h}}+\eta_{1}^{p^{h}}\pi_{i}^{(p^{h})}+\eta_{2}^{p^{h}}(\pi_{i}^{(p^{h})})^{2}+\cdots \quad \begin{pmatrix} i=1, 2, \cdots e \\ h=0, 1, \cdots f-1 \end{pmatrix}. \tag{2a}\]
Soll nun \(\gamma\) zunächst für den Bereich von \(\mathfrak{p}\) regulär sein, so müssen die \(f\) Anfangsglieder
\[\EqKey{or-eq-1412-2b}\eta_{0}, \eta_{0}^{p}, \eta_{0}^{p^{2}}, \ldots \eta_{0}^{p^{f-1}} \tag{2b}\]
der in der ersten, zweiten, \(\ldots\) \(f^{\text{ten}}\) Zeile von \Go{or-eq-1412-1}{(1)} stehenden konjugierten Zahlen voneinander verschieden sein; denn wäre z. B. \(\eta_{0}^{p^{2}}=\eta_{0}\), so wäre ja jede Differenz \(\gamma_{i}^{(p^{2})}-\gamma_{k}\) von je einer Zahl der ersten und der dritten Zeile mindestens durch \(\mathfrak{p}\) teilbar, \(\gamma\) wäre also sicher nicht regulär für den Bereich von \(\mathfrak{p}\). Nach der a. S. 191 \Go{or-eq-1404-6c}{(6c)} gemachten Bemerkung sind jene \(f\) Anfangsglieder \Go{or-eq-1412-2b}{(2b)} dann und nur dann alle verschieden, wenn das erste Anfangsglied \(\eta_{0}\), also auch jedes andere \(\eta_{0}^{p^{h}}\), zum Exponenten \(f\) selbst, und nicht zu einem eigentlichen Teiler von \(f\) paßt. Soll aber zweitens jede Differenz
\[\gamma_{i}-\gamma_{k}=(\pi_{i}-\pi_{k})(\eta_{1}+\eta_{2}(\pi_{i}-\pi_{k}\Sic{186})+\cdots)\]
von irgend zwei der ersten Zeile angehörigen Zahlen genau durch die in \(\pi_{i}-\pi_{k}\) enthaltene Potenz von \(p\) teilbar sein, so muß nur \(\eta_{1}\gtrless 0\) sein; ist dies der Fall, so sind von selber auch die entsprechenden Koeffizienten \(\eta_{1}^{p^{h}}\) von Null verschieden, d. h. auch die Differenzen \(\gamma_{i}^{(p^{h})}-\gamma_{k}^{(p^{h})}\) von irgend zwei Zahlen der \((h+1)^{\text{ten}}\) Reihe sind auch nur durch die in \(\pi_{i}^{(p^{h})}-\pi_{k}^{(p^{h})}\) enthaltene Potenz von \(p\) genau teilbar. Es ergibt sich also zunächst der Satz:

Eine Zahl \(\gamma\) ist dann und nur dann in bezug auf einen Primteiler \(f^{\text{ten}}\) Grades \(\mathfrak{p}\) regulär, wenn die Anfangsglieder ihrer zu \(\mathfrak{p}\) gehörigen Entwicklungen \Go{or-eq-1412-2}{(2)} zum Exponenten \(f\) selber passen, während die Koeffizienten von \(\pi\) nur von Null verschieden zu sein brauchen. \NFolio{HN08}{277}Nach der oben gemachten Bemerkung kann beiden Forderungen zugleich stets genügt werden, und zwar kann \(\gamma\) so gewählt werden, daß \(\eta_{0}\) irgend eine zum Exponenten \(f\) passende und \(\eta_{1}\) eine beliebige Einheitswurzel etwa gleich Eins ist.

Es ist jetzt nur noch zu untersuchen, wie die \(p\)-adische Zahl \(\gamma\) gewählt werden muß, damit sie in bezug auf die Primzahl \(p\) selbst regulär sei. Ist wieder:
\[\EqKey{or-eq-1414-3}p=\mathfrak{p}_{1}^{e_{1}}\mathfrak{p}_{2}^{e_{2}}\cdots\mathfrak{p}_{h}^{e_{h}} \tag{3}\]
die Zerlegung von \(p\) in seine Primfaktoren, so muß \(\gamma\) zunächst in bezug auf jeden dieser \(h\) Primteiler regulär sein; ist also allgemein \(f_{l}\) der Grad von \(\mathfrak{p}_{l}\), so müssen die Anfangsglieder der zu \(\mathfrak{p}_{l}\) gehörigen konjugierten Zahlen zum Exponenten \(f_{l}\) selber passen, und die nächsten Koeffizienten von Null verschieden sein. Ferner aber, und das ist die einzige noch weiter hinzutretende Bedingung, müssen die Entwicklungen:
\[\begin{aligned} \gamma' &=\eta_{0}'+\eta_{1}'\pi'+\eta_{2}'\pi'^{2}+\cdots, \\ \gamma'' &=\eta_{0}''+\eta_{1}''\pi''+\eta_{2}''\pi_{2}''^{2}\Sic{187}+\cdots \end{aligned}\]
von irgend zwei zu verschiedenen Primteilern \(\mathfrak{p}'\) und \(\mathfrak{p}''\) gehörigen konjugierten Zahlen so beschaffen sein, daß ihre Differenz durch keine Potenz von \(p\) mit positivem Exponenten teilbar ist.\Fn{Hier, wie in der ganzen folgenden Untersuchung, sollen die den Primteilern \(\mathfrak{p}\) entsprechenden Primzahlen \(\pi\) so gewählt sein, daß sie durch den zugehörigen Divisor \(\mathfrak{p}\) nur einmal, aber durch jeden der \((h-1)\) konjugierten Teiler \(\mathfrak{p}'\) mindestens so oft teilbar sind, wie die Primzahl \(p\) selbst. Nach dem a. S. 228 unten bewiesenen Satze kann man stets \(p\)-adische Zahlen finden, welche dieser Forderung genügen, und aus dem a. S. 282 abgeleiteten allgemeinen Theoreme folgt weiter, daß derselben Forderung auch immer durch \Sp{gewöhnliche} algebraische Zahlen genügt werden kann. Ist die Entwicklungszahl \(\pi\) so gewählt, so ist sie durch die gebrochene Potenz \(p^{\frac{1}{e}}\), aber durch keine höhere Potenz von \(p\) algebraisch teilbar, denn sie enthält ja \(\mathfrak{p}\) genau so oft als \(p^{\frac{1}{e}}\), jeden anderen Primteiler \(\mathfrak{p}'\) aber mindestens so oft als \(p\) selbst. Zwei zu \(\mathfrak{p}'\) und \(\mathfrak{p}''\) gehörige Primzahlen \(\pi'\) und \(\pi''\) sind \Sp{beide} durch \(p^{\varrho}\) teilbar, wenn \(\varrho\) der kleinere unter den Brüchen \(\frac{1}{e'}\) und \(\frac{1}{e''}\) ist.} Da nun für die kleinste in \(\pi'\) und \(\pi''\) zugleich enthaltene Potenz \(p^{\varrho}\) von \(p\) offenbar die Kongruenz:
\[\gamma'-\gamma''\equiv\eta_{0}'-\eta_{0}'' \quad \ModB{\mon{p^{\varrho}}},\]
besteht, so ist jene Differenz nur dann durch \(p^{\varrho}\) teilbar, wenn:
\[\eta_{0}'\equiv\eta_{0}'' \Mod{p^{\varrho}}\]
ist, und zwar müssen hier \(\eta_{0}'\) und \(\eta_{0}''\) bzw. \((p^{f'}-1)^{\text{te}}\) und \((p^{f''}-1)^{\text{te}}\) Wurzeln der Einheit sein, welche zu den Exponenten \(f'\) und \(f''\) passen. \NFolio{HN08}{278}Eine solche Kongruenz kann aber nur dann bestehen, wenn \(\eta_{0}'=\eta_{0}''\) mithin \(f'=f''\) ist, wenn also die Primteiler \(\mathfrak{p}'\) und \(\mathfrak{p}''\) von gleichem Grade sind. In der Tat genügen ja \(\eta_{0}'\) und \(\eta_{0}''\) für den Bereich von \(p\) irreduktiblen Gleichungen des \(f'^{\text{ten}}\) und \(f''^{\text{ten}}\) Grades, deren nullte Näherungswerte auch modulo \(p\) betrachtet irreduktibel bleiben, und diese können somit modulo \(p^{\varrho}\) nur dann eine Wurzel gemeinsam haben, wenn jene irreduktiblen Funktionen modulo \(p\) kongruent sind, wenn also \(f''=f'\) ist. Da endlich alle voneinander verschiedenen \((p^{f'}-1)^{\text{ten}}\) Einheitswurzeln nach S. 190 \Go{or-eq-1414-3}{(3)} und \Go{or-eq-1385-3a}{(3a)} auch modulo \(p\) inkongruent sind, so muß in der Tat \(\eta_{0}'=\eta_{0}''\) sein.

Ordnet man also die \(h\) Primteiler von \(p\) nach ihrem Grade \(f\), und sind allgemein die \(\lambda_{f}\) Primfaktoren:
\[\EqKey{or-eq-1415-4}\overset{(f)}{\mathfrak{p}}_{1}, \overset{(f)}{\mathfrak{p}}_{2}, \ldots \overset{(f)}{\mathfrak{p}}_{\lambda_{f}} \quad (f=1, 2, \cdots) \tag{4}\]
alle diejenigen, welche denselben Grad \(f\) besitzen, so tritt zu den vorher ausgesprochenen Bedingungen dafür, daß \(\gamma\) für den Bereich von \(p\) regulär sei, noch die folgende weitere hinzu:

Die Anfangsglieder der zu den \(\lambda_{f}\) Primteilern \(f^{\text{ten}}\) Grades gehörigen konjugierten Zahlen müssen alle voneinander verschieden sein.

Ist nun \(\gamma\) irgend eine ganze algebraische Zahl des Körpers \(K(\alpha)\), und sind allgemein die Anfangsglieder der zu dem Divisor \(\overset{(f)}{\mathfrak{p}}_{i}\) gehörigen konjugierten Zahlen
\[\overset{(i)}{\eta}_{0}, \overset{(i)}{\eta}_{0}^{p}, \overset{(i)}{\eta}_{0}^{p^{2}}, \ldots \overset{(i)}{\eta}_{0}^{p^{f-1}}, \quad (i=1, 2, \cdots \lambda_{f}),\]
so müssen alle diese \(f\lambda_{f}\) \((p^{f}-1)^{\text{ten}}\) Einheitswurzeln zum Exponenten \(f\) selbst passen und voneinander verschieden sein, wenn \(\gamma\) regulär sein soll. Nun gibt es aber nur eine endliche Anzahl von \((p^{f}-1)^{\text{ten}}\) Einheitswurzeln, welche zum Exponenten \(f\) passen. Ich will deren Anzahl durch \(g(f)\) bezeichnen; sie wird im \Go{or-B10-s6}{§ 6} mit den einfachsten Hilfsmitteln bestimmt werden. Dann ergibt sich aus den soeben durchgeführten Betrachtungen sehr einfach der folgende Satz, durch den die Frage nach den gemeinsamen außerwesentlichen Teilern eines Körpers \(K(\alpha)\) vollständig und höchst einfach gelöst wird:

Es sei:
\[p=\mathfrak{p}_{1}^{e_{1}}\mathfrak{p}_{2}^{e_{2}}\ldots\mathfrak{p}_{h}^{e_{h}}\]
die Zerlegung einer Primzahl \(p\) innerhalb des Körpers \(K(\alpha)\), und es geben die Zahlen \(\lambda_{1}\), \(\lambda_{2}\), \(\ldots\) \(\lambda_{f}\), \(\ldots\) an, wie viele unter diesen \(h\) verschiedenen Primteilern vom Grade \(1,\penalty300  2,\penalty300  \ldots f,\penalty300  \ldots\) sind. Ist dann allgemein \(g(f)\) die Anzahl der \((p^{f}-1)^{\text{ten}}\) Einheitswurzeln, welche zum Exponenten \(f\) passen, so ist \(p\) dann \NFolio{HN08}{279}und nur dann gemeinsamer außerwesentlicher Teiler aller Gleichungsdiskriminanten von \(K(\alpha)\), wenn von den Ungleichungen:
\[\EqKey{or-eq-1418-5}\begin{aligned} \lambda_{1} &>g(1), \\ 2\lambda_{2} &>g(2), \\ \vdots & \\ f\lambda_{f} &>g(f) \\ \vdots & \end{aligned} \tag{5}\]
wenigstens eine erfüllt ist; denn allein in diesem Falle ist es unmöglich, in dem Körper \(K(\alpha)\) eine für den Bereich von \(p\) reguläre Zahl \(\gamma\) aufzufinden.

Zum Beweise dieses merkwürdigen Satzes nehme ich erstens an, es sei für alle Grade \(f\)
\[f\lambda_{f}\leqq g(f) \quad (f=1, 2, \cdots\Sic{188}\]
und zeige zunächst, daß man unter den ganzen \(p\)-adischen Zahlen von \(K(\alpha)\) stets eine in bezug auf \(p\) reguläre Zahl \(\gamma\) finden kann. Es seien nämlich allgemein für \(f=1, 2, \ldots\)
\[\EqKey{or-eq-1419-6}\overset{(i)}{\eta}_{0}, \overset{(i)}{\eta}_{0}^{p}, \ldots \overset{(i)}{\eta}_{0}^{p^{f-1}} \quad (i=1, 2, \cdots \lambda_{f}) \tag{6}\]
\(f\lambda_{f}\) voneinander verschiedene zum Exponenten \(f\) passende \((p^{f}-1)^{\text{te}}\) Einheitswurzeln, welche ja, da n. d. V. \(f\lambda_{f}\leqq g(f)\) ist, stets gefunden werden können. Wählt man dann, was wieder stets möglich ist, die \(p\)-adische algebraische Zahl \(\gamma\) so aus, daß die zu dem \(i^{\text{ten}}\) Primteiler \(f^{\text{ten}}\) Grades \(\overset{(i)}{\mathfrak{p}}_{f}\Sic{189}\) gehörigen Wurzeln die Anfangsglieder \Go{or-eq-1419-6}{(6)} haben, während das folgende Glied erster Ordnung einen beliebigen von Null verschiedenen Koeffizienten, etwa den Koeffizienten 1 besitzt, so ist ja allen vorher aufgestellten Bedingungen genügt, \(\gamma\) ist also wirklich eine für den Bereich von \(p\) reguläre Zahl.

Ist dagegen auch nur eine jener Bedingungen \Go{or-eq-1418-5}{(5)} nicht erfüllt, ist also z. B. für ein bestimmtes \(f\):
\[f\lambda_{f}>g(f),\]
so müssen unter den \(f\lambda_{f}\) Anfangsgliedern derjenigen zu einer beliebigen Zahl konjugierten Wurzeln, welche zu den \(\lambda_{f}\) Primteilern \(f^{\text{ten}}\) Grades \(\overset{(f)}{\mathfrak{p}}_{i}\) gehören, sicher gleiche vorkommen, weil es eben nicht \(f\lambda_{f}\) verschiedene zum Exponenten \(f\) passende \((p^{f}-1)^{\text{te}}\) Einheitswurzeln gibt; es ist also in diesem Falle wirklich nicht möglich, eine für den Bereich von \(p\) reguläre Zahl \(\gamma\) zu finden.

In dem a. S. 273 durchgeführten Beispiele besaß \(p\) innerhalb des Körpers \(n^{\text{ter}}\) Ordnung \(n\) Primfaktoren ersten Grades; hier ist also
\NFolio{HN08}{280}\[\lambda_{1}=n, \quad \lambda_{2}=\lambda_{3}=\cdots=0,\]
während die Anzahl \(g(1)\) aller verschiedenen \(p\)-adischen Zahlen, welche zum Exponenten Eins passen, welche also der Gleichung
\[x^{p}-x=0 \quad (p)\]
genügen, gleich \(p\) ist. Aus unserem allgemeinen Satze folgt also genau wie vorher, daß \(p\) dann und nur dann gemeinsamer außerwesentlicher Diskriminantenteiler von \(K(\alpha)\) ist, wenn
\[1\cdot\lambda_{1}>g(1) \text{ d. h. wenn } n>p\]
ist.

\Head{\SecKey{B10-s5}\HeadMark{B10-h1422}{§ 5. Die Beziehungen zwischen den gewöhnlichen und den p-adischen algebraischen Zahlen eines Körpers}§ 5. Die Beziehungen zwischen den gewöhnlichen und den \(p\)-adischen algebraischen Zahlen eines Körpers.}
Durch die soeben durchgeführten Betrachtungen ist zunächst nur der Beweis geführt, daß allein unter den oben angeführten Bedingungen \Go{or-eq-1418-5}{(5)} a. S. 279 eine für den Bereich von \(p\) reguläre \Sp{\(p\)-adische} Zahl in dem Körper \(K(\alpha)\) gefunden werden kann. Es könnte aber sehr wohl möglich sein, daß auch in diesem Falle keine \Sp{gewöhnliche} algebraische Zahl existiert, welche den an eine reguläre Zahl zu stellenden Forderungen genügt. Dieses Bedenken wird nun durch den folgenden allgemeinen Satz leicht beseitigt werden:

Ist \(\beta\) eine beliebig gegebene \Sp{\(p\)-adische} Zahl des Körpers \(K(\alpha)\), so kann man in demselben Körper stets eine \Sp{gewöhnliche} algebraische Zahl finden, welche jener für eine beliebig hohe Potenz \(p^{k+1}\) als Modul kongruent ist.

In der Tat, sei
\[\EqKey{or-eq-1425-1}\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(n)} \tag{1}\]
ein beliebiges Fundamentalsystem für die ganzen Zahlen von \(K(\alpha)\), dessen Elemente \(\gamma^{(i)}\) also \Sp{gewöhnliche} (nicht \(p\)-adische) algebraische Zahlen sind; dann ist die gegebene \(p\)-adische Zahl \(\beta\) durch dieses System in der Form:
\[\EqKey{or-eq-1425-2}\beta=u_{1}\gamma^{(1)}+u_{2}\gamma^{(2)}+\cdots+u_{n}\gamma^{(n)} \tag{2}\]
darstellbar, wo die Koeffizienten \(u_{i}\) rationale \(p\)-adische Zahlen sind. Sind dann \(u_{1}^{(k)}\), \(u_{2}^{(k)}\), \(\ldots\) \(u_{n}^{(k)}\) die \(k^{\text{ten}}\) Näherungswerte jener Koeffizienten, so besitzt die gewöhnliche (nicht \(p\)-adische) algebraische Zahl desselben Körpers:
\[\beta^{(k)}=u_{1}^{(k)}\gamma^{(1)}+u_{2}^{(k)}\gamma^{(2)}+\cdots+u_{n}^{(k)}\gamma^{(n)}, \tag{2a}\] \NFolio{HN08}{281}welche \Sp{der \(k^{\text{te}}\) Näherungswert von \(\beta\) in bezug auf das System} \((\gamma^{(1)}, \ldots \gamma^{(n)})\) genannt werden soll, offenbar die Eigenschaft, daß
\[\beta\equiv\beta^{(k)} \quad \ModB{\mon{p^{k+1}}}\]
ist, weil ja in der Differenz \(\beta-\beta^{(k)}\) alle Glieder \((u_{h}-u_{h}^{(k)})\gamma^{(h)}\) mindestens durch \(p^{k+1}\) teilbar sind, und zwar ist für alle \(n\) konjugierten Zahlen:
\[\beta_{i}\equiv\beta_{i}^{(k)} \quad \ModB{\mon{p^{k+1}}};\]
damit ist unser Satz bewiesen.

Ich benutze diesen allgemeinen Satz zunächst zu dem Nachweise, daß, falls innerhalb \(K(\alpha)\) eine für \(p\) reguläre \Sp{\(p\)-adische} Zahl \(\beta\) existiert, sicher auch eine reguläre \Sp{gewöhnliche} Zahl in demselben Bereiche gefunden werden kann. Zu diesem Zwecke drücke ich wie in \Go{or-eq-1425-2}{(2)} die \(p\)-adische Zahl \(\beta\) durch das obige Fundamentalsystem \Go{or-eq-1425-1}{(1)} aus, und bilde den ersten Näherungswert von \(\beta\) in bezug auf das System, d. h. die gewöhnliche algebraische Zahl:
\[\beta^{(1)}=u_{1}^{(1)}\gamma^{(1)}+u_{2}^{(1)}\gamma^{(2)}+\cdots+u_{n}^{(1)}\gamma^{(n)},\]
deren Koeffizienten \(u_{h}^{(1)}\) die ersten Näherungswerte der Zahlen \(u_{h}\) sind. Dann besteht für alle \(n\) zu \(\beta\) konjugierten Zahlen die Kongruenz:
\[\beta_{i}\equiv\beta_{i}^{(1)} \quad \ModB{\mon{p^{2}}}.\]
Also ist a fortiori für jeden Primteiler \(\mathfrak{p}_{i}\) von \(p\):
\[\beta_{i}\equiv\beta_{i}^{(1)} \quad \ModB{\mon{\mathfrak{p}_{i}^{2}}},\]
d. h. die Entwicklungen der konjugierten Zahlen \(\beta_{i}\) und \(\beta_{i}^{(1)}\) stimmen alle mindestens in den beiden Anfangsgliedern überein. Da sich aber die Bedingungen dafür, daß \(\beta\) regulär ist, allein auf die beiden Anfangsglieder der Zahlen \(\beta_{i}\) beziehen, so ist \(\beta^{(1)}\) wirklich dann und nur dann für den Bereich von \(p\) regulär, wenn es \(\beta\) ist, und damit ist unsere letzte Behauptung, also auch das Theorem a. S. 279 vollständig bewiesen.

Ich benutze dieses Resultat noch weiter, um auf die merkwürdige prinzipiell wichtige Beziehung hinzuweisen, welche zwischen den \(p\)-adischen und den gewöhnlichen algebraischen Zahlen des Körpers \(K(\alpha)\) besteht. Im zweiten Kapitel war gezeigt worden, daß eine rationale \(p\)-adische Zahl jede Reihe
\[A=a_{r}p^{r}+a_{r+1}p^{r+1}+a_{r+2}p^{r+2}+\cdots\]
ist, deren Koeffizienten \(a_{i}\) völlig beliebige modulo \(p\) reduzierte ganze Zahlen sein können. Eine solche Zahl ist für den Bereich von \(p\) im \NFolio{HN08}{282}allgemeinen nicht einer gewöhnlichen rationalen Zahl gleich, aber es können stets rationale Zahlen, nämlich ihre Näherungswerte genügend hoher Ordnung, gefunden werden, welche diesen Zahlen für den Bereich von \(p\) mit jeder vorgegebenen Genauigkeit gleich sind.

Genau ebenso zeigt sich jetzt, daß die konjugierten \(p\)-adischen algebraischen Zahlen eines Körpers \(K(\alpha)\) für den Bereich dieser Primzahl als Reihen
\[\gamma_{i}=\overset{(i)}{\eta}_{r}\pi_{i}^{r}+\overset{(i)}{\eta}_{r+1}\pi_{i}^{r+1}+\cdots \quad (i=1, 2, \ldots n)\]
dargestellt werden können, deren Koeffizienten innerhalb des zugehörigen Koeffizientenkörpers \(K(\overset{(i)}{\eta})\) in der Weise beliebig angenommen werden können, daß die zu den verschiedenen Primfaktoren
\[\mathfrak{p}_{1}, \mathfrak{p}_{2}, \cdots \mathfrak{p}_{h}\]
von \(p\) gehörigen konjugierten Entwicklungen völlig unabhängig voneinander sind (vgl. S. 228 unten).

Diese konjugierten \(p\)-adischen Zahlen
\[\gamma_{1}, \gamma_{2}, \cdots \gamma_{n}\]
sind dann für den Bereich von \(p\) im allgemeinen nicht \Sp{gewöhnlichen} konjugierten Zahlen desselben Körpers gleich, wohl aber folgt aus den soeben durchgeführten Betrachtungen, daß es gewöhnliche konjugierte Zahlen desselben Körpers gibt, nämlich ihre Näherungswerte
\[\gamma_{1}^{(k)}, \gamma_{2}^{(k)}, \ldots \gamma_{n}^{(k)}\]
von genügend hoher Ordnung \(k\), welche diesen Zahlen für den Bereich von \(p\) mit jeder vorgegebenen Genauigkeit gleich sind. Hieraus folgt sofort der wichtige Satz:

Man kann stets eine gewöhnliche algebraische Zahl des Körpers \(K(\alpha)\) finden, deren \(n\) Konjugierte bestimmt vorgegebene Entwicklungskoeffizienten bis zu den Gliedern einer beliebig hohen Ordnung besitzen.

In der Tat kann man ja eine \(p\)-adische Zahl \(\gamma\) finden, für welche die den einzelnen Primteilern \(\mathfrak{p}_{k}\) entsprechenden Entwicklungen völlig beliebig vorgeschrieben werden können, und ihre Näherungswerte \(\gamma^{(k)}\) sind dann gewöhnliche algebraische Zahlen, deren Entwicklungen mit denen von \(\gamma\) für alle \(n\) konjugierten bis zu den durch \(p^{k+1}\) teilbaren Gliedern übereinstimmen.

Ist also z. B. \(\mathfrak{p}\) ein Primteiler von \(p\) vom Grade \(f\) und von der Ordnung \(e\), so gibt es in dem Körper \(K(\alpha)\) im allgemeinen keine \Sp{gewöhnliche} algebraische Zahl, deren zu \(\mathfrak{p}\) gehörige Entwicklungen bzw. \NFolio{HN08}{283}gleich \(\eta\), \(\eta^{p}\), \(\ldots\) \(\eta^{p^{f-1}}\) sind, wo \(\eta\) eine primitive \((p^{f}-1)^{\text{te}}\) Einheitswurzel bedeutet, während die zu jedem anderen Primteiler \(\mathfrak{p}'\) gehörigen konjugierten Zahlen alle gleich Null sind. Wohl aber gibt es gewöhnliche Zahlen, deren konjugierte jenen Einheitswurzeln für eine beliebig hohe Potenz \(p^{k+1}\) kongruent bzw. durch eine beliebig hohe Potenz von \(p\) algebraisch teilbar sind. Ebenso gibt es im allgemeinen keine \Sp{gewöhnliche} algebraische Zahl \(\pi\), deren \(ef\) für den Bereich von \(\mathfrak{p}\) konjugierte bzw. gleich
\[\sqrt[e]{\eta p}, \sqrt[e]{\eta^{p}p}, \ldots \sqrt[e]{\eta^{p^{f-1}}p}\]
sind, wo die \(e^{\text{te}}\) Wurzel in ihren \(e\) verschiedenen Bedeutungen angenommen wird, während alle übrigen konjugierten Zahlen gleich Null sind, wohl aber kann man in diesem Körper gewöhnliche algebraische Zahlen finden, deren konjugierte jenen Zahlen für jede noch so hohe Potenz von \(p\) als Modul kongruent sind.

Eine wie große Genauigkeit für den Bereich von \(p\) also auch gefordert werde, immer kann man in dem Körper \(K(\alpha)\) gewöhnliche algebraische Zahlen finden, durch welche die in die Rechnung eingeführten \(p\)-adischen Zahlen unbedenklich ersetzt werden können, genau ebenso, wie eine jede irrationale Zahl mit jeder vorgegebenen Genauigkeit ihrer Größe nach durch ihre rationalen Näherungswerte ersetzt werden kann.

Auf S. 317 \Go{or-eq-1415-4}{(4)} wird im Anschluß an diese Betrachtungen der Nachweis geführt werden, daß man stets algebraische Zahlen des Körpers \(K(\alpha)\) finden kann, welche für den Bereich von beliebig vielen auch zu verschiedenen reellen Primzahlen gehörigen Primteilern \(\mathfrak{p}\), \(\mathfrak{q}\), \(\mathfrak{r}\), \(\ldots\) \(\mathfrak{s}\) beliebig vorgegebene Entwicklungen bis zu Gliedern beliebig hoher Ordnung haben, und welche sich sonst überall regulär verhalten.

Auch in der Theorie der algebraischen Funktionen einer Variabeln gelingt es, wie hier beiläufig erwähnt werde, die \(n\) Wurzeln \(u_{1}\), \(u_{2}\) \(\ldots\) \(u_{n}\) einer algebraischen Gleichung \(n^{\text{ten}}\) Grades:
\[f(u, z)=0\]
für \(u\) mit rationalen Funktionen von \(z\) als Koeffizienten in der Umgebung einer Stelle \(z=a\) in Potenzreihen zu entwickeln, von denen immer je \(e\) nach ganzen Potenzen von \((z-a)^{\frac{1}{e}}\) fortschreiten und konjugiert sind, wenn diese zu einem und demselben \(e\)-blättrigen Verzweigungspunkte gehören; und dieselben Entwicklungen gelten für jede rationale Funktion \(w=\varphi(u, z)\) von \(z\) und \(u\), d. h. für jede Funktion des zugehörigen Körpers \(K(z, u)\).

Betrachtet man allgemeiner die Gesamtheit aller rationalen Funktionen \(\overline{w}=\overline{\varphi}(u, z)\) von \(u\) deren Koeffizienten jetzt nur in der Umgebung \NFolio{HN08}{284}der Stelle \((z=a)\) konvergente Potenzreihen von rationalem Charakter sind, so lassen diese in der Umgebung jener Stelle genau dieselben Entwicklungen zu, wie die Funktionen des Körpers \(K(z, u)\), mit der Maßgabe, daß man stets eine Funktion \(\overline{w}\) finden kann, welche in der Umgebung der zur Stelle \(z=a\) gehörigen Verzweigungspunkte beliebig vorgegebene Entwicklungen \(\overline{w}_{1}\), \(\ldots\) \(\overline{w}_{n}\) besitzt. Eine solche Funktion \(\overline{w}\) wird im allgemeinen nicht dem Körper \(K(z, u)\) angehören, also nicht rational von \(u\) \Sp{und von} \(z\) abhängen, jedoch man zeigt auch hier, daß man innerhalb dieses Körpers Funktionen \(w\) finden kann, welche in der Umgebung der Stelle \((z=a)\) mit jeder vorgegebenen Genauigkeit mit \(\overline{w}\) übereinstimmen d. h. beliebig vorgegebene Entwicklungen besitzen. So kann man z. B. stets Funktionen jenes Körpers finden, deren konjugierte in der Umgebung eines \(e\)-blättrigen Verzweigungspunktes mit beliebiger Annäherung gleich \((z-a)^{\frac{1}{e}}\) selbst sind, während sie in der Umgebung jeder anderen zu \((z=a)\) gehörigen Stelle mit der gleichen Annäherung gleich Null werden.

\Head{\SecKey{B10-s6}\HeadMark{B10-h1437}{§ 6. Die Anzahl g(f) der zum Exponenten f passenden (p\textasciicircum{}f − 1)ten Einheitswurzeln}§ 6. Die Anzahl \(g(f)\) der zum Exponenten \(f\) passenden \((p^{f}-1)^{\text{ten}}\) Einheitswurzeln.}
Zur vollständigen Lösung der Frage nach den gemeinsamen außerwesentlichen Diskriminantenteilern eines Körpers \(K(\alpha)\) fehlt noch die Bestimmung der Anzahl \(g(f)\) aller zum Exponenten \(f\) passenden \((p^{f}-1)^{\text{ten}}\) Einheitswurzeln. Ich löse diese Frage einfach dadurch, daß ich die Gleichung
\[\EqKey{or-eq-1438-1}G_{f_{0}}(x)=\prod(x-\overset{(f_{0})}{\eta})=0 \tag{1}\]
aufsuche, deren einfache Wurzeln alle und nur die zum Exponenten \(f_{0}\) passenden Einheitswurzeln \(\overset{(f_{0})}{\eta}\) sind, wenn \(f_{0}\) irgend einen Teiler von \(f\) oder \(f\) selbst bedeutet. Dann ist der Grad dieser Gleichung die gesuchte Anzahl \(g(f_{0})\).

Nach den a. S. 189 flgde. hergeleiteten Sätzen kann nun jene Funktion \(G_{f_{0}}(x)\) sehr leicht bestimmt werden. Da nämlich die Gleichung des \((p^{f})^{\text{ten}}\) Grades
\[H_{f}(x)=x^{p^{f}}-x=\prod(x-\eta)=0\]
alle und nur die Einheitswurzeln \(\eta\) als einfache Wurzeln enthält, welche zu \(f\) oder zu einem Teiler von \(f\) passen, so findet man, wenn man rechts immer alle zu einem und demselben Exponenten \(f_{0}\) passenden \NFolio{HN08}{285}Linearfaktoren \((x-\overset{(f_{0})}{\eta})\) zusammenfaßt und ihr Produkt durch \(G_{f_{0}}(x)\) bezeichnet, die Gleichung
\[\EqKey{or-eq-1439-2}H_{f}(x)=x^{p^{f}}-x=\prod_{f_{0}|f}G_{f_{0}}(x), \tag{2}\]
wo die Multiplikation rechts über alle Teiler \(f_{0}\) von \(f\) auszudehnen ist; und diese Gleichung besteht identisch für jedes beliebige \(f\). Wählt man z. B. \(f=6\) und schreibt außerdem noch die entsprechenden Gleichungen für alle Teiler 3, 2 und 1 von 6 hin, so erhält man nun die vier Gleichungen:
\[\begin{array}{lllll} H_{6}(x)= & G_{6}(x) & G_{3}(x) & G_{2}(x) & G_{1}(x), \\ H_{3}(x)= & & G_{3}(x) & & G_{1}(x), \\ H_{2}(x)= & & & G_{2}(x) & G_{1}(x), \\ H_{1}(x)= & & & & G_{1}(x), \end{array} \tag{2a}\]
und aus ihnen berechnen sich die vier Funktionen \(G(x)\) auf der rechten Seite leicht folgendermaßen:
\[\begin{aligned} G_{6}(x) &=\frac{H_{6}(x)H_{1}(x)}{H_{3}(x)H_{2}(x)} &&=\frac{(x^{p^{6}}-x)(x^{p}-x)}{(x^{p^{3}}-x)(x^{p^{2}}-x)}, \\ G_{3}(x) &=\frac{H_{3}(x)}{H_{1}(x)} &&=\frac{x^{p^{3}}-x}{x^{p}-x}, \\ G_{2}(x) &=\frac{H_{2}(x)}{H_{1}(x)} &&=\frac{x^{p^{2}}-x}{x^{p}-x}, \\ G_{1}(x) &=H_{1}(x) &&=x^{p}-x. \end{aligned} \Sic{190}\tag{3a}\]
Also ergeben sich für die gesuchten Anzahlen \(g(6)\), \(g(3)\), \(g(2)\), \(g(1)\) die Werte:
\[\begin{aligned} g(6) &=p^{6}-p^{3}-p^{2}+p, & g(3) &=p^{3}-p, \\ g(2) &=p^{2}-p, & g(1) &=p. \end{aligned} \tag{2c}\]

Genau ebenso kann nun allgemein die zu einem beliebigen Exponenten \(f\) gehörige Funktion \(G_{f}(x)\) bestimmt werden. Schreibt man nämlich auch hier die Gleichung \Go{or-eq-1439-2}{(2)} für \(f\) und alle Teiler \(f_{0}\) von \(f\) hin, so erhält man wieder genau so viele Gleichungen
\[\EqKey{or-eq-1440-3}H_{f_{0}}(x)=\prod_{\overline{f}_{0}|f}\Sic{191}G_{\overline{f}_{0}}(x), \tag{3}\]
als \(f\) Teiler \(f_{0}\) besitzt, in denen rechts jedesmal über alle Teiler \(\overline{f}_{0}\) von \(f_{0}\) zu multiplizieren ist. Ist also \(A\) die Anzahl aller Teiler von \(f\), so erhält man in \Go{or-eq-1440-3}{(3)} ein System von \(A\) Gleichungen mit den \(A\) Unbekannten \(G_{\overline{f}_{0}}(x)\), welches sehr leicht aufgelöst werden kann, und zwar ergibt eine einfache Betrachtung, daß sich die Funktion \(G_{f}(x)\) in der \NFolio{HN08}{286}folgenden bemerkenswert einfachen Art durch die gegebenen Funktionen \(H_{f_0}(x)=x^{p^{f_0}}-x\) ausdrücken läßt:
\[\EqKey{or-eq-1440-4}\begin{aligned} G_f(x)&=\frac{H_f(x)\cdot\prod\limits_{(q,q')}H_{\frac{f}{qq'}}(x)\cdots}{\prod\limits_{(q)}H_{\frac{f}{q}}(x)\cdot\prod\limits_{(q,q',q'')}H_{\frac{f}{qq'q''}}(x)\cdots} \\ &=\frac{(x^{p^{f}}-x)\cdot\prod\limits_{(q,q')}(x^{p^{\frac{f}{qq'}}}-x)\cdots}{\prod\limits_{(q)}(x^{p^{\frac{f}{q}}}-x)\cdot\prod\limits_{(q,q',q'')}(x^{p^{\frac{f}{qq'q''}}}-x)\cdots}. \end{aligned}\tag{4}\]
Hier bedeuten \(q\), \(q'\), \(q''\), \(\ldots\) die sämtlichen \Sp{voneinander verschiedenen} Primfaktoren von \(f\); d. h. im Zähler ist über alle und nur die Funktionen \(H_{f_0}(x)=x^{p^{f_0}}-x\) zu multiplizieren, deren Exponent \(f_0\) gleich \(f\) ist, oder eine \Sp{gerade} Anzahl \Sp{verschiedener} Primfaktoren \(q\), \(q'\), \(q''\), \(\ldots\) weniger enthält als \(f\), während der Nenner das Produkt aller derjenigen Funktionen \(x^{p^{f_0}}-x\) ist, deren Exponent eine ungerade Anzahl \Sp{verschiedener} Primfaktoren weniger als \(f\) besitzt. Diejenigen Funktionen \(x^{p^{f_0}}-x\), in welchen der Teiler \(f_0\) von \(f\) auch nur zwei \Sp{gleiche} Primfaktoren weniger als \(f\) hat, kommen weder im Zähler noch im Nenner vor.

Zum Beweise bemerke ich zunächst, daß im Zähler und Nenner des Quotienten \Go{or-eq-1440-4}{(4)} überhaupt nur solche Linearfaktoren \(x-\eta\) vorkommen, in denen \(\eta\) eine zum Exponenten \(f\) oder zu einem Teiler von \(f\) passende Einheitswurzel ist, da ja die im Zähler und Nenner stehenden Funktionen \(H(x)\) keine anderen Linearfaktoren enthalten. Zweitens erkennt man sofort, daß jeder Linearfaktor \((x-\overset{(f)}{\eta})\) von \(G_f(x)\), in welchem \(\overset{(f)}{\eta}\) zum Exponenten \(f\) selber paßt, seiner Definition nach nur in \(H_f(x)\) und zwar nur einmal enthalten ist, also auch auf der rechten Seite von \Go{or-eq-1440-4}{(4)} wirklich nur einmal vorkommt. Es bleibt also nur noch zu zeigen, daß jeder Linearfaktor \((x-\overset{(f_0)}{\eta})\), in welchem \(\overset{(f_0)}{\eta}\) zu einem bestimmten \Sp{eigentlichen} Teiler \(f_0\) von \(f\) paßt, ebenso oft im Zähler wie im Nenner von \Go{or-eq-1440-4}{(4)} vorkommt, so daß er sich aus jenem Quotienten weghebt.

Um diesen letzten Beweis zu führen, nehme ich an, es seien
\[\EqKey{or-eq-1442-5}q_1, q_2, \cdots q_h\tag{5}\]
diejenigen \Sp{voneinander verschiedenen} Primzahlen, welche der eigentliche Teiler \(f_0\) weniger oft als \(f\) enthält. Dann ist \((x-\overset{(f_0)}{\eta})\) in allen und \NFolio{HN08}{287}nur den Funktionen \(H_{\frac{f}{qq'\ldots}}(x)\) enthalten, deren Index ein Multiplum von \(f_0\) ist, und dies ist nur dann der Fall, wenn der Nenner des Index \(\frac{f}{qq'\ldots}\) nur aus den Primzahlen \Go{or-eq-1442-5}{(5)} besteht. Enthält nämlich jener Nenner \(qq'q''\ldots\) auch nur eine nicht in \Go{or-eq-1442-5}{(5)} vorkommende Primzahl \(q_0\), so ist der Index \(\frac{f}{qq'\ldots}\) durch \(f_0\) nicht teilbar, weil ja \(f_0\) die Primzahl \(q_0\) ebenso oft enthält als \(f\), während \(q_0\) in dem Index einmal weniger oft auftritt. Besteht dagegen der Nenner des Index \(\frac{f}{qq'\ldots}\) nur aus den Primzahlen \Go{or-eq-1442-5}{(5)}, so ist der Index sicher ein Multiplum von \(f_0\), da ja \(f_0\) jeden dieser Primfaktoren mindestens einmal weniger enthält als \(f\), während in dem Index nur gewisse unter ihnen einmal weniger oft vorkommen.

Also ist \((x-\overset{(f_0)}{\eta})\) in allen und nur den Funktionen \(H(x)\) im Zähler und Nenner von \Go{or-eq-1440-4}{(4)} enthalten, deren Indizes die folgenden sind:
\[f, \frac{f}{q_i}, \frac{f}{q_iq_k}, \frac{f}{q_iq_kq_l}, \cdots,\tag{6}\]
wo \(q_i\), \(q_iq_k\), \(q_iq_kq_l\), \(\ldots\) die \(h\) Primzahlen \Go{or-eq-1442-5}{(5)}, ihre \(\frac{h(h-1)}{1\cdot 2}\) Produkte zu je zweien, ihre \(\frac{h(h-1)(h-2)}{1\cdot 2\cdot 3}\) Produkte zu je dreien usw. bedeuten; und zwar stehen diese Funktionen im Zähler oder im Nenner des Quotienten \Go{or-eq-1440-4}{(4)}, jenachdem die Anzahl der im Nenner ihres Index stehenden Primzahlen gerade oder ungerade ist. Demnach ist der Exponent von \((x-\overset{(f_0)}{\eta})\) in jenem Quotienten gleich:
\[1-h+\frac{h(h-1)}{1\cdot 2}-\frac{h(h-1)(h-2)}{1\cdot 2\cdot 3}+\cdots\pm 1=(1-1)^{h}=0,\]
falls \(h>0\), d. h. wenn \(f_0\) wirklich ein \Sp{eigentlicher} Teiler von \(f\) ist. Damit ist die Richtigkeit der Gleichung \Go{or-eq-1440-4}{(4)} vollständig bewiesen.

Aus \Go{or-eq-1438-1}{(1)} ergab sich zunächst, daß \(G_f(x)\) eine ganze Funktion von \(\alpha\Sic{192}\) mit ganzzahligen \Sp{\(p\)-adischen} Koeffizienten des Körpers \(K(\eta)\) ist; da aber diese Funktion nach \Go{or-eq-1440-4}{(4)} gleich dem Quotienten zweier ganzen Funktionen mit \Sp{rationalen} ganzzahligen Koeffizienten ist, in welchen der Koeffizient der höchsten Potenz gleich Eins ist, so folgt, daß die Funktionen \(G_f(x)\) sämtlich \Sp{gewöhnliche} ganzzahlige Koeffizienten besitzen.

Wir können die Darstellung \Go{or-eq-1440-4}{(4)} von \(G_f(x)\) wesentlich einfacher schreiben, wenn wir in diese Gleichung die s. g. \Sp{Möbiusschen Koeffizienten} in der \Sp{Kronecker}schen Bezeichnung einführen. Ist nämlich \(d\) eine beliebige positive ganze Zahl, so wollen wir unter dem Symbole \(\varepsilon_d\) immer die Zahl Null verstehen, wenn der Index \(d\) auch nur eine Primzahl mehr als einmal enthält. Besitzt dagegen
\NFolio{HN08}{288}\[d=q_1q_2\cdots q_h\]
lauter verschiedene Primfaktoren, so soll \(\varepsilon_d=(-1)^{h}\), d. h. gleich \(+1\) oder gleich \(-1\) sein, jenachdem die Anzahl dieser Primfaktoren gerade oder ungerade ist.

Dann kann man die Darstellung \Go{or-eq-1440-4}{(4)} von \(G_f(x)\) offenbar in der folgenden einfachen Form schreiben:
\[\EqKey{or-eq-1446-7}G_f(x)=\prod_{d|f}H_{\frac{f}{d}}(x)^{\varepsilon_d}=\prod_{dd'=f}H_{d'}(x)^{\varepsilon_d},\tag{7}\]
wo das erste Produkt auf der rechten Seite über alle Teiler \(d\) von \(f\), das zweite über alle Zerlegungen von \(f=dd'\) in zwei komplementäre Faktoren zu erstrecken ist; denn wegen der Eigenschaften der Möbiusschen Koeffizienten werden ja alle Potenzen \(H_{\frac{f}{d}}(x)^{\varepsilon_d}\) gleich Eins, in denen der Nenner \(d\) auch nur eine Primzahl mehrfach enthält, da ihr Exponent \(\varepsilon_d=0\) ist.

Aus der Gleichung \Go{or-eq-1440-4}{(4)} oder \Go{or-eq-1446-7}{(7)} ergibt sich endlich die Anzahl der zum Exponenten \(f\) passenden Einheitswurzeln \(\overset{(f)}{\eta}\) gleich dem Grade von \(G_f(x)\); es ist also:
\[\begin{aligned} g(f)&=p^{f}-\sum_{(q)}p^{\frac{f}{q}}+\sum_{(q,q')}p^{\frac{f}{qq'}}-\sum_{(q,q',q'')}p^{\frac{f}{qq'q''}}+\cdots \\ &=\sum_{d|f}\varepsilon_dp^{\frac{f}{d}}=\sum_{dd'=f}\varepsilon_dp^{d'}. \end{aligned}\tag{8}\]
Diese Zahl muß ein Vielfaches von \(f\) sein, denn die zum Exponenten \(f\) passenden Einheitswurzeln lassen sich ja in Reihen
\[\eta_i, \eta_i^{p}, \eta_i^{p^{2}}, \ldots \eta_i^{p^{f-1}}\tag{9}\]
zu je \(f\) Gliedern anordnen, welche alle untereinander verschieden sind.

Auf Grund der soeben gewonnenen Erkenntnis können wir jetzt das Resultat der im \Go{or-B10-s4}{§ 4} durchgeführten Untersuchung folgendermaßen aussprechen:

Ist allgemein \(\lambda_f\) die Anzahl der verschiedenen Primfaktoren vom Grade \(f\), welche die Primzahl \(p\) in dem Körper \(K(\alpha)\) besitzt, so ist \(p\) dann und nur dann gemeinsamer außerwesentlicher Diskriminantenteiler des Körpers \(K(\alpha)\), wenn von den Ungleichungen:
\[\lambda_f>\frac{1}{f}\left(\sum_{dd'=f}\varepsilon_dp^{d'}\right)\quad (f=1,2,\cdots)\]
mindestens eine erfüllt ist.

\NFolio{HN08}{289}\Head{\SecKey{B10-s7}\HeadMark{B10-h1450}{§ 7. Anderes Kriterium für die gemeinsamen außerwesentlichen Diskriminantenteiler. Die Ergänzungskörper für einen Körper in bezug auf eine Primzahl}§ 7. Anderes Kriterium für die gemeinsamen außerwesentlichen Diskriminantenteiler. Die Ergänzungskörper für einen Körper in bezug auf eine Primzahl.}
Aus der soeben durchgeführten Untersuchung geht hervor, daß in der Diskriminante der Fundamentalgleichung
\[\mathfrak{D}(u_1,\cdots u_n)=\mathfrak{D}\cdot\mathfrak{E}(u_1,\cdots u_n)\tag{1}\]
für einen Körper \(K(\alpha)\) die primitive Form \(\mathfrak{E}(u_1,u_2,\ldots u_n)\), obwohl sie als Funktion der Unbestimmten \(u_i\) keinen Zahlenteiler besitzt, doch für alle ganzzahligen Wertsysteme dieser Unbestimmten einen und denselben Primteiler \(p\) als Faktor enthalten kann. In diesem Falle ist \(p\) gemeinsamer außerwesentlicher Teiler aller Gleichungsdiskriminanten von \(K(\alpha)\). Man kann nun, wie noch kurz bewiesen werden soll, dieselbe Frage auch ganz ohne Kenntnis der Natur der primitiven Form \(\mathfrak{E}(u_1,\ldots u_n)\) mit Hilfe des folgenden leicht zu beweisenden Hilfssatzes lösen:

Eine ganze ganzzahlige Form \(\mathfrak{E}(u_1,\ldots u_n)\) ist dann und nur dann für alle ganzzahligen \(u_i\) durch eine Primzahl \(p\) teilbar, wenn sie das Modulsystem
\[\EqKey{or-eq-1452-2}P=(p, u_1^{p}-u_1, u_2^{p}-u_2, \cdots u_n^{p}-u_n)\tag{2}\]
enthält, d. h. wenn sie folgendermaßen darstellbar ist:
\[\EqKey{or-eq-1452-2a}\mathfrak{E}(u_i)=p\mathfrak{G}_0(u_i)+(u_1^{p}-u_1)\mathfrak{G}_1(u_i)+\cdots+(u_n^{p}-u_n)\mathfrak{G}_n(u_i),\tag{2a}\]
wo die Koeffizienten \(\mathfrak{G}_h(u_i)\) ebenfalls ganze ganzzahlige Funktionen der Unbestimmten \(u_1\), \(\ldots\) \(u_n\) sind.

\noindent Zunächst ist jede das Modulsystem \(P\) enthaltende, also in der Form \Go{or-eq-1452-2a}{(2a)} darstellbare Funktion \(\mathfrak{E}(u_1,\ldots u_n)\) für alle ganzzahligen Werte der Unbestimmten \(u_i\) durch \(p\) teilbar, weil die \(n\) Differenzen \((u_k^{p}-u_k)\) nach dem Fermatschen Satze für jeden ganzzahligen Wert \(u_i=a_i\) diese Primzahl enthalten. Um nun auch umgekehrt zu zeigen, daß dieselbe Bedingung \Go{or-eq-1452-2a}{(2a)} notwendig ist, beachte ich, daß jede ganze ganzzahlige Funktion \(\mathfrak{E}(u_i)\) offenbar in der folgenden Form geschrieben werden kann:
\[\mathfrak{E}(u_i)=\mathfrak{E}_0(u_i)+p\mathfrak{G}_0(u_i)+\sum_{k=1}^{n}(u_k^{p}-u_k)\mathfrak{G}_k(u_i),\tag{3}\]
wo die „reduzierte Funktion“ \(\mathfrak{E}_0(u_i)\) in bezug auf jede der \(n\) Unbestimmten von niedrigerem als dem \(p^{\text{ten}}\) Grade ist, und alle ihre Koeffizienten Zahlen der Reihe \(0\), \(1\), \(\ldots\) \(p-1\) sind; und nach der soeben gemachten Bemerkung besteht dann für jedes ganzzahlige Wertsystem \((u_i=a_i)\) die Kongruenz:
\[\mathfrak{E}(a_i)\equiv\mathfrak{E}_0(a_i)\quad \ModB{\mon{p}}.\] \NFolio{HN08}{290}Es braucht somit nur noch bewiesen zu werden, daß eine solche reduzierte Funktion \(\mathfrak{E}_0(u_1,\ldots u_n)\) nur dann für alle ganzzahligen Werte \((u_i=a_i)\) durch \(p\) teilbar ist, wenn sie Null ist.

Entwickelt man nun \(\mathfrak{E}_0(u_i)\) nach Potenzen einer ihrer Unbestimmten, etwa von \(u_n\), so ergibt sich:
\[\begin{aligned} \mathfrak{E}_0(u_i)=\overline{\mathfrak{E}}_0(u_1,\cdots u_{n-1})&+\overline{\mathfrak{E}}_1(u_1,\cdots u_{n-1})u_n+\cdots \\ &+\overline{\mathfrak{E}}_{p-1}(u_1,\cdots u_{n-1})u_n^{p-1}, \end{aligned}\]
wo nun die Koeffizienten \(\overline{\mathfrak{E}}_k(u_1,\ldots u_{n-1})\) genau ebensolche „reduzierte“ Funktionen sind, wie \(\mathfrak{E}_0(u_1,\ldots u_n)\), welche aber nur \((n-1)\) Unbestimmte enthalten. Legt man jetzt den Größen \(u_1\), \(\ldots\) \(u_{n-1}\) irgend ein ganzzahliges Wertsystem \(a_1\), \(\ldots\) \(a_{n-1}\) bei, so muß die Funktion des \((p-1)^{\text{ten}}\) Grades der einen Unbestimmten \(u_n\):
\[\begin{gathered} \mathfrak{E}_0(a_1,\cdots a_{n-1}, u_n)=\overline{\mathfrak{E}}_0(a_l)+\overline{\mathfrak{E}}_1(a_l)u_n+\cdots+\overline{\mathfrak{E}}_{p-1}(a_l)u_n^{p-1} \\ (l=1,2,\cdots n-1) \end{gathered}\]
für die \(p\) inkongruenten Werte
\[u_n=0,1,\cdots p-1\]
durch \(p\) teilbar sein, und dies ist nur möglich, wenn die \(p\) Koeffizienten \(\overline{\mathfrak{E}}_k(a_l)\) sämtlich durch \(p\) teilbar sind; da nun dasselbe gelten muß, wie auch das ganzzahlige Wertsystem \((a_1,\ldots a_{n-1})\) gewählt ist, so folgt, daß die reduzierte Form \(\mathfrak{E}_0(u_1,\ldots u_n)\) dann und nur dann für alle ganzzahligen Werte ihrer \(n\) Unbestimmten durch \(p\) teilbar ist, wenn dasselbe für die \(p\) reduzierten Funktionen \(\overline{\mathfrak{E}}_k(u_1,\ldots u_{n-1})\) von den \((n-1)\) Unbestimmten \(u_1\), \(\ldots\) \(u_{n-1}\) der Fall ist, welche die Koeffizienten der einzelnen Potenzen \(1\), \(u_n\), \(\ldots\) \(u_n^{p-1}\) bilden. Schließt man in derselben Weise weiter fort, so ergibt sich zuletzt, daß \(\mathfrak{E}_0(u_1,\ldots u_n)\) nur dann die verlangte Eigenschaft besitzt, wenn alle ihre einzelnen Zahlkoeffizienten \(p\) enthalten, oder, da diese modulo \(p\) reduziert angenommen werden konnten, wenn sie alle Null sind; und damit ist unsere Behauptung vollständig bewiesen.

Wenden wir diesen Satz auf die Körperdiskriminante an, so ergibt sich sofort das folgende Resultat:

(4) Eine Primzahl \(p\) ist dann und nur dann gemeinsamer außerwesentlicher Teiler aller Gleichungsdiskriminanten von \(K(\alpha)\), wenn der primitive Bestandteil der Körperdiskriminante das Modulsystem \(P=(p; u_i^{p}-u_i)\) enthält.

Die Reduktion der primitiven Form \(\mathfrak{E}(u_1,\ldots u_n)\) für das Modulsystem \(P\) wird durch die Bemerkung sehr einfach, daß für ein variables \(u\) stets die Kongruenz besteht:
\NFolio{HN08}{291}\[u^{a}\equiv u^{s_a}\quad \ModB{\mon{(u^{p}-u)}},\tag{5}\]
wenn \(s_a\) die Ziffersumme des im \(p\)-adischen Zahlensysteme dargestellten Exponenten:
\[\EqKey{or-eq-1457-5a}a=a_0+a_1p+\cdots+a_{\nu}p^{\nu}\tag{5a}\]
ist; in der Tat ist ja:
\[u^{a}=u^{a_0}\cdot(u^{p})^{a_1}(u^{p^{2}})^{a_2}\cdots\equiv u^{a_0+a_1+\cdots+a_{\nu}}\equiv u^{s_a}\quad \ModB{\mon{(u^{p}-u)}}.\]
Ersetzt man also in der primitiven Form \(\mathfrak{E}(u_1,\ldots u_n)\) alle Exponenten der \(u_i\) durch ihre \(p\)-adischen Ziffersummen, verkleinert diese neuen Exponenten in derselben Weise solange, bis alle Exponenten kleiner als \(p\) geworden sind und reduziert endlich alle Koeffizienten der so sich ergebenden Form modulo \(p\) auf ihre kleinsten Reste, so ist \(p\) dann und nur dann gemeinsamer außerwesentlicher Diskriminantenteiler von \(K(\alpha)\), wenn jener Rest Null ist.

Da nach \Go{or-eq-1457-5a}{(5a)} a. S. 264:
\[\mathfrak{E}(u_1,\ldots u_n)=|U_m^{(l)}|^{2}\]
das Quadrat einer homogenen Form der \(\left(\frac{n(n-1)}{2}\right)^{\text{ten}}\) Dimension in \(u_1\), \(\ldots\) \(u_n\) ist, so gilt der weitere Satz:

Eine Primzahl kann nur dann außerwesentlicher Diskriminantenteiler für den Körper \(n^{\text{ter}}\) Ordnung \(K(\alpha)\) sein, wenn sie nicht größer als \(\frac{n(n-1)}{2}\) ist.

\noindent Ist nämlich \(p>\frac{n(n-1)}{2}\), so sind die Exponenten der Unbestimmten \(u_i\) in \(|U_m^{(l)}|\) schon für das Divisorensystem \((u_i^{p}-u_i)\) reduziert; also müßten alle Koeffizienten jener primitiven Form durch \(p\) teilbar sein, wenn sie für alle ganzzahligen Werte der \(u_i\) durch \(p\) teilbar sein sollte, was nicht der Fall sein kann.

Man kann den Hilfssatz \Go{or-eq-1452-2}{(2)}, ohne seinen Beweis im geringsten zu ändern, in einer wesentlich allgemeineren Form aussprechen: Bei seinem Beweise wurden nämlich nur die beiden Voraussetzungen gebraucht, daß die \(n\) Kongruenzen:
\[u_i^{p}-u_i\equiv 0\quad \ModB{\mon{p}}\quad (i=1,2,\cdots n)\]
im Körper \(K(1)\) der rationalen Zahlen genau so viele inkongruente Wurzeln haben als ihr Grad angibt, und daß \(p\) innerhalb dieses Körpers eine Primzahl ist. Wählt man daher zunächst anstelle jener \(n\) Funktionen \(u_i^{p}-u_i\) irgendwelche ganzzahlige Funktionen
\[F_1(u_1),\cdots F_n(u_n)\]
bzw. von \(u_1\), \(u_2\), \(\cdots\) \(u_n\) so, daß jede der \(n\) Kongruenzen
\[F_i(u_i)\equiv 0\quad \ModB{\mon{p}}\] \NFolio{HN08}{292}genau so viele inkongruente Wurzeln besitzt als ihr Grad angibt, so folgt wörtlich ebenso wie vorher der allgemeinere Satz:

(6) Eine ganze ganzzahlige Funktion \(\mathfrak{E}(u_1,\cdots u_n)\) ist dann und nur dann für alle Wurzeln der \(n\) ganzzahligen Kongruenzen:
\[F_1(u_1)\equiv 0,\quad F_2(u_2)\equiv 0,\cdots F_n(u_n)\equiv 0\quad \ModB{\mon{p}}\]
deren jede genau so viele hat, als ihr Grad beträgt, durch \(p\) teilbar, wenn sie das Modulsystem
\[\overline{P}=(p, F_1(u_1))\Sic{193},\cdots F_n(u_n))\]
enthält.

Eine weitere Verallgemeinerung dieses Hilfssatzes erhalte ich, wenn ich anstelle des Körpers \(K(1)\) der rationalen Zahlen einen beliebigen algebraischen Körper \(K(\beta)\) zu Grunde lege; nur muß dann statt der reellen Primzahl natürlich ein Primteiler \(\mathfrak{p}\) einer reellen Primzahl \(p\) innerhalb \(K(\beta)\) als Modul gewählt werden. Besitzen dann die \(n\) Funktionen \(F_i(u_i)\) innerhalb \(K(\beta)\) soviele inkongruente Wurzeln modulo \(\mathfrak{p}\), als ihr Grad angibt, so ist eine Funktion \(\mathfrak{E}(u_1,\cdots u_n)\) dann und nur dann für alle Wurzeln der \(n\) Kongruenzen
\[F_i(u_i)\equiv 0\quad \ModB{\mon{\mathfrak{p}}}\tag{7}\]
durch \(\mathfrak{p}\) teilbar, wenn sie das Modulsystem:
\[(\mathfrak{p}, F_1(u_1),\ldots F_n(u_n))\tag{8}\]
enthält.

Endlich mache ich noch die besondere Voraussetzung, daß sowohl die zu untersuchende Funktion \(\mathfrak{E}(u_1,\ldots u_n)\), als auch jene \(n\) Funktionen \(F_i(u_i)\) nicht algebraische Koeffizienten des Körpers \(K(\beta)\), sondern ganze Zahlen von \(K(1)\) besitzen, daß die letzteren aber innerhalb des Körpers \(K(\beta)\) so viele modulo \(\mathfrak{p}\) inkongruente Wurzeln haben, als ihr Grad angibt. Auch dann gilt natürlich der zuletzt bewiesene Satz; reduziert man aber die Funktion \(\mathfrak{E}(u_1,\ldots u_n)\) zunächst für das Modulsystem \((F_1(u_1),\ldots F_n(u_n))\) auf seinen\Sic{194} kleinsten Rest, so erhält man eine ganzzahlige Funktion des Körpers \(K(1)\), deren sämtliche Koeffizienten dann und nur dann durch den Primteiler \(\mathfrak{p}\) teilbar sind, wenn sie die zugehörige Primzahl \(p\) selbst enthalten.

Unter dieser Voraussetzung ist demnach die ganze Funktion \(\mathfrak{E}(u_1,\ldots u_n)\) dann und nur dann für alle algebraischen Wurzeln der Kongruenzen
\[F_i(u_i)\equiv 0\quad \ModB{\mon{\mathfrak{p}}}\tag{9}\]
durch den \Sp{algebraischen} Primteiler \(\mathfrak{p}\) teilbar, wenn sie das \Sp{rationale} Modulsystem:
\[(p, F_1(u_1),\ldots F_n(u_n))\]
enthält.

\NFolio{HN08}{293}Diesen Satz benutze ich, um eine interessante Erweiterung des Problemes der außerwesentlichen Diskriminantenteiler zu geben. Man kann nämlich etwa auftretende gemeinsame Diskriminantenteiler eines Körpers \(K(\alpha)\) dadurch beseitigen, daß man die Koeffizienten \(u_1\), \(u_2\), \(\ldots\) \(u_n\) der \(n\) konjugierten Fundamentalformen:
\[w_i=u_1\xi_i^{(1)}+u_2\xi_i^{(2)}+\cdots+u_n\xi_i^{(n)}\quad (i=1,2,\cdots n)\]
nicht mehr innerhalb des Bereiches der reellen ganzen Zahlen, sondern in dem größeren Raume der ganzen algebraischen Zahlen eines anderen Körpers beliebig annimmt. Es sei nämlich wieder \(\mathfrak{E}(u_1,\ldots u_n)\) die von ihrem Zahlenteiler, der Körperdiskriminante, befreite Diskriminante der Fundamentalgleichung. Ist dann \(K(\beta)\) ein beliebiger anderer Körper, und \(\mathfrak{p}\) ein Primdivisor der reellen Primzahl \(p\) für denselben, so werde zunächst untersucht, unter welcher Bedingung \(\mathfrak{p}\) gemeinsamer außerwesentlicher Teiler aller Diskriminanten \(\prod(w_i-w_k)\Sic{195}\) ist, wenn man jetzt für \(u_1\), \(\ldots\) \(u_n\) nicht mehr reelle ganze Zahlen, sondern beliebige ganze algebraische Zahlen des Körpers \(K(\beta)\) setzt; oder, was dasselbe ist, unter welcher Bedingung die primitive Form \(\mathfrak{E}(u_1,\ldots u_n)\) stets durch \(\mathfrak{p}\) teilbar ist, wenn man für \(u_1\), \(\ldots\) \(u_n\) beliebige ganze Zahlen des Bereiches \(K(\beta)\) setzt.

Ist nun \(\mathfrak{f}\) der Grad des Primteilers \(\mathfrak{p}\) für den Körper \(K(\beta)\), ist also die Anzahl der modulo \(\mathfrak{p}\) inkongruenten ganzen Zahlen dieses Körpers gleich \(p^{\mathfrak{f}}\), so genügt jede Zahl dieses Bereiches der Kongruenz:
\[u^{p^{\mathfrak{f}}}-u\equiv 0\quad \ModB{\mon{\mathfrak{p}}};\]
diese Kongruenz besitzt also innerhalb \(K(\beta)\) genau so viele inkongruente Wurzeln, als ihr Grad angibt. Die obige Frage kann also auch so gestellt werden: Unter welcher Bedingung ist die primitive Form \(\mathfrak{E}(u_1,\ldots u_n)\) für alle Kongruenzwurzeln modulo \(\mathfrak{p}\) der \(n\) Funktionen
\[u_1^{p^{\mathfrak{f}}}-u_1,\quad u_2^{p^{\mathfrak{f}}}-u_2,\cdots u_n^{p^{\mathfrak{f}}}-u_n\]
durch \(\mathfrak{p}\) teilbar? Diese Frage wird nun unmittelbar durch den zuletzt abgeleiteten Satz beantwortet, wenn man dort die \(n\) Funktionen \(F_i(u_i)\) durch \(u_i^{p^{\mathfrak{f}}}-u_i\) ersetzt. Man erhält also den Satz:

(10) Der Primteiler \(\mathfrak{p}\) des Körpers \(K(\beta)\) ist dann und nur dann in dem soeben angegebenen Sinne gemeinsamer außerwesentlicher Teiler aller Gleichungsdiskriminanten von \(K(\alpha)\), wenn die von ihrem Zahlenteiler befreite Körperdiskriminante \(\mathfrak{E}(u_1,u_2,\ldots u_n)\) das Divisorensystem
\[P_{\mathfrak{f}}=(p; u_1^{p^{\mathfrak{f}}}-u_1,\cdots u_n^{p^{\mathfrak{f}}}-u_n)\]
enthält; hier bedeutet \(\mathfrak{f}\) den Grad von \(\mathfrak{p}\) für den Körper \(K(\beta)\). \NFolio{HN08}{294}Da das hier gefundene Kriterium allein von dem Grade \(\mathfrak{f}\) von \(\mathfrak{p}\) abhängt, so gilt dasselbe für alle Divisoren von \(p\) innerhalb \(K(\beta)\), welche denselben Grad besitzen.

Das hier gefundene Resultat kann nun benutzt werden, um zu entscheiden, unter welchen Bedingungen es möglich ist, die Koeffizienten \(u_1\), \(\ldots\) \(u_n\) der \(n\) konjugierten Fundamentalformen
\[w_i=u_1\xi_i^{(1)}+u_2\xi_i^{(2)}+\cdots+u_n\xi_i^{(n)}\quad (i=1,2,\cdots n)\]
innerhalb eines Körpers \(K(\beta)\) so anzunehmen, daß ihre Diskriminante
\[\mathfrak{D}(w)=\prod_{i>k}(w_i-w_k)^{2}=\mathfrak{D}\cdot\mathfrak{E}(u_1,\cdots u_n)\]
\Sp{keinen einzigen} Primfaktor von \(p\) öfter enthält als die Körperdiskriminante, oder, was dasselbe ist, ob es möglich ist, die Unbestimmten \(u_1\), \(u_2\), \(\ldots\) \(u_n\) innerhalb \(K(\beta)\) so zu wählen, daß die primitive Form \(\mathfrak{E}(u_1,\ldots u_n)\) zu \(p\) teilerfremd ist.

Offenbar muß man hierzu zunächst \(u_1\), \(\ldots\) \(u_n\) so annehmen können, daß \(\mathfrak{E}(u_1,\ldots u_n)\) zu jedem einzelnen Primteiler von \(p\) relativ prim wird, d. h. es darf keiner von jenen Primdivisoren gemeinsamer außerwesentlicher Diskriminantenteiler von \(K(\alpha)\) sein. Ist also:
\[p=\mathfrak{p}_1^{\mathfrak{e}_1}\mathfrak{p}_2^{\mathfrak{e}_2}\cdots\mathfrak{p}_l^{\mathfrak{e}_l}\]
die Zerlegung von \(p\) innerhalb \(K(\beta)\) und sind
\[\mathfrak{f}_1, \mathfrak{f}_2, \cdots \mathfrak{f}_l\]
die Grade der einzelnen Primteiler, so kann \(p\) nur dann die geforderte Eigenschaft haben, wenn die primitive Form kein einziges der \(l\) Divisorensysteme:
\[P_{\mathfrak{f}_i}=\left(p; u_1^{p^{\mathfrak{f}_i}}-u_1,\cdots u_n^{p^{\mathfrak{f}_i}}-u_n\right)\quad (i=1,2,\cdots l)\]
enthält, wobei natürlich nur diejenigen Systeme untersucht zu werden brauchen, für welche die Zahlen \(\mathfrak{f}_i\) voneinander verschieden sind.

Sind diese Bedingungen aber erfüllt, so ergibt sich leicht, daß für die Unbestimmten \(u_1\), \(\ldots\) \(u_n\) stets solche Zahlen \(\beta_1\), \(\ldots\) \(\beta_n\) des Körpers \(K(\beta)\) gewählt werden können, daß die algebraische Zahl \(\mathfrak{E}(\beta_1,\beta_2,\ldots\beta_n)\) zu \(p\) teilerfremd ist. Ist nämlich allgemein \(\mathfrak{p}_i\) nicht gemeinsamer außerwesentlicher Diskriminantenteiler von \(K(\alpha)\), so kann man \(n\) Zahlen \(\beta_1^{(i)}\), \(\ldots\) \(\beta_n^{(i)}\) so bestimmen, daß
\[\mathfrak{E}\left(\beta_1^{(i)},\beta_2^{(i)},\cdots\beta_n^{(i)}\right)\gtrless 0\quad \ModB{\mon{\mathfrak{p}_i}}\]
ist. Denkt man sich nun für jeden der \(l\) Primteiler \(\mathfrak{p}_i\) von \(p\) \(n\) solche Zahlen \(\beta_k^{(i)}\) bestimmt, und wählt man dann, was nach dem a. S. 282 bewiesenen Satze stets möglich ist, \(n\) ganze algebraische Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_n\) des Körpers \(K(\beta)\), so aus, daß
\NFolio{HN08}{295}\[\beta_1\equiv\beta_1^{(i)},\quad \beta_2\equiv\beta_2^{(i)},\cdots\beta_n\equiv\beta_n^{(i)}\quad \ModB{\mon{\mathfrak{p}_i}}\quad (i=1,2,\cdots l)\]
wird, so ist allgemein:
\[\mathfrak{E}\left(\beta_1,\cdots\beta_n\right)\equiv\mathfrak{E}\left(\beta_1^{(i)},\cdots\beta_n^{(i)}\right)\gtrless 0\quad \ModB{\mon{\mathfrak{p}_i}}\quad (i=1,2,\cdots l)\]
d. h. \(\mathfrak{E}(\beta_k)\) ist in der Tat zu \(p\) teilerfremd.

Ich will \(K(\beta)\) einen \Sp{Ergänzungskörper} zu \(K(\alpha)\) \Sp{in bezug auf die Primzahl} \(p\) nennen, wenn man die Unbestimmten \(u_i\) der Fundamentalform von \(K(\alpha)\) innerhalb \(K(\beta)\) so auswählen kann, daß die Diskriminante \(\prod(w_i-w_k)^{2}\) keinen Primteiler von \(p\) öfter enthält als die Körperdiskriminante von \(K(\alpha)\). Dann kann man die notwendige und hinreichende Bedingung dafür, daß \(K(\beta)\) für \(K(\alpha)\) in bezug auf \(p\) ein Ergänzungskörper ist, folgendermaßen aussprechen:

(11) Es sei \(p=\mathfrak{p}_1^{\mathfrak{e}_1}\mathfrak{p}_2^{\mathfrak{e}_2}\cdots\mathfrak{p}_l^{\mathfrak{e}_l}\) die Zerlegung der reellen Primzahl \(p\) in ihre Primfaktoren innerhalb \(K(\beta)\), und \(\mathfrak{f}_1\), \(\mathfrak{f}_2\), \(\ldots\) \(\mathfrak{f}_{\lambda}\) seien diejenigen Grade derselben, welche voneinander verschieden sind. Dann ist \(K(\beta)\) dann und nur dann ein Ergänzungskörper von \(K(\alpha)\) in bezug auf \(p\), wenn die von ihrem Zahlenfaktor befreite Diskriminante der Fundamentalgleichung von \(K(\alpha)\) kein einziges der \(\lambda\) Divisorensysteme:
\[P_{\mathfrak{f}_1}, P_{\mathfrak{f}_2}, \ldots P_{\mathfrak{f}_{\lambda}}\]
enthält.

Es soll jetzt angegeben werden, welches der Ergänzungskörper niedrigsten Grades \(K(\beta)\) für einen Körper \(K(\alpha)\) in bezug auf eine beliebige Primzahl \(p\) ist. Zu diesem Zwecke untersuche ich die von ihrem Zahlenfaktor befreite Diskriminante der Fundamentalgleichung \(\mathfrak{E}(u_1,u_2,\ldots u_n)\) auf ihre Teilbarkeit durch die Divisorensysteme:
\[\EqKey{or-eq-1474-12}P_1, P_2, P_3, \ldots,\tag{12}\]
wo wieder allgemein:
\[P_k=\left(p; u_1^{p^{k}}-u_1,\cdots u_n^{p^{k}}-u_n\right)\]
ist. Enthält diese primitive Form das erste System:
\[P_1=(p; u_1^{p}-u_1,\ldots u_n^{p}-u_n)\]
nicht, so ist \(p\) überhaupt nicht außerwesentlicher Teiler von \(K(\alpha)\), d. h. der Ergänzungskörper niedrigster Ordnung ist der Körper \(K(1)\) der rationalen Zahlen. Ist dagegen \(\mathfrak{E}(u_1,\ldots,u_n)\) durch \(P_1\) teilbar, so muß man in der Reihe \(P_1\), \(P_2\), \(\ldots\) zuletzt zu einem Divisorensysteme \(P_{\mathfrak{f}}\) kommen, welches nicht mehr in der primitiven Form \(\mathfrak{E}(u_i)=|U_i^{(k)}|^{2}\) enthalten ist; wählt man nämlich \(\mu\) so groß, daß die Potenz \(p^{\mu}\) größer ist als die Dimension \(\frac{n(n-1)}{2}\) der homogenen Form \(|U_i^{(k)}|\), so wird \NFolio{HN08}{296}diese durch das Modulsystem \((u_1^{p^{\mu}}-u_1,\cdots u_n^{p^{\mu}}-u_n)\) überhaupt nicht mehr auf eine Form niedrigeren Grades reduziert, weil alle Exponenten der Unbestimmten \(u_i\) kleiner sind als \(p^{\mu}\). Daher könnte die Form \(|U_i^{(k)}|\) also auch \(\mathfrak{E}(u_i)\) nur dann das Modulsystem
\[P_{\mu}=(p; u_1^{p^{\mu}}-u_1,\cdots u_n^{p^{\mu}}-u_n)\]
enthalten, wenn alle ihre Koeffizienten durch \(p\) teilbar wären, und dies steht mit der Tatsache im Widerspruch, daß \(\mathfrak{E}(u_1,\ldots u_n)\) primitiv ist. Diese Form kann somit nur eine endliche Anzahl von Divisorensystemen \(P_1\), \(P_2\), \(\ldots\) enthalten, und zwar ist diese Anzahl sicher kleiner als \(\mu\), wenn \(\mu\Sic{196}\) die niedrigste Potenz von \(p\) bedeutet, welche größer ist als \(\frac{n(n-1)}{2}\).

Es sei nun \(P_{\mathfrak{f}}\) das erste Modulsystem der Reihe \Go{or-eq-1474-12}{(12)}, welches in \(\mathfrak{E}(u_i)\) nicht enthalten ist. Ist dann:
\[g(y)=y^{\mathfrak{f}}+b_1y^{\mathfrak{f}-1}+\cdots+b_{\mathfrak{f}}=0\]
irgend eine Gleichung des \(\mathfrak{f}^{\text{ten}}\) Grades, deren linke Seite auch modulo \(p\) irreduktibel ist, und \(\beta\) eine ihrer \(\mathfrak{f}\) Wurzeln, so zeigt man leicht, daß der durch sie konstituierte Körper \(\mathfrak{f}^{\text{ter}}\) Ordnung ein Ergänzungskörper niedrigsten Grades zu \(K(\alpha)\) in bezug auf \(p\) ist.

Zunächst kann man nämlich stets eine modulo \(p\) irreduktible Funktion \(g(y)\) von einem beliebig vorgegebenen Grade \(\mathfrak{f}\) finden, da durch jede zum Exponenten \((p^{\mathfrak{f}}-1)\) gehörige \((p^{\mathfrak{f}}-1)^{\text{te}}\) Einheitswurzel eine solche bestimmt wird. Ferner erkennt man sofort, daß \(K(\beta)\) überhaupt ein Ergänzungskörper zu \(K(\alpha)\) in bezug auf \(p\) ist. Da nämlich \(g(y)\) modulo \(p\) irreduktibel ist, so ist \(p\) innerhalb \(K(\beta)\) selbst eine Primzahl und ihr Grad ist gleich \(\mathfrak{f}\). Die Primzahl \(p\) wäre also für den Körper \(K(\beta)\) dann und nur dann gemeinsamer außerwesentlicher Teiler aller Gleichungsdiskriminanten von \(K(\alpha)\), wenn \(\mathfrak{E}(u_1,\ldots u_n)\) das Divisorensystem \(P_{\mathfrak{f}}=(p; u_k^{p^{\mathfrak{f}}}-u_k)\) enthielte, was der vorher gemachten Annahme widerstreitet.

Ist endlich \(K(\gamma)\) ein anderer Körper, dessen Grad kleiner ist als \(\mathfrak{f}\), und ist für diesen \(\overline{\mathfrak{p}}\) irgend ein Primteiler von \(p\), so ist sein Grad \(\overline{\mathfrak{f}}\) höchstens gleich dem Grade von \(K(\gamma)\), also kleiner als \(\mathfrak{f}\). Daher ist \(\overline{\mathfrak{p}}\) sicher gemeinsamer außerwesentlicher Diskriminantenteiler von \(K(\alpha)\) für den Bereich \(K(\gamma)\), da die Form \(\mathfrak{E}(u_i)\) das Divisorensystem \((p; u_i^{p^{\overline{\mathfrak{f}}}}-u_i)\) enthält, dessen Index \(\overline{\mathfrak{f}}\) kleiner ist als \(\mathfrak{f}\). Man erhält also den Satz:

(13) Ist \(P_{\mathfrak{f}}=(p; u_i^{p^{\mathfrak{f}}}-u_i)\) das Divisorensystem niedrigster Ordnung, welches in der primitiven Form \(\mathfrak{E}(u_i)\) \Sp{nicht} enthalten ist, so ist der niedrigste Ergänzungskörper \(K(\beta)\) zu \(K(\alpha)\) für \NFolio{HN08}{297}die Primzahl \(p\) vom Grade \(\mathfrak{f}\) und ein solcher wird durch jede ganzzahlige Gleichung \(\mathfrak{f}^{\text{ten}}\) Grades konstituiert, deren linke Seite modulo \(p\) irreduktibel ist.

Für den durch die Gleichung
\[\alpha^{3}-\alpha^{2}-2\alpha-8=0\]
definierten Körper \(K(\alpha)\) war die Primzahl \(2\) gemeinsamer außerwesentlicher Diskriminantenteiler.

Da hier die Diskriminante der Fundamentalgleichung
\[\mathfrak{D}(w)=(w_1-w_2)^{2}(w_2-w_3)^{2}(w_3-w_1)^{2}=-503\cdot\mathfrak{E}(u_1,u_2,u_3)\]
abgesehen von ihrem Zahlenteiler das Quadrat einer homogenen Funktion der dritten Dimension ist, so lehrt unser Satz, daß man das Auftreten des gemeinsamen außerwesentlichen Teilers \(2\) vermeiden kann, wenn man \(u_1\), \(u_2\), \(u_3\) als ganze Zahlen eines Körpers \(K(\beta)\) wählt welcher durch eine auch modulo \(2\) irreduktible quadratische Gleichung definiert ist. Wählt man speziell die Gleichung:
\[\beta^{2}+\beta+1=\frac{\beta^{3}-1}{\beta-1}=0,\]
so folgt, daß in diesem Falle \(\beta\) als dritte Wurzel der Einheit angenommen werden kann; hier ist also der einfachste Ergänzungskörper ein Kreisteilungskörper. Es gilt auch allgemein der interessante Satz, daß für jeden Körper \(K(\alpha)\) in bezug auf eine beliebige Primzahl \(p\) als Ergänzungskörper immer ein Körper von größter \Sp{algebraischer} Einfachheit gefunden werden kann, nämlich ein solcher, welcher durch Einheitswurzeln vom Primzahlgrade gebildet wird. Jedoch soll hierauf an dieser Stelle nicht mehr eingegangen werden. (Vgl. meine Abhandlung „Arithmetische Untersuchungen über die gemeinsamen außerwesentlichen Diskriminantenteiler einer Gattung. Crelles Journal Bd. 113, S. 128--160.)

\selectlanguage{german}\frenchspacing
\UnitStart{B11}{CHAPTER 11}{Darstellung der Divisoren}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~298--325}
\PaperTitle{\NFolio{HN08}{298}Elftes Kapitel.\NL Die Darstellung der algebraischen Divisoren.}
\Head{\SecKey{B11-s1}\HeadMark{B11-h1481}{§ 1. Die Zerlegung der reellen Primzahlen in ihre Primdivisoren}§ 1. Die Zerlegung der reellen Primzahlen in ihre Primdivisoren.}
Ich will nun zeigen, wie einfach sich die Zerlegung der reellen Primzahlen in ihre Primfaktoren innerhalb des Körpers \(K(\alpha)\) zunächst unter der Voraussetzung gestaltet, daß in jenem Körper eine für den Bereich von \(p\) reguläre Zahl gefunden werden kann. Für alle diejenigen Primzahlen, welche in der Diskriminante \(d(\alpha)\) der Grundgleichung gar nicht enthalten sind, ist die Zahl \(\alpha\) selbst regulär, weil ja \(d(\alpha)\) dann sicher \(p\) in möglichst niedriger Potenz enthält. Aber auch falls \(p\) ein Teiler der Diskriminante \(d(\alpha)\) sein sollte, kann \(\alpha\) regulär sein, wenn \(p\) in \(d(\alpha)\) nicht öfter auftritt, als in der Körperdiskriminante; im entgegengesetzten Falle kann man aber innerhalb \(K(\alpha)\) stets eine andere für \(p\) reguläre Zahl \(\gamma\) finden, es sei denn daß \(p\) ein gemeinsamer außerwesentlicher Teiler aller Gleichungsdiskriminanten von \(K(\alpha)\) ist. Wie man dieselbe Aufgabe auch in diesem letzten Falle, also für jede Primzahl \(p\) ohne Ausnahme mit Hilfe der Fundamentalgleichung löst, wird sich im nächsten Paragraphen mit Hilfe der jetzt durchzuführenden Betrachtungen leicht ergeben.

Es sei also \(p\) eine beliebige reelle Primzahl,
\[p=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots\mathfrak{p}_h^{e_h}\tag{1}\]
ihre Zerlegung innerhalb \(K(\alpha)\), und es sei wieder allgemein \(f_i\) der Grad von \(\mathfrak{p}_i\). Ich bezeichne mit \(\mathfrak{p}\) irgend einen unter diesen \(h\) Primfaktoren, und mit \(e\) und \(f\) seine Ordnung und seinen Grad. Ist dann \(\gamma\) eine für den Bereich von \(p\) reguläre ganze algebraische Zahl, so besitzen die \(ef\) zu \(\mathfrak{p}\) gehörigen, zu \(\gamma\) konjugierten Zahlen:
\[\begin{array}{lll} \gamma_1, & \gamma_2, & \cdots\gamma_e \\ \gamma_1^{(p)}, & \gamma_2^{(p)}, & \cdots\gamma_e^{(p)} \\ \hdotsfor{3} \\ \gamma_1^{(p^{f-1})}, & \gamma_2^{(p^{f-1})}, & \ldots\gamma_e^{(p^{f-1})}. \end{array}\tag{2}\] \NFolio{HN08}{299}die folgenden Entwicklungen für den Bereich von \(p\)
\[\EqKey{or-eq-1483-2a}\begin{array}{ll} \gamma_i & =\eta_0+\eta_1\pi_i+\eta_2\pi_i^{2}+\eta_3\pi_i^{3}+\cdots \\ \vdots & \hdotsfor{1} \\ \gamma_i^{(p^{f-1})} & =\eta_0^{p^{f-1}}+\eta_1^{p^{f-1}}\pi_i^{(p^{f-1})}+\eta_2^{p^{f-1}}\left(\pi_i^{(p^{f-1})}\right)^{2}+\cdots \end{array}\quad (i=1,2,\ldots e)\tag{2a}\]

Die Anfangsglieder aller konjugierten Zahlen der ersten, zweiten, \(\ldots\) \(f^{\text{ten}}\) Reihe sind die Einheitswurzeln:
\[\eta_0, \eta_0^{p}, \ldots \eta_0^{p^{f-1}},\]
und sie sind nach der über \(\gamma\) gemachten Voraussetzung voneinander und von den Anfangsgliedern aller zu den übrigen Primteilern gehörigen konjugierten Zahlen verschieden; endlich sind die zweiten Koeffizienten \(\eta_1^{p^{k}}\) alle von Null verschieden.

Für jede dieser \(ef\) konjugierten Zahlen \(\gamma_i^{(p^{k})}\) modulo \(\mathfrak{p}\) gilt dann die Kongruenz:
\[\gamma_i^{(p^{k})}\equiv\eta_0^{p^{k}}\quad \ModB{\mon{\mathfrak{p}}};\]
bildet man also jetzt das Produkt derjenigen Linearfaktoren, welche zu dem Primteiler \(\mathfrak{p}\) gehören, so besteht für ein variables \(x\) die Kongruenz:
\[\EqKey{or-eq-1485-3}\prod_{i=1}^{e}\prod_{k=0}^{f-1}\left(x-\gamma_i^{(p^{k})}\right)\equiv\prod_{i=1}^{e}\prod_{k=0}^{f-1}\left(x-\eta_0^{p^{k}}\right)\equiv\mathfrak{F}(x)^{e} \ModB{\mon{\mathfrak{p}}},\tag{3}\]
wo
\[\mathfrak{F}(x)=(x-\eta_0)(x-\eta_0^{p})\cdots\left(x-\eta_0^{p^{f-1}}\right)\tag{3a}\]
eine ganze Funktion \(f^{\text{ten}}\) Grades von \(x\) mit rationalen \(p\)-adischen Koeffizienten bedeutet, welche auch modulo \(p\) betrachtet irreduktibel ist, weil das Anfangsglied \(\eta_0\) n. d. V. zu dem Exponenten \(f\) selber paßt. Beachtet man, daß die linke Seite dieser Kongruenz als symmetrische Funktion der \(ef\) zu \(\mathfrak{p}\) gehörigen konjugierten Zahlen \(\gamma_i^{(p^{k})}\) ebenfalls eine ganze Funktion mit rationalen \(p\)-adischen Koeffizienten ist, so kann die Kongruenz \Go{or-eq-1485-3}{(3)} nur dann modulo \(\mathfrak{p}\) erfüllt sein, wenn sie auch für die reelle Primzahl \(p\) als Modul besteht.

Bezeichnen wir jetzt also allgemein das Produkt aller \(e_if_i\) zu einem der \(h\) Primfaktoren \(\mathfrak{p}_i\) gehörigen Linearfaktoren durch \(F_i(x)\), und das Produkt
\[\left(x-\overset{(i)}{\eta}_0\right)\left(x-\overset{(i)}{\eta}_0^{p}\right)\cdots\left(x-\overset{(i)}{\eta}_0^{p^{f-1}}\Sic{197}\right)\]
der \(f_i\) zu den entsprechenden Anfangsgliedern gehörigen Linearfaktoren durch \(\mathfrak{F}_i(x)\), so ergeben sich zunächst die folgenden \(h\) Kongruenzen:
\[F_i(x)\equiv\mathfrak{F}_i(x)^{e_i}\quad \ModB{\mon{p}}\quad (i=1,2,\ldots h),\tag{4}\] \NFolio{HN08}{300}und durch Multiplikation jener \(h\) Kongruenzen erhält man endlich die, folgende wichtige Zerlegung:
\[\EqKey{or-eq-1486-5}F(x)=F_1(x)F_2(x)\cdots F_h(x)\equiv\mathfrak{F}_1(x)^{e_1}\mathfrak{F}_2(x)^{e_2}\cdots\mathfrak{F}_h(x)^{e_h} \ModB{\mon{p}}\tag{5}\]
wo \(F(x)\) eben die linke Seite der irreduktiblen Gleichung \(n^{\text{ten}}\) Grades bedeutet, welcher \(\gamma\) nebst seinen \(n\) konjugierten genügt.

Die \(h\) Funktionen \(\mathfrak{F}_i(x)\) sind nicht nur für den Bereich von \(p\), sondern auch modulo \(p\) betrachtet irreduktibel, d. h. ihre nullten Näherungswerte \(\mathfrak{F}_i^{(0)}(x)\) sind modulo \(p\) unzerlegbar; sie sind ferner alle modulo \(p\) inkongruent, da anderenfalls \(\gamma\) nicht regulär wäre. Jede von diesen \(h\) Funktionen \(\mathfrak{F}_i(x)\) ist einem der \(h\) Primfaktoren \(\mathfrak{p}_i\) eindeutig zugeordnet, und zwar ist ihr Grad \(f_i\) gleich dem Grade von \(\mathfrak{p}_i\), und der Exponent \(e_i\) der in \(F(x)\) enthaltenen Potenz von \(\mathfrak{F}_i(x)\) gleich der Ordnung des zugeordneten Primteilers.

Um nun weiter die enge Beziehung zwischen diesen Funktionen und den zugeordneten Primfaktoren darzulegen, stelle ich die folgende einfache Betrachtung an: Es sei wieder \(\mathfrak{p}\) einer der \(h\) Primfaktoren, und
\[\mathfrak{F}(x)=(x-\eta_0)(x-\eta_0^{p})\cdots(x-\eta_0^{p^{f-1}})\]
die zugeordnete Funktion. Substituiert man nun für \(x\) zunächst irgend eine der \(ef\) zu \(\mathfrak{p}\) gehörigen Zahlen \(\gamma_i^{(p^{k})}\), etwa \(\gamma_1\), so ergibt sich:
\[\mathfrak{F}(\gamma_1)=(\gamma_1-\eta_0)(\gamma_1-\eta_0^{p})\cdots(\gamma_1-\eta_0^{p^{f-1}})\equiv 0\quad \ModB{\mon{\mathfrak{p}}},\]
weil sich in der einen Differenz \(\gamma_1-\eta_0\) das Anfangsglied \(\eta_0\) forthebt. Da aber in dieser Differenz
\[\gamma_1-\eta_0=\eta_1\pi_1+\cdots\]
das Anfangsglied \(\eta_1\) n. d. V. nicht Null ist, und da die Anfangsglieder \(\eta_0-\eta_0^{p^{k}}\) aller übrigen Differenzen \(\gamma_1-\eta_0^{p^{k}}\) \(\mathfrak{p}\) gar nicht enthalten, so ist \(\mathfrak{F}(\gamma_1)\) auch nur durch die \Sp{erste} Potenz von \(\mathfrak{p}\) teilbar, d. h. es bestehen die Kongruenzen:
\[\EqKey{or-eq-1488-6}\mathfrak{F}(\gamma_1)\equiv 0 \ModB{\mon{\mathfrak{p}}},\quad \mathfrak{F}(\gamma_1)\gtrless 0 \ModB{\mon{\mathfrak{p}^{2}}}.\tag{6}\]
Substituiert man dagegen in \(\mathfrak{F}(x)\) für \(x\) eine zu einem anderen Primteiler \(\mathfrak{p}'\) gehörige Wurzel \(\gamma_1'\), so ergibt sich
\[\EqKey{or-eq-1488-6a}\mathfrak{F}(\gamma_1')\gtrless 0\quad \ModB{\mon{\mathfrak{p}'}},\tag{6a}\]
denn andernfalls hätten ja die beiden zu \(\mathfrak{p}\) und \(\mathfrak{p}'\) gehörigen modulo \(p\) irreduktibeln Funktionen \(\mathfrak{F}(x)\) und \(\mathfrak{F}'(x)\) modulo \(\mathfrak{p}'\), also auch modulo \(p\) einen gemeinsamen Teiler, wären also für diesen Modul kongruent.

\NFolio{HN08}{301}Die \(h\) \(p\)-adischen ganzen algebraischen Zahlen
\[\EqKey{or-eq-1489-7}\mathfrak{F}_1(\gamma),\quad \mathfrak{F}_2(\gamma),\ldots\mathfrak{F}_h(\gamma)\tag{7}\]
haben also die Eigenschaft, daß allgemein
\[\overline{\pi}_i=\mathfrak{F}_i(\gamma)\tag{7a}\]
durch den zugeordneten Primteiler \(\mathfrak{p}_i\) genau einmal teilbar ist, aber keinen der \((h-1)\) übrigen Primteiler \(\mathfrak{p}_k\) enthält; jene \(h\) Zahlen sind also Primzahlen bzw. für den Bereich von \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_h\).

Hieraus folgt, daß man die Zerlegung der reellen Primzahl \(p\) in ihre Primfaktoren vollständig beherrscht, sobald man nur die in der Kongruenz \Go{or-eq-1486-5}{(5)} auftretenden irreduktiblen Funktionen \(\mathfrak{F}_i(x)\) finden kann; denn diese liefern uns die Ordnung \(e_i\) und den Grad \(f_i\) eines jeden von diesen Primteilern, sowie eine zugehörige Primzahl \(\overline{\pi}_i=\mathfrak{F}_i(\gamma)\). Aber gerade zur Bestimmung jener Faktoren \(\mathfrak{F}_i(x)\) braucht man ja die Entwicklung der konjugierten Zahlen \(\gamma\) nach ganzen oder gebrochenen Potenzen von \(p\), und diese setzt ihrerseits wieder die Kenntnis der Primfaktoren von \(p\) voraus.

Jene \(h\) Funktionen \Go{or-eq-1489-7}{(7)} verlieren nun ihre wesentlichen Eigenschaften nicht, wenn man sie durch ihre nullten Näherungswerte modulo \(p\)
\[\EqKey{or-eq-1491-7b}\mathfrak{F}_1^{(0)}(x),\quad \mathfrak{F}_2^{(0)}(x),\ldots\mathfrak{F}_h^{(0)}(x)\tag{7b}\]
ersetzt, und diese sind modulo \(p\) irreduktible ganze Funktionen mit gewöhnlichen ganzzahligen Koeffizienten, welche man aus der Grundgleichung \(F(x)\) ohne weitere Vorkenntnisse durch eine endliche Anzahl von Versuchen finden kann. In der Tat hängt ja jede Funktion \(\mathfrak{F}_i(x)\) mit ihrem nullten Näherungswerte durch eine Gleichung
\[\EqKey{or-eq-1491-8}\mathfrak{F}_i^{(0)}(x)=\mathfrak{F}_i(x)-p\overline{\mathfrak{F}}_i(x)\tag{8}\]
zusammen, wo \(\overline{\mathfrak{F}}_i(x)\) eine ganze Funktion von niedrigerem als dem \(f_i^{\text{ten}}\) Grade mit ganzen \(p\)-adischen Koeffizienten bedeutet. Ersetzt man nun in der Kongruenz \Go{or-eq-1486-5}{(5)} die Funktionen \(\mathfrak{F}_i(x)\) durch die ihnen kongruenten \(\mathfrak{F}_i^{(0)}(x)\), so folgt:
\[F(x)\equiv\mathfrak{F}_1^{(0)}(x)^{e_1}\mathfrak{F}_2^{(0)}(x)^{e_2}\ldots\mathfrak{F}_h^{(0)}(x)^{e_h}\quad \ModB{\mon{p}},\tag{9}\]
und diese Kongruenz liefert die Zerlegung der Funktion \(F(x)\) in ihre modulo \(p\) irreduktiblen ganzzahligen Faktoren, welche nach dem a. S. 77 bewiesenen Satze eindeutig bestimmt ist und durch eine endliche Anzahl von Versuchen gefunden werden kann.

Ferner haben die Näherungswerte \Go{or-eq-1491-7b}{(7b)} auch die erste in der Kongruenz \Go{or-eq-1488-6}{(6)} und die in \Go{or-eq-1488-6a}{(6a)} ausgedrückte Eigenschaft. Substituiert \NFolio{HN08}{302}man nämlich für \(x\) in der Gleichung \Go{or-eq-1491-8}{(8)} das eine Mal eine zu \(\mathfrak{p}_i\) gehörige Zahl \(\gamma_i\), das andere Mal eine zu einem anderen Primteiler \(\mathfrak{p}_k\) zugeordnete \(\gamma_k\) und betrachtet sie das eine Mal modulo \(\mathfrak{p}_i\), das andere modulo \(\mathfrak{p}_k\), so folgen aus \Go{or-eq-1488-6}{(6)} und \Go{or-eq-1488-6a}{(6a)} die beiden Kongruenzen:
\[\begin{aligned} \mathfrak{F}_i^{(0)}(\gamma_i)&\equiv\mathfrak{F}_i(\gamma_i)\equiv 0 \ModB{\mon{\mathfrak{p}_i}} \\ \mathfrak{F}_i^{(0)}(\gamma_k)&\equiv\mathfrak{F}_i(\gamma_k)\gtrless 0 \ModB{\mon{\mathfrak{p}_k}}. \end{aligned}\tag{10}\]
Ist ferner \(\mathfrak{p}_i\) ein Primteiler von \(p\), dessen Ordnung \(e_i\) größer als Eins ist, so ist auch die zweite für \(\mathfrak{F}_i(x)\) geltende Kongruenz in \Go{or-eq-1488-6}{(6)} für den Näherungswert \(\mathfrak{F}_i^{(0)}(x)\) erfüllt; da dann nämlich \(p\) mindestens durch \(\mathfrak{p}_i^{2}\) teilbar ist, so liefert die Substitution \(x=\gamma_i\) in jene Kongruenz \Go{or-eq-1491-8}{(8)} für den Modul \(\mathfrak{p}_i^{2}\) die Beziehung:
\[\mathfrak{F}_i^{(0)}(\gamma_i)\equiv\mathfrak{F}_i(\gamma_i)\gtrless 0 \mon{\mathfrak{p}_i^{2}}.\tag{10a}\]
In diesem Falle hat also auch der nullte Näherungswert \(\mathfrak{F}_i^{(0)}(x)\) die Eigenschaft, daß die gewöhnliche algebraische Zahl:
\[\pi_i^{(0)}=\mathfrak{F}_i^{(0)}(\gamma)\]
durch den zugehörigen Primteiler \(\mathfrak{p}_i\) einmal und nur einmal, durch die übrigen Primteiler \(\mathfrak{p}_k\) aber gar nicht teilbar ist.

Nur in dem Falle, wo \(p\) den Primteiler \(\mathfrak{p}_i\) einfach enthält, könnte die Zahl \(\mathfrak{F}_i^{(0)}(\gamma)\) durch \(\mathfrak{p}_i^{2}\) teilbar sein, während \(\mathfrak{F}_i(\gamma)\) nur die erste Potenz von \(p\Sic{198}\) enthält; denn dann sind ja \(\mathfrak{F}_i(\gamma)\) und \(\mathfrak{F}_i^{(0)}(\gamma)\) nach \Go{or-eq-1491-8}{(8)} nicht modulo \(\mathfrak{p}_i^{2}\), sondern nur modulo \(\mathfrak{p}_i\) kongruent. Ob dieser Ausnahmefall zufällig eintritt oder nicht, erkennt man ohne weiteres durch die Bildung der Norm von \(\mathfrak{F}_i^{(0)}(\gamma)\); denn da diese Zahl außer \(\mathfrak{p}_i\) überhaupt keinen Primteiler von \(p\) enthält, so ist \(n(\mathfrak{F}_i^{(0)}(\gamma))\) dann und nur dann genau durch \(n(\mathfrak{p}_i)=p^{f_i}\) teilbar, wenn \(\mathfrak{F}_i^{(0)}(\gamma)\) genau durch \(\mathfrak{p}_i\) divisibel ist, während anderenfalls jene Norm mindestens die Potenz \(n(\mathfrak{p}_i^{2})=p^{2f_i}\) enthalten würde, in welcher der Exponent \(f_i\) gleich dem Grade von \(\mathfrak{F}_i^{(0)}(x)\) ist. Sollte nun die Bildung der Norm ergeben, daß \(\mathfrak{F}_i^{(0)}(\gamma)\) durch \(\mathfrak{p}_i^{2}\) teilbar ist, so ist sicher
\[\pi_i^{(0)}=p+\mathfrak{F}_i^{(0)}(\gamma)\]
eine gewöhnliche ganze algebraische Zahl von \(K(\alpha)\), welche durch \(\mathfrak{p}_i\) nur einmal teilbar ist und keinen anderen Divisor \(\mathfrak{p}_k\) enthält, denn es ist ja dann
\[\begin{aligned} \pi_i^{(0)}&\equiv\mathfrak{F}_i^{(0)}(\gamma)\equiv 0\quad \mon{\mathfrak{p}_i} \\ \pi_i^{(0)}&\equiv\mathfrak{F}_i^{(0)}(\gamma)\gtrless 0\quad \mon{\mathfrak{p}_k}; \end{aligned}\tag{10b}\] \NFolio{HN08}{303}und endlich ist \(\pi_i^{(0)}\) nicht durch \(\mathfrak{p}_i^{2}\) teilbar, weil n. d. V. \(\mathfrak{F}_i^{(0)}(\gamma)\) jenen Teiler zweimal enthält, während er in \(p\) nur einmal auftritt.

Die soeben durchgeführte Betrachtung gibt uns nun ein Mittel, jeden der \(h\) Primteiler \(\mathfrak{p}_i\) von \(p\) völlig rein, nämlich als den größten gemeinsamen Teiler von zwei ganzen Zahlen darzustellen. Ist nämlich \(\mathfrak{F}_i^{(0)}(x)\) wieder die zu \(\mathfrak{p}_i\) gehörige irreduktible Funktion, so besteht in jedem Falle die Gleichung
\[\mathfrak{p}_i=\left(p, \mathfrak{F}_i^{(0)}(\gamma)\right),\tag{11}\]
d. h. \(\mathfrak{p}_i\) ist der größte gemeinsame Teiler der zu \(\mathfrak{p}_i\) gehörigen Primzahl \(p\) und der ganzen algebraischen Zahl \(\mathfrak{F}_i^{(0)}(\gamma)\). In der Tat ist zunächst ein nicht zu \(p\) gehöriger Primteiler \(\mathfrak{q}\) nicht gemeinsamer Teiler jener beiden Zahlen, da er nicht in \(p\) enthalten ist, ebensowenig ist ein von \(\mathfrak{p}_i\) verschiedener zu \(p\) gehöriger Primteiler \(\mathfrak{p}_k\) ein Teiler jener beiden Zahlen, denn er ist ja nicht in \(\mathfrak{F}_i^{(0)}(\gamma)\) enthalten. Endlich ist \(\mathfrak{p}_i\) sicher einmal in beiden Zahlen enthalten, aber nicht zweimal; denn tritt \(\mathfrak{p}_i\) zweimal in \(p\) auf, so ist \(\mathfrak{F}_i^{(0)}(\gamma)\) nach dem oben geführten Beweise genau durch die erste Potenz von \(p\Sic{199}\) teilbar; im anderen Falle kommt \(\mathfrak{p}_i\) eben sicher nur einmal in \(p\) vor. Wir können also jetzt den folgenden wichtigen Satz aussprechen:

Es sei \(\gamma\) eine für den Bereich von \(p\) reguläre Zahl, und
\[F(x)=0\]
die Gleichung, der sie genügt. Ist dann:
\[F(x)\equiv\mathfrak{F}_1^{(0)}(x)^{e_1}\mathfrak{F}_2^{(0)}(x)^{e_2}\cdots\mathfrak{F}_h^{(0)}(x)^{e_h}\quad \ModB{\mon{p}}\tag{12}\]
die Zerlegung der Funktion \(F(x)\) in ihre modulo \(p\) irreduktiblen Faktoren, so ist
\[p=\left(p, \mathfrak{F}_1^{(0)}(\gamma)\right)^{e_1}\left(p, \mathfrak{F}_2^{(0)}(\gamma)\right)^{e_2}\cdots\left(p, \mathfrak{F}_h^{(0)}(\gamma)\right)^{e_h}\tag{12a}\]
die Zerlegung dieser Primzahl in ihre Primfaktoren. Allgemein besitzt der zu \(\mathfrak{F}_i^{(0)}(x)\) gehörige Primteiler
\[\EqKey{or-eq-1495-12b}\mathfrak{p}_i=\left(p, \mathfrak{F}_i^{(0)}(\gamma)\right)\tag{12b}\]
den Grad \(f_i\) und die Ordnung \(e_i\), wenn die irreduktible Funktion \(\mathfrak{F}_i^{(0)}(x)\) den Grad \(f_i\) hat, und modulo \(p\) betrachtet ein \(e_i\)-facher Teiler von \(F(x)\) ist.

\noindent Mit Hilfe dieses Satzes gestaltet sich die Zerlegung derjenigen reellen Primzahlen, welche z. B. nicht in der Diskriminante der Grundgleichung \NFolio{HN08}{304}aufgehen, ganz wunderbar einfach. Ich zeige dies an der vorher betrachteten Gleichung:
\[\EqKey{or-eq-1496-13}F(x)=x^{3}-x^{2}-2x-8=0.\tag{13}\]
Die soeben auseinandergesetzte Methode kann hier zur Dekomposition aller Primzahlen \(p\), außer der Zahl \(2\), angewendet werden, da sie allein außerwesentlicher Teiler der Gleichungsdiskriminante \(-4\cdot 503\) ist; und man braucht dazu allein die Zerlegung der Funktion \(F(x)\) in ihre modulo \(p\) irreduktiblen ganzzahligen Faktoren. Da diese Funktion dann und nur dann überhaupt modulo \(p\) zerfällt, wenn sie mindestens einen ganzzahligen Linearfaktor besitzt, so braucht man für jede Primzahl \(p\) nur zu untersuchen, ob \(F(i)\) für \(i=0,\penalty300  \pm 1,\penalty300  \pm 2,\penalty300  \cdots,\penalty300  \pm\frac{p-1}{2}\) durch \(p\) teilbar ist. So ergibt eine einfache Rechnung, daß jene Funktion z. B. modulo \(3\), \(7\), \(11\), \(13\), \(23\) unzerlegbar ist, während für die Primzahlen \(5\), \(17\), \(19\) die folgenden Zerlegungen in irreduktible Faktoren bestehen:
\[\begin{aligned} x^{3}-x^{2}-2x-8&\equiv(x-1)(x^{2}-2)&&\ModB{\mon{5}} \\ &\equiv(x-7)(x^{2}+6x+6)&&\ModB{\mon{17}} \\ &\equiv(x+3)(x^{2}-4x+10)&&\ModB{\mon{19}}. \end{aligned}\tag{14}\]
In dem zu der Gleichung \Go{or-eq-1496-13}{(13)} gehörigen Körper \(K(\alpha)\) sind also \(3\), \(7\), \(11\), \(13\), \(23\) selbst Primzahlen; dagegen zerfallen \(5\), \(17\) und \(19\) in je einen Primfaktor ersten und einen zweiten Grades, und zwar ist:
\[\begin{aligned} 5&=(5, \alpha-1)(5, \alpha^{2}-2) \\ 17&=(17, \alpha-7)(17, \alpha^{2}+6\alpha+6) \\ 19&=(19, \alpha+3)(19, \alpha^{2}-4\alpha+10). \end{aligned}\tag{14a}\]
Sehr leicht ergeben sich so auch weiter die Zerlegungen der Primzahlen des ersten Hundert. Da endlich die Primzahl \(503\) in der Diskriminante von \(F(x)\) nur einmal enthalten ist, so folgt leicht aus den Bemerkungen a. S. 231 unten, daß für den Modul \(503\) die folgende Zerlegung von \(F(x)\) bestehen muß:
\[F(x)\equiv(x-a)^{2}(x-b)\quad \ModB{\mon{503}}.\]
Der erste Linearfaktor \(x-a\) ergibt sich als der größte gemeinsame Teiler von \(F(x)\) und \(F'(x)\) modulo \(503\):
\[(x^{3}-x^{2}-2x-8, 3x^{2}-2x-2)=x+\frac{37}{7},\]
und durch Substitution des Wertes \(a=-\frac{37}{7}\) erhält man leicht durch Koeffizientenvergleichung \(b=\frac{81}{7}\); es ist also:
\[x^{3}-x^{2}-2x-8\equiv(x+\frac{37}{7})^{2}(x-\frac{81}{7})\quad \ModB{\mon{503}},\tag{14b}\]
und hieraus folgt für \(503\) die Zerlegung in Primfaktoren:
\[503=(503, \alpha+\frac{37}{7})^{2}(503, \alpha-\frac{81}{7}).\tag{14c}\]

\NFolio{HN08}{305}\Head{\SecKey{B11-s2}\HeadMark{B11-h1497}{§ 2. Die Zerlegung der Fundamentalgleichung für eine reelle Primzahl als Modul}§ 2. Die Zerlegung der Fundamentalgleichung für eine reelle Primzahl als Modul.}
Aus dem im vorigen Abschnitte behandelten Beispiele ergibt sich, daß für fast alle reellen Primzahlen die Zerlegung in ihre Primteiler innerhalb eines Körpers \(K(\alpha)\) höchst einfach durchgeführt werden kann. Ist dagegen die betreffende Primzahl \(p\) ein gemeinsamer außerwesentlicher Diskriminantenteiler von \(K(\alpha)\), so reicht die soeben auseinandergesetzte Methode nicht aus, da man ja in diesem Falle keine Grundgleichung finden kann, welche \(p\) nicht als außerwesentlichen Teiler enthielte. Es soll daher jetzt eine Vorschrift gegeben werden, mit deren Hilfe das Fundamentalproblem, eine beliebige Primzahl innerhalb eines beliebigen Körpers in ihre Primteiler zu zerlegen, vollständig ohne jede Ausnahmefälle gelöst wird. Sie beruht auf der a. S. 270 unten bewiesenen Tatsache, daß die Diskriminante \(D(u_1,\ldots,u_n)\) der Fundamentalgleichung \Sp{für unbestimmte} \(u_i\) allein durch die Körperdiskriminante teilbar ist, also keine außerwesentlichen Teiler enthält. Hieraus folgt, daß die Fundamentalform:
\[\EqKey{or-eq-1498-1}w=u_1\xi^{(1)}+u_2\xi^{(2)}+\cdots+u_n\xi^{(n)}\tag{1}\]
für \Sp{unbestimmte} \(u_1\), \(u_2\), \(\ldots\) \(u_n\) in bezug auf \Sp{jede} reelle Primzahl den Charakter einer regulären Zahl haben wird. Zerlegt man also die linke Seite der Fundamentalgleichung, der die Form \(w\) nebst ihren \(n\) konjugierten genügt, für unbestimmte \(u_i\) in ihre modulo \(p\) irreduktiblen Faktoren, so ist anzunehmen, daß diese uns stets die Primfaktoren von \(p\) in derselben Weise liefern werden, wie dies im vorigen Paragraphen bei den irreduktiblen Faktoren \(\mathfrak{F}_i^{(0)}(x)\) der Fall war, welche sich aus der Zerlegung der linken Seite der Gleichung für die modulo \(p\) reguläre Zahl \(\gamma\) ergaben. Dies ist nun wirklich der Fall, und der Beweis wird ganz analog wie a. a. O. geführt; ich brauche daher nur das wesentlich Neue hervorzuheben.

Es sei \Go{or-eq-1498-1}{(1)} die Fundamentalform des Körpers \(K(\alpha)\) und
\[\EqKey{or-eq-1499-2}p=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots\mathfrak{p}_h^{e_h}\tag{2}\]
die Zerlegung der zu untersuchenden reellen Primzahl innerhalb dieses Körpers. Es bedeute nun \(\mathfrak{p}\) einen dieser \(h\) Primfaktoren, \(e\) und \(f\) seien seine Ordnung und sein Grad. Dann bezeichne ich wie a. S. 298 \Go{or-eq-1499-2}{(2)} durch:
\[\EqKey{or-eq-1499-3}\begin{array}{lll} w_1, & w_2, & \ldots w_e \\ w_1^{(p)}, & w_2^{(p)}, & \ldots w_e^{(p)} \\ \vdots & & \\ w_1^{(p^{f-1})}, & w_2^{(p^{f-1})}, & \ldots w_e^{(p^{f-1})} \end{array}\tag{3}\] \NFolio{HN08}{306}die \(ef\) zu \(\mathfrak{p}\) gehörigen konjugierten Fundamentalformen. Denkt man sich diese für den Bereich von \(\mathfrak{p}\) nach Potenzen einer zugehörigen Primzahl \(\pi\) entwickelt, so erhält man wie a. S. 299 in \Go{or-eq-1483-2a}{(2a)} die folgenden Reihen:
\[\EqKey{or-eq-1499-3a}\begin{gathered} \begin{array}{lllll} w_i & =U_0 & +U_1\pi_i & +U_2\pi_i^{2} & +\cdots \\ w_i^{(p)} & =U_0^{(p)} & +U_1^{(p)}\pi_i^{(p)} & +U_2^{(p)}\left(\pi_i^{(p)^{2}}\right)\Sic{200} & +\cdots \\ \vdots & & & & \\ w_i^{(p^{f-1})} & =U_0^{(p^{f-1})} & +U_1^{(p^{f-1})}\pi_i^{(p^{f-1})} & +U_2^{(p^{f-1})}\left(\pi_i^{(p^{f-1})^{2}}\right)\Sic{201} & +\cdots, \end{array} \\ (i=1,2,\ldots e) \end{gathered}\tag{3a}\]
wo \(U_0\), \(U_1\), \(\ldots\) \(U_0^{(p)}\), \(U_1^{(p)}\), \(\ldots\) Linearformen der Unbestimmten \(u_1\), \(u_2\), \(\ldots\) \(u_n\) bedeuten, deren Koeffizienten konjugierte Zahlen des Koeffizientenkörpers \(K(\eta)\) sind.

Alle diese \(ef\) Entwicklungen sind nun für den Modul \(\mathfrak{p}\) bzw. kongruent ihren Anfangsgliedern:
\[U_0, U_0^{(p)}, \ldots U_0^{(p^{f-1})},\]
und je \(e\) Formen, welche in \Go{or-eq-1499-3}{(3)} in derselben Zeile stehen, besitzen dasselbe Anfangsglied. Hieraus folgt, daß für die linke Seite der zu \(\mathfrak{p}\) gehörigen Fundamentalgleichung, d. h. für das Produkt der \(ef\) Linearfaktoren \(\overline{w}-w_i^{(p^{k})}\) modulo \(\mathfrak{p}\) die folgende Kongruenz für ein variables \(\overline{w}\) und für unbestimmte \(u_i\) besteht:
\[\EqKey{or-eq-1500-3b}\prod_{i,k}\left(\overline{w}-w_i^{(p^{k})}\right)\equiv\mathfrak{F}(\overline{w})^{e}\quad \ModB{\mon{\mathfrak{p}}},\tag{3b}\]
wenn wieder wie a. S. 299 \Go{or-eq-1499-3a}{(3a)}
\[\EqKey{or-eq-1500-4}\mathfrak{F}(\overline{w})=(\overline{w}-U_0)(\overline{w}-U_0^{(p)})\cdots\left(\overline{w}-U_0^{(p^{f-1})}\right)\tag{4}\]
das Produkt der zu den Anfangsgliedern gehörigen Linearfaktoren bedeutet.

Auf beiden Seiten der Kongruenz \Go{or-eq-1500-3b}{(3b)} modulo \(\mathfrak{p}\) steht je eine ganze Funktion der \((n+1)\) Variablen \(\overline{w}\), \(u_1\), \(\ldots\) \(u_n\) mit \Sp{rationalen} \(p\)-adischen Koeffizienten; also muß sie auch modulo \(p\) selbst erfüllt sein. Ferner ist die rechts stehende Funktion \(\mathfrak{F}(\overline{w},u_i)\) modulo \(p\) betrachtet für unbestimmte \(u_i\) irreduktibel, denn sie geht für alle ganzzahligen Spezialisierungen \(u_i=a_i\) in die entsprechenden Funktionen \(f^{\text{ten}}\) Grades \(\mathfrak{F}(\overline{w})\) a. S. 299 \Go{or-eq-1499-3a}{(3a)} über, denen alle Zahlen des Körpers \(K(\alpha)\) modulo \(\mathfrak{p}\) betrachtet genügen. Zerfiele also \(\mathfrak{F}(\overline{w},u_i)\) für unbestimmte \(u_i\), so müßte dasselbe für jede Funktion \(\mathfrak{F}(x)\) der Fall sein, welche zu \NFolio{HN08}{307}einer Zahl des Körpers \(K(\alpha)\) gehört, während doch ganze Zahlen existieren, welche zum Exponenten \(f\) selbst passen, also modulo \(\mathfrak{p}\) betrachtet irreduktiblen Kongruenzen des \(f^{\text{ten}}\) Grades genügen.

Denkt man sich nun für alle \(h\) Primfaktoren \(\mathfrak{p}_i\) die zugehörigen Fundamentalgleichungen \(F_i(\overline{w})=0\) gebildet und ihre linken Seiten dann auf die in \Go{or-eq-1500-3b}{(3b)} angegebene Weise modulo \(p\) in der Form \(\mathfrak{F}_i(\overline{w},u_k)^{e}\Sic{202}\) dargestellt, so sind diese alle modulo \(p\) inkongruent, da sonst dieselben Funktionen auch für jede ganzzahlige Spezialisierung der \(u_i\) kongruent sein müßten, und es ergibt sich endlich für die linke Seite der ganzen Fundamentalgleichung folgende Zerlegung in modulo \(p\) irreduktible \(p\)-adische Faktoren:
\[F(\overline{w},u_k)\equiv\mathfrak{F}_1(\overline{w},u_k)^{e_1}\mathfrak{F}_2(\overline{w},u_k)^{e_2}\ldots\mathfrak{F}_h(\overline{w},u_k)^{e_h}\quad \ModB{\mon{p}},\tag{5}\]
entsprechend der Zerfällung der Primzahl \(p\)
\[p=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_h^{e_h}\tag{5a}\]
in ihre Primfaktoren.

Man erkennt nun ohne weiteres, daß die zu einem Primdivisor \(\mathfrak{p}\) gehörige Funktion
\[\mathfrak{F}(\overline{w},u_k)=(\overline{w}-U_0)\left(\overline{w}-U_0^{(p)}\right)\cdots\left(\overline{w}-U_0^{(p^{f-1})}\right)\]
für unbestimmte \(u_k\) ein einziges Mal durch \(\mathfrak{p}\) teilbar wird, wenn \(\overline{w}\) gleich der Fundamentalform \(w\) in \Go{or-eq-1498-1}{(1)} gesetzt wird, daß sie aber keinen anderen Primteiler \(\mathfrak{p}'\) enthält. Ersetzt man nämlich in \Go{or-eq-1500-4}{(4)} \(\overline{w}\) durch eine der \(ef\) zu \(\mathfrak{p}\) gehörigen Entwicklungen, etwa durch \(w_i\) in \Go{or-eq-1499-3a}{(3a)}, so erkennt man genau wie a. S. 300 Mitte, daß \(\mathfrak{F}(w_i,u_k)\) ein einziges Mal durch \(\mathfrak{p}\) teilbar wird, weil sich nur in dem einen Linearfaktor \(w_i-U_0\) das Anfangsglied forthebt, während der Koeffizient \(U_1\) von \(\pi_i\) von Null verschieden ist. Substituiert man dagegen in \Go{or-eq-1500-4}{(4)} für \(\overline{w}\) eine zu einem anderen Primteiler \(\mathfrak{p}'\) gehörige Entwicklung \(w'\), so ist in dem Produkte:
\[\mathfrak{F}(w',u_k)=(w'-U_0)\left(w'-U_0^{(p)}\right)\cdots\left(w'-U_0^{(p^{f-1})}\right)\]
kein einziger Faktor für unbestimmte \(u_i\) durch \(\mathfrak{p}'\) teilbar, denn sonst hätten ja \(\mathfrak{F}(\overline{w},u_k)\) und die zu \(\mathfrak{p}'\) gehörige Funktion \(\mathfrak{F}'(\overline{w},u_k)\) für unbestimmte \(u_i\) einen gemeinsamen durch das Euklidische Teilerverfahren bestimmbaren rationalen Teiler modulo \(p\); sie wären also entweder modulo \(p\) zerlegbar oder identisch. Auch hier sind also die \(h\) \(p\)-adischen algebraischen Formen
\[\overline{\pi}_i=\mathfrak{F}_i(w,u_k)\tag{6}\]
Primfunktionen für den Bereich des entsprechenden Divisors \(\mathfrak{p}_i\), und sie sind durch keinen der \(h-1\) übrigen Primteiler teilbar.

\NFolio{HN08}{308}Dieselben Eigenschaften besitzen im wesentlichen auch die nullten Näherungswerte \(\mathfrak{F}_i^{(0)}(\overline{w},u_k)\) jener Funktionen \(\mathfrak{F}_i(\overline{w},u_k)\), welche also ganze Funktionen von \(\overline{w}\), \(u_1\), \(\ldots\) \(u_n\) mit Zahlenkoeffizienten der Reihe \(0\), \(1\), \(\ldots\) \(p-1\) sind, und sich aus der eindeutig bestimmten Zerlegung der Fundamentalgleichung
\[F(\overline{w},u_k)\equiv\mathfrak{F}_1^{(0)}(\overline{w},u_k)^{e_1}\cdots\mathfrak{F}_h^{(0)}(\overline{w},u_k)^{e_h}\quad \ModB{\mon{p}}\tag{7}\]
in ihre modulo \(p\) irreduktiblen ganzzahligen Faktoren direkt ergeben. Da nämlich zwischen einer \(p\)-adischen Funktion \(\mathfrak{F}_i(\overline{w},u_k)\) und ihrem nullten Näherungswerte eine Gleichung besteht:
\[\EqKey{or-eq-1504-8}\mathfrak{F}_i^{(0)}(\overline{w},u_k)=\mathfrak{F}_i(\overline{w},u_k)-p\overline{\mathfrak{F}}_i(\overline{w},u_k),\tag{8}\]
so folgt genau wie a. S. 301 \Go{or-eq-1504-8}{(8)}, daß auch \(\mathfrak{F}_i^{(0)}(w,u_k)\) für unbestimmte \(u_k\) durch den zugehörigen Teiler \(\mathfrak{p}_i\) aber durch keinen anderen Divisor von \(p\) teilbar ist. Ist ferner \(\mathfrak{p}_i\) ein Verzweigungsteiler, also \(e_i>1\), so ist auch \(\mathfrak{F}_i^{(0)}(w,u_k)\) sicher nicht durch \(\mathfrak{p}_i^{2}\) teilbar, also \(\overline{\pi}_i=\mathfrak{F}_i^{(0)}(w,u_k)\) ebenfalls eine Primzahl für den Bereich von \(\mathfrak{p}_i\). Ist dagegen \(e_i=1\), so kann \(\mathfrak{F}_i^{(0)}(w,u_k)\) auch jetzt zufällig eine höhere Potenz von \(\mathfrak{p}_i\) enthalten. In jedem der beiden Fälle ist aber wieder:
\[\mathfrak{p}_i=\left(p, \mathfrak{F}_i^{(0)}(w,u_k)\right)\quad (i=1,2,\ldots h).\tag{9}\]
Es ergibt sich also jetzt die folgende ganz allgemeine Vorschrift zur direkten Bestimmung aller Primfaktoren eines beliebigen Körpers \(K(\alpha)\):

Es sei \(w=u_1\xi^{(1)}+\cdots+u_n\xi^{(n)}\) eine Fundamentalform für den Körper \(K(\alpha)\), und
\[F(\overline{w},u_k)=0\tag{10}\]
die zugehörige Fundamentalgleichung. Um eine beliebige reelle Primzahl \(p\) innerhalb \(K(\alpha)\) in ihre Primfaktoren zu dekomponieren, zerlege man \(F(\overline{w},u_k)\) für unbestimmte \(u_k\) in die modulo \(p\) irreduktiblen Faktoren, was stets durch eine endliche Anzahl von Versuchen geschehen kann. Der so sich ergebenden Kongruenz
\[\EqKey{or-eq-1505-10a}F(\overline{w},u_k)\equiv\mathfrak{F}_1^{(0)}(\overline{w},u_k)^{e_1}\cdots\mathfrak{F}_h^{(0)}(\overline{w},u_k)^{e_h}\quad \ModB{\mon{p}}\tag{10a}\]
entspricht dann die folgende Zerlegung von \(p\) in seine Primfaktoren:
\[\EqKey{or-eq-1505-10b}p=\left(p, \mathfrak{F}_1^{(0)}(w,u_k)\right)^{e_1}\cdots\left(p, \mathfrak{F}_h^{(0)}(w,u_k)\right)^{e_h}.\tag{10b}\]
Ist ferner \(f_i\) der Grad der irreduktiblen Funktion \(\mathfrak{F}_i^{(0)}(\overline{w},u_k)\), \NFolio{HN08}{309}so besitzt der zugehörige Primteiler \(\mathfrak{p}_i\) ebenfalls den Grad \(f_i\) und er hat die aus \Go{or-eq-1505-10a}{(10a)} sich ergebende Ordnung \(e_i\).

\noindent Zur vollständigen Darstellung aller Primdivisoren \(\mathfrak{p}\) bedarf man also nur der Aufsuchung eines Fundamentalsystemes für \(K(\alpha)\) und der Bildung der zugehörigen Fundamentalgleichung; die Zerlegung ihrer linken Seite für alle reellen Primzahlen als Moduln liefert dann alle Primdivisoren ohne jede Ausnahme und jedesmal ihren Grad und ihre Ordnung.

Ich will dieses wichtige Resultat benutzen, um mit seiner Hilfe die noch ausstehende Zerlegung der Primzahl \(2\) innerhalb des durch die Gleichung
\[\EqKey{or-eq-1507-11}F(\alpha)=\alpha^{3}-\alpha^{2}-2\alpha-8=0\tag{11}\]
definierten kubischen Körpers \(K(\alpha)\) zu bestimmen, für welchen ja \(2\) der einzige gemeinsame außerwesentliche Diskriminantenteiler war. Hier bilden die Zahlen \((1,\alpha,\alpha^{2})\) kein absolutes Fundamentalsystem, weil ihre Diskriminante \(d(\alpha)=-2^{2}\cdot 503\) noch den außerwesentlichen Teiler \(2\), allerdings nur in der zweiten Potenz, enthält. Schreibt man aber die Gleichung \Go{or-eq-1507-11}{(11)} in der Form:
\[\frac{\alpha^{2}-\alpha-2}{2}=\frac{4}{\alpha},\tag{12}\]
und bezeichnet diese beiden einander gleichen Zahlen von \(K(\alpha)\) durch \(\beta\), so erkennt man leicht, daß \(\beta=\frac{4}{\alpha}\) eine ganze Zahl ist, denn die Substitution \(\alpha=\frac{4}{\beta}\) in \Go{or-eq-1507-11}{(11)} lehrt ja, daß \(\beta\) der ganzzahligen Gleichung:
\[G(\beta)=\beta^{3}+\beta^{2}+2\beta-8=0\]
genügt. Die drei Zahlen \(1\), \(\alpha\) und \(\beta=\frac{\alpha^{2}-\alpha-2}{2}\) bilden nun ein absolutes Fundamentalsystem für \(K(\alpha)\), denn offenbar besteht die Determinantengleichung:
\[|1,\alpha_i,\beta_i|^{2}=\left|1,\alpha_i,\frac{\alpha_i^{2}-\alpha_i-2}{2}\right|^{2}=\frac{1}{2^{2}}|1,\alpha_i,\alpha_i^{2}|^{2}=-503;\tag{13}\]
jenes ganzzahlige System besitzt also die kleinstmögliche Diskriminante.

Zerlegt man nun die linke Seite der Fundamentalgleichung \(F(w)=0\), der die zu \((1,\alpha,\beta)\) gehörige Fundamentalform:
\[\EqKey{or-eq-1508-14}w=u_0+u_1\alpha+u_2\beta\tag{14}\]
nebst ihren konjugierten genügt, für unbestimmte \(u_i\) in ihre modulo \(2\) irreduktiblen Linearfaktoren, so ergeben diese nach \Go{or-eq-1505-10a}{(10a)} die gesuchten Primfaktoren der Primzahl \(2\).

Aus den a. S. 274 durchgeführten Überlegungen hatte sich bereits ergeben, daß die reelle Primzahl \(2\) drei verschiedene Primteiler ersten \NFolio{HN08}{310}Grades besitzt, daß also alle drei Wurzeln der Gleichung \Go{or-eq-1507-11}{(11)} für den Bereich von \(2\) rationalen dyadischen Zahlen gleich sind. Eine einfache Diskussion dieser Gleichung zeigt nun, daß die drei konjugierten Wurzeln \(\alpha_1\), \(\alpha_2\), \(\alpha_3\) modulo \(4\) bzw. kongruent \(0\), \(2\), \(3\) sind, und hieraus folgt, daß die entsprechenden zu
\[\beta=\frac{\alpha^{2}-\alpha-2}{2}\]
konjugierten Zahlen \(\beta_1\), \(\beta_2\), \(\beta_3\) modulo \(2\) bzw. kongruent \(1\), \(0\), \(0\) werden. Also sind die drei konjugierten Fundamentalformen \(w_i=u_0+u_1\alpha_i+u_2\beta_i\) für \(i=1,2,3\) modulo \(2\) betrachtet bzw. kongruent
\[u_0+0\cdot u_1+u_2,\quad u_0+0\cdot u_1+0\cdot u_2,\quad u_0+u_1+0\cdot u_2.\tag{15}\]
Die linke Seite der Fundamentalgleichung \(F(\overline{w},u_i)\) zerfällt hiernach modulo \(2\) für unbestimmte \(u_i\) in drei rationale Linearfaktoren:
\[\EqKey{or-eq-1509-16}F(\overline{w},u_i)\equiv(\overline{w}-(u_0+u_2))(\overline{w}-u_0)(\overline{w}-(u_0+u_1))\quad \ModB{\mon{2}}.\tag{16}\]
Substituiert man also für die Variable \(\overline{w}\) die Fundamentalform \Go{or-eq-1508-14}{(14)} in \Go{or-eq-1509-16}{(16)}, so erhält man nach \Go{or-eq-1505-10b}{(10b)} die folgende Zerlegung von \(2\)
\[2=(2, u_1\alpha+u_2(\beta-1))(2, u_1\alpha+u_2\beta)(2, u_1(\alpha-1)+u_2\beta).\tag{17}\]
Jeder der drei Primteiler von \(2\) stellt sich also hier als der größte gemeinsame Teiler von \(2\) und je einer Linearform mit zwei algebraischen Koeffizienten dar. Wir können diese Primteiler auch unter Weglassung der Unbestimmten in der folgenden Form schreiben:
\[\begin{aligned} \mathfrak{p}_1&=(2,\alpha,\beta-1)&&=\left(2,\alpha,\frac{\alpha^{2}-\alpha}{2}\right) \\ \mathfrak{p}_2&=(2,\alpha,\beta)&&=\left(2,\alpha,\frac{\alpha^{2}-\alpha-2}{2}\right) \\ \mathfrak{p}_3&=(2,\alpha-1,\beta)&&=\left(2,\alpha-1,\frac{\alpha^{2}-\alpha-2}{2}\right), \end{aligned}\tag{17a}\]
denn man erkennt sofort, daß der größte gemeinsame Teiler z. B. der drei Zahlen \((2,\alpha,\beta-1)\) gleich demjenigen der Zahl \(2\) und der Form \(u\alpha+v(\beta-1)\) sein muß, weil beide jeden Primteiler gleich oft enthalten. (Vgl. auch die Bemerkungen a. S. 312 Mitte.)

\Head{\SecKey{B11-s3}\HeadMark{B11-h1510}{§ 3. Die Darstellung der Divisoren durch algebraische Formen}§ 3. Die Darstellung der Divisoren durch algebraische Formen.}
In den beiden vorigen Paragraphen wurde gezeigt, wie einfach man jeden Primteiler eines beliebigen Körpers in geschlossener Form darstellen kann, auch wenn er ein Verzweigungsteiler oder ein gemeinsamer außerwesentlicher Diskriminantenteiler des Körpers ist. Ich will diese Resultate benutzen, um nun auch jeden zusammengesetzten ganzen \NFolio{HN08}{311}oder gebrochenen Divisor in ähnlich einfacher Weise wirklich darzustellen. Streng genommen ist für die hier auseinandergesetzte Theorie die explizite Darstellung der Divisoren ebensowenig notwendig, wie in der Riemannschen Theorie der algebraischen Funktionen einer Variablen, da man auch hier nur die Entwickelbarkeit der Zahlen für den Bereich eines Primteilers braucht; die jetzt abzuleitenden Resultate sind aber so interessant und ergeben sich hier so besonders einfach, daß sie doch kurz dargelegt werden sollen.

Ein einfaches Mittel um Divisoren darzustellen, besteht darin, daß man sie als größte gemeinsame Teiler algebraischer Zahlen des Körpers definiert. Sind nämlich \(\zeta^{(1)}\), \(\zeta^{(2)}\), \(\ldots\) \(\zeta^{(\mu)}\) beliebig viele ganze oder gebrochene Zahlen von \(K(\alpha)\), so ist ihr größter gemeinsamer Teiler
\[\EqKey{or-eq-1512-1}\mathfrak{D}=(\zeta^{(1)},\zeta^{(2)},\ldots\zeta^{(\mu)})\tag{1}\]
derjenige algebraische Divisor, welcher einen jeden Primteiler \(\mathfrak{p}\) so oft enthält, als er in den \(\mu\) Zahlen \(\zeta^{(i)}\) mindestens auftritt. Ist also \(\mathfrak{p}^{r}\) die in \(\mathfrak{D}\) enthaltene Potenz von \(\mathfrak{p}\), so sind alle jene \(\mu\) Zahlen durch \(\mathfrak{p}^{r}\) teilbar, und mindestens eine unter ihnen enthält auch keine höhere Potenz von \(\mathfrak{p}\).

Ist
\[\mathfrak{E}=(\vartheta^{(1)},\vartheta^{(2)},\ldots\vartheta^{(\nu)})\tag{2}\]
irgend ein anderer in gleicher Weise dargestellter Divisor, so besteht für das Produkt jener beiden Divisoren folgende Darstellung:
\[\EqKey{or-eq-1513-3}\mathfrak{D}\mathfrak{E}=(\zeta^{(1)}\vartheta^{(1)},\ldots\zeta^{(i)}\vartheta^{(k)},\ldots)\quad \begin{pmatrix} i=1,2,\cdots\mu \\ k=1,2,\cdots\nu \end{pmatrix},\tag{3}\]
d. h. auch dieses Produkt läßt sich einfach als größter gemeinsamer Teiler algebraischer Zahlen darstellen; ist nämlich wieder \(\mathfrak{p}\) ein beliebiger Primteiler, welcher \(d\) Male in \(\mathfrak{D}\), \(e\) Male in \(\mathfrak{E}\), also \((d+e)\) Male in \(\mathfrak{D}\mathfrak{E}\) enthalten ist, und sind \(\zeta^{(i)}\) und \(\vartheta^{(k)}\) zwei Zahlen jener beiden Divisoren, welche genau bzw. durch \(\mathfrak{p}^{d}\) und \(\mathfrak{p}^{e}\) teilbar sind, so folgt, daß der in \Go{or-eq-1513-3}{(3)} rechts stehende Divisor genau durch \(\mathfrak{p}^{d+e}\) teilbar ist, weil dieses sicher für das eine Produkt \(\zeta^{(i)}\vartheta^{(k)}\) gilt, während alle anderen mindestens diese Potenz von \(\mathfrak{p}\) enthalten. Also enthält der rechts stehende Divisor in der Tat diesen Primteiler \(\mathfrak{p}\), also auch jeden anderen, genau so oft, als das Produkt \(\mathfrak{D}\mathfrak{E}\), die Richtigkeit der obigen Gleichung ist somit vollständig bewiesen.

In vielen Fällen braucht man nicht alle jene \(\mu\nu\) Produkte \(\zeta^{(i)}\vartheta^{(k)}\), um durch sie das Divisorenprodukt \(\mathfrak{D}\mathfrak{E}\) darzustellen, sondern viele unter ihnen können einfach fortgelassen werden. Speziell erkennt man leicht, daß eine beliebige \(r^{\text{te}}\) Potenz des Divisors \(\mathfrak{D}\) schon durch die einfache Gleichung:
\NFolio{HN08}{312}\[\mathfrak{D}^{r}=\left(\zeta^{(1)^{r}},\zeta^{(2)^{r}},\ldots\zeta^{(\mu)^{r}}\right)\tag{4}\]
bestimmt ist; ist nämlich wieder \(\mathfrak{p}^{d}\) die in \(\mathfrak{D}\) enthaltene Potenz eines beliebigen Primteilers \(\mathfrak{p}\), und ist \(\zeta^{(i)}\) genau durch \(\mathfrak{p}^{d}\) teilbar, so sind sowohl \(\mathfrak{D}^{r}\) als \(\zeta^{(i)^{r}}\) genau durch \(\mathfrak{p}^{rd}\) divisibel, während alle anderen Potenzen \(\zeta^{(k)^{r}}\) mindestens dieselbe Potenz von \(\mathfrak{p}\) enthalten.

Es fragt sich nun, ob auch umgekehrt jeder Divisor \(\mathfrak{D}\) in der Form \Go{or-eq-1512-1}{(1)} als größter gemeinsamer Teiler von geeignet gewählten algebraischen Zahlen dargestellt werden kann. Dies ist in der Tat der Fall, und der a. S. 243 bewiesene Satz \Go{or-eq-1529-1a}{(1a)} gibt uns bereits ein Mittel, diese Aufgabe für einen beliebigen Divisor \(\mathfrak{D}\), wenn auch nicht auf die einfachste Weise, zu lösen. Ist nämlich \((\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) ein Fundamentalsystem für die Multipla dieses Divisors oder für das zugehörige Ideal \(\mathfrak{J}(\mathfrak{D})\), so folgt aus diesem Satze, daß einfach:
\[\EqKey{or-eq-1515-5}\mathfrak{D}=(\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)}),\tag{5}\]
daß nämlich jener Divisor der größte gemeinsame Teiler der \(n\) ganzen oder gebrochenen Zahlen \(\xi^{(i)}\) ist. In der Tat ist ja \(\mathfrak{D}\) \Sp{ein} gemeinsamer Teiler jener \(n\) Zahlen, weil jede ein Multiplum von \(\mathfrak{D}\) ist, aber \(\mathfrak{D}\) ist nach eben diesem Satze auch ihr \Sp{größter} gemeinsamer Divisor. Wir haben so also eine allgemeingültige Darstellung \Sp{aller} algebraischen Divisoren gewonnen.

Auch in anderer Weise kann man jeden Divisor \(\mathfrak{D}\) in geschlossener Form darstellen, wenn man wieder die Unbestimmten zur Hilfe nimmt; unter der Voraussetzung \Go{or-eq-1515-5}{(5)} besteht nämlich die Gleichung:
\[\EqKey{or-eq-1516-5a}\mathfrak{D}=u_1\xi^{(1)}+u_2\xi^{(2)}+\cdots+u_n\xi^{(n)},\tag{5a}\]
d. h. jener Divisor ist gleich der zu dem Ideale \(\mathfrak{J}(\mathfrak{D})\) gehörigen Fundamentalform; in der Tat ist jene Form für unbestimmte \(u_i\) durch dieselbe Potenz \(\mathfrak{p}^{r}\) eines beliebigen Primteilers \(\mathfrak{p}\) genau teilbar, welche in \(\mathfrak{D}\) enthalten ist, da ja nach \Go{or-eq-1515-5}{(5)} mindestens eine der \(n\) Zahlen \(\xi^{(i)}\) genau durch \(\mathfrak{p}^{r}\) teilbar ist, während alle übrigen dieselbe oder eine höhere Potenz von \(\mathfrak{p}\) enthalten.

Diese Darstellung der Divisoren durch Linearformen mit algebraischen Koeffizienten will ich nun dadurch verallgemeinern und für die Anwendung brauchbarer machen, daß ich auch algebraische Formen beliebigen Grades mit beliebig vielen Unbestimmten zur Darstellung der Divisoren verwende. Es sei
\[F(v_1,v_2,\cdots v_m)=V_1\zeta^{(1)}+V_2\zeta^{(2)}+\cdots+V_{\mu}\zeta^{(\mu)}\tag{6}\]
eine Form der \(m\) Unbestimmten \(v_1\), \(\ldots\) \(v_m\) mit ganzen oder gebrochenen Zahlen \(\zeta^{(i)}\) des Körpers als Koeffizienten, in denen die Größen:
\NFolio{HN08}{313}\[V_i=v_1^{r_1^{(i)}}v_2^{r_2^{(i)}}\cdots v_m^{r_m^{(i)}}\tag{6a}\]
beliebige aber untereinander verschiedene Produkte von Potenzen der Unbestimmten \(v_i\) mit positiven oder negativen ganzzahligen Exponenten bedeuten. Ist dann wieder:
\[\mathfrak{F}=(\zeta^{(1)},\zeta^{(2)},\cdots\zeta^{(\mu)})\tag{6b}\]
der größte gemeinsame Teiler der \(\mu\) Koeffizienten \(\zeta^{(i)}\), enthält also \(\mathfrak{F}\) jeden Primteiler \(\mathfrak{p}\) so oft, als er mindestens in allen \(\mu\) Zahlen \(\zeta^{(i)}\) vorkommt, so ergibt sich genau wie oben für die Linearformen, daß für unbestimmte \(v_i\)
\[\mathfrak{F}=V_1\zeta^{(1)}+\cdots+V_{\mu}\zeta^{(\mu)}\tag{6c}\]
gesetzt werden kann; der Divisor \(\mathfrak{F}\) soll deshalb \Sp{der Teiler der algebraischen Form} \(F(v_1,\ldots v_m)\) genannt werden. Ist also wieder \(\mathfrak{F}\) ein beliebiger Divisor, \((\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) das zugehörige Fundamentalsystem, so besteht neben der Darstellung \Go{or-eq-1516-5a}{(5a)} die allgemeinere Gleichung:
\[\mathfrak{F}=V_1\xi^{(1)}+V_2\xi^{(2)}+\cdots+V_n\xi^{(n)},\tag{6d}\]
wenn \(V_1\), \(\ldots\) \(V_n\) beliebige aber voneinander verschiedene Produkte von Potenzen beliebig vieler Unbestimmten \(v_1\), \(\ldots\) \(v_m\) sind.

Schon im \Go{or-B11-s1}{§ 1} des dritten Kapitels S. 46 ff. wurden solche Formen in dem trivialen Falle betrachtet, daß sie nur von einer einzigen Variablen \(x\) abhängen, daß also die Größen \(V_i\) nur verschiedene Potenzen \(x^{i}\) dieser Variablen \(x\) sind. Hier wurden die Koeffizienten spezieller als ganze rationale \(p\)-adische Zahlen angenommen, und ihr größter gemeinsamer Teiler \(\mathfrak{D}=p^{\delta}\) auch hier als \Sp{der Zahlenteiler} der Funktion \(f(x)\) bezeichnet. Der Fundamentalsatz dieser Theorie, daß der Zahlenteiler eines Produktes \(f(x)g(x)\) gleich dem Produkte der Zahlenteiler seiner Faktoren ist, konnte hier aus dem Grunde so leicht bewiesen werden, weil wir die Glieder \(A_kx^{k}\) aller Funktionen in einer bestimmten Reihenfolge, nämlich nach dem Grade \(k\) der zugehörigen Potenz von \(x\), anordnen konnten. Sind wir imstande, auch die Potenzprodukte \(V_1\), \(V_2\), \(\ldots\) \(V_{\mu}\) in einer von mehreren Variablen abhängenden Form \(F(v_1,\ldots v_m)\) in eindeutig bestimmter Weise und zwar so zu ordnen, daß das Glied höchster Ordnung des Produktes zweier Formen stets gleich dem Produkte der höchsten Glieder seiner Faktoren ist, so können wir genau auf dieselbe Weise, wie in jenem einfachsten Falle, auch hier den Fundamentalsatz der Formentheorie beweisen:

Sind \(\mathfrak{E}\) und \(\mathfrak{F}\) die Teiler zweier Formen \(E(v_1,\ldots v_m)\) und \(F(v_1,\ldots v_m)\), so besitzt das Produkt \(E(v_1,\ldots v_m)\cdot F(v_1,\ldots v_m)\) den Teiler \(\mathfrak{E}\mathfrak{F}\). \NFolio{HN08}{314}Eine solche Anordnung dieser Potenzprodukte \(V\) von mehreren Veränderlichen kann nun leicht folgendermaßen hergestellt werden: Ich bezeichne zunächst alle überhaupt auftretenden Variablen \(v\) in beliebiger aber fester Reihenfolge ein für alle Male durch \(v_1\), \(v_2\), \(\ldots\) \(v_m\) und ordne jedem Produkte
\[V=v_1^{r_1}v_2^{r_2}\cdots v_m^{r_m}\]
das Exponentensystem
\[(r_i)=(r_1,r_2,\cdots r_m),\tag{7}\]
d. h. das System seiner \(m\) ganzzahligen Exponenten (von denen auch gewisse Null sein können), \Sp{in dieser Reihenfolge} zu. Besitzen zwei solche Produkte \(V=v_1^{r_1}v_2^{r_2}\cdots v_m^{r_m}\) und \(W=v_1^{s_1}v_2^{s_2}\cdots v_m^{s_m}\) die Exponentensysteme \((r_i)\) und \((s_i)\), so haben ihr Produkt \(VW\) und ihr Quotient \(\frac{V}{W}\) offenbar die Exponentensysteme \((r_i+s_i)\) und \((r_i-s_i)\). Ich stelle nun folgende Definition auf:

Ein Produkt \(V=v_1^{r_1}v_2^{r_2}\cdots v_m^{r_m}\) ist von \Sp{positiver} oder von \Sp{negativer Ordnung}, je nachdem in seinem Exponentensystem \((r_1,r_2,\ldots r_m)\) der \Sp{erste} von Null verschiedene Exponent \(r_i\) positiv oder negativ ist.

\noindent Hieraus folgt sofort, daß ein Produkt \(VW\) sicher von positiver bzw. von negativer Ordnung ist, wenn seine Faktoren \(V\) und \(W\) beide von positiver bzw. beide von negativer Ordnung sind.

Besitzen ferner zwei Produkte:
\[V=v_1^{r_1}v_2^{r_2}\cdots v_m^{r_m}\text{ und }W=v_1^{s_1}v_2^{s_2}\cdots v_m^{s_m}\]
die Exponentensysteme \((r_i)\) und \((s_i)\), so soll die Ordnung von \(V\) \Sp{kleiner} als die von \(W\) heißen, wenn der Quotient \(\frac{V}{W}\) von negativer Ordnung ist, wenn also in seinem Exponentensystem \((r_1-s_1,r_2-s_2,\cdots r_m-s_m)\) der \Sp{erste} von Null verschiedene Exponent negativ ist. Sind dann drei solche Produkte \(U\), \(V\) und \(W\) so geordnet, daß \(U\) von höherer Ordnung als \(V\) und \(V\) von höherer Ordnung als \(W\) ist, so ist sicher auch die Ordnung von \(U\) größer als die von \(W\), weil unter der gemachten Voraussetzung der Quotient
\[\frac{W}{U}=\frac{W}{V}\cdot\frac{V}{U},\]
als Produkt von zwei Faktoren negativer Ordnung, selbst von negativer Ordnung ist.

Hieraus folgt, daß wir beliebig viele solche Produkte \(V_1\), \(V_2\), \(\ldots\) stets so anordnen können, daß die Ordnung jedes folgenden Gliedes \NFolio{HN08}{315}kleiner ist als die jedes vorhergehenden, und so sollen von jetzt ab die Glieder einer beliebigen Form stets geordnet werden. Sind nun
\[\EqKey{or-eq-1523-8}\begin{aligned} E(v_1,\cdots v_m)&=U_1\eta^{(1)}+U_2\eta^{(2)}+\cdots+U_{\lambda}\eta^{(\lambda)}, \\ F(v_1,\cdots v_m)&=V_1\zeta^{(1)}+V_2\zeta^{(2)}+\cdots+V_{\mu}\zeta^{(\mu)} \end{aligned}\tag{8}\]
zwei so geordnete Formen, in denen also \(U_1\) und \(V_1\) die Glieder höchster Ordnung sind, so besitzt in ihrem Produkte:
\[\EqKey{or-eq-1523-8a}EF=U_1V_1\eta^{(1)}\zeta^{(1)}+\cdots+U_iV_k\eta^{(i)}\zeta^{(k)}+\cdots\tag{8a}\]
das erste Glied \(U_1V_1\) ebenfalls die höchste Ordnung, denn jeder Quotient
\[\frac{U_iV_k}{U_1V_1}=\left(\frac{U_i}{U_1}\right)\left(\frac{V_k}{V_1}\right)\]
ist von negativer Ordnung, weil dasselbe für die beiden Faktoren \(\frac{U_i}{U_1}\) und \(\frac{V_k}{V_1}\) der Fall ist. Hieraus folgt, daß sich dieses Anfangsglied \(U_1V_1\eta^{(1)}\zeta^{(1)}\) für unbestimmte \(v_1\), \(\ldots\) \(v_m\) nicht fortheben kann, weil keines der folgenden Glieder \(U_iV_k\eta^{(i)}\zeta^{(k)}\) dasselbe Exponentensystem besitzt.

Es mögen nun die beiden Formen \(E(v_1,\ldots v_m)\) und \(F(v_1,\ldots v_m)\) bzw. die Teiler \(\mathfrak{E}\) und \(\mathfrak{F}\) enthalten. Ich will dann den schon a. S. 313 unten angekündigten Beweis führen, daß der Teiler ihres Produktes
\[\EqKey{or-eq-1524-9}E(v_1\ldots v_m)F(v_1\ldots v_m)=\sum_{i=1}^{\lambda}\sum_{k=1}^{\mu}U_iV_k\eta^{(i)}\zeta^{(k)}\tag{9}\]
genau gleich \(\mathfrak{E}\mathfrak{F}\) ist. Da jedes Produkt \(\eta^{(i)}\zeta^{(k)}\) durch \(\mathfrak{E}\mathfrak{F}\) teilbar ist, so sieht man ohne weiteres, daß alle in \Go{or-eq-1524-9}{(9)} auftretenden Glieder des Produktes \(EF\) mindestens den Divisor \(\mathfrak{E}\mathfrak{F}\) enthalten müssen. Zieht man dort aber alle Glieder in eines zusammen, für welche die zugehörigen Produkte \(U_iV_k\) gleich sind, so könnte die so sich ergebende Form sehr wohl für unbestimmte \(v_i\) ein Vielfaches von \(\mathfrak{E}\mathfrak{F}\) als gemeinsamen Teiler aller Koeffizienten enthalten. Zum Beweise des Fundamentalsatzes genügt es nun, zu zeigen, daß die Summe auf der rechten Seite von \Go{or-eq-1524-9}{(9)} für unbestimmte \(v_1\), \(\ldots\) \(v_m\) einen beliebig gegebenen Primteiler \(\mathfrak{p}\) genau so oft enthält, als das Divisorenprodukt \(\mathfrak{E}\mathfrak{F}\).

Es seien nun \(\mathfrak{E}\) und \(\mathfrak{F}\) bzw. durch \(\mathfrak{p}^{e}\) und \(\mathfrak{p}^{f}\), also \(\mathfrak{E}\mathfrak{F}\) durch \(\mathfrak{p}^{e+f}\) genau teilbar. Betrachtet man dann die Formen \(E\) und \(F\) in \Go{or-eq-1523-8}{(8)} bzw. modulo \(\mathfrak{p}^{e+1}\) und \(\mathfrak{p}^{f+1}\) und läßt in jeder von beiden von dem ersten Gliede anfangend alle diejenigen Glieder \(U_1\eta^{(1)}\), \(\ldots\) \(V_1\zeta^{(1)}\), \(\ldots\) fort, deren Koeffizienten durch \(\mathfrak{p}^{e+1}\) bzw. \(\mathfrak{p}^{f+1}\) teilbar sind, so ergeben sich die beiden Kongruenzen:
\[\EqKey{or-eq-1525-10}\begin{aligned} E&\equiv U_r\eta^{(r)}+U_{r+1}\eta^{(r+1)}+\cdots \ModB{\mon{\mathfrak{p}^{e+1}}} \\ F&\equiv V_s\zeta^{(s)}+V_{s+1}\zeta^{(s+1)}+\cdots \ModB{\mon{\mathfrak{p}^{f+1}}}. \end{aligned}\tag{10}\] \NFolio{HN08}{316}Hier sind also \(U_r\) und \(V_s\) diejenigen Produkte, deren Koeffizienten \(\eta^{(r)}\) und \(\zeta^{(s)}\) genau durch \(\mathfrak{p}^{e}\) bzw. \(\mathfrak{p}^{f}\) teilbar sind, und in denen \(U_r\) und \(V_s\) von höherer Ordnung sind als alle folgenden Produkte.

Multipliziert man nun die beiden Kongruenzen \Go{or-eq-1525-10}{(10)} und beachtet, daß alle Produkte, in denen auch nur ein fortgelassenes Glied vorkommt, mindestens durch \(\mathfrak{p}^{e+f+1}\) teilbar sind, so ergibt sich modulo \(\mathfrak{p}^{e+f+1}\) die Kongruenz:
\[EF\equiv U_rV_s\eta^{(r)}\zeta^{(s)}+U_rV_{s+1}\eta^{(r)}\zeta^{(s+1)}+\cdots \ModB{\mon{\mathfrak{p}^{e+f+1}}}.\]
Da aber hier das Anfangsglied \(\eta^{(r)}\zeta^{(s)}\) genau durch \(\mathfrak{p}^{e+f}\) teilbar ist, und da es sich außerdem nach dem soeben bewiesenen Satze \Go{or-eq-1523-8a}{(8a)} nicht gegen ein folgendes Glied fortheben kann, so ist gezeigt, daß das Formenprodukt \(EF\) diesen Primteiler \(\mathfrak{p}\), also auch jeden anderen, genau in der gleichen Potenz enthält, wie das Divisorenprodukt \(\mathfrak{E}\mathfrak{F}\); unser Satz ist also vollständig bewiesen.

Die für die Divisoren gegebenen Definitionen können nun ohne weiteres auf die ihnen gleichen Formen übertragen werden. Speziell nenne ich eine Form \Sp{primitiv}, wenn ihr Teiler gleich Eins ist, sie heißt \Sp{eine Primform}, wenn ihr Teiler ein Primdivisor ist; unter einer \Sp{ganzen Form} verstehe ich eine solche, deren Teiler ein ganzer Divisor ist, auch wenn sie als Funktion der Unbestimmten \(v_1\), \(\ldots\) \(v_m\) betrachtet nicht ganz sein sollte. Eine Form heißt durch eine andere \Sp{teilbar}, wenn der Divisor der ersten ein Vielfaches des Divisors der zweiten ist. Endlich ist jede ganze Form gleich dem Produkte einer endlichen Anzahl von Primformen, und diese Zerlegung ist eine eindeutige.

\Head{\SecKey{B11-s4}\HeadMark{B11-h1528}{§ 4. Die Darstellung aller Divisoren durch zweigliedrige Formen}§ 4. Die Darstellung aller Divisoren durch zweigliedrige Formen.}
Die Primformen konnten wir nun in besonders einfacher Weise, nämlich als \Sp{zweigliedrige} Formen darstellen. Ist nämlich \(p\) eine beliebige Primzahl, \(\mathfrak{p}\) ein Primteiler von \(p\), und \(\pi\) eine zu \(\mathfrak{p}\) gehörige Primzahl, welche keinen der anderen Primteiler \(\mathfrak{p}'\) von \(p\) enthält, so ist ja
\[\EqKey{or-eq-1529-1}\mathfrak{p}=(p,\pi)=p+u\pi.\tag{1}\]
Ist speziell \(\gamma\) eine für \(\mathfrak{p}\Sic{203}\) reguläre algebraische Zahl, so konnten wir nach dem Satze \Go{or-eq-1495-12b}{(12b)} a. S. 303 \(\pi=\mathfrak{F}^{(0)}(\gamma)\), also
\[\EqKey{or-eq-1529-1a}\mathfrak{p}=(p,\mathfrak{F}^{(0)}(\gamma))=p+u\mathfrak{F}^{(0)}(\gamma)\tag{1a}\]
setzen. Endlich läßt sich nach dem Theoreme \Go{or-eq-1531-4}{(4)} a. S. 312 auch jede positive Primteilerpotenz als zweigliedrige Form darstellen, denn aus \Go{or-eq-1529-1}{(1)} folgt ja:
\NFolio{HN08}{317}\[\mathfrak{p}^{r}=(p^{r},\pi^{r})=p^{r}+u\pi^{r}.\tag{1b}\]
Nach dem am Schlusse des vorigen Paragraphen bewiesenen allgemeinen Satze kann somit jeder ganze Divisor folgendermaßen dargestellt werden:
\[\mathfrak{D}=\prod_{(\mathfrak{p})}\mathfrak{p}_i^{r_i}=\prod\left(p_i^{r_i},\pi_i^{r_i}\right)=\prod\left(p_i^{r_i}+u_i\pi_i^{r_i}\right)\tag{2}\]
wo \(p_i\) jedesmal die zu dem betreffenden Primteiler \(\mathfrak{p}_i\) gehörige reelle Primzahl bedeutet.

Ich zeigte soeben, daß sich alle Primteilerpotenzen \(\mathfrak{p}^{r}\) als die größten gemeinsamen Teiler von nur zwei Zahlen des Körpers oder auch als zweigliedrige Linearformen darstellen lassen. Man wird dadurch zu dem Wunsche veranlaßt, zu untersuchen, ob nicht vielleicht alle ganzen und gebrochenen Teiler \(\mathfrak{D}\) in der einfachen Form:
\[\mathfrak{D}=(\alpha,\beta)=\alpha+\beta u\tag{3}\]
als größte gemeinsame Teiler von nur zwei Zahlen des Körpers oder als zweigliedrige Linearformen dargestellt werden können. Dies ist nun in der Tat der Fall; die Richtigkeit dieser Behauptung ergibt sich sofort aus dem folgenden Fundamentaltheoreme, welches mit voller Deutlichkeit erkennen läßt, daß die algebraischen Primteiler eines Körpers \(K(\alpha)\) zu den Zahlen dieses Körpers in genau derselben Beziehung stehen, wie die reellen Primzahlen zu den rationalen Zahlen des Körpers \(K(1)\):

Die Primteiler eines Körpers \(K(\alpha)\) sind in der Weise unabhängig voneinander, daß man stets eine Zahl dieser\Sic{204} Körpers finden kann, welche für den Bereich von beliebig gewählten Primteilern
\[\EqKey{or-eq-1531-4}\mathfrak{p},\mathfrak{q},\mathfrak{r},\ldots\mathfrak{s}\tag{4}\]
beliebig vorgegebene Entwicklungen bis zu Gliedern beliebig hoher Ordnung hat, während sie sich für den Bereich aller übrigen Primteiler regulär verhält.

\noindent Ich kann diesen wichtigen und höchst allgemeinen Satz leicht auf den folgenden speziellen Fall desselben reduzieren, welcher seinerseits wieder eine unmittelbare Folge aus dem auf S. 280 Mitte bewiesenen Theoreme ist.

\LineKey{or-eq-1533-4a}\Go{or-eq-1533-4a}{(4a)} Es seien \(p\), \(q\), \(r\), \(\ldots\) \(s\) beliebige rationale Primzahlen, und \(M\) eine beliebig groß gegebene positive Zahl. Dann kann man stets eine algebraische Zahl \(\mathrm{T}\) finden, deren \(n\) konjugierte Wurzeln für den Bereich von \(p\) modulo \(p^{M}\) beliebig vorgegebene Werte haben, welche ferner durch \((qr\ldots s)^{M}\) teilbar ist, und sich sonst überall regulär verhält.

\NFolio{HN08}{318}Dieser Satz ist leicht zu beweisen: Ich zeigte auf S. 280 Mitte, das\Sic{205} man eine algebraische Zahl \(\mathrm{T}_0\) finden kann, deren \(n\) konjugierte Entwicklungen für den Bereich von \(p\) bis zu Gliedern beliebig hoher Ordnung beliebig vorgegebene Werte haben, welche also der ersten der für \(\mathrm{T}\) aufgestellten Forderung\Sic{206} genügt. Die dort in \Go{or-eq-1483-2a}{(2a)} gefundene Zahl
\[u_1^{(k)}\gamma^{(1)}+u_2^{(k)}\gamma^{(2)}+\cdots+u_n^{(k)}\gamma^{(n)}\]
verhält sich außerdem an allen nicht zu \(p\) gehörigen Stellen regulär, da die Zahlen \(\gamma^{(i)}\) algebraisch ganz sind, und die rationalen Zahlen \(u_i^{(k)}\) höchstens den Nenner \(p\) besitzen. Soll diese Zahl nun außerdem durch \((qr\ldots s)^{M}\) teilbar werden, so bestimme man, was ja stets möglich ist, eine ganze reelle rationale Zahl \(P_0\) so, daß
\[P_0(qr\ldots s)^{M}\equiv 1\quad (\text{und }p^{M})\Sic{207}\]
ist, daß also das links stehende Produkt für jede der Potenzen \(q^{M}\), \(\ldots\) \(s^{M}\) als Modul kongruent Null, aber modulo \(p^{M}\) kongruent Eins ist. Dann genügt die algebraische Zahl
\[\mathrm{T}=P_0(qr\ldots s)^{M}\mathrm{T}_0\tag{5}\]
offenbar allen Anforderungen des Satzes \Go{or-eq-1533-4a}{(4a)}.

Um nun den allgemeinen Satz \Go{or-eq-1531-4}{(4)} zu beweisen nehme ich erstens an, die dort angegebenen Primteiler \(\mathfrak{p}\), \(\mathfrak{q}\), \(\mathfrak{r}\), \(\ldots\) \(\mathfrak{s}\) gehören zu den reellen Primzahlen \(p\), \(q\), \(r\), \(\ldots\) \(s\), wobei aber nicht ausgeschlossen sein soll, daß auch mehrere verschiedene Primteiler \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) zu derselben reellen Primzahl \(p\) gehören. Zweitens möge für den Bereich aller dieser Primteiler die Entwicklung höchstens bis zu den Gliedern \(M^{\text{ter}}\) Ordnung vorgeschrieben sein; für diejenigen unter den Primteilern \(\mathfrak{p}\), \(\mathfrak{q}\), \(\ldots\), für welche die Entwicklung nur bis zu Gliedern niedrigerer Ordnung gegeben sein sollte, mögen die fehlenden Glieder noch beliebig bestimmt werden, und ebenso denke ich mir für die zu den Primzahlen \(p\), \(q\), \(r\), \(\ldots\) \(s\) gehörigen Primteiler, welche nicht unter den Divisoren \(\mathfrak{p}\), \(\mathfrak{q}\), \(\ldots\) vorkommen, für welche also keine Entwicklung vorgeschrieben ist, irgend eine aber \Sp{reguläre} Entwicklung bis zu den Gliedern \(M^{\text{ter}}\) Ordnung gegeben.

Ich wähle nun eine algebraische Zahl \(\mathrm{T}\) in dem Körper \(K(\alpha)\) so aus, daß sie erstens für alle zu \(p\) gehörigen Primteiler die vorgeschriebenen Entwicklungen bis zu den Gliedern \(M^{\text{ter}}\) Ordnung hat, daß sie zweitens durch das Produkt \((qr\ldots s)^{M}\) teilbar wird, und daß sie drittens für den Bereich aller übrigen Primteiler regulär ist, dies ist nach dem Hilfssatze \Go{or-eq-1533-4a}{(4a)} stets möglich. Ebenso möge \(\mathrm{K}\) eine Zahl sein, welche zu der zweiten reellen Primzahl \(q\) und dem Produkt \NFolio{HN08}{319}\((pr\ldots s)^{M}\) die gleiche Beziehung hat, usw. und die algebraische Zahl \(\Sigma\) soll entsprechend der letzten Primzahl \(s\) zugeordnet sein.

Dann erkennt man ohne weiteres, daß die aus ihnen zusammengesetzte Zahl:
\[\beta=\mathrm{T}+\mathrm{K}+\cdots+\Sigma\tag{6}\]
allen Anforderungen unseres Satzes genügt; ist nämlich \(\mathfrak{p}\) irgend einer der Primteiler unserer Reihe, so ist ja
\[\beta\equiv\mathrm{T}\quad \ModB{\mon{\mathfrak{p}^{M}}}\]
und \(\mathrm{T}\) besitzt die für den Bereich von \(\mathfrak{p}\) vorgeschriebene Entwicklung bis zu den Gliedern \(M^{\text{ter}}\) Ordnung.

Im nächsten Abschnitte werde ich einige wichtige Anwendungen dieses Satzes geben. Hier will ich ihn nur benutzen, um mit seiner Hilfe die am Anfang dieses Paragraphen aufgestellte Behauptung und zwar in der folgenden wesentlich schärferen Form zu beweisen:

Jeder ganze oder gebrochene Divisor \(\mathfrak{D}\) des Körpers \(K(\alpha)\) ist stets in der Form:
\[\mathfrak{D}=(\beta,\gamma)=\beta+u\gamma,\tag{7}\]
d. h. als größter gemeinsamer Teiler von nur zwei algebraischen durch \(\mathfrak{D}\) teilbaren Zahlen darstellbar, und zwar kann die eine von ihnen unter den Vielfachen von \(\mathfrak{D}\) ganz beliebig ausgewählt werden.

\noindent In der Tat ist
\[\beta=\mathfrak{D}\mathfrak{G}\tag{8}\]
eine beliebige durch \(\mathfrak{D}\) teilbare Zahl, also \(\mathfrak{G}\) ein ganzer Divisor, so braucht ja
\[\gamma=\mathfrak{D}\mathfrak{H}\tag{8a}\]
unter den Vielfachen von \(\mathfrak{D}\) nur so ausgewählt zu werden, daß der ganze Divisor \(\mathfrak{H}\) zu \(\mathfrak{G}\) teilerfremd ist; denn dann ist ja
\[(\beta,\gamma)=\mathfrak{D}(\mathfrak{G},\mathfrak{H})=\mathfrak{D}.\tag{8b}\]
Dieser Forderung kann aber nach dem soeben bewiesenen Satze stets genügt werden. Ist nämlich \(\mathfrak{p}\) irgend ein Primteiler des ganzen Divisors \(\mathfrak{G}\), welcher in \(\mathfrak{D}\) und \(\mathfrak{G}\) bzw. \(d\) und \(g\) Male enthalten ist, so ist die algebraische Zahl \(\gamma\) nur so zu wählen, daß sie genau durch \(\mathfrak{p}^{d}\) teilbar ist. Da nun der ganze Divisor \(\mathfrak{G}\) nur eine endliche Anzahl von Primteilern enthält, so ergeben sich für die zu bestimmende Zahl \(\gamma\) auch nur eine endliche Anzahl von solchen Bedingungen, denen nach dem erwähnten Satze stets genügt werden kann; unsere Behauptung ist also vollständig bewiesen.

\NFolio{HN08}{320}\Head{\SecKey{B11-s5}\HeadMark{B11-h1541}{§ 5. Untersuchung der Zahlen eines Ideales für einen Divisor dieses Ideales als Modul. Der Fermatsche Satz für ganze Divisoren}§ 5. Untersuchung der Zahlen eines Ideales für einen Divisor dieses Ideales als Modul. Der Fermatsche Satz für ganze Divisoren.}
Ich benutze jetzt den im vorigen Paragraphen bewiesenen Satz von der Unabhängigkeit der Primteiler eines Körpers, um die Multipla eines ganzen oder gebrochenen Divisors \(\mathfrak{D}\) oder die Zahlen eines Ideales \(\mathfrak{J}(\mathfrak{D})\) genauer auf ihre Teilbarkeit zu untersuchen. Die hier gefundenen Resultate sollen dann speziell auf die Vielfachen des Divisors \(\mathfrak{D}=1\), d. h. auf den Bereich der ganzen algebraischen Zahlen angewendet werden.

Es sei also \(\mathfrak{D}\) irgend ein Divisor des Körpers \(K(\alpha)\) und
\[\mathfrak{M}=\mathfrak{D}\mathfrak{G}\tag{1}\]
ein beliebiges Multiplum von \(\mathfrak{D}\), so daß \(\mathfrak{G}\) ein ganzer Divisor ist; dann kann und soll \(\mathfrak{M}\) als \Sp{ein Divisor des zu \(\mathfrak{D}\) gehörigen Ideales} \(\mathfrak{J}(\mathfrak{D})\) bezeichnet werden. Ich will nun die Zahlen des Bereiches \(\mathfrak{J}(\mathfrak{D})\) auf ihre Teilbarkeit durch \(\mathfrak{M}\) untersuchen und insbesondere ein vollständiges Restsystem für die Multipla von \(\mathfrak{D}\) modulo \(\mathfrak{M}\) bestimmen. Es sei nun \(\mathfrak{p}\) irgend ein Primteiler von der Ordnung \(e\) und vom Grade \(f\); \(p\) sei die zugehörige reelle Primzahl, und es mögen \(\mathfrak{p}^{d}\) und \(\mathfrak{p}^{m}\) die in \(\mathfrak{D}\) und \(\mathfrak{M}\) enthaltenen Potenzen von \(\mathfrak{p}\) sein. Da \(\mathfrak{M}\) ein Vielfaches von \(\mathfrak{D}\) ist, so muß \(m\geqq d\) sein.

Jede durch \(\mathfrak{D}\), also auch durch \(\mathfrak{p}^{d}\) teilbare Zahl von \(K(\alpha)\) ist dann für den Bereich von \(\mathfrak{p}\) gleich:
\[\EqKey{or-eq-1544-2}A_d\pi^{d}+A_{d+1}\pi^{d+1}+\cdots,\tag{2}\]
wo \(\pi\) eine zu \(\mathfrak{p}\) gehörige Primzahl ist, und jeder der Koeffizienten
\[A_i=\overset{(i)}{a}_0+\overset{(i)}{a}_1\eta+\cdots+\overset{(i)}{a}_{f-1}\eta^{f-1}\tag{2a}\]
eine modulo \(p\) reduzierte ganze Zahl des zu \(\mathfrak{p}\) gehörigen Koeffizientenkörpers bedeutet. Jeder dieser Koeffizienten kann also \(p^{f}=n(\mathfrak{p})\) verschiedene Werte annehmen. Umgekehrt kann man nach dem im vorigen Paragraphen bewiesenen Satze auch stets eine durch \(\mathfrak{D}\) teilbare algebraische Zahl des Körpers finden, welche bis zu Gliedern einer beliebig vorgeschriebenen Ordnung eine beliebig angenommene Entwicklung \Go{or-eq-1544-2}{(2)} für den Bereich von \(\mathfrak{p}\) besitzt.

Jede Zahl des Bereiches \(\mathfrak{J}(\mathfrak{D})\) ist nun modulo \(\mathfrak{p}^{m}\) betrachtet einer und nur einer der \(p^{f(m-d)}\) Zahlen:
\[A_d\pi^{d}+A_{d+1}\pi^{d+1}+\cdots+A_{m-1}\pi^{m-1}\tag{3}\]
kongruent, welche man erhält, wenn man jedem der \(m\Sic{208}\) Koeffizienten \(A_d\), \(A_{d+1}\), \(\ldots\) \(A_{m-1}\) unabhängig von den übrigen seine \(p^{f}\) modulo \(p\) inkongruenten Werte beilegt, und man kann auch stets \(p^{f(m-d)}\) Zahlen des Bereiches \(\mathfrak{J}(\mathfrak{D})\) finden, welche modulo \(\mathfrak{p}^{m}\) betrachtet gerade diesen \NFolio{HN08}{321}Zahlen kongruent sind; diese Zahlen bilden dann also ein vollständiges Restsystem für die Zahlen von \(\mathfrak{J}(\mathfrak{D})\) in Beziehung auf den Divisor \(\mathfrak{p}^{m}\), und ihre Anzahl \(\mathfrak{A}(\mathfrak{p}^{m})\) ist durch die Gleichung
\[\EqKey{or-eq-1545-4}\mathfrak{A}(\mathfrak{p}^{m})=p^{f(m-d)}=n\left(\frac{\mathfrak{p}^{m}}{\mathfrak{p}^{d}}\right)\tag{4}\]
bestimmt.

Es seien nun \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_r\) alle Primteiler, welche mindestens in einem der beiden Divisoren \(\mathfrak{D}\) und \(\mathfrak{M}\) wirklich vorkommen, \(p_1\), \(p_2\), \(\ldots\) \(p_r\) die zu ihnen gehörigen reellen Primzahlen, und es mögen:
\[\mathfrak{D}=\mathfrak{p}_1^{d_1}\mathfrak{p}_2^{d_2}\cdots\mathfrak{p}_r^{d_r},\quad \mathfrak{M}=\mathfrak{p}_1^{m_1}\mathfrak{p}_2^{m_2}\cdots\mathfrak{p}_r^{m_r}\tag{5}\]
die Zerlegungen von \(\mathfrak{D}\) und \(\mathfrak{M}\) sein. Dann ist allgemein die Anzahl aller modulo \(\mathfrak{p}_i^{m_i}\) inkongruenten Zahlen des Bereiches \(\mathfrak{J}(\mathfrak{D})\) gleich \(n\left(\frac{\mathfrak{p}_i^{m_i}}{\mathfrak{p}_i^{d_i}}\right)\), und man kann nach dem im vorigen Paragraphen bewiesenen Satze \Go{or-eq-1545-4}{(4)} a. S. 317 stets eine durch \(\mathfrak{D}\) teilbare Zahl finden, welche für jede der \(r\) Primzahlpotenzen \(\mathfrak{p}_i^{m_i}\) als Modul einer der \(n\left(\frac{\mathfrak{p}_i^{m_i}}{\mathfrak{p}_i^{d_i}}\right)\) Zahlen des vollständigen Restsystemes modulo \(\mathfrak{p}_i^{m_i}\) kongruent ist. Die so sich ergebenden Zahlen des Bereiches \(\mathfrak{J}(\mathfrak{D})\), deren Anzahl offenbar gleich \(\mathfrak{A}\left(\mathfrak{p}_1^{m_1}\right)\ldots\mathfrak{A}\left(\mathfrak{p}_r^{m_r}\right)\) ist, bilden dann ein vollständiges Restsystem für die Multipla von \(\mathfrak{D}\) modulo \(\mathfrak{M}\), denn sie sind erstens alle durch \(\mathfrak{D}\) teilbar, zweitens sind sie modulo \(\mathfrak{M}\) inkongruent, da ja je zwei unter ihnen mindestens für einen Divisor \(\mathfrak{p}_i^{m_i}\) als Modul verschiedene Entwicklungen haben, und drittens ist jede durch \(\mathfrak{D}\) teilbare Zahl \(\beta\) einer Zahl dieses Systemes modulo \(\mathfrak{M}\) kongruent, denn es gibt unter jenen Zahlen eine einzige, welche zu \(\beta\) für jede der \(r\) Primzahlpotenzen \(\mathfrak{p}_i^{m_i}\) also auch für ihr Produkt \(\mathfrak{M}\) kongruent ist. Nach \Go{or-eq-1545-4}{(4)} ist also diese Anzahl der modulo \(\mathfrak{M}\) inkongruenten Multipla von \(\mathfrak{D}\) gleich:
\[\mathfrak{A}\left(\mathfrak{p}_1^{m_1}\right)\cdots\mathfrak{A}\left(\mathfrak{p}_r^{m_r}\right)=n\left(\frac{\mathfrak{p}_1^{m_1}\mathfrak{p}_2^{m_2}\cdots\mathfrak{p}_r^{m_r}}{\mathfrak{p}_1^{d_1}\mathfrak{p}_2^{d_2}\cdots\mathfrak{p}_r^{d_r}}\right)=n\left(\frac{\mathfrak{M}}{\mathfrak{D}}\right)=n(\mathfrak{G}).\tag{6}\]
Die Norm braucht hier nur über alle Primteiler des ganzen Divisors \(\mathfrak{G}\), d. h. über diejenigen erstreckt zu werden, welche öfter in \(\mathfrak{M}\) als in \(\mathfrak{D}\) enthalten sind. Diese Anzahl ist somit allein von dem Quotienten \(\frac{\mathfrak{M}}{\mathfrak{D}}\) abhängig, bleibt also ungeändert, wenn \(\mathfrak{M}\) und \(\mathfrak{D}\) beide mit demselben Divisor multipliziert werden. Dieses letzte Resultat kann auch leicht \NFolio{HN08}{322}direkt verifiziert werden, was dem Leser überlassen bleiben möge. Es ergibt sich also jetzt der Satz:

(7) Ist \(\mathfrak{D}\) ein beliebiger ganzer oder gebrochener Divisor von \(K(\alpha)\) und \(\mathfrak{M}=\mathfrak{D}\mathfrak{G}\) irgend ein Vielfaches von \(\mathfrak{D}\), ist also \(\mathfrak{M}\) ein Divisor des zu \(\mathfrak{D}\) gehörigen Ideales \(\mathfrak{J}(\mathfrak{D})\), so ist die Anzahl aller modulo \(\mathfrak{M}\) inkongruenten Multipla von \(\mathfrak{D}\) stets gleich der Norm des Quotienten \(\frac{\mathfrak{M}}{\mathfrak{D}}=\mathfrak{G}\).

Ist speziell \(\mathfrak{D}=1\), ist also der Bereich der Multipla von \(\mathfrak{D}\) das Gebiet der ganzen algebraischen Zahlen, so muß \(\mathfrak{M}=\mathfrak{G}\mathfrak{D}=\mathfrak{G}\) irgend ein \Sp{ganzer} Divisor sein. Dann ergibt sich also die Folgerung:

(7a) Ist \(\mathfrak{M}\) irgend ein ganzer Divisor von \(K(\alpha)\), so ist die Anzahl aller modulo \(\mathfrak{M}\) inkongruenten ganzen algebraischen Zahlen gleich der Norm dieses Divisors.

Es sei wieder \(\mathfrak{D}\) ein beliebiger Divisor, und
\[\mathfrak{M}=\mathfrak{D}\mathfrak{G}\tag{8}\]
irgend ein anderer Divisor, welcher ein Vielfaches von \(\mathfrak{D}\) ist, also ein Divisor des Ideals \(\mathfrak{J}(\mathfrak{D})\). Jede algebraische Zahl
\[\beta=\mathfrak{D}\mathfrak{B},\tag{8a}\]
welche dem Ideale \(\mathfrak{J}(\mathfrak{D})\) angehört, hat dann mit \(\mathfrak{M}\) den gemeinsamen Teiler \(\mathfrak{D}\), weil:
\[(\mathfrak{M},\beta)=\mathfrak{D}(\mathfrak{G},\mathfrak{B})\tag{8b}\]
ist, und \(\mathfrak{G}\) und \(\mathfrak{B}\) ganze Divisoren sind. Dann und nur dann ist \(\mathfrak{D}\) der \Sp{größte} gemeinsame Teiler von \(\mathfrak{M}\) und \(\beta\), wenn \(\mathfrak{B}\) zu \(\mathfrak{G}\) teilerfremd ist, wenn also \(\beta\) jeden in \(\mathfrak{G}\) enthaltenen Primteiler genau so oft enthält als er in \(\mathfrak{D}\) vorkommt.

Ich stelle mir jetzt die Aufgabe, ein vollständiges System aller modulo \(\mathfrak{M}\) inkongruenten Zahlen des Bereiches \(\mathfrak{J}(\mathfrak{D})\) zu bestimmen, welche mit \(\mathfrak{M}\) den größten gemeinsamen Teiler \(\mathfrak{D}\) besitzen. Ein solches System finde ich nach der soeben gemachten Bemerkung, wenn ich aus dem vollständigen Restsysteme modulo \(\mathfrak{M}\) alle diejenigen Zahlen fortlasse, welche auch nur einen der in \(\mathfrak{G}\) enthaltenen Primfaktoren öfter enthalten als er in \(\mathfrak{D}\) vorkommt.

Es sei nun \(\beta\) eine der \(n(\mathfrak{G})\) modulo \(\mathfrak{M}\) inkongruenten Multipla von \(\mathfrak{D}\). Ist dann wieder \(\mathfrak{p}\) einer der in \(\mathfrak{G}\) enthaltenen Primteiler, welcher \(d\) Male in \(\mathfrak{D}\) und \(m\) Male in \(\mathfrak{M}\) enthalten ist, so besteht modulo \(\mathfrak{p}^{m}\) eine Kongruenz von der Form:
\[\EqKey{or-eq-1552-9}\beta\equiv A_d\pi^{d}+A_{d+1}\pi^{d+1}+\cdots+A_{m-1}\pi^{m-1}\quad \ModB{\mon{\mathfrak{p}^{m}}},\tag{9}\]
und \(\beta\) ist dann und nur dann genau durch \(\mathfrak{p}^{d}\) teilbar, wenn \(A_d\gtrless 0\) ist, während alle folgenden Koeffizienten ganz beliebig angenommen \NFolio{HN08}{323}werden können. Von den \(p^{f(m-d)}\) modulo \(\mathfrak{p}^{m}\) inkongruenten Zahlen \Go{or-eq-1552-9}{(9)} sind somit alle und nur die \(p^{f(m-d-1)}\) Zahlen:
\[A_{d+1}\pi^{d+1}+\cdots+A_{m-1}\pi^{m-1}\]
fortzulassen, in denen \(A_d=0\) ist, und es bleiben:
\[p^{f(m-d)}\left(1-\frac{1}{p^{f}}\right)=n\left(\frac{\mathfrak{p}^{m}}{\mathfrak{p}^{d}}\right)\left(1-\frac{1}{n(\mathfrak{p})}\right)\tag{10}\]
modulo \(\mathfrak{p}^{m}\) inkongruente Zahlen übrig, welche genau durch \(\mathfrak{p}^{d}\) teilbar sind.

Aus der ganzen Reihe der \(n(\mathfrak{G})\) modulo \(\mathfrak{M}\) inkongruenten Vielfachen von \(\beta\Sic{209}\) sind also nur diejenigen beizubehalten, deren Entwicklungen für den Bereich \Sp{aller} in \(\mathfrak{G}=\frac{\mathfrak{M}}{\mathfrak{D}}\) enthaltenen Primteiler \(\mathfrak{p}\) mit der niedrigsten Potenz \(\pi^{d}\) der zugehörigen Primzahl beginnen. Es bleiben dann alle und nur die Zahlen übrig, welche für jede der Divisorenpotenzen \(\mathfrak{p}^{m}\) als Modul je einer beliebigen unter den vorher charakterisierten Entwicklungen kongruent sind. Also ist die Gesamtanzahl \(\varphi(\mathfrak{M},\mathfrak{D})\) aller Vielfachen von \(\mathfrak{D}\), welche mit \(\mathfrak{M}\) den größten gemeinsamen Teiler \(\mathfrak{D}\) haben, durch die folgende Gleichung bestimmt:
\[\varphi(\mathfrak{M},\mathfrak{D})=\prod_{\mathfrak{p}\left|\frac{\mathfrak{M}}{\mathfrak{D}}\right.}n\left(\frac{\mathfrak{p}^{m}}{\mathfrak{p}^{d}}\right)\left(1-\frac{1}{n(\mathfrak{p})}\right)=n\left(\frac{\mathfrak{M}}{\mathfrak{D}}\right)\cdot\prod_{\mathfrak{p}\left|\frac{\mathfrak{M}}{\mathfrak{D}}\right.}\left(1-\frac{1}{n(\mathfrak{p})}\right),\tag{11}\]
wo sich das Produkt auf alle verschiedenen Primteiler von \(\frac{\mathfrak{M}}{\mathfrak{D}}=\mathfrak{G}\) bezieht. Auch hier ist diese Anzahl allein von dem Quotienten \(\frac{\mathfrak{M}}{\mathfrak{D}}=\mathfrak{G}\) abhängig.

Der wichtigste spezielle Fall ist wieder der, daß \(\mathfrak{D}=1\), daß also \(\mathfrak{M}=\mathfrak{G}\) ein beliebiger ganzer Divisor ist. Alsdann gibt \(\varphi(\mathfrak{G},1)=\varphi(\mathfrak{G})\) die Anzahl aller modulo \(\mathfrak{G}\) inkongruenten ganzen algebraischen Zahlen, welche zu dem ganzen Divisor \(\mathfrak{G}\) teilerfremd sind. Diese Anzahl ist mithin die genaue Verallgemeinerung der Eulerschen arithmetischen Funktion \(\varphi(m)\). Wir erhalten also den Satz:

Die Anzahl aller modulo \(\mathfrak{G}\) inkongruenten und zu \(\mathfrak{G}\) teilerfremden ganzen Zahlen des Körpers \(K(\alpha)\) ist gleich
\[\EqKey{or-eq-1555-11a}\varphi(\mathfrak{G})=n(\mathfrak{G})\prod_{\mathfrak{p}|\mathfrak{G}}\left(1-\frac{1}{n(\mathfrak{p})}\right),\tag{11a}\]
wenn \(\mathfrak{G}\) ein beliebiger ganzer Divisor ist.

Dieser Satz ergibt eine einfache Verallgemeinerung der Darstellung der arithmetischen Funktion
\[\varphi(g)=g\prod_{p|g}\left(1-\frac{1}{p}\right),\tag{11b}\] \NFolio{HN08}{324}wenn \(g\) eine ganze rationale Zahl ist, und sie besitzt genau dieselben Eigenschaften wie jene. Ist speziell \(\mathfrak{G}=\mathfrak{p}^{g}\) die Potenz eines einzigen Primteilers, so ist
\[\EqKey{or-eq-1556-12}\varphi(\mathfrak{p}^{g})=n(\mathfrak{p})^{g}-n(\mathfrak{p})^{g-1}.\tag{12}\]
Ist ferner \(\mathfrak{G}=\mathfrak{A}\cdot\mathfrak{B}\) das Produkt von zwei teilerfremden ganzen Divisoren, so folgt ebenfalls aus der allgemeinen Darstellung \Go{or-eq-1555-11a}{(11a)} von \(\varphi(\mathfrak{G})\), daß stets:
\[\EqKey{or-eq-1556-12a}\varphi(\mathfrak{A}\mathfrak{B})=\varphi(\mathfrak{A})\varphi(\mathfrak{B})\tag{12a}\]
ist. Eine unmittelbare Konsequenz dieser beiden Sätze ist das folgende allgemeine Theorem:

Ist \(\mathfrak{G}\) ein beliebiger ganzer Divisor, so besteht immer die Gleichung:
\[\EqKey{or-eq-1557-13}\sum_{\mathfrak{D}|\mathfrak{G}}\varphi(\mathfrak{D})=n(\mathfrak{G}),\tag{13}\]
wenn \(\mathfrak{D}\) alle ganzen Divisoren von \(\mathfrak{G}\) durchläuft.

\noindent Ist nämlich zunächst \(\mathfrak{G}=\mathfrak{p}^{g}\) eine Primdivisorpotenz, so ist die obige Gleichung richtig, denn aus \Go{or-eq-1556-12}{(12)} folgt ja:
\[\EqKey{or-eq-1558-14}P=\sum_{\mathfrak{D}|\mathfrak{p}^{g}}\varphi(\mathfrak{D})=\sum_{i=0}^{g}\varphi(\mathfrak{p}^{i})=1+\sum_{i=1}^{g}(n(\mathfrak{p}^{i})-n(\mathfrak{p}^{i-1}))=n(\mathfrak{p}^{g}),\tag{14}\]
w. z. b. w.

Um denselben Satz für einen beliebigen zusammengesetzten Divisor:
\[\mathfrak{G}=\mathfrak{p}^{g}\mathfrak{q}^{h}\cdots\mathfrak{r}^{k}\tag{15}\]
zu beweisen, bilde ich das folgende Produkt:
\[\begin{gathered} PQ\cdots R=(\varphi(1)+\varphi(\mathfrak{p})+\cdots+\varphi(\mathfrak{p}^{g}))(\varphi(1)+\varphi(\mathfrak{q})+\cdots+\varphi(\mathfrak{q}^{h}))\cdots \\ (\varphi(1)+\varphi(\mathfrak{r})+\cdots+\varphi(\mathfrak{r}^{k})). \end{gathered}\tag{16}\]
Die Faktoren \(P\), \(Q\), \(\ldots\) \(R\) der rechten Seite sind nach \Go{or-eq-1558-14}{(14)} bzw. gleich \(n(\mathfrak{p}^{g})\), \(n(\mathfrak{q}^{h})\), \(\ldots\) \(n(\mathfrak{r}^{k})\), der Wert ihres Produktes ist also gleich \(n(\mathfrak{G})\). Multipliziert man dagegen die rechte Seite aus und beachtet, daß dann jedes der Produkte:
\[\varphi(\mathfrak{p}^{g_0})\varphi(\mathfrak{q}^{h_0})\ldots\varphi(\mathfrak{r}^{k_0})\quad \begin{pmatrix} g_0=0,1,\cdots g \\ h_0=0,1,\cdots h \\ \hdotsfor{1} \\ k_0=0,1,\cdots k \end{pmatrix}\]
nach dem Satze \Go{or-eq-1556-12a}{(12a)} in der Form
\[\varphi(\mathfrak{p}^{g_0}\mathfrak{q}^{h_0}\cdots\mathfrak{r}^{k_0})=\varphi(\mathfrak{D})\]
geschrieben werden kann, wenn \(\mathfrak{D}\) alle Teiler von \(\mathfrak{G}\) durchläuft, so ist jenes Produkt auch gleich \(\sum\limits_{\mathfrak{D}|\mathfrak{G}}\varphi(\mathfrak{D})\). Damit ist die Richtigkeit der Gleichung \Go{or-eq-1557-13}{(13)} bewiesen.

\NFolio{HN08}{325}Zum Abschluß dieser Untersuchungen beweise ich noch den sog. \Sp{Fermatschen Satz} für die ganzen Zahlen von \(K(\alpha)\) in bezug auf einen beliebigen ganzen Divisor \(\mathfrak{G}\). Es sei
\[\EqKey{or-eq-1560-17}\beta_1,\beta_2,\ldots\beta_{\varphi(\mathfrak{G})}\tag{17}\]
ein vollständiges Restsystem\Sic{210} in bezug auf den Divisor \(\mathfrak{G}\), und \(\beta\) eine beliebige aber zu \(\mathfrak{G}\) teilerfremde ganze Zahl. Dann leuchtet ein, daß die \(\varphi(\mathfrak{G})\) Produkte:
\[\EqKey{or-eq-1560-17a}\beta\beta_1,\beta\beta_2,\ldots\beta\beta_{\varphi(\mathfrak{G})}\tag{17a}\]
sämtlich modulo \(\mathfrak{G}\) inkongruent sind, und ferner, daß dieselben wieder relative Primzahlen zu \(\mathfrak{G}\) sind; es wird daher jedes dieser Produkte einem und nur einem Gliede der Reihe \Go{or-eq-1560-17}{(17)} kongruent sein. Das Produkt aller Zahlen \Go{or-eq-1560-17a}{(17a)} ist also dem der Zahlen \Go{or-eq-1560-17}{(17)} modulo \(\mathfrak{G}\) kongruent, d. h. es ist:
\[\beta^{\varphi(\mathfrak{G})}(\beta_1\cdots\beta_{\varphi(\mathfrak{G})})\equiv(\beta_1\cdots\beta_{\varphi(\mathfrak{G})})\quad \ModB{\mon{\mathfrak{G}}},\]
und da das links und rechts stehende Produkt zu \(\mathfrak{G}\) teilerfremd ist, so ergibt sich die Kongruenz:
\[\beta^{\varphi(\mathfrak{G})}\equiv 1\quad \ModB{\mon{\mathfrak{G}}},\tag{18}\]
welche den verallgemeinerten Fermatschen Satz im Gebiete der ganzen algebraischen Zahlen ausspricht.

\selectlanguage{german}\frenchspacing
\UnitStart{B12}{CHAPTER 12}{Größe und Bereich einer Primzahl}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~326--346}
\PaperTitle{\NFolio{HN08}{326}Zwölftes Kapitel.\NL Die Darstellung der algebraischen Zahlen ihrer Größe nach und für den Bereich einer Primzahl.}
\Head{\SecKey{B12-s1}\HeadMark{B12-h1561}{§ 1. Untersuchung der p-adischen algebraischen Zahlen eines Körpers in bezug auf ihre Größe}§ 1. Untersuchung der \(p\)-adischen algebraischen Zahlen eines Körpers in bezug auf ihre Größe.}
Im § 5 des zweiten Kapitels zeigte ich bereits, daß man jede rationale Zahl \(B\) so in eine konvergente nach ganzen Potenzen von \(p\) fortschreitende Reihe:
\[B=\sum b_ip^{i}\]
mit gewöhnlichen rationalen Zahlkoeffizienten entwickeln kann, daß sie sowohl ihrer Größe nach, als auch für den Bereich von \(p\) gegen den Grenzwert \(B\) konvergiert, daß sich also ihre Näherungswerte
\[B^{(k)}=b_0+b_1p+\cdots+b_kp^{k}\quad (k=0,1,\ldots)\]
mit wachsendem \(k\) der Größe nach und für den Bereich von \(p\) um beliebig wenig von \(B\) unterscheiden. Dann ergab sich a. S. 46, daß eine beliebige rationale Gleichung:
\[\varphi(x,y,\cdots z)=0\]
mit rationalen Zahlkoeffizienten dann und nur dann durch die \(p\)-adischen Entwicklungen der rationalen Zahlen
\[x=B, y=C,\cdots z=D\]
ihrer Größe nach mit jeder vorgegebenen Genauigkeit erfüllt wird, wenn sie für den Bereich von \(p\) besteht und umgekehrt.

Ebenso zeigte ich im § 8 des vierten Kapitels, daß auch die Wurzeln einer algebraischen Gleichung \(f(x)=0\) sowohl ihrer Größe nach, als auch für den Bereich von \(p\) durch \Sp{rationale} \(p\)-adische Zahlen dargestellt werden können, aber nur unter der Voraussetzung, daß diese Gleichung wenigstens eine \Sp{rationale} \(p\)-adische Wurzel \NFolio{HN08}{327}besitzt. Als Beispiel betrachtete ich a. S. 91 \Go{or-eq-1566-4}{(4)} die Kreisteilungsgleichung des \((p-1)^{\text{ten}}\) Grades:
\[x^{p-1}-1=0,\]
welche ja für den Bereich von \(p\) genau \(p-1\) rationale \(p\)-adische Wurzeln
\[1,\omega,\omega^{2},\cdots\omega^{p-2}\]
besitzt, und zeigte, daß sie alle stets so in \Sp{konvergente} \(p\)-adische Reihen entwickelt werden können, daß jede zwischen ihnen der Größe nach bestehende rationale Gleichung mit rationalen Koeffizienten auch für den Bereich von \(p\) erfüllt ist, und umgekehrt.

Ich will nun den schon am Schlusse des vierten Kapitels in Aussicht gestellten Fundamentalsatz beweisen, daß man überhaupt alle algebraischen Zahlen für den Bereich einer beliebigen Primzahl \(p\) so in konvergente \(p\)-adische Reihen entwickeln kann, daß jede zwischen ihnen der Größe nach bestehende rationale Gleichung mit rationalen Koeffizienten auch für den Bereich von \(p\) erfüllt ist und umgekehrt. Ich weise dies zuerst für die algebraischen Zahlen eines und desselben Körpers nach.

Es sei \(K(\alpha)\) ein beliebiger durch eine algebraische Zahl \(\alpha\) konstituierter Körper \(n^{\text{ter}}\) Ordnung, und
\[\EqKey{or-eq-1565-1}F(x)=x^{n}+b_1x^{n-1}+\cdots+b_n=0\tag{1}\]
die ihn definierende Grundgleichung. Ist dann \(p\) eine beliebige reelle Primzahl, \(\mathfrak{p}\) einer ihrer Primteiler innerhalb \(K(\alpha)\), dessen Ordnung gleich \(e\) und dessen Grad gleich \(f\) ist, und bedeutet ferner
\[1,\varepsilon,\ldots\varepsilon^{f-1},\pi,\pi\varepsilon,\ldots\pi\varepsilon^{f-1},\ldots\pi^{e-1},\pi^{e-1}\varepsilon,\ldots\pi^{e-1}\varepsilon^{f-1}\tag{2}\]
ein Fundamentalsystem jenes Körpers für den Bereich von \(\mathfrak{p}\), so ist jede Zahl von \(K(\alpha)\), speziell also auch die Grundzahl \(\alpha\) selbst für den Bereich von \(\mathfrak{p}\) auf eine einzige Art in der Form:
\[\EqKey{or-eq-1565-3}\alpha=\sum_{i=0}^{f-1}\sum_{k=0}^{e-1}c_{ik}\varepsilon^{i}\pi^{k}\quad (\mathfrak{p})\tag{3}\]
darstellbar, wo die \(c_{ik}\) für den Bereich von \(p\) eindeutig bestimmte rationale \(p\)-adische Zahlen bedeuten.

Ich bezeichne nun durch denselben Buchstaben \(\alpha\) der Größe nach eine beliebige aber ein für alle Male fest bestimmte unter den \(n\) reellen oder komplexen Wurzeln derselben Grundgleichung \Go{or-eq-1565-1}{(1)} und will nun die \(ef\) \(p\)-adischen Reihen \(c_{ik}\) so bestimmen, daß sie auch der Größe nach unbedingt konvergieren, und daß:
\NFolio{HN08}{328}\[\EqKey{or-eq-1566-4}\alpha=\sum_{i=0}^{f-1}\sum_{k=0}^{e-1}c_{ik}\varepsilon^{i}\pi^{k}\tag{4}\]
ist. Dieser Forderung kann stets und zwar auf mannigfache aber nur formal verschiedene Weisen genügt werden, denn ich hatte ja a. S. 44 Mitte gezeigt, daß man die Koeffizienten einer \(p\)-adischen Reihe als komplexe Zahlen mit rationalen modulo \(p\) ganzen Koeffizienten stets so bestimmen kann, daß diese Reihe ihrer Größe nach gegen eine beliebig gegebene reelle oder komplexe Zahl, und für den Bereich von \(p\) gegen eine willkürlich angenommene \(p\)-adische Zahl konvergiert.

Am einfachsten können wir hier unser Ziel erreichen, wenn wir über die \(ef\) Koeffizienten \(c_{00}\), \(c_{01}\), \(c_{10}\), \(\ldots\) \(c_{f-1,e-1}\) so verfügen, daß der erste \(c_{00}\) der Größe nach gleich der Gleichungswurzel \(\alpha\) wird, während die \(ef-1\) übrigen ihrer Größe nach alle gegen Null konvergieren. Für den Bereich von \(p\) dagegen sollen die \(ef\) Zahlen \(c_{ik}\) die durch die Gleichung \Go{or-eq-1565-3}{(3)} eindeutig bestimmten Werte haben. Sind die Koeffizienten \(c_{ik}\) in dieser Weise bestimmt, so ist sowohl der Größe nach, als auch für den Bereich von \(p\)
\[\EqKey{or-eq-1567-5}\sum_{i}\sum_{k}c_{ik}\varepsilon^{i}\pi^{k}=\alpha,\tag{5}\]
wenn \(\alpha\) eine beliebige unter den \(n\) Wurzeln bedeutet, welche die Grundgleichung der Größe nach bzw. für den Bereich von \(p\) besitzt. Die so bestimmte Reihe soll \Sp{die \(p\)-adische Darstellung der algebraischen Zahl} \(\alpha\) genannt werden. Es ist klar, daß die Größenbestimmung für die \(ef\) Koeffizienten \(c_{ik}\) mannigfach variiert werden kann; jedesmal aber erhält man eine \(p\)-adische Darstellung der Zahl \(\alpha\), welche sowohl der Größe nach als auch für den Bereich von \(p\) mit der soeben angegebenen übereinstimmt.

Substituiert man nun in \Go{or-eq-1567-5}{(5)} für die Koeffizienten \(c_{ik}\) die \(p\)-adischen Reihen und ordnet dann die Reihe nach Potenzen von \(p\) und von \(\pi\), so ergibt sich für \(\alpha\) eine Darstellung:
\[\EqKey{or-eq-1568-5a}\alpha=\sum_{k=0}^{e-1}\sum_{l=0}^{\infty}A_{kl}(\varepsilon,i)\pi^{k}p^{l},\tag{5a}\]
in welcher die Koeffizienten \(A_{kl}(\varepsilon,i)\) modulo \(p\) ganze Zahlen des Koeffizientenkörpers \(K(\varepsilon)\) mit reellen oder komplexen Koeffizienten sind. So ergibt sich also zunächst eine sowohl der Größe nach als auch für den Bereich von \(p\) unbedingt konvergente Reihe, welche nach ganzen Potenzen der Primzahl \(p\) \Sp{und} der algebraischen Zahl \(\pi\sim p^{\frac{1}{e}}\) \NFolio{HN08}{329}fortschreitet. Es ist nun leicht aus dieser Reihe für \(\alpha\) eine andere herzuleiten, welche nach ganzen Potenzen von \(\pi\) \Sp{allein} fortschreitet.

Genügt nämlich zunächst \(\pi\) einer \Sp{reinen} Gleichung \(e^{\text{ten}}\) Grades
\[\pi^{e}-pC_e(\varepsilon)=0,\tag{6}\]
in welcher \(C_e(\varepsilon)\) eine gewöhnliche ganze Zahl von \(K(\varepsilon)\), aber eine Einheit modulo \(p\) ist, so folgt ja aus ihr
\[p^{l}=\frac{\pi^{le}}{(C_e(\varepsilon))^{l}}\quad (l=0,1,2,\ldots),\tag{6a}\]
und die Substitution dieser Werte in \Go{or-eq-1567-5}{(5\Sic{211})} liefert eine nach steigenden Potenzen von \(\pi\) allein geordnete Reihe:
\[\EqKey{or-eq-1569-6b}\alpha=\varepsilon_r\pi^{r}+\varepsilon_{r+1}\pi^{r+1}+\cdots\tag{6b}\]
für \(\alpha\), in welcher die Koeffizienten \(\varepsilon_i\) nun gewöhnliche modulo \(p\) ganze Zahlen des Körpers \(K(\varepsilon,i)\) bedeuten, und welche ebenfalls sowohl der Größe nach als auch für den Bereich von \(p\) gegen die vorher gewählten Wurzeln \(\alpha\) der Grundgleichung konvergiert.

Genau dasselbe einfache Resultat ergibt sich auch in dem Falle, daß die Zahl \(\pi\) als \(e^{\text{te}}\) Wurzel aus \(p\) durch eine allgemeinere Eisensteinsche Gleichung:
\[\pi^{e}-p(C_1(\varepsilon)\pi^{e-1}+C_2(\varepsilon)\pi^{e-2}+\cdots+C_e(\varepsilon))=\pi^{e}-p\varphi(\varepsilon,\pi)\Sic{212}\tag{6c}\]
definiert ist, in welcher jetzt also \(\varphi(\varepsilon,\pi)\) eine ganze rationale Funktion von \(\varepsilon\) und \(\pi\) mit gewöhnlichen ganzzahligen Koeffizienten bedeutet. Dies tritt nach dem a. S. 208 bewiesenen Satze nur in dem Ausnahmefall ein, daß \(e\) durch \(p\) teilbar ist. Hier ergibt sich durch Auflösung nach \(p\)
\[p=\frac{\pi^{e}}{\varphi(\varepsilon,\pi)},\tag{6d}\]
oder wenn \(\Phi(\varepsilon,\pi)\) den zu \(\varphi(\varepsilon,\pi)\) komplementären Faktor bedeutet, für welchen \(\varphi(\varepsilon,\penalty300 \pi)\Phi(\varepsilon,\penalty300 \pi)=n(\varphi(\varepsilon,\penalty300 \pi))=m\) ist,
\[p=\frac{\pi^{e}\cdot\Phi(\varepsilon,\pi)}{m},\tag{6e}\]
wo \(\frac{\Phi(\varepsilon,\pi)}{m}\) eine ganze Funktion von \(\varepsilon\) und \(\pi\) mit gewöhnlichen rationalen aber modulo \(p\) ganzen Faktoren bedeutet, weil ja \(\varphi(\varepsilon,\pi)\) eine algebraische, also \(m=n(\varphi(\varepsilon,\pi))\) eine rationale Einheit modulo \(p\) bedeutet. Substituiert man nun diesen Wert von \(p\) in \Go{or-eq-1568-5a}{(5a)} und ordnet wieder nach Potenzen von \(\pi\), so erhält man auch hier für \(\alpha\) die obige Darstellung \Go{or-eq-1569-6b}{(6b)}.

Ebenso läßt sich jede andere Zahl \(\beta=\psi(\alpha)\) des Körpers \(K(\alpha)\) in eine nach steigenden ganzen Potenzen von \(\pi\) fortschreitende Reihe \NFolio{HN08}{330}entwickeln, deren Koeffizienten modulo \(p\) ganze Zahlen des Körpers \(K(\varepsilon, i)\) sind, und welche sowohl der Größe nach, als auch für den Bereich von \(p\) gegen \(\psi(\alpha)\) konvergiert. In der Tat kann man ja \(\beta\) stets in der Form:
\[\beta = a_0 + a_1\alpha + a_2\alpha^2 + \cdots + a_{n-1}\alpha^{n-1}\]
mit gewöhnlichen rationalen Zahlkoeffizienten dargestellt voraussetzen, und die Substitution der Reihe \Go{or-eq-1569-6b}{(6b)} für \(\alpha\) liefert sofort die gesuchte Reihe für \(\beta\).

Ist also \(\alpha = \varepsilon_r\pi^r + \varepsilon_{r+1}\pi^{r+1} + \cdots\) die \(p\)-adische Darstellung einer Wurzel der Grundgleichung \(f\Sic{213}(x) = 0\), so können alle Zahlen \(\beta\) des Körpers \(K(\alpha)\) in konvergente algebraische Potenzreihen
\[\beta = \sum_{\lambda} \overline{\varepsilon}_{\lambda}\pi^{\lambda}\]
so entwickelt werden, daß sie diese Zahlen sowohl der Größe nach als auch für den Bereich von \(\mathfrak{p}\) darstellen.

Aus dem soeben bewiesenen Satze ziehe ich nun eine wichtige Folgerung: Es seien:
\[\EqKey{or-eq-1573-7}\beta = g(\alpha),\quad \gamma = h(\alpha), \cdots \delta = k(\alpha) \tag{7}\]
irgendwelche rationale Funktionen von \(\alpha\) mit gewöhnlichen rationalen Zahlkoeffizienten, d. h. also beliebige algebraische Zahlen des durch \(\alpha\) konstituierten Körpers \(K(\alpha)\). Dann besteht zunächst der Satz:

Jede rationale Gleichung:
\[\EqKey{or-eq-1574-8}\varphi(\beta, \gamma, \cdots \delta) = 0 \tag{8}\]
mit rationalen Zahlkoeffizienten zwischen beliebig vielen Zahlen des Körpers \(K(\alpha)\) bleibt richtig, wenn man sie als Gleichung für den Bereich von \(\mathfrak{p}\) auffaßt, und umgekehrt folgt aus dem Bestehen einer solchen Gleichung:
\[\varphi(\beta, \gamma, \cdots \delta) = 0 \quad (\mathfrak{p}) \tag{8a}\]
für den Bereich von \(\mathfrak{p}\), daß dieselbe Gleichung auch ihrer Größe nach erfüllt ist.

Besteht nämlich die Gleichung \Go{or-eq-1574-8}{(8)} ihrer Größe nach, und substituiert man in ihr für die Zahlen \(\beta\), \(\gamma\), \(\ldots\) \(\delta\) ihre Ausdrücke \Go{or-eq-1573-7}{(7)} durch \(\alpha\), so geht ihre linke Seite in eine rationale Funktion von \(\alpha\) mit gewöhnlichen rationalen Zahlkoeffizienten über, welche in ihrer reduzierten Form durch \(\Phi(\alpha)\) bezeichnet werden möge. Wegen der Irreduktibilität der Grundgleichung \Go{or-eq-1565-1}{(1)} für \(\alpha\) im Bereiche der rationalen Zahlen kann nun die Gleichung \(\Phi(\alpha) = 0\) nur dann bestehen, wenn \NFolio{HN08}{331}die Funktion \(\Phi(x)\) durch \(F(x)\) teilbar ist, wenn also für ein variables \(x\) eine Identität besteht:
\[\EqKey{or-eq-1575-9}\Phi(x) = F(x)G(x), \tag{9}\]
in der \(G(x)\) eine rationale Funktion von \(x\) mit rationalen Zahlkoeffizienten bedeutet, deren Nenner durch \(F(x)\) nicht teilbar ist. Diese Identität zwischen den drei Funktionen bleibt nun auch für den Bereich von \(p\) richtig, wie aus dem a. S. 46 unten bewiesenen Satze unmittelbar folgt; denn jene Gleichung besteht nur dann, wenn die \Sp{rationalen} Zahlkoeffizienten der entsprechenden Potenzen von \(x\) links und rechts einander gleich werden. Ersetzt man nun in der aus \Go{or-eq-1575-9}{(9)} folgenden Gleichung für den Bereich von \(p\)
\[\Phi(x) = F(x)G(x) \quad (p) \tag{9a}\]
wieder \(x\) durch die \(p\)-adische Reihe \(\alpha\) in \Go{or-eq-1569-6b}{(6b)}, so geht sie in eine Gleichung für den Bereich des zu \(\alpha\) gehörigen Primteilers \(\mathfrak{p}\) über; beachtet man ferner, daß \(F(\alpha)\) für den Bereich von \(\mathfrak{p}\) gleich Null ist, so ergibt sich auch für den Bereich dieses Primdivisors:
\[\Phi(\alpha) = \varphi(g(\alpha), h(\alpha), \cdots k(\alpha)) = \varphi(\beta, \gamma, \cdots \delta) = 0 \quad (\mathfrak{p}), \tag{9b}\]
und damit ist der erste Teil unserer Behauptung bewiesen.

Besteht nun umgekehrt für die Zahlen \(\beta\), \(\gamma\), \(\ldots\) \(\delta\) eine rationale Gleichung mit rationalen Koeffizienten für den Bereich von \(\mathfrak{p}\)
\[\varphi(\beta, \gamma, \cdots \delta) = \varphi(g(\alpha), h(\alpha), \cdots k(\alpha)) = \Phi(\alpha) = 0 \quad (\mathfrak{p}),\]
so haben die beiden rationalen Gleichungen mit \Sp{rationalen} Zahlkoeffizienten:
\[\Phi(x) = 0,\quad F(x) = 0 \quad (p)\]
eine gemeinsame Wurzel \(x = \alpha\), d. h. jene beiden Funktionen \(\Phi(x)\) und \(F(x)\) besitzen für den Bereich von \(p\) einen größten gemeinsamen Teiler, welcher, da er durch das Euklidische Verfahren, d. h. auf rationalem Wege aus \(F(x)\) und \(\Phi(x)\) gefunden wird, ebenfalls \Sp{rationale} Zahlkoeffizienten besitzt. Nun kann aber \(F(x)\) auch für den Bereich von \(p\) nicht in Faktoren niedrigeren Grades mit \Sp{rationalen} Koeffizienten zerfallen, da aus einer solchen Zerlegungsgleichung für den Bereich von \(p\):
\[F(x) = f(x)g(x) \quad (p)\]
nach dem soeben erwähnten Satze dieselbe Zerlegung \Sp{der Größe nach} folgen müßte, was mit der Voraussetzung der Unzerlegbarkeit von \(F(x)\) im Widerspruch stehen würde. Also muß \(\Phi(x)\) für den Bereich von \(p\) durch \(F(x)\) teilbar sein, und die Gleichung
\[\Phi(x) = F(x)G(x) \quad (p), \tag{10}\]
in welcher \(F\Sic{214}(x)\) ebenfalls rationale Koeffizienten besitzt, bleibt wieder \NFolio{HN08}{332}richtig, wenn man sie nicht für den Bereich von \(p\), sondern ihrer Größe nach betrachtet. Ersetzt man nun in der so sich ergebenden Gleichung:
\[\Phi(x) = F(x)G(x) \tag{10a}\]
wieder \(x\) durch \(\alpha\), so ergibt sich, daß auch der Größe nach:
\[\Phi(\alpha) = \varphi(g(\alpha), h(\alpha), \cdots k(\alpha)) = \varphi(\beta, \gamma, \cdots \delta) = 0\]
ist, und damit ist unser Theorem vollständig bewiesen.

Eine rationale ganzzahlige Gleichung für die Zahlen \(\beta_1\), \(\gamma_1\), \(\ldots\) \(\delta_1\) eines Körpers \(n^{\text{ter}}\) Ordnung \(K(\alpha_1)\)
\[\EqKey{or-eq-1577-11}\varphi(\beta_1, \gamma_1, \cdots \delta_1) = \varphi(g(\alpha_1), h(\alpha_1), \cdots k(\alpha_1)) = \Phi(\alpha_1) = 0 \tag{11}\]
besteht nach dem soeben bewiesenen Satze dann und nur dann der Größe nach, oder für den Bereich von \(p\), wenn die rationale Funktion \(\Phi(x)\) durch die irreduktible Funktion \(F(x)\) teilbar ist, welche die linke Seite der Grundgleichung \Go{or-eq-1565-1}{(1)} bildet. Substituieren wir nun in die hiernach bestehende Gleichung:
\[\Phi(x) = F(x)G(x)\]
eine der \(n\) Wurzeln, welche diese Grundgleichung der Größe nach hat, oder eine der \(n\) Wurzeln, welche sie für den Bereich von \(p\) besitzt, so wird die rechte also auch die linke Seite von \Go{or-eq-1577-11}{(11)} gleich Null. Durch die Substitution einer solchen Wurzel werden aber die Zahlen
\[\beta_i = g(\alpha_i),\quad \gamma_i = h(\alpha_i), \cdots \delta_i = k(\alpha_i)\]
die zu \(\beta_1\), \(\gamma_1\), \(\ldots\) \(\delta_1\) konjugierten Zahlen des zu \(K(\alpha_1)\) konjugierten Körpers \(K(\alpha_i)\). Hiernach ergibt sich aus der Gleichung \Go{or-eq-1577-11}{(11)} der folgende wichtige Satz:

Jede rationale Gleichung mit rationalen Koeffizienten
\[\varphi(\beta_1, \gamma_1, \cdots \delta_1) = 0 \quad (p) \quad (\text{oder } \varphi(\beta_1, \gamma_1, \cdots \delta_1) = 0),\]
welche für den Bereich von \(p\) (oder der Größe nach) zwischen algebraischen Zahlen des Körpers \(K(\alpha_1)\) besteht, bleibt richtig, wenn man diese Gleichung ihrer Größe nach (für den Bereich von \(p\)) betrachtet, und sie bleibt ferner richtig, wenn man die algebraischen Zahlen durch ihre \(n\) konjugierten ersetzt.

\Head{\SecKey{B12-s2}\HeadMark{B12-h1579}{§ 2. Die Galoisschen Körper. Untersuchung der Zahlen eines Galoisschen Körpers nach ihrer Größe und für den Bereich einer Primzahl p}§ 2. Die Galoisschen Körper. Untersuchung der Zahlen eines Galoisschen Körpers nach ihrer Größe und für den Bereich einer Primzahl \(p\).}
Aus dem im vorigen Paragraphen bewiesenen Satze leite ich nun ein sehr merkwürdiges Theorem her, welches ich aber zunächst nur für den wichtigsten Fall aufstellen und beweisen will, daß die durch die \(n\) Wurzeln \(\alpha = \alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) der irreduktiblen Grundgleichung:
\NFolio{HN08}{333}\[\EqKey{or-eq-1580-1}F(x) = (x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n) = 0 \tag{1}\]
definierten konjugierten Körper
\[K(\alpha_1), K(\alpha_2), \ldots K(\alpha_n) \tag{1a}\]
untereinander identisch sind. In diesem Falle, auf den der allgemeinste leicht zurückgeführt werden wird, nenne ich den durch jede der \(n\) Wurzeln konstituierten Körper \Sp{einen Galoisschen Körper}. In einem solchen Bereiche herrschen sehr viel einfachere algebraische und arithmetische Gesetze, und der große Fortschritt, den die höhere Algebra sowohl als die höhere Arithmetik dem genialen der Wissenschaft leider viel zu früh, im Alter von kaum 20 Jahren, entrissenen Mathematiker \Sp{Evariste Galois} (gest. 1832) verdankt, beruht im wesentlichen darauf, daß er gelehrt hat, die Untersuchung der allgemeinsten Körper auf die Betrachtung dieser Galoisschen Körper zurückzuführen. Im folgenden wird deshalb auch die Theorie des Galoisschen Körpers an die Spitze der eingehenderen arithmetischen Untersuchung gestellt werden, und daher sollen schon hier die wichtigsten algebraischen und arithmetischen Eigenschaften dieser Körper kurz erörtert werden.

Soll eine Wurzel \(\alpha_1\) der irreduktiblen Gleichung \Go{or-eq-1580-1}{(1)} einen Galoisschen Körper definieren, so müssen alle \(n-1\) konjugierten Wurzeln \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_n\) dem Körper \(K(\alpha_1)\) angehören, also rationale ganzzahlige Funktionen von \(\alpha_1\) sein. Diese notwendige Bedingung ist nun auch hinreichend, damit \(K(\alpha_1)\) ein Galoisscher Körper ist. Ist nämlich z. B. \(\alpha_i\) eine rationale ganzzahlige Funktion von \(\alpha_1\), so gilt dasselbe von jeder Zahl \(\psi(\alpha_i)\) des Körpers \(K(\alpha_i)\), und da beide Körper vom \(n^{\text{ten}}\) Grade sind, so sind sie identisch. Da somit auch \(\alpha_1\) zu \(K(\alpha_i)\) gehört, so ist dann auch \(\alpha_1\) durch \(\alpha_i\) rational und ganzzahlig ausdrückbar.

Eine irreduktible Gleichung, deren sämtliche Wurzeln durch eine beliebige unter ihnen rational und ganzzahlig ausdrückbar sind, soll \Sp{eine Galoissche Gleichung} genannt werden.

Hiernach ist also \(K(\alpha_1)\) dann und nur dann ein Galoisscher Körper, wenn die ihn definierende Gleichung \Go{or-eq-1580-1}{(1)} eine Galoissche Gleichung ist. Ist ferner \(\beta_1\) irgend eine primitive Zahl von \(K(\alpha_1)\), so ist \(K(\beta_1) = K(\alpha_1)\) auch ein Galoisscher Körper, also muß auch die \(\beta_1\) definierende Gleichung eine Galoissche Gleichung sein.

Ein Körper \(K(\alpha_1)\) ist also dann und nur dann ein Galoisscher Körper, wenn jede ihrer\Sic{215} primitiven Zahlen einer Galoisschen Gleichung genügt.

Ein Galoisscher Körper wird z. B. durch die irreduktible Gleichung des \(\varphi(p-1)^{\text{ten}}\) Grades
\NFolio{HN08}{334}\[g(x) = (x-\overline{\omega}_1)(x-\overline{\omega}_2)\ldots(x-\overline{\omega}^{(\sigma)}\Sic{216}) = 0\]
definiert, welcher, wie in \Go{or-eq-1589-4}{(4)} a. S. 84 angegeben wurde, die \(\sigma = \varphi(p-1)\) primitiven \((p-1)^{\text{ten}}\) Wurzeln der Einheit genügen; ist nämlich \(\overline{\omega}\) irgend eine unter ihnen, so bestehen ja die \(\varphi(p-1)\) Gleichungen:
\[\overline{\omega}_k = \overline{\omega}^{k'} \quad (k = 1, 2, \cdots \sigma)\]
wo \(k'\) die Reihe der \(\varphi(p-1)\) zu \(p-1\) teilerfremden Zahlen durchläuft.

Ich will nun weiter einen durch eine irreduktible Gleichung \(n^{\text{ten}}\) Grades
\[F(x) = 0\]
definierten Körper \(K(\alpha_1)\) einen \Sp{Galoisschen Körper für den Bereich der Primzahl \(p\)} nennen, wenn seine konjugierten \(K(\alpha_2)\), \(\ldots\) \(K(\alpha_n)\) für den Bereich von \(p\) mit \(K(\alpha_1)\) identisch sind, und ebenso soll eine irreduktible Gleichung \Sp{eine Galoissche Gleichung für den Bereich dieser Primzahl heißen}, wenn ihre Wurzeln für den Bereich von \(p\) rationale ganzzahlige Funktionen von einer unter ihnen sind. Dann gilt der wichtige Satz:

Ein Körper ist dann und nur dann für den Bereich von \(p\) ein Galoisscher Körper, wenn ihm die gleiche Eigenschaft der Größe nach zukommt, und das Entsprechende gilt für die Galoisschen Gleichungen.

In der Tat, sei \(K(\alpha_1)\) zunächst der Größe nach ein Galoisscher Körper; dann bestehen für die \(n\) konjugierten Zahlen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) der Größe nach \(n\) rationale Gleichungen mit rationalen Koeffizienten:
\[\EqKey{or-eq-1588-2}\alpha_1 = \alpha_1,\quad \alpha_2 = \varphi_2(\alpha_1), \ldots \alpha_n = \varphi_n(\alpha_1). \tag{2}\]
Es werden nun die \(n\) Wurzeln derselben Grundgleichung \Go{or-eq-1580-1}{(1)} für den Bereich von \(p\) vorläufig durch
\[\EqKey{or-eq-1588-2a}\overline{\alpha}_1, \overline{\alpha}_2, \ldots \overline{\alpha}_n \tag{2a}\]
bezeichnet; dann behaupte ich, daß diese stets so geordnet werden können, daß sie für den Bereich von \(p\) durch dieselben Gleichungen \Go{or-eq-1588-2}{(2)} miteinander zusammenhängen, wie die der\Sic{217} \(n\) Zahlen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\). Es sei nämlich wieder
\[\EqKey{or-eq-1588-3}\sum \varepsilon_{\lambda}^{(1)}\pi^{\lambda} \tag{3}\]
eine konvergente \(p\)-adische Reihe, welche ihrer Größe nach die Wurzel \(\alpha_1\), und für den Bereich von \(p\) eine beliebige unter den \(n\) \(p\)-adischen Wurzeln \Go{or-eq-1588-2a}{(2a)} derselben Gleichung darstellt; ich will diese letztere dann auch \Sp{die erste unter den Wurzeln} \Go{or-eq-1588-2a}{(2a)} nennen und jetzt ebenfalls durch \(\alpha_1\) bezeichnen. Dann soll die Reihe \Go{or-eq-1588-3}{(3)} wieder \Sp{die \(p\)-adische Darstellung der ersten Wurzel der Grundgleichung} genannt werden.

\NFolio{HN08}{335}Substituiert man nun diese Reihe für \(\alpha_1\) in die \(n\) rationalen Funktionen \(\varphi_i(\alpha_1)\) auf der rechten Seite von \Go{or-eq-1588-2}{(2)}, so erhalten wir \(n\) konvergente \(p\)-adische Reihen:
\[\EqKey{or-eq-1589-4}\begin{aligned} \alpha_1 &= \alpha_1 = \sum \varepsilon_{\lambda}^{(1)}\pi^{\lambda}, \\ \alpha_2 &= \varphi_2(\alpha_1) = \sum \varepsilon_{\lambda}^{(2)}\pi^{\lambda}, \\ \vdots & \\ \alpha_n &= \varphi_n(\alpha_1) = \sum \varepsilon_{\lambda}^{(n)}\pi^{\lambda}, \end{aligned} \tag{4}\]
welche wegen \Go{or-eq-1588-2}{(2)} \Sp{der Größe nach} die \(n\) verschiedenen Wurzeln der Grundgleichung darstellen, d. h. es ist der Größe nach erstens allgemein:
\[\EqKey{or-eq-1589-5}F(\alpha_i) = F(\varphi_i(\alpha_1)) = 0, \tag{5}\]
und zweitens besteht für das Differenzenprodukt dieser \(n\) Zahlen die ganzzahlige Gleichung:
\[\EqKey{or-eq-1589-5a}\prod_{i}\prod_{k}(\alpha_i-\alpha_k)-D = \prod_{i}\prod_{k}(\varphi_i(\alpha_1)-\varphi_k(\alpha_1))-D = 0, \tag{5a}\]
wo \(D\) die Diskriminante der Grundgleichung bedeutet. Sowohl die \(n\) ganzzahligen Gleichungen \Go{or-eq-1589-5}{(5)} für die Reihe \(\alpha_1\), als auch die Gleichung \Go{or-eq-1589-5a}{(5a)} können nun dann und nur dann der Größe nach bestehen, wenn sie auch für den Bereich von \(p\) erfüllt sind und umgekehrt. Also folgen aus ihnen für dieselben Reihen die Gleichungen:
\[\EqKey{or-eq-1589-6}F(\varphi_i(\alpha_1)) = 0 \quad (p) \quad (i = 1, 2, \ldots n) \tag{6}\]
\[\EqKey{or-eq-1589-6a}\prod_{i}\prod_{k}(\varphi_i(\alpha_1)-\varphi_k(\alpha_1))-D = 0 \quad (p). \tag{6a}\]
Die \(n\) ersten Gleichungen sagen aus, daß die \(n\) Reihen \(\varphi_i(\alpha_1)\) auch \(p\)-adische Wurzeln der Grundgleichung, also gewissen unter den Zahlen \(\overline{\alpha}_l\) für den Bereich von \(p\) gleich sind. Die letzte Gleichung zeigt, daß diese \(n\) Reihen für den Bereich von \(p\) voneinander verschieden sind, daß sie also den \(n\) Zahlen \(\overline{\alpha}_l\), abgesehen von ihrer Reihenfolge, gleich sein müssen. Wären nämlich auch nur zwei unter ihnen für den Bereich von \(p\) einander gleich, so würde ihr Differenzenprodukt, also nach \Go{or-eq-1589-6a}{(6a)} auch die \Sp{rationale} Zahl \(D\), für den Bereich von \(p\) gleich Null sein; also wäre \(D\) auch der Größe nach Null, was mit der Voraussetzung der Irreduktibilität der Grundgleichung im Widerspruch steht. Damit ist die erste Hälfte unserer Behauptung bewiesen.

Nehmen wir jetzt zweitens an, \(K(\overline{\alpha}_1)\) sei für den Bereich von \(p\) ein Galoisscher Körper d. h. die \(n\) konjugierten Körper
\[K(\overline{\alpha}_1), K(\overline{\alpha}_2), \ldots K(\overline{\alpha}_n)\] \NFolio{HN08}{336}seien für den Bereich von \(p\) einander gleich. Dann zeigt man genau ebenso, wie a. S. 333, daß jede der \((n-1)\) konjugierten Zahlen \(\overline{\alpha}_2\), \(\ldots\) \(\overline{\alpha}_n\) für den Bereich von \(p\) einer rationalen Funktion von \(\overline{\alpha}_1\) mit gewöhnlichen ganzzahligen Koeffizienten gleich sein, daß also die Grundgleichung \Go{or-eq-1580-1}{(1)} und ebenso jede Gleichung der eine primitive Zahl \(\overline{\beta}_1\) von \(K(\overline{\alpha}_1)\) genügt, eine Galoissche Gleichung für den Bereich von \(p\) sein muß. Es seien nun:
\[\EqKey{or-eq-1590-7}\overline{\alpha}_1 = \overline{\alpha}_1, \overline{\alpha}_2 = \overline{\varphi}_2(\overline{\alpha}_1), \ldots \overline{\alpha}_n = \overline{\varphi}_n(\overline{\alpha}_1) \quad (p) \tag{7}\]
diese \(n\) rationalen Gleichungen für die \(n\) Zahlen \(\overline{\alpha}_i\). Ist dann wieder:
\[\sum \overline{\varepsilon}_{\lambda}^{(1)}\pi^{\lambda}\]
eine konvergente \(p\)-adische Reihe, welche für den Bereich von \(p\) gleich \(\overline{\alpha}_1\) ist, während sie der Größe nach gegen eine der \(n\) Gleichungswurzeln \Go{or-eq-1588-2}{(2)} etwa gegen \(\alpha_1\) konvergiert, so ergeben sich durch die Substitution jener Reihe für \(\overline{\alpha}_1\) in \Go{or-eq-1590-7}{(7)} \(n\) Gleichungen für \(\overline{\alpha}_1\), \(\ldots\) \(\overline{\alpha}_n\):
\[\overline{\alpha}_i = \sum \overline{\varepsilon}_{\lambda}^{(i)}\pi^{\lambda} \quad (i = 1, 2, \ldots n), \tag{7a}\]
und diese \(n\) Reihen genügen nun für den Bereich von \(p\) den \((n+1)\) Gleichungen:
\[\begin{gathered} F(\overline{\alpha}_i) = F(\overline{\varphi}_i(\overline{\alpha}_1)) = 0 \quad (p) \quad (i = 1, 2, \ldots n) \\ \prod_{i}\prod_{k}(\overline{\alpha}_i-\overline{\alpha}_k)-D = \prod_{i}\prod_{k}(\overline{\varphi}_i(\overline{\alpha}_1)-\overline{\varphi}_k(\overline{\alpha}_1))-D = 0 \quad (p). \end{gathered} \tag{7b}\]
Da nun diese rationalen ganzzahligen Gleichungen für \(\overline{\alpha}_1\) wieder nur dann für den Bereich von \(p\) bestehen können, wenn sie auch ihrer Größe nach erfüllt sind, so folgt aus ihnen genau wie vorher, daß die \(n\) Reihen \(\sum \overline{\varepsilon}_{\lambda}^{(i)}\pi^{\lambda}\) in \((7^{\text{a}})\) ihrer Größe nach den \(n\) Gleichungswurzeln \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\), abgesehen von ihrer Reihenfolge, gleich sind, und damit ist der Beweis unseres Theoremes vollständig erbracht.

Ist
\[\EqKey{or-eq-1591-8}\sum_{\lambda} \varepsilon_{\lambda}^{(1)}\pi^{\lambda} \tag{8}\]
eine konvergente \(p\)-adische Reihe, welche ihrer Größe nach gegen \(\alpha_1\) und für den Bereich von \(p\) gegen eine beliebig aber fest gewählte \(p\)-adische Wurzel der Grundgleichung konvergiert, so stellen die in \Go{or-eq-1589-4}{(4)} gefundenen Reihen
\[\EqKey{or-eq-1591-8a}\sum \varepsilon_{\lambda}^{(i)}\pi^{\lambda} \quad (i = 1, 2, \ldots n) \tag{8a}\]
der Größe nach die reellen oder komplexen Zahlen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) dar, während sie für den Bereich von \(p\) gegen die \(n\) \(p\)-adischen Wurzeln \(\overline{\alpha}_1\), \(\overline{\alpha}_2\), \(\ldots\) \(\overline{\alpha}_n\) in einer ganz bestimmten Reihenfolge konvergieren. In \NFolio{HN08}{337}dieser Ordnung sollen die \(n\) \(p\)-adischen Wurzeln der Grundgleichung von jetzt an ebenfalls durch
\[\alpha_1, \alpha_2, \ldots \alpha_n\]
bezeichnet werden, und es soll allgemein
\[\alpha_i = \sum \varepsilon_{\lambda}^{(i)}\pi^{\lambda}\]
\Sp{die \(p\)-adische Darstellung der \(i^{\text{ten}}\) Wurzel unserer Gleichung} \(F(x) = 0\) genannt werden. Da man die \(p\)-adische Wurzel, welche die erste Reihe \Go{or-eq-1591-8}{(8)} darstellen soll, unter den \(n\) \(p\)-adischen Wurzeln \(\overline{\alpha}_1\), \(\overline{\alpha}_2\), \(\ldots\) \(\overline{\alpha}_n\) beliebig auswählen kann, so gibt es genau \(n\), aber auch nur \(n\) solche \(p\)-adische Darstellungen \Go{or-eq-1591-8a}{(8a)} jener \(n\) Gleichungswurzeln, und damit auch stets \(n\) und nur \(n\) Zuordnungen der Wurzeln
\[\alpha_1, \alpha_2, \ldots \alpha_n \text{ und } \overline{\alpha}_1, \overline{\alpha}_2, \ldots \overline{\alpha}_n.\]
Welche unter ihnen man den weiteren Betrachtungen zugrunde legt, ist gleichgültig, da, wie gleich bewiesen werden soll, die Gleichungen \Go{or-eq-1589-6}{(6)} und \Go{or-eq-1589-6a}{(6a)}, welche zwischen ihnen der Größe nach und für den Bereich von \(p\) bestehen, und alle anderen rationalen ganzzahligen Gleichungen, welche ja eine Folge von diesen sind, bei jeder dieser \(n\) Zuordnungen dieselben sind. Wir denken uns von jetzt an eine dieser Zuordnungen beliebig aber fest ausgewählt, und während der ganzen weiteren Untersuchung beibehalten.

Angenommen nun, zwischen den \(n\) Wurzeln \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) einer Galoisschen Gleichung besteht eine rationale Gleichung:
\[\varphi(\alpha_1, \alpha_2, \ldots \alpha_n) = 0 \tag{9}\]
mit gewöhnlichen rationalen Zahlkoeffizienten, so bleibt sie nach dem a. S. 330 bewiesenen Satze auch für den Bereich einer jeden beliebigen Primzahl \(p\) richtig, und umgekehrt ergibt sich aus dem Bestehen einer solchen Gleichung für den Bereich irgend einer Primzahl \(p\) ihre Richtigkeit der Größe nach und für jede andere Primzahl \(q\). So erhält man das Fundamentaltheorem, auf welches bereits im Anfang dieses Paragraphen hingewiesen wurde:

Ist
\[F(x) = 0\]
eine beliebige Galoissche Gleichung des \(n^{\text{ten}}\) Grades, so kann man ihre \(n\) Wurzeln \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) stets in konvergente \(p\)-adische Reihen so entwickeln, daß diese sowohl ihrer Größe nach als auch für den Bereich von \(p\) jene Gleichung befriedigen, und daß ferner jede rationale Gleichung:
\[\varphi(\alpha_1, \alpha_2, \ldots \alpha_n) = 0\] \NFolio{HN08}{338}mit rationalen Koeffizienten, welche der Größe nach zwischen ihnen besteht, auch für den Bereich von \(p\) erfüllt ist, und umgekehrt.

Ersetzt man in den \((n+1)\) sowohl der Größe nach als auch für den Bereich von \(p\) gültigen Gleichungen:
\[F(\varphi_i(\alpha_1)) = 0,\quad \prod_{i}\prod_{k}(\varphi_i(\alpha_1)-\varphi_k(\alpha_1))-D = 0 \tag{10}\]
\(\alpha_1\) der Reihe nach durch die \(n\) konjugierten Wurzeln \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\), so bleiben sie nach dem a. S. 332 bewiesenen Satze bestehen, und die so sich ergebenden Gleichungen:
\[F(\varphi_i(\alpha_l)) = 0,\quad \prod\prod(\varphi_i(\alpha_l)-\varphi_k(\alpha_l))-D = 0 \tag{10a}\]
zeigen, daß die \(n\) Zahlen:
\[\alpha_l, \varphi_2(\alpha_l), \ldots \varphi_n(\alpha_l)\]
sowohl der Größe nach als auch für den Bereich von \(p\) \(n\) voneinander verschiedene Wurzeln der Grundgleichung sind, daß sie sich also von den Wurzeln \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) nur durch ihre Reihenfolge unterscheiden. Es ist also z. B. der Größe nach:
\[\varphi_2(\alpha_l) = \alpha_m, \tag{10b}\]
und nach dem a. vor. S. unten bewiesenen Satze bleibt jede solche rationale Gleichung zwischen je zwei Wurzeln auch für den Bereich von \(p\) richtig.

Vertauscht man also in den \(n\) Wurzeln:
\[\alpha_1 = \alpha_1, \alpha_2 = \varphi_2(\alpha_1), \ldots \alpha_n = \varphi_n(\alpha_1),\]
\(\alpha_1\) der Reihe nach mit \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_n\), so erleiden diese \(n\) Wurzeln jedesmal eine ganz bestimmte Permutation, und zwar stets dieselbe, sowohl der Größe nach als auch für den Bereich der Primzahl \(p\).

Es seien
\[\EqKey{or-eq-1596-11}\begin{aligned} \pi_0 &= (\alpha_1, \alpha_2, \alpha_3, \ldots \alpha_n) \\ \pi_1 &= (\alpha_{1'}, \alpha_{2'}, \alpha_{3'}, \ldots \alpha_{n'}) \\ \vdots & \\ \pi_{n-1} &= (\alpha_{1(n-1)}, \alpha_{2(n-1)}, \alpha_{3(n-1)}, \ldots \alpha_{n(n-1)}) \end{aligned} \tag{11}\]
jene \(n\) Permutationen; dann sind allgemein die bei \(\pi_i\) auftretenden Indizes
\[1^{(i)}, 2^{(i)}, \ldots n^{(i)}\]
die \(n\) Zahlen \(1\), \(2\), \(\ldots\) \(n\) in einer bestimmten Vertauschung, und zwar ist speziell \(1^{(i)} = i\).

\Sp{Diese \(n\) Permutationen bilden eine Gruppe}; sie haben nämlich die Eigenschaft, daß zwei hintereinander angewandte Permutationen \(\pi_i\) \NFolio{HN08}{339}und \(\pi_k\) wieder eine Permutation \(\pi_l\) aus der Reihe \Go{or-eq-1596-11}{(11)} ergeben, daß also stets eine Gleichung:
\[\pi_i\pi_k = \pi_l\]
besteht. In der Tat entsprechen \(\pi_i\) und \(\pi_k\) bzw. der Vertauschung von \(\alpha_1\) mit \(\alpha_i\) und von \(\alpha_1\) mit \(\alpha_k\). Da bei der zweiten Vertauschung jede der \(n\) Wurzeln sich mit einer anderen vertauscht, so geht bei \(\pi_k\) \(\alpha_i\) in eine ganz bestimmte andere Wurzel \(\alpha_l\) über. Also entspricht der sukzessiven Anwendung von \(\pi_i\) und \(\pi_k\) die Verwandlung von \(\alpha_1\) in \(\alpha_i\) und hierauf die Verwandlung von \(\alpha_i\) in \(\alpha_l\), oder was dasselbe ist, die Überführung von \(\alpha_1\) in \(\alpha_l\); also stimmt die Permutation \(\pi_i\pi_k\) mit \(\pi_l\) überein. Die \(n\) Permutationen \Go{or-eq-1596-11}{(11)} bilden somit wirklich eine Gruppe, welche \Sp{die Gruppe des Galoisschen Körpers} \(K(\alpha)\) genannt wird.

Jede rationale Gleichung mit rationalen Koeffizienten
\[\varphi(\alpha_1, \alpha_2, \ldots \alpha_n) = 0, \tag{12}\]
welche zwischen den \(n\) Wurzeln \(\alpha\) der Größe nach besteht, bleibt auch für den Bereich von \(p\) gültig und umgekehrt; nach dem a. S. 332 bewiesenen Satze bleibt sie aber auch bestehen, wenn man alle Wurzeln durch eine unter ihnen, etwa durch \(\alpha_1\) ausdrückt, und dann \(\alpha_1\) der Reihe nach durch \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_n\) ersetzt. Aus jener einen Gleichung ergeben sich also die folgenden \(2n\) anderen:
\[\EqKey{or-eq-1598-12a}\begin{gathered} \varphi(\alpha_{1(k)}, \alpha_{2(k)}, \ldots \alpha_{n(k)}) = 0 \quad (p),\quad \varphi(\alpha_{1(k)}, \ldots \alpha_{n(k)}) = 0 \\ (k = 0, 1, \cdots n-1). \end{gathered} \tag{12a}\]

Eine jede rationale Gleichung mit rationalen Koeffizienten, welche zwischen den \(n\) Wurzeln einer Galoisschen Gleichung der Größe nach oder für den Bereich einer beliebigen Primzahl besteht, bleibt sowohl in dem einen als auch in dem anderen Sinne richtig, wenn man auf die \(n\) Wurzeln alle \(n\) Permutationen der zugehörigen Galoisschen Gruppe anwendet.

Ordnet man der ersten Wurzel \(\alpha_1\), welche die Grundgleichung der Größe nach besitzt, einmal die \(p\)-adische Wurzel \(\overline{\alpha}_1\) ein anderes Mal eine andere \(p\)-adische Wurzel \(\overline{\alpha}_i\) derselben Grundgleichung für den Bereich von \(p\) zu, so ergeben sich für die \(p\)-adischen Entwicklungen der \(n\) Wurzeln \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) das eine Mal die Reihen \(\overline{\alpha}_1\), \(\overline{\alpha}_2\), \(\ldots\) \(\overline{\alpha}_n\), das andere Mal dieselben Reihen aber in der Permutation
\[\pi_i = (\overline{\alpha}_{1(i)}, \overline{\alpha}_{2(i)}, \ldots \overline{\alpha}_{n(i)}),\]
welche sich aus der ersten durch die Substitution von \(\overline{\alpha}_i\) an der Stelle von \(\overline{\alpha}_1\) ergibt. Macht man dieselbe Substitution in den \(n\) \(p\)-adischen Gleichungen, welche nach dem soeben bewiesenen Satze aus dem Bestehen einer Gleichung:
\NFolio{HN08}{340}\[\varphi(\overline{\alpha}_1, \overline{\alpha}_2, \ldots \overline{\alpha}_n) = 0 \quad (p)\]
zwischen den \(n\) \(p\)-adischen Wurzeln der Grundgleichung durch die Permutationen \(\pi_0\), \(\pi_1\), \(\ldots\) \(\pi_{n-1}\) der Galoisschen Gruppe folgen, und beachtet dabei, daß die dann sich ergebenden Permutationen \((\pi_i\pi_0, \pi_i\pi_1, \ldots \pi_i\pi_{n-1})\) abgesehen von der Reihenfolge mit den vorigen übereinstimmen, so erkennt man

\noindent daß die \(2n\) Gleichungen \Go{or-eq-1598-12a}{(12a)}, welche aus einer unter ihnen mit Notwendigkeit folgen, von der Art der \(p\)-adischen Entwicklung der ersten Wurzel \(\alpha_1\) ganz unabhängig sind, da man bei jeder der \(n\) möglichen Entwicklungen dieselben \(n\) Gleichungen für den Bereich von \(p\) erhält.

\Head{\SecKey{B12-s3}\HeadMark{B12-h1602}{§ 3. Untersuchung der Zahlen eines beliebigen Körpers nach ihrer Größe und für den Bereich von p}§ 3. Untersuchung der Zahlen eines beliebigen Körpers nach ihrer Größe und für den Bereich von \(p\).}
Die im vorigen Abschnitte für Galoissche Körper gefundenen Resultate können nun leicht auch für ganz beliebige algebraische Körper begründet werden. Hierzu führt der jetzt zu gebende Nachweis der Tatsache, daß jeder algebraische Körper entweder selbst ein Galoisscher Körper, oder ein Unterkörper eines solchen ist, daß also jede algebraische Zahl \(\beta_1\) als eine primitive oder als eine nicht primitive Zahl eines Galoisschen Körpers angesehen werden kann. Da nun alle Zahlen \(\beta_1\) eines Galoisschen Körpers \(K(\alpha_1)\) nebst ihren konjugierten nach den Ergebnissen des vorigen Paragraphen so in konvergierende \(p\)-adische Reihen entwickelt werden können, daß jede zwischen ihnen der Größe nach bestehende Gleichung auch für den Bereich von \(p\) erfüllt ist und umgekehrt, so ist damit der verlangte Nachweis auch für beliebige algebraische Zahlen erbracht. Ich will daher jetzt noch den soeben erwähnten algebraischen Satz beweisen.

Es sei
\[f(x) = (x-\beta_1)(x-\beta_2)\ldots(x-\beta_{\nu}) = 0 \tag{1}\]
eine beliebige irreduktible Gleichung \(\nu^{\text{ten}}\) Grades mit rationalen Zahlkoeffizienten, deren Wurzeln keinen Galoisschen Körper konstituieren mögen. Dann betrachte ich den Körper:
\[K(\beta_1, \beta_2, \ldots \beta_{\nu}),\]
welcher durch die \(\nu\) konjugierten Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) \Sp{zusammen} konstituiert, also durch alle rationalen Funktionen dieser \(\nu\) Zahlen mit rationalen Zahlkoeffizienten gebildet wird. Ich behaupte nun, daß dieser ein Galoisscher Körper ist, welcher jeden der \(\nu\) konjugierten Körper \(K(\beta_i)\) als Unterkörper enthält.

\NFolio{HN08}{341}Zunächst erkennt man leicht, daß in dem durch die \(\nu\) Zahlen
\[\beta_1, \beta_2, \ldots \beta_{\nu}\]
konstituierten Körper auf unendlich viele Arten eine primitive Zahl \(\alpha_1\) so ausgewählt werden kann, daß alle Zahlen desselben durch \(\alpha_1\) rational darstellbar sind, daß also
\[K(\beta_1, \beta_2, \ldots \beta_{\nu}) = K(\alpha_1)\]
ist. In der Tat, sei zunächst
\[\overline{\alpha}_1 = x_1\beta_1 + x_2\beta_2 + \cdots + x_{\nu}\beta_{\nu} \tag{2}\]
eine homogene lineare Funktion der \(\nu\) konjugierten Zahlen \(\beta_i\) mit den unbestimmten Koeffizienten \(x_i\), und es mögen:
\[\overline{\alpha}_k = x_1\beta_{1(k)} + x_2\beta_{2(k)} + \cdots + x_{\nu}\beta_{\nu(k)} \quad (k = 1, 2, \ldots \nu!) \tag{2a}\]
die \(\nu!\) Formen sein, welche man aus \(\overline{\alpha}_1\) erhält, wenn man die \(\nu\) Elemente \(\beta_i\) auf alle \(\nu!\) möglichen Arten permutiert. Diese Formen sind für unbestimmte \(x_i\) alle voneinander verschieden, weil von den Wurzeln \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) keine zwei einander gleich sind. Dann ist jede symmetrische Funktion:
\[S(\overline{\alpha}_1, \overline{\alpha}_2, \ldots \overline{\alpha}_{\nu!})\]
dieser \(\nu!\) Formen \(\overline{\alpha}_k\) eine symmetrische Funktion auch von \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\), weil durch jede Vertauschung der \(\beta_i\) untereinander nur die Formen \(\overline{\alpha}_k\) permutiert werden; jede solche Funktion ist also eine rationale Funktion der Unbestimmten \(x_1\), \(\ldots\) \(x_{\nu}\) mit rationalen Zahlkoeffizienten. Speziell ist die Diskriminante
\[D(\overline{\alpha}_1, \ldots \overline{\alpha}_{\nu!}) = \prod_{i}\prod_{k}(\overline{\alpha}_i-\overline{\alpha}_k) \tag{3}\]
dieser \(\nu!\) Formen eine ganze homogene Form der \(x_1\), \(\ldots\) \(x_{\nu}\) mit rationalen Zahlkoeffizienten, welche für unbestimmte \(x_k\) von Null verschieden ist, weil nach der soeben über die \(\beta_i\) gemachten Bemerkung keine von den Differenzen \(\overline{\alpha}_i-\overline{\alpha}_k\) für unbestimmte \(x_h\) Null sein kann.

Da somit \(D(\overline{\alpha}_1, \overline{\alpha}_2, \ldots \overline{\alpha}_{\nu!})\) eine ganze homogene Form der Unbestimmten \(x_1\), \(x_2\), \(\ldots\) \(x_{\nu}\) ist, welche nicht identisch verschwindet, so kann man bekanntlich\Fn{Vgl. z. B. Weber Algebra. II. Aufl. Bd. I. § 43.} die Größen \(x_i\) auf unendlich viele Weisen ganzzahlig so bestimmen, daß diese Diskriminante ebenfalls von Null verschieden wird. Es sei
\[\EqKey{or-eq-1606-4}x_1 = a_1, x_2 = a_2, \ldots x_{\nu} = a_{\nu} \tag{4}\]
eine solche Bestimmung, und
\NFolio{HN08}{342}\[\begin{aligned} \alpha_1 &= a_1\beta_1 + a_2\beta_2 + \cdots + a_{\nu}\beta_{\nu} \\ \alpha_2 &= a_1\beta_{1(2)} + a_2\beta_{2(2)} + \cdots + a_{\nu}\beta_{\nu(2)} \\ \vdots & \\ \alpha_{\nu!} &= a_1\beta_{1(\nu!)} + a_2\beta_{2(\nu!)} + \cdots + a_{\nu}\beta_{\nu(\nu!)} \end{aligned} \tag{5}\]
seien die \(\nu!\) Zahlen des Körpers \(K(\beta_1, \beta_2, \ldots \beta_{\nu})\), welche durch diese Substitution \Go{or-eq-1606-4}{(4)} aus \(\overline{\alpha}_1\), \(\ldots\) \(\overline{\alpha}_{\nu!}\) hervorgehen. Dann sind auch sie alle voneinander verschieden, und sie genügen zusammen einer Gleichung des \((\nu!)^{\text{ten}}\) Grades:
\[\EqKey{or-eq-1606-6}G(t) = (t-\alpha_1)(t-\alpha_2)\ldots(t-\alpha_{\nu!}) = 0, \tag{6}\]
deren Koeffizienten als symmetrische Funktionen der \(\alpha_k\), also auch der \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\), gewöhnliche rationale Zahlen sind.

Ich behaupte nun, daß die so gefundene Zahl \(\alpha_1\) eine \Sp{primitive} Zahl des Körpers \(K(\beta_1, \beta_2, \ldots \beta_{\nu})\), d. h. so beschaffen ist, daß jede andere Zahl \(\Theta(\beta_1, \beta_2, \ldots \beta_{\nu})\) dieses Körpers durch \(\alpha_1\) rational ausdrückbar ist. In der Tat, seien:
\[\Theta_1, \Theta_2, \ldots \Theta_{\nu!}\]
die Werte, welche \(\Theta(\beta_1, \beta_2, \ldots \beta_{\nu})\) bei allen \(\nu!\) Permutationen der \(\nu\) Zahlen \(\beta_i\) erhält, so ist
\[\chi(t) = G(t)\left\{\frac{\Theta_1}{t-\alpha_1} + \frac{\Theta_2}{t-\alpha_2} + \cdots + \frac{\Theta_{\nu!}}{t-\alpha_{\nu!}}\right\} \tag{7}\]
eine ganze rationale Funktion der Variablen \(t\) mit gewöhnlichen rationalen Zahlenkoeffizienten, da sich ja die im Nenner stehenden Linearfaktoren gegen \(G(t)\) fortheben und da \(\chi(t)\) symmetrisch in \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) ist.

Setzt man in dieser Gleichung \(t = \alpha_1\) und beachtet, daß dann alle Produkte \(G(\alpha_1\Sic{218})\frac{\Theta_i}{t-\alpha_i}\) außer dem ersten verschwinden, während dieses gleich \(G'(\alpha_1)\Theta_1\) wird, so ergibt sich die folgende rationale Darstellung der beliebig angenommenen Zahl \(\Theta_1\) des Körpers \(K(\beta_1, \ldots \beta_{\nu})\) durch \(\alpha_1\)
\[\Theta_1 = \frac{\chi(\alpha_1)}{G'(\alpha_1)},\]
und sie ist nicht etwa unbestimmt, weil
\[G'(\alpha_1) = \prod_{k=2}^{\nu!}(\alpha_1-\alpha_k)\]
sicher von Null verschieden ist. Hieraus folgt, daß wirklich
\[K(\beta_1, \beta_2, \ldots \beta_{\nu}) = K(\alpha_1)\]
ist.

\NFolio{HN08}{343}Ich behaupte nun zweitens, daß \(K(\alpha_1)\) ein Galoisscher Körper ist, d. h. daß alle zu \(\alpha_1\) konjugierten Zahlen durch \(\alpha_1\) rational darstellbar sind. Es sei nun
\[g(t) = (t-\alpha_1)(t-\alpha_1')\ldots(t-\alpha_1^{(n-1)}) = 0\]
die irreduktible Gleichung, welcher die algebraische Zahl \(\alpha_1\) nebst ihren konjugierten \(\alpha_1'\), \(\ldots\) \(\alpha_1^{(n-1)}\) genügt. Dann haben die beiden Gleichungen \(g(t) = 0\) und \(G(t) = 0\) in \Go{or-eq-1606-6}{(6)} die eine Wurzel \(\alpha_1\) gemeinsam, also müssen sie einen gemeinsamen Teiler besitzen; und da \(g(t)\) irreduktibel ist, so muß \(G(t)\) durch \(g(t)\) teilbar sein. Aus der somit bestehenden Gleichung:
\[G(t) = g(t)H(t)\]
folgt nun, daß die zu \(\alpha_1\) konjugierten Zahlen \(\alpha_1'\), \(\ldots\) \(\alpha_1^{(n-1)}\) gewisse unter den Zahlen \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_{\nu!}\) sein müssen. Die Bezeichnung werde so gewählt, daß \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) diese konjugierten Zahlen sind. Da nun jede der Zahlen
\[\alpha_i = a_1\beta_{1(i)} + a_2\beta_{2(i)} + \cdots + a_n\beta_{n(i)}\Sic{219} \quad (i = 1, 2, \ldots n)\]
dem Körper \(K(\beta_1, \ldots \beta_{\nu})\) angehört, und da dieser nach dem soeben geführten Beweise mit \(K(\alpha_1)\) übereinstimmt, so folgt, daß
\[K(\alpha_1) = K(\beta_1, \beta_2, \ldots \beta_{\nu})\]
wirklich ein Galoisscher Körper ist, unter welchem die \(\nu\) konjugierten Körper \(K(\beta_i)\) als Unterkörper enthalten sind.

Es sei nun \(\beta_1\) eine beliebige algebraische Zahl \(\nu^{\text{ten}}\) Grades; \(\beta_2\), \(\beta_3\), \(\ldots\) \(\beta_{\nu}\) mögen die zu \(\beta_1\) konjugierten Zahlen bedeuten, und es sei jetzt
\[\EqKey{or-eq-1610-8}f(x) = (x-\beta_1)(x-\beta_2)\ldots(x-\beta_{\nu}) = 0 \tag{8}\]
die irreduktible Gleichung, welcher die Zahlen \(\beta_i\) genügen. Ich betrachte dann den zugehörigen Galoisschen Körper \(K(\beta_1, \beta_2, \ldots \beta_{\nu})\), dessen Grad \(n\) sein möge, und bezeichne durch \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) irgend eine primitive Zahl jenes Körpers und ihre konjugierten: Ich denke mir nun \(\alpha_1\) durch die zugehörige Reihe
\[\EqKey{or-eq-1610-9}\alpha_1 = \sum \varepsilon_{\lambda}\pi^{\lambda}, \tag{9}\]
sowohl der Größe nach als auch für den Bereich von \(p\) dargestellt. Da nun die \(\nu\) Zahlen \(\beta_i\) rationale ganzzahlige Funktionen \(\psi_i(\alpha_1)\) von \(\alpha_1\) sind, so liefert die Substitution der obigen Reihe \Go{or-eq-1610-9}{(9)} für \(\alpha_1\) in die \(\nu\) Gleichungen:
\[\beta_1 = \psi_1(\alpha_1), \beta_2 = \psi_2(\alpha_1), \ldots, \beta_{\nu} = \psi_{\nu}(\alpha_1) \tag{10}\]
\(\nu\) \(p\)-adische Reihen
\[\EqKey{or-eq-1610-11}\beta_i = \sum \delta_{\lambda}^{(i)}\pi^{\lambda} \quad (i = 1, 2, \ldots \nu) \tag{11}\] \NFolio{HN08}{344}für jene Zahlen, welche so beschaffen sind, daß jede zwischen ihnen der Größe nach bestehende rationale ganzzahlige Gleichung auch für den Bereich von \(p\) erfüllt ist, und umgekehrt. Da nun \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) den \((\nu+1)\) rationalen Gleichungen:
\[\EqKey{or-eq-1610-12}f(\beta_i) = 0,\quad \prod_{i}\prod_{k}(\beta_i-\beta_k)-D = 0 \tag{12}\]
genügen, in welchen \(D\) die Diskriminante der Grundgleichung \Go{or-eq-1610-8}{(8)} bedeutet, so liefert die Substitution der \(\nu\) Reihen \Go{or-eq-1610-11}{(11)} für \(\beta_1\), \(\ldots\) \(\beta_{\nu}\) in diese Gleichungen das Resultat, daß dieselben die \(\nu\) voneinander verschiedenen Wurzeln der Gleichung \Go{or-eq-1610-8}{(8)}, sowohl der Größe nach als auch für den Bereich von \(p\) darstellen. Ist allgemeiner
\[\chi(\beta_1, \beta_2, \ldots \beta_{\nu}) = 0 \tag{12a}\]
irgend eine rationale ganzzahlige Gleichung zwischen den \(\nu\) konjugierten Zahlen \(\beta_i\), so folgt aus demselben Satze, daß diese auch für den Bereich von \(p\) erfüllt ist, wenn man für die Zahlen \(\beta_i\) ihre Reihen \Go{or-eq-1610-11}{(11)} einsetzt, und daß auch umgekehrt aus dem Bestehen einer solchen Gleichung für den Bereich von \(p\) ihre Richtigkeit folgt, wenn man die Zahlen \(\beta_i\) ihrer Größe nach betrachtet.

Substituiert man in die \((\nu+1)\) Gleichungen \Go{or-eq-1610-12}{(12)} für die konjugierten Zahlen \(\beta_i\) ihre rationalen Ausdrücke \(\psi_i(\alpha_1)\) durch die primitive Zahl \(\alpha_1\) des Galoisschen Körpers \(K(\beta_1, \beta_2, \ldots \beta_{\nu})\) so bleiben die Gleichungen:
\[f(\psi_i(\alpha_1)) = 0,\quad \prod_{i}\prod_{k}(\psi_i(\alpha_1)-\psi_k(\alpha_1))-D = 0, \tag{13}\]
sowohl der Größe nach, als auch für den Bereich von \(p\) richtig, wenn man \(\alpha_1\) mit den \(n\) konjugierten Zahlen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) vertauscht; hieraus folgt, daß die Zahlen:
\[\beta_{1(l)} = \psi_1(\alpha_l), \beta_{2(l)} = \psi_2(\alpha_l), \ldots \beta_{\nu(l)} = \psi_{\nu}(\alpha_l)\]
für \(l = 1, 2, \ldots n\) jedesmal die \(\nu\) Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) in anderer Reihenfolge sowohl der Größe nach als auch für den Bereich von \(p\) darstellen. So ergeben sich \(n\) Permutationen dieser \(\nu\) Wurzeln:
\[\begin{aligned} \pi_1 &= (\beta_{1'}, \beta_{2'}, \cdots \beta_{\nu'}) \\ \pi_2 &= (\beta_{1''}, \beta_{2''}, \cdots \beta_{\nu''}) \\ &\vdots \\ \pi_n &= (\beta_{1^{(n)}}, \beta_{2^{(n)}}, \cdots \beta_{\nu^{(n)}}), \end{aligned} \tag{14}\]
bei denen die erste \(\pi_1 = (1', 2', \cdots \nu')\) die ursprüngliche Anordnung \((1, 2, \ldots \nu)\) bedeutet.

\NFolio{HN08}{345}Ich behaupte nun:

1) Die so sich ergebenden Permutationen sind dieselben, mag man die Zahlen \(\beta_i\) ihrer Größe nach oder für den Bereich von \(p\) betrachten.

2) Die \(n\) Permutationen \(\pi_i\) sind alle untereinander verschieden.

3) Sie bilden eine Gruppe, d. h. es ist allgemein \(\pi_i\pi_k = \pi_l\).

Ist nämlich z. B. der Größe nach:
\[\beta_{1''} = \psi_1(\alpha_2) = \beta_i = \psi_i(\alpha_1),\]
so besteht zwischen \(\alpha_1\) und \(\alpha_2\) die rationale Gleichung mit rationalen Koeffizienten:
\[\psi_i(\alpha_1) = \psi_1(\alpha_2),\]
und diese bleibt für den Bereich von \(p\) richtig, wenn sie der Größe nach erfüllt ist; damit ist der erste Teil unserer Behauptung bewiesen. Wären zweitens etwa die zweite und dritte Permutation der \(\beta_i\) einander gleich, so daß:
\[\beta_{i''} = \beta_{i'''}, \text{ d. h. } \psi_i(\alpha_2) = \psi_i(\alpha_3) \quad (i = 1, 2, \cdots \nu)\]
ist, so wäre auch:
\[a_1\beta_{1''} + a_2\beta_{2''} + \cdots + a_{\nu}\beta_{\nu''} = a_1\beta_{1'''} + \cdots + a_{\nu}\beta_{\nu'''},\]
d. h. es wäre \(\alpha_2 = \alpha_3\), während doch \(\alpha_1\) eine primitive Zahl des Galoisschen Körpers \(K(\alpha)\) ist. Endlich bilden diese \(n\) Vertauschungen \(\pi_i\) eine Gruppe, da sie den \(n\) Vertauschungen von \(\alpha_1\) mit den \(n\) konjugierten eindeutig zugeordnet sind. Ich nenne sie \Sp{die Galoissche Gruppe von jedem der \(\nu\) konjugierten Körper} \(K(\beta_i)\).

Es möge nun zwischen diesen \(\nu\) konjugierten Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) irgend eine rationale ganzzahlige Gleichung:
\[\EqKey{or-eq-1617-15}\psi(\beta_1, \beta_2, \cdots \beta_{\nu}) = 0 \tag{15}\]
der Größe nach oder für den Bereich von \(p\) bestehen. Substituiert man dann für die Zahlen \(\beta_i\) ihre rationalen Darstellungen \(\psi_i(\alpha_1)\) durch \(\alpha_1\) und vertauscht dann \(\alpha_1\) mit den \(n\) konjugierten Zahlen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\), so bleibt diese Gleichung sowohl der Größe nach, als auch für den Bereich von \(p\) richtig. Durch diese Vertauschungen erleiden aber die Wurzeln \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) die \(n\) Permutationen \(\pi_1\), \(\pi_2\), \(\ldots\) \(\pi_n\) ihrer Galoisschen Gruppe, d. h. aus \Go{or-eq-1617-15}{(15)} folgen von selbst die \(2n\) Gleichungen:
\[\begin{gathered} \psi(\beta_{1^{(i)}}, \beta_{2^{(i)}}, \cdots \beta_{\nu^{(i)}}) = 0 \quad (p);\quad \psi(\beta_{1^{(i)}}, \beta_{2^{(i)}}, \cdots \beta_{\nu^{(i)}}) = 0 \\ (i = 1, 2, \cdots n), \end{gathered} \tag{15a}\]
und man erhält das folgende Schlußresultat:

Man kann alle algebraischen Zahlen stets so in konvergente \(p\)-adische Potenzreihen entwickeln, daß jede zwischen ihnen der Größe nach bestehende rationale Gleichung mit rationalen \NFolio{HN08}{346}Zahlkoeffizienten auch für den Bereich von \(p\) richtig bleibt und umgekehrt. Ferner bleibt jede solche Gleichung in dem einen wie in dem anderen Sinne bestehen, wenn man auf ihre linke Seite alle Permutationen der zugehörigen Galoisschen Gruppe anwendet.

Jede rationale Gleichung zwischen bestimmten algebraischen Zahlen oder jedes System von solchen Gleichungen liefert einen algebraischen Satz, und umgekehrt kann fast jeder derartige Satz als die Interpretation eines solchen Gleichungsystemes\Sic{220} ausgesprochen werden. Ebenso ergibt jedes Gleichungssystem für den Bereich einer reellen Primzahl \(p\) eine arithmetische Wahrheit, und umgekehrt ist die ganze Arithmetik der algebraischen Zahlen nichts anderes als die Interpretation aller zwischen jenen Zahlen für den Bereich aller reellen Primzahlen bestehenden Gleichungen. Der soeben gefundene allgemeine Satz zeigt nun, daß jedem algebraischen Satze eine arithmetische Wahrheit entspricht und umgekehrt. Der Ausführung dieses Dualismus bei den speziellen algebraischen Zahlkörpern werden die Untersuchungen des folgenden Bandes zu einem großen Teile gewidmet sein.

\Center{--- Ende des ersten Bandes. ---}
\selectlanguage{german}\frenchspacing
\UnitStart{B13}{INDEX}{Sachregister}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~347--349}
\PaperTitle{\NFolio{HN08}{347}Sachregister.}
\Center{(Die Ziffern bezeichnen die Seite, auf welcher sich das betreffende Wort meistens gesperrt gedruckt findet und erklärt wird.)}
\textbf{A}bsoluter Betrag \(p\)-adischer Zahlen 6, 27.

Addition \(p\)-adischer Zahlen 24, 128.

Äquivalente \(p\)-adische Zahlen, rationale 19.

--- --- --- algebraische 136.

--- Systeme 253.

Algebraische Zahlen 96.

--- --- äquivalente 101.

--- --- ganze 98, 111, 126, 170.

--- --- --- für den Bereich von \(p\) 132, 134.

--- --- --- modulo \(p\) 119, 167.

--- --- konjugierte 97, 103.

Auflösung einer algebraischen Gleichung für den Bereich von \(p\) 159, 160.

Außerwesentliche gemeinsame Diskriminantenteiler 265, 271.

\textbf{B}asis eines Körpers 108.

\textbf{D}arstellung einer Zahl für den Bereich einer Primzahl 6.

Differente 105.

Diskriminante einer Funktion 56.

--- des Produktes zweier Funktionen 60.

--- einer algebraischen Zahl 105.

--- eines algebraischen Systemes 108.

Diskriminantenteiler, wesentliche und außerwesentliche 117, 264.

--- der zu einem Primteiler \(\mathfrak{p}\) gehörige \(D(\mathfrak{p})\) 215.

--- --- --- einer Potenz \(\mathfrak{p}^r\) gehörige \(D(\mathfrak{p}^r)\) 227.

--- gemeinsame außerwesentliche 265, 271.

Division \(p\)-adischer Zahlen 29.

Divisoren, die zu den algebraischen Zahlen gehörigen 168, 171.

--- ganze und gebrochene 171, 172, 175.

--- Multiplikation und Division der 174.

--- ihre Darstellung in der reduzierten Form 175.

--- ihre Darstellung durch algebraische Formen 310.

--- --- --- durch zweigliedrige Formen 316.

--- eines Ideales 320.

\textbf{E}inheiten, rationale für den Bereich von \(p\) 6, 21.

--- algebraische 101.

--- --- für den Bereich von \(p\) 135.

Einheitsform 252.

Einheitssystem 247.

Einheitswurzeln \((p-1)^{\text{te}}\) 83.

--- --- \(p\)-adische 80.

--- \((p^f-1)^{\text{te}}\) 186.

--- primitive \((p-1)^{\text{te}}\) 82, 83.

--- --- \((p^f-1)^{\text{te}}\) 188.

Eisensteinsche Funktionen 75.

Ergänzungskörper 295.

Ergänzungssatz in der Theorie der Potenzreste 89.

Euklidisches Verfahren zur Bestimmung des größten gemeinsamen Teilers 52.

Existenzbeweis der \(p\)-adischen Wurzeln einer Gleichung 156.

Exponent, zu dem eine Einheitswurzel gehört 81, 187.

--- --- --- --- --- paßt 191, 284.

\textbf{F}ermatscher Satz für Primteiler 183.

--- --- für ganze Divisoren 325.

Formen, primitive 316.

--- Primformen 316.

--- ganze und gebrochene 316.

Fundamentaldiskriminante 263.

--- außerwesentlicher Bestandteil der 264.

--- für einen Divisor \(\mathfrak{d}\) 241.

Fundamentalform eines Körpers 261.

--- --- --- für den Bereich einer Primzahl 262.

Fundamentalgleichung eines Körpers 263.

--- --- --- für den Bereich eines Primteilers 267.

--- ihre Zerlegung für eine reelle Primzahl als Modul 305.

Fundamentalsystem 116.

--- modulo \(p\) 120.

--- für den Bereich eines Primteilers \(\mathfrak{p}\) 214.

--- für einen Divisor \(\mathfrak{d}\) 239.

--- Charakteristische Eigenschaften der Fundamentalsysteme 242.

\NFolio{HN08}{348}Funktionen, ganzzahlige für den Bereich von \(p\) 47.

--- primitive 47.

--- primäre 64, 154.

--- rationale, mit algebraischen Koeffizienten 153.

--- unzerlegbare oder irreduktible 63.

Funktionentheorie, ihre Methoden, verglichen mit denen der Zahlentheorie 1--4, 170 Anm., 283.

\textbf{G}aloissche Gleichung 333.

--- --- für den Bereich von \(p\) 334.

--- Körper 332.

--- --- für den Bereich von \(p\) 334.

Ganze und gebrochene rationale \(p\)-adische Zahlen 33.

--- --- --- algebraische Zahlen modulo \(p\) 118.

Gaußsches Fundamentaltheorem für den Bereich der \(p\)-adischen Zahlen 156.

Grad der algebraischen Zahlen 97.

--- eines Primteilers 143.

Gleichheit rationaler \(p\)-adischer Zahlen 20, 22.

--- algebraischer Zahlen 128.

--- rationaler Funktionen für den Bereich von \(\mathfrak{p}\) 155.

„Größer“ und „Kleiner“ im Gebiete der \(p\)-adischen Zahlen 19.

Größte gemeinsame Teiler zweier Funktionen 52.

--- --- --- von Divisoren 176.

Gruppe eines Galoisschen Körpers 339.

--- eines beliebigen Körpers 345.

\textbf{H}aupteinheit 85.

Hauptteil einer gebrochenen \(p\)-adischen Zahl 34.

\textbf{I}deal 237.

--- Divisoren eines Ideales 320.

Irreduktible Funktionen im Bereiche der \(p\)-adischen Zahlen 63.

\textbf{K}oeffizientenkörper, der zu einem Primteiler gehörige 189.

Komplementäre Divisoren 246, 259.

--- Systeme 246, 248.

Kongruente ganze Zahlen 8.

--- \(p\)-adische Zahlen 20, 22, 35.

--- algebraische Zahlen 123, 127, 136.

--- --- Zahlen modulo \(\mathfrak{p}^{\varrho}\) 143, 150.

--- Funktionen 48, 154.

Körper \(K(p)\) der \(p\)-adischen Zahlen 35.

--- \(K(1)\) der rationalen Zahlen 37.

--- \(K(1, x)\) und \(K(p, x)\) 49.

--- \(K(\alpha)\) algebraischer Zahlen 102.

--- \(K(p, \alpha)\) \(p\)-adischer algebraischer Zahlen 126.

Körperdiskriminante 117.

\textbf{L}inearform, die zu einem System gehörige 252.

--- komplementäre 252.

\textbf{M}odulsystem 289.

Multiplikation \(p\)-adischer Zahlen 26, 128.

\textbf{N}äherungswerte einer rationalen Zahl für den Bereich von \(p\) 7, 20, 21, 34.

--- einer algebraischen Zahl 127, 145, 154.

--- einer Funktion 48, 154.

--- einer Zahl in bezug auf ein System 281.

Newtonsche Annäherungsmethode für den Bereich von \(p\) 72.

Norm einer algebraischen Zahl 104, 167.

--- eines Divisors 143, 177.

\textbf{O}rdnung eines Primteilers 143.

--- eines Produktes von Variablen 314.

Ordnungszahl rationaler Zahlen 6, 21.

--- algebraischer Zahlen 140.

\(p\)-adische Darstellung der rationalen Zahlen 45.

--- --- --- algebraischen Zahlen 92, 145, 328, 334, 337.

--- --- --- konjugierten Zahlen 147, 150.

--- Zahlen, algebraische 126.

--- --- rationale 16.

Partialnorm in bezug auf einen Primteiler 168.

Partialsysteme 245.

Periodische \(p\)-adische Zahlen sind rational 38.

--- \(p\)-adische algebraische Zahlen 163.

Potenzrest \(\mu^{\text{ter}}\) für den Bereich von \(p\) 87.

Primäre Funktionen 64, 154.

Primformen 316.

Primfunktionen für den Bereich von \(p\) 70, 155.

--- modulo \(p\) 77.

Primitive Zahl eines Körpers 107.

--- \((p-1)^{\text{te}}\) Wurzeln der Einheit 82, 83.

--- \((p^f-1)^{\text{te}}\) Wurzeln der Einheit 188.

--- Form, oder Einheitsform 265.

--- --- --- --- für den Bereich von \(p\) 266.

Primteiler \(\mathfrak{p}\) des Körpers \(K(p, \alpha)\) 142.

--- --- der einem Wurzelzyklus zugeordnete 165.

--- ihre Darstellung, mit Hilfe einer regulären Zahl 298.

--- --- --- durch Zerlegung der Fundamentalgleichung 305.

--- Unabhängigkeit der --- voneinander 317.

Primzahlen 4.

--- eines algebraischen Körpers \(K(p, \alpha)\) 138, 141.

\NFolio{HN08}{349}Primzahl, einfachste Gleichung einer ---, innerhalb des Koeffizientenkörpers \(K(\eta)\) 201.

Primzahlpotenz, die zu einem Primteiler gehörige 177.

Produkt zweier Systeme 246.

\textbf{R}ational abhängige algebraische Zahlen 110.

Reduzierte und nicht reduzierte \(p\)-adische rationale Zahlen 9, 21, 24.

--- --- --- --- \(p\)-adische algebraische Zahlen 128.

--- algebraische Zahlen modulo \(p\) 123.

Reguläre Primzahlen für den Bereich \(K(\alpha)\) 149.

--- Zahlen für den Bereich von \(p\) 275.

Restsystem modulo \(\mathfrak{p}\) 144.

Resultante 54.

Reziproke Systeme 246.

\textbf{S}pur einer Zahl 251.

Subtraktion \(p\)-adischer Zahlen 12, 24, 128.

\textbf{T}eilbarkeit einer Funktion durch eine andere 52.

--- --- --- --- --- --- modulo \(p\) 76.

--- einer algebraischen Zahl durch eine andere 101.

--- --- --- --- --- --- --- für den Bereich von \(p\) 120, 136.

--- einer Zahl durch eine Primteilerpotenz \(\mathfrak{p}^{\varrho}\) 143, 149, 165.

Teilbarkeit eines Divisor\Sic{221} durch einen anderen 175.

--- einer Form durch eine andere 316.

Teiler einer Funktion 47, 49, 154.

--- einer algebraischen Form 313.

Teilerfremde Funktionen 53, 155.

--- --- modulo \(p\) 77.

--- algebraische Zahlen 178.

--- Divisoren 176.

Teilkörper oder Teiler eines Körpers 107; eigentlicher Teiler 108.

\textbf{V}erzweigungsordnung eines Primteilers 219.

Verzweigungsteiler eines Körpers 235.

Verzweigungszahlen 149, 162.

\textbf{W}urzel einer Gleichung für den Bereich von \(p\) 50, 158.

--- mehrfache 51.

Wurzelzyklus, der zu einem Primteiler gehörige 209.

\textbf{Z}ahl, ganze positive 4.

Zahlensysteme mit zusammengesetzter Grundzahl \(n\) 28.

Zahlkörper s. Körper.

Zerlegbarkeit der ganzen Funktionen, Kriterien dafür 70.

Zerlegung, eindeutige der Funktionen in irreduktible Faktoren 66, 77.

Zyklus konjugierter Zahlen 165.

--- der zu einem Primteiler \(\mathfrak{p}\) gehörige 209.

\clearpage\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Hensel-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}\VolumeStart{1}{Papers, 1897--1905}
\UnitStart{1}{No. 1}{1. New foundation (1897) (1897)}
\Source{\emph{Jahresber.\ Deutsch.\ Math.-Verein.} 6 (1897), pp.~83--88}
\PaperTitle{\NFolio{HN97}{83}On a New Foundation for the Theory of Algebraic Numbers.}
\Center{By K. Hensel in Berlin.}
For several years now, the analogy between the results of the theory of algebraic functions of one variable and those of the theory of algebraic numbers has suggested to me the idea of \NFolio{HN97}{84}replacing the decomposition of algebraic numbers by means of ideal prime factors with a simpler procedure, one that corresponds exactly to expanding an algebraic function in a power series in the neighborhood of an arbitrary point. The foundations of this new theory lie in the following theorems:

If
\[f(x) = \alpha_0x^n + \alpha_1x^{n-1} + \cdots + \alpha_n = \alpha_0(x-x_1)\cdots(x-x_n) = 0\]
is an arbitrary equation of degree \(n\) with integer coefficients, then every rational function \(X = \varphi(x)\) of \(x\) with integer coefficients also satisfies an equation \(F(X) = 0\) of the same degree with integer coefficients. If we now take any such equation as a congruence with an arbitrarily high power \(p^M\) of a real prime number as modulus (say with \(M = 10000\)), the following theorem holds:

The congruence
\[F(X) \equiv 0 \ModB{\mon{p^M}}\]
has exactly as many roots as its degree indicates, however large the exponent \(M\) is taken to be, and these \(n\) roots of the congruence, \(X_1\), \(X_2\), \(\cdots\), \(X_n\), can always be expanded in power series that proceed in increasing powers of \(p\) and have at most a finite number of initial terms with negative exponents.

In general, all these expansions proceed in powers of \(p\) with \Sp{integer} exponents; that is, they can be written as follows:
\[\EqKey{en-eq-4-1}X = \frac{A_{-h}}{p^h} + \cdots + \frac{A_{-1}}{p} + A_0 + A_1p + \cdots. \tag{1}\]
For these numbers, then, we get exactly the same expansions as for an algebraic function in the neighborhood of a regular point.

For each number field there are only a limited number of exceptional primes, namely the divisors of the discriminant of the field, or, what amounts to essentially the same thing, those numbers \(p\) that occur in the discriminants of \Sp{all} the equations \(F(X) = 0\) at once.\Fn{In this second characterization of the exceptional primes, one need only leave out what are known as the inessential divisors of the discriminant of that field, which I determined in my dissertation.}

For these primes, these expansions proceed, just \NFolio{HN97}{85}as in the neighborhood of a branch point of an algebraic configuration, not in integer but in fractional rational powers of \(p\). If, then, \(\pi_1 = \sqrt[d]{p}\) is a suitably chosen \(d\)th root of \(p\), we get for one of those roots, say \(X_1\), an expansion of the following kind:
\[\EqKey{en-eq-6-2}X_1 = \frac{A_{-h}}{\pi_1^h} + \cdots + \frac{A_{-1}}{\pi_1} + A_0 + A_1\pi_1 + \cdots. \tag{2}\]

If, further, \(\pi_2\), \(\cdots\), \(\pi_d\) are the \(d\)th roots of \(p\) conjugate to \(\pi_1\), then the \(d\) conjugate expansions
\[\EqKey{en-eq-7-2a}X_i = \frac{A_{-h}}{\pi_i^h} + \cdots + \frac{A_{-1}}{\pi_i} + A_0 + A_1\pi_i + \cdots, (i = 1, 2, \cdots d) \tag{2a}\]
agree exactly with \(d\) of the \(n\) conjugate roots of \(F(X) \equiv 0\). So these \(d\) expansions are related in exactly the same way as the \(d\) branches of an algebraic function in the neighborhood of a branch point \(V_d\) of order \((d-1)\). These primes are therefore to be called \Sp{ramification numbers}.

While these results agree word for word with the corresponding theorems for algebraic functions, two remarks must now be added that distinguish higher arithmetic in principle from that other theory.

The coefficients \(A\) in the expansions \Go{en-eq-4-1}{(1)} and \Go{en-eq-6-2}{(2)} of algebraic numbers cannot, of course, be taken as arbitrary constants, as they can in the theory of functions. Instead, for each of the \(n\) conjugate expansions, they belong to a quite definite simple algebraic field. For a particular root, say \(X_1\), the coefficients \(A_{-h}\), \(\cdots\), \(A_0\), \(A_1\), \(\cdots\) are all of the form
\[A = a_0 + a_1\alpha_1 + \cdots + a_{k-1}\alpha_1^{k-1},\]
where \(\alpha_1\) is one of the \(k\) roots of an equation irreducible even modulo \(p\),
\[\varphi(\alpha) = \alpha^k + b_1\alpha^{k-1} + \cdots + b_k = (\alpha-\alpha_1)\cdots(\alpha-\alpha_k) = 0, \tag{3}\]
and where the coefficients \(a_0\), \(a_1\), \(\cdots\), \(a_{k-1}\) can take the values \(0\), \(1\), \(\cdots\), \(p-1\).

If we now replace the algebraic number \(\alpha_1\) in all the coefficients \(A_i(\alpha_1)\) of a root \(X\) in \Go{en-eq-4-1}{(1)} or \Go{en-eq-6-2}{(2)} by its conjugates \(\alpha_2\), \(\cdots\), \(\alpha_k\) in turn, we get \(k\) other expansions, which, for instance, take the following form for \Go{en-eq-4-1}{(1)}: \NFolio{HN97}{86}\[X^{(g)} = \frac{A_{-h}(\alpha_g)}{p^h} + \cdots + \frac{A_{-1}(\alpha_g)}{p} + A_0(\alpha_g) + \cdots, (g = 1, 2, \cdots k).\]
Each of these is congruent to one of the \(n\) conjugate roots \(X_1\), \(\cdots\), \(X_n\). Thus to each root (or, for a ramification number \(p\), to each cycle of roots) there belong \(k\) others, which I would like to call \Sp{connected} roots or cycles. Each arises from one of them by replacing all the coefficients \(A_i\) by their conjugates.

The second fundamental difference between the two theories comes out in the following observation: at a branch point \(V_d\), the \(d\) conjugate \(d\)th roots of \(p\) in whose powers the \(d\) expansions \Go{en-eq-7-2a}{(2a)} proceed are in general the roots of the pure equation
\[\psi(\pi) = \pi^d-p = 0. \tag{4}\]
That is, here, as in the other theory, they differ only by factors given by the \(d\) conjugate cyclotomic units \(1\), \(\omega\), \(\omega^2\), \(\ldots\), \(\omega^{d-1}\), if we take
\[\omega = \cos\frac{2\pi}{d} + i\sin\frac{2\pi}{d}.\]\Fn{In fact, those pure equations take the form
\[\psi(\pi) = \pi^d-\varepsilon p = 0,\]
where \(\varepsilon\) is a certain number of the field \(K(\alpha_1)\) not divisible by \(p\). Since it is immaterial to all the conclusions to be drawn here, I have left it out of this brief account of the theory.}

The only exception is the very special case in which the number \(d\) of conjugate roots \Go{en-eq-7-2a}{(2a)} at a branch point is divisible by the prime \(p\) under consideration. This case can occur only for very particular divisors of the discriminant of the field, namely those that are \(\leqq n\). Yet it is just these primes that have caused the subject great difficulties that have not yet been overcome. Here too the expansions of the roots are essentially the same as for ordinary branch points, so that these difficulties do not arise here at all; this seems to me proof that the theory is justified and necessary. In this case the numbers \(\pi_1\), \(\pi_2\), \(\cdots\), \(\pi_d\) can be the conjugate roots of a \Sp{non-pure} equation of degree \(d\):
\[\psi(\pi) = \pi^d + p\varepsilon_{d-1}\pi^{d-1} + p\varepsilon_{d-2}\pi^{d-2} + \cdots + p\varepsilon_0 = 0,\]
\NFolio{HN97}{87}all of whose coefficients are integers of the field \(K(\alpha_1)\) divisible by \(p\), and whose constant term \(p\varepsilon_0\) contains this prime only once. Even in this case the numbers \(\pi_i\) differ from \(\sqrt[d]{p}\) only by units; only these are no longer the cyclotomic units.

Indeed, if we set
\[\pi = \omega\cdot\sqrt[d]{p},\]
then \(\omega\) satisfies the equation
\[\omega^d + \sqrt[d]{p^{d-1}}\varepsilon_{d-1}\omega^{d-1} + \sqrt[d]{p^{d-2}}\varepsilon_{d-2}\omega^{d-2} + \cdots + \varepsilon_0 = 0.\]
That is, \(\omega\) is an algebraic integer whose norm \(\varepsilon_0\) does not contain \(p\), so it is a unit for \(p\). According as the conjugate numbers \(\pi_1\), \(\cdots\), \(\pi_d\) for a branch point \(V_d\) satisfy a pure or a mixed equation of degree \(d\), I will call it a \Sp{branch point of the first} or \Sp{of the second kind}.

As will be shown in a paper soon to appear in ``Mathematische Annalen,'' all these theorems can be established by very simple means and quite independently of the theory of ideals. The connection between this theory and the theory of ideals will now be set out briefly.

To each of the \(n\) conjugate expansions \(X_1\), \(\cdots\), \(X_n\) of a rational function \(X = \varphi(x)\) modulo \(p^M\) one can uniquely assign, just as in the theory of algebraic functions, a \Sp{place} \((p, x_1)\), \(\cdots\), \((p, x_n)\) of the corresponding algebraic configuration of numbers. Such a place \((p, x_i)\) is then \Sp{regular} or \Sp{singular} according as the corresponding expansions of all the functions \(X_i = \varphi(x_i)\) modulo \(p^M\) proceed in integer or fractional powers of \(p\), and it is a singular place or place of ramification of the first or the second kind according as the corresponding number \(\pi\) satisfies a pure or a mixed equation \(\psi(\pi) = 0\). An arbitrary number \(X\) has a zero of order \(\varrho\) at the place \((p, x_i)\) if the expansion of \(X_i\) does not begin until the power \(A_{\varrho}p^{\varrho}\) (or \(A_{\varrho}\pi^{\varrho}\), respectively), and it has a pole of order \(\varrho\) there if it begins with \(\frac{A_{-\varrho}}{p^{\varrho}}\) or \(\frac{A_{-\varrho}}{\pi^{\varrho}}\). With these definitions the connection between the two theories can be stated simply as follows:

If \(p\) is any prime and \(P\) an ideal prime divisor of \(p\) for one of the \(n\) conjugate fields, say for \(K(x_1)\), then \NFolio{HN97}{88}a place \((p, x_i)\) is assigned to it in such a way that an algebraic number \(X\) is divisible by \(P^{\varrho}\) if and only if \(X\) has a zero of order \(\varrho\) at the corresponding place, and that it contains \(P^{-\varrho}\) if \(X\) has a pole of order \(\varrho\) there. The prime divisor \(P\) is then of degree \(k\) (that is, \(Nm(P) = p^k\)) if exactly \(k\) connected places belong to the place \((p, x_i)\), and \(p\) is exactly divisible by \(P^d\) if the corresponding place \((p, x_i)\) belongs to a branch point of order \((d-1)\), which can be of the first or the second kind.

In two further papers\Fn{Über die Bestimmung der Discriminante eines algebraischen Körpers. --- Über die Fundamentalgleichung und die außerwesentlichen Discriminantenteiler eines algebraischen Körpers, Göttinger Nachrichten for 1897, issue 3.} the principles set out here have been applied to solving some problems that had not yet been solved with the help of the theory of ideals.

\selectlanguage{english}\frenchspacing
\UnitStart{2}{No. 2}{2. Expansion in power series (1901)}
\Source{\emph{Math.\ Ann.} 55 (1901), pp.~301--336}
\PaperTitle{\NFolio{HN01}{301}On the Expansion of Algebraic Numbers in Power Series.}
\Center{By}
\Center{\Name{Kurt Hensel} in Berlin.}
\Head{\SecKey{2-s1}§ 1.}
Let \(K(\omega)\) be an arbitrary field of algebraic numbers and \(n\) its degree. Let \(P\) further be a prime divisor of an arbitrary prime number \(p\) in \(K(\omega)\), and let \(k\) be the order and \(d\) the degree of \(P\), so that \(N(P) = p^k\) and \(p\) is exactly divisible by the power \(P^d\) of \(P\). Then every integral quantity \(\omega\) of \(K(\omega)\) is congruent modulo \(P\) to a single one of the \(p^k\) numbers
\[\EqKey{en-eq-21-1}A = u_0 + u_1\alpha + \cdots + u_{k-1}\alpha^{k-1}, \tag{1}\]
if the coefficients \(u_i\) are restricted to the list \(0\), \(1\), \(\cdots\), \(p-1\), and if \(\alpha\) is a number of \(K(\omega)\) that satisfies, modulo \(P\), an \emph{irreducible} congruence of degree \(k\):
\[\EqKey{en-eq-21-2}\varphi(t) = t^k + a_1t^{k-1} + \cdots + a_{k} \equiv 0 \Mod{P}, \tag{2}\]
with integer coefficients \(a_i\) reduced modulo \(p\).

If \(\pi\) is then any number of the field divisible by \(P\) but not by \(P^2\), every number \(\omega\) of \(K(\omega)\), whether integral or fractional, can be expanded in just one way in a series with an arbitrarily high power \(P^M\) of \(P\) as modulus:
\[\EqKey{en-eq-22-3}\omega \equiv A_r\pi^r + A_{r+1}\pi^{r+1} + \cdots + A_{M-1}\pi^{M-1} \Mod{P^M}. \tag{3}\]
Here the coefficients \(A_r\), \(A_{r+1}\), \(\cdots\) are polynomials in \(\alpha\) of the form \Go{en-eq-21-1}{(1)} with coefficients reduced modulo \(p\), and \(r\) is plainly the exponent of the power of \(P\) contained in \(\omega\), that is, the order number of \(\omega\) at \(P\). This assertion can be proved very simply either by passing from \(m\) to \(m+1\) or by considering the number \(p^{kM}\) of numbers of \(K(\omega)\) that are incongruent modulo \(P^M\). When a congruence like \Go{en-eq-22-3}{(3)} holds, as will often happen in what follows, for every power of the modulus, however high, provided \NFolio{HN01}{302}we compute the coefficients \(A_r\), \(A_{r+1}\), \(\cdots\) far enough, the last term and the modulus will sometimes be left out and the relation written as follows:
\[\omega \equiv A_r\pi^r + A_{r+1}\pi^{r+1} + A_{r+2}\pi^{r+2} + \cdots, \tag{3a}\]
just as when an analytic function is expanded in a power series.

Without changing this representation \Go{en-eq-22-3}{(3)} of the numbers \(\omega\) in any essential respect, we can now replace the two algebraic numbers \(\alpha\) and \(\pi\) by others suitably chosen. For \(\alpha\) we can choose any number
\[\EqKey{en-eq-23-4}\overline{\alpha} = \alpha + A_1\pi + A_2\pi^2 + \cdots \tag{4}\]
congruent to \(\alpha\) modulo \(P\); for \(\pi\), any number
\[\overline{\pi} = B_1\pi + B_2\pi^2 + \cdots \tag{4a}\]
with \(B_1 \gtrless 0\), which thus also contains \(P\) once and only once. From the many equivalent base numbers \(\overline{\alpha}\) and \(\overline{\pi}\) for the expansions \Go{en-eq-22-3}{(3)} that we get in this way, I now want to choose the simplest and most useful.

First I will determine the numbers \(A_1\), \(A_2\), \(\cdots\) in \Go{en-eq-23-4}{(4)} so that the new number \(\overline{\alpha}\) satisfies the congruence \Go{en-eq-21-2}{(2)} not merely for the first power of the modulus \(P\) but for an arbitrarily high power \(P^M\) of it. This can always be done. For if the left-hand side of \Go{en-eq-21-2}{(2)} for \(t = \alpha\) is exactly divisible by \(P^l\), where \(l \geqq 1\), the algebraic number \(\varphi(\alpha)\) has an expansion
\[\varphi(\alpha) = C_l\pi^l + C_{l+1}\pi^{l+1} + \cdots,\]
where \(l \geqq 1\) and \(C_l \gtrless 0\). If we then replace \(\alpha\) by
\[\overline{\alpha} = \alpha + A_l\pi^l,\]
we get
\[\begin{aligned} \varphi(\overline{\alpha}) &\equiv \varphi(\alpha+A_l\pi^l) = \varphi(\alpha) + A_l\pi^l\varphi'(\alpha) + \cdots \\ &\equiv \pi^l(C_l + A_l\varphi'(\alpha)) + \cdots. \end{aligned}\]
Thus if \(\varphi'(\alpha)\) is not divisible by \(P\), the term of order \(l\) in the expansion of \(\varphi(\overline{\alpha})\) also vanishes for
\[A_l \equiv -\frac{C_l}{\varphi'(\alpha)} \Mod{P},\]
and by continuing this procedure we can make the number \(\overline{\alpha}\) satisfy the congruence
\[\varphi(\overline{\alpha}) \equiv 0 \Mod{P^M}\]
for every power of \(P\), however high, as modulus, without changing the integer coefficients \(a_1 \cdots a_k\) of the function \(\varphi\) in \Go{en-eq-21-2}{(2)}.

\NFolio{HN01}{303}But it is very easy to see that the derivative
\[\varphi'(\alpha) = k\alpha^{k-1} + (k-1)a_1\alpha^{k-2} + \cdots + a_{k-1}\]
of the function \(\varphi(\alpha)\), irreducible modulo \(p\), can never be divisible by \(P\). If it were, all the numerical coefficients \(ha_{k-h}\) would have to contain the prime \(p\); in other words, all the coefficients \(a_{k-h}\) for which the corresponding exponent \(h\) does not contain \(p\) would have to be divisible by \(p\) and thus be zero. But then \(\varphi(t)\) would involve only \(t^p\), so that
\[\varphi(t) = \psi(t^p) \equiv (\psi(t))^p \Mod{p};\]
that is, \(\varphi(t)\) would be reducible modulo \(p\), q. c. p.\Qm{1}\Qt{1}{``which is contrary to the hypothesis''}

We can therefore assume a priori that the number \(\alpha\) has been chosen in \(K\) so that the congruence \Go{en-eq-21-2}{(2)} holds for an arbitrarily high power of \(P\), and this is what we will assume from now on.

The corresponding argument for the second number \(\pi\) is a little less simple. Since \(P\) has degree \(d\) by hypothesis, the quotient \(\frac{\pi^d}{p}\) is of order exactly zero. We can therefore determine \(d\) numbers \(B_0\), \(B_1\), \(\cdots\), \(B_{d-1}\) of the field \(K(\alpha)\) so that the sum
\[\frac{\pi^d}{p} + B_{d-1}\pi^{d-1} + B_{d-2}\pi^{d-2} + \cdots + B_0 = B'\]
is divisible at least by \(P^d\). To do this we must choose for \(B_{d-1}\), \(\cdots\), \(B_0\) the negatives of the coefficients in the expansion of \(\frac{\pi^d}{p}\) in powers of \(\pi\); in particular, \(B_0\) is certainly nonzero. Since, further, \(B'\) is of order at least \(d\), we have in just the same way
\[\frac{B'}{p} + B_{d-1}'\pi^{d-1} + B_{d-2}'\pi^{d-2} + \cdots + B_0' = B'',\]
where \(B''\) is again divisible at least by \(P^d\); likewise, we have
\[\begin{array}{l} \frac{B''}{p} + B_{d-1}''\pi^{d-1} + B_{d-2}''\pi^{d-2} + \cdots + B_0'' = B''', \\ \hdotsfor{1} \end{array}.\]
If we now substitute each of these values into the preceding equation and clear the denominators, we get the following congruence of degree \(d\) for \(\pi\), which holds for an arbitrarily high power \(P^M\):
\[\EqKey{en-eq-27-5}\psi(\pi) = \pi^d + pC_{d-1}\pi^{d-1} + pC_{d-2}\pi^{d-2} + \cdots + pC_0 \equiv 0 \Mod{P^M}. \tag{5}\]
The number \(\pi\) is therefore a root of the congruence
\[\psi(\tau) \equiv 0 \Mod{P^M},\]
whose coefficients \(C_i\) are determined by the equations
\[\EqKey{en-eq-27-5a}C_i = B_i + pB_i' + p^2B_i'' + \cdots. \tag{5a}\]
Thus all the coefficients \(pC_i\) are numbers divisible by \(p\) \NFolio{HN01}{304}in the field \(K(\alpha)\), and the last of them, \(pC_0 = p(B_0 + \cdots)\), certainly contains no power of \(p\) higher than the first. Here, however, the coefficients \(C_i\) are not in general polynomials in \(\alpha\) with integer coefficients reduced modulo \(p\). Rather, the higher we take the power \(P^M\), the larger these coefficients \(C_i\) in \Go{en-eq-27-5a}{(5a)} become.

But I will now show that the number \(\pi\) can always be replaced by an equivalent number \(\overline{\pi}\) for which the corresponding coefficients \(\overline{C}_i\), just as before with the function \(\varphi(t)\), have the same values once and for all, however high we take the power \(P^M\). The argument is as follows:

Consider the individual terms \(p^hB_i^{(h-1)}\pi^i\) that make up the function \(\psi(\pi)\) in \Go{en-eq-27-5}{(5)} by \Go{en-eq-27-5a}{(5a)}. At the divisor \(P\) they all have different orders, namely \(hd+i\); only the two extreme terms \(\pi^d\) and \(pB_0\) have the same order number \(d\). We now divide the function \(\psi(\pi)\) into two parts, \(\psi_0(\pi)\) and \(\psi_1(\pi)\). The first is to contain all and only the terms whose order number is \(\leqq \varkappa\), where \(\varkappa\) is an arbitrary number to be determined later, and \(\psi_1(\pi)\) consists of all the remaining terms. If we then move \(\psi_1(\pi)\) to the right-hand side in \Go{en-eq-27-5}{(5)} and expand this number again in powers of \(\pi\), as in \Go{en-eq-22-3}{(3)}, we get the congruence
\[\EqKey{en-eq-29-6}\psi_0(\pi) \equiv D_l\pi^l + D_{l+1}\pi^{l+1} + \cdots, \tag{6}\]
where \(l > \varkappa\) and where \(D_l \gtrless 0\) is required. Thus \(\psi_0(\pi)\) is of order exactly \(l\) at \(P\).

I will now show that if \(\varkappa\) is chosen large enough, we can replace the number \(\pi\) by an equivalent number \(\overline{\pi} = \pi+\lambda\pi^r\) for which \(\psi_0(\overline{\pi})\) is, at \(P\), not of order \(l\) but at least of order \((l+1)\). If we continue the same procedure, we eventually get an equivalent number \(\pi_0\) for which \(\psi_0(\pi_0)\) is of arbitrarily high order. That is, \(\pi_0\) then satisfies the congruence
\[\psi_0(\pi_0) \equiv 0 \Mod{P^M},\]
while \(\psi_0(\pi_0)\) consists of only a finite number of terms fixed a priori, namely those whose order is \(\leqq \varkappa\). And that is what had to be proved.

If we now replace \(\pi\) in \(\psi_0(\pi)\) by \(\overline{\pi} = \pi+\lambda\pi^r\), it follows from \Go{en-eq-29-6}{(6)} that
\[\EqKey{en-eq-31-7}\begin{aligned} \psi_0(\overline{\pi}) = \psi_0(\pi+\lambda\pi^r) &= \psi_0(\pi) + \lambda\pi^r\cdot\psi_0'(\pi) + \lambda^2\pi^{2r}\frac{\psi_0''(\pi)}{2!} + \cdots \\ &\equiv (D_l\pi^l + D_{l+1}\pi^{l+1} + \cdots) + \lambda\pi^r\psi_0'(\pi) + \cdots \end{aligned}. \tag{7}\]
\NFolio{HN01}{305}The numbers
\[\EqKey{en-eq-31-7a}\psi_0'(\pi), \frac{\psi_0''(\pi)}{2!}, \frac{\psi_0'''(\pi)}{3!}, \cdots \frac{\psi_0^{(d)}(\pi)}{d!} \tag{7a}\]
on the right-hand side are all such that no two terms of one and the same number \(\frac{\psi_0^{(i)}(\pi)}{i!}\) have the same order number, since all these derivatives are polynomials in \(\pi\) of degree less than \(d\), whose coefficients contain only integer powers of \(p\). Each of these \(d\) numbers \Go{en-eq-31-7a}{(7a)} therefore has the order number of its lowest term, which is easy to identify. Let
\[\varrho_1, \varrho_2, \cdots \varrho_d \tag{7b}\]
be the order numbers of the \(d\) numbers \Go{en-eq-31-7a}{(7a)}. Plainly they remain unchanged when \(\pi\) is replaced by an equivalent number \(\overline{\pi}\), and likewise when \(\psi_0(\pi)\) is replaced by the full function \(\psi(\pi)\), since in both cases only terms of higher order are added and these cannot cancel the initial terms. On the right-hand side of \Go{en-eq-31-7}{(7)}, the individual products \(\lambda\pi^r\psi_0'(\pi)\), \(\lambda^2\pi^{2r}\frac{\psi_0''(\pi)}{2!}\), \(\cdots\) then have the respective order numbers
\[\varrho_1+r, \varrho_2+2r, \cdots \varrho_d+dr.\]
Let \(r_0\) now be the smallest number for which the first term \(\lambda\pi^r\psi_0'(\pi)\) is of lower order than all the terms that follow it, that is, for which
\[\varrho_1+r_0 < \varrho_i+ir_0 \quad (i = 2, 3, \cdots d)\]
holds. This gives the condition
\[\EqKey{en-eq-31-7d}r_0 > -\frac{\varrho_i-\varrho_1}{i-1} \quad (i = 2, 3, \cdots d) \tag{7d}\]
on \(r_0\), and so a lower bound. If \(r\) is then any number \(\geqq r_0\), in the expansion
\[\EqKey{en-eq-31-7e}\psi_0(\pi+\lambda\pi^r) = \psi_0(\pi) + \lambda\pi^r\psi_0'(\pi) + \lambda^2\pi^{2r}\frac{\psi_0''(\pi)}{2!} + \cdots \tag{7e}\]
all the subsequent terms are of higher order than the initial term \(C\lambda\pi^{r+\varrho_1}\) of \(\lambda\pi^r\psi_0'(\pi)\). Thus by \Go{en-eq-31-7e}{(7e)} and \Go{en-eq-29-6}{(6)} we have
\[\EqKey{en-eq-31-8}\begin{aligned} \psi_0(\overline{\pi}) &= \psi_0(\pi) + C\lambda\pi^{r+\varrho_1} + \cdots \\ &\equiv (D_l\pi^l + \cdots) + (C\lambda\pi^{r+\varrho_1} + \cdots). \end{aligned} \tag{8}\]
We now settle the still arbitrary decomposition of \(\psi(\tau)\) into \(\psi_0(\tau)\) and \(\psi_1(\tau)\) by including in \(\psi_0(\pi)\) all the terms whose order numbers are equal to or less than \(r_0+\varrho_1\). Then in \Go{en-eq-31-8}{(8)} \(D_l\pi^l\) is certainly of order higher than \((r_0+\varrho_1)\). If we choose \(r\) so that \(r+\varrho_1 = l\), that is, so that \(r = l-\varrho_1\), then \(r \geqq r_0\). \NFolio{HN01}{306}The expansion in the second parenthesis of \Go{en-eq-31-8}{(8)} therefore certainly begins with the \emph{lowest} term \(C\lambda\pi^l\); that is, we have
\[\psi_0(\overline{\pi}) = \psi_0(\pi+\lambda\pi^r) \equiv (D_l+C\lambda)\pi^l + \cdots, \tag{8a}\]
and by suitably choosing \(\lambda\) \(\left(\text{namely by } \lambda \equiv -\frac{D_l}{C} \Mod{P}\right)\) we can make this initial term vanish, and by proceeding in the same way arbitrarily many further terms as well. If we now put this last result together with the one found earlier, we get the theorem:

Every number \(\omega\) of the field \(K\) can be expanded uniquely in the series
\[\omega \equiv A_r\pi^r + A_{r+1}\pi^{r+1} + \cdots \Mod{P^M}\]
for every power of \(P\), however high. The two expansion numbers \(\alpha\) and \(\pi\) can be chosen in the field \(K(\omega)\) in such a way that \(\alpha\) satisfies the congruence
\[\EqKey{en-eq-32-9}\varphi(t) = t^k + a_{k-1}t^{k-1} + \cdots + a_0 \equiv 0 \Mod{P^M} \tag{9}\]
with integer coefficients reduced modulo \(p\) for every power of \(P\), however high. Likewise, the number \(\pi\) can be chosen in \(K\) so that for every power of \(P\), however high, it satisfies a congruence
\[\EqKey{en-eq-32-10}\psi(\tau) = \tau^d + pC_{d-1}\tau^{d-1} + pC_{d-2}\tau^{d-2} + \cdots + pC_0 \equiv 0 \Mod{P^M} \tag{10}\]
all of whose coefficients are divisible by \(p\), and whose last coefficient \(pC_0\) contains \(p\) only once. The coefficients \(C_i\) of this congruence are polynomials in \(\alpha\) with integer coefficients; these numerical coefficients need not be reduced modulo \(p\), but they certainly lie below a fixed bound for every power of \(P^M\) used as modulus, however high.

\Head{\SecKey{2-s2}§ 2.}
In general the congruence \Go{en-eq-32-10}{(10)}, of which the expansion number \(\pi\) is a root, becomes extraordinarily simple: it reduces to a pure congruence
\[\EqKey{en-eq-34-1}\psi(\tau) = \tau^d-Cp \equiv 0 \Mod{P^M}, \tag{1}\]
in which \(C = a_0 + a_1\alpha + \cdots + a_{k-1}\alpha^{k-1}\) is a polynomial in \(\alpha\) with coefficients reduced modulo \(p\). This choice of \(\psi(\tau)\) can fail only in the quite singular case in which the degree \(d\) of the divisor is divisible by the prime \(p\). This case can obviously occur only for \emph{certain} divisors \(p\) of the discriminant of the field, which can themselves be no greater than the degree \(n\) of the field under consideration. Yet it is precisely these quite singular cases that have until now shown anomalies that could not be removed, whereas with the procedure followed \NFolio{HN01}{307}here there is never an exception to the results to be derived later.

Suppose first that
\[\psi(\tau) = \tau^d + pC_{d-1}\tau^{d-1} + \cdots + pC_0\]
and that \(d\) is not divisible by \(p\). Then the order number \(\varrho_1\) of
\[\psi'(\pi) = d\pi^{d-1} + p(d-1)C_{d-1}\pi^{d-2} + \cdots + pC_1\]
is exactly \(d-1\), since the first term has this order and all the following terms are divisible by \(p\), hence at least by \(P^d\). In just the same way it follows that for all the higher derivatives \(\frac{\psi^{(i)}(\pi)}{i!}\) their order numbers satisfy
\[\varrho_i \geqq d-i.\]
Thus in this case the numbers occurring in \Go{en-eq-31-7d}{(7d)} of the preceding section satisfy
\[\frac{\varrho_1-\varrho_i}{i-1} \leqq \frac{(d-1)-(d-i)}{i-1} = 1.\]
So in this case we can take \(r_0 = 2\) and be sure that in the expansion of \(\psi(\pi+\lambda\pi^2) = \psi(\pi) + \lambda\pi^2\psi'(\pi) + \cdots\) all the subsequent terms are of higher order than the initial term of \(\lambda\pi^2\psi'(\pi)\), which has order number \(d+1 = 2+(d-1)\). In this case, then, by the procedure set out in the preceding section we can remove from \(\psi(\pi)\) all terms of order higher than \(d\), that is, all but the two terms occurring in \Go{en-eq-34-1}{(1)}. So in this case we can take the function \(\psi(\tau)\) to be given in the form \Go{en-eq-34-1}{(1)} from the outset.

Now suppose \(d\) is divisible by \(p\), so that
\[d = p^se,\]
where \(s > 0\) and \(e\) no longer contains the prime \(p\). Then the order number \(\varrho_1\) of
\[\psi'(\pi) = d\pi^{d-1} + p(d-1)C_{d-1}\pi^{d-2} + \cdots + pC_1\]
is at most that of the initial term \(d\pi^{d-1}\), since this term certainly occurs in \(\psi'(\pi)\) and can never cancel. That is,
\[\varrho_1 \leqq sd+d-1,\]
whereas for all the subsequent order numbers we have
\[\varrho_i \geqq d,\]
since all the derivatives \(\frac{\psi^{(i)}(\pi)}{i!}\) are divisible at least by \(p \sim P^d\). In this case, then,
\[\frac{\varrho_1-\varrho_i}{i-1} \leqq sd+d-1-d = sd-1.\]
\NFolio{HN01}{308}So if we take
\[r_0 = sd\]
here, then \(r_0 > 1\) as well, and in the expansion of
\[\psi(\pi+\lambda\pi^{sd}) = \psi(\pi) + \lambda\pi^{sd}\psi'(\pi) + \lambda^2\pi^{2sd}\frac{\psi''(\pi)}{2!} + \cdots\]
we can be sure that all the subsequent terms are of higher order than the initial term of \(\lambda\pi^{sd}\psi'(\pi)\), which in turn has order at most
\[2sd+d-1.\]
Thus by changing the expansion number \(\pi\) by adding terms \(\lambda\pi^{sd} + \mu\pi^{sd+1} + \cdots\) (that is, terms of the same or higher order than \(p^s\)), we can remove from \(\psi(\pi)\) every term whose order number exceeds the bound \(2sd+d-1\). But since the product \(p^{2s}\pi^{d-1}\) also has this order number, the correctness of the following theorem, which holds in this most general case, is easy to see:

If the order number \(d = p^se\) of the prime divisor \(P\) is divisible by \(p\), the expansion number \(\pi\) can always be chosen in the field \(K\) so that for every power, however high, of the modulus \(P\), \(\pi\) satisfies a congruence
\[\psi(\tau) = \tau^d + pC_{d-1}\tau^{d-1} + \cdots + pC_0 \equiv 0 \Mod{P^M},\]
whose coefficients
\[C_i = c_0 + c_1\alpha + \cdots + c_{k-1}\alpha^{k-1}\]
are polynomials in \(\alpha\) with numerical coefficients \(c_k\) reduced modulo \(p^{2s-1}\).

\noindent If, for example, \(d\) is divisible only by the first power of \(p\), the coefficients \(c_k\) in the function \(\psi(\tau)\) are reduced modulo \(p\).

In particular cases the function \(\psi(\tau)\) can be reduced still further. These special cases, however, are of no particular interest for now. I will have to go into them more closely in another connection, since they yield precisely the true invariants of the individual fields \(K(\omega)\) that have not yet been considered. For the investigation carried out here, all that matters is that there is always an upper bound that can be specified for the size of the coefficients \(C_i\).

\Head{\SecKey{2-s3}§ 3.}
Up to now we have considered the field \(K(\omega)\) on its own and have left its \(n-1\) conjugate fields entirely aside. But all the results derived so far still hold if, in any Galois field \(\mathfrak{K}\) containing all \(n\) fields conjugate to \(K(\omega)\), \NFolio{HN01}{309}we consider the algebraic numbers \(\omega\) at a prime divisor. For if \(\mathfrak{p}\) is one \emph{of the} prime divisors of \(p\) in this field \(\mathfrak{K}\) and divides \(P\), then any congruence for an arbitrarily high power of \(P\) also holds for any power \(\mathfrak{p}^M\) of \(\mathfrak{p}\).

I now change the notation used so far by denoting the algebraic numbers \(\omega\) by \(\omega_1\); in each case let \(\omega_2\), \(\omega_3\), \(\cdots\), \(\omega_n\) be the \(n-1\) numbers conjugate to \(\omega_1\).

For a power \(\mathfrak{p}^M\) of the Galois prime divisor just introduced, all the \((n-1)\) numbers \(\omega_2\), \(\cdots\), \(\omega_n\) conjugate to \(\omega_1\) can now be expanded in series in just the same way as \(\omega_1\) before. Their expansion numbers \((\alpha', \pi')\), \((\alpha'', \pi'')\), \(\cdots\) are determined in the same way from those prime divisors \(P'\), \(P''\), \(\cdots\) in \(K(\omega_2)\), \(K(\omega_3)\), \(\cdots\) that are also divisible by the same Galois divisor \(\mathfrak{p}\), and from their order and degree numbers \((k', d')\), \((k'', d'')\), \(\cdots\).

I now return to the series expansions that hold for \(K(\omega_1)\) and consider, alongside this number field, the fields of algebraic numbers defined by the two \emph{equations}:
\[\begin{aligned} \varphi(t) &= t^k + a_{k-1}t^{k-1} + \cdots + a_0 = 0, \\ \psi(\tau) &= \tau^d + pC_{d-1}\tau^{d-1} + \cdots + pC_0 = 0 \end{aligned}, \tag{1}\]
where \(\varphi(t)\) and \(\psi(\tau)\) denote the left-hand sides of the \emph{congruences} \Go{en-eq-32-9}{(9)} and \Go{en-eq-32-10}{(10)} of \Go{en-2-s1}{§ 1}, whose roots modulo \(\mathfrak{p}^M\) were the expansion numbers \(\alpha\) and \(\pi\) of \(K(\omega)\). Let
\[\alpha_1, \alpha_2, \cdots \alpha_k\]
be the \(k\) conjugate roots of the first equation, so that
\[\EqKey{en-eq-44-1a}\varphi(t) = (t-\alpha_1)(t-\alpha_2)\cdots(t-\alpha_k), \tag{1a}\]
and likewise let
\[\pi_1^{(1)}, \pi_2^{(1)}, \cdots \pi_d^{(1)}\]
be the roots of the second equation
\[\EqKey{en-eq-44-1b}\psi_1(\tau) = \tau^d + pC_{d-1}^{(1)}\tau^{d-1} + \cdots + pC_0^{(1)} = \left(\tau-\pi_1^{(1)}\right)\cdots\left(\tau-\pi_d^{(1)}\right) \tag{1b}\]
when, in the coefficients \(C_{d-1}\), \(\cdots\), \(C_0\), \(\alpha\) is replaced by the first root \(\alpha_1\) of \(\varphi(\alpha) = 0\). In the same way, in general, let
\[\pi_1^{(i)}, \pi_2^{(i)}, \cdots \pi_d^{(i)} \quad (i = 1, \cdots k)\]
be the roots of the conjugate equation
\[\psi_i(\tau) = \tau^d + pC_{d-1}^{(i)}\tau^{d-1} + \cdots + pC_0^{(i)} = \left(\tau-\pi_1^{(i)}\right)\cdots\left(\tau-\pi_d^{(i)}\right) \tag{1c}\]
when \(\alpha\) is replaced by \(\alpha_i\) in the coefficients of the equation.

\NFolio{HN01}{310}Since the first equation is irreducible even modulo \(p\) and hence certainly irreducible in the ordinary sense, and since, further, the second equation \Go{en-eq-44-1b}{(1b)} is irreducible in the field \(K(\alpha_1)\) by Eisenstein's well-known theorem, the totality of all rational functions of \(\alpha_1\) and \(\pi_1^{(1)}\) forms a field \(K\left(\alpha_1, \pi_1^{(1)}\right)\) of degree
\[\nu = kd,\]
whose \(\nu\) conjugates are the fields \(K\left(\alpha_i, \pi_g^{(i)}\right)\).

For the rest of the investigation we now take as our basis one of the Galois fields containing both the \(n\) conjugate fields \(K(\omega_h)\) and the \(\nu\) fields \(K\left(\alpha_i, \pi_g^{(i)}\right)\) just considered, and let \(\mathfrak{p}\) again be a prime divisor of that field contained in \(P\).

Then the following theorem holds:

The expansion numbers \(\alpha\) and \(\pi\) for the field \(K(\omega_1)\) are congruent, for an arbitrarily high power of \(\mathfrak{p}\), to a root of the equations \(\varphi(\alpha) = 0\) and \(\psi(\pi) = 0\), respectively; that is,
\[\alpha \equiv \alpha_1,\quad \pi \equiv \pi_1^{(1)} \Mod{\mathfrak{p}^M},\]
if \(\alpha_1\) and \(\pi_1^{(1)}\) are suitably chosen from among the conjugate roots of those equations.

For if \(\alpha\) is the first of the two expansion numbers determined in \Go{en-2-s1}{§ 1} for \(K(\omega_1)\), then by \Go{en-eq-44-1a}{(1a)} we have
\[\varphi(\alpha) = (\alpha-\alpha_1)(\alpha-\alpha_2)\cdots(\alpha-\alpha_k) \equiv 0 \Mod{\mathfrak{p}^M}.\]
Thus one or more of the factors on the right must be divisible by \(\mathfrak{p}\). But the second possibility cannot occur: if, for example, \((\alpha-\alpha_1)\) and \((\alpha-\alpha_2)\) both contained this divisor, then so would their difference \(\alpha_1-\alpha_2\) and hence the product of differences \(\prod(\alpha_i-\alpha_k)\), that is, the discriminant \(D(\varphi)\) of \(\varphi(\alpha)\). So \(D(\varphi)\) would be divisible by the prime \(p\), and this is ruled out by the irreducibility of \(\varphi(t)\) modulo \(p\). Thus a single one of the \(k\) linear factors, say \((\alpha-\alpha_1)\), is divisible by \(\mathfrak{p}^M\); that is, we have indeed
\[\EqKey{en-eq-49-2}\alpha \equiv \alpha_1 \Mod{\mathfrak{p}^M}. \tag{2}\]

If, further, \(\pi\) is the second expansion number for \(K(\omega_1)\), then by \Go{en-eq-49-2}{(2)} we have
\[\psi(\pi, \alpha) \equiv \psi(\pi, \alpha_1) \equiv \psi_1(\pi) \Mod{\mathfrak{p}^M},\]
and so
\[\psi(\pi) \equiv \psi_1(\pi) = \left(\pi-\pi_1^{(1)}\right)\left(\pi-\pi_2^{(1)}\right)\cdots\left(\pi-\pi_d^{(1)}\right) \equiv 0 \Mod{\mathfrak{p}^M}.\]
Again, it is easy to show that one, and only one, of these \(d\) linear factors is itself divisible \NFolio{HN01}{311}by an arbitrarily high power of \(\mathfrak{p}\), while the order numbers of all the other factors must stay below a bound that can be specified a priori as \(M\) is taken larger and larger.

Indeed, if two of these factors, say \(\left(\pi-\pi_1^{(1)}\right)\) and \(\left(\pi-\pi_2^{(1)}\right)\), both contained an arbitrarily high power \(\mathfrak{p}^{\mathfrak{M}}\) of \(\mathfrak{p}\), then their difference \(\pi_1^{(1)}-\pi_2^{(1)}\), and hence also the discriminant of the equation \(\psi_1(\pi) = 0\),
\[D(\psi) = \prod_{g \gtrless h}\left(\pi_g^{(1)}-\pi_h^{(1)}\right),\]
would be divisible at least by \(\mathfrak{p}^{\mathfrak{M}}\). But this is not so once \(\mathfrak{M}\) is taken greater than the order number of that discriminant of the equation at \(\mathfrak{p}\). Thus there is indeed one and only one of those \(d\) factors, say \(\pi-\pi_1^{(1)}\), divisible by \(\mathfrak{p}^M\); that is, for every power of \(\mathfrak{p}\), however high, we have
\[\pi \equiv \pi_1^{(1)} \Mod{\mathfrak{p}^M},\]
and so the assertion made above for \(\alpha\) and \(\pi\) is proved in full. From now on, then, we can and shall use as expansion numbers not the two numbers \(\alpha\) and \(\pi\) of the field \(K(\omega)\) but the numbers \(\alpha_1\) and \(\pi_1^{(1)}\) found here in the field \(K\left(\alpha_1, \pi_1^{(1)}\right)\) of order \(\nu\). We find in this way that the number \(\omega\) is congruent modulo \(\mathfrak{p}^M\) to a number
\[\omega^{(0)} = A_r^{(1)}\pi_1^{(1)^{r}} + A_{r+1}^{(1)}\pi_1^{(1)^{r+1}} + \cdots\]
belonging to the field \(K\left(\alpha_1, \pi_1^{(1)}\right)\) and of order only \(\nu\). It follows at once that every number \(\overline{\omega} = \varphi(\omega)\) of the field \(K(\omega)\) is also congruent to the corresponding number \(\overline{\omega}^{(0)} = \varphi(\omega^{(0)})\) of the field \(K\left(\alpha_1, \pi_1^{(1)}\right)\); that is, the entire field \(K(\omega)\) is mapped uniquely and reversibly modulo \(\mathfrak{p}^M\) onto the field \(K\left(\alpha_1, \pi_1^{(1)}\right)\).

In exactly the same way we can show that all \(n\) conjugate fields
\[K(\omega_1),\quad K(\omega_2),\quad \cdots K(\omega_n)\]
are uniquely mapped, for one and the same divisor \(\mathfrak{p}^M\), onto \(n\) other fields
\[K\left(\alpha_1, \pi_1^{(1)}\right), K\left(\alpha_1', \pi_1'^{(1)}\right), \cdots K\left(\alpha_1^{(n)}, \pi_1^{(n)}\right)\]
of lower order, which are found in exactly the same way as the first, \(K\left(\alpha_1, \pi_1^{(1)}\right)\).

\NFolio{HN01}{312}\Head{\SecKey{2-s4}§ 4.}
Let \(\omega_1\) now be an arbitrary integer of the field of order \(n\) considered above, let \(\omega_1\), \(\omega_2\), \(\cdots\), \(\omega_n\) be its conjugates, and let
\[F(\omega) = (\omega-\omega_1)(\omega-\omega_2)\cdots(\omega-\omega_n) = \omega^n + b_{n-1}\omega^{n-1} + \cdots + b_0 = 0 \tag{1}\]
be the equation with integer coefficients of which they are the roots. Let \(K(\omega_1)\), \(K(\omega_2)\), \(\cdots\), \(K(\omega_n)\) be the corresponding \(n\) conjugate fields. If \(\omega_1^{(0)}\), \(\omega_2^{(0)}\), \(\cdots\), \(\omega_n^{(0)}\) are then the \(n\) series found in the preceding section, in the fields \(K\left(\alpha_1, \pi_1^{(1)}\right)\), \(K\left(\alpha_1', \pi_1'^{(1)}\right)\), \(\cdots\), to which these numbers are congruent modulo \(\mathfrak{p}^M\), where \(\mathfrak{p}\) now denotes a prime divisor of the field
\[K\left(\omega_1, \omega_2, \cdots \omega_n; \omega_1^{(0)}, \omega_2^{(0)}, \cdots \omega_n^{(0)}\right),\]
then for this modulus and for a variable \(\omega\) we have the congruence
\[\EqKey{en-eq-54-2}F(\omega) \equiv \left(\omega-\omega_1^{(0)}\right)\left(\omega-\omega_2^{(0)}\right) \cdots \left(\omega-\omega_n^{(0)}\right) \Mod{\mathfrak{p}^M}. \tag{2}\]
It follows that in general
\[F\left(\omega_i^{(0)}\right) \equiv 0 \Mod{\mathfrak{p}^M} \quad (i = 1, 2, \cdots n),\]
so each of these series is a root of the congruence \(F(\omega) \equiv 0 \Mod{\mathfrak{p}^M}\).

All these numbers \(\omega_1^{(0)}\), \(\omega_2^{(0)}\), \(\cdots\), \(\omega_n^{(0)}\) are incongruent modulo \(\mathfrak{p}^M\), for otherwise by \Go{en-eq-54-2}{(2)} the discriminant of the equation \(F(\omega)\) would be divisible by \(\mathfrak{p}^M\) and so would have to be identically zero, although \(\omega_1\) is by hypothesis of order \(n\). If, further, \(\overline{\omega}\) is any algebraic number that also satisfies the congruence \(F(\omega) \equiv 0\) for the \(M\)th power of \(\mathfrak{p}\) or of a prime divisor \(\overline{\mathfrak{p}}\) of \(\mathfrak{p}\) in an extension field, then it follows from the congruence
\[\EqKey{en-eq-55-2a}F(\overline{\omega}) \equiv \left(\overline{\omega}-\omega_1^{(0)}\right)\left(\overline{\omega}-\omega_2^{(0)}\right)\cdots\left(\overline{\omega}-\omega_n^{(0)}\right) \equiv 0 \Mod{\overline{\mathfrak{p}}^M} \tag{2a}\]
that \(\overline{\omega}\) must be congruent to one and only one of the \(n\) numbers \(\omega_i^{(0)}\) for an arbitrarily high power of a prime divisor \(\overline{\mathfrak{p}}\) of \(\mathfrak{p}\) in the field \(K\left(\omega_i^{(0)}, \omega_i, \overline{\omega}\right)\).

But we can also define these \(n\) numbers \(\omega_i^{(0)}\) simply as roots of the congruence
\[\EqKey{en-eq-56-3}F(\omega) \equiv 0 \Mod{p^M}, \tag{3}\]
where \(p\) denotes the real prime number belonging to the divisor \(\mathfrak{p}\). To prove this, for example, for the first root of the congruence, \(\omega_1^{(0)}\), I substitute it in \(F(\omega)\), expand \(F(\omega_1^{(0)})\) in powers of \(\alpha_1\) and \(\pi_1^{(1)}\), and then use the equations \(\varphi(\alpha_1) = 0\), \(\psi_1(\pi_1^{(1)}) = 0\) to reduce it to degree \((k-1)\) in \(\alpha_1\) and degree \((d-1)\) in \(\pi_1^{(1)}\), respectively. The congruence \(F(\omega_1^{(0)}) \equiv 0 \Mod{\mathfrak{p}^M}\) then becomes
\[\EqKey{en-eq-56-4}F\left(\omega_1^{(0)}\right) \equiv \sum_{g=0}^{k-1}\sum_{h=0}^{d-1} a_{gh}\alpha_1^g\pi_1^{(1)^{h}} \equiv 0 \Mod{\mathfrak{p}^M}, \tag{4}\]
\NFolio{HN01}{313}or, more simply written,
\[\EqKey{en-eq-56-4a}F\left(\omega_1^{(0)}\right) \equiv A_0^{(0)} + A_1^{(0)}\pi_1^{(1)} + \cdots + A_{d-1}^{(0)}\pi_1^{(1)^{d-1}} \equiv 0 \Mod{\mathfrak{p}^M}, \tag{4a}\]
where the coefficients \(A_i^{(0)}\) are polynomials of degree \((k-1)\) in \(\alpha_1\) with integer coefficients. I will now show that the \(\nu\) algebraic numbers
\[\alpha_1^g\pi_1^{(1)^{h}} \quad \left(\begin{aligned} g &= 0, 1, \cdots k-1 \\ h &= 0, 1, \cdots d-1 \end{aligned}\right) \tag{5}\]
are rationally independent modulo \(\mathfrak{p}^M\), so that a congruence \Go{en-eq-56-4}{(4)} or \Go{en-eq-56-4a}{(4a)} can hold if and only if all the \(\nu\) individual terms \(a_{gh}\alpha_1^g\pi_1^{(1)^{h}}\) are themselves divisible by \(\mathfrak{p}^M\). Once this is proved, it follows at once, since the \(a_{gh}\) are real numbers, that each individual numerical coefficient \(a_{gh}\) is divisible by an arbitrarily high power \(p^{\overline{M}}\) of \(p\). That is, \(\omega_1^{(0)}\) is indeed a root of the congruence \Go{en-eq-56-3}{(3)}.

For the proof I can and will assume that the power of \(p\) common to all the numerical coefficients \(a_{gh}\) has already been divided out without reducing the modulus \(\mathfrak{p}^M\) to one; for otherwise the assertion would already be proved. If, then, in the series \(A_0^{(0)}\), \(A_1^{(0)}\), \(\cdots\) in \Go{en-eq-56-4a}{(4a)}, \(A_h^{(0)}\) is the first coefficient not divisible by \(p\), and if \(\mathfrak{p}^{\delta}\) is the power of the prime divisor \(\mathfrak{p}\) contained exactly in \(\pi_1^{(1)}\), I consider the congruence \Go{en-eq-56-4a}{(4a)} for the modulus \(\mathfrak{p}^{(h+1)\delta}\). It then reduces to
\[A_h^{(0)}\pi_1^{(1)^{h}} \equiv 0 \Mod{\mathfrak{p}^{(h+1)\delta}},\]
since all the preceding terms are divisible by \(p\), hence by \(\mathfrak{p}^{d\delta}\), and all the following ones are divisible at least by \(\pi_1^{(1)^{h+1}}\). But since \(\pi_1^{(1)^{h}}\) contains only \(\mathfrak{p}^{h\delta}\), \(A_h^{(0)}\) must be divisible by \(\mathfrak{p}^{\delta}\) and hence, contrary to our earlier assumption, by \(p\). This proves the assertion just made. If, conversely, \(\overline{\omega}\) is any root of the congruence \Go{en-eq-56-3}{(3)} modulo \(p^M\), then this congruence also holds for the modulus \(\overline{\mathfrak{p}}^M\) if \(\overline{\mathfrak{p}}\) is any prime divisor of \(p\). So \(\overline{\omega}\) must be congruent to one of the \(n\) numbers \(\omega_1^{(0)}\), \(\omega_2^{(0)}\), \(\cdots\), \(\omega_n^{(0)}\) modulo \(\overline{\mathfrak{p}}^M\), if \(\overline{\mathfrak{p}}\) denotes the divisor of \(\mathfrak{p}\) used in \Go{en-eq-55-2a}{(2a)}.

Now let \(\omega^{(1)}\) be any one of the \(n\) roots of the congruence
\[\EqKey{en-eq-58-6}F(\omega) \equiv 0 \Mod{\overline{\mathfrak{p}}^M}. \tag{6}\]
Let this algebraic number be of order \(\nu\), and let
\[\omega^{(1)}, \omega^{(2)}, \cdots \omega^{(\nu)} \tag{7}\]
be its \(\nu\) conjugate numbers for the field of order \(\nu\), \(K(\alpha_1, \pi_1^{(1)})\). Since by the theorem just proved \(\omega^{(1)}\) then also satisfies the congruence \NFolio{HN01}{314}\[F(\omega^{(1)}) \equiv 0 \Mod{p^M},\]
the same is true of all the \(\nu\) conjugate numbers \(\omega^{(k)}\). That is, all these numbers are roots of the congruence \Go{en-eq-58-6}{(6)}, if here and in what follows we take \(\overline{\mathfrak{p}}\) to mean a divisor of \(p\) that has the character of a prime divisor for the number field under consideration. Moreover, those \(\nu\) conjugate numbers \(\omega^{(i)}\) are incongruent modulo \(\overline{\mathfrak{p}}^M\). Otherwise their discriminant would also contain \(\overline{\mathfrak{p}}^M\), or, since it is a real number, would be divisible by an arbitrarily high power of \(p\). That discriminant would therefore have to be zero; that is, the field \(K(\omega^{(1)})\) would be of order less than \(\nu\). But that is certainly not the case, for in \Go{en-2-s3}{§ 3} we showed that every field \(K(\alpha_1, \pi_1^{(1)})\) is of order exactly \(\nu = kd\) and no lower.

Thus the \(\nu\) algebraic numbers conjugate to \(\omega^{(1)}\) are congruent modulo \(\overline{\mathfrak{p}}^M\) to exactly \(\nu\) of the \(n\) roots \(\omega_1^{(0)}\), \(\omega_2^{(0)}\), \(\cdots\), \(\omega_n^{(0)}\), and can therefore be substituted for them.

We thus find that the \(n\) conjugate fields \(K(\omega_1)\), \(K(\omega_2)\), \(\cdots\), \(K(\omega_n)\) can be mapped uniquely, with an arbitrarily high power of a prime divisor \(\mathfrak{p}\) as modulus, onto other fields that are likewise conjugate and whose orders are then of course in general smaller than \(n\). Without restricting the generality of the following arguments, we may assume that \emph{three} systems of such conjugate fields occur in this correspondence. Let
\[\lambda, \mu, \nu\]
be the orders of those fields; then
\[\lambda+\mu+\nu = n,\]
and let
\[\gamma_1, \gamma_2, \cdots \gamma_{\lambda};\quad \delta_1, \delta_2, \cdots \delta_{\mu};\quad \varepsilon_1, \varepsilon_2, \cdots \varepsilon_{\nu}\]
be, in turn, the conjugate numbers of those fields that are congruent respectively to the \(n\) conjugate numbers \(\omega_1\), \(\cdots\), \(\omega_n\) modulo \(\mathfrak{p}^M\). Thus the \(n\) fields \(K(\omega_1)\), \(\cdots\), \(K(\omega_n)\) are uniquely mapped modulo \(\mathfrak{p}^M\) onto the \(n\) fields
\[K(\gamma_1), \cdots K(\gamma_{\lambda});\quad K(\delta_1), \cdots K(\delta_{\mu});\quad K(\varepsilon_1), \cdots K(\varepsilon_{\nu}).\]

It is easy to prove now that these are the fields of lowest order onto which those fields \(K(\omega_{\varrho})\) can be mapped uniquely. For if \(K(\omega_1)\) could be mapped uniquely modulo \(\mathfrak{p}^M\) onto a field \(K(\xi)\) of order lower than \(\lambda\), the same would hold for the field \(K(\gamma_1)\) congruent to \(K(\omega_1)\). So this field, too, would be of order lower than \(\lambda\) modulo \(\mathfrak{p}^M\), whereas, on the contrary, \NFolio{HN01}{315}it was proved on p. 313 that the algebraic numbers \(\alpha_1^g\pi_1^{(1)^{h}}\) of every such field are rationally independent modulo \(p^M\) and hence also modulo \(\mathfrak{p}^M\), and that their number equals the order of \(K(\gamma)\).

\Head{\SecKey{2-s5}§ 5.}
Since the \(n\) algebraic numbers \(\gamma_g\), \(\delta_h\), \(\varepsilon_i\) found in the preceding section are congruent modulo \(\mathfrak{p}^M\) to the \(n\) conjugate algebraic numbers \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\), we get the following decomposition modulo \(\mathfrak{p}^M\), valid for a variable \(\omega\):
\[\begin{aligned} F(\omega) &\equiv ((\omega-\gamma_1)\cdots(\omega-\gamma_{\lambda}))((\omega-\delta_1)\cdots(\omega-\delta_{\mu}))((\omega-\varepsilon_1)\cdots(\omega-\varepsilon_{\nu})) \\ &\equiv F_1(\omega)F_2(\omega)F_3(\omega) \Mod{\mathfrak{p}^M} \end{aligned}, \tag{1}\]
where \(F_1(\omega)\), \(F_2(\omega)\), \(F_3(\omega)\) are the polynomials with integer coefficients whose roots are the conjugate algebraic numbers \(\gamma_g\), \(\delta_h\), \(\varepsilon_i\). Each of these functions is irreducible for a sufficiently high power of \(\mathfrak{p}\) as modulus. For if, for example,
\[F_1(\omega) \equiv \Phi_1(\omega)\Psi_1(\omega) \Mod{\mathfrak{p}^M},\]
it would follow for \(\omega = \gamma_1\) that one of the two factors of degree lower than \(\lambda\), \(\Phi_1(\gamma_1)\) or \(\Psi_1(\gamma_1)\), would have to be divisible by an arbitrarily high power of \(\mathfrak{p}\); that is, it would be possible to map the field \(K(\gamma_1)\) modulo \(\overline{\mathfrak{p}}^M\) onto one of lower order. It is just as easy to show that these three irreducible factors are incongruent modulo \(\mathfrak{p}^M\), since otherwise, for example, a number \(\gamma_g\) would have to be congruent to another number \(\delta_h\) modulo \(\mathfrak{p}^M\). But if there is a decomposition of \(F(\omega)\) into irreducible factors \emph{with integer coefficients} for this arbitrarily high power \(\mathfrak{p}^M\) of a prime divisor, then plainly the same decomposition holds for an arbitrarily high power \(p^{\overline{M}}\) of the corresponding prime \(p\), and for it too these factors are incongruent and irreducible. Conversely, if
\[F(\omega) \equiv F_1(\omega)F_2(\omega)F_3(\omega) \Mod{p^M} \tag{2}\]
is such a decomposition modulo \(p^M\), then it also holds modulo every \(\overline{\mathfrak{p}}^M\) if \(\overline{\mathfrak{p}}\) is any prime factor of \(p\), and the roots of the equations \(F_i(\omega) = 0\) are congruent for this modulus to the \(n\) conjugate numbers \(\omega_1\), \(\omega_2\), \(\cdots\), \(\omega_n\), respectively. Thus whichever of the prime divisors \(\overline{\mathfrak{p}}\) of \(p\) we take as the basis of the investigation, we always arrive at the same \(n\) series expansions for the \(n\) numbers \(\omega_i\). Only the assignment of the expansions will change when we replace the prime divisor \(\mathfrak{p}\) by another, \(\mathfrak{p}'\). And since this assignment is quite immaterial to all the theorems of the theory of ideals, this opens the way to presenting the entire theory of algebraic fields without using so much as one theorem from the theory of ideals, but instead by using the corresponding series expansions, just as in the study of algebraic functions of one \NFolio{HN01}{316}variable. I go into this in detail elsewhere and will confine myself here to outlining the main points of the investigation.

If we decompose an irreducible polynomial with integer coefficients \(F(\omega)\) successively into its indecomposable factors for the moduli \(p\), \(p^2\), \(p^3\), \(\cdots\), the decomposition for the modulus \(p^i\) also holds in general for all powers with smaller exponent, although these factors need not still be indecomposable for those lower powers. Thus as the exponent increases the degree of the irreducible factors can only increase and can never exceed \(n\). From a certain modulus \(p^h\) on, the degree of every irreducible factor therefore stays unchanged, however large the exponent of \(p^M\) is taken to be. An upper bound for \(p^h\) follows readily by considering the power of \(p\) contained in the discriminant \(D(F(\omega))\) of the equation. Further, for an arbitrarily large modulus \(p^M\), all the irreducible factors \(F_i(\omega)\) of \(F(\omega)\) can be found by a finite number of trials, since their degrees must be less than \(n\) and their coefficients must be below \(p^M\). Suppose, for example, that
\[F(\omega) \equiv F_1(\omega)\cdot F_2(\omega)\cdot F_3(\omega) \Mod{p^M}\]
is this decomposition for a sufficiently large \(M\). Then, as is also easy to see directly, all the factors \(F_i(\omega)\) are incongruent for the modulus \(p^M\). If, then, for example, \(\lambda\) is the degree of \(F_1(\omega)\), we can again determine by a finite number of trials the two equations \Go{en-eq-32-9}{(9)} and \Go{en-eq-32-10}{(10)} of \Go{en-2-s1}{§ 1},
\[\varphi(t) = t^k + a_{k-1}t^{k-1} + \cdots + a_0 = 0, \tag{3a}\]
\[\EqKey{en-eq-64-3b}\psi_1(\tau) = \tau^d + pC_{d-1}^{(1)}\tau^{d-1} + \cdots + pC_0^{(1)} = 0, \tag{3b}\]
in such a way that \(kd = \lambda\) and the roots \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_{\lambda}\) of the congruence
\[F_1(\omega) \equiv 0 \Mod{p^M}\]
can be represented in the form (see \Go{en-2-s3}{No. 3} of \Go{en-2-s1}{§ 1})
\[\EqKey{en-eq-64-4}\gamma_1 \equiv A_r^{(0)}\pi_1^{(1)^{r}} + A_{r+1}^{(0)}\pi_1^{(1)^{r+1}} + \cdots \Mod{p^M} \tag{4}\]
together with its conjugates. It is then easy to show that for the function \(F_1(\omega)\) and a variable \(\omega\) the congruence
\[F_1(\omega) \equiv (\omega-\gamma_1)\cdots(\omega-\gamma_{\lambda}) \Mod{p^M}\]
holds, and that the same is true of the two other factors \(F_2(\omega)\) and \(F_3(\omega)\). So in the end we get for the original \NFolio{HN01}{317}function \(F(\omega)\) modulo \(p^M\) the following decomposition into conjugate linear factors:
\[F(\omega) \equiv (\omega-\gamma_1)\cdots(\omega-\gamma_{\lambda})\cdot(\omega-\delta_1)\cdots(\omega-\delta_{\mu})\cdot(\omega-\varepsilon_1)\cdots(\omega-\varepsilon_{\nu}) \Mod{p^M}.\]
From this congruence, however, follows the important result that all symmetric functions of the \(n\) conjugate algebraic numbers \(\omega_1\), \(\omega_2\), \(\cdots\), \(\omega_n\) can be replaced modulo \(p^M\) by the \emph{same} symmetric functions of the conjugate numbers \(\gamma_1\), \(\cdots\), \(\gamma_{\lambda}\); \(\delta_1\), \(\cdots\), \(\delta_{\mu}\); \(\varepsilon_1\), \(\cdots\), \(\varepsilon_{\nu}\); or, what amounts to the same thing, that as far as the divisibility of their individual numbers by the prime \(p\) is concerned, the \(n\) conjugate fields \(K(\omega_i)\) can be mapped uniquely and reversibly onto the conjugate fields \(K(\gamma_g)\), \(K(\delta_h)\), \(K(\varepsilon_i)\). Then to every number \(\overline{\omega}_1\), for example, of the field \(K(\omega_1)\) there corresponds a unique series \Go{en-eq-64-4}{(4)} of the image field \(K(\gamma_1)\), and for such a series it is now easy to determine directly the integer or fractional power of the prime \(p\) that it contains.

For if in equation \Go{en-eq-64-3b}{(3b)} we replace the quantity \(\pi_1^{(1)}\) by \(p^{\frac{1}{d}}\varepsilon_1^{(1)}\), we see that the algebraic integer \(\varepsilon_1^{(1)}\) thus defined satisfies the equation of degree \(d\)
\[\overline{\psi}_1\left(\varepsilon_1^{(1)}\right) = \varepsilon^d + p^{\frac{d-1}{d}}C_{d-1}^{(1)}\varepsilon^{d-1} + p^{\frac{d-2}{d}}C_{d-2}^{(1)}\varepsilon^{d-2} + \cdots + C_0^{(1)} = 0.\]
Hence \(\varepsilon_1^{(1)}\) is an algebraic \emph{integer} whose norm equals \(C_0^{(1)}\) and is therefore not divisible by \(p\); in other words, \(\varepsilon_1^{(1)}\) is an algebraic unit modulo \(p\). The expansion number \(\pi_1^{(1)}\), together with all its \(kd\) conjugates, is therefore always equivalent to \(p^{\frac{1}{d}}\), whether \(\psi(\pi) = 0\) is a pure or a mixed equation. It follows at once that a number \(\gamma_1\) of the field \(K(\gamma_1)\), together with all its \(kd\) conjugates, is equivalent to \(p^{\frac{r}{d}}\) if its expansion in \Go{en-eq-64-4}{(4)} begins with the \(r\)th power of \(\pi_1^{(1)}\).

These few indications may suffice to show that the theory of algebraic numbers can be founded on their series expansions modulo \(p^M\) alone, and how this can be done. I now turn to a closer study of the image fields \(K(\gamma)\) found here, on the basis of the theory of ideals used here.

\Head{\SecKey{2-s6}§ 6.}
Let \(K(\gamma_1)\) be one of the image fields \(K(\alpha_1, \pi_1^{(1)})\) determined in \Go{en-2-s4}{§ 4}, so that \(\alpha_1\) and \(\pi_1^{(1)}\) are the corresponding expansion numbers and \(\lambda = kd\) is its order. Finally, let \(P\) be the prime divisor of \(p\) in \(K(\omega_1)\) assigned to this image field. Then \(p\) has in \NFolio{HN01}{318}\(K(\gamma_1)\) only one prime divisor \(\mathfrak{P}\), which is contained once in \(\pi_1^{(1)}\) and could thus, for example, be represented by the linear form
\[\mathfrak{P} \sim p + u\pi_1^{(1)}.\]
Hence
\[\mathfrak{P} \sim p^{\frac{1}{d}},\]
and the order and degree of \(\mathfrak{P}\) are \(k\) and \(d\), respectively, since
\[\mathfrak{P}^d \sim p,\quad N(\mathfrak{P}) = p^k.\]
So the prime divisors \(P\) of \(K(\omega_1)\) and \(\mathfrak{P}\) of \(K(\gamma_1)\) have the same order and the same degree, and they correspond in such a way that an algebraic number \(\overline{\omega}\) of \(K(\omega_1)\) is divisible by \(P^r\) if and only if its image \(\overline{\gamma}\) in \(K(\gamma_1)\) contains exactly the divisor \(\mathfrak{P}^r\).

The \(\lambda = kd\) algebraic numbers
\[\EqKey{en-eq-69-1}\alpha_1^g\pi_1^{(1)^{h}} \quad \left(\begin{aligned} g &= 0, 1, \cdots k-1 \\ h &= 0, 1, \cdots d-1 \end{aligned}\right) \tag{1}\]
form a fundamental system for all algebraic numbers of \(K(\gamma_1)\) that are integral modulo \(p\). For by the rational independence of those \(\lambda\) numbers modulo \(\mathfrak{P}^M\), each such integer can be represented in just one way in the form \(\sum a_{gh}\alpha_1^g\pi_1^{(1)^{h}}\).

Form the determinant with \(\lambda\) rows from the \(\lambda\) elements \Go{en-eq-69-1}{(1)} and their conjugates:
\[\left|\alpha_r^g\pi_s^{(r)^{h}}\right| \quad \left(\begin{aligned} g &= 0, 1, \cdots k-1 \\ h &= 0, 1, \cdots d-1 \\ r &= 1, 2, \cdots k \\ s &= 1, 2, \cdots d \end{aligned}\right).\]
A simple transformation of the determinant then shows that its square, that is, the discriminant \(D_0(\gamma)\) of the field, has the following simple value:
\[D_0(\gamma) = D(\varphi)^d\cdot N_{\alpha}(D(\psi^{(1)})),\]
where
\[D(\varphi) = \prod_{\varrho \gtrless \sigma}(\alpha_{\varrho}-\alpha_{\sigma})\]
is the discriminant of the equation \(\varphi(t) = 0\),
\[D\left(\psi^{(1)}\right) = \prod_{\beta \gtrless \gamma}\left(\pi_{\beta}^{(1)}-\pi_{\gamma}^{(1)}\right)\]
denotes the discriminant of the equation \(\psi_1(\tau) = 0\), and \(N(D(\psi^{(1)}))\) denotes the norm of \(D(\psi^{(1)})\), that is, the product
\[N(D(\psi^{(1)})) = D(\psi^{(1)})D(\psi^{(2)})\cdots D(\psi^{(k)}).\]
\NFolio{HN01}{319}Now, first, \(D(\varphi)\) is not divisible by \(p\) at all and can therefore be left out. Second,
\[D(\psi^{(1)}) D(\psi^{(2)}) \cdots D(\psi^{(k)})=\prod_{r,s}\psi'\left(\pi_{r}^{(s)}\right),\]
where the product on the right is now taken over all the \(\lambda=kd\) conjugate numbers \(\pi_{r}^{(s)}\). This gives the simpler expression for \(D_{0}(\gamma)\):
\[\EqKey{en-eq-70-2}D_{0}(\gamma)\sim N_{\pi}(\psi'(\pi)), \tag{2}\]
where the norm is to be taken over all the \(\lambda=kd\) conjugate values that \(\psi'(\pi)\) takes for the \(\lambda\) conjugate numbers \(\pi_{r}^{(s)}\).

Finally, each of these \(\lambda\) numbers \(\psi'\left(\pi_{r}^{(s)}\right)\) contains exactly the same fractional power of \(p\). For, as was proved above, in
\[\psi'(\pi)=d\pi^{d-1}+p(d-1)C_{d-1}\pi^{d-2}+\cdots+pC_{1}\]
every term has a different order at \(p\) or at \(\mathfrak{P}\), so each of these \(\lambda\) factors has the order number of its lowest term. We thus get the very simple equation for \(D_{0}(\gamma)\):
\[\EqKey{en-eq-71-2a}D_{0}(\gamma)\sim(\psi'(\pi_{1}^{(1)}))^{\lambda}. \tag{2a}\]

Let \(\overline{d}-1\) now be the order number of \(\psi'(\pi_{1}^{(1)})\) at \(\mathfrak{P}\) or, what is the same thing, at the original divisor \(P\). Let the number \(\overline{d}\) be called the \emph{order of ramification or ramification number} of \(P\). Then from \Go{en-eq-70-2}{(2)} and \Go{en-eq-71-2a}{(2a)} we get the equation, which always holds:
\[D_{0}(\gamma)\sim N(P^{\overline{d}-1})\sim p^{k(\overline{d}-1)}.\]
In general, namely when the order \(d\) of \(P\) is not divisible by \(p\), we always have
\[\overline{d}=d,\]
since then \(\psi(\tau)=\tau^{d}-pC\), so that \(\psi'(\pi)=d\pi^{d-1}\) is of order \(d-1\). If, on the other hand, \(d=p^{s}e\) is a multiple of \(p\), then \(\psi(\tau)=0\) is in general a mixed equation. If now
\[\psi'(\pi)=d\pi^{d-1}+\cdots+piC_{i}\pi^{i-1}+\cdots+pC_{1},\]
and if, say, \(piC_{i}\) is the coefficient in \(\psi'(\pi)\) that, first, contains the lowest power \(p^{\delta_{i}}\) of \(p\) and for which, second, the exponent \(i\) is as small as possible, then \(\psi'(\pi)\) has the order of the term \(piC_{i}\pi^{i-1}\). That is,
\[\overline{d}=d\delta_{i}+i,\]
and
\[D_{0}(\gamma)\sim p^{k(d\delta_{i}+i-1)}.\]

\NFolio{HN01}{320}The largest value the order number of ramification \(\overline{d}\) can take when \(d\) is divisible by \(p\) occurs when the initial term \(d\pi^{d-1}\) in \(\psi'(\pi)\) is the term of lowest order; in that case
\[\overline{d}=(s+1)d.\]
The smallest value of \(\overline{d}\) occurs when \(s=0\), that is, in the regular case where \(d\) does not contain the prime \(p\); then and only then
\[\overline{d}=d.\]
We thus get the following quite general theorem:

If \(P\) is a prime divisor of \(p\) of order \(d\) and \(K(\gamma)\) is the corresponding image field, the discriminant of the field \(K(\gamma)\) is always exactly divisible by
\[N(P^{\overline{d}-1})=p^{k(\overline{d}-1)}.\]
The number \(\overline{d}\) that occurs here, the so-called ramification number of \(P\), is in general equal to the order \(d\) of \(P\). Only if \(d=p^{s}e\) is divisible by \(p\) does it lie between \(d+1\) and \((s+1)d\), both bounds included, and in every case it can easily be determined directly.

Finally, we set ourselves the more general problem of forming a complete system of all rationally independent multiples of \(\mathfrak{P}^{\varrho}\) for the field \(K(\gamma)\), where \(\varrho\) denotes any positive or negative integer. In the special case \(\varrho=0\) we found such a system in the fundamental system \(\alpha_{1}^{g}\pi_{1}^{(1)^{h}}\) in \Go{en-eq-69-1}{(1)}. For the form
\[\sum a_{gh}\alpha_{1}^{g}\pi_{1}^{(1)^{h}}\]
with integer coefficients does indeed comprise all the numbers integral modulo \(p\), and only those numbers, that is, all and only the multiples of \(\mathfrak{P}^{0}\). But if we multiply all \(kd\) numbers of \Go{en-eq-69-1}{(1)} by \(\pi_{1}^{(1)^{\varrho}}\), we see, in just the same way as before, that the \(kd\) numbers
\[\EqKey{en-eq-75-3}\alpha_{1}^{g}\pi_{1}^{(1)^{\varrho+h}} \quad \left(\begin{aligned} g&=0,1,\cdots k-1 \\ h&=0,1,\cdots d-1 \end{aligned}\right) \tag{3}\]
form a fundamental system for all multiples of \(\mathfrak{P}^{\varrho}\), and the problem we set ourselves is thus solved.

Let
\[D_{\varrho}(\gamma)=\left|\alpha_{r}^{g}\cdot\pi_{s}^{(r)^{h+\varrho}}\right|^{2} \quad \left(\begin{aligned} g&=0,1,\cdots k-1 \\ h&=0,1,\cdots d-1 \\ r&=1,2,\cdots k \\ s&=1,2,\cdots d \end{aligned}\right)\]
\NFolio{HN01}{321}be the discriminant of this more general fundamental system. Since the factor \(\pi_{r}^{(s)^{\varrho}}\) can be taken out of each row of the determinant on the right, and when it is removed the discriminant \(D_{0}(\gamma)\) considered before remains, we get the important theorem:

If \(D_{\varrho}(\gamma)\) is the discriminant of the fundamental system \Go{en-eq-75-3}{(3)} for the divisor \(\mathfrak{P}^{\varrho}\), and thus \(D_{0}(\gamma)\) is the discriminant for the divisor \(\mathfrak{P}^{0}\), then the relation
\[D_{\varrho}(\gamma)=(N(\mathfrak{P}^{\varrho}))^{2}\cdot D_{0}(\gamma)=(NP^{\varrho})^{2}N(P^{\overline{d}-1})=(p^{k\varrho})^{2}p^{k(\overline{d}-1)}.\]
holds.

\Head{\SecKey{2-s7}§ 7.}
Let \(K(\omega_{1})\) again be an entirely arbitrary field of degree \(n\), and let \(p\) be an arbitrary prime number. For simplicity we again assume that
\[p\sim P^{d}Q^{e}R^{f} \tag{1}\]
is the decomposition of \(p\) into prime divisors within \(K(\omega_{1})\). If \(k\), \(l\), and \(m\) are the degrees of \(P\), \(Q\), and \(R\), then by the theorems proved above, the \(n\) conjugate fields
\[\EqKey{en-eq-79-2}K(\omega_{1}), K(\omega_{2}), \cdots K(\omega_{n}) \tag{2}\]
are mapped uniquely modulo \(\mathfrak{p}^{M}\) onto the \(\lambda+\mu+\nu=n\) conjugate fields of lowest degree
\[\EqKey{en-eq-79-2a}K(\gamma_{1}), \cdots K(\gamma_{\lambda}); \quad K(\delta_{1}), \cdots K(\delta_{\mu}); \quad K(\varepsilon_{1}), \cdots K(\varepsilon_{\nu}), \tag{2a}\]
whose degrees are, respectively,
\[\lambda=kd, \quad \mu=le, \quad \nu=mf\]
and which can be determined directly by the method given in \Go{en-2-s1}{§ 1}. Here, as always in what follows, \(\mathfrak{p}\) denotes an arbitrary prime divisor of \(p\) in the Galois field of lowest degree that contains all the conjugate fields \Go{en-eq-79-2}{(2)} and \Go{en-eq-79-2a}{(2a)}.

Now let \(\xi_{1}\) be any number in \(K(\omega_{1})\), and let
\[\xi_{1}, \xi_{2}, \cdots \xi_{n}\]
be the numbers conjugate to \(\xi_{1}\) in the fields \Go{en-eq-79-2}{(2)}. Then, for example, \(\xi_{1}\) is congruent to a number \(\overline{\gamma}_{1}\) of the image field \(K(\gamma_{1})=K(\alpha_{1},\pi_{1}^{(1)})\); that is,
\[\xi_{1}\equiv\overline{\gamma}_{1}\equiv\sum_{g=0}^{k-1}\sum_{h=0}^{d-1}a_{gh}\alpha_{1}^{g}\pi_{1}^{(1)^{h}}\]
if \(\alpha_{1}\) and \(\pi_{1}^{(1)}\) denote, as in the preceding section, the expansion numbers belonging to \(K(\gamma_{1})\). The corresponding representation with the same coefficients holds for the first \(\lambda\) numbers \(\xi_{1}\), \(\xi_{2}\), \(\cdots\) \(\xi_{\lambda}\) among the \NFolio{HN01}{322}conjugate numbers \(\xi_{i}\) that are mapped onto the conjugate fields \(K(\gamma_{1})\cdots K(\gamma_{\lambda})\).

In what follows I will denote the \(\lambda\) numbers \(\alpha_{1}^{g}\pi_{1}^{(1)^{h}}\) of the fundamental system for \(K(\gamma_{1})\), in an arbitrary but fixed order, by
\[\gamma_{1}^{(1)}, \gamma_{1}^{(2)}, \cdots \gamma_{1}^{(\lambda)}\]
and their conjugates for \(K(\gamma_{2})\), \(\cdots\) \(K(\gamma_{\lambda})\) by
\[\begin{matrix} \gamma_{2}^{(1)}, & \gamma_{2}^{(2)}, & \cdots & \gamma_{2}^{(\lambda)}, \\ \hdotsfor{4} \\ \gamma_{\lambda}^{(1)}, & \gamma_{\lambda}^{(2)}, & \cdots & \gamma_{\lambda}^{(\lambda)} \end{matrix}.\]
In the same way, let
\[\delta_{h}^{(1)}, \delta_{h}^{(2)}, \cdots \delta_{h}^{(\mu)} \text{ and } \varepsilon_{i}^{(1)}, \varepsilon_{i}^{(2)}, \cdots \varepsilon_{i}^{(\nu)} \quad \left(\begin{aligned} h&=1,2,\cdots\mu \\ i&=1,2,\cdots\nu \end{aligned}\right)\]
denote the conjugate fundamental systems for the fields \(K(\delta_{h})\) and \(K(\varepsilon_{i})\). With this notation, let
\[\EqKey{en-eq-81-3}\begin{aligned} \xi_{g}&\equiv\overline{\gamma}_{g}\equiv a_{1}\gamma_{g}^{(1)}+a_{2}\gamma_{g}^{(2)}+\cdots+a_{\lambda}\gamma_{g}^{(\lambda)} \quad (g=1,2,\cdots\lambda) \\ \xi_{\lambda+h}&\equiv\overline{\delta}_{h}\equiv b_{1}\delta_{h}^{(1)}+b_{2}\delta_{h}^{(2)}+\cdots+b_{\mu}\delta_{h}^{(\mu)} \quad (h=1,2,\cdots\mu) \\ \xi_{\lambda+\mu+i}&\equiv\overline{\varepsilon}_{i}\equiv c_{1}\varepsilon_{i}^{(1)}+c_{2}\varepsilon_{i}^{(2)}+\cdots+c_{\nu}\varepsilon_{i}^{(\nu)} \quad (i=1,2,\cdots\nu) \end{aligned} \tag{3}\]
be the representations modulo \(\mathfrak{p}^{M}\) of the conjugate numbers \(\xi_{1}\), \(\cdots\) \(\xi_{n}\) within the \(n\) image fields \(K(\gamma_{g})\), \(K(\delta_{h})\), \(K(\varepsilon_{i})\).

Each of the numbers \(\gamma_{1}^{(r)}=\alpha_{1}^{g}\pi_{1}^{(1)^{h}}\) is now divisible by a quite definite power of \(p\), a proper fractional power, namely \(p^{\frac{h}{d}}\); and the same holds for all its \(\lambda\) conjugate numbers \(\gamma_{1}^{(r)}\), \(\gamma_{2}^{(r)}\), \(\cdots\) \(\gamma_{\lambda}^{(r)}\). It follows that a number
\[\overline{\gamma}_{1}=a_{1}\gamma_{1}^{(1)}+a_{2}\gamma_{1}^{(2)}+\cdots+a_{\lambda}\gamma_{1}^{(\lambda)}=\sum a_{gh}\alpha_{1}^{g}\pi_{1}^{(1)^{h}},\]
together with its \(\lambda\) conjugates, is divisible by exactly the lowest power of \(p\) contained in the \(\lambda\) products \(a_{1}\gamma_{1}^{(1)}\), \(\cdots\) \(a_{\lambda}\gamma_{1}^{(\lambda)}\). Thus, if \(p^{\nu}\) is the greatest common divisor of the \(\lambda\) rational numbers \((a_{1}, \cdots a_{\lambda})\) and if \(a_{r}\gamma_{1}^{(r)}=a_{gh}\alpha_{1}^{g}\pi_{1}^{(1)^{h}}\) is the product whose coefficient \(a_{r}\) is divisible by exactly \(p^{\nu}\) and for which, moreover, the exponent \(h\) of \(\pi_{1}^{(1)}\) is as small as possible, then the number \(\overline{\gamma}_{1}\), together with its \(\lambda\) conjugates \(\overline{\gamma}_{2}\), \(\cdots\) \(\overline{\gamma}_{\lambda}\), is divisible by exactly \(p^{\nu+\frac{h}{d}}\), because all \(\lambda\) products \(a_{i}\gamma_{1}^{(i)}\) contain at least this power of \(p\), but one of them, namely \(a_{r}\gamma_{1}^{(r)}\), is divisible by no higher power. We will call the power of \(p\) thus determined \emph{the divisor of the \(\lambda\) conjugate numbers} \((\overline{\gamma}_{1}, \cdots \overline{\gamma}_{\lambda})\).

\NFolio{HN01}{323}Now let
\[\EqKey{en-eq-83-4}\overline{\gamma}_{1}, \cdots \overline{\gamma}_{\lambda}; \quad \overline{\delta}_{1}, \cdots \overline{\delta}_{\mu}; \quad \overline{\varepsilon}_{1}, \cdots \overline{\varepsilon}_{\nu} \tag{4}\]
be the \(n\) conjugate numbers of the image fields to which \(\xi_{1}\), \(\cdots\) \(\xi_{n}\) are congruent modulo \(\mathfrak{p}^{M}\), and let
\[p^{\nu+\frac{h}{d}}; \quad p^{\nu'+\frac{h'}{e}}; \quad p^{\nu''+\frac{h''}{f}}\]
be the divisors of the numbers \(\overline{\gamma}_{g}\), \(\overline{\delta}_{h}\), \(\overline{\varepsilon}_{i}\), respectively. I then call the lowest of those three powers \emph{the divisor of all those \(n\) conjugate algebraic numbers} \Go{en-eq-83-4}{(4)}. If \(p^{\varrho}\) is that divisor, then it is the lowest power of \(p\) contained in all the products
\[a_{f}\gamma^{(f)}, \quad b_{g}\delta^{(g)}, \quad c_{h}\varepsilon^{(h)}\]
in \Go{en-eq-81-3}{(3)}, and there is at least one term among them that is divisible by exactly \(p^{\varrho}\). We will call the first of those products with this property \emph{the product belonging to the divisor \(p^{\varrho}\)}.

Now let
\[\EqKey{en-eq-84-5}\xi_{1}^{(1)}, \xi_{1}^{(2)}, \cdots \xi_{1}^{(n)} \tag{5}\]
be an arbitrary independent system of the field \(K(\omega_{1})\). We will now examine the divisibility by the prime number \(p\) of the matrix
\[S=\left(\xi_{h}^{(i)}\right) \quad (h,i=1,2,\cdots n)\]
formed from the \(n^{2}\) elements \(\left(\xi_{i}^{(1)}, \xi_{i}^{(2)}, \cdots \xi_{i}^{(n)}\right)\) conjugate to the numbers \Go{en-eq-84-5}{(5)}. Obviously, it is enough to consider its \(n^{2}\) elements \(\xi_{h}^{(i)}\) modulo \(\mathfrak{p}^{M}\); for the results found for this prime divisor then hold for every other one as well, and thus also for \(p\) itself. But if we do this, we can replace those numbers by the congruent numbers of the image fields. Let this already have been done in the system \(S\); then the first \(\lambda\) rows are conjugate numbers of \(K(\gamma_{1})\), \(\cdots\) \(K(\gamma_{\lambda})\), the next \(\mu\) are numbers of \(K(\delta_{1})\), \(\cdots\) \(K(\delta_{\mu})\), and the last \(\nu\) belong to \(K(\varepsilon_{1})\), \(\cdots\) \(K(\varepsilon_{\nu})\).

Now let
\[p^{\varrho_{1}}, p^{\varrho_{2}}, \cdots p^{\varrho_{n}}\]
be the divisors of the conjugate elements \(\left(\xi_{1}^{(i)}, \xi_{2}^{(i)}, \cdots \xi_{n}^{(i)}\right)\) in the first, second, \(\cdots\) \(n\)th column, and suppose the numbers are arranged from the outset so that \(\varrho_{1}\leqq\varrho_{2}\leqq\cdots\leqq\varrho_{n}\), so that the elements of the first column have the smallest divisor \(p^{\varrho_{1}}\). Suppose, for example, that \(a_{i}^{(1)}\gamma_{i}^{(1)}\), which occurs in \(\xi_{1}^{(1)}\), is the term belonging to \(p^{\varrho_{1}}\). It therefore contains exactly \(p^{\varrho_{1}}\), while all the other numbers occurring in \(S\) contain the same or \NFolio{HN01}{324}a higher power of \(p\). From each of the \((n-1)\) following numbers \(\xi^{(2)}\), \(\xi^{(3)}\), \(\cdots\) \(\xi^{(n)}\), we can then subtract a multiple of \(\xi^{(1)}\) chosen so that the corresponding terms multiplied by \(\gamma_{i}\) all drop out, since their numerical coefficients \(a_{i}^{(2)}\), \(\cdots\) \(a_{i}^{(n)}\) contain at least as high a power of \(p\) as \(a_{i}^{(1)}\). Doing this gives a new equivalent system:
\[\EqKey{en-eq-85-5a}\overline{\xi}^{(1)}, \overline{\xi}^{(2)}, \cdots \overline{\xi}^{(n)}. \tag{5a}\]
The divisors \(p^{\overline{\varrho}_{2}}\), \(\cdots\) \(p^{\overline{\varrho}_{n}}\) of its last \((n-1)\) numbers are obviously also at least as large as \(p^{\varrho_{1}}\), since, for example, \(\overline{\xi}^{(2)}=\xi^{(2)}-g\xi^{(1)}\), and \(\xi^{(1)}\) and \(\xi^{(2)}\) both contain at least the divisor \(p^{\varrho_{1}}\). But this new system has the further property that the number \(\gamma_{i}^{(1)}\), together with all its \(\lambda\) conjugates, no longer occurs at all in its last \((n-1)\) elements.

Now let \(\overline{\xi}^{(2)}\) again be the one among the last \(n-1\) numbers of \Go{en-eq-85-5a}{(5a)} whose divisor \(p^{\overline{\varrho}_{2}}\) is as small as possible, and let \(b_{k}\delta_{k}^{(1)}\), say, be the term belonging to this divisor. We can again subtract integer multiples of \(\overline{\xi}^{(2)}\) from \(\overline{\xi}^{(3)}\), \(\cdots\) \(\overline{\xi}^{(n)}\) so that none of the new elements \(\overline{\overline{\xi}}^{(3)}\), \(\cdots\) \(\overline{\overline{\xi}}^{(n)}\) any longer contains the element \(\delta_{k}^{(1)}\) or any of its \(\mu\) conjugates.

Continuing in the same way, we finally get an equivalent system
\[\eta^{(1)}, \eta^{(2)}, \cdots \eta^{(n)}\]
whose divisors
\[p^{\sigma_{1}}, p^{\sigma_{2}}, \cdots p^{\sigma_{n}}\]
form an increasing (or nondecreasing) sequence and for which the term \(\gamma_{i}\), \(\delta_{k}\), or \(\varepsilon_{l}\) belonging to the divisor of each column is absent, together with its conjugates, from all subsequent columns.

Now the total number of the numbers \(\gamma_{1}\), \(\cdots\) \(\gamma_{\lambda}\); \(\delta_{1}\), \(\cdots\) \(\delta_{\mu}\); \(\varepsilon_{1}\), \(\cdots\) \(\varepsilon_{\nu}\) is exactly \(n\). But since at least one of them drops out in each successive column, the last column can contain only a single one of these elements, or none at all. The latter is certainly impossible, for then the \(n\) conjugate numbers \(\left(\eta_{1}^{(n)}, \cdots \eta_{n}^{(n)}\right)\) of this column would be divisible by \(\mathfrak{p}^{M}\), so that the whole determinant \(\left|\eta_{h}^{(i)}\right|\), and hence also the equivalent determinant \(\left|\xi_{h}^{(i)}\right|\), would be divisible by the arbitrarily high power \(\mathfrak{p}^{M}\); that is, it would have to be zero. The \(n\) elements \(\xi^{(1)}\), \(\cdots\) \(\xi^{(n)}\) would therefore not be rationally independent. The first case must therefore occur, and we have the theorem:

Every independent system \(\left(\xi_{i}^{(1)}, \cdots \xi_{i}^{(n)}\right)\) can be transformed into an equivalent one \(\left(\eta_{i}^{(1)}, \cdots \eta_{i}^{(n)}\right)\) in whose last column all but one of the terms \(\gamma\), \(\delta\), \(\varepsilon\) are absent.

\NFolio{HN01}{325}\Head{\SecKey{2-s8}§ 8.}
I first use the simple transformation given in the preceding section to show that one can start from an arbitrary system \((\xi^{(1)}, \cdots \xi^{(n)})\) of independent algebraic integers and arrive at a fundamental system for the integers of the field \(K(\omega)\), and to show how to do it. At the same time, and this is the essential point, one can find the characteristic properties of those systems.

If we transform the system \((\xi^{(1)}, \cdots \xi^{(n)})\) as described above, we get an equivalent system \((\eta^{(1)}, \cdots \eta^{(n)})\) of integers, for whose last element and its first \(\lambda\) conjugates the following congruences modulo \(\mathfrak{p}^{M}\) hold:
\[\eta_{i}^{(n)}\equiv a\gamma_{i}^{(\varrho)} \quad (i=1,2,\cdots\lambda),\]
while all the following \((\mu+\nu)\) elements \(\eta_{\lambda+1}^{(n)}\), \(\cdots\) \(\eta_{n}^{(n)}\) are divisible by \(\mathfrak{p}^{M}\). I have assumed here that \(\gamma^{(\varrho)}\) is the one element that occurs by itself in the last column, that is, in the expansion of the last element \(\eta^{(n)}\).

Now if the integer \(a\) is divisible by exactly \(p^{\nu}\), so that \(a=p^{\nu}e\), where \(e\) no longer contains \(p\), we can replace \(\eta^{(n)}\) by
\[\overline{\eta}^{(n)}=\frac{\eta^{(n)}}{p^{\nu}}\]
without the new system \((\eta^{(1)}, \cdots \eta^{(n-1)}, \overline{\eta}^{(n)})\) ceasing to be a rationally independent system of algebraic integers. For \(\overline{\eta}^{(n)}\) likewise contains no prime divisor of \(p\) to a negative power and agrees with \(\eta^{(n)}\) at all other prime divisors. In this new system \(\left(\eta_{i}^{(1)}, \cdots \eta_{i}^{(n-1)}, \overline{\eta}_{i}^{(n)}\right)\), then, the last column likewise contains only the one element \(\gamma^{(\varrho)}\), but multiplied by \(e\), that is, by a unit modulo \(p\), while in all the earlier columns the number \(\gamma^{(\varrho)}\) is multiplied by an integer coefficient, which therefore contains \(p\) at least as many times as the unit \(e\) does. We can now subtract from each of the first \((n-1)\) elements \(\eta^{(1)}\), \(\cdots\) \(\eta^{(n-1)}\) an integer multiple of the last one, \(\overline{\eta}^{(n)}\), chosen so that none of the new elements
\[\overline{\eta}^{(i)}=\eta^{(i)}-g\overline{\eta}^{(n)}\]
any longer contains the number \(\gamma^{(\varrho)}\) or any of its conjugates, and so that \(\gamma^{(\varrho)}\), multiplied by a unit, occurs only in the last column.

Now in the system \((\overline{\eta}^{(1)}, \cdots \overline{\eta}^{(n-1)}, \overline{\eta}^{(n)})\) transformed in this way, the conjugate elements of the next-to-last column contain only one of the \NFolio{HN01}{326}numbers \(\gamma^{(i)}\), \(\delta^{(k)}\), \(\varepsilon^{(l)}\). Suppose, for example, that \(\delta^{(\sigma)}\) is the only element occurring here, that is, that of the \(n\) numbers conjugate to \(\overline{\eta}^{(n-1)}\) the first \(\lambda\) and the last \(\nu\) are divisible by \(\mathfrak{p}^{M}\), while for the middle \(\mu\) we have
\[\overline{\eta}_{\lambda+k}^{(n-1)}\equiv b_{\sigma}\delta_{k}^{(\sigma)} \quad (k=1,2,\cdots\mu).\]
If we again divide \(\overline{\eta}^{(n-1)}\) by the highest power of \(p\) contained in the coefficient \(b_{\sigma}\), we can now remove the element \(\delta^{(\sigma)}\) and all its conjugates from all the preceding columns, just as above, while it is already absent from the last column. Continuing in the same way, we finally get a system of \(n\) independent algebraic integers of the field \(K(\omega_{1})\) together with their conjugates, in each of whose columns one and only one of the elements \(\gamma\), \(\delta\), \(\varepsilon\) occurs, multiplied by an integer unit modulo \(p\). If we arrange these elements so that first all the numbers \(\gamma^{(1)}\), \(\cdots\) \(\gamma^{(\lambda)}\) occur, then \(\delta^{(1)}\), \(\cdots\) \(\delta^{(\mu)}\), and finally \(\varepsilon^{(1)}\), \(\cdots\) \(\varepsilon^{(\nu)}\), and in each case denote, for example, the product of \(\gamma^{(i)}\) and its corresponding integer unit \(e\), which does not matter for what follows, once again by \(\gamma^{(i)}\), we get the following important result:

There is always a system \((\xi^{(1)}, \cdots \xi^{(n)})\) of algebraic integers of an arbitrary field \(K(\omega)\) for which the associated algebraic system \(\left(\xi_{k}^{(i)}\right)\) is congruent modulo \(\mathfrak{p}^{M}\) to the following simple system:
\[(S)\equiv\begin{pmatrix} \gamma_{1}^{(1)} & \cdots & \gamma_{1}^{(\lambda)}, & 0 & \cdots & 0, & 0 & \cdots & 0 \\ \vdots & & & & & & & & \\ \gamma_{\lambda}^{(1)} & \cdots & \gamma_{\lambda}^{(\lambda)}, & 0 & \cdots & 0, & 0 & \cdots & 0 \\ 0 & \cdots & 0, & \delta_{1}^{(1)} & \cdots & \delta_{1}^{(\mu)}, & 0 & \cdots & 0 \\ & & & \vdots & & & & & \\ 0 & \cdots & 0, & \delta_{\mu}^{(1)} & \cdots & \delta_{\mu}^{(\mu)}, & 0 & \cdots & 0 \\ 0 & \cdots & 0, & 0 & \cdots & 0, & \varepsilon_{1}^{(1)} & \cdots & \varepsilon_{1}^{(\nu)} \\ & & & & & & \vdots & & \\ 0 & \cdots & 0, & 0 & \cdots & 0, & \varepsilon_{\nu}^{(1)} & \cdots & \varepsilon_{\nu}^{(\nu)} \end{pmatrix} \Mod{\mathfrak{p}^{M}}.\]
Here
\[\Gamma=\left(\gamma_{i}^{(\varkappa)}\right), \quad \Delta=\left(\delta_{i'}^{(\varkappa')}\right), \quad \mathrm{E}=\left(\varepsilon_{i''}^{(\varkappa'')}\right)\]
are fundamental systems modulo \(\mathfrak{p}\) for the image fields \(K(\gamma)\), \(K(\delta)\), \(K(\varepsilon)\). Thus for this system we have \NFolio{HN01}{327}\[S\equiv\begin{pmatrix} \Gamma, & 0, & 0 \\ 0, & \Delta, & 0 \\ 0, & 0, & \mathrm{E} \end{pmatrix} \Mod{\mathfrak{p}^{M}};\]
that is, modulo \(\mathfrak{p}^{M}\) it splits into the three partial systems \(\Gamma\), \(\Delta\), \(\mathrm{E}\) corresponding to the associated image fields.

But such a system \(\xi^{(1)}\), \(\cdots\) \(\xi^{(n)}\) is certainly also a fundamental system modulo \(p\) for the field \(K(\omega_{1})\). For a number
\[\xi=u_{1}\xi_{1}^{(1)}+\cdots+u_{n}\xi_{1}^{(n)}\]
is algebraically divisible by \(p\) only if all its \(n\) conjugates contain the Galois prime divisor \(\mathfrak{p}\) as many times as it occurs in \(p\). Thus, if \(p\) is divisible by exactly \(\mathfrak{p}^{r}\), and we replace those \(n\) conjugate numbers by the numbers of the image fields that are congruent to them modulo \(\mathfrak{p}^{M}\), we get the three systems of \(\lambda\), \(\mu\), \(\nu\) congruences, respectively:
\[\begin{aligned} u_{1}\gamma_{g}^{(1)}+\cdots+u_{\lambda}\gamma_{g}^{(\lambda)}&\equiv 0 \Mod{\mathfrak{p}^{r}}, \quad (g=1,2,\cdots\lambda) \\ u_{\lambda+1}\delta_{h}^{(1)}+\cdots+u_{\lambda+\mu}\delta_{h}^{(\mu)}&\equiv 0 \Mod{\mathfrak{p}^{r}}, \quad (h=1,2,\cdots\mu) \\ u_{\lambda+\mu+1}\varepsilon_{i}^{(1)}+\cdots+u_{n}\varepsilon_{i}^{(\nu)}&\equiv 0 \Mod{\mathfrak{p}^{r}}, \quad (i=1,2,\cdots\nu) \end{aligned}.\]
From these it follows at once that the \(n\) coefficients \(u_{h}\) must indeed all be divisible by \(p\). So we readily get the entirely general theorem:

A system \((\xi^{(1)}, \cdots \xi^{(n)})\) is a fundamental system for the integers of the corresponding field if and only if, for every prime number \(p\), it is equivalent to another system that splits modulo \(\mathfrak{p}^{M}\) into the partial systems \(\Gamma\), \(\Delta\), \(\cdots\) \(\mathrm{E}\) belonging to \(p\), with \(\mathfrak{p}\) denoting an arbitrary Galois prime divisor of \(p\) for the domain under consideration.

The very same procedure also leads to the solution of the following problem, which may be called a fundamental problem of higher arithmetic:

Let
\[\mathfrak{D}=P^{\varrho}Q^{\sigma}R^{\tau}\cdots S^{\upsilon}\]
be an arbitrary divisor of the field \(K(\omega_{1})\), so that \(P\), \(Q\), \(\cdots\) \(S\) are prime factors within \(K(\omega_{1})\), which of course may also belong to different real primes \(p\), \(q\), \(\cdots\), and \(\varrho\), \(\sigma\), \(\cdots\) \(\upsilon\) denote integer exponents, which may be positive or negative or may be zero. The totality of all numbers in \(K(\omega_{1})\) that are multiples of \(\mathfrak{D}\) then forms a subdomain of this field, \emph{the ideal \(J(\mathfrak{D})\) belonging to \(\mathfrak{D}\)}. We now set ourselves the problem of finding a fundamental system for all multiples of \(\mathfrak{D}\), that is, of finding a system \NFolio{HN01}{328}\[\eta^{(1)}, \eta^{(2)}, \cdots \eta^{(n)}\]
of \(n\) numbers from \(J(\mathfrak{D})\) such that all multiples of \(\mathfrak{D}\) and only those can be represented in the form
\[u_{1}\eta^{(1)}+\cdots+u_{n}\eta^{(n)}\]
with integer coefficients.

In the special case \(\mathfrak{D}=1\), \(J(\mathfrak{D})=J(1)\) is the domain of all algebraic \emph{integers}; the problem solved before is therefore a special case of this more general one.

Now let \(p\) be an arbitrary real prime number, let \(p\sim P^{d}Q^{e}R^{f}\) be its decomposition within \(K(\omega_{1})\), and let \(P^{\varrho}\), \(Q^{\sigma}\), \(R^{\tau}\) be the powers of those prime factors that occur in \(\mathfrak{D}\). Of course, some of the exponents \(\varrho\), \(\sigma\), \(\tau\) may be zero if the corresponding prime factor does not occur in \(\mathfrak{D}\) at all. I will show that an arbitrary system \((\xi^{(1)}, \cdots \xi^{(n)})\) of independent numbers can always be transformed so that it becomes, to begin with, a fundamental system for the product \(P^{\varrho}Q^{\sigma}R^{\tau}\) of the prime factors of \(\mathfrak{D}\) belonging to \(p\), while for every other prime number \(q\), \(r\), \(\cdots\) it remains entirely unchanged.

For this purpose I can and will assume from the outset that all \(n\) elements \(\xi^{(1)}\), \(\cdots\) \(\xi^{(n)}\) already belong to \(J(\mathfrak{D})\) and so are multiples of \(\mathfrak{D}\), since if not we can always make them so by multiplying them by suitably chosen real integers. I then again consider the associated algebraic system
\[S=\left(\xi_{g}^{(h)}\right) \quad (g,h=1,2,\cdots n)\]
modulo \(\mathfrak{p}^{M}\), where \(\mathfrak{p}\) is the prime divisor of \(p\) used before, and replace the \(n^{2}\) numbers \(\xi_{g}^{(h)}\) by the congruent numbers of the \(n\) image fields \(K(\gamma)\), \(K(\delta)\), \(K(\varepsilon)\). Let
\[\overline{\gamma}^{(1)}, \cdots \overline{\gamma}^{(\lambda)}; \quad \overline{\delta}^{(1)}, \cdots \overline{\delta}^{(\mu)}; \quad \overline{\varepsilon}^{(1)}, \cdots \overline{\varepsilon}^{(\nu)}\]
be the \(\lambda+\mu+\nu\) elements of the partial systems of orders \(\varrho\), \(\sigma\), and \(\tau\) for these image fields, which are the fundamental systems in those fields for the multiples of \(P^{\varrho}\), \(Q^{\sigma}\), \(R^{\tau}\), respectively. Then, for example, the first partial system consists of the \(\lambda\) elements
\[\EqKey{en-eq-102-1}\alpha_{1}^{g}\pi_{1}^{(1)^{h+\varrho}} \quad \left(\begin{aligned} g&=0,1,\cdots k-1 \\ h&=0,1,\cdots d-1 \end{aligned}\right), \tag{1}\]
etc. This being so, the \(n^{2}\) numbers \(\left(\xi_{g}^{(h)}\right)\) in \(S\) can be represented modulo \(\mathfrak{p}^{M}\) as homogeneous linear combinations of the elements \Go{en-eq-102-1}{(1)} and their conjugates with \emph{integer} coefficients, just as in the case (\(\mathfrak{D}=1\)) considered before all the elements could be represented in terms of the \(n\) numbers
\[\gamma^{(1)}, \cdots \gamma^{(\lambda)}; \quad \delta^{(1)}, \cdots \delta^{(\mu)}; \quad \varepsilon^{(1)}, \cdots \varepsilon^{(\nu)}\]
\NFolio{HN01}{329}with integer coefficients. If, then, we transform this system \(\left(\xi_{g}^{(h)}\right)\) in literally the same way as we did before in the special case \(\mathfrak{D}=1\), we arrive at literally the same result, and so we have the entirely general theorem:

In the ideal \(J(\mathfrak{D})\) belonging to a divisor \(\mathfrak{D}\) there is always a system \((\xi^{(1)}, \cdots \xi^{(n)})\) of algebraic numbers whose associated system \(S=\left(\xi_{g}^{(h)}\right)\) is equivalent modulo \(\mathfrak{p}^{M}\) to the following system:
\[S\equiv\begin{pmatrix} \Gamma_{\varrho} & 0 & 0 \\ 0 & \Delta_{\sigma} & 0 \\ 0 & 0 & \mathrm{E}_{\tau} \end{pmatrix} \Mod{\mathfrak{p}^{M}}.\]
Here \(\mathfrak{p}\) is a Galois prime divisor of the prime number \(p\), and, for example,
\[\Gamma_{\varrho}=\begin{pmatrix} \overline{\gamma}_{1}^{(1)} & \cdots & \overline{\gamma}_{1}^{(\lambda)} \\ \vdots & & \\ \overline{\gamma}_{\lambda}^{(1)} & \cdots & \overline{\gamma}_{\lambda}^{(\lambda)} \end{pmatrix}\]
denotes a partial system of order \(\varrho\) for the image field \(K(\gamma)\), etc.; conversely, such a system \((\xi^{(1)}, \cdots \xi^{(n)})\) is certainly also a fundamental system for all multiples of
\[P^{\varrho}Q^{\sigma}R^{\tau}.\]

If we now carry out the same reduction for all prime numbers \(q\), \(r\), \(\cdots\) occurring in \(\mathfrak{D}\) for which the system is not yet a fundamental system, we get, \emph{after a finite number} of such transformations, a system \(\xi^{(1)}\), \(\xi^{(2)}\), \(\cdots\) \(\xi^{(n)}\) that is a fundamental system for \(J(\mathfrak{D})\) at \emph{every} prime number \(p\), and hence an absolute fundamental system for the multiples of \(\mathfrak{D}\). Since, moreover, every other fundamental system for \(\mathfrak{D}\) is obviously equivalent to the one found here, we get the following important theorem, which to my knowledge has not yet been stated. It gives, first, the necessary and sufficient condition for a system \((\xi^{(1)}, \cdots \xi^{(n)})\) to be a fundamental system for an algebraic divisor at all, and second, a way to determine the corresponding divisor \(\mathfrak{D}\) from its fundamental system.

I) A system \((\xi^{(1)}, \cdots \xi^{(n)})\) is a fundamental system for an ideal if and only if, for an arbitrary Galois prime divisor \(\mathfrak{p}\), it splits modulo \(\mathfrak{p}^{M}\) into partial systems
\[\Gamma_{\varrho}, \Delta_{\sigma}, \cdots \mathrm{E}_{\tau}\]
corresponding to the decomposition
\[p\sim P^{d}Q^{e}\cdots R^{f}\]
\NFolio{HN01}{330}of the prime number \(p\) to which \(\mathfrak{p}\) belongs into its prime factors for \(K(\omega_{1})\), and if the same holds for every other prime number \(q\), \(r\), \(\cdots\).

II) If, further, \(P\) is an arbitrary prime divisor of the field \(K(\omega_{1})\) and \(\varrho\) is the order of the corresponding partial system \(\Gamma_{\varrho}\) for the system \((\xi^{(1)}, \cdots \xi^{(n)})\), then
\[\mathfrak{D}=\prod_{(P)}P^{\varrho}\]
is the divisor for which \((\xi^{(1)}, \cdots \xi^{(n)})\) is a fundamental system, when the product is taken over all prime factors of the field \(K(\omega_{1})\).

\Head{\SecKey{2-s9}§ 9.}
The theorem proved at the end of the last section lets us see directly that a good number of fundamental theorems of ideal theory hold, whose proofs otherwise presented great difficulties, not always fully overcome. Thus in two short notes I proved the equivalence of the discriminant of the field and the discriminant of the fundamental equation, and determined all the divisors of this discriminant of the field\Fn{``Ueber die Bestimmung der Discriminante eines algebraischen Körpers'' and ``Ueber die Fundamentalgleichung und die ausserwesentlichen Discriminantentheiler eines algebraischen Körpers''. Nachrichten der Göttinger Akademie for 1897 (meeting of October 30, 1897).}.

I would also like to show briefly how simple the solution of the following more general problem, which is known but has not yet been fully solved, becomes when we use the methods set out here.

Let
\[\mathfrak{D}=P^{\varrho}Q^{\sigma}\cdots S^{\upsilon}\]
be an arbitrary divisor, and let \((\xi^{(1)}, \cdots \xi^{(n)})\) be a fundamental system for the ideal \(J(\mathfrak{D})\). We are to find the value of the corresponding discriminant
\[D(\mathfrak{D})=\left|\xi_{g}^{(h)}\right|^{2}.\]

Obviously, we need only determine how often an arbitrary Galois prime divisor \(\mathfrak{p}\) of an arbitrary real prime number \(p\) occurs in \(D(\mathfrak{D})\). If \(p\sim P^{d}Q^{e}R^{f}\) is the decomposition of \(p\) within \(K(\omega_{1})\), and \(P^{\varrho}\), \(Q^{\sigma}\), \(R^{\tau}\) are again the powers of those prime factors contained in \(\mathfrak{D}\), then the system \(\left(\xi_{g}^{(h)}\right)\) is equivalent to another that is congruent modulo \(\mathfrak{p}^{M}\) to a system that splits in the following form: \NFolio{HN01}{331}\[\begin{pmatrix} \Gamma_{\varrho}, & 0 & 0 \\ 0, & \Delta_{\sigma} & 0 \\ 0, & 0 & \mathrm{E}_{\tau} \end{pmatrix}.\]
Thus the following congruence holds for \(D(\mathfrak{D})\):
\[D(\mathfrak{D})\equiv|\Gamma_{\varrho}|^{2}\cdot|\Delta_{\sigma}|^{2}\cdot|\mathrm{E}_{\tau}|^{2} \Mod{\mathfrak{p}^{M}},\]
where the three factors on the right are equal, respectively, to the discriminants \(D_{\varrho}(\gamma)\), \(D_{\sigma}(\delta)\), \(D_{\tau}(\varepsilon)\) of the partial systems of orders \(\varrho\), \(\sigma\), and \(\tau\) for the fields \(K(\gamma)\), \(K(\delta)\), and \(K(\varepsilon)\). Thus we have
\[D(\mathfrak{D})\equiv D_{\varrho}(\gamma)\cdot D_{\sigma}(\delta)\cdot D_{\tau}(\varepsilon) \Mod{\mathfrak{p}^{M}}.\]
But by the theorem proved at the end of \Go{en-2-s6}{§ 6} we had
\[D_{\varrho}(\gamma)=N(P^{\varrho})^{2}\cdot D_{0}(\gamma)=N(P^{\varrho})^{2}\cdot N(P^{\overline{d}-1}),\]
with \(\overline{d}\) again denoting the ramification number determined in \Go{en-2-s6}{§ 6} for \(P\), so for every real prime number \(p\) we have the equivalence
\[D(\mathfrak{D})\sim N(P^{\varrho}Q^{\sigma}R^{\tau})^{2}\cdot N(P^{\overline{d}-1}Q^{\overline{e}-1}R^{\overline{f}-1}).\]
If we determine in the same way the power of each real prime number contained in \(D(\mathfrak{D})\), we see at once that \(D(\mathfrak{D})\) can be represented in the following simple way:
\[D(\mathfrak{D})=\pm N\left(\prod_{P}P^{\varrho}\right)^{2}\cdot N\left(\prod_{P}P^{\overline{d}-1}\right),\]
when both products are taken over all prime divisors \(P\) of the field \(K(\omega)\), and \(P^{\varrho}\) in each case denotes the power of \(P\) contained in \(\mathfrak{D}\), while \(\overline{d}\) is the order of ramification of \(P\). The first product is therefore \(\prod P^{\varrho}=\mathfrak{D}\); if we further set
\[\prod_{(P)}P^{\overline{d}-1}=\mathfrak{Z}_{\omega}\]
and call \(\mathfrak{Z}_{\omega}\) \emph{the ramification divisor} of \(K(\omega)\), then it consists of all and only those divisors whose order of ramification is greater than one, and we get the simple result:
\[D(\mathfrak{D})=\pm(N(\mathfrak{D}))^{2}\cdot(N(\mathfrak{Z}_{\omega}))=\pm N(\mathfrak{D}^{2}\mathfrak{Z}_{\omega}).\]
If we set \(\mathfrak{D}=1\) in particular, we get for \(D(1)\), the discriminant of the field, the equation
\[D(1)=\pm N(\mathfrak{Z}_{\omega})=\prod p^{k(\overline{d}-1)},\]
which holds in general, whereas the value of the discriminant of the field was previously known only in the so-called regular case, when for no divisor \(P\) is the degree \(d\) divisible by the corresponding prime number \(p\).

\NFolio{HN01}{332}\Head{\SecKey{2-s10}§ 10.}
Let \(\mathfrak{D}\) again be an arbitrary divisor, let \((\xi^{(1)}, \xi^{(2)}, \cdots \xi^{(n)})\) be a fundamental system for \(\mathfrak{D}\), and let \((\overline{\xi}^{(1)}, \overline{\xi}^{(2)}, \cdots \overline{\xi}^{(n)})\) be the system ``\emph{complementary}'' to it, that is, the one we get by forming the reciprocal system of the associated algebraic system
\[S=\begin{pmatrix} \xi_{1}^{(1)} & \cdots & \xi_{1}^{(n)} \\ \vdots & & \\ \xi_{n}^{(1)} & \cdots & \xi_{n}^{(n)} \end{pmatrix}\]
in the usual way and then interchanging its rows and columns. We then have a system
\[\overline{S}=\begin{pmatrix} \overline{\xi}_{1}^{(1)} & \cdots & \overline{\xi}_{1}^{(n)} \\ \vdots & & \\ \overline{\xi}_{n}^{(1)} & \cdots & \overline{\xi}_{n}^{(n)} \end{pmatrix}\]
whose elements likewise form a system of linearly independent numbers of the field \(K(\omega_{1})\) together with their conjugates, as is easily seen from the nature of reciprocal systems. And it follows just as easily that two systems \((\xi^{(i)})\) and \((\overline{\xi}^{(k)})\) are complementary if and only if their elements satisfy the \(n^{2}\) equations
\[\sum_{h=1}^{n}\xi_{h}^{(i)}\overline{\xi}_{h}^{(k)}=\delta_{ik} \quad \left(\begin{aligned} \delta_{ik}&=0, \quad i\gtrless k \\ &=1, \quad i=k \end{aligned}\right),\]
or, more simply, if for indeterminates \(u_{i}\), \(\overline{u}_{k}\) the \emph{single} equation
\[\sum_{h=1}^{n}\left(u_{1}\xi_{h}^{(1)}+\cdots+u_{n}\xi_{h}^{(n)}\right)\left(\overline{u}_{1}\overline{\xi}_{h}^{(1)}+\cdots+\overline{u}_{n}\overline{\xi}_{h}^{(n)}\right)=u_{1}\overline{u}_{1}+\cdots+u_{n}\overline{u}_{n} \tag{1}\]
holds.

As a last application of the results found here, I will now derive the important theorem, proved by Mr. Dedekind in quite a different way, that the complementary system of a fundamental system for a divisor \(\mathfrak{D}\) is again a fundamental system for another divisor \(\overline{\mathfrak{D}}\). I will then give the relation between two such divisors.

For this purpose, by fundamental theorem I proved in \Go{en-2-s8}{§ 8}, I need only show that the system \((\overline{S})\) also splits into partial systems modulo \(\mathfrak{p}^{M}\) for every Galois prime divisor \(\mathfrak{p}\). Once this is done, the order numbers of those partial systems give at once, by (II) \NFolio{HN01}{333}of the same theorem, the powers of the individual prime factors contained in \(\overline{\mathfrak{D}}\).

Let \(p\) again be an arbitrary real prime number, let \(P\), \(Q\), and \(R\) be its prime factors within \(K(\omega_{1})\), and let \(P^{\varrho}\), \(Q^{\sigma}\), \(R^{\tau}\) be the powers of \(P\), \(Q\), \(R\) contained in \(\mathfrak{D}\). If \(\mathfrak{p}\) is one of the Galois prime divisors of \(p\) considered before, then by the theorem just mentioned the following equivalence modulo \(\mathfrak{p}^{M}\) holds for the algebraic system associated with \((\xi^{(1)}, \cdots \xi^{(n)})\):
\[\left(\xi_{i}^{(\varkappa)}\right)\sim\begin{pmatrix} \Gamma_{\varrho} & 0 & 0 \\ 0 & \Delta_{\sigma} & 0 \\ 0 & 0 & \mathrm{E}_{\tau} \end{pmatrix} \Mod{\mathfrak{p}^{M}},\]
where \(\Gamma_{\varrho}\), \(\Delta_{\sigma}\), \(\mathrm{E}_{\tau}\) denote the partial systems of orders \(\varrho\), \(\sigma\), and \(\tau\) for the image fields \(K(\gamma)\), \(K(\delta)\), \(K(\varepsilon)\). But if this is the case, then, as is well known, the reciprocal system, and hence the complementary system too, is equivalent to one that splits in the same way; that is, we have the equivalence
\[\left(\overline{\xi}_{i}^{(\varkappa)}\right)\sim\begin{pmatrix} \overline{\Gamma} & 0 & 0 \\ 0 & \overline{\Delta} & 0 \\ 0 & 0 & \overline{\mathrm{E}} \end{pmatrix} \Mod{\mathfrak{p}^{M}},\]
where now, for example, \(\overline{\Gamma}\) denotes the system complementary to \(\Gamma_{\varrho}\). I will now show that each of these complementary systems \(\overline{\Gamma}\), \(\overline{\Delta}\), \(\overline{\mathrm{E}}\) is a partial system \(\Gamma_{\overline{\varrho}}\), \(\Delta_{\overline{\sigma}}\), \(\mathrm{E}_{\overline{\tau}}\) for those image fields. Once this is proved, we will have shown that \((\overline{\xi}^{(1)}, \cdots \overline{\xi}^{(n)})\) is a fundamental system for a divisor \(\overline{\mathfrak{D}}\) that contains \(P\), \(Q\), and \(R\) to the powers \(\overline{\varrho}\), \(\overline{\sigma}\), \(\overline{\tau}\), respectively.

Obviously, this last proof need only be given for any one of those partial systems, say for \(\Gamma_{\varrho}\). Let \(\alpha\) and \(\pi\) be the expansion numbers for one of the \(\nu=kd\) image fields \(K(\gamma)\). Then the \(\nu=kd\) numbers
\[\EqKey{en-eq-117-2}\alpha^{g}\pi^{h+\varrho} \quad \left(\begin{aligned} g&=0,1,2,\cdots k-1 \\ h&=0,1,2,\cdots d-1 \end{aligned}\right), \tag{2}\]
together with their conjugates, form the partial system \(\Gamma_{\varrho}\), so its elements are the coefficients of the products \(u_{g}v_{h}\) in the expanded expression
\[(u_{0}+u_{1}\alpha+\cdots+u_{k-1}\alpha^{k-1})(v_{0}\pi^{\varrho}+v_{1}\pi^{\varrho+1}+\cdots+v_{d-1}\pi^{\varrho+d-1}). \tag{3}\]
Now this observation makes it easy to find the system complementary to \Go{en-eq-117-2}{(2)}.

\NFolio{HN01}{334}Indeed, let
\[\begin{aligned} \varphi(t)&=t^{k}+a_{k-1}t^{k-1}+\cdots+a_{0}=\left(t-\alpha_{1}\right)\cdots\left(t-\alpha_{k}\right)=0 \\ \psi(\tau)&=\tau^{d}+pC_{d-1}\tau^{d-1}+\cdots+pC_{0}=\left(\tau-\pi_{1}^{(1)}\right)\cdots\left(\tau-\pi_{d}^{(1)}\right)=0 \end{aligned} \tag{4}\]
once again be the two equations that \(\alpha\) and \(\pi\), together with their conjugates, satisfy. If we now expand the quotients
\[\frac{\varphi(t)}{(t-\alpha)\varphi'(\alpha)} \text{ and } \frac{\psi(\tau)}{(\tau-\pi)\psi'(\pi)\pi^{\varrho}}\]
in powers of \(t\) and \(\tau\) and write
\[\EqKey{en-eq-118-5}\begin{aligned} \frac{\varphi(t)}{(t-\alpha)\varphi'(\alpha)}&=\overline{\alpha}^{(0)}+\overline{\alpha}^{(1)}t+\cdots+\overline{\alpha}^{(k-1)}t^{k-1}, \\ \frac{\psi(\tau)}{(\tau-\pi)\psi'(\pi)\pi^{\varrho}}&=\overline{\pi}^{(\varrho)}+\overline{\pi}^{(\varrho+1)}\tau+\cdots+\overline{\pi}^{(\varrho+d-1)}\tau^{d-1}, \end{aligned} \tag{5}\]
I claim that the system formed from the two systems
\[(\overline{\alpha}^{(0)}, \overline{\alpha}^{(1)}, \cdots \overline{\alpha}^{(k-1)}) \text{ and } (\overline{\pi}^{(\varrho)}, \overline{\pi}^{(\varrho+1)}, \cdots \overline{\pi}^{(\varrho+d-1)})\]
by taking the products
\[\overline{\alpha}^{(g)}\overline{\pi}^{(\varrho+h)} \quad \left(\begin{aligned} g&=0,1,\cdots k-1 \\ h&=0,1,\cdots d-1 \end{aligned}\right)\]
is complementary to the system \(((\alpha^{g}\pi^{\varrho+h}))\). The proof of this theorem follows at once from the identity
\[\begin{gathered} \sum_{\alpha}\sum_{\pi}(u_{0}+u_{1}\alpha+\cdots+u_{k-1}\alpha^{k-1})(v_{0}\pi^{\varrho}+v_{1}\pi^{\varrho+1}+\cdots+v_{d-1}\pi^{\varrho+d-1}) \\ \times\frac{\varphi(t)}{(t-\alpha)\varphi'(\alpha)}\cdot\frac{\psi(\tau)}{(\tau-\pi)\psi'(\pi)\pi^{\varrho}}=(u_{0}+u_{1}t+\cdots+u_{k-1}t^{k-1})(v_{0}+v_{1}\tau+\cdots+v_{d-1}\tau^{d-1}), \end{gathered}\]
which is itself only a special case of Lagrange's interpolation formula; for the polynomial in \(t\) and \(\tau\) on the right agrees with the sum on the left at the \(\nu=kd\) pairs of values \(\left(t=\alpha_{g}, \tau=\pi_{g}^{(h)}\right)\), so the two sides are identical. But if we replace the last two factors in each summand on the left by their expansions \Go{en-eq-118-5}{(5)} and then multiply out, that equation becomes
\[\sum_{\alpha,\pi}\left(\left(\sum_{g,h}u_{g}v_{h}\alpha^{g}\pi^{\varrho+h}\right)\left(\sum_{g',h'}t^{g'}\tau^{h'}\overline{\alpha}^{(g')}\overline{\pi}^{(\varrho+h')}\right)\right)=\sum_{g,h}u_{g}v_{h}t^{g}\tau^{h},\]
and comparing coefficients gives the following \(\nu^{2}\) equations:
\[\sum_{\alpha,\pi}(\alpha^{g}\pi^{\varrho+h})(\overline{\alpha}^{(g')}\overline{\pi}^{(\varrho+h')})=\left\{\begin{aligned} 1 \\ 0 \end{aligned}\right.,\]
\NFolio{HN01}{335}according as the two pairs of indices \((g,h)\) and \((g',h')\) are equal or different. But these equations do indeed say that the two systems
\[\alpha^{g}\pi^{\varrho+h} \text{ and } \overline{\alpha}^{(g)}\overline{\pi}^{(\varrho+h)}\]
are complementary.

It is now very easy to show that this complementary system \(((\overline{\alpha}^{(g)}\overline{\pi}^{(\varrho+h)}))\) is a partial system. As is well known, the algebraic numbers \((\overline{\alpha}^{(0)}, \overline{\alpha}^{(1)}, \cdots \overline{\alpha}^{(k-1)})\) and \((\overline{\pi}^{(\varrho)}, \overline{\pi}^{(\varrho+1)}, \cdots \overline{\pi}^{(\varrho+d-1)})\) in \Go{en-eq-118-5}{(5)} are determined by the following equations, which follow directly from \Go{en-eq-118-5}{(5)}:
\[\begin{aligned} \overline{\alpha}^{(g)}&=\frac{\alpha^{k-g-1}+a_{k-1}\alpha^{k-g-2}+\cdots+a_{g+1}}{\varphi'(\alpha)}, \\ \overline{\pi}^{(\varrho+h)}&=\frac{\pi^{d-h-1}+pC_{d-1}\pi^{d-h-2}+\cdots+pC_{h+1}}{\psi'(\pi)\pi^{\varrho}}. \end{aligned} \tag{6}\]
If we note, then, that the coefficients \(a_{r}\) and \(C_{s}\) of the equations are, respectively, real \emph{integers} and algebraic integers in the domain of rationality \(K(\alpha)\), it follows first that the systems
\[(\overline{\alpha}^{(0)}, \overline{\alpha}^{(1)}, \cdots \overline{\alpha}^{(k-1)}) \text{ and } (\overline{\pi}^{(\varrho)}, \overline{\pi}^{(\varrho+1)}, \cdots \overline{\pi}^{(\varrho+d-1)}) \tag{7}\]
are equivalent, respectively, to the following:
\[\EqKey{en-eq-119-7a}\left(\frac{1}{\varphi'(\alpha)}, \frac{\alpha}{\varphi'(\alpha)}, \cdots \frac{\alpha^{k-1}}{\varphi'(\alpha)}\right) \text{ and } \left(\frac{1}{\psi'(\pi)\pi^{\varrho}}, \frac{\pi}{\psi'(\pi)\pi^{\varrho}}, \cdots \frac{\pi^{d-1}}{\psi'(\pi)\pi^{\varrho}}\right). \tag{7a}\]
Now \(\varphi'(\alpha)\) is not divisible by \(p\) at all, while \(\psi'(\pi)\) is equivalent to \(\pi^{\overline{d}-1}\), where the integer \(\overline{d}\) is the order of ramification defined in \Go{en-2-s6}{§ 6} for the divisor \(P\). The two systems \Go{en-eq-119-7a}{(7a)} are thus separately equivalent to
\[(1, \alpha, \cdots \alpha^{k-1}) \text{ and } (\pi^{-(\varrho+\overline{d}-1)}, \pi^{-(\varrho+\overline{d}-2)}, \cdots),\]
and the complementary system formed from them is therefore equivalent to the following:
\[\alpha^{g}\pi^{\overline{\varrho}+h} \quad \left(\begin{aligned} g&=0,1,\cdots k-1 \\ h&=0,1,\cdots d-1 \end{aligned}\right),\]
where for brevity we have set
\[\overline{\varrho}=-(\varrho+\overline{d}-1).\]

The complementary system of \(\Gamma_{\varrho}\) is thus indeed a partial system \(\Gamma_{\overline{\varrho}}\), whose order \(\overline{\varrho}\) is related to \(\varrho\) by the equation
\[\varrho+\overline{\varrho}=-(\overline{d}-1).\]

Now the same relation holds for every divisor \(P\). So if, as before, we write
\[\mathfrak{Z}_{\omega}=\prod P^{\overline{d}-1}\]
\NFolio{HN01}{336}for the ramification divisor belonging to the field \(K(\omega)\), the investigations just carried out give a new and simple proof of the following important theorem:

If \((\xi^{(1)}, \xi^{(2)}, \cdots \xi^{(n)})\) is a fundamental system for an arbitrary divisor \(\mathfrak{D}\), then the complementary system \((\overline{\xi}^{(1)}, \cdots \overline{\xi}^{(n)})\) is likewise a fundamental system for another divisor \(\overline{\mathfrak{D}}\), and between these two divisors we always have the equation
\[\mathfrak{D}\overline{\mathfrak{D}}=\frac{1}{\mathfrak{Z}_{\omega}},\]
with \(\mathfrak{Z}_{\omega}\) denoting the ramification divisor of that field.

\Right{\Sp{Berlin}, June 28, 1900.}
\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. New foundations of arithmetic (1904)}
\Source{\emph{J.\ reine angew.\ Math.} 127 (1904), pp.~51--84}
\PaperTitle{\NFolio{HN04a}{51}New Foundations of Arithmetic.}
\Center{By \emph{K. Hensel}.}
In arithmetic the positive integers, and they alone, are given by nature; zero, negative numbers, fractions, irrational numbers, and imaginary numbers are symbols we have added so that we can carry out all the operations of arithmetic in the enlarged domain. How we denote these newly introduced symbols makes no difference. In the following considerations I would like to introduce a representation of these numbers different from the usual one, and at the same time to use the new principles of arithmetic that follow from it to lay the foundations for a new theory of algebraic numbers. But I should point out that this route also gives us means of investigating transcendental numbers arithmetically, in particular general criteria for whether a number is algebraic or transcendental; for the present investigations give, for the first time, a necessary condition for a given number to be algebraic and not transcendental, and it agrees word for word with the \emph{Cauchy-Puiseux} criterion for algebraic functions of one variable.

\Head{\SecKey{3-s1}§ 1.}
Let \(p\) be an arbitrary prime number. Every positive integer can then be expanded in increasing powers of \(p\) in a unique way so that the coefficients are numbers from the sequence \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p-1\). If
\[\EqKey{en-eq-127-1}A=a_{\alpha}p^{\alpha}+a_{\alpha+1}p^{\alpha+1}+\cdots+a_{\varrho}p^{\varrho} \tag{1.}\]
is this expansion, so that \(a_{\alpha}\) is the first nonzero coefficient, we say that \emph{\(A\) has order number \(\alpha\) with respect to \(p\)}. A number \NFolio{HN04a}{52}\[E=e_{0}+e_{1}p+\cdots+e_{\varrho}p^{\varrho}, \tag{\(1^{\text{a}}\).}\]
with initial coefficient \(e_{0}>0\) is to be called \emph{a unit modulo \(p\)}. Then \Go{en-eq-127-1}{(1.)} gives the equation
\[A=p^{\alpha}E. \tag{2.}\]

Every number can thus be represented in a unique way as the product of a unit and a power of \(p\) whose exponent equals the order number of \(A\).

To represent a series such as
\[B=b_{0}+b_{1}p+b_{2}p^{2}+\cdots+b_{\varrho}p^{\varrho} \tag{3.}\]
more conveniently, we use, by analogy with decimal fractions, the representation
\[B=b_{0}, b_{1}b_{2}\ldots b_{\varrho}, \tag{\(3^{\text{a}}\).},\]
where in general the coefficient \(b_{k}\) multiplied by \(p^{k}\) is put in the \(k\)th place after the comma.

When we investigate how a number \(A\) behaves for the prime number \(p\), its absolute magnitude is quite incidental; what matters especially, on the other hand, is which power of \(p\) it contains as a factor and what its initial terms are in the representation \Go{en-eq-127-1}{(1.)}. In the representation (\(3^{\text{a}}\).) the first digits \(b_{0}\), \(b_{1}\), \(b_{2}\), \(\ldots\) are therefore much more important for these investigations than the last ones \(b_{\varrho}\), \(b_{\varrho-1}\), \(\ldots\).

If, for example, we add the term \(4\cdot 5^{10}\) to the number \(13=3+2\cdot 5\), then in every congruence whose modulus is a power \(5^{h}\) with exponent \(h\leqq 10\) we can freely substitute the very large number \(13+4\cdot 5^{10}\) for 13, and conversely. For all such investigations the two numbers
\[3,2 \text{ and } 3,2000000004\]
are therefore equivalent, just as the two ordinary decimal fractions written in the same way would be equivalent if no greater accuracy than one unit in the ninth decimal place were required, or if numbers of the order of magnitude \(\left(\frac{1}{10}\right)^{10}\) were neglected.

We will take this property of numbers in relation to the prime number \(p\) into account by arranging all the integers in a different order for the domain of \(p\).

\NFolio{HN04a}{53}Given two numbers
\[B=b_{0}, b_{1}b_{2}\ldots \text{ and } C=c_{0}, c_{1}c_{2}\ldots,\]
we will say that \(B\) is greater than \(C\) for the domain of \(p\) if the first nonzero difference among
\[b_{0}-c_{0}, b_{1}-c_{1}, \ldots\]
is positive.

To bring out this ordering more clearly, we assign to each number
\[\begin{aligned} B&=b_{0}+b_{1}p+b_{2}p^{2}+\cdots+b_{\varrho}p^{\varrho} \\ &=b_{0}, b_{1}b_{2}\ldots b_{\varrho} \end{aligned}\]
a measure
\[\overline{B}=b_{0}+\frac{b_{1}}{g}+\frac{b_{2}}{g^{2}}+\cdots+\frac{b_{\varrho}}{g^{\varrho}},\]
where \(g\) denotes an integer greater than \(p\), chosen arbitrarily but fixed once and for all. For the prime numbers \(p=2,\penalty300  3,\penalty300  5,\penalty300  7\) below 10 we can and will simply take \(g\) equal to 10. Then, for such domains, the measure \(\overline{B}\) corresponding to a number \(B=b_{0}, b_{1}b_{2}\ldots b_{\varrho}\) is simply the ordinary decimal fraction written with the same digits.

Obviously, each number \(B\) then has one and only one measure \(\overline{B}\), and the ordering of these numbers just given coincides with the following:

Of two numbers \(B\) and \(C\), the one with the greater measure is the greater for the domain of \(p\).

We will express this relation by the inequality
\[B>C \quad (p);\]
in words, \(B\) is greater than \(C\) for the domain of \(p\).

If we drop the digits of \(B\) that follow a digit \(b_{k}\), we get a number
\[B_{k}=b_{0}, b_{1}b_{2}\ldots b_{k}\]
that is different from \(B\) but congruent to \(B\) for every power of \(p\) as modulus whose exponent is less than or equal to \(k+1\). I will therefore call these numbers \(B_{k}\) \emph{the approximate values of \(B\) for the domain of \(p\)}, \NFolio{HN04a}{54}because they can be substituted for \(B\) in any investigation in which multiples of \(p^{k+1}\) may be neglected. Under the new ordering by magnitude, the approximate values \(B_{0}\), \(B_{1}\), \(B_{2}\), \(\ldots\) differ from \(B\) in turn by numbers that grow smaller and smaller. If \(B=b_{0}, b_{1}\ldots b_{\varrho}\), then all the approximate values \(B_{\varrho+1}\), \(B_{\varrho+2}\), \(\ldots\) are equal to one another, namely equal to \(B\).

If we set aside the restriction that the coefficients \(b_{i}\) are to be reduced modulo \(p\), one and the same number \(B\) can be represented in the form
\[B=\overline{b}_{0}+\overline{b}_{1}p+\cdots+\overline{b}_{\sigma}p^{\sigma}\]
in many different ways. We will allow such ``\emph{unreduced}'' representations too, but distinguish them carefully from the uniquely determined ``\emph{reduced}'' representation.

If we write the unreduced number \(B=\sum\overline{b}_{i}p^{i}\) in the form
\[\begin{aligned} B&=(\overline{b}_{0}-p\varepsilon_{1})+(\varepsilon_{1}+\overline{b}_{1}-p\varepsilon_{2})p+(\varepsilon_{2}+\overline{b}_{2}-p\varepsilon_{3})p^{2}+\cdots \\ &=b_{0}+b_{1}p+b_{2}p^{2}+\cdots, \end{aligned}\]
we can determine the numbers \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\) in a unique way so that the new coefficients \(b_{0}\), \(b_{1}\), \(b_{2}\), \(\ldots\) are all reduced. The linear equations that determine them are the following:
\[\begin{matrix} \overline{b}_{0} & = & b_{0}+p\varepsilon_{1} \\ \varepsilon_{1}+\overline{b}_{1} & = & b_{1}+p\varepsilon_{2} \\ \varepsilon_{2}+\overline{b}_{2} & = & b_{2}+p\varepsilon_{3} \\ \hdotsfor{3} \end{matrix}.\]

The first equation determines \(b_{0}\) as the least residue of \(\overline{b}_{0}\) modulo \(p\) and so obviously determines \(\varepsilon_{1}\) uniquely as well; the second likewise determines \(b_{1}\) and \(\varepsilon_{2}\), and so on. These equations therefore always give a uniquely determined solution, however many of them there are. If we write \(B\) in the abbreviated form
\[B=\overline{b}_{0}, \overline{b}_{1}\overline{b}_{2}\ldots,\]
then, working from left to right, we replace each digit by its least residue modulo \(p\) and increase the next digit by \(\varepsilon_{i}\) when \(\varepsilon_{i}p\) has been dropped from the preceding one.

\NFolio{HN04a}{55}Addition and multiplication of two numbers
\[B=b_{0}, b_{1}b_{2}\ldots \text{ and } C=c_{0}, c_{1}c_{2}\ldots\]
are carried out exactly as with decimal fractions, except that the operations begin not with the last digits but with the first, \(b_{0}\) and \(c_{0}\). And if one of the resulting digits is greater than \(p-1\), we add the corresponding number of units not to its neighbor on the left but to the one on the right. For the sum and product of the two numbers \(B\) and \(C\) obviously have the following representations in unreduced form:
\[\begin{aligned} B+C&=(b_{0}+c_{0})+(b_{1}+c_{1})p+(b_{2}+c_{2})p^{2}+\cdots \\ BC&=b_{0}c_{0}+(b_{0}c_{1}+b_{1}c_{0})p+(b_{0}c_{2}+b_{1}c_{1}+b_{2}c_{0})p^{2}+\cdots \end{aligned}.\]
These must then be put into reduced form by the rule just given. The procedure is easiest to see in the following two examples, in which the prime number \(p\) is taken to be 5:
\[\begin{array}{r@{}l} 2, & 3042134 \\ +3, & 2413123 \\ \hline 0, & 10113031 \end{array}\]
\[\begin{array}{r@{}l@{}l@{}l@{}l@{}l@{}l@{}l} 4, & 3 & 2 & 4 & & & & \\ 3, & 4 & 0 & 3 & & & & \\ \hline 2, & 1 & 3 & 3 & 2 & & & \\ & 1 & 0 & 1 & 3 & 3 & & \\ & & & 2 & 1 & 3 & 3 & 2 \\ \hline 2, & 2 & 3 & 1 & 2 & 2 & 4 & 2 \end{array} \quad (5)\]

If
\[B=p^{\beta}E, C=p^{\gamma}E'\]
are two arbitrary numbers, then from the equation
\[BC=p^{\beta+\gamma}EE',\]
once we notice that the product of two units modulo \(p\) is obviously again a unit, we have the theorem:

The order number of a product is equal to the sum of the order numbers of its factors.

The sum or product of arbitrarily many number-quantities is again a number-quantity of the same kind.

\NFolio{HN04a}{56}It is different with the difference and with the quotient of two number-quantities. Under certain conditions the result of such an operation is not in the domain defined so far, and we are therefore forced to extend it in a suitable way.

By the difference \(A-B\) I mean a reduced number-quantity
\[C=c_{0}, c_{1}c_{2}\ldots\]
satisfying the condition
\[B+C=A\]
or the condition
\[\EqKey{en-eq-147-4}(b_{0}+c_{0})+p(b_{1}+c_{1})+p^{2}(b_{2}+c_{2})+\cdots=a_{0}+a_{1}p+a_{2}p^{2}+\cdots. \tag{4.}\]
Similarly, by the quotient \(\frac{A}{B}\) I mean a number-quantity \(D\) for which \(BD=A\).

If we write equation \Go{en-eq-147-4}{(4.)} in the form
\[\begin{aligned} C&=c_{0}+c_{1}p+c_{2}p^{2}+\cdots=(a_{0}-b_{0})+(a_{1}-b_{1})p+(a_{2}-b_{2})p^{2}+\cdots \\ &=(a_{0}-b_{0}+p\varepsilon_{1})+(a_{1}-\varepsilon_{1}-b_{1}+p\varepsilon_{2})p+(a_{2}-\varepsilon_{2}-b_{2}+p\varepsilon_{3})p^{2}+\cdots, \end{aligned}\]
we get the following equations for the reduced coefficients \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\):
\[\EqKey{en-eq-148-5}\left\{\begin{matrix} c_{0} & = & a_{0} & -b_{0}+p\varepsilon_{1} \\ c_{1} & = & a_{1}-\varepsilon_{1} & -b_{1}+p\varepsilon_{2} \\ c_{2} & = & a_{2}-\varepsilon_{2} & -b_{2}+p\varepsilon_{3}, \\ \hdotsfor{4} \end{matrix}\right.. \tag{5.}\]
These determine the coefficients uniquely in succession; for the first gives \(c_{0}\) and \(\varepsilon_{1}\), the second \(c_{1}\) and \(\varepsilon_{2}\), and so on.

The resulting rule for subtracting a number \(B=b_{0}, b_{1}\ldots b_{\varrho}\) from another number \(A=a_{0}, a_{1}\ldots a_{\varrho}\) thus agrees completely with the rule for subtracting decimal fractions. Only, again, we must start the operation with the first digits \(a_{0}\) and \(b_{0}\), and whenever the subtrahend \(b_{i}\) is greater than the minuend \(a_{i}\), we borrow one unit from the digit \(a_{i+1}\) next to it on the right. With base number 5 this gives the following example:
\[\begin{array}{r@{}l} 3, & 121341 \\ -4, & 434320 \\ \hline 4, & 131411 \end{array} \quad (5)\]
\NFolio{HN04a}{57}This operation can always be carried out and always gives a uniquely determined result when the integer \(A\) is greater than or equal to the integer \(B\) in the ordinary sense of the word. If, on the other hand, \(B\) is greater than \(A\), the domain of the positive integers must in any case be extended so that the result of the operation \(A-B\) lies in the domain of numbers. This is usually done by assigning to every number \(A\) a \emph{symbol \(A'=-A\)}, defined by the equation
\[A+A'=0.\]
Now, when we investigate numbers in their relation to the prime number \(p\), this extension would give an unnatural ordering of all the number symbols and make it much harder to see the laws that hold here.

I therefore want to use the following considerations to extend the domain of the positive integers in a different way and then show that, in this larger domain, to begin with, the four elementary operations of arithmetic can be carried out without any restriction and always lead to uniquely determined results.

If
\[A=a_{0}, a_{1}a_{2}\ldots a_{\varrho}, \quad B=b_{0}, b_{1}b_{2}\ldots b_{\varrho}\]
are given quite arbitrarily, solving the linear equations \Go{en-eq-148-5}{(5.)} always gives us a uniquely determined sequence of integers reduced modulo \(p\),
\[c_{0}, \quad c_{1}, \quad c_{2}, \quad \ldots\]
which can be continued as far as we like but does not terminate if \(A\) is less than \(B\). If we consider the positive integer
\[C_{\sigma}=c_{0}, c_{1}c_{2}\ldots c_{\sigma}=c_{0}+c_{1}p+c_{2}p^{2}+\cdots+c_{\sigma}p^{\sigma}\]
formed from the first \(\sigma+1\) numbers in this sequence, it does not satisfy the equation \(A-B=C_{\sigma}\), but it does satisfy the congruence
\[A-B\equiv C_{\sigma} \quad \ModB{\mon{p^{\sigma+1}}},\]
since the \(\sigma+1\) numbers \(c_{0}\), \(c_{1}\), \(\ldots\), \(c_{\sigma}\) satisfy equations \Go{en-eq-148-5}{(5.)}. Thus, by the definition given on p. 53, the number \(C_{\sigma}\) would be an approximate value \NFolio{HN04a}{58}of a number-quantity defined by the equation
\[A-B=C,\]
and this relation holds for every value of \(\sigma\), however large, if we extend the sequence of coefficients \(c\) far enough.

If we investigate numbers not for their behavior modulo \(p\) but, as usual, in terms of their magnitude, we are forced to introduce what are called \emph{irrational} numbers. Thus, for example, we define the number \(\pi\) by the indefinitely continued decimal fraction
\[\pi=3,14159265\ldots,\]
because we know a way of calculating its digits as far as we like so that it satisfies the equation defining \(\pi\) to any given accuracy.

We will extend the domain of the positive integers in the same way, by defining each finite or infinite series with integer coefficients reduced modulo \(p\),
\[C=c_{0}+c_{1}p+c_{2}p^{2}+\cdots=c_{0}, c_{1}c_{2}\ldots,\]
as \emph{a number-quantity for the domain of \(p\)} if there is a rule for calculating its coefficients as far as we ever wish.

I first show that in this extended domain, and only in this one, not only subtraction but also division of one ordinary integer by another gives a well-defined result. Let
\[A=a_{0}, a_{1}a_{2}\ldots a_{\varrho}, \quad B=b_{0}, b_{1}b_{2}\ldots b_{\varrho}\]
be two integers, and suppose for the moment that \(b_{0}\) is not zero. Now if \(A\) is a multiple of \(B\), then \(C=\frac{A}{B}\) is the integer for which \(A=BC\). The unknown coefficients \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) follow from the equation
\[a_{0}+a_{1}p+a_{2}p^{2}+\cdots=b_{0}c_{0}+(b_{0}c_{1}+b_{1}c_{0})p+(b_{0}c_{2}+b_{1}c_{1}+b_{2}c_{0})p^{2}+\cdots.\]
If we write the left side in the form
\[(a_{0}+p\varepsilon_{1})+(a_{1}-\varepsilon_{1}+p\varepsilon_{2})p+(a_{2}-\varepsilon_{2}+p\varepsilon_{3})p^{2}+\cdots,\]
\NFolio{HN04a}{59}we get the following equations to determine the integers \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\):
\[\begin{matrix} c_{0} & = & \frac{a_{0}+p\varepsilon_{1}}{b_{0}}, \\ c_{1} & = & \frac{a_{1}-\varepsilon_{1}+p\varepsilon_{2}-b_{1}c_{0}}{b_{0}}, \\ c_{2} & = & \frac{a_{2}-\varepsilon_{2}+p\varepsilon_{3}-(b_{1}c_{1}+b_{2}c_{0})}{b_{0}}, \\ \hdotsfor{3} \end{matrix}.\]
Here we first choose \(\varepsilon_{1}\), as is always possible, so that \(c_{0}\) is a reduced integer, then \(\varepsilon_{2}\) so that \(c_{1}\) is reduced, etc. If \(\frac{A}{B}\) is an integer, the series terminates. If \(\frac{A}{B}\) is not an integer, we get in this way a well-defined series \(C=c_{0}, c_{1}c_{2}\ldots\) whose approximate values \(C_{k}\) satisfy the congruence
\[A\equiv BC_{k} \quad \ModB{\mon{p^{k+1}}}\]
to any desired degree of approximation if the exponent \(k\) is taken large enough, and which we will therefore define as the quotient \(\frac{A}{B}\) for the domain of \(p\).

As we can easily see, we can also divide one number \(A\) by another \(B\) exactly as we divide two decimal fractions. We first determine the digit \(c_{0}\) so that \(A\) and \(c_{0}B\) agree in the first digit and thus
\[A-c_{0}B=0, a_{1}'a_{2}'\ldots.\]
Then we determine \(c_{1}\), \(c_{2}\), \(\ldots\) so that
\[\begin{aligned} A-(c_{0}+c_{1}p)B&=0, 0a_{2}''\ldots, \\ A-(c_{0}+c_{1}p+c_{2}p^{2})B&=0, 00a_{3}'''\ldots \end{aligned}.\]
We then have, indeed,
\[\begin{gathered} C_{k}=c_{0}+c_{1}p+c_{2}p^{2}+\cdots+c_{k}p^{k} \\ A-C_{k}B\equiv 0 \quad \ModB{\mon{p^{k+1}}}; \end{gathered}\]
that is, the resulting number-quantity \(C=\sum c_{k}p^{k}\) is the desired quotient \(\frac{A}{B}\) for the domain of \(p\).

\NFolio{HN04a}{60}Thus, for example, for the base number \(p=5\) we get
\[\begin{array}{r@{}l@{}l@{}l@{}l@{}l@{}l@{}l@{}l@{}l@{}l@{}l} 3, & 1 & 2 & \multicolumn{9}{@{}l}{:4,21=2,\overline{4220} \overline{4220}4\ldots} \\ 3, & 0 & 3 & & & & & & & & & \\ \cline{1-3} & 1 & 4 & 4 & 4 & \ldots & & & & & & \\ & 1 & 1 & 1 & 1 & & & & & & & \\ \cline{2-6} & & 3 & 3 & 3 & 4 & 4 & \ldots & & & & \\ & & 3 & 0 & 3 & & & & & & & \\ \cline{3-8} & & & 3 & 0 & 4 & 4 & \ldots & & & & \\ & & & 3 & 0 & 3 & & & & & & \\ \cline{4-8} & & & & & 1 & 4 & 4 & 4 & 4 & \ldots & \\ & & & & & 1 & 1 & 1 & 1 & & & \\ \cline{6-11} & & & & & & 3 & 3 & 3 & 4 & 4 & \ldots \end{array} \quad (5).\]
We see that this division gives a periodic series.

I will look more closely in what follows at these new number-quantities, of which the rational numbers form a subdomain, and first give the rules for the elementary operations on them.

\Head{\SecKey{3-s2}§ 2.}
Let
\[A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots=a_{0}, a_{1}a_{2}\ldots\]
be an arbitrary number in the domain defined in the preceding section, so that its coefficients \(a_{0}\), \(a_{1}\), \(a_{2}\), \(\ldots\) form an infinite sequence of well-defined reduced integers. Then for each \(k=0, 1, 2 \ldots\) let us call the integer
\[A_{k}=a_{0}+a_{1}p+a_{2}p^{2}+\cdots+a_{k}p^{k}=a_{0}, a_{1}a_{2}\ldots a_{k}\]
\emph{the \(k\)th approximate value of \(A\)}. These approximate values
\[A_{0}, A_{1}, A_{2}, \ldots,\]
or the integers
\[a_{0}, \quad a_{0}, a_{1}, \quad a_{0}, a_{1}a_{2}, \ldots,\]
then form a uniquely determined sequence of well-defined integers for which in general
\[A_{k}=A_{k-1}+a_{k}p^{k}\]
and hence
\[A_{k}\equiv A_{k-1} \quad \ModB{\mon{p^{k}}}.\]
\NFolio{HN04a}{61}Each of these integers is thus an approximate value for all the numbers that follow it in the sequence. We will call the number \(A\) itself the limit of the sequence of integers
\[A_{0}, A_{1}, A_{2}, \ldots\]
and express this relation by the equation
\[A=\lim_{k=\infty}A_{k} \quad (p).\]

Here, too, by \emph{the measure of \(A\)} we will mean the ordinary rational or irrational number
\[\overline{A}=a_{0}+\frac{a_{1}}{g}+\frac{a_{2}}{g^{2}}+\cdots,\]
where \(g\) denotes any integer greater than \(p\) fixed once and for all. Then \(\overline{A}\) is the limit that the measures \(\overline{A}_{0}\), \(\overline{A}_{1}\), \(\overline{A}_{2}\), \(\ldots\) of the approximate values \(A_{0}\), \(A_{1}\), \(A_{2}\), \(\ldots\) of \(A\) approach as closely as we like; that is, in the ordinary sense,
\[\overline{A}=\lim_{k=\infty}\overline{A}_{k}.\]

Of two numbers \(A\) and \(B\) in our domain, I call the one whose measure has the greater value the greater for the domain of \(p\). If \(A>B\) \((p)\), then the same inequality holds for any two integer approximate values \(A_{k}\) and \(B_{l}\) as soon as \(k\) and \(l\) are chosen large enough.

If
\[A=a_{\alpha}p^{\alpha}+a_{\alpha+1}p^{\alpha+1}+\cdots,\]
so that \(a_{\alpha}\) is the first nonzero coefficient of \(A\), I say that \emph{\(A\) has order number \(\alpha\) for the domain of \(p\)}. A number
\[E=e_{0}+e_{1}p+e_{2}p^{2}+\cdots\]
for which \(e_{0}>0\) is called \emph{a unit for the domain of \(p\)}.

Two numbers
\[A=a_{0}, a_{1}a_{2}\ldots, A'=a_{0}', a_{1}'a_{2}'\ldots\]
are called \emph{equal} if their approximate values
\[A_{0}, A_{1}, A_{2}, \ldots, \quad A_{0}', A_{1}', A_{2}', \ldots\]
\NFolio{HN04a}{62}are congruent, once the indices are large enough, for every power of \(p\) as modulus, however high; that is, if for an arbitrarily high power \(p^{M}\) of \(p\) the congruences
\[A_{k}\equiv A_{l}' \quad \ModB{\mon{p^{M}}}\]
hold as soon as \(k\) and \(l\) are taken large enough. It follows at once that \(A\) is equal to \(A'\) if and only if the corresponding reduced numbers \(a_{i}\) and \(a_{i}'\) are all equal, that is, if \(A\) and \(A'\) have the same digits, or if the limits of the measures of the approximate values of \(A\) and \(A'\) are equal to one another.

Here too we will set aside the restriction that the coefficients \(a_{0}\), \(a_{1}\), \(\ldots\) of the numbers \(A\) must be reduced, that is, less than \(p\), and also consider series
\[\EqKey{en-eq-164-1}A=\overline{a}_{0}+\overline{a}_{1}p+\overline{a}_{2}p^{2}+\cdots \tag{1.}\]
whose coefficients are either arbitrary integers or are themselves infinite series, that is, general number-quantities in our domain. Then we have the important theorem:

Every number-quantity \(A=\overline{a}_{0}+\overline{a}_{1}p+\cdots\) is equal to a uniquely determined reduced number-quantity \(a_{0}+a_{1}p+\cdots\).

\noindent For if we write the series \Go{en-eq-164-1}{(1.)} in the form
\[\overline{a}_{0}+\overline{a}_{1}p+\overline{a}_{2}p^{2}+\cdots=(\overline{a}_{0}-p\varepsilon_{1})+(\varepsilon_{1}+\overline{a}_{1}-p\varepsilon_{2})p+(\varepsilon_{2}+\overline{a}_{2}-p\varepsilon_{3})p^{2}+\cdots,\]
we can determine \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\), \(\ldots\) in succession so that the coefficients of the series on the right, however far we go, are numbers reduced modulo \(p\). And the reduced series on the right is equal to the given one by the definition just laid down, since their approximate values eventually become congruent for every power of \(p\) as modulus, however high.

In particular, the number-quantity \(O\) defined by the series
\[O=p, p-1\ p-1\ p-1\ \ldots\]
is equal to zero, since it is equal to the series
\[O=p+p(p-1)+p^{2}(p-1)+\cdots,\]
whose approximate values \(O_{k}=p^{k+1}\), as \(k\) increases, are divisible by every power of \(p\), however high. For the same reason the series
\[O_{r}=0,00\ldots p\ p-1\ p-1\ \ldots\]
\NFolio{HN04a}{63}is also equal to zero, because it is equal to \(p^{r}\cdot O\). In general, an unreduced number
\[O=o_{0}+o_{1}p+o_{2}p^{2}+\cdots\]
is equal to zero if and only if its coefficients satisfy the equations
\[\begin{matrix} o_{0} & = & p\varepsilon_{1}, \\ o_{1}+\varepsilon_{1} & = & p\varepsilon_{2}, \\ o_{2}+\varepsilon_{2} & = & p\varepsilon_{3}, \\ \hdotsfor{3} \end{matrix},\]
that is, if we can choose the quantities \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\) so that all these equations hold. We can see that the assertion is true by writing \(O\) in the form
\[O=(o_{0}-p\varepsilon_{1})+(o_{1}+\varepsilon_{1}-p\varepsilon_{2})p+\cdots+(o_{k}+\varepsilon_{k}-p\varepsilon_{k+1})p^{k}+\cdots.\]
For if the coefficient of \(p^{k}\) were the first one that cannot be made zero by a suitable choice of \(\varepsilon_{k+1}\), then the \((k+1)\)th approximate value and all the following ones would not be divisible by \(p^{k+1}\), so \(O\) would then be greater than zero.

By the sum \(A+B\) and the difference \(A-B\) of two numbers \(A\) and \(B\) in our domain I now mean the numbers \(C\) and \(D\) whose approximate values
\[C_{0}, C_{1}, C_{2}, \ldots \text{ and } D_{0}, D_{1}, D_{2}, \ldots\]
are congruent to the sum and the difference, respectively, of the approximate values of \(A\) and \(B\), that is, are congruent respectively to
\[A_{0}+B_{0}, A_{1}+B_{1}, \ldots \text{ and } A_{0}-B_{0}, A_{1}-B_{1}, \ldots.\]
We can express these two definitions more briefly by the equations
\[\begin{aligned} A+B&=\lim_{k=\infty}(A_{k}+B_{k}) \quad (p), \\ A-B&=\lim_{k=\infty}(A_{k}-B_{k}) \quad (p) \end{aligned}.\]

Thus in unreduced form we have
\[\begin{aligned} A+B&=(a_{0}+b_{0})+(a_{1}+b_{1})p+(a_{2}+b_{2})p^{2}+\cdots, \\ A-B&=(a_{0}-b_{0})+(a_{1}-b_{1})p+(a_{2}-b_{2})p^{2}+\cdots, \end{aligned}\]
and in reduced form, \NFolio{HN04a}{64}\[\begin{aligned} A+B&=(a_{0}-p\varepsilon_{1}+b_{0})+(a_{1}+\varepsilon_{1}-p\varepsilon_{2}+b_{1})p+(a_{2}+\varepsilon_{2}-p\varepsilon_{3}+b_{2})p^{2}+\cdots, \\ A-B&=(a_{0}+p\varepsilon_{1}-b_{0})+(a_{1}-\varepsilon_{1}+p\varepsilon_{2}-b_{1})p+(a_{2}-\varepsilon_{2}+p\varepsilon_{3}-b_{2})p^{2}+\cdots. \end{aligned}\]
In this way we get uniquely determined reduced numbers \(C\) and \(D\) for \(A+B\) and \(A-B\). We can also write these definitions in the form
\[A\pm B=\lim_{k=\infty}(A_{k}\pm B_{k}) \quad (p).\]
We can see at once, too, that to form the sum and the difference we must apply the rules given on pp. 55 and 56 for integers, with the provision that if
\[A=a_{0}, a_{1}a_{2}\ldots a_{\varrho}\]
happens to be an integer, we may have to write the minuend \(A\) in the unreduced form
\[a_{0}, a_{1}a_{2}\ldots a_{\varrho}+p\ p-1\ p-1\ldots\]
to form \(A-B\).

Likewise, by the product \(AB\) I mean the number \(C\) whose approximate values \(C_{0}\), \(C_{1}\), \(C_{2}\) \(\ldots\) become congruent modulo an arbitrarily high power of \(p\) to the products
\[A_{0}B_{0}, A_{1}B_{1}, A_{2}B_{2}, \ldots\]
of the approximate values of \(A\) and \(B\), so that
\[AB=\lim_{k=\infty}(A_{k}B_{k}) \quad (p).\]
We then see at once that the number \(C=AB\) is uniquely determined and that in its unreduced form it is again equal to
\[C=a_{0}b_{0}+(a_{0}b_{1}+a_{1}b_{0})p+\cdots.\]
It follows in particular from this definition of the product that every number
\[A=a_{\alpha}p^{\alpha}+a_{\alpha+1}p^{\alpha+1}+\cdots\]
whose order number is equal to \(\alpha\) can be represented in the form
\[A=p^{\alpha}\cdot E=p^{\alpha}(a_{\alpha}+a_{\alpha+1}p+\cdots),\]
where \(E\) denotes a unit in our domain. If, moreover,
\[A=p^{\alpha}E, \quad B=p^{\beta}E'\]
\NFolio{HN04a}{65}are two arbitrary numbers, with \(\alpha\) and \(\beta\) their order numbers, and we note that here too the product of two units is again a unit, we get for the product the representation
\[AB=p^{\alpha+\beta}EE'=p^{\alpha+\beta}\overline{E}.\]

The order number of a product is thus always equal to the sum of the order numbers of its factors.

The product of two numbers \(A\) and \(B\) is equal to zero if and only if one of the factors is zero. For if both numbers are nonzero and \(A=p^{k}E\), \(B=p^{l}E'\), then their product
\[AB=p^{k+l}EE'\]
is certainly not equal to zero, since \(EE'\) is again a unit.

Finally, suppose to begin with that
\[A=a_{0}, a_{1}a_{2}\ldots, B=b_{0}, b_{1}b_{2}\ldots\]
are two units of our domain, so that \(a_{0}\) and \(b_{0}\) are nonzero. By the quotient \(\frac{A}{B}\) I mean the number \(G\) whose approximate values \(G_{0}\), \(G_{1}\), \(G_{2}\) \(\ldots\) agree with the quotients
\[\frac{A_{0}}{B_{0}}, \frac{A_{1}}{B_{1}}, \frac{A_{2}}{B_{2}}, \ldots\]
for arbitrarily high powers of \(p\) as moduli, so that
\[\frac{A}{B}=\lim_{k=\infty}\frac{A_{k}}{B_{k}} \quad (p).\]
This requirement too determines \(G\) uniquely within our domain, and it can be found to any desired accuracy by the division procedure given on p. 58. We also see from the congruence
\[c_{0}\equiv\frac{a_{0}}{b_{0}} \text{ or } c_{0}b_{0}\equiv a_{0}, \quad \ModB{\mon{p}}\]
that \(c_{0}>0\) as well, and hence that the quotient of two units is again a unit.

If, on the other hand, \(A\) and \(B\) are not units, say
\[A=p^{\alpha}E, \quad B=p^{\beta}E',\]
\NFolio{HN04a}{66}and we define the quotient \(\frac{A}{B}\) exactly as before, we get
\[\frac{A}{B}=p^{\alpha-\beta}\frac{E}{E'}=p^{\alpha-\beta}\overline{E}.\]
Thus, for the division of two numbers of our domain by one another to be possible without restriction, it is necessary and sufficient that we also include in it such number-quantities as
\[G=\frac{G_{-\varrho}}{p^{\varrho}}+\frac{G_{-(\varrho-1)}}{p^{\varrho-1}}+\cdots+\frac{G_{-1}}{p}+G_{0}+G_{1}p+\cdots\]
that have a negative order number and whose expansion therefore begins with a finite number of negative powers of \(p\). We will do this and call a number for the domain of \(p\) \emph{integral} or \emph{fractional} according as it contains no negative powers of \(p\) or a finite number of them. We then give the fraction \(G\) the order number \(-\varrho\) if the expansion begins with \(\frac{G_{-\varrho}}{p^{\varrho}}\), that is, if
\[G=p^{-\varrho}E.\]
Then we have the theorem:

The order number of the quotient of two numbers is equal to the difference of the order numbers of the numerator and the denominator.

We will call the totality of all number-quantities
\[A=a_{\varrho}p^{\varrho}+a_{\varrho+1}p^{\varrho+1}+\cdots\]
whose coefficients are well-defined numbers from the sequence \(0,\penalty300  1,\penalty300  \ldots,\penalty300  p-1\) and whose order number \(\varrho\) is an arbitrary positive or negative integer or zero a \emph{number field}, and denote it by \(K(p)\). The considerations so far show that the field \(K(p)\) is closed in the sense that the four elementary operations of arithmetic, applied to two or more numbers of the field \(K(p)\), lead again to numbers of the same field. Only, of course, we have to exclude division by zero.

Likewise, we will call the totality of all \emph{ordinary} positive and negative integers and fractions a number field too, and, to distinguish it, denote it by \(K(1)\). Here too, the addition, subtraction, multiplication, and division of two numbers of \(K(1)\) again lead to \NFolio{HN04a}{67}numbers of the same domain. Each number of the field \(K(1)\) is equal to a single number of \(K(p)\), but we will see at once that the converse does not hold. We can thus call the field \(K(1)\) a subfield of \(K(p)\).

A rational equation
\[R(A,B,C,\ldots,D)=0 \quad (p)\]
between arbitrarily many numbers \(A\), \(B\), \(C\), \(\ldots\) \(D\) of \(K(p)\) is satisfied if and only if the same congruence between their approximate values
\[R(A_{k},B_{k},C_{k},\ldots,D_{k})\equiv 0 \quad \ModB{\mon{p^{M}}}\]
holds for every power of \(p\) as modulus, however high, provided \(k\) is taken large enough, so that the equation can also be written in the following form:
\[\lim_{k=\infty}R(A_{k},B_{k},C_{k},\ldots,D_{k})=0 \quad (p).\]

Such an equation for the domain of \(p\) can be transformed in exactly the same way as an ordinary equation. For here too the following theorems hold:

Adding equals to equals gives equals,

Subtracting equals from equals gives equals,

Multiplying equals by equals gives equals,

Dividing equals by equals gives equals, provided zero as divisor is excluded once and for all.

Very simple considerations, entirely analogous to those used in investigating ordinary decimal fractions, now prove the following theorem:

A number of the domain \(K(p)\) is rational if and only if it is periodic.

First we have the theorem:

Every negative proper fraction of the domain \(K(1)\) whose denominator does not contain \(p\) is equal to a purely periodic number of the domain \(K(p)\), and conversely.

For if
\[x=\overline{a_{0}, a_{1}a_{2}\ldots a_{\nu-1}} \overline{a_{0}a_{1}\ldots a_{\nu-1}}\ldots\]
\NFolio{HN04a}{68}is an arbitrary purely periodic number of the domain \(K(p)\) whose period contains exactly \(\nu\) terms, then
\[p^{\nu}x=0,00\ldots 0\overline{a_{0}a_{1}\ldots a_{\nu-1}}\ldots,\]
and hence
\[x(1-p^{\nu})=a_{0}, a_{1}\ldots a_{\nu-1}=m=a_{0}+a_{1}p+\cdots+a_{\nu-1}p^{\nu-1},\]
where \(m\) is an ordinary integer less than \(p^{\nu}-1\). Therefore
\[x=-\frac{m}{p^{\nu}-1},\]
so it really is a negative proper fraction. Moreover, \(p^{\nu}-1\) is obviously the least of the numbers \(p^{\overline{\nu}}-1\) for which the number \(x(1-p^{\overline{\nu}})\) is integral, since otherwise \(x\) would have a shorter period. Conversely, if
\[x=-\frac{m_{1}}{n_{1}}\]
is a negative proper fraction in its reduced form whose denominator does not contain \(p\), and \(p\) belongs to the exponent \(\nu\) modulo \(n_{1}\), so that
\[p^{\nu}-1=n_{1}\overline{n},\]
then the equation
\[x=-\frac{m_{1}\overline{n}}{p^{\nu}-1}=+\frac{m}{1-p^{\nu}}=m(1+p^{\nu}+p^{2\nu}+\cdots)\]
holds, where we can set \(m=a_{0}+a_{1}p+\cdots+a_{\nu-1}p^{\nu-1}\) because \(m<p^{\nu}-1\). This gives the equation
\[x=\overline{a_{0}, a_{1}\ldots a_{\nu-1}} \overline{a_{0}a_{1}\ldots a_{\nu-1}}\ldots,\]
and so our assertion is proved. At the same time we see that the purely periodic number \(x\) is equal to the negative proper fraction
\[-\frac{m}{p^{\nu}-1},\]
where \(m=a_{0}, a_{1}\ldots a_{\nu-1}\) is made up of the digits of the period and \(\nu\) is equal to the number of these digits.

But if we add to a purely periodic number
\[\overline{a_{0}, a_{1}\ldots a_{\nu-1}} \overline{a_{0}a_{1}\ldots a_{\nu-1}}\ldots\]
a positive or negative integer \NFolio{HN04a}{69}\[b_{0}, b_{1}\ldots b_{\varrho} \text{ respectively } c_{0}, c_{1}\ldots c_{\varrho}\ p-1\ p-1\ p-1\ldots,\]
we obviously get another periodic number, this time a mixed periodic one. The same is true if we multiply by a positive or negative integer power of \(p\). But since in this way we get all rational fractions from the negative proper fractions, the proof of our assertion in full is now complete, and we can therefore state the theorem:

The subdomain \(K(1)\) of \(K(p)\) contains all and only the periodic numbers of \(K(p)\).

\Head{\SecKey{3-s3}§ 3.}
I now consider the polynomials in \(x\)
\[f(x)=A_{0}x^{n}+A_{1}x^{n-1}+\cdots+A_{n}\]
whose coefficients are numbers of the domain \(K(p)\). If all the coefficients \(A_{i}\) are integers, so that none is of negative order, we call \(f(x)\) a polynomial in \(x\) \emph{with integer coefficients}. If we take out of all the coefficients \(A_{0}\), \(A_{1}\), \(\ldots\) \(A_{n}\) the highest power \(p^{\delta}\) of \(p\) common to them all, we can write \(f(x)\) in the form
\[f(x)=p^{\delta}f_{0}(x),\]
where \(f_{0}(x)\) is a polynomial in \(x\) with integer coefficients which are no longer all divisible by \(p\). We then call \(p^{\delta}\) \emph{the numerical divisor of that function} and \(f_{0}(x)\) a \emph{primitive} function for the domain of \(p\). Following \emph{Gauss}, we easily prove that the product of two primitive functions \(f_{0}(x)\) and \(g_{0}(x)\) is again primitive. For simplicity, let us first consider only polynomials in \(x\) with integer coefficients in which the coefficient \(A_{0}\) of the highest power of \(x\) is one. Now let
\[A=a_{0}, a_{1}a_{2}\ldots\]
be any one of the \(n\) coefficients of the equation, and let
\[A^{(0)}=a_{0}, \quad A^{(1)}=a_{0}, a_{1}, \quad A^{(2)}=a_{0}, a_{1}a_{2}, \ldots\]
be its approximate values. We then call the polynomials in \(x\) with integer coefficients in the domain \(K(1)\) \NFolio{HN04a}{70}\[\left\{\begin{matrix} f_{0}(x) & = & x^{n}+A_{1}^{(0)}x^{n-1}+\cdots+A_{n}^{(0)} \\ f_{1}(x) & = & x^{n}+A_{1}^{(1)}x^{n-1}+\cdots+A_{n}^{(1)} \\ \vdots & & \\ f_{k}(x) & = & x^{n}+A_{1}^{(k)}x^{n-1}+\cdots+A_{n}^{(k)}, \\ \hdotsfor{3} \end{matrix}\right., \tag{1.}\]
whose coefficients are ordinary positive integers of the domain \(K(1)\), the first, second, \(\ldots\), \(k\)th, \(\ldots\) approximate values of \(f(x)\) for the domain of \(p\). They form a sequence of ordinary polynomials in \(x\) with integer coefficients such that for any two successive functions the congruence
\[f_{k}(x)\equiv f_{k-1}(x) \quad \ModB{\mon{p^{k}}}\]
holds, since any two corresponding coefficients \(A_{i}^{(k-1)}\) and \(A_{i}^{(k)}\) differ only by a number \(a_{k}^{(i)}p^{k}\). Or we have
\[f_{k}(x)=f_{k-1}(x)+\mathfrak{f}_{k}(x)p^{k},\]
if
\[\mathfrak{f}_{k}(x)=a_{k}^{(1)}x^{n-1}+a_{k}^{(2)}x^{n-2}+\cdots+a_{k}^{(n)}\]
denotes a polynomial in \(x\) with integer coefficients reduced modulo \(p\). We can again write
\[f(x)=\lim_{k=\infty}f_{k}(x) \quad (p).\]

Each of the polynomials with integer coefficients in the domain \(K(1)\)
\[f_{k}(x)=x^{n}+A_{1}^{(k)}x^{n-1}+\cdots+A_{n}^{(k)}\]
that give the approximate values of \(f(x)\) has, when set equal to zero, \(n\) roots in the ordinary sense,
\[\alpha_{1}^{(k)}, \alpha_{2}^{(k)}, \ldots, \alpha_{n}^{(k)},\]
whose elementary symmetric functions are the coefficients \(A_{1}^{(k)}\), \(A_{2}^{(k)}\), \(\ldots\), \(A_{n}^{(k)}\) with alternating signs. Now if
\[G(\alpha_{1}^{(k)}, \alpha_{2}^{(k)}, \ldots, \alpha_{n}^{(k)})\]
is any symmetric polynomial in these roots with integer coefficients, it equals a polynomial with integer coefficients
\[\mathfrak{G}(A_{1}^{(k)}, A_{2}^{(k)}, \ldots, A_{n}^{(k)})\]
\NFolio{HN04a}{71}in the coefficients of the equation for \(f_{k}(x)\). So if we form the same symmetric function for all the approximate values \(f_{0}(x)\), \(f_{1}(x)\), \(\ldots\),
\[G(\alpha_{1}^{(0)}, \alpha_{2}^{(0)}, \ldots, \alpha_{n}^{(0)}), \quad G(\alpha_{1}^{(1)}, \alpha_{2}^{(1)}, \ldots, \alpha_{n}^{(1)}), \ldots,\]
then the integers equal to them,
\[\mathfrak{G}(A_{1}^{(0)}, A_{2}^{(0)}, \ldots A_{n}^{(0)}), \quad \mathfrak{G}(A_{1}^{(1)}, A_{2}^{(1)}\ldots A_{n}^{(1)}), \ldots,\]
form a sequence whose terms obviously satisfy the congruences
\[\mathfrak{G}(A_{1}^{(k-1)}, \ldots, A_{n}^{(k-1)})\equiv\mathfrak{G}(A_{1}^{(k)}, \ldots, A_{n}^{(k)}) \quad \ModB{\mon{p^{k}}}\]
as well. They are therefore the approximate values of the number
\[\mathfrak{G}(A_{1}, A_{2}, \ldots, A_{n})=\lim_{k=\infty}\mathfrak{G}(A_{1}^{(k)}, \ldots, A_{n}^{(k)})\]
in the domain \(K(p)\), which is the same polynomial in the coefficients \(A_{1}\), \(\ldots\), \(A_{n}\).

Thus, for example, the function \(f(x)\) has a discriminant
\[D(f(x)),\]
which is also a number of our domain \(K(p)\) and can be formed from the coefficients of \(f(x)\) in the usual way, for example in determinant form. The discriminants of the approximating functions \(f_{k}(x)\) are congruent to it modulo any power of \(p\), however high, as soon as we choose \(k\) large enough.

Likewise, two functions of degrees \(\mu\) and \(\nu\)
\[f(x) \text{ and } g(x)\]
have a definite elimination resultant
\[R(f,g),\]
which can also be written in determinant form. The elimination resultants
\[R(f_{k},g_{k})=\prod_{r=1}^{\mu}\prod_{\varrho=1}^{\nu}(\alpha_{r}^{(k)}-\beta_{\varrho}^{(k)})\]
of the approximating functions of \(f(x)\) and \(g(x)\)
\[\begin{aligned} f_{k}(x)&=(x-\alpha_{1}^{(k)})\ldots(x-\alpha_{\mu}^{(k)}) \\ g_{k}(x)&=(x-\beta_{1}^{(k)})\ldots(x-\beta_{\nu}^{(k)}) \end{aligned}\]
are congruent to it, for sufficiently large \(k\), modulo any power of \(p\), however high.

\NFolio{HN04a}{72}Finally, if
\[\EqKey{en-eq-196-2}F(x)=f(x)g(x) \quad (p) \tag{2.}\]
is the decomposition of a function of degree \(n\) in the domain \(K(p)\) into two factors in the same domain, of degrees \(\mu\) and \(\nu\), respectively, then for every power of \(p\) as modulus we have
\[F_{k}(x)\equiv f_{k}(x)g_{k}(x) \quad \ModB{\mon{p^{k+1}}}.\]
If, then,
\[\alpha_{1}^{(k)}, \ldots, \alpha_{n}^{(k)}\]
are the \(n\) roots of the equation \(F_{k}(x)=0\) and
\[\beta_{1}^{(k)}, \ldots, \beta_{\mu}^{(k)} \text{ respectively } \gamma_{1}^{(k)}, \ldots, \gamma_{\nu}^{(k)}\]
are the roots of \(f_{k}(x)=0\) and \(g_{k}(x)=0\), respectively, then for the modulus \(p^{k+1}\) the discriminants of \(F_{k}(x)\), \(f_{k}(x)\), and \(g_{k}(x)\) and the elimination resultant \(R(f_{k}(x),g_{k}(x))\) satisfy the congruence
\[\begin{aligned} \prod_{h\gtrless g}(\alpha_{g}^{(k)}-\alpha_{h}^{(k)})\equiv{}&\prod(\beta_{g'}^{(k)}-\beta_{h'}^{(k)})\prod(\gamma_{g''}^{(k)}-\gamma_{h''}^{(k)})\times \\ &\prod(\beta_{g'}^{(k)}-\gamma_{h''}^{(k)})\prod(\gamma_{h''}^{(k)}-\beta_{g'}^{(k)}) \quad \ModB{\mon{p^{k+1}}} \end{aligned},\]
or
\[D(F_{k}(x))\equiv\pm D(f_{k}(x))D(g_{k}(x))R^{2}(f_{k}(x),g_{k}(x)) \quad \ModB{\mon{p^{k+1}}}.\]
And since this congruence holds for every power of \(p\), however high, as modulus, it holds for the limits too; that is, equation \Go{en-eq-196-2}{(2.)} gives the relation
\[D(F(x))=\pm D(f(x))D(g(x))R^{2}(f(x),g(x)) \quad (p),\]
which is known for ordinary equations and is now proved for functions of the domain \(K(p)\) as well.

We see at once that these results still hold in full if we do not take the coefficient \(A_{0}\) of the highest power of \(x\) to be one, or if we allow coefficients of negative order as well. We can likewise take \(G(\alpha_{1}, \ldots, \alpha_{n})\) to be a fractional symmetric rational function of the roots of \(f(x)=0\).

The totality of all polynomials or fractional functions of \(x\) with coefficients in the domain \(K(p)\) again forms a domain \(K(p,x)\), whose elements are reproduced by the four elementary operations of arithmetic. Similarly, let \(K(1,x)\) denote the totality, or field, of all rational functions whose coefficients are arbitrary rational \NFolio{HN04a}{73}numbers, or numbers of the domain \(K(1)\). For this domain \(K(p, x)\), all the methods and results of elementary algebra, insofar as they require only rational operations, obviously apply without change when the coefficients are not merely rational numbers of \(K(1)\) but arbitrary quantities of the domain \(K(p)\). I will therefore only state the most important theorems of this kind.

If \(\xi = \xi_0, \xi_1 \xi_2 \ldots\) is any number of the domain \(K(p)\), then by \emph{Taylor}'s theorem the polynomial \(f(x)\) can be expanded in powers of \(x-\xi\) as follows:
\[f(x) = f(\xi)+(x-\xi) f'(\xi)+(x-\xi)^{2} \frac{f''(\xi)}{2!}+\cdots+(x-\xi)^{n} \frac{f^{(n)}(\xi)}{n!}.\]

I call \(\xi\) a root of the equation
\[f(x) = 0 \quad (p)\]
if the number \(f(\xi)\) of the domain \(K(p)\) is zero in the sense explained on p. 61. The above representation of \(f(x)\) then gives the theorem:

If the equation \(f(x) = 0\) has the root \(x = \xi\), its left-hand side is divisible by the corresponding linear factor \(x-\xi\).

The number \(x = \xi\) is called a root of multiplicity \(h\) of that equation if its left-hand side is divisible exactly by \((x-\xi)^{h}\). This is the case if and only if the derivatives
\[f(x), f'(x), \ldots, f^{(h-1)}(x)\]
vanish at \(x = \xi\), while \(f^{(h)}(\xi)\) is not zero.

An equation of degree \(n\) cannot have more than \(n\) equal or distinct roots unless all its coefficients are zero. If \(f(x) = 0\) has the \(k\) equal or distinct roots \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_k\), its left-hand side has the decomposition
\[f(x) = (x-\xi_1) \ldots (x-\xi_k) f_{k+1}(x) \quad (p),\]
where \(f_{k+1}(x)\) denotes a polynomial of degree \((n-k)\).

A function \(f(x)\) is said to be divisible by another function \(\delta(x)\) if \(f(x) = \delta(x) f_1(x)\) and \(f_1(x)\) is a polynomial. We can always tell by simple division whether or not \(\delta(x)\) divides \(f(x)\).

Two polynomials \(f(x)\) and \(g(x)\) have \(\delta(x)\) as a common divisor if \(\delta(x)\) divides both \(f(x)\) and \(g(x)\). \NFolio{HN04a}{74}The common divisors \(\delta(x)\) are precisely all the divisors of the ``greatest common divisor'' \(d(x)\) of \(f(x)\) and \(g(x)\). We can find it by the Euclidean algorithm for finding the greatest common divisor, that is, by successive divisions alone.

If \(f(x)\) and \(g(x)\) are two polynomials of degrees \(\mu\) and \(\nu\) and \(d(x)\) is their greatest common divisor, the successive divisions that give \(d(x)\) also give two multipliers \(f_1(x)\) and \(g_1(x)\) such that
\[f(x) g_1(x)+g(x) f_1(x) = d(x),\]
with \(g_1(x)\) and \(f_1(x)\) of degrees at most \((\nu-1)\) and \((\mu-1)\), respectively.

If \(f(x)\) and \(g(x)\) have no common divisor, so that \(d(x) = 1\), the above equation becomes
\[f(x) g_1(x)+g(x) f_1(x) = 1.\]

This last result takes a somewhat different form if we require the multipliers \(f_1(x)\) and \(g_1(x)\) to have integer coefficients.

More specifically, let
\[\begin{aligned} f(x) &= x^{\mu}+A_1 x^{\mu-1}+\cdots+A_{\mu}, \\ g(x) &= x^{\nu}+B_1 x^{\nu-1}+\cdots+B_{\nu} \end{aligned}\]
be two coprime polynomials in \(x\) with integer coefficients of the domain \(K(p)\), whose elimination resultant
\[R(f, g) = r_{\varrho} p^{\varrho}+r_{\varrho+1} p^{\varrho+1}+\cdots = p^{\varrho} E\]
is therefore a nonzero integer, which we take to be of order \(\varrho\). This resultant is equal to the determinant of order \((\mu+\nu)\):
\[R(f, g) = \begin{vmatrix} A_{\mu} & A_{\mu-1} & \ldots & 1 & 0 & & \ldots & 0 \\ 0 & A_{\mu} & \ldots & A_1 & 1 & & \ldots & 0 \\ \hdotsfor{8} \\ 0 & 0 & \ldots & A_{\mu} & A_{\mu-1} & & \ldots & 1 \\ B_{\nu} & B_{\nu-1} & \ldots & B_1 & 1 & 0 & \ldots & 0 \\ 0 & B_{\nu} & \ldots & & B_1 & 1 & \ldots & 0 \\ \hdotsfor{8} \\ 0 & 0 & \ldots & B_{\nu} & B_{\nu-1} & & \ldots & 1 \end{vmatrix} \quad (p).\]

\NFolio{HN04a}{75}If we multiply the remaining columns of this determinant in turn by \(x\), \(x^{2}\), \(\ldots\), \(x^{\mu+\nu-1}\), add them to the first column, and then expand the determinant along its first column, we easily get an equation of the form
\[f(x) g_1(x)+g(x) f_1(x) = R(f, g) = p^{\varrho} \cdot E \quad (p),\]
where the complementary functions \(f_1(x)\) and \(g_1(x)\) have degrees at most \((\mu-1)\) and \((\nu-1)\), respectively, and have integer coefficients. Or, if we divide by \(E\) and again denote the polynomials \emph{with integer coefficients} \(\frac{g_1(x)}{E}\) and \(\frac{f_1(x)}{E}\) by \(f_1(x)\) and \(g_1(x)\), we get the equation
\[f(x) g_1(x)+g(x) f_1(x) = p^{\varrho} \quad (p).\]

Thus if we require the multipliers \(f_1(x)\) and \(g_1(x)\) to have integer coefficients as well, we can no longer express the number \(1\), but we can still express the number \(p^{\varrho}\), as a homogeneous linear combination of \(f(x)\) and \(g(x)\) when the elimination resultant has order number \(\varrho\).

More generally, if
\[F(x) = p^{r} F_0(x)\]
is any polynomial in \(x\) with integer coefficients whose numerical divisor \(p^{r}\) is a power of \(p\) higher than the \(\varrho\)th, then \(F(x)\) too can be expressed in the same way in terms of \(f(x)\) and \(g(x)\). For if we multiply the above equation by \(p^{r-\varrho} F_0(x)\), we get
\[f(x) (p^{r-\varrho} F_0(x) g_1(x))+g(x) (p^{r-\varrho} F_0(x) f_1(x)) = p^{r} F_0(x),\]
or more simply
\[\EqKey{en-eq-212-3}f(x) (p^{r-\varrho} G_1(x))+g(x) (p^{r-\varrho} F_1(x)) = p^{r} F_0(x). \tag{3.}\]

Finally, let us also assume that \(F(x) = p^{r} F_0(x)\) has degree less than \((\mu+\nu)\). Then we can again reduce \(G_1(x)\) and \(F_1(x)\) to degrees \((\nu-1)\) and \((\mu-1)\). For if we divide \(G_1(x)\) by \(g(x)\) so that
\[G_1(x) = g(x) \lambda(x)+g_0(x),\]
where \(g_0(x)\) is a polynomial with integer coefficients of degree at most \((\nu-1)\), we can also write equation \Go{en-eq-212-3}{(3.)} in the form
\[f(x) (p^{r-\varrho} (G_1(x)-g(x) \lambda(x)))+g(x) (p^{r-\varrho} (F_1(x)+f(x) \lambda(x))) = p^{r} F_0(x),\]
\NFolio{HN04a}{76}or in the abbreviated form
\[f(x) (p^{r-\varrho} g_0(x))+g(x) (p^{r-\varrho} f_0(x)) = p^{r} \cdot F_0(x).\]

In this equation the multipliers \(f_0(x)\) and \(g_0(x)\) have the reduced form. Indeed, we already know this for \(g_0(x)\). Moreover, since the first product \(f(x) g_0(x)\) has degree at most \((\mu+\nu-1)\) by hypothesis and the same is true of \(F_0(x)\), the product \(g(x) f_0(x)\) can have at most this degree as well; that is, \(f_0(x)\) has degree at most \((\mu-1)\).

Thus if \(f(x)\) and \(g(x)\) are two polynomials with integer coefficients, of degrees \(\mu\) and \(\nu\), whose elimination resultant is of order \(\varrho\), then every function
\[F(x) = p^{r} F_0(x)\]
whose degree is less than \(\mu+\nu\) and whose numerical divisor \(p^{r}\) is equal to or greater than \(p^{\varrho}\) can be expressed in the form
\[F(x) = f(x) G_1(x)+g(x) F_1(x) \quad (p)\]
so that the degrees of the complementary multipliers \(F_1(x)\) and \(G_1(x)\) are less than \(\mu\) and \(\nu\), respectively, and their numerical divisors are at least \(p^{r-\varrho}\).

Of course, this theorem also holds for congruences with a finite modulus \(p^{M}\), which need only be greater than \(p^{\varrho}\).

A function \(f(x)\) is called \emph{indecomposable} or \emph{irreducible} for the domain of \(p\) if it cannot be decomposed into factors of lower degree whose coefficients are also numbers of the domain \(K(p)\). Such a function is determined up to a numerical factor. We will fix this factor too by always taking the coefficient of the highest power of \(x\) in an irreducible function to be one. The notion of irreducibility here is considerably narrower than the corresponding notion for the domain of ordinary integers. For a function with integer coefficients of \(K(1)\) may very well be indecomposable in the domain \(K(1)\) and yet split into factors of lower degree in the larger domain \(K(p)\).

If, for example, \(A\) is a number of the domain \(K(1)\) but is not a square, the function
\[x^{2}-A\]
\NFolio{HN04a}{77}is irreducible in \(K(1)\). On the other hand, \(x^{2}-A\) splits in the domain \(K(p)\) into the product of two linear factors \((x-\xi) (x-\xi')\) if we can extract the square root of the number
\[A = a_0, a_1 \ldots a_{\varrho}\]
within the domain \(K(p)\). Thus, for example, \(x^{2}+1\) is indecomposable in the domain of rational numbers, whereas in the domain \(K(5)\) we have the decomposition
\[(x^{2}+1) = (x-2,121 \ldots) (x-3,323 \ldots).\]
On the other hand, as we easily see, \(x^{2}-2\) is irreducible even in this larger domain.

We now prove the following theorems exactly as in elementary algebra:

An irreducible function either divides another function or is coprime to it.

An irreducible function divides the product of two or more polynomials only if it divides one of those factors.

Two products of irreducible functions are equal if and only if they are identical.

For if
\[A P_1(x) P_2(x) \ldots P_h(x) = B Q_1(x) Q_2(x) \ldots Q_k(x) \quad (p),\]
where \(A\) and \(B\) are numbers and the \(P_i(x)\) and \(Q_k(x)\) are irreducible functions, then, for example, the function \(P_1(x)\) must be identical to one of the factors \(Q_k(x)\), since it is a divisor of the product on the right. But if \(P_1(x)\) is equal to \(Q_1(x)\), say, we can divide the above equation by \(P_1(x)\) and then reason in the same way for \(P_2(x)\), and so on. In the end we find \(A = B\), and that completes the proof of our assertion.

\Head{\SecKey{3-s4}§ 4.}
I now prove the theorem that underlies the whole theory:

A function \(F(x)\) of the domain \(K(p, x)\) can be decomposed into irreducible factors in one and only one way, and there is a finite procedure for computing these factors to any prescribed accuracy.

\NFolio{HN04a}{78}Once we have proved that a function can be decomposed into irreducible factors, the theorem stated at the end of the previous section shows that only \emph{one} such decomposition is possible. Moreover, we need only give a finite procedure for decomposing an arbitrary function into \emph{two} factors of lower degree or proving that no such decomposition is possible. For if
\[\EqKey{en-eq-227-1}F(x) = f(x) g(x) \quad (p), \tag{1.}\]
we can examine each factor separately and continue in the same way until no further decomposition is possible.

We will now give this proof, assuming for simplicity that the polynomial \(F(x)\) with integer coefficients has the form
\[F(x) = x^{n}+A_1 x^{n-1}+\cdots+A_n. \tag{2.}\]
If a decomposition \Go{en-eq-227-1}{(1.)} is possible at all, we can take the two functions \(f(x)\) and \(g(x)\) to be of the form
\[\left\{\begin{aligned} f(x) &= x^{\mu}+B_1 x^{\mu-1}+\cdots+B_{\mu}, \\ g(x) &= x^{\nu}+C_1 x^{\nu-1}+\cdots+C_{\nu} \end{aligned}\right. \tag{3.}\]
as well, with coefficients \(B_i\) and \(C_k\) that are also integers of \(K(p)\). To begin with, division lets us make the coefficients of \(x^{\mu}\) and \(x^{\nu}\) one. If the coefficients \(B_i\) and \(C_k\) were then not all integers of \(K(p)\), and \(p^{\sigma}\) were their common denominator, multiplying \Go{en-eq-227-1}{(1.)} by \(p^{\sigma}\) would give an equation
\[p^{\sigma} F(x) = \overline{f}(x) \overline{g}(x) \quad (p),\]
where \(\overline{f}(x)\) and \(\overline{g}(x)\) are primitive functions. But since their product is then again primitive, it cannot be divisible by \(p^{\sigma}\), and our assertion is proved.

Now if \(F(x)\) has a decomposition \Go{en-eq-227-1}{(1.)}, it gives, for arbitrarily large \(k\), the congruence
\[F_k(x) \equiv f_k(x) g_k(x) \quad (\text{mod } p^{k+1}), \tag{4.}\]
in which \(F_k(x)\), \(f_k(x)\), and \(g_k(x)\) denote the \(k\)th approximate values of those functions. A decomposition of \(F(x)\) into two factors of degrees \(\mu\) and \(\nu\) is therefore possible only if each of its approximate values \NFolio{HN04a}{79}\(F_k(x)\) splits modulo \(p^{k+1}\) into two factors of the same degrees with integer coefficients and with leading coefficients also equal to one.

Now whether such a polynomial \(F_k(x)\) with integer coefficients splits modulo \(p^{k+1}\) into two factors at all can be settled, for any \(k\), by a finite number of simple trials. We need only write down all the polynomials with integer coefficients, of degree \((n-1)\) or lower, that are incongruent modulo \(p^{k+1}\) and in which the coefficient of the highest power of \(x\) is one, and multiply together any two whose degrees add up to \(n\). If one of these products is congruent to \(F_k(x)\), then \(F_k(x)\) is decomposable modulo \(p^{k+1}\), and we know a decomposition. Otherwise \(F_k(x)\) is indecomposable modulo \(p^{k+1}\). But so far it by no means follows from the decomposability of the approximating functions \(F_k(x)\) modulo \(p^{k+1}\) that \(F(x)\) itself is decomposable. The following considerations reduce the latter question entirely to the solution of the former.

We now assume that the discriminant of \(F(x)\) is nonzero, and let
\[D(F) = p^{\delta} \cdot E\]
be this discriminant, so that \(\delta\) is its order number.

If \(F_r(x)\) is any approximate value of \(F(x)\) whose index \(r\) is greater than \(\delta\), then
\[D(F_r(x)) \equiv D(F(x)) \quad (\text{mod } p^{r+1});\]
that is, the discriminant of \(F_r(x)\) also has order number exactly \(\delta\). If, further,
\[F_r(x) \equiv f_0(x) g_0(x) \quad (\text{mod } p^{r+1})\]
is a decomposition of \(F_r(x)\) into two factors, then, as we proved on p. 72, the congruence
\[D(F_r(x)) \equiv \pm D(f_0(x)) D(g_0(x)) R^{2}(f_0, g_0) \quad (\text{mod } p^{r+1})\]
holds. And since the discriminants of \(f_0(x)\) and \(g_0(x)\) are in any case of nonnegative order, the order number \(\varrho\) of the elimination resultant \(R\) satisfies the inequality
\[2 \varrho \leqq \delta.\]
With these preparations we prove the following important theorem:

\NFolio{HN04a}{80}If the discriminant of \(F(x)\) is of order \(\delta\), then the function \(F(x)\) splits into factors of lower degree if and only if its \(\delta\)th approximate value \(F_{\delta}(x)\) splits modulo \(p^{\delta+1}\). More precisely, to each decomposition
\[F_{\delta}(x) \equiv \overline{f}(x) \overline{g}(x) \quad (\text{mod } p^{\delta+1})\]
there corresponds a uniquely determined decomposition
\[F(x) = f(x) g(x) \quad (p)\]
in which \(\overline{f}(x)\) and \(\overline{g}(x)\) are approximate values of \(f(x)\) and \(g(x)\).

To give the proof in its general form from the outset, I assume that we know a decomposition
\[F_r(x) \equiv f_0(x) g_0(x) \quad (\text{mod } p^{r+1})\]
of some \(r\)th approximate value of \(F(x)\) into two factors of degrees \(\mu\) and \(\nu\), with \(r \geqq \delta\). I then show that we can choose two correction functions \(f_1(x)\) and \(g_1(x)\) of degrees less than \(\mu\) and \(\nu\), respectively, so that for the next approximate value \(F_{r+1}(x)\) we also have
\[\EqKey{en-eq-234-5}F_{r+1}(x) \equiv (f_0(x)+f_1(x)) (g_0(x)+g_1(x)) \quad (\text{mod } p^{r+2}). \tag{5.}\]
If we then continue in the same way, we get two functions of degrees \(\mu\) and \(\nu\) in the domain \(K(p, x)\)
\[\begin{aligned} f(x) &= f_0(x)+f_1(x)+f_2(x)+\cdots, \\ g(x) &= g_0(x)+g_1(x)+g_2(x)+\cdots, \end{aligned}\]
which can be computed to any prescribed accuracy and for which the equation
\[F(x) = f(x) g(x) \quad (p)\]
holds. This will completely solve our problem.

We write congruence \Go{en-eq-234-5}{(5.)} in the form
\[F_{r+1}(x)-f_0(x) g_0(x) \equiv (f_0(x) g_1(x)+f_1(x) g_0(x))+f_1(x) g_1(x) \quad (\text{mod } p^{r+2}) \tag{5\(^{\text{a}}\).}\]
and now choose \(f_1(x)\) and \(g_1(x)\) so that
\[\EqKey{en-eq-235-6}f_0(x) g_1(x)+g_0(x) f_1(x) \equiv F_{r+1}(x)-f_0(x) g_0(x) \quad (\text{mod } p^{r+2}). \tag{6.}\]
The right-hand side then has numerical divisor \(p^{r+1}\), since both
\[F_r(x)-F_{r+1}(x)\]
\NFolio{HN04a}{81}and, by hypothesis, \(F_r(x)-f_0(x) g_0(x)\) are divisible by \(p^{r+1}\). Now if \(\varrho\) again denotes the order number of the elimination resultant \(R(f_0, g_0)\), the proof above gives \(\varrho \leqq \frac{\delta}{2} \leqq \frac{r}{2}\). So by the theorem proved on p. 76 we can always choose two polynomials \(f_1(x)\) and \(g_1(x)\) with integer coefficients so that congruence \Go{en-eq-235-6}{(6.)} holds, and both have numerical divisor at least
\[p^{r+1-\varrho}.\]

Their product \(f_1(x) g_1(x)\) therefore has at least the divisor \(p^{2r+2-2\varrho}\). By the remark above, this exponent is not less than \(2r+2-r = r+2\), so the product is divisible by \(p^{r+2}\). Thus the functions \(f_1(x)\) and \(g_1(x)\) chosen in this way do indeed satisfy congruences \Go{en-eq-234-5}{(5\(^{\text{a}}\).)} and \Go{en-eq-234-5}{(5.)}, and this completes the proof of our theorem.

As a special case of this theorem, I mention the following result:

If the discriminant of \(F(x)\) is not divisible by \(p\), then any decomposition of the \emph{first} approximate value
\[F_0(x) \equiv f_0(x) g_0(x) \quad (\text{mod } p)\]
for the modulus \(p\) already gives a uniquely determined decomposition
\[F(x) = f(x) g(x) \quad (p)\]
for the domain \(K(p)\) in which the functions \(f_0(x)\) and \(g_0(x)\) are the first approximate values of \(f(x)\) and \(g(x)\).

Such a function is therefore irreducible if and only if its first approximate value \(F_0(x)\) is irreducible modulo \(p\).

These results immediately give, for example, the solution of the general quadratic equation
\[x^{2}-A = 0 \quad (p).\]
For it has two roots if and only if its left-hand side is decomposable in this domain. Its discriminant, however, is
\[D(x^{2}-A) = 4A.\]
So if \(p\) is an odd prime and
\[A = p^{\alpha} (a_0+a_1 p+\cdots),\]
\NFolio{HN04a}{82}the discriminant has order number \(\alpha\), and the function \(x^{2}-A\) splits into two linear factors if and only if its \(\alpha\)th approximate value
\[x^{2}-a_0 p^{\alpha}\]
splits into two factors modulo \(p^{\alpha+1}\). But this is obviously the case only if the condition
\[\alpha = 2 \delta \text{ and } \left(\frac{a_0}{p}\right) = +1 \text{ holds.}\]

If, on the other hand, \(p = 2\), then the discriminant has order number \(\alpha+2\), and \(x^{2}-A\) has two linear factors if and only if the \((\alpha+2)\)th approximate value
\[x^{2}-2^{\alpha} (1+a_1\cdot 2+a_2 \cdot 2^{2})\]
splits into two factors modulo \(2^{\alpha+3}\). For this we must again have
\[\alpha = 2 \delta \text{ and } x \equiv 2^{\delta} (1+\xi_1\cdot 2+\xi_2\cdot 2^{2}) \quad (\text{mod } 2^{\alpha+3}),\]
where \(\xi_1\) and \(\xi_2\) must satisfy the congruence
\[(1+2 \xi_1+2^{2} \xi_2)^{2} \equiv (1+2 a_1+2^{2} a_2) \quad (\text{mod } 8),\]
or
\[1+4 \xi_1 (\xi_1+1) \equiv 1 \equiv 1+2 a_1+2^{2} a_2 \quad (\text{mod } 8);\]
that is, we must have \(a_1 = a_2 = 0\).

Thus the conditions for solving the equation
\[x^{2}-A = 0 \quad (p)\]
or the congruence
\[x^{2}-A \equiv 0 \quad (\text{mod } p^{k})\]
for arbitrarily large \(k\) are, first, that the order \(\alpha\) of the coefficient \(A = p^{\alpha} E\) be an even number, and further that for odd \(p\) the first digit of \(E\) be a quadratic residue modulo \(p\), whereas for \(p = 2\) the number \(E\) must be of the form \(8h+1\).

We will now apply the results above to the decomposition, in the domain of an arbitrary prime \(p\), of an arbitrary polynomial with integer coefficients
\[F(x) = x^{n}+a_1 x^{n-1}+\cdots+a_n\]
whose coefficients are integers of the domain \(K(1)\).

\NFolio{HN04a}{83}Here the discriminant \(D(F)\) is an ordinary integer of the domain \(K(1)\). Since it therefore has only finitely many prime divisors \(q_1\), \(q_2\), \(\ldots\) \(q_{\mu}\), we have the theorem:

If \(p\) is a prime that is not among the divisors \(q_1\), \(\ldots\), \(q_{\mu}\) of the discriminant of \(F(x)\), then \(F(x)\) splits in the domain \(K(p, x)\) into exactly as many irreducible divisors as it has divisors for the prime modulus \(p\).

These divisors are all incongruent modulo \(p\). Indeed, let \(F(x)\) be any function of the domain \(K(1, x)\) whose discriminant \(D(F)\) is a unit for the domain of \(p\), and so is not divisible by \(p\), and let
\[F_0(x) \equiv f_1^{(0)}(x) f_2^{(0)}(x) \ldots f_h^{(0)}(x) \quad (\text{mod } p)\]
be the decomposition of the first approximate value \(F_0(x)\) of \(F(x)\) into its irreducible factors modulo \(p\). Then all these \(h\) factors must be distinct. For if we pass to the discriminants on both sides, we get
\[D(F_0) \equiv \pm \prod_{i=1}^{h} D(f_i^{(0)}(x)) \prod_{i<k} R^{2}(f_i^{(0)}(x), f_k^{(0)}(x)) \quad (\text{mod } p);\]
and since the left-hand side contains no factor \(p\), no function \(f_i^{(0)}(x)\) can be congruent to another, \(f_k^{(0)}(x)\), \((\text{mod } p)\), since otherwise their elimination resultant \(R(f_i^{(0)}, f_k^{(0)})\) would be congruent to zero.

Now since to each of these factors \(f_i^{(0)}(x)\) there corresponds a unique factor of \(F(x)\) of the same degree, we get a decomposition of \(F(x)\):
\[F(x) = f_1(x) f_2(x) \ldots f_h(x) \quad (p),\]
whose factors are all incongruent even modulo \(p\).

If, on the other hand, \(D(F_0)\) is divisible by \(p\), at least one of the resultants \(R(f_i^{(0)}(x), f_k^{(0)}(x))\) must also be divisible by \(p\); that is, at least two of the factors \(f_i^{(0)}(x)\) must be equal, since the discriminants \(D(f_i^{(0)}(x))\) of the irreducible functions \(f_i^{(0)}(x)\) cannot contain \(p\). Hence the theorem:

The discriminant of a function \(F(x)\) of the domain \(K(1, x)\) is not divisible by \(p\) if and only if the first approximate value \(F_0(x)\) splits modulo \(p\) into distinct prime factors.

We now take the general case: let \(F(x)\) be irreducible for the domain \(K(p)\), but allow its discriminant \(D(F)\) to be divisible by an arbitrary power of \(p\). \NFolio{HN04a}{84}Then the first approximate value \(F_0(x)\) must be congruent modulo \(p\) to a power of a prime factor; that is, there must be a congruence
\[F_0(x) \equiv (f_0(x))^{\delta} \quad (\text{mod } p).\]
For if \(F_0(x)\) contained even two distinct prime factors modulo \(p\), we could decompose \(F_0(x)\) modulo \(p\) into the product of two factors so that
\[\EqKey{en-eq-250-7}F_0(x) \equiv \varphi_0(x) \psi_0(x) \quad (\text{mod } p) \tag{7.}\]
and so that \(\varphi_0(x)\) and \(\psi_0(x)\) have no common divisor modulo \(p\), and their elimination resultant \(R(\varphi_0(x), \psi_0(x))\) is therefore a unit for the domain of \(p\). But if this is the case, then from decomposition \Go{en-eq-250-7}{(7.)} we can also derive, in the way described above, a decomposition for the domain of \(p\)
\[F(x) = \varphi(x) \psi(x) \quad (p),\]
where \(\varphi_0(x)\) and \(\psi_0(x)\) are the first approximate values of \(\varphi(x)\) and \(\psi(x)\). This contradicts our assumption that \(F(x)\) is indecomposable.

\selectlanguage{english}\frenchspacing
\UnitStart{4}{No. 4}{4. New foundation (1904) (1905)}
\Source{\emph{J.\ reine angew.\ Math.} 128 (1905), pp.~1--32}
\PaperTitle{\NFolio{HN04b}{1}On a New Foundation for the Theory of Algebraic Numbers.}
\Center{(By \emph{K. Hensel}.)}
In what follows I will use the results of ``Neue Grundlagen der Arithmetik,'' published on pp. 51--84 of the preceding volume of this journal (I will cite it as G. d. A.), to study algebraic numbers for the domain of an arbitrary prime \(p\) and show that for this larger domain we arrive at essentially the same results as were found in the place cited for rational numbers. On these results, as I then show, we can base a theory of algebraic numbers that agrees completely with the theory of algebraic functions founded by \emph{Puiseux}, and that can also be extended to the study of algebraic units, as I will explain more fully in a later paper.

\Head{\SecKey{4-s1}§ 1.}
I first recall some definitions and elementary theorems about algebraic numbers and their divisibility by an integral or fractional power of a prime \(p\).

An algebraic number \(\alpha\) satisfies not just one but infinitely many equations with rational coefficients. Their left-hand sides come from the irreducible equation of lowest degree for \(\alpha\)
\[\EqKey{en-eq-255-1}f(x) = x^{n}+a_1 x^{n-1}+\cdots+a_n = 0 \tag{1.}\]
by multiplying \(f(x)\) by an arbitrary polynomial \NFolio{HN04b}{2}in \(x\). An algebraic number \(\alpha\) is called an \emph{algebraic integer for the domain of \(p\)} if at least one of these equations for \(\alpha\)
\[F(x) = x^{m}+A_1 x^{m-1}+\cdots+A_m = 0 \tag{1\(^{\text{a}}\).}\]
has coefficients \(A_i\) that are all integers for the domain of \(p\), that is, if all the coefficients \(A_i\) are rational fractions whose denominators in reduced form do not contain the prime \(p\). Thus a number \(\alpha\) is called an algebraic integer for the domain of \(p\), or modulo \(p\), if it satisfies at least one equation \Go{en-eq-255-1}{(1\(^{\text{a}}\).)} (reducible or irreducible) in which not a single coefficient has a negative order number. From this most general definition we easily draw the following conclusions:\Fn{Cf., e.g., \Sp{Weber}, Algebra, 2nd ed., vol. II, § 149.}

1. A number \(\alpha\) is an algebraic integer for the domain of \(p\) \emph{if and only if} the corresponding \emph{irreducible} equation \Go{en-eq-255-1}{(1.)} has coefficients that are all integers modulo \(p\).

2. The sum, difference, and product of two integers are again integers.

3. Every root of any algebraic equation
\[y^{s}+\gamma_1 y^{s-1}+\cdots+\gamma_s = 0\]
whose coefficients are algebraic integers modulo \(p\) is itself an algebraic integer modulo \(p\).

4. It follows in particular that a number \(\alpha\) is an algebraic integer modulo \(p\) if and only if some power \(\beta = \alpha^{s}\) of \(\alpha\) with a positive integer exponent is also an integer.

All rational functions of \(\alpha\) with arbitrary rational coefficients form the field \(K(1, \alpha)\) associated with \(\alpha\). If \(\beta\) is any number of this field, then it and its \(n\) conjugates satisfy an equation of degree \(n\), its ``associated equation,'' whose left-hand side is either itself irreducible or the power of an irreducible factor. It follows that a number \(\beta\) is an algebraic integer modulo \(p\) if and only if the associated equation of degree \(n\)
\[g(y) = y^{n}+b_1 y^{n-1}+b_2 y^{n-2}+\cdots+b_n = 0 \tag{2.}\]
has coefficients that are all integers modulo \(p\).

\NFolio{HN04b}{3}If \(\beta\) is any number of the field \(K(1, \alpha)\), we can always put its associated equation into the ``primitive form''
\[\overline{g}(y) = \overline{b}_0 y^{n}+\overline{b}_1 y^{n-1}+\cdots+\overline{b}_n = 0 \tag{2\(^{\text{a}}\).}\]
by multiplying by a suitable power of \(p\). In this form all the coefficients \(\overline{b}_k\) are integers modulo \(p\), that is, of nonnegative order, and at least one of them is a unit and so contains no factor \(p\). The number \(\beta\) is an algebraic integer if and only if the first coefficient \(\overline{b}_0\) is a unit modulo \(p\). Let me note here that the product \(\overline{g}(y) \cdot \overline{h}(y)\) of two primitive functions is obviously again primitive.

An algebraic number \(\beta\) of the field \(K(1, \alpha)\) is algebraically divisible by an integral or fractional power \(p^{\delta}\) of \(p\) if the quotient
\[\gamma = \frac{\beta}{p^{\delta}} \tag{3.}\]
is an algebraic integer modulo \(p\). If \(y = \beta\) satisfies the equation
\[\EqKey{en-eq-262-4}y^{n}+b_1 y^{n-1}+b_2 y^{n-2}+\cdots+b_n = 0, \tag{4.}\]
then \(z = \gamma = \frac{\beta}{p^{\delta}}\) satisfies the equation
\[z^{n}+\frac{b_1}{p^{\delta}} z^{n-1}+\frac{b_2}{p^{2\delta}} z^{n-2}+\cdots+\frac{b_n}{p^{n\delta}} = 0 \tag{4\(^{\text{a}}\).},\]
which comes from the equation above by the substitution \(y = p^{\delta} z\). In general, let \(\mathfrak{b}_i\) be the order number of the coefficient \(b_i\) of the equation, so that
\[b_i = p^{\mathfrak{b}_i} e_i \quad (i=1,2,\ldots n)\]
and \(e_i\) is a rational unit modulo \(p\). We can then write the equation above for \(\frac{\beta}{p^{\delta}}\) as follows:
\[z^{n}+p^{\mathfrak{b}_1-\delta} e_1 z^{n-1}+p^{\mathfrak{b}_2-2\delta} e_2 z^{n-2}+\cdots+p^{\mathfrak{b}_n-n\delta} e_n = 0. \tag{4\(^{\text{b}}\).}\]
Now if the integral or fractional exponent \(\delta\) is chosen so that all the exponents \((\mathfrak{b}_i-i\delta)\) are nonnegative numbers, that is, if
\[\delta \leqq \delta_0,\]
\NFolio{HN04b}{4}where
\[\EqKey{en-eq-262-5}\delta_0 = \operatorname{Min} \left\{\frac{\mathfrak{b}_1}{1}, \frac{\mathfrak{b}_2}{2} \cdots \frac{\mathfrak{b}_i}{i}, \cdots \frac{\mathfrak{b}_n}{n}\right\} \tag{5.}\]
denotes the smallest of the \(n\) numbers \(\frac{\mathfrak{b}_i}{i}\), then the number \(\gamma\) is an algebraic integer, since it satisfies equation \Go{en-eq-262-4}{(4\(^{\text{b}}\).)} whose coefficients \(p^{\mathfrak{b}_i-i\delta} e_i\) are algebraic \Sp{integers} modulo \(p\). In that case, then, \(\beta\) is algebraically divisible by \(p^{\delta}\).

If, on the other hand, \(\delta > \delta_0\), at least one of the coefficients in the equation \Go{en-eq-262-4}{(4\(^{\text{b}}\).)} above for \(\gamma\) is of negative order modulo \(p\). We can therefore write the equation for \(\gamma\) in the following primitive form:
\[\EqKey{en-eq-263-6}k(z) = p^{\varepsilon} z^{n}+\overline{b}_1 z^{n-1}+\overline{b}_2 z^{n-2}+\cdots+\overline{b}_n = 0, \tag{6.}\]
where \(\varepsilon > 0\), all the coefficients \(\overline{b}_i\) are of nonnegative order, and at least one of them is not divisible by \(p\) at all.

Now suppose first that \(\delta\) is an integer. Then in \Go{en-eq-263-6}{(6.)} both \(\varepsilon\) and all the order numbers of the coefficients \(\overline{b}_i\) are integers, and the number \(\gamma = \frac{\beta}{p^{\delta}}\) also belongs to the field \(K(1, \alpha)\), but is itself a fraction, since in the primitive equation \Go{en-eq-263-6}{(6.)} for \(\gamma\) the coefficient of \(z^{n}\) is \(p^{\varepsilon}\). Thus under this assumption \(\beta\) is not divisible by \(p^{\delta}\).

If, on the other hand, \(\delta = \frac{r}{s}\) is a rational fraction, then the quotient
\[\gamma = \frac{\beta}{p^{\frac{r}{s}}} = \frac{\beta}{p^{\delta}}\]
does not belong to the field \(K(1, \alpha)\), but its \(s\)th power does: \(\gamma^{s} = \frac{\beta^{s}}{p^{r}}\). It is easy to show that under our present assumption \(\gamma^{s}\), and hence \(\gamma\) itself, is not an algebraic integer modulo \(p\).

For if \(\gamma\) satisfies the equation \(k(z) = 0\) in \Go{en-eq-263-6}{(6)} and \(\gamma^{s}\) satisfies the equation \(K(u) = 0\), then, as is well known, the left-hand sides of the two equations satisfy the relation
\[K(z^{s}) = k(z) k(\varrho z) k(\varrho^{2} z) \ldots k(\varrho^{s-1} z), \tag{7.}\]
where \(\varrho = e^{\frac{2\pi i}{s}}\) is the primitive \(s\)th root of unity. But each of the \(s\) factors \(k(\varrho^{i} z)\) is also a primitive function of \(z\), since its coefficients \NFolio{HN04b}{5}differ from those of \(k(z)\) only by a power of \(\varrho\). Thus the product \(K(z^{s}) = K(u)\) is also primitive, but its leading coefficient is the positive power \(p^{s\varepsilon}\) of \(p\). So in fact \(\gamma^{s}\), and hence also \(\gamma = \frac{\beta}{p^{\delta}}\), is not an algebraic integer, or in other words \(\beta\) is not algebraically divisible by \(p^{\delta}\), as we had to prove.

We say that the algebraic number \(\beta\) is \emph{exactly divisible} by the integral or fractional power \(p^{\delta_0}\) if \(\frac{\beta}{p^{\delta_0}}\) is still an algebraic integer, but for every higher power \(p^{\delta}\) of \(p\) the quotient \(\frac{\beta}{p^{\delta}}\) is fractional. Thus every number \(\beta\) of the field has a power of \(p\) as its exact divisor, whose exponent \(\delta_0\) is uniquely determined by equation \Go{en-eq-262-5}{(5.)}. The corresponding exponent \(\delta_0\) is thus a rational fraction whose denominator can be one of the numbers \(2\), \(3\), \(\ldots\) \(n\). If all the coefficients in equation \Go{en-eq-262-4}{(4.)} for \(\beta\) are divisible by \(p\), then \(\beta\) is algebraically divisible at least by \(p^{\frac{1}{n}}\), and conversely.

If \(\beta\) is exactly divisible by \(p^{\frac{r}{s}}\), and in the primitive equation for \(z = \gamma = \frac{\beta}{p^{\frac{r}{s}}}\)
\[k(z) = z^{n}+\overline{b}_1 z^{n-1}+\cdots+\overline{b}_{n-\nu} z^{\nu}+\cdots+\overline{b}_n = 0\]
the coefficient \(\overline{b}_{n-\nu}\) of \(z^{\nu}\) is the first in the sequence \(\overline{b}_n\), \(\overline{b}_{n-1}\), \(\ldots\) that is not divisible by any integral or fractional power of \(p\), then in the equation for \(u = \gamma^{s}\)
\[K(u) = u^{n}+\overline{B}_1 u^{n-1}+\cdots+\overline{B}_{n-\nu} u^{\nu}+\cdots+\overline{B}_n = 0 \tag{8.}\]
the coefficient \(\overline{B}_{n-\nu}\) of \(u^{\nu}\) is likewise the last one that contains no factor \(p\). This follows immediately from the equation
\[K(u) = k(z) k(\varrho z) \ldots k(\varrho^{s-1} z), \tag{8\(^{\text{a}}\).}\]
if we omit on both sides all coefficients divisible by a power of \(p\), however small.

In the field \(K(1, \alpha)\) of order \(n\) we can, as is well known, always choose \(n\) algebraic integers
\[\EqKey{en-eq-269-9}\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(n)} \tag{9.}\]
\NFolio{HN04b}{6}so that all algebraic integers of \(K(1, \alpha)\) modulo \(p\) can be represented in one and only one way in the form
\[\gamma = c_1 \gamma^{(1)}+c_2 \gamma^{(2)}+\cdots+c_n \gamma^{(n)} \tag{9\(^{\text{a}}\).}\]
with rational coefficients that are integers modulo \(p\). Such a system is called a fundamental system for the algebraic integers of \(K(1, \alpha)\) modulo \(p\). Every other fundamental system \((\overline{\gamma}^{(1)}, \ldots \overline{\gamma}^{(n)})\) is obtained from this one by an invertible linear substitution with coefficients that are integers modulo \(p\).

If \(p\) is not a divisor of the discriminant of the equation \(f(x) = 0\) in \Go{en-eq-255-1}{(1.)}, then the \(n\) numbers \((1,\penalty300  \alpha,\penalty300  \alpha^{2},\penalty300  \ldots \alpha^{n-1})\) already form such a fundamental system. Otherwise, as is well known, a fundamental system can be derived from this one very simply. We take such a system to be given once and for all.

Every number \(\gamma\) of the domain \(K(1, \alpha)\) can be represented in one and only one way in the form \Go{en-eq-269-9}{(9\(^{\text{a}}\).)} above, and the coefficients \(c_i\) are integral or fractional according as \(\gamma\) itself is or is not an algebraic integer modulo \(p\). In particular, an integer \(\gamma\) is algebraically divisible by \(p\) or, more generally, by an integral power \(p^{r}\) of \(p\) if all its coefficients are divisible by \(p\) or \(p^{r}\), respectively. Two numbers
\[\gamma = \sum_{1}^{n} c_i \gamma^{(i)} \text{ and } \gamma' = \sum_{1}^{n} c_i' \gamma^{(i)}\]
are congruent modulo \(p^{r}\), that is, their difference \(\gamma-\gamma'\) is divisible by \(p^{r}\), if and only if in general we have
\[c_i \equiv c_i' \Mod{p^{r}}.\]

\Head{\SecKey{4-s2}§ 2.}
We now want to study the algebraic numbers of the domain \(K(\alpha, 1)\) for the domain of the prime \(p\) in exactly the same way as we did in the previous paper for rational numbers, that is, for the numbers of the domain \(K(1)\). To simplify this study, I consider, as in the place cited, alongside the domain \(K(1)\) of rational numbers, the totality \(K(p)\) of all number-quantities
\[A = a_{\varrho} p^{\varrho}+a_{\varrho+1} p^{\varrho+1}+\cdots, \tag{1.}\]
\NFolio{HN04b}{7}whose coefficients \(a_{\varrho}\), \(a_{\varrho+1}\), \(\ldots\) form a generally nonterminating sequence of well-defined numbers from the sequence \(0\), \(1\), \(\ldots\) \(p-1\). The rational numbers of \(K(1)\) then form that subdomain of \(K(p)\) which consists of all the periodic number-quantities.

We first consider \emph{the integers reduced modulo \(p\) in} \(K(\alpha, 1)\), that is, the \(p^{n}\) algebraic integers
\[\varepsilon = e_1 \gamma^{(1)}+e_2 \gamma^{(2)}+\cdots+e_n \gamma^{(n)} \tag{2.}\]
whose coefficients \(e_i\) are integers reduced modulo \(p\), that is, any numbers of the sequence \(0\), \(1\), \(\ldots\) \(p-1\). By the remark above, two such numbers \(\varepsilon\) and \(\varepsilon'\) are congruent modulo \(p\) only if they are equal.

Now let
\[\EqKey{en-eq-275-3}\gamma = c_1 \gamma^{(1)}+c_2 \gamma^{(2)}+\cdots+c_n \gamma^{(n)} \tag{3.}\]
be any integral or fractional algebraic number of \(K(\alpha, 1)\). If we expand all \(n\) coefficients \(c_i\) in increasing powers of \(p\), we get \(n\) equations for the domain of \(p\):
\[c_i = e_{\varrho}^{(i)} p^{\varrho}+e_{\varrho+1}^{(i)} p^{\varrho+1}+\cdots \quad (p).\]
In these equations the coefficients of the expansions \(e_{\varrho}^{(i)}\), \(e_{\varrho+1}^{(i)}\), \(\ldots\) form \(n\) purely or mixed periodic sequences of numbers \((0,\penalty300  1,\penalty300  2,\penalty300  \ldots p-1)\), and the \(n\) initial coefficients \(e_{\varrho}^{(1)}\), \(\ldots\) \(e_{\varrho}^{(n)}\) are not all zero. If we substitute these series for the \(c_i\) in \Go{en-eq-275-3}{(3)} and collect the terms multiplied by the same powers of \(p\), we get an expansion for \(\gamma\):
\[\gamma = \varepsilon_{\varrho} p^{\varrho}+\varepsilon_{\varrho+1} p^{\varrho+1}+\cdots \quad (p), \tag{3\(^{\text{a}}\).},\]
in which the coefficients
\[\varepsilon_r = e_r^{(1)} \gamma^{(1)}+e_r^{(2)} \gamma^{(2)}+\cdots+e_r^{(n)} \gamma^{(n)} \tag{4.}\]
are well-defined algebraic integers reduced modulo \(p\). And since the individual sequences of coefficients \(e_{\varrho}^{(i)}\), \(e_{\varrho+1}^{(i)}\), \(\ldots\) are periodic, the same obviously holds for the sequence \(\varepsilon_{\varrho}\), \(\varepsilon_{\varrho+1}\), \(\ldots\) of reduced algebraic numbers in the above expansion of \(\gamma\). Conversely, we see that every series \Go{en-eq-275-3}{(3\(^{\text{a}}\).)} with periodic coefficients is, by the definition of equality we just used, equal to a number of the field \(K(\alpha, 1)\).

\NFolio{HN04b}{8}We now extend the domain \(K(\alpha, 1)\) of algebraic numbers in exactly the same way as we extended the domain \(K(1)\) of rational numbers in the previous paper.\Fn{Cf. G. d. A., p. 58 ff.} That is, we now consider not only the \emph{periodic} series \Go{en-eq-275-3}{(3\(^{\text{a}}\).)}, but the totality of all number-quantities
\[\gamma = \varepsilon_{\varrho} p^{\varrho}+\varepsilon_{\varrho+1} p^{\varrho+1}+\cdots \quad (p)\]
whose coefficients \(\varepsilon_r\) are well-defined integers of \(K(\alpha, 1)\) reduced modulo \(p\), for every \(r\), however large. We call the totality of all these number-quantities \emph{the domain} \(K(\alpha, p)\). The domain \(K(\alpha, 1)\) is then the part of \(K(\alpha, p)\) that comprises all the periodic series.

In particular, let
\[\gamma = \varepsilon_0+\varepsilon_1 p+\varepsilon_2 p^{2}+\cdots = \varepsilon_0, \varepsilon_1 \varepsilon_2 \ldots \quad (p) \tag{5.}\]
be such a number-quantity containing no negative powers of \(p\), which we will again write\Fn{Cf. G. d. A., p. 52, \Go{en-eq-275-3}{(3\(^{\text{a}}\).)}} in the simpler form \(\varepsilon_0, \varepsilon_1 \varepsilon_2 \ldots\) introduced earlier. Then, again as on p. 60 of the place cited, for each \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots\) we call the algebraic integer of the domain \(K(\alpha, 1)\)
\[\gamma_k = \varepsilon_0+\varepsilon_1 p+\cdots+\varepsilon_k p^{k} = \varepsilon_0, \varepsilon_1 \ldots \varepsilon_k \quad (k=0,1,2,\ldots) \tag{6.}\]
\emph{the \(k\)th approximate value of \(\gamma\)}. These approximate values
\[\gamma_0 = \varepsilon_0, \quad \gamma_1 = \varepsilon_0, \varepsilon_1, \quad \gamma_2 = \varepsilon_0, \varepsilon_1 \varepsilon_2, \ldots \tag{6\(^{\text{a}}\).}\]
then form a uniquely determined sequence of well-defined algebraic integers for which, in general,
\[\gamma_k \equiv \gamma_{k-1} \quad (\text{mod } p^{k}) \tag{6\(^{\text{b}}\).},\]
and here too every number \(\gamma\) can be defined as the limit of its approximate values by the equation
\[\gamma = \lim_{k=\infty} \gamma_k \quad (p). \tag{7.}\]

A number-quantity \(\gamma\) is called fractional or integral for the domain of \(p\) according as its expansion does or does not contain negative powers of \(p\). If
\[\gamma = \frac{\varepsilon_{-r}}{p^{r}}+\frac{\varepsilon_{-(r-1)}}{p^{r-1}}+\cdots+\frac{\varepsilon_{-1}}{p}+\varepsilon_0+\varepsilon_1 p+\cdots\]
\NFolio{HN04b}{9}is fractional, there are also a number of initial approximate values
\[\gamma_{-r}, \cdots \gamma_{-1}\]
with negative order numbers.

A number-quantity of the domain \(K(\alpha, p)\) is obviously integral or fractional according as its approximate values are all integral or fractional algebraic numbers of the domain \(K(\alpha, 1)\).

Two number-quantities \(\gamma\) and \(\gamma'\) of the domain \(K(\alpha, p)\) are called \emph{equal} for the domain of \(p\) if their approximate values
\[\gamma_0, \gamma_1, \gamma_2, \cdots, \quad \gamma_0', \gamma_1', \gamma_2', \cdots\]
are congruent modulo any power of \(p\), however high, once the indices are large enough. Again, this is obviously the case only if their expansion coefficients \(\varepsilon_r\) and \(\varepsilon_r'\) are equal for every index. In particular, a number \(\gamma\) is zero for the domain of \(p\) if its approximate values \(\gamma_r\) are divisible by any power of \(p\), however high, provided we choose the index \(r\) large enough.

Just as in the domain \(K(p)\), we define here too the sum, difference, product, and quotient of two number-quantities \(\gamma\) and \(\delta\) of the domain \(K(\alpha, p)\) by the equations\Fn{See G. d. A., pp. 64 and 65.}
\[\left\{\begin{aligned} \gamma \pm \delta &= \lim_{k=\infty} (\gamma_k \pm \delta_k), \\ \gamma \delta &= \lim_{k=\infty} (\gamma_k \cdot \delta_k), \\ \frac{\gamma}{\delta} &= \lim_{k=\infty} \left(\frac{\gamma_k}{\delta_k}\right), \end{aligned}\right. \quad (p). \tag{8.}\]
In the last equation only the case \(\delta = 0\) \((p)\) is to be excluded, and we prove, as in the place cited, that each of these four elementary operations leads to a uniquely determined number-quantity of the domain \(K(\alpha, p)\).

Since every number of the domain \(K(\alpha, p)\) can be written in the form
\[\EqKey{en-eq-282-9}\gamma = c_1 \gamma^{(1)}+\cdots+c_n \gamma^{(n)} \tag{9.}\]
with coefficients \(c_i\) of the domain \(K(p)\), and since the numbers \(\gamma^{(i)}\) are rational functions of \(\alpha\) with coefficients of the domain \(K(1)\), \NFolio{HN04b}{10}every number-quantity \(\gamma\) is a rational function of the algebraic number \(\alpha\) whose coefficients are number-quantities of the domain \(K(p)\). Conversely, since every such rational function of \(\alpha\) can be written in the form \Go{en-eq-282-9}{(9.)} and thus also expanded in powers of \(p\) in the way described here, we can also define the domain \(K(\alpha, p)\) as the field of all rational functions of \(\alpha\) whose coefficients belong to the domain \(K(p)\).

\Head{\SecKey{4-s3}§ 3.}
I first assume that the left-hand side of the defining equation for \(\alpha\)
\[\EqKey{en-eq-284-1}f(x) = x^{n}+a_1 x^{n-1}+\cdots+ a_n = 0, \tag{1.}\]
whose coefficients are rational integers and so belong to the domain \(K(1)\), is irreducible not only within \(K(1)\) but also in the larger domain \(K(p)\). By the fundamental theorem proved in \Go{en-4-s4}{§ 4} of the previous paper, we can always tell by a finite number of trials whether or not this assumption holds for a given function \(f(x)\) and a given prime \(p\). In the latter case we can decompose \(f(x)\) uniquely into a product of factors irreducible within \(K(p)\).

Under this assumption, the theorems for the \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) of equation \Go{en-eq-284-1}{(1)} within the domain \(K(p)\) are word for word the same as those for the roots of an equation irreducible within \(K(1)\) in the domain \(K(1)\), and their proofs are word for word the same:

A root \(\alpha\) of equation \Go{en-eq-284-1}{(1)} satisfies another equation
\[g(x) = g_0 x^{m}+g_1 x^{m-1}+\cdots+g_m = 0 \quad (p)\]
whose coefficients are numbers of the larger domain \(K(p)\) if and only if its left-hand side is divisible by \(f(x)\), that is, if
\[g(x) = f(x) g_1(x) \quad (p).\]

For if \(g(\alpha) = 0\) \((p)\), then \(g(x)\) and \(f(x)\) have at least one root in common, and because \(f(x)\) is irreducible within \NFolio{HN04b}{11}\(K(p)\), this is possible only if \(f(x)\) is a divisor of \(g(x)\). It follows at once that:

An equation
\[g(\alpha_1) = 0 \quad (p)\]
that holds for one of the \(n\) roots of equation \Go{en-eq-284-1}{(1)} remains true if we replace \(\alpha_1\) by the conjugate numbers \(\alpha_2\), \(\ldots\) \(\alpha_n\).

An equation of degree less than \(n\)
\[g(x) = g_1 x^{n-1}+\cdots+g_{n} = 0\]
whose coefficients belong to \(K(p)\) can be satisfied for \(x = \alpha\) only if all its coefficients are zero.

Now let
\[\beta = \varphi(\alpha) \tag{2.}\]
be any number-quantity of the domain \(K(\alpha, p)\). Then to the \(n\) conjugate numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) there correspond the \(n\) conjugate number-quantities
\[\beta_i = \varphi(\alpha_i) \quad (i=1,2,\ldots n) \tag{2\(^{\text{a}}\).}\]
of the \(n\) conjugate domains
\[K(\alpha_1, p), \quad K(\alpha_2, p), \ldots K(\alpha_n, p).\]
These then also satisfy an equation of degree \(n\):
\[\EqKey{en-eq-290-3}g(y) = (y-\beta_1) (y-\beta_2) \ldots (y-\beta_n) = y^{n}+b_1 y^{n-1}+\cdots+b_n = 0 \quad (p), \tag{3.}\]
whose coefficients \(b_i\), as symmetric functions of the \(\alpha_i\), are number-quantities of the domain \(K(p)\). We then have the further theorem:

Every number-quantity \(\beta\) of the domain \(K(\alpha, p)\), together with its \(n\) conjugates, satisfies an equation of degree \(n\) whose left-hand side is either itself irreducible within \(K(p)\) or a power of an irreducible function.

For if \(g(y)\) splits into several factors, as we can check by a finite number of trials using the theorem mentioned above, and if \(g_1(y)\) is the irreducible factor that for
\[y = \beta_1 = \varphi(\alpha_1)\]
\NFolio{HN04b}{12}is zero for the domain of \(p\), then the equation
\[g_1(\beta_1) = g_1(\varphi(\alpha_1)) = 0,\]
by the theorem just proved, remains true if we replace \(\alpha_1\) in turn by \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_n\). It follows that the equation \(g_1(y) = 0\) is satisfied by all \(n\) conjugate number-quantities \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_n\). And since the same holds for all irreducible factors of \(g(y)\), they must all be equal, so that
\[g(y) = (g_1(y))^{\nu} \quad (p) \tag{3\(^{\text{a}}\).},\]
where \(g_1(y)\) is a function of degree \(\mu\), irreducible for the domain of \(p\), and \(\mu \nu = n\).

Now suppose in particular that \(\beta\) is an algebraic number-quantity integral for the domain of \(p\), so that \(g(y)\) is a polynomial in \(y\) with integer coefficients. If we then consider the first approximate values \(g^{(0)}(y)\) and \(g_1^{(0)}(y)\) for the prime modulus \(p\) on the right- and left-hand sides of equation \Go{en-eq-290-3}{(3\(^{\text{a}}\).)}, and bear in mind that, by the theorem proved on p. 84 of G. d. A., the function \(g_1(y)\), irreducible for the domain of \(p\), can be congruent modulo \(p\) at most to a power of a function irreducible modulo \(p\), we get the further theorem:

The equation of degree \(n\) satisfied by any algebraic integer \(\beta_1\) for the domain of \(p\), together with its conjugates, is congruent modulo \(p\) to a power of a polynomial in \(y\) that has integer coefficients and is irreducible modulo \(p\).

\Head{\SecKey{4-s4}§ 4.}
The study of the field \(K(\alpha, p)\), irreducible for \(p\), to which I now turn, proves particularly simple, and its results correspond word for word to the results I derived in the previous paper (G. d. A.) for the numbers of the domain \(K(p)\).

By a \emph{unit} for the domain of \(p\) I mean an integral algebraic number-quantity \(\varepsilon\) whose reciprocal \(\frac{1}{\varepsilon}\) is also an algebraic integer for the domain of \(p\).

If
\[E(x) = x^{m}+g_1 x^{m-1}+\cdots+g_m = 0\]
\NFolio{HN04b}{13}is the equation irreducible within \(K(p)\) that \(\varepsilon\) satisfies, then, as is well known, \(\varepsilon\) is a unit if and only if the last coefficient
\[g_m = \pm N(\varepsilon)\]
is a rational unit. For only then does the irreducible equation for \(\frac{1}{\varepsilon}\)
\[\overline{E}(x) = x^{m}+\frac{g_{m-1}}{g_m} x^{m-1}+\cdots+\frac{1}{g_m} = 0\]
also have all its coefficients integral.

An integral algebraic number-quantity \(\varepsilon\) is therefore an algebraic unit for the domain of \(p\) if and only if its norm is a rational unit.

Thus the product and the quotient of two units are again units. Further, if \(\varepsilon^{\nu}\) is a unit, that is, if \(\varepsilon^{\nu}\) and \(\left(\frac{1}{\varepsilon}\right)^{\nu}\) are algebraic integers, the same holds for \(\varepsilon\) itself.

A number is therefore a unit if and only if some positive or negative power of it is a unit.

The study that follows gives so particularly simple a result only because we introduce the notion of irreducibility for the domain of \(p\) and can assume that the defining equation for the algebraic number \(\alpha\) is irreducible for this domain.

A number \(\gamma\) of our domain \(K(\alpha, p)\) is divisible by no positive or negative integral or fractional power of \(p\) if and only if it is a unit.

Indeed, suppose first that \(\gamma\) is divisible by a negative power of \(p\). Then \(\gamma\) is of course not an algebraic integer, so it is certainly not a unit. Now if the integer \(\gamma\) is a unit, so that in the equation for \(\gamma\)
\[g(y) = y^{n}+g_1 y^{n-1}+\cdots+g_n = 0\]
the last coefficient \(g_n = \pm N(\gamma)\) is not divisible by \(p\), then by our earlier definition (see p. 3) \(\gamma\) is of course not divisible by any power of \(p\).

Conversely, suppose that \(g_n\) is not a unit and is therefore divisible by \(p\). Then it is easy to show that \(\gamma\) must be algebraically divisible at least by \(p^{\frac{1}{n}}\). \NFolio{HN04b}{14}For if we look at the first approximate value of \(g(y)\) modulo \(p\)
\[g_0(y) = y^{n}+g_1^{(0)} y^{n-1}+\cdots+g_{n-1}^{(0)} y,\]
bearing in mind that by hypothesis \(g_n^{(0)} = 0\), we see that \(g_0(y)\) has the linear factor \(y\) at least once. But by the theorem proved on p. 84 of G. d. A., the irreducible factors of \(g_0(y)\) modulo \(p\) are all equal, so we must have \(g_0(y) = y^{n}\); that is, all the coefficients \(g_1\), \(g_2\), \(\ldots\) \(g_n\) of the equation for \(\gamma\) are divisible by \(p\). Thus by the remark in the middle of p. 5, \(\gamma\) is certainly algebraically divisible at least by \(p^{\frac{1}{n}}\), as we had to prove.

We have now seen that every algebraic number can be represented in one and only one way in the form
\[\beta = p^{\frac{r}{s}} \gamma, \tag{1.}\]
where \(\gamma\) is an algebraic integer that is not divisible by any integral or fractional power of \(p\). If in particular \(s = 1\), so that
\[\beta = p^{r} \gamma, \tag{1\(^{\text{a}}\).},\]
then \(\gamma = \frac{\beta}{p^{r}}\) is also an integer \emph{of our domain} \(K(p, \alpha)\), and by the theorem just proved it is therefore a unit of our domain.

If, on the other hand, \(s > 1\), then \(\gamma\) is in general not a number of our domain, but it is easy to show that in this case too \(\gamma\) must be a unit. Indeed, from the above equation we get
\[\beta^{s} = p^{r} \gamma^{s}, \tag{1\(^{\text{b}}\).},\]
and here
\[\gamma^{s} = \frac{\beta^{s}}{p^{r}}\]
is again an integer of the domain \(K(p, \alpha)\) that likewise contains no positive power of \(p\), since the same holds for \(\gamma\). Thus \(\gamma^{s}\) is a unit, and the same holds for \(\gamma\) itself, as we had to prove.

We therefore get the following important theorem, which is a direct extension of the fundamental theorem proved at the bottom of p. 64 of G. d. A.:

\NFolio{HN04b}{15}Every number \(\beta\) can be represented in one and only one way in the form
\[\EqKey{en-eq-309-2}\beta = p^{\frac{r}{s}} \varepsilon, \tag{2.}\]
where \(\varepsilon\) denotes a unit.

If we take norms in the equation that follows from \Go{en-eq-309-2}{(2.)},
\[\beta^{s} = p^{r} \varepsilon^{s} \tag{2\(^{\text{a}}\).},\]
and bear in mind that the norm of the algebraic unit \(\varepsilon^{s}\) is again a rational unit, it follows from the equation
\[N(\beta)^{s} = p^{nr} N(\varepsilon^{s}), \quad N(\beta) = p^{n \cdot \frac{r}{s}} N(\varepsilon^{s})^{\frac{1}{s}} \tag{3.}\]
that the norm of \(\beta\) is exactly divisible by \(p^{n \cdot \frac{r}{s}}\). And since this exponent of \(p\) must be an integer, we have the theorems:

An algebraic number \(\beta\) is exactly divisible by \(p^{\frac{r}{s}}\) if and only if its norm is exactly divisible by \(p^{n \cdot \frac{r}{s}}\). Every algebraic number of the domain is thus always divisible by an integral or fractional power of \(p\) in which the denominator of the exponent is a divisor of \(n\).

If two numbers \(\beta\) and \(\beta'\) are exactly divisible by \(p^{\varrho}\) and \(p^{\varrho'}\), respectively, so that
\[\beta = p^{\varrho} \varepsilon, \quad \beta' = p^{\varrho'} \varepsilon', \tag{4.}\]
then it follows at once from the two equations
\[\beta \beta' = p^{\varrho+\varrho'} \varepsilon \varepsilon', \quad \frac{\beta}{\beta'} = p^{\varrho-\varrho'} \frac{\varepsilon}{\varepsilon'}, \tag{4\(^{\text{a}}\).}\]
that their product and quotient are exactly divisible by \(p^{\varrho+\varrho'}\) and \(p^{\varrho-\varrho'}\), respectively.

To represent the algebraic numbers for the domain of \(p\) in just the same way as we earlier represented the rational numbers, I look in the domain \(K(p, \alpha)\) for an algebraic number that contains as small a positive power of \(p\) as possible. For this I need only look among all the \(p^{n}\) algebraic integers reduced modulo \(p\)
\[\gamma = c_1 \gamma^{(1)}+c_2 \gamma^{(2)}+\cdots+c_n \gamma^{(n)} \quad (c_i=0,1,\ldots p-1) \tag{5.}\]
for one whose norm is divisible by the lowest but still \NFolio{HN04b}{16}positive power of \(p\). If none of these numbers except \(\gamma = 0\) is divisible by a positive power of \(p\), then it is \(p\) itself that contains the lowest positive power of \(p\). In every case, then, there is an ordinary algebraic integer of the domain \(K(p, \alpha)\) that contains the lowest power of \(p\). Let
\[\pi = p^{\frac{d}{e}} \varepsilon_0 \tag{6.}\]
be such a number, and suppose the exponent \(\frac{d}{e}\) of the power of \(p\) contained in \(\pi\) is already in reduced form. Then, as we proved above, \(e\) must be a divisor of \(n\), and moreover \(d = 1\). For if the latter were not the case, and \(d'\) and \(e'\) were two integers chosen so that
\[d d'+e e' = 1,\]
it would follow from the above equation that the algebraic integer
\[\pi' = \pi^{d'} p^{e'} = p^{\frac{dd'+ee'}{e}} \varepsilon_0^{d'} = p^{\frac{1}{e}} \varepsilon, \tag{6\(^{\text{a}}\).}\]
contains a lower power of \(p\) than \(\pi\), contrary to our assumption.

If we take this number \(\pi\) as our starting point, the following further theorem holds:

Every integer or fraction \(\beta\) of the domain \(K(p, \alpha)\) can be represented in one and only one way in the form
\[\beta = \pi^{d} \overline{\varepsilon}, \tag{7.}\]
where \(d\) denotes an integer exponent and \(\overline{\varepsilon}\) a unit that belongs to the field \(K(p, \alpha)\) itself. We call the exponent \(d\) the order number of \(\beta\) for the prime \(p\).

Indeed, if
\[\beta = p^{\varrho} \varepsilon,\]
then there are certainly two consecutive fractions \(\frac{d}{e}\) and \(\frac{d+1}{e}\) between which the exponent \(\varrho\) lies so that
\[\EqKey{en-eq-316-8}\frac{d}{e} \leqq \varrho < \frac{d+1}{e}, \text{ i.e. } 0 \leqq \varrho-\frac{d}{e} < \frac{1}{e}. \tag{8.}\]
\NFolio{HN04b}{17}Then the algebraic number \(\frac{\beta}{\pi^{d}}\), which belongs to the domain \(K(p, \alpha)\), obviously has the representation
\[\frac{\beta}{\pi^{d}} = p^{\varrho-\frac{d}{e}} \cdot \frac{\varepsilon}{\varepsilon_0^{d}} = p^{\varrho-\frac{d}{e}} \overline{\varepsilon}, \tag{8\(^{\text{a}}\).},\]
where \(\overline{\varepsilon}\) is again a unit. By \Go{en-eq-316-8}{(8.)}, this number would thus be exactly divisible by a lower power of \(p\) than \(p^{\frac{1}{e}}\), contrary to our assumption about \(\pi\). But if \(\varrho = \frac{d}{e}\), then by \Go{en-eq-316-8}{(8\(^{\text{a}}\).)} we have just
\[\beta = \overline{\varepsilon} \cdot \pi^{d},\]
where \(\overline{\varepsilon} = \frac{\beta}{\pi^{d}}\) obviously denotes a unit of the field \(K(p, \alpha)\), and this completes the proof of our assertion.

We get the following further theorems from the remarks above:

The order number of a product or quotient of two numbers equals the sum or difference, respectively, of the order numbers of its factors. The prime \(p\) itself has order number \(e\), since
\[p = \pi^{e} \varepsilon.\]

In place of the rational prime \(p\) and its fractional powers \(p^{\frac{d}{e}}\), I now introduce the algebraic prime \(\pi\) and its positive or negative integral powers, and call two algebraic numbers \emph{equivalent} for the domain of \(p\) if they differ only by a unit of the field \(K(p, \alpha)\). Then in all questions of divisibility, equivalent numbers can replace one another as moduli. In particular, \(p\) itself is equivalent to \(\pi^{e}\). We call two numbers \(\beta\) and \(\beta'\) congruent for a power \(\pi^{d}\) of \(\pi\) as modulus if their difference \(\beta-\beta'\) is divisible by \(\pi^{d}\), or thus has at least the order number \(d\).

The number \(\pi\) itself has the character of a prime here, for we obviously have the theorem:

The product \(\beta \beta'\) of two numbers is divisible by \(\pi\) only if at least one of its factors is divisible by \(\pi\).

\NFolio{HN04b}{18}Finally, since \(p \sim \pi^{e}\), every congruence modulo \(p\) holds a fortiori for the modulus \(\pi\), but of course the converse does not hold in general.

I now first examine the integers of our domain for the prime modulus \(\pi\). Modulo \(p\), and hence also modulo \(\pi^{e}\), every integer is congruent to exactly one of the \(p^{n}\) integers reduced modulo \(p\)
\[c_1 \gamma^{(1)}+c_2 \gamma^{(2)}+\cdots+c_n \gamma^{(n)},\]
when the coefficients \(c_i\) run independently through the numbers \(0\), \(1\), \(\ldots\) \(p-1\). These \(p^{n}\) numbers need not all be incongruent for the prime modulus \(\pi\). But we can choose a complete system of numbers incongruent modulo \(\pi\) from this finite set by retaining just one of each group of numbers congruent to one another modulo \(\pi\). Let the \(\sigma\) algebraic numbers
\[\EqKey{en-eq-323-9}\varepsilon^{(0)}, \varepsilon^{(1)}, \ldots \varepsilon^{(\sigma-1)} \tag{9.}\]
form a complete system of algebraic integers incongruent modulo \(\pi\). Then only one of them is divisible by \(\pi\), and for it we can choose \(\varepsilon^{(0)} = 0\). All the other \(\sigma-1\) are units modulo \(p\).

If \(\gamma\) is then any integer of our domain, it can be written in one and only one way in the form
\[\gamma = \varepsilon^{(0)}+\pi \gamma^{(1)},\]
where \(\varepsilon^{(0)}\) is one of the \(\sigma\) numbers \Go{en-eq-323-9}{(9.)} and \(\gamma^{(1)}\) is again a definite integer. For every number \(\gamma\) is congruent modulo \(\pi\) to exactly one number in the sequence \Go{en-eq-323-9}{(9.)}. If we then write \(\gamma^{(1)}\) in the same way, we get a sequence of linear equations that we can extend as far as we please:
\[\begin{array}{lll} \gamma & = \varepsilon^{(0)} & + \pi \gamma^{(1)} \\ \gamma^{(1)} & = \varepsilon^{(1)} & + \pi \gamma^{(2)} \\ \vdots & & \\ \gamma^{(k-1)} & = \varepsilon^{(k-1)} & + \pi \gamma^{(k)}. \\ \vdots & \quad \vdots & \end{array}.\]
\NFolio{HN04b}{19}If we now multiply these equations in turn by \(1\), \(\pi\), \(\pi^{2} \ldots\), add them, and then cancel the numbers \(\gamma^{(i)} \pi^{i}\) that occur on both sides, we get the following unique representation of \(\gamma\):
\[\gamma = \varepsilon^{(0)}+\pi \varepsilon^{(1)}+\pi^{2} \varepsilon^{(2)}+\cdots = \varepsilon^{(0)}, \varepsilon^{(1)} \varepsilon^{(2)} \ldots, \tag{10.}\]
where equality is again to be understood in the sense that the approximate values of the series on the right are congruent to the number \(\gamma\) modulo any power of \(\pi\), however high, provided we extend the series far enough before cutting it off.

If we now take \(\gamma = \pi^{r} \varepsilon\) to be an arbitrary integer or fraction of our domain, we get the important theorem:

Every number \(\gamma\) of the domain \(K(p, \alpha)\), and thus also every number of the domain \(K(1, \alpha)\) contained in it, can be represented in one and only one way in the form
\[\gamma = \varepsilon^{(r)} \pi^{r}+\varepsilon^{(r+1)} \pi^{r+1}+\cdots \quad (p), \tag{11.}\]
where the coefficients \(\varepsilon^{(i)}\) are uniquely determined numbers of the sequence \Go{en-eq-323-9}{(9.)}. This representation agrees with the one introduced on p. 60 of G. d. A. for the rational number-quantities of the domain \(K(p)\).

Because the defining equation for \(\alpha\) is irreducible within the domain \(K(p)\), the equation we have just found for \(\alpha\) still holds if we replace \(\alpha\) in turn by the \(n\) conjugate values \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\). So if we use subscripts to denote the algebraic numbers conjugate to \(\gamma\), \(\pi\), and the coefficients \(\varepsilon^{(k)}\), we get for the \(n\) algebraic numbers \(\gamma_i\) conjugate to \(\gamma\) the following series expansions for the domain of the prime \(p\):
\[\gamma_i = \varepsilon_i^{(r)} \pi_i^{r}+\varepsilon_i^{(r+1)} \pi_i^{r+1}+\cdots \quad (p), \quad (i=1,2,\ldots n) \tag{11\(^{\text{a}}\).},\]
and the equation of degree \(n\) for \(\gamma\)
\[g(y) = y^{n}+g_1 y^{n-1}+\cdots+g_n = 0\]
splits for the domain of \(p\) into the \(n\) conjugate linear factors:
\[g(y) = (y-\gamma_1) (y-\gamma_2) \ldots (y-\gamma_n) \quad (p), \tag{12.}\]
where the \(n\) numbers \(\gamma_i\) denote the conjugate power series above.

\NFolio{HN04b}{20}\Head{\SecKey{4-s5}§ 5.}
I turn first to determining more precisely the total number \(\sigma\) of incongruent integers of \(K(p, \alpha)\) modulo \(\pi\), and prove that
\[\sigma = p^{f} \tag{1.}\]
if \(ef = n\), that is, if \(f\) denotes the factor complementary to \(e\).

For by the theorem proved at the end of the preceding section, every integer of \(K(p, \alpha)\) is congruent modulo \(p\), or equivalently modulo \(\pi^{e}\), to one and only one of the \(\sigma^{e}\) algebraic integers
\[\varepsilon^{(0)}+\varepsilon^{(1)} \pi+\varepsilon^{(2)} \pi^{2}+\cdots+\varepsilon^{(e-1)} \pi^{e-1} \tag{2.}\]
found by letting each of these coefficients, independently of the others, run through a complete residue system modulo \(\pi\). But this same number of incongruent numbers modulo \(p\) is \(p^{n}\), so in fact \(\sigma = p^{f}\), as was to be proved.

We now prove the following theorems in the usual way:

Each of the \(\sigma-1 = p^{f}-1\) units incongruent modulo \(\pi\),
\[\varepsilon^{(1)}, \varepsilon^{(2)}, \ldots \varepsilon^{(\sigma-1)},\]
satisfies, modulo \(\pi\), the congruence
\[\EqKey{en-eq-332-3}x^{\sigma-1}-1 \equiv 0 \Mod{\pi}; \tag{3.}\]
and since the modulus \(\pi\) has the character of a prime number, we get the following decomposition for a variable \(x\):
\[x^{\sigma-1}-1 \equiv (x-\varepsilon^{(1)}) (x-\varepsilon^{(2)}) \ldots (x-\varepsilon^{(\sigma-1)}) \Mod{\pi}, \tag{3\(^{\text{a}}\).};\]
or, on multiplying both sides by \(x = x-\varepsilon^{(0)}\),
\[x^{p^{f}}-x \equiv \prod_{k=0}^{p^{f}-1} (x-\varepsilon^{(k)}) \Mod{\pi}. \tag{3\(^{\text{b}}\).}\]
To describe more precisely the properties of the \(\sigma\) numbers \(\varepsilon^{(k)}\) incongruent modulo \(\pi\), I imagine the left-hand side of congruence \Go{en-eq-332-3}{(3\(^{\text{b}}\).)} decomposed into its factors with integer coefficients that are irreducible modulo \(p\). The same decomposition then holds modulo \(\pi\) as well, since \(p \sim \pi^{e}\); but we also see at once that the same factors remain irreducible for the modulus \(\pi\). Now the \NFolio{HN04b}{21}decomposition of the function \(x^{p^{f}}-x\) modulo \(p\) is well known and easy to prove. In fact,
\[x^{p^{f}}-x \equiv \prod_{d/f} \cdot \prod_{i} g_d^{(i)}(x) \Mod{p} \tag{4.}\]
where the product on the right is to run over all and only the incongruent functions irreducible modulo \(p\) whose degree \(d\) is a divisor of \(f\). From the resulting congruence, valid for a variable \(x\),
\[\prod_{d/f} \prod_{i} g_d^{(i)}(x) \equiv \prod_{k=0}^{\sigma-1} (x-\varepsilon^{(k)}) \Mod{\pi} \tag{5.}\]
it follows at once that each of the irreducible factors \(g_d(x)\) has in \(K(p, \alpha)\) exactly as many incongruent roots \(\varepsilon^{(i)}\) modulo \(\pi\) as its degree indicates, and that conversely every number of \(K(p, \alpha)\) satisfies one and only one of the congruences
\[g_d(x) \equiv 0 \Mod{\pi}. \tag{6.}\]
This gives the theorem:

A congruence of degree \(d\) irreducible modulo \(p\) has a root modulo \(\pi\) in \(K(p, \alpha)\) if and only if \(d\) is a divisor of \(f\); in that case it has as many roots as its degree indicates.

As is well known, there are functions irreducible modulo \(p\) of every degree. There are therefore such functions of degree \(f\) too, and each gives a congruence with exactly \(f\) incongruent roots in \(K(p, \alpha)\). Let
\[g(x) = x^{f}+g_1 x^{f-1}+\cdots+g_f \tag{7.}\]
be such a function, whose coefficients are thus integers from the sequence \(0\), \(1\), \(\ldots\) \(p-1\), and let \(\varepsilon\) denote one of the \(f\) roots, incongruent modulo \(\pi\), of the congruence
\[g(x) \equiv 0 \Mod{\pi}.\]
A unit \(\varepsilon\) of this kind, satisfying an irreducible congruence with integer coefficients of degree \(f\), that is, of the highest possible degree, will be called a \emph{primitive unit}. Then \(\varepsilon\) satisfies no congruence of lower degree modulo \(\pi\), and it follows that the \(\sigma = p^{f}\) algebraic numbers
\[c_0+c_1 \varepsilon+\cdots+c_{f-1} \varepsilon^{f-1} \quad (c_i=0,1,\ldots p-1)\]
are \NFolio{HN04b}{22}all incongruent modulo \(\pi\). But since the total number of incongruent numbers modulo \(\pi\) is also \(p^{f}\), we get the theorem:

If \(\varepsilon\) is a primitive unit of the domain \(K(p, \alpha)\), every integer of \(K(p, \alpha)\) is congruent modulo \(\pi\) to a single one of the \(p^{f}\) numbers
\[\varepsilon^{(i)} = c_0+c_1 \varepsilon+\cdots+c_{f-1} \varepsilon^{f-1} \quad (c_k=0,1,\ldots p-1). \tag{8.}\]
In the representations
\[\gamma = \varepsilon^{(r)} \pi^{r}+\varepsilon^{(r+1)} \pi^{r+1}+\cdots,\]
which hold for all numbers of \(K(p, \alpha)\), we can and will therefore always take the coefficients \(\varepsilon^{(k)}\) of the expansion to be polynomials in \(\varepsilon\) of degree less than \(f\), with coefficients reduced modulo \(p\).

\Head{\SecKey{4-s6}§ 6.}
The investigations so far have shown that an arbitrary root \(\alpha\) of an equation
\[f(x) = x^{n}+a_1 x^{n-1}+a_2 x^{n-2}+\cdots+a_n = 0 \tag{1.}\]
with rational coefficients, irreducible for the domain of \(p\), can be expanded for the domain of \(p\) into a power series
\[\EqKey{en-eq-337-2}\alpha = \varepsilon^{(r)} \pi^{r}+\varepsilon^{(r+1)} \pi^{r+1}+\cdots \quad (p) \tag{2.}\]
in successive integral powers of \(\pi \sim p^{\frac{1}{e}}\). Its coefficients
\[\varepsilon^{(i)} = c_0^{(i)}+c_1^{(i)} \varepsilon+\cdots+c_{f-1}^{(i)} \varepsilon^{f-1} \tag{2\(^{\text{a}}\).}\]
are well-defined polynomials, with coefficients reduced modulo \(p\), in a number \(\varepsilon\) that itself satisfies an arbitrarily chosen irreducible congruence of degree \(f\):
\[g(\varepsilon) = \varepsilon^{f}+g_1 \varepsilon^{f-1}+\cdots+g_f \equiv 0 \Mod{\pi}. \tag{3.}\]
But since the same then holds for all rational functions of \(\alpha\), that is, for the whole field \(K(p, \alpha)\), this whole field can be represented rationally in terms of the two numbers \(\varepsilon\) and \(\pi\) of the \emph{same} field; that is, the two fields are equal, or
\[K(p, \alpha) = K(\varepsilon, \pi).\]
\NFolio{HN04b}{23}For the fields \(K(p, \alpha_i)\) conjugate to \(K(p, \alpha_1)\), we get in each case the conjugate series corresponding to the \(n\) conjugate pairs of numbers \((\varepsilon_i, \pi_i)\). Thus for all number-quantities of the algebraic field \(K(p, \alpha)\) we have literally the same representation as we found earlier (G. d. A.) for the number-quantities of the rational domain \(K(p)\) in the series
\[A = e^{(r)} p^{r}+e^{(r+1)} p^{r+1}+\cdots \quad (p);\]
only here the algebraic number \(\pi \sim p^{\frac{1}{e}}\) takes the place of the expansion number \(p\), and the coefficients \(\varepsilon^{(i)}\) of the expansion can take on the \(p^{f}\) algebraic values \Go{en-eq-337-2}{(2\(^{\text{a}}\).)}, whereas the coefficients \(e^{(i)}\) can take on only the \(p\) rational values \((0, 1, \ldots p-1)\). But here too the coefficients \(\varepsilon^{(i)}\) are either zero or units, so all the definitions laid down and the theorems proved in the place cited for the elementary operations of arithmetic apply word for word to these algebraic series as well. I would therefore like here merely to refer to the investigations carried out in \Go{en-4-s2}{§ 2} of that paper on pp. 60--67. Here too I will write an algebraic integer
\[\beta = \varepsilon^{(0)}+\varepsilon^{(1)} \pi+\varepsilon^{(2)} \pi^{2}+\cdots \quad (p)\]
in the abbreviated form
\[\beta = \varepsilon^{(0)}, \varepsilon^{(1)} \varepsilon^{(2)} \ldots \quad (p),\]
while for a fraction there are simply a finite number of additional digits \(\varepsilon_{-1}\), \(\varepsilon_{-2}\), \(\ldots\) before the comma.

I now want to show further that the extension of our domain given here is enough to represent all \(n\) roots, even of an equation of degree \(n\) that is reducible for the domain of \(p\), as power series for the domain of \(p\). But whereas for an irreducible function we get only a single cycle of conjugate series, in the more general case we get exactly as many cycles as there are irreducible factors of the defining equation for the domain of \(p\), and each contains as many conjugate roots as the degree of the factor in question indicates. For each of these cycles the numbers \(e\) and \(f\) and the algebraic numbers \(\pi\) and \(\varepsilon\) will of course in general be different.

To derive this result simply, I first ask under what condition an arbitrary equation with integer coefficients
\[\EqKey{en-eq-339-4}F(y) = y^{m}+b_1 y^{m-1}+\cdots+b_m = 0 \tag{4.}\]
\NFolio{HN04b}{24}can have a root
\[\gamma = \varepsilon^{(0)}+\varepsilon^{(1)} \pi+\cdots \tag{5.}\]
belonging to a given field \(K(\varepsilon, \pi)\); that is, when, for given values of \(\varepsilon\) and \(\pi\), we can choose the coefficients \(\varepsilon^{(0)}\), \(\varepsilon^{(1)}\), \(\ldots\) so that \(F(\gamma)\) is divisible by every power of \(\pi\), however high. We will say that a number \(\overline{\gamma}\) of the domain \(K(\varepsilon, \pi)\) is an approximate value of order \(r\) for equation \Go{en-eq-339-4}{(4)} if \(F(\overline{\gamma})\) has order number \(r\), that is, if
\[F(\overline{\gamma}) = \varepsilon^{(r)} \pi^{r}+\varepsilon^{(r+1)} \pi^{r+1}+\cdots \tag{4\(^{\text{a}}\).}\]
Then the following very general theorem holds:

If the equation \(F(y) = 0\) has in \(K(\varepsilon, \pi)\) an approximate value \(\overline{\gamma}\) whose order number \(r\) is greater than twice the order number of \(F'(\overline{\gamma})\), so that the quotient
\[\frac{F(\overline{\gamma})}{F'(\overline{\gamma})^{2}} \tag{5a.}\]
is of positive order, then the equation also has a root in \(K(\varepsilon, \pi)\) that can be computed from that approximate value \(\overline{\gamma}\) to any prescribed accuracy.

Indeed, let \(\overline{\gamma}\) be a number of \(K(\varepsilon, \pi)\) such that
\[\EqKey{en-eq-341-6}\left\{\begin{aligned} F(\overline{\gamma}) &= \delta^{(r)} \pi^{r}+\cdots, \\ F'(\overline{\gamma}) &= \varepsilon^{(\varrho)} \pi^{\varrho}+\cdots \end{aligned}\right. \tag{6.}\]
and
\[r > 2 \varrho.\]
Then we can add to \(\overline{\gamma}\) a number of \(K(\varepsilon, \pi)\) of the form
\[h = \xi^{(r-\varrho)} \pi^{r-\varrho}+\cdots\]
so that \(F(\overline{\gamma}+h)\) is of order at least \((r+1)\), and \(\overline{\gamma}+h\) is thus an approximate value of order \((r+1)\) or higher. Continuing in the same way, we get a well-defined number of the domain \(K(\varepsilon, \pi)\),
\[\gamma = \overline{\gamma}+\xi^{(r-\varrho)} \pi^{r-\varrho}+\cdots,\]
that satisfies our equation. Now by \Go{en-eq-341-6}{(6.)} we have \NFolio{HN04b}{25}\[\begin{gathered} F(\overline{\gamma}+h) = F(\overline{\gamma})+F'(\overline{\gamma}) h+\frac{F''(\overline{\gamma})}{2!} h^{2}+\cdots \\ = (\delta^{(r)}+\varepsilon^{(\varrho)} \xi^{(r-\varrho)}) \pi^{r}+\cdots; \end{gathered}\]
for by the above condition \(r > 2 \varrho\), all the other terms are of order higher than \(r\). So we can choose the unit \(\xi^{(r-\varrho)}\) in one and only one way to make the coefficient of \(\pi^{r}\) itself divisible by \(\pi\); and this completes the proof of our assertion.

At the same time, the last formula shows that under this hypothesis the root \(\gamma\) of the equation \(F(y) = 0\) is congruent to the approximate value \(\overline{\gamma}\) of order \(r\) for the modulus \(\pi^{r-\varrho}\).

The same theorem also holds if the coefficients \(b_1\), \(b_2\), \(\ldots\) \(b_m\) of the equation \Go{en-eq-339-4}{(4.)} under consideration belong not to the domain \(K(1)\) but to the domain \(K(p)\) or the domain \(K(\varepsilon, \pi)\); for the proof just given applies without any restriction in each of these two cases as well.

I first use this theorem to prove that every equation
\[\EqKey{en-eq-344-7}F(y) = y^{n}+b_1 y^{n-1}+\cdots+b_n = 0 \quad (p) \tag{7.}\]
that is irreducible for the domain of \(p\) and whose coefficients are not ordinary integers of \(K(1)\) but integral power series of the domain \(K(p)\) also has a root in a suitably chosen domain \(K(\varepsilon, \pi)\).

For this purpose I consider an approximate value of \(F(y)\),
\[F_r(y) = y^{n}+b_1^{(r)} y^{n-1}+\cdots+b_n^{(r)}, \tag{7\(^{\text{a}}\).},\]
whose order number \(r\) need only be taken greater than the order number of the discriminant \(D(F)\) of \(F(y)\). Then the following three congruences hold modulo \(p^{r}\):
\[\EqKey{en-eq-345-8}\left.\begin{aligned} F(y) &\equiv F_r(y) \\ F'(y) &\equiv F_r'(y) \\ D(F) &\equiv D(F_r) \end{aligned}\right\} \quad (\text{mod } p^{r}). \tag{8.}\]
Now the equation
\[F_r(y) = 0 \quad (p)\]
has only integer coefficients of the domain \(K(1)\); so by the proof given in \NFolio{HN04b}{26}this paper, there is a domain \(K(\varepsilon, \pi)\) in which it has a root
\[\overline{\gamma} = \varepsilon^{(0)}+\varepsilon^{(1)} \pi+\varepsilon^{(2)} \pi^{2}+\cdots.\]
Substituting this root in the first two of the congruences \Go{en-eq-345-8}{(8.)} above gives
\[\EqKey{en-eq-345-9}\left\{\begin{aligned} F(\overline{\gamma}) &\equiv 0 \quad \mon{p^{r}}. \\ F'(\overline{\gamma}) &\equiv F_r'(\overline{\gamma}). \end{aligned}\right. \tag{9.}\]
Thus \(\overline{\gamma}\) is an approximate value for equation \Go{en-eq-344-7}{(7.)}, and it is easy to show that for this value the quotient
\[\frac{F(\overline{\gamma})}{F'(\overline{\gamma})^{2}} \tag{9\(^{\text{a}}\).}\]
is of positive order, so that by the theorem just proved, the equation \(F(y) = 0\) \((p)\) also has a root in the same domain \(K(\varepsilon, \pi)\).

Indeed, we see at once that \(F'(\overline{\gamma})\) cannot be divisible even by \(p^{\frac{r}{n}}\). For if it were, the second congruence \Go{en-eq-345-8}{(8.)} would imply that \(F_r'(\overline{\gamma})\) too was divisible by \(p^{\frac{r}{n}}\), so that by \Go{en-eq-345-8}{(8.)} \Go{en-4-s3}{No. 3},
\[N(F_r'(\overline{\gamma})) = D(F_r) \equiv D(F)\]
would have to be divisible by \(p^{r}\), whereas we assumed \(r\) greater than the order number of \(D(F)\). Thus the quotient \Go{en-eq-345-9}{(9\(^{\text{a}}\).)} really is of positive order number, since the numerator is divisible by at least \(p^{r}\) but the denominator is not divisible even by \(p^{\frac{2r}{n}}\). This completes the proof we wanted.

Suppose the function of degree \(n\) irreducible for the domain of \(p\),
\[F(x) = x^{n}+a_1 x^{n-1}+\cdots+a_n = 0, \tag{10.}\]
has for the domain of \(p\) the root
\[\gamma_1 = \varepsilon_1^{(0)}+\varepsilon_1^{(1)} \pi_1+\varepsilon_1^{(2)} \pi_1^{2}+\cdots \tag{11.}\]
in the domain \(K(\varepsilon_1, \pi_1)\), and let \(K(\varepsilon_2, \pi_2)\), \(\ldots\) \(K(\varepsilon_n, \pi_n)\) be the \(n\) domains conjugate to \(K(\varepsilon_1, \pi_1)\), and \NFolio{HN04b}{27}\[\gamma_i = \varepsilon_i^{(0)}+\varepsilon_i^{(1)} \pi_i+\varepsilon_i^{(2)} \pi_i^{2}+\cdots \quad (i=1,2,\ldots n) \tag{11\(^{\text{a}}\).}\]
the \(n\) series conjugate to \(\gamma_1\). Then from the one equation
\[F(\gamma_1) = 0 \quad (p), \tag{12.}\]
by the theorem proved on p. 11, we get the \(n\) equations
\[F(\gamma_i) = 0, \quad (i=1,2,\ldots n) \tag{12\(^{\text{a}}\).};\]
that is, the equation has the \(n\) roots \(\gamma_1\), \(\ldots\) \(\gamma_n\). The symmetric product
\[(x-\gamma_1) \ldots (x-\gamma_n)\]
is a polynomial of degree \(n\) in \(x\) whose coefficients belong to the domain \(K(p)\) and which has the linear factor \(x-\gamma_1\) in common with the irreducible function \(F(x)\). So the two functions are identical, the \(n\) conjugate linear factors are all distinct, and for a variable \(x\) the equation
\[\EqKey{en-eq-347-13}F(x) = (x-\gamma_1) \ldots (x-\gamma_n) \quad (p). \tag{13.}\]
holds. Finally, it follows from this decomposition that any other series
\[\delta = \xi^{(0)}+\xi^{(1)} \varrho+\xi^{(2)} \varrho^{2}+\cdots \tag{14.}\]
of another domain \(K(\xi, \varrho)\) that is also a root of the irreducible equation \Go{en-eq-344-7}{(7.)} for the domain of \(p\) must be equal to one of these \(n\) conjugate series for the domain of \(p\). For if we substitute that series for \(x\) in \Go{en-eq-347-13}{(13.)}, it follows from the equation
\[0 = F(\delta) = (\delta-\gamma_1) (\delta-\gamma_2) \ldots (\delta-\gamma_n) \quad (p)\]
that one of the factors \(\delta-\gamma_i\) must be zero for the domain of \(p\), or algebraically divisible by every power of \(p\), however high. So one of the \(n\) equations
\[\delta = \gamma_i \quad (p)\]
does indeed hold, as was to be proved. This gives the theorem:

Every equation irreducible for the domain of \(p\) has for that domain exactly \(n\) and only \(n\) roots, which form a single \NFolio{HN04b}{28}cycle of \(n\) conjugate power series in successive integral or fractional powers of \(p\).

Let us now consider the most general case that can arise in the theory of equations with integer coefficients. Let
\[\EqKey{en-eq-349-15}F(x) = x^{n}+A_1 x^{n-1}+\cdots+A_n = 0 \tag{15.}\]
be an arbitrary irreducible algebraic equation with ordinary integer coefficients. We set out to investigate it for the domain of an arbitrary prime number \(p\). For the domain of \(p\) the absolutely irreducible function \(F(x)\) may split into several irreducible factors. For simplicity, let us assume that it splits into three such factors. Let
\[F(x) = f(x) g(x) h(x) \quad (p) \tag{16.}\]
be that decomposition and let
\[\lambda, \mu, \nu \quad (\lambda+\mu+\nu=n) \tag{16\(^{\text{a}}\).}\]
be the degrees of those three factors.

First, then, the equation
\[f(x) = 0 \quad (p)\]
has in a suitably chosen field \(K(\varepsilon_1, \pi_1)\) a root
\[\gamma_1 = \varepsilon_1^{(0)}+\varepsilon_1^{(1)} \pi_1+\varepsilon_1^{(2)} \pi_1^{2}+\cdots \quad (p).\]
If \(K(\varepsilon_2, \pi_2)\), \(\ldots\) \(K(\varepsilon_{\lambda}, \pi_{\lambda})\) are the \(\lambda\) fields conjugate to \(K(\varepsilon_1, \pi_1)\), and
\[\gamma_1, \gamma_2, \cdots \gamma_{\lambda} \tag{17.}\]
are the \(\lambda\) power series conjugate to \(\gamma_1\), then these too are all roots of equation \Go{en-eq-349-15}{(15.)} above, and we have the identity
\[f(x) = (x-\gamma_1) (x-\gamma_2) \ldots (x-\gamma_{\lambda}) \quad (p).\]
In the same way, let
\[\delta_1, \ldots \delta_{\mu}; \zeta_1, \ldots \zeta_{\nu} \tag{17\(^{\text{a}}\).}\]
be the roots of the other two irreducible equations \(g(x) = 0\) and \(h(x) = 0\) for the domain of \(p\). We then get the following decomposition of the given function \(F(x)\) into linear factors: \NFolio{HN04b}{29}\[F(x) = (x-\gamma_1) \ldots (x-\gamma_{\lambda}) \cdot (x-\delta_1) \ldots (x-\delta_{\mu}) \cdot (x-\zeta_1) \ldots (x-\zeta_{\nu}) \quad (p).\]
Thus we have the fundamental theorem:

Every equation \(F(x) = 0\) with integer coefficients has exactly as many roots for the domain of an arbitrary prime number \(p\) as its degree indicates, and these fall into as many cycles of conjugate series as there are irreducible factors for the domain of \(p\).

\Head{\SecKey{4-s7}§ 7.}
Every equation of degree \(n\) has for the domain of an arbitrary prime number \(p\) exactly as many roots as its degree indicates, and each is represented to any prescribed accuracy by a power series of the form
\[\varepsilon^{(r)} \pi^{r}+\varepsilon^{(r+1)} \pi^{r+1}+\cdots \quad (p).\]
Here \(\pi\) is an algebraic integer of the domain \(K(p, \alpha)\) that is algebraically divisible by precisely \(p^{\frac{1}{e}}\), and the coefficients \(\varepsilon^{(i)}\) are polynomials, reduced modulo \(p\), in a number \(\varepsilon\) that satisfies a congruence of degree \(f\) irreducible modulo \(\pi\):
\[\EqKey{en-eq-353-1}g(x) = x^{f}+g_1 x^{f-1}+\cdots+g_f \equiv 0 \quad (\text{mod } \pi). \tag{1.}\]

Without changing this result in any essential point, we can now replace the two algebraic numbers \(\varepsilon\) and \(\pi\) by others suitably chosen. For \(\varepsilon\) we can choose any number
\[\EqKey{en-eq-354-2}\overline{\varepsilon} = \varepsilon+a_1 \pi+a_2 \pi^{2}+\cdots \tag{2.}\]
that need only be congruent to \(\varepsilon\) modulo \(\pi\), and for \(\pi\) any number
\[\EqKey{en-eq-354-3}\overline{\pi} = b_1 \pi+b_2 \pi^{2}+\cdots \tag{3.}\]
for which we need only have \(b_1 \gtrless 0\), and which is thus also algebraically divisible by precisely \(p^{\frac{1}{e}}\).\Fn{Cf. \emph{K. Hensel}, Über die Entwicklung der algebraischen Zahlen in Potenzreihen. Math. Annalen, vol. 50, pp. 301--336, at pp. 302--306.} From the great number of equivalent \NFolio{HN04b}{30}base numbers \(\overline{\varepsilon}\) and \(\overline{\pi}\) that we get in this way, I now want to select the simplest and most useful.

First I can and will choose the coefficients \(a_1\), \(a_2\), \(\ldots\) in \Go{en-eq-354-2}{(2.)} so that \(\overline{\varepsilon}\) not only satisfies congruence \Go{en-eq-353-1}{(1.)} for the modulus \(\pi\) but is a root of the \Sp{equation}
\[\EqKey{en-eq-355-4}g(x) = 0 \quad (p) \tag{4.}\]
for the domain of \(p\). By the theorem proved on p. 24, this is always possible. For by \Go{en-eq-353-1}{(1.)}, \(\varepsilon\) is an approximate value for a root of that equation \Go{en-eq-355-4}{(4.)}, with order number at least one; and since \(g'(\varepsilon)\) is not divisible by \(\pi\) because of the irreducibility of \(g(x)\), the quotient
\[\frac{g(\varepsilon)}{g'(\varepsilon)^{2}}\]
is of positive order. By that theorem, \(\overline{\varepsilon}\) can always be chosen in the above form so as to be a root of equation \Go{en-eq-355-4}{(4.)}. We will assume that \(\varepsilon\) itself is already a root of that equation.

To replace the expansion number \(\pi\) by a simpler one as well, I reason as follows. If in the equation
\[\pi^{e} = p \varepsilon = p (\varepsilon_0+\varepsilon_1 \pi+\cdots) \quad (p)\]
we replace the powers \(\pi^{e}\), \(\pi^{2e}\), \(\ldots\) on the right-hand side again by \(p \varepsilon\), \(p^{2} \varepsilon^{2}\), \(\ldots\), respectively, and then collect the terms multiplied by \(1\), \(\pi\), \(\ldots\) \(\pi^{e-1}\), we see that \(\pi\) is the root of an equation of degree \(e\),
\[\EqKey{en-eq-356-5}\psi(\pi) = \pi^{e}+B_{e-1} \pi^{e-1}+B_{e-2} \pi^{e-2}+\cdots+B_0 = 0 \quad (p), \tag{5.}\]
all of whose coefficients have the form
\[B_i = b_i^{(1)} p+b_i^{(2)} p^{2}+\cdots \quad (i=0,1,\ldots e-1).\]
They are thus well-defined integers of the domain \(K(p, \varepsilon)\), and the last coefficient \(B_0\) is not divisible by any higher power of \(p\) than the first. I now want to replace \(\pi\) by an equivalent number \(\overline{\pi}\) of the form \Go{en-eq-354-3}{(3.)} that satisfies an equation
\[\psi_r(x) = x^{e}+B_{e-1}^{(r)} x^{e-1}+B_{e-2}^{(r)} x^{e-2}+\cdots+B_0^{(r)} = 0 \tag{5\(^{\text{a}}\).}\]
\NFolio{HN04b}{31}whose left-hand side is an approximate value of \Go{en-eq-356-5}{(5.)} of sufficiently high order; its coefficients are thus rational integers of the form
\[B_i^{(r)} = b_i^{(1)} p+\cdots+b_i^{(r)} p^{r}\]
that end at the \(r\)th power of \(p\). To this end I form the derivative of \Go{en-eq-356-5}{(5.)} with respect to \(\pi\),
\[\psi'(\pi) = e \pi^{e-1}+(e-1) B_{e-1} \pi^{e-2}+\cdots+i B_i \pi^{i-1}+\cdots+B_1 \tag{5\(^{\text{b}}\).},\]
and determine its order number modulo \(\pi\). Now if in the sequence of coefficients
\[B_1, 2 B_2, \ldots i B_i, \ldots (e-1) B_{e-1}, e \tag{5\(^{\text{c}}\).}\]
of \(\psi'(\pi)\), \(i B_i\) is the first to contain the lowest power of \(p\), we see at once that the order number \(\varrho\) of \(\psi'(\pi)\) agrees with the order number of the term
\[i B_i \pi^{i-1},\]
since the \(e\) terms of \(\psi'(\pi)\) obviously all have different order numbers. I now set \(r = 2 \varrho\); then \(\psi_r(\pi)\) in \Go{en-eq-356-5}{(5\(^{\text{a}}\).)} is divisible by at least \(\pi^{2\varrho+1}\), because it differs from \(\psi(\pi) = 0\) only by terms of order higher than \(2 \varrho\). On the other hand, we also have
\[\psi_r'(\pi) \equiv \psi'(\pi) \quad \ModB{\mon{\pi^{2\varrho+1}}},\]
so the derivative in turn is divisible by exactly \(\pi^{\varrho}\). Therefore the quotient
\[\frac{\psi_r(\pi)}{(\psi_r'(\pi))^{2}}\]
is divisible by at least \(\pi\), so in any case it is of positive order. So we can indeed find a number \(\overline{\pi}\) that satisfies the equation
\[\psi_r(x) = 0 \quad (p)\]
and, by the remark made at the top of p. 25, is congruent to \(\pi\) modulo \(\pi^{r-\varrho} = \pi^{\varrho}\).

If the order number \(e\) of \(p\) is not divisible by \(p\), then by \Go{en-eq-356-5}{(5\(^{\text{b}}\).)} and \Go{en-eq-356-5}{(5\(^{\text{c}}\).)}
\[\psi'(\pi) \sim e \pi^{e-1},\]
so the derivative has order number \(e-1\); and then, as we readily see (cf. \Go{en-4-s2}{§ 2} in the place cited), we can replace \(\psi(\pi)\) by \NFolio{HN04b}{32}\[\psi_0(\pi) = \pi^{e}+B_0 = \pi^{e}-p \varepsilon_0 = 0,\]
where \(\varepsilon_0\) is a reduced unit.

This gives the final result:

Every equation of degree \(n\) has for the domain of every prime number exactly as many distinct roots as its degree indicates. Each is a power series in a domain \(K(\varepsilon, \pi)\) in which \(\varepsilon\) is one of the roots of the irreducible \emph{equation} of degree \(f\),
\[g(\varepsilon) = \varepsilon^{f}+g_{f-1} \varepsilon^{f-1}+\cdots+g_0 = 0 \quad (p),\]
and \(\pi\) satisfies an irreducible \emph{equation} of degree \(e\),
\[\psi(\pi) = \pi^{e}+p c_{e-1} \pi^{e-1}+\cdots+p c_0 = 0 \quad (p),\]
where the \(c_i\) are certain integers of \(K(\varepsilon)\) and \(c_0\) is not divisible by \(p\).

The result given here extends \Sp{Gauss}'s fundamental theorem of algebra, that every algebraic equation has exactly as many real and complex roots as its degree indicates and that they can be represented as real and complex decimal fractions, respectively.

With the means given here we can also prove this theorem of \Sp{Gauss}, and we can then base on it a new theory of units that agrees word for word with the theory of ideal numbers. This is to be taken up in more detail in a later paper.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{B0}{Theory of Algebraic Numbers. Volume One, 1908}
\UnitStart{B0}{PREFACE}{Preface}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~III--VII}
\PaperTitle{\NFolio{HN08}{III}Preface.}
In this work, whose first volume I present to the public after eighteen years of studying this subject, I treat the theory of rational and algebraic numbers from the points of view that the modern theory of functions has used with such great success in studying rational and algebraic functions in the greatest generality.

Elementary arithmetic was systematized and raised to the rank of a science only at the beginning of the last century, in the ``disquisitiones arithmeticae''\Qm{2}\Qt{2}{``Arithmetical Investigations''} of \Sp{Gauss}. In it the existence of rational primes and the theorem that every rational number can be represented as a product of primes in one and only one way stand in the foreground. The pioneering investigations of \Sp{Kummer} into algebraic numbers and the work of \Sp{Dedekind} and \Sp{Kronecker} that builds upon them follow precisely the path \Sp{Gauss} marked out, and so right at the beginning these researchers met the difficulty that in this higher domain the theorem of unique decomposition of numbers into primes no longer holds. This immediately set them the very difficult and at first seemingly almost insoluble task of systematically extending the domain of algebraic numbers, which had only just been opened up, so that in the new, larger domain this fundamental theorem would regain its full validity. The way in which each of the three researchers, by a line of thought all his own, overcame this difficult problem that naturally arises at the very beginning of the investigation may well count as one of their greatest scientific achievements; and the edifice of higher arithmetic that stands on this hard-won foundation is among the finest results mathematics owes to the second half of the last century.

\NFolio{HN08}{IV}In the function-theoretic treatment of rational functions, on the other hand, the fact that every polynomial can be decomposed into linear factors in one and only one way---that is, the proof of \Sp{Gauss}'s fundamental theorem of algebra---recedes entirely into the background at first, and so does any wish to use this fact as a basis for understanding more precisely the properties of rational and algebraic functions. That would be difficult if only because the linear factors \(z-\alpha\) are not really prime factors, since they, just like the quotients \(\frac{z-\alpha}{z-\beta}\), have a zero \((z=\alpha)\) and a pole \((z=\infty)\). What comes to the fore instead is the fact that all rational and algebraic functions can be expanded, in the neighborhood of an arbitrary place of their region, that is, in the neighborhood of a point on the corresponding \Sp{Riemann} surface, in power series in successive integral or fractional powers of the corresponding linear factor, in such a way that a cycle of conjugate algebraic power series corresponds to each such place. Any rational equation between such functions then remains valid for the domain of an arbitrary place if we replace those functions by the corresponding function elements. On this basis alone it then follows quite simply that rational and algebraic functions are single-valued and finitely many-valued analytic functions, respectively, with only poles. All further results, in particular the theorem on the unique decomposition of these functions into prime factors and the transcendental representation of these simplest elements, are then relatively simple consequences of that first fundamental result.

Since I first began working on questions in the higher theory of numbers, I have believed that the methods of the theory of functions ought to be applicable to this domain as well, and that on this basis one could build a theory of algebraic numbers that would be simpler in several respects. In this work I have tried to present the investigations I pursued in this direction, starting from the very foundations, in such a way as to offer an easy way into the domain. The most important results of this new theory of numbers can be summarized briefly as follows:

In studying the divisibility of rational numbers in the widest sense, we can assign a place to each prime number \(p\); one further place corresponds to considering those numbers by their magnitude. Now the rational numbers have this property: \NFolio{HN08}{V}for each of these places they can be expanded in convergent power series with rational coefficients, in successive integral powers of a corresponding rational expansion number. These series tell us to any prescribed accuracy how the numbers they represent are related to the prime number in question, or else tell us all the properties of their magnitude. Every rational equation between rational numbers remains valid for the domain of an arbitrary place if we replace those numbers by the corresponding power series.

Extending these results to the domain of algebraic numbers gives the following results. Let \(\gamma\) be an arbitrary algebraic number of degree \(n\); we set out to study the numbers of the field \(K(\gamma)\), that is, all rational functions of \(\gamma\) with integer coefficients, both for their divisibility properties and for their magnitude. Here a definite number of places is assigned to every real prime number \(p\), just as in the theory of algebraic functions a number of points on the corresponding \Sp{Riemann} surface corresponds to every finite value \(z=\alpha\) of the independent variable. All the algebraic numbers of the field \(K(\gamma)\) then have the property that for the domain of such a place they can be expanded in convergent series in successive integral powers of a suitable rational or algebraic expansion number and with rational or algebraic coefficients. In general, several such power series belong to one and the same place, namely the cycle of all the algebraic expansions conjugate to one of them. For the domain of any real prime number \(p\), every algebraic number in our field always has \(n\) distinct expansions of this kind, and they fall naturally into as many cycles of conjugate algebraic power series as there are places associated with \(p\). Exactly the same considerations hold when we study algebraic numbers by their magnitude. Here there are as many distinct places as there are indecomposable real factors of the first and second degrees into which the left-hand side of the defining equation splits, that is, as many places as there are real roots and pairs of imaginary roots of that equation.

Here too we have the general theorem that, for the domain of every real prime number and also when considered by magnitude, rational and algebraic numbers are single-valued and finitely many-valued, respectively, and that only at finitely many places do their expansions begin with negative \NFolio{HN08}{VI}powers of the expansion number, finitely many at each such place. It follows that every algebraic number can be represented in one and only one way as a product of prime divisors.

Every rational equation with rational coefficients between any number of algebraic numbers of the field remains valid for the domain of all places if we replace the numbers by their corresponding series. Each such equation represents an algebraic theorem when we consider the numbers that occur in it by their magnitude; it gives an arithmetical theorem when we study those numbers for a place belonging to a real prime number. From this point of view there is a complete parallel between the theorems about the magnitude of algebraic numbers and those about their divisibility.

Finally, may I briefly mention where the theory of algebraic numbers developed here seems simpler than the excellent accounts of the subject mentioned above. Almost all arithmetical theorems about algebraic numbers come out particularly simply here because we can isolate any one of the \(n\) expansions of an algebraic number belonging to a prime number \(p\) and consider it on its own, just like an individual element of an algebraic function in the neighborhood of a point on its \Sp{Riemann} surface. Here, then, there is no need to consider the corresponding equation, that is, the totality of the \(n\) conjugate expansions. We can also dispense with forming resultants and discriminants and studying them arithmetically, tasks that sometimes obscure the overall picture in the other theories. The proofs of almost all the theorems and relations at issue here are likewise enormously simplified, because we can establish their truth almost at once for the domain of each individual place first, and then show that and how they hold for the totality of all places. Finally, a considerable difficulty arose for the general theory of algebraic numbers, one that in some cases has still not been entirely overcome: for the particular field \(K(\gamma)\) under consideration, certain real prime numbers stood apart as exceptions, so that understanding their properties called for special investigations that were not always simple. It seems to me a substantial advantage of the new theory that no such exceptions occur here at all.

\NFolio{HN08}{VII}This first volume develops the general theory of divisibility of algebraic numbers in full. The study of these numbers by their magnitude follows at the beginning of the second volume; the results thus reached will then be applied to a detailed study of particular algebraic number fields. The preliminary work for that volume is already far enough along that its first half can appear soon.

In preparing the first half of this volume for publication, I had the welcome help of Mr. \Sp{Jordan}, now a teacher at the Kotsi College in Tsinanfu. In reading the proofs I was likewise helped by my esteemed colleagues Professor \Sp{Fuëter} in Basel and Professor E. \Sp{Neumann}; their valuable advice has been of great use to me at a number of points. I owe very special thanks to Mr. E. \Sp{Netto}, Privy Councilor, who read the proofs of the whole work with the greatest care and, in correspondence and conversation, gave me many suggestions for presenting the theory simply and clearly. Finally, my thanks go to the publishing house of B. G. \Sp{Teubner}, which made my work considerably easier by responding to my wishes with understanding and consideration.

\Sp{Marburg}, July 12, 1908.

\Right{\textbf{K. Hensel.}}
\selectlanguage{english}\frenchspacing
\UnitStart{B1}{CHAPTER 1}{The positive integers}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~1--16}
\PaperTitle{\NFolio{HN08}{1}Chapter One.\NL The Positive Integers and the Elementary Operations of Arithmetic.}
\Head{\SecKey{B1-s1}\HeadMark{B1-h375}{§ 1. Introduction. The Methods of the Theory of Numbers and the Theory of Functions}§ 1. Introduction. The Methods of the Theory of Numbers and the Theory of Functions.}
Between the two greatest and most important disciplines of modern mathematics, the theory of functions and the theory of numbers, there is a very striking and far-reaching analogy in their results, but a great difference in their methods. And we can say from the outset that a comparison of the two disciplines as to the usefulness and effectiveness of their methods comes out very much in favor of analysis.

Analysis gives us the means to study a given function of a complex variable in the neighborhood of each place \(z=a\) or \(z=\infty\); for we can represent the corresponding function element as a power series convergent in a disk or annulus around the point in question. Thus for each finite place \(z=a\) we get the representation
\[f(z)=\sum_{\nu} b_{\nu}(z-a)^{\nu},\]
and for the place at infinity \(z=\infty\),
\[f(z)=\sum_{\nu} c_{\nu}\left(\frac{1}{z}\right)^{\nu}.\]

By analytic continuation we can of course derive all the other function elements from one of them, and so study the properties of the function throughout the complex plane even if we know only a single one of its elements. But if that were the only way to represent the individual function elements, our theory of functions would be of little use, though the great theoretical value of this method is beyond dispute. It is therefore of the greatest importance that we can also find the \NFolio{HN08}{2}individual function elements independently of one another; and this is always possible when the function is given by an algebraic or differential equation, or again by a functional equation. In this way we gain full insight into the properties of analytic functions, and at the same time find complete and very simple criteria for characterizing the great classes of these functions.

As is well known, analytic functions can be divided first into three broad classes:

1) The rational functions, which are single-valued throughout the plane and have no singularities other than poles.

2) The algebraic functions. \(u\) is an algebraic function of \(z\) if \(u\) satisfies an algebraic equation
\[u^{n}+g_{1}(z)u^{n-1}+\cdots+g_{n}(z)=0\]
whose coefficients \(g_{i}(z)\) are rational functions of \(z\). \(u\) is an algebraic function of \(z\) if and only if it is finitely many-valued and likewise has only polar discontinuities.

3) The transcendental functions. A function \(u\) is transcendental if and only if it is neither rational nor algebraic, that is, if it has at least one ``essential singular point'' or is infinitely many-valued. This large and important class has been extensively subdivided according to the analytic character of the functions it contains; it is precisely in giving us a closer understanding of transcendental functions that the modern theory of functions has done its greatest work.

It is quite different with numbers. Here too, to be sure, we have an exactly corresponding classification, again distinguishing three classes:

1) The rational numbers. These are the ordinary integers and fractions, that is, the numbers that can be represented as quotients of two integers.

2) The algebraic numbers. A quantity \(x\) is an algebraic number if it is a root of an algebraic equation
\[x^{n}+g_{1}x^{n-1}+\cdots+g_{n}=0\]
whose coefficients are rational numbers, either integers or fractions.

3) The transcendental numbers. This class comprises all numbers that are neither rational nor algebraic.

Now the methods for studying numbers are much less developed than those for functions. It is easy enough, to be sure, to tell whether or not a number \NFolio{HN08}{3}given by a decimal fraction is rational, for an infinite decimal fraction is equal to a rational number if and only if it is periodic. But deciding whether a number is algebraic or transcendental calls for difficult investigations and methods tailored to each separate problem, whereas the corresponding proof is generally easy for functions. So far, then, it is really only for the two particular numbers \(e\) and \(\pi\) that transcendence has been proved. There are no useful general criteria for characterizing a number as transcendental, and we are far from knowing these numbers as precisely as we have long known the transcendental functions.

Now it seems to me that the sole reason why the general study of number-quantities is so extraordinarily much harder than that of functions is that for numbers we know essentially only a single representation, whereas for each function we can find infinitely many function elements. For numbers we have only the representation by magnitude, for example in the form of a decimal fraction with real or complex coefficients. Indeed, for a positive or negative real number there is always the uniquely determined expansion
\[C=\pm\sum_{\nu} c_{\nu}\left(\frac{1}{10}\right)^{\nu},\]
where the \(c_{\nu}\) are digits from the sequence \(0\), \(1\), \(\ldots\) \(9\). In the case of a complex number \(C=A+Bi\) we get the analogous representation
\[C=\pm\sum_{\nu} a_{\nu}\left(\frac{1}{10}\right)^{\nu}\pm i\sum_{\nu} b_{\nu}\left(\frac{1}{10}\right)^{\nu}=\pm\sum_{\nu}(a_{\nu}\pm ib_{\nu})\left(\frac{1}{10}\right)^{\nu},\]
where the digits \(a_{\nu}\) and \(b_{\nu}\) are again numbers from the sequence \(0\), \(1\), \(\ldots\) \(9\).

So for numbers we have only the expansion in descending powers of \(10\) or, what amounts to exactly the same thing, of any other base number. In form this corresponds to expanding an analytic function \(f(z)\) in descending powers of \(z\), that is, in the neighborhood of the place at infinity. The theory of functions would present exactly the same difficulties as the theory of numbers if there too we knew, say, only one expansion, if, for example, a function were given only in the neighborhood of the origin or of the point at infinity, and thus by a single power series \(\sum c_{i}z^{i}\), and we had to find all its zeros, poles, etc., from that. Now if we can achieve for the representation of numbers the same variety that distinguishes the theory of functions, we will be on our way to bringing the \NFolio{HN08}{4}theory of numbers to the same perfection of method and ease of application that the theory of functions has had since the foundational investigations of \Sp{Cauchy}, \Sp{Riemann}, and \Sp{Weierstrass}. I would like to give this new representation here, starting from the very beginning. I need assume hardly any knowledge of arithmetic, for the few tools we need from the elementary theory of numbers we will derive ourselves here in a natural way.

\Head{\SecKey{B1-s2}\HeadMark{B1-h390}{§ 2. The Integers. Prime Numbers. Representation of the Integers for the Domain of a Prime Number}§ 2. The Integers. Prime Numbers. Representation of the Integers for the Domain of a Prime Number.}
The only numbers given to us by nature are the positive integers. We take them as our starting point and extend the domain of numbers from there. Elementary arithmetic shows that we can combine integers with one another by the operations of addition and multiplication, how to do so, and that these operations do not take us outside the domain of integers. Multiplication is particularly important for the elementary theory of numbers, since the multiplicative properties of numbers are easy to determine, whereas most questions in the additive theory of numbers are very difficult.

The first question that presents itself is what the simplest elements are from which all numbers can be built up by multiplication. It is answered by the following elementary theorem, which need not be proved here:

Among the integers there are simplest elements, the prime numbers
\[2, 3, 5, 7, 11, \ldots,\]
which cannot be decomposed by multiplication into simpler constituents. As Euclid already proved, there are infinitely many prime numbers. Every other integer can be represented as a product of prime numbers in one and only one way.

Our next task is to find out exactly how a given number \(A\) behaves in relation to a given prime number \(p\). We must first find which power of the prime divides the given number, that is, represent \(A\) in the form \(p^{\delta}A_{0}\), where \(A_{0}\) is no longer divisible by \(p\). We can then go on to study the number \(A_{0}\). This and all the other questions that arise here are answered most simply and naturally if we decide to expand the integers in powers of that prime, just as in the theory of functions \NFolio{HN08}{5}we expand the function under investigation near a place \(z=a\) in ascending powers of the corresponding linear factor \(z-a\). The following theorem holds for this representation:

Every positive integer \(A\) can be expanded in ascending powers of the prime number \(p\) in one and only one way, that is, represented in the form
\[\EqKey{en-eq-395-1}A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots+a_{\varrho}p^{\varrho}\tag{1}\]
with coefficients \(a_{i}\) that are uniquely determined numbers from the sequence \(0\), \(1\), \(2\), \(\cdots\) \((p-1)\).

\noindent This expansion is nothing more than the representation of numbers in the \(p\)-adic number system, that is, in the system with base number \(p\), and it corresponds exactly to the ordinary representation of numbers in the system with base number \(10\). The coefficients of this expansion are obviously uniquely determined. The simplest way to find them is by repeated division by \(p\), forming the following system of equations:
\[\EqKey{en-eq-396-2}\begin{aligned} A&=a_{0}+pA_{1},\\ A_{1}&=a_{1}+pA_{2},\\ \vdots&\\ A_{\varrho-1}&=a_{\varrho-1}+pA_{\varrho},\\ A_{\varrho}&=a_{\varrho}. \end{aligned}\tag{2}\]
Here, in general, \(a_{i}\) denotes the least nonnegative remainder when \(A_{i}\) is divided by \(p\). Since the numbers \(A\), \(A_{1}\), \(\ldots\) form a decreasing sequence, some quotient \(A_{\varrho}\) must eventually be less than \(p\), and the next one must therefore be zero, so that the sequence ends after a finite number of divisions. If we multiply the equations of system \Go{en-eq-396-2}{(2)} in turn by \(1\), \(p\), \(p^{2}\) \(\ldots\) \(p^{\varrho}\) and then add them, the terms \(A_{i}p^{i}\) appearing on both sides cancel, and we get the desired equation \Go{en-eq-395-1}{(1)}. To illustrate, let us expand the number \(216\) in powers of \(5\). We get the equations
\[\begin{aligned} 216&=1+5\cdot 43,\\ 43&=3+5\cdot 8,\\ 8&=3+5\cdot 1,\\ 1&=1. \end{aligned}\]
This gives the expansion
\[216=1+3\cdot 5+3\cdot 5^{2}+1\cdot 5^{3}.\]

This representation is by no means restricted to prime numbers; instead of the prime number \(p\) we could choose any other integer. \NFolio{HN08}{6}For a reason to be given later, however, we will use only expansions in prime powers in what follows.

We will call equation \Go{en-eq-395-1}{(1)}, which we have just found, \Sp{the representation of \(A\) for the domain of \(p\) or as a \(p\)-adic number}. For each number \(A\), then, there are as many different representations as there are prime numbers.

To simplify the notation in the investigations that follow, we will introduce a few more useful designations. Some of the coefficients \(a_{0}\), \(a_{1}\), \(\ldots\) may be zero. Let \(a_{\alpha}\) be the first nonvanishing coefficient, so that the expansion of \(A\) takes the form
\[A=a_{\alpha}p^{\alpha}+a_{\alpha+1}p^{\alpha+1}+\cdots+a_{\varrho}p^{\varrho}\]
or
\[A=p^{\alpha}(a_{\alpha}+a_{\alpha+1}p+\cdots+a_{\varrho}p^{\varrho-\alpha});\]
that is, \(A\) is divisible by precisely \(p^{\alpha}\) and by no higher power of \(p\). We express this fact by saying ``\Sp{\(A\) has order number \(\alpha\) with respect to \(p\)}.'' Thus every number of our domain has a definite order number \(\alpha\) with respect to a given prime number, and this can be a positive integer or zero.

A number
\[E=e_{0}+e_{1}p+e_{2}p^{2}+\cdots\]
is called \Sp{a unit for the domain of \(p\)} if it has order number zero with respect to \(p\), that is, if \(e_{0}>0\). A unit for the domain of \(p\) is thus any number not divisible by \(p\). Every other number \(A\) can be represented for the domain of \(p\) in one and only one way in the form
\[A=p^{\alpha}\cdot E,\]
that is, as the product of a unit and a power of \(p\) whose exponent equals the order number of \(A\). We will also call the highest power of \(p\) contained in a number \(A\) \Sp{the absolute value of \(A\) for the domain of \(p\)} and denote it by \(|A|=p^{\alpha}\).

If we take two numbers
\[A=p^{\alpha}E,\quad B=p^{\beta}E'\]
and form their product
\[AB=p^{\alpha+\beta}EE',\]
then, since the product of two units is obviously again a unit, we get the theorem:

The order number of a product of two or more factors is equal to the sum of the order numbers of its \NFolio{HN08}{7}factors. Or, equivalently, the absolute value of a product is equal to the product of the absolute values of its factors.

To make a \(p\)-adic number
\[A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots+a_{\varrho}p^{\varrho}\]
easier to write, I will use, by analogy with decimal fractions, the representation
\[\EqKey{en-eq-403-3}A=a_{0},a_{1}a_{2}\cdots a_{\varrho}\quad(p),\tag{3}\]
in which the coefficient \(a_{k}\) multiplying \(p^{k}\) is placed in the \(k\)th place after the comma. The appended \((p)\) is to indicate that the representation is for the domain of \(p\). Thus, for example, the equations
\[\begin{aligned} 216&=0,0011011&&(2)\\ &=0,0022&&(3)\\ &=1,331&&(5) \end{aligned}\]
stand for the following equations written out in full, respectively:
\[\begin{aligned} 216&=1\cdot 2^{3}+1\cdot 2^{4}+1\cdot 2^{6}+1\cdot 2^{7}\\ &=2\cdot 3^{3}+2\cdot 3^{4}\\ &=1+3\cdot 5+3\cdot 5^{2}+1\cdot 5^{3}. \end{aligned}\]
The abbreviated notation \Go{en-eq-403-3}{(3)} also lets us read off the order of a number at once, since it equals the number of zeros at the beginning.

\Head{\SecKey{B1-s3}\HeadMark{B1-h404}{§ 3. Approximate Values, Reduced and Unreduced Representations of Numbers. Addition and Multiplication}§ 3. Approximate Values, Reduced and Unreduced Representations of Numbers. Addition and Multiplication.}
In studying a number \(A\) for the domain of \(p\), we can usually disregard the higher powers of \(p\) that occur in it, that is, its later digits, just as for a number represented by a decimal fraction we need only a certain number of its initial digits. In other words, we make do with an approximate value accurate enough for the particular investigation. For this reason I also want to introduce \Sp{approximate values for the domain of \(p\)} in our investigation, and I define them as follows:

By the \(k\)th approximate value of the number
\[\EqKey{en-eq-406-1}A=a_{0},a_{1}a_{2}\cdots a_{k}a_{k+1}\cdots a_{\varrho}\tag{1}\]
I mean the number
\[A_{k}=a_{0},a_{1}a_{2}\cdots a_{k}=a_{0}+a_{1}p+a_{2}p^{2}+\cdots+a_{k}p^{k}\]
\NFolio{HN08}{8}that I get by dropping all the digits after \(a_{k}\). For example, we have
\[A_{0}=a_{0}\quad A_{1}=a_{0},a_{1}\quad A_{2}=a_{0},a_{1}a_{2},\cdots.\]
We thus get a well-defined sequence of numbers
\[A_{0}, A_{1}, A_{2}, \cdots A_{k}\cdots\]
that agree with \(A\) in the first, the first two, the first three, \(\ldots\) the first \((k+1)\) places, respectively, and for which in general
\[A_{k+1}=A_{k}+a_{k+1}p^{k+1}.\]
The number \(A\) itself also satisfies an equation:
\[A=A_{k}+p^{k+1}\bar{A}_{k};\]
that is, it is equal to its \(k\)th approximate value plus a number divisible by at least \(p^{k+1}\). The sequence of approximate values of \(A\) ends at the \(\varrho\)th. But if, as we plainly may, we append any number of zeros after \(a_{\varrho}\) in the representation \Go{en-eq-406-1}{(1)} of \(A\), then the number \(a_{0},a_{1}\ldots a_{\varrho}00\ldots\) has as many approximate values after \(A_{\varrho}\) as we please, though they all coincide with \(A_{\varrho}=A\).

Using the notion of approximate values, we define congruence between two numbers of our domain as follows:

Two numbers \(A\) and \(A'\) are said to be \Sp{congruent for the modulus} \(p^{k}\) if their \((k-1)\)st approximate values for the domain of \(p\), and hence all the earlier ones, agree. We express this relation as follows:
\[A\equiv A' \ModB{\mon{p^{k}}}.\]
If we write \(A\) and \(A'\) in the form
\[A=A_{k-1}+p^{k}\bar{A}_{k-1},\quad A'=A_{k-1}'+p^{k}\bar{A}_{k-1}',\]
the condition for congruence modulo \(p^{k}\) is thus
\[A_{k-1}=A_{k-1}',\]
and it follows at once that \(A-A'=p^{k}(\bar{A}_{k-1}-\bar{A}_{k-1}')\), giving the theorem:

Two numbers are congruent modulo \(p^{k}\) if and only if their difference is divisible by \(p^{k}\).

So far, in the representation
\[\EqKey{en-eq-410-2}A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots+a_{\varrho}p^{\varrho}\tag{2}\]
of a number for the domain of \(p\), we have assumed that its digits belong to the sequence \(0\), \(1\), \(\cdots\) \(p-1\), that is, that they are to be positive integers reduced modulo \(p\). We will sometimes set this restriction aside and also allow representations \NFolio{HN08}{9}\[\EqKey{en-eq-410-2a}A=\bar{a}_{0}+\bar{a}_{1}p+\bar{a}_{2}p^{2}+\cdots+\bar{a}_{\sigma}p^{\sigma}\tag{2a}\]
whose digits \(\bar{a}_{i}\) can be arbitrary positive integers. But we will distinguish such more general ``unreduced'' representations carefully from the uniquely determined ``reduced'' representation \Go{en-eq-406-1}{(1)}. It is very easy to convert such an unreduced representation \Go{en-eq-410-2a}{(2a)} of \(A\) into the reduced form \Go{en-eq-410-2}{(2)}. To do so I rewrite \Go{en-eq-410-2a}{(2a)} without changing its value, as follows:
\[\begin{aligned} A&=(\bar{a}_{0}-p\varepsilon_{1})+(\bar{a}_{1}+\varepsilon_{1}-p\varepsilon_{2})p+(\bar{a}_{2}+\varepsilon_{2}-p\varepsilon_{3})p^{2}+\cdots\\ &=a_{0}+a_{1}p+a_{2}p^{2}+\cdots. \end{aligned}\]
Now the numbers \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\) \(\ldots\) can be chosen in one and only one way so that the new coefficients \(a_{0}\), \(a_{1}\), \(a_{2}\), \(\ldots\) are reduced. We get the following linear equations to determine them:
\[\begin{aligned} \bar{a}_{0}&=a_{0}+p\varepsilon_{1},\\ \varepsilon_{1}+\bar{a}_{1}&=a_{1}+p\varepsilon_{2},\\ \varepsilon_{2}+\bar{a}_{2}&=a_{2}+p\varepsilon_{3},\\ \hdotsfor{2} \end{aligned}.\]
From the first equation \(a_{0}\) is uniquely determined as the least positive remainder on dividing \(\bar{a}_{0}\) by \(p\), and \(\varepsilon_{1}\), as the quotient of that division, is likewise uniquely determined. The second equation determines \(a_{1}\) and \(\varepsilon_{2}\) in the same way, and so on. These equations thus always give a uniquely determined solution, however many of them there may be. If we multiply the equations of the above system by \(1\), \(p\), \(p^{2}\) \(\ldots\), respectively, and add them, the terms multiplied by the numbers \(\varepsilon_{i}\) cancel on the two sides, and we get exactly the reduced representation we wanted.

If we also write the unreduced representation \Go{en-eq-410-2a}{(2a)} in the abbreviated form
\[A=\bar{a}_{0},\bar{a}_{1}\bar{a}_{2}\cdots\bar{a}_{\sigma},\]
it is converted to reduced form by going \Sp{from left to right} and replacing each digit \(\bar{a}_{i}\) by its least positive residue modulo \(p\), while increasing the next digit on the right, \(\bar{a}_{i+1}\), by \(\varepsilon_{i}\) if \(\varepsilon_{i}p\) was dropped from the preceding digit. For example, if
\[A=7,53086\quad(3),\]
we get the reduced form of \(A\) by applying the procedure just described, step by step, as follows:
\[\begin{aligned} A&=7,53086=1,73086=1,15086=1,12186=1,12128\\ &=1,121222\quad(3). \end{aligned}\]
\NFolio{HN08}{10}In this unreduced representation, and in the reduced one too if \(p\) is greater than \(10\), the coefficients of powers of \(p\) can include numbers such as \(10\), \(11\), \(\ldots\), for which we no longer have single symbols. In that case, in the abbreviated representation we separate the coefficients of the different powers by a somewhat larger space, so that there is no risk of misunderstanding here either, for example:
\[A=2,\ 13\ 15\ 7\ 2\ 3\ 8\ 16\quad(5).\]
Here too \(A\) is just as easy to convert to reduced form as before.

We have already seen that a number is unchanged when we replace two successive digits \((a_{i}, a_{i+1})\) by
\[(a_{i}+p, a_{i+1}-1).\]
So here, as in the ordinary representation of numbers, we can increase a digit by ``borrowing'' from its neighbor. The only difference is that here we borrow not from the neighbor to the left but from the one to the right. For example,
\[1,\ 3\ 0\ 0\ 4\ 1=1,\ 3\ 0\ 5\ 3\ 1=1,\ 3\ 5\ 4\ 3\ 1\quad(5).\]

The first two elementary operations, addition and multiplication, can be carried out without restriction in the domain of integers. If
\[A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots,\quad B=b_{0}+b_{1}p+b_{2}p^{2}+\cdots\]
are two integers, their sum and their product can be written down at once, though not in reduced form. We have
\[\begin{aligned} A+B&=(a_{0}+b_{0})+(a_{1}+b_{1})p+(a_{2}+b_{2})p^{2}+\cdots,\\ AB&=a_{0}b_{0}+(a_{0}b_{1}+a_{1}b_{0})p+(a_{0}b_{2}+a_{1}b_{1}+a_{2}b_{0})p^{2}+\cdots, \end{aligned}\]
and these representations are then to be converted to reduced form by the rule given above. If we do this first for the sum, we readily see that two numbers in this representation are added in exactly the same way as two decimal fractions, except that we start the addition not with the last digits but with the first ones, \(a_{0}\) and \(b_{0}\). And if one of the resulting digits is greater than \((p-1)\), it is not the digit to the left but the digit to the right that is increased by the corresponding number of units. The same applies word for word to multiplication for the domain of \(p\). The easiest way to see the procedure is in the following two examples, in which we take the prime number \(p\) to be \(5\): \NFolio{HN08}{11}\[\begin{array}{rlllllllll} & 2, & 3 & 1 & 0 & 2 & 1 & 1 & 4 & \\ + & 3, & 1_{1} & 4_{1} & 1_{1} & 2 & 0 & 2 & 1 & 3_{1} \\ \cline{2-10} & 0, & 0 & 1 & 2 & 4 & 1 & 3 & 0 & 4 \end{array}\quad(5).\]
For multiplication, the simplest procedure seems to be to write all the partial products down in unreduced form first, add them, and put the result into reduced form only at the end. To illustrate, we give the example
\[\begin{array}{rrrrrrrrr} & 1, & 3 & 2 & 4 & & & & \\ & 3, & 0 & 4 & 2 & & & & \\ \cline{2-5} & 3, & 9 & 6 & 12 & & & & \\ & & & 4 & 12 & 8 & 16 & & \\ & & & & 2 & 6 & 4 & 8 & \\ \cline{2-9} & 3, & 9 & 10 & 26 & 14 & 20 & 8 & \\ = & 3, & 4 & 1 & 3 & 4 & 3 & 2 & 2. \end{array}\quad(5).\]

Let \(A\) and \(B\) be two numbers, and let \(A_{k}\) and \(B_{k}\), for \(k=0\), \(1\), \(2\) \(\cdots\), denote their approximate values for the domain of \(p\). If we denote the \(k\)th approximate values of the sum and product of \(A\) and \(B\) by \((A+B)_{k}\) and \((AB)_{k}\), then for every power of \(p\), however high, the congruences
\[\begin{aligned} (A+B)_{k}&\equiv A_{k}+B_{k} \ModB{\mon{p^{k+1}}},\\ (AB)_{k}&\equiv A_{k}B_{k} \ModB{\mon{p^{k+1}}}. \end{aligned}\]
hold.

Thus we have the theorem:

The \(k\)th approximate value of the sum or product of two numbers is congruent, for the modulus \(p^{k+1}\), to the sum or product, respectively, of the \(k\)th approximate values of those numbers.

\noindent The proof follows at once from the equations
\[A=A_{k}+p^{k+1}\bar{A}_{k},\quad B=B_{k}+p^{k+1}\bar{B}_{k}\]
by addition and multiplication, respectively. Conversely, the sum \(A+B\) or the product \(AB\) of two numbers \(A\) and \(B\) is obviously uniquely determined as the number whose approximate values are congruent, for every power of \(p\) taken as modulus, however high, to the sum or product, respectively, of the corresponding approximate values of \(A\) and \(B\). With this definition, the sum and product of two numbers can be computed by means of their approximate values to as high an order as we please, using just the same shortened calculations as with ordinary decimal fractions. But the essential theoretical result is that those successive congruences determine \(A+B\) and \(AB\) uniquely. It is just this definition \NFolio{HN08}{12}that we will also use for the inverse operations, subtraction and division, when the domain of positive integers is too small to represent the results of those operations without going outside it.

\Head{\SecKey{B1-s4}\HeadMark{B1-h418}{§ 4. Subtraction. Extending the Domain of Integers by Introducing Numbers for the Domain of p, or General p-Adic Numbers}§ 4. Subtraction. Extending the Domain of Integers by Introducing Numbers for the Domain of \(p\), or General \(p\)-Adic Numbers.}
We have seen that the first two elementary operations, addition and multiplication, can be carried out without restriction in the domain of positive integers we have considered so far. The same is no longer true of the two inverse operations, subtraction and division, nor can it be; for the first of these two operations can be carried out without restriction only if we include the negative numbers, and the second only if we include fractions. These two classes of number-quantities are symbols for calculation, whose notation is at first arbitrary. The only requirement is that we introduce them in such a way that the fundamental laws for calculating with positive integers are preserved in the extended domain as well. We will define the negative numbers and fractions for the domain of \(p\) in a new way, better suited to the questions that arise here, and the resulting extension of the concept of number will prove its usefulness in all deeper investigations of arithmetic.

Suppose two integers are given:
\[A=a_{0},a_{1}a_{2}\cdots a_{\varrho},\quad B=b_{0},b_{1}b_{2}\cdots b_{\varrho}\quad(p).\]
We may assume that they have the same number of digits, since any number of zeros may be added on the right of each number. By their difference \(A-B\) we mean a number-quantity
\[C=c_{0},c_{1}c_{2}\cdots\quad(p)\]
that satisfies the equation
\[B+C=A\quad(p)\tag{1}\]
or the condition
\[\EqKey{en-eq-420-1a}(b_{0}+c_{0})+(b_{1}+c_{1})p+(b_{2}+c_{2})p^{2}+\cdots=a_{0}+a_{1}p+a_{2}p^{2}+\cdots.\tag{1a}\]
I must therefore determine the as yet unknown quantities \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) as numbers in the sequence \(0\), \(1\), \(\cdots\), \(p-1\), so that the number on the left-hand side of \Go{en-eq-420-1a}{(1a)}, once brought into reduced form, agrees with the number \(A\). To this end I write \(B+C\) in the form \NFolio{HN08}{13}\[\begin{gathered} (b_{0}+c_{0})+(b_{1}+c_{1})p+(b_{2}+c_{2})p^{2}+\cdots\\ =(b_{0}+c_{0}-p\varepsilon_{1})+(\varepsilon_{1}+b_{1}+c_{1}-p\varepsilon_{2})p+(\varepsilon_{2}+b_{2}+c_{2}-p\varepsilon_{3})p^{2}+\cdots, \end{gathered}\]
where \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\), \(\ldots\) are to be determined so that the corresponding coefficients become equal to \(a_{0}\), \(a_{1}\), \(a_{2}\), \(\ldots\), respectively. This gives the following equations for determining \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\):
\[\begin{aligned} b_{0}+c_{0}-p\varepsilon_{1}&=a_{0},\\ \varepsilon_{1}+b_{1}+c_{1}-p\varepsilon_{2}&=a_{1},\\ \varepsilon_{2}+b_{2}+c_{2}-p\varepsilon_{3}&=a_{2},\\ \vdots\quad&\quad\vdots \end{aligned}\tag{2}\]
or, if we solve them for the coefficients \(c_{i}\),
\[\EqKey{en-eq-420-2a}\begin{array}{llll} c_{0}&=a_{0}&-b_{0}&+p\varepsilon_{1},\\ c_{1}&=a_{1}&-b_{1}&+p\varepsilon_{2}-\varepsilon_{1},\\ c_{2}&=a_{2}&-b_{2}&+p\varepsilon_{3}-\varepsilon_{2},\\ \vdots&&&\vdots\\ c_{i-1}&=a_{i-1}&-b_{i-1}&+p\varepsilon_{i}-\varepsilon_{i-1},\\ \hdotsfor{4} \end{array}.\tag{2a}\]
These equations determine \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) in succession, each uniquely as a reduced number; they also determine \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\), \(\ldots\) uniquely, with \(\varepsilon_{i}\) equal to \(0\) or \(1\) according as \(a_{i-1}\) is not less than or is less than \((b_{i-1}+\varepsilon_{i-1})\).

The rule this gives for subtracting a number \(B=b_{0},b_{1}b_{2}\cdots b_{\varrho}\) from another, \(A=a_{0},a_{1}a_{2}\cdots a_{\varrho}\), thus agrees exactly with the rule for subtracting one decimal fraction from another. Only here again we must begin the operation with the first two digits on the left, that is, with \(a_{0}\) and \(b_{0}\), and if \(b_{0}>a_{0}\), borrow one unit from the next place, and so on. To show that I have borrowed one unit from a place, I put a dot before the corresponding number. To illustrate, I work through the following example, with \(p=5\):
\[\begin{array}{rrrrrrrrr} & 3, & .1 & .3 & .0 & .0 & .2 & .3 & .1 \\ - & 4, & 2 & 4 & 3 & 2 & 3 & 4 & 0 \\ \cline{2-9} & 4, & 3 & 3 & 1 & 2 & 3 & 3 & . \end{array}\quad(5).\]
If we choose a larger \(p\), say \(17\), two-digit numbers can again occur as digits in our representation. But this makes no difference here either, as long as we make it clear in the way we write them, as in the following example: \NFolio{HN08}{14}\[\begin{array}{rrrrrr} & 15, & .12 & .3 & .11 & 12 \\ - & 16, & 13 & 12 & 0 & 8 \\ \cline{2-6} & 16, & 15 & 7 & 10 & 4. \end{array}\quad(17).\]

Subtraction can always be carried out and always gives a uniquely determined result if the minuend \(A\) is greater than the subtrahend \(B\) in the ordinary sense of the word, or at least equal to it. If, on the other hand, \(A\) is less than \(B\), we cannot represent the result of the subtraction in the domain of positive integers as it stands; we must first extend it so that the result of the operation \(A-B\) has a meaning. The usual way to do this is to assign to each positive integer \(B\) a symbol \(B'=-B\), defined by the equation
\[B+B'=0,\]
and then show that in the extended domain every operation \(A-B\) can be carried out, since it leads to a uniquely determined number-quantity in that domain.

I too shall first extend the domain of positive integers so that every subtraction can be carried out. If
\[A=a_{0},a_{1}a_{2}\cdots a_{\varrho},\quad B=b_{0},b_{1}b_{2}\cdots b_{\varrho}\]
are given quite arbitrarily, and in both numbers we allow ourselves to fill the places after the \(\varrho\)th digits with zeros as far as we like, then solving the linear equations \Go{en-eq-420-2a}{(2a)} gives us a uniquely determined sequence of integers reduced modulo \(p\) that can be continued as far as we like:
\[\EqKey{en-eq-423-3}c_{0}, c_{1}, c_{2}, \cdots.\tag{3}\]
But if \(A<B\), this sequence does not terminate, just as representing rational fractions as decimal fractions leads in most cases to infinite series. For example, the rational fraction \(1/3\) is represented by the nonterminating decimal fraction \(0{.}333\ldots\).

\noindent If I break off the sequence \Go{en-eq-423-3}{(3)} at a certain term, say at \(c_{\sigma}\), and so consider only the integer formed by the first \((\sigma+1)\) digits,
\[C_{\sigma}=c_{0}+c_{1}p+c_{2}p^{2}+\cdots+c_{\sigma}p^{\sigma},\]
then this number does not, of course, satisfy the equation
\[A-B=C_{\sigma},\]
and so does not represent the difference \(A-B\) exactly. But the integer \(C_{\sigma}\) does satisfy the congruence
\[\EqKey{en-eq-424-4}A_{\sigma}-B_{\sigma}\equiv C_{\sigma} \ModB{\mon{p^{\sigma+1}}}\tag{4}\]
\NFolio{HN08}{15}for every value of \(\sigma\), however large. For if we multiply equations \Go{en-eq-420-2a}{(2a)} in turn by \(1\), \(p\), \(p^{2}\), \(\ldots\), \(p^{\sigma}\), add them, and drop the terms \(p^{i}\varepsilon_{i}\) that cancel, we get
\[C_{\sigma}=A_{\sigma}-B_{\sigma}+p^{\sigma+1}\varepsilon_{\sigma+1}.\tag{4a}\]
The difference between \((A_{\sigma}-B_{\sigma})\) and \(C_{\sigma}\) is thus indeed divisible by \(p^{\sigma+1}\). If \(\sigma>\varrho\), all the approximate values \(A_{\sigma}\) and \(B_{\sigma}\) are equal to \(A\) and \(B\), respectively, and for every power of \(p\), however high, congruence \Go{en-eq-424-4}{(4)} then becomes
\[\EqKey{en-eq-424-4b}C_{\sigma}\equiv A-B \ModB{\mon{p^{\sigma+1}}}.\tag{4b}\]

We will now extend the definition of approximate values given on p. 7 as follows: we define the uniquely determined sequence of positive integers
\[C_{0}=c_{0}\quad C_{1}=c_{0},c_{1}\quad C_{2}=c_{0},c_{1}c_{2}\cdots\quad C_{\sigma}=c_{0},c_{1}\cdots c_{\sigma},\cdots\]
as the zeroth, first, second, \(\ldots\) approximate values of a new, as yet unknown number-quantity \(C\). It then follows from \Go{en-eq-424-4b}{(4b)} that these approximate values \(C_{\sigma}\) are not equal to \(A-B\), but for sufficiently large \(\sigma\) they are congruent to \(A-B\) for any power of \(p\) as modulus, however high.

The new number-quantities \(C\) introduced here are very much like the irrational numbers of elementary arithmetic. There, for example, we cannot represent the number \(\pi\) exactly by a decimal fraction; but we do know a procedure that lets us determine all the approximate values of \(\pi\) uniquely and so calculate \(\pi\) to any desired accuracy. On the strength of this property we take the number \(\pi\) to be determined and define it as the limit of its approximate values.

It is natural, then, to extend the concept of number here too to the infinite sequence of well-defined digits
\[C=c_{0},c_{1}c_{2}\cdots\quad(p)\]
and, even when \(A<B\), to define the difference \(A-B\) by the symbol for calculation
\[C=c_{0},c_{1}c_{2}\cdots\quad(p),\]
whose digits can be calculated from equations \Go{en-eq-420-2a}{(2a)} as far as we like. The only difference between the two cases \(A\geqq B\) and \(A<B\) is then that in the first all digits from \(c_{\varrho}\) onward are zero, while in the second the sequence of nonzero digits goes on forever.

\NFolio{HN08}{16}This very first problem thus leads us to extend the domain of positive integers by the following definition of more general number-quantities:

By \Sp{a number-quantity for the domain of \(p\)}, or \Sp{a \(p\)-adic number}, I mean any series
\[c_{0}+c_{1}p+c_{2}p^{2}+c_{3}p^{3}+\cdots\]
with coefficients reduced modulo \(p\), whether it terminates or not, provided there is a rule by which its digits or coefficients can be calculated as far as we could wish\Fn{The following consideration also leads us to the same extension of our domain. Starting from the basic element \(p\), we get from it by the elementary operations of multiplication the sequence of elements
\[1, p, p^{2}, \ldots,\]
which can be extended as far as we like. These elements can be transformed into one another, since in general \(p\cdot p^{i}=p^{i+1}\). \NPar A number-quantity \(C\) is now to be called well defined if we can say how many times each element \(p^{i}\) occurs in \(C\). If in general the element \(p^{i}\) occurs \(c_{i}\) times in \(C\), then \(C\) is to be defined by the series
\[C=c_{0}+c_{1}p+c_{2}p^{2}+\cdots+c_{i}p^{i}+\cdots.\]
If, from some element \(p^{n}\) onward, \(C\) contains none of the elements that follow, then \(C\) is a positive integer; if not, \(C\) belongs to the extended domain, whose properties we will examine more closely in the next chapter.}.

In this extended domain of \(p\)-adic numbers every subtraction leads to a uniquely determined result. But I will show in a moment that every quotient \(\frac{A}{B}\), too, is equal to a single number-quantity of this extended domain. If we now decide to give these number-quantities from the outset the same rights of citizenship as positive integers, or terminating series, then the deepest questions of arithmetic can be answered very simply, just as simply as the corresponding questions in the theory of functions.

\selectlanguage{english}\frenchspacing
\UnitStart{B2}{CHAPTER 2}{The numbers of the field K(p)}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~17--46}
\PaperTitle{\NFolio{HN08}{17}Chapter Two.\NL The Numbers of the Field \(K(p)\) and the Elementary Operations of Arithmetic.}
\Head{\SecKey{B2-s1}\HeadMark{B2-h431}{§ 1. General p-Adic Numbers. Their Magnitude. The Approximate Values of These Numbers. Reduced and Unreduced p-Adic Numbers. Definition of Equality for Reduced and Unreduced Numbers}§ 1. General \(p\)-Adic Numbers. Their Magnitude. The Approximate Values of These Numbers. Reduced and Unreduced \(p\)-Adic Numbers. Definition of Equality for Reduced and Unreduced Numbers.}
We saw that the requirement that subtraction be possible without restriction necessarily leads us to extend the domain of numbers for the domain of \(p\): every finite or infinite series with integer coefficients reduced modulo \(p\),
\[C=c_{0}+c_{1}p+c_{2}p^{2}+\cdots+c_{k}p^{k}+\cdots=\sum_{0}^{\infty} c_{i}p^{i},\tag{1}\]
is now defined as a number-quantity for the domain of \(p\), or as a \(p\)-adic number, provided we have a rule for calculating its coefficients as far as we could wish. We will write such a number, too, in the abbreviated form
\[\EqKey{en-eq-432-1a}C=c_{0},c_{1}c_{2}\cdots c_{k}\cdots,\tag{1a}\]
which differs from the one given on p. 7 only in that here the sequence of digits \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) does not in general terminate. A number of the form \Go{en-eq-432-1a}{(1a)} is to be understood only as a symbol, as a way of collecting the infinitely many digits \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) formed according to a rule, a symbol we calculate with by certain simple laws to be given in a moment. If the sequence of digits terminates, the \(p\)-adic number \(C\) represents a uniquely determined positive integer.

The only objection that might be raised to this extension of the rights of citizenship for numbers is that an infinite series of this kind, if summed in the ordinary way, would give an infinite sum. But this happens \NFolio{HN08}{18}only if we hold to the ordinary definition of magnitude. Today, however, we are far from taking the measure or magnitude of a number or of a geometric figure to be something given by nature and by necessity. We take the magnitude of a figure or a number, rather, to be a function of the elements that determine it. We are entirely free to specify this function, and in choosing it we let ourselves be guided only by what is useful. Thus, for example, the magnitude or absolute value of a complex number \(x+yi\) is defined as the expression \(+\sqrt{x^{2}+y^{2}}\). There is no intrinsic reason for this in the nature of magnitude itself, and to begin with we might just as well think of defining some other expression as the magnitude, say \(\sqrt{\lambda x^{2}+\mu y^{2}}\), where \(\lambda\) and \(\mu\) are positive constants. The justification and grounds for the ordinary definition of the magnitude of a complex number lie in its usefulness for analytic investigations and, above all, in the simple and intuitive geometric interpretation Gauss gave it. We may also recall the definitions of magnitude in non-Euclidean geometries, which are often very different from the ordinary definition and whose choice, again, is justified only by the simplicity and clarity they bring.

To find a practical definition of magnitude for the \(p\)-adic numbers, we again take our bearings first from the corresponding questions in the theory of functions and set ourselves the task of giving a suitable definition of magnitude for functions represented by power series. Suppose we are given, in the neighborhood of a point \(z=a\), two function elements
\[\begin{aligned} f(z)&=a_{\varrho}(z-a)^{\varrho}+a_{\varrho+1}(z-a)^{\varrho+1}+\cdots,\\ g(z)&=b_{\sigma}(z-a)^{\sigma}+b_{\sigma+1}(z-a)^{\sigma+1}+\cdots \end{aligned}\]
whose order numbers at the point \(z=a\) are \(\varrho\) and \(\sigma\), respectively. If we consider these functions in a sufficiently small neighborhood of the point \(z=a\), the first term outweighs the sum of all the others in magnitude, and the larger the first term is for sufficiently small values of \((z-a)\), the larger the function. If we compare two functions in magnitude at the point \(z=a\), forming their quotient shows that the one with the smaller order number is the larger. This gives us a sound and useful ordering of the functions by magnitude, if we also call two functions equal in magnitude when their order numbers agree. This comparison holds, \NFolio{HN08}{19}however, only in the neighborhood of the point \(z=a\); for when we pass to another point \(z=b\), we get different order numbers for \(f(z)\) and \(g(z)\), and with that the relative magnitudes of these functions at the point \(z=b\) change. Thus, for each individual point we get a useful way to specify magnitude by taking the negative of the order number as the measure.

We will keep to this same idea in defining magnitude in the domain of the prime \(p\). Suppose we are given two \(p\)-adic numbers:
\[\begin{aligned} C&=c_{\varrho}p^{\varrho}+c_{\varrho+1}p^{\varrho+1}+\cdots=0,\mathrm{oo}\cdots c_{\varrho}c_{\varrho+1}\cdots,\\ D&=d_{\sigma}p^{\sigma}+d_{\sigma+1}p^{\sigma+1}+\cdots=0,\mathrm{oo}\cdots d_{\sigma}d_{\sigma+1}\cdots. \end{aligned}\]
We will describe the one whose order number is smaller \Sp{as the larger for the domain of \(p\)}, while number-quantities with the same order number are taken to be equal in magnitude or equivalent. Thus, of two \(p\)-adic numbers \(C\) and \(D\), the smaller is the one with more zeros after the comma. \(C\) and \(D\) are equivalent if they both have the same number of zeros after the comma. We will keep to this definition for the time being. Only later, when we free our investigation from the restriction to the domain of a single prime and study the same number-quantity \(C\) for the domain of different primes \(p\) or \(q\), etc., shall we introduce in place of the order number \(\varrho\) a multiple \(\varrho\cdot c\) of it, in which the factor \(c\), however, depends only on \(p\). As long as we study different numbers for the domain of the same prime \(p\), this factor \(c\) does not change and therefore does not matter; hence all the results about order numbers that we give here will remain valid later as well. The magnitude of each of our numbers, then, whether the series of its coefficients terminates or goes on forever, is now characterized by a positive integer or by zero, and it is this very definition that will prove particularly practical for our purposes later on.

Having thus answered the objections to introducing the \(p\)-adic numbers, we will start at once from the domain of all the number-quantities so defined, define the elementary operations of arithmetic according to a general principle, and then show that in the extended domain, to begin with, all four elementary operations of arithmetic can be carried out without restriction.

Let
\[A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots=a_{0},a_{1}a_{2}\cdots\quad(p)\]
\NFolio{HN08}{20}be a \(p\)-adic number; here too we introduce the notion of its approximate values. The integers that result from dropping the later digits of \(A\), the positive integers
\[A_{0}=a_{0},\quad A_{1}=a_{0},a_{1}=a_{0}+a_{1}p,\quad A_{2}=a_{0},a_{1}a_{2}=a_{0}+a_{1}p+a_{2}p^{2},\cdots,\]
are again to be called the zeroth, first, second, \(\ldots\) approximate values of \(A\) for the domain of \(p\). These approximate values form a well-defined sequence of positive integers for which in general
\[A_{k}=A_{k-1}+a_{k}p^{k}\]
and so
\[A_{k}\equiv A_{k-1} \ModB{\mon{p^{k}}}.\]
The only difference from the simpler case of positive integers considered on p. 8 is that here, in the infinite sequence
\[A_{0}, A_{1}, A_{2}, \ldots\]
of approximate values of \(A\), the integers do not in general all have the same value from a certain one onward. This is exactly how it is with ordinary irrational numbers, for example with the approximate values \(3\), \(3{.}1\), \(3{.}14\), \(3{.}141\), \(\ldots\) of the number \(\pi\).

Two \(p\)-adic numbers
\[A=a_{0},a_{1}a_{2}a_{3}\cdots,\quad A'=a_{0}',a_{1}'a_{2}'a_{3}'\cdots\quad(p)\]
are again called \Sp{congruent for the modulus} \(p^{k+1}\) if their \(k\)th approximate values \(A_{k}\) and \(A_{k}'\) still agree, or, what amounts to the same thing, if their first \((k+1)\) digits \(a_{0}\), \(a_{1}\), \(\ldots\), \(a_{k}\) and \(a_{0}'\), \(a_{1}'\), \(\cdots\), \(a_{k}'\) are equal in corresponding places.

Two number-quantities \(A\) and \(A'\) in our domain are further to be called \Sp{equal} if they are congruent to each other for every power of \(p\) as modulus, however high. If two such quantities are then equal to one and the same third quantity, they are equal to each other. Two numbers \(A\) and \(A'\) are equal if and only if \(a_{k}=a_{k}'\) always holds for every value of \(k\), however large, that is, if every two corresponding digits are equal. For if \(a_{k}\) and \(a_{k}'\) were the first digits to differ, we would indeed have \(A_{0}=A_{0}'\), \(\cdots\), \(A_{k-1}=A_{k-1}'\), but \(A_{k}\gtrless A_{k}'\). Thus even the congruence
\[A\equiv A' \ModB{\mon{p^{k+1}}}\]
would fail, and the same is true a fortiori for every higher power of \(p\) as modulus.

A \(p\)-adic number \(A\) is determined to any desired accuracy by its approximate values; for the difference \(A-A_{k}\) is divisible by \(p^{k+1}\) and therefore, by our definition of magnitude, becomes \NFolio{HN08}{21}smaller the larger I choose \(k\). Since we must call a quantity whose order number is infinitely large infinitely small, we are being consistent if we define the number \(A\) as the limit of its approximate values and thus set
\[A=\lim_{k=\infty} A_{k}\quad(p).\]
For this definition accords exactly with the notion of equality introduced above. We can give this limiting process other forms as well, by writing, for example,
\[A=A_{0}+(A_{1}-A_{0})+(A_{2}-A_{1})+\cdots+(A_{k}-A_{k-1})+\cdots\quad(p).\]
If we break off this series at the \((k+1)\)st term, exactly \(A_{k}\) is left, so this series really does represent the number \(A\).

If the first \(\alpha\) coefficients in the expansion of \(A\) are zero, so that
\[A=a_{\alpha}p^{\alpha}+a_{\alpha+1}p^{\alpha+1}+\cdots,\]
I say that \Sp{\(A\) has order number \(\alpha\) for the domain of \(p\)}.

A number \(E\) whose order number is zero, so that in its expansion
\[E=e_{0}+e_{1}p+e_{2}p^{2}+\cdots\]
the first coefficient \(e_{0}\) is not zero, is again called \Sp{a unit for the domain of \(p\)}.

Here too we will set aside the restriction that the coefficients \(a_{0}\), \(a_{1}\), \(a_{2}\), \(\ldots\) must be numbers reduced modulo \(p\), and also call series of the form
\[\bar{A}=\bar{a}_{0}+\bar{a}_{1}p+\bar{a}_{2}p^{2}+\cdots\]
\(p\)-adic numbers when their coefficients \(\bar{a}\) are not numbers reduced modulo \(p\) but arbitrary positive integers.

The positive integers
\[\bar{A}_{0}=\bar{a}_{0},\quad\bar{A}_{1}=\bar{a}_{0},\bar{a}_{1},\quad\bar{A}_{2}=\bar{a}_{0},\bar{a}_{1}\bar{a}_{2},\cdots\]
are again to be called the zeroth, first, second, \(\ldots\) approximate values of \(\bar{A}\) for the domain of \(p\). These approximate values are well defined and uniquely determined for each unreduced representation. For them too we have the equation
\[\bar{A}_{k}=\bar{A}_{k-1}+\bar{a}_{k}p^{k}\]
or the equivalent congruence
\[\bar{A}_{k}\equiv\bar{A}_{k-1} \ModB{\mon{p^{k}}}.\]
\NFolio{HN08}{22}The number \(\bar{A}\), too, is determined to any given accuracy by the sequence of its approximate values, and we can therefore define it by the equation
\[\bar{A}=\lim_{k=\infty}\bar{A}_{k}\quad(p).\]
Two reduced or unreduced numbers are called \Sp{congruent for the modulus} \(p^{k+1}\) if their \(k\)th approximate values are congruent for this modulus; they are called \Sp{equal for the domain of \(p\)} if they are congruent for every power of \(p\) as modulus, however high. If two such numbers are equal to a third, they are equal to each other.

It is easy to see that in general all the theorems and definitions stated so far remain valid for unreduced representations too. But it is only the following theorem that puts calculation with unreduced numbers on a firm footing:

Every unreduced \(p\)-adic number
\[\bar{A}=\bar{a}_{0},\bar{a}_{1}\bar{a}_{2}\cdots\quad(p)\]
is equal to one and only one reduced number:
\[A=a_{0},a_{1}a_{2}\cdots\quad(p).\]

We show by the following procedure that there is \Sp{one} such reduced number to which \(\bar{A}\) is equal. In the successive equations
\[\EqKey{en-eq-447-2}\begin{aligned} \bar{a}_{0}&=a_{0}+p\varepsilon_{1},\\ \varepsilon_{1}+\bar{a}_{1}&=a_{1}+p\varepsilon_{2},\\ \vdots\quad&\quad\vdots\\ \varepsilon_{k}+\bar{a}_{k}&=a_{k}+p\varepsilon_{k+1}\\ \vdots\quad&\quad\vdots \end{aligned}\tag{2}\]
determine the quantities \(a_{0}\), \(a_{1}\), \(\ldots\), \(a_{k}\), \(\ldots\) as numbers in the sequence \(0\), \(1\), \(\cdots\), \(p-1\). This defines them uniquely, and the \(\varepsilon\) are uniquely determined as well. If we multiply these equations respectively by \(1\), \(p\), \(\ldots\), \(p^{k}\), \(\ldots\) and add them, then, if we go as far as the \((k+1)\)st equation, the terms involving \(\varepsilon\) cancel on the two sides except for the term \(p^{k+1}\varepsilon_{k+1}\), and we get the equation
\[\bar{a}_{0}+\bar{a}_{1}p+\cdots+\bar{a}_{k}p^{k}=a_{0}+a_{1}p+\cdots+a_{k}p^{k}+\varepsilon_{k+1}p^{k+1},\]
and with it the representation we were looking for, since we can choose \(k\) as large as we like. This number \(a_{0},a_{1}a_{2}\ldots\) is also uniquely determined. For if the same number \(\bar{A}\) were equal to two reduced numbers, they would have to be equal to each other, and that is possible only if all their digits agree in corresponding places, that is, if they are identical. This immediately gives us one more theorem:

\NFolio{HN08}{23}Two unreduced numbers are equal if and only if their corresponding reduced numbers are identical.

\noindent The practical method for bringing a number \(\bar{A}\) into reduced form is exactly the one given on p. 9 for terminating series; the only difference is that here the transformation, starting at \(a_{0}\) and going from left to right, is to be continued as far as the particular investigation requires. Thus, for example, an easy calculation shows that the following equation is correct:
\[1,\ 2\ 3\ 4\ 5\ 6\ 7\ 8\ 9\ 10\ 11\ 12\cdots=1,\ 2\ 0\ 2\ 0\ 2\ 0\ 2\ 0\ 2\ 0\ 2\ 0\cdots\quad(3).\]
As a second, particularly important example, I give the representation of zero for the domain of \(p\). The number
\[O=p,(p-1)(p-1)(p-1)\cdots\quad(p)\]
is in fact equal to zero, since it equals the series
\[O=p+p(p-1)+p^{2}(p-1)+\cdots,\]
whose approximate values \(O_{k}=p^{k+1}\), as \(k\) increases, are divisible by any power of \(p\), however high, and so are congruent to those of the reduced number \(0=0,000\cdots\). This example shows that with an unreduced number we must not be misled by the magnitude of the coefficients; we must first bring it into reduced form before examining its magnitude. Likewise the series
\[O=0,00\cdots 0p(p-1)\cdots=p^{r}\cdot p+p^{r+1}(p-1)+\cdots\]
is equal to zero, since its approximate values are \(O_{r+k}=p^{r+k+1}\) and so agree with those of the preceding series. In general, a number
\[O=\mathrm{o}_{0},\mathrm{o}_{1}\mathrm{o}_{2}\mathrm{o}_{3}\cdots\quad(p)\]
represents zero if and only if all the coefficients of the corresponding reduced number vanish, that is, if the equations
\[\begin{array}{lll} &\mathrm{o}_{0}&=p\varepsilon_{1},\\ \varepsilon_{1}&+\mathrm{o}_{1}&=p\varepsilon_{2},\\ \vdots&&\vdots\\ \varepsilon_{k-1}&+\mathrm{o}_{k-1}&=p\varepsilon_{k},\\ \hdotsfor{3} \end{array}\]
hold for all indices \(k\).

Thus, for example, the number
\[O=p,(2p-1)(3p-2)(4p-3)(5p-4)\cdots\quad(p)\]
is equal to zero, and the same holds for the number
\[p^{2},(2p^{2}-2p)(3p^{2}-4p+1)(4p^{2}-6p+2)(5p^{2}-8p+3)\cdots,\]
as an easy calculation shows.

\NFolio{HN08}{24}Finally, I extend the notion of unreduced \(p\)-adic numbers by admitting as \(p\)-adic numbers series of the form
\[\EqKey{en-eq-451-3}\bar{a}_{0}+\bar{a}_{1}p+\cdots\tag{3}\]
whose coefficients \(\bar{a}_{i}\) are only \Sp{numbers integral modulo \(p\)}, namely positive or negative rational fractions whose denominators in reduced form are not divisible by \(p\). The theorems stated above hold for them too, in particular the main result that every unreduced \(p\)-adic number is equal to a single reduced one. For, as is well known, every number integral modulo \(p\), \(\bar{a}=\frac{a}{b}\), can likewise be written in a single way in the form \(\bar{a}=a+p\varepsilon\), where \(a\) is one of the numbers in the sequence \(0\), \(1\), \(\ldots\), \(p-1\), and \(\varepsilon=\frac{a'}{b'}\) is again a number integral modulo \(p\). The reduction procedure \Go{en-eq-447-2}{(2)} therefore applies to every series \Go{en-eq-451-3}{(3)} as well and gives a uniquely determined reduced number.

\Head{\SecKey{B2-s2}\HeadMark{B2-h452}{§ 2. Addition, Subtraction, and Multiplication of p-Adic Numbers. Corollaries}§ 2. Addition, Subtraction, and Multiplication of \(p\)-Adic Numbers. Corollaries.}
Using the definition of equality of two \(p\)-adic numbers given on p. 22, we can now easily define the sum, difference, product, and quotient of such numbers and show that the result of each of these operations is again a uniquely determined \(p\)-adic number.

If
\[A=a_{0},a_{1}a_{2}\cdots,\quad B=b_{0},b_{1}b_{2}\cdots\quad(p)\]
are two numbers of our domain, then by our definition of equality
\[C=A+B,\quad D=A-B\]
if, for every power of \(p\) as modulus, however high,
\[\EqKey{en-eq-454-1}C_{i}\equiv A_{i}+B_{i},\quad D_{i}\equiv A_{i}-B_{i} \ModB{\mon{p^{i+1}}}.\tag{1}\]
The numbers \(C\) and \(D\) are thus uniquely determined, at first in unreduced form, by the equations
\[\EqKey{en-eq-454-2}\begin{aligned} C&=A+B=(a_{0}+b_{0})+p(a_{1}+b_{1})+\cdots,\\ D&=A-B=(a_{0}-b_{0})+p(a_{1}-b_{1})+\cdots \end{aligned},\tag{2}\]
for they obviously satisfy the congruences \Go{en-eq-454-1}{(1)} for every power \(p^{k}\) of \(p\) as modulus, however high. We can bring these numbers \Go{en-eq-454-2}{(2)} into reduced form by the rule given on p. 9, by replacing them with the equal numbers
\[\begin{aligned} C&=A+B=(a_{0}+b_{0}-p\varepsilon_{1})+p(a_{1}+\varepsilon_{1}+b_{1}-p\varepsilon_{2})+\cdots,\\ D&=A-B=(a_{0}-b_{0}+p\varepsilon_{1}')+p(a_{1}-\varepsilon_{1}'-b_{1}+p\varepsilon_{2}')+\cdots \end{aligned}\tag{2a}\]
\NFolio{HN08}{25}and choosing the integers \(\varepsilon_{i}\) and \(\varepsilon_{i}'\), which are still arbitrary, so that the resulting coefficients of \(1\), \(p\), \(p^{2}\), \(\ldots\) are numbers reduced modulo \(p\). This can always be done in a single way.

The definitions of sum and difference can also be expressed by the following equations:
\[A\pm B=\lim_{k=\infty}(A_{k}\pm B_{k}).\tag{3}\]
They show clearly that to form the sum and difference of two numbers, we need only apply the earlier rules for calculating with positive integers. The following example shows this as well:
\[\begin{array}{rl} & 2,\overline{1314}1314\ldots \\ + & 3,\overline{3130}3130\ldots \\ \cline{2-2} & 0,00000000\ldots, \end{array}\quad(5),\]
where the bar over the first four digits indicates that each summand has a period of four terms. The sum of the two numbers is therefore equal to zero. Thus, if we denote one by \(A\) and the other by \(A'\), we have the equation
\[A+A'=0\quad(5),\]
that is, \(A'\) is equal to \(-A\).

The following example illustrates subtraction:
\[\begin{array}{rl} & 0,\overline{012}012012012012\ldots \\ - & 0,\overline{2102}21022102210\ldots \\ \cline{2-2} & 0,\overline{121110022100}121\ldots; \end{array}\quad(3).\]
Notice in passing that in this case the difference also becomes periodic, and that its period contains \(3\cdot 4=12\) digits. We cannot carry out subtraction directly in this way if the minuend has fewer digits than the subtrahend. In this case we have to add to the minuend the number
\[0,00\ldots 0p(p-1)(p-1)\cdots\quad(p),\]
which, as we noted on p. 23, is equal to zero. We choose the number of digits \(0\) from the outset so that the digit \(p\) comes at exactly the place from which we would have to borrow one unit in the minuend when it has only zeros left. This gives us the later digits at once in reduced form, without any further transformation. Thus, for example, we get: \NFolio{HN08}{26}\[\begin{array}{rrrrrrrrrrrrrrrrrl} & & & & & & & & & & & & 5 & 4 & 4 & \ldots & & \\ & 2, & 3 & 1 & .2 & .4 & .0 & .0 & .1 & 0 & 0 & 0 & 0 & 0 & 0 & \ldots & & \\ - & 1, & 2 & 3 & 4 & 4 & 4 & 3 & 0 & 0 & 0 & \overline{3} & \overline{4} & 3 & 4 & \ldots & & \\ \cline{2-18} & 1, & 1 & 3 & 2 & 4 & 0 & 1 & 0 & 0 & 0 & 2 & 0 & \overline{1} & \overline{0} & \overline{1} & \overline{0} & \ldots. \end{array}\quad(5).\]

A \(p\)-adic number \(C\) is equal to the product of two other numbers \(A\) and \(B\) if, for every power of \(p\) as modulus, however high,
\[\EqKey{en-eq-457-4}C_{k}\equiv A_{k}B_{k} \ModB{\mon{p^{k+1}}}.\tag{4}\]
It follows at once that there is one and only one number \(C\) for which the equation
\[C=AB=(a_{0}+a_{1}p+a_{2}p^{2}+\cdots)(b_{0}+b_{1}p+b_{2}p^{2}+\cdots)\]
holds, and that it is the number
\[\begin{aligned} C=a_{0}b_{0}&+(a_{0}b_{1}+a_{1}b_{0})p+(a_{0}b_{2}+a_{1}b_{1}+a_{2}b_{0})p^{2}+\cdots\\ &+(a_{0}b_{k}+a_{1}b_{k-1}+\cdots+a_{k}b_{0})p^{k}+\cdots \end{aligned},\tag{4a}\]
which then need only be brought into reduced form. For if we form the approximate values
\[C_{k}\text{ and }A_{k}B_{k}\]
and drop from the product on the right all powers of \(p\) whose exponents are greater than \(k\), we do indeed get the congruence \Go{en-eq-457-4}{(4)} above, and with it the proof of our theorem. We can also write the equation defining the product in terms of the approximate values in the form
\[AB=\lim_{k=\infty}(A_{k}B_{k})\quad(p).\]
Thus the multiplication of two infinite series \(A\) and \(B\), too, is to be carried out exactly by the rule given on p. 10 for multiplying two integers. If we want the product \(C\) only as far as the approximate value \(C_{k}\), we break off the multiplication at the \(k\)th place, just as in abbreviated multiplication of decimal fractions. Here, though, the calculation is even simpler, because there is no need to estimate the \((k+1)\)st place. We will calculate the following product exactly up to the \(10\)th place: \NFolio{HN08}{27}\[\begin{array}{rrrrrrrrrrrl} 0, & \overline{1} & \overline{2} & \overline{3} & 1 & 2 & 3 & 1 & 2 & 3 & 1 & \ldots \\ 0, & 0 & 0 & \overline{2} & \overline{1} & 2 & 1 & 2 & 1 & 2 & 1 & \ldots \\ \hline 0, & 0 & 0 & 0 & 2 & 4 & 6 & 2 & 4 & 6 & 2 & \\ & & & & & 1 & 2 & 3 & 1 & 2 & 3 & \\ & & & & & & 2 & 4 & 6 & 2 & 4 & \\ & & & & & & & 1 & 2 & 3 & 1 & \\ & & & & & & & & 2 & 4 & 6 & \\ & & & & & & & & & 1 & 2 & \\ & & & & & & & & & & 2 & \\ & & & & & & 1 & 2 & 2 & 3 & 4 & \\ \hline 0, & 0 & 0 & 0 & 2 & 0 & 1 & 2 & 2 & 1 & 4 & \ldots. \end{array}\quad(5)\]

We can draw a few more conclusions from the results we have derived so far. First it is clear that the elementary operations we have defined obey the commutative and associative laws of addition and multiplication, as well as the distributive law relating addition and multiplication. That is, the following equations hold:
\[\begin{gathered} A+B=B+A,\quad A+(B+C)=(A+B)+C,\\ AB=BA,\quad A(BC)=(AB)C,\\ A(B+C)=AB+AC. \end{gathered}\]
We also see at once that the three fundamental theorems still hold:

Adding equals to equals gives equals.

Subtracting equals from equals gives equals.

Multiplying equals by equals gives equals.

Corollary 1. Every \(p\)-adic number can be written in a single way in the form
\[A=p^{\alpha}E,\]
where \(\alpha\) is the order number of \(A\) and \(E\) is a unit. For by the definition of the product we have
\[A=a_{\alpha}p^{\alpha}+a_{\alpha+1}p^{\alpha+1}+\cdots=p^{\alpha}(a_{\alpha}+a_{\alpha+1}p+\cdots),\]
where the second factor really is a unit. Here too the power \(p^{\alpha}\) is to be called \Sp{the absolute value of \(A\)} and denoted by \(|A|\).

Corollary 2. The product of two units is again a unit.

For it follows at once from the equation
\[EE'=(e_{0}+e_{1}p+\cdots)(e_{0}'+e_{1}'p+\cdots)=e_{0}e_{0}'+(e_{0}e_{1}'+e_{1}e_{0}')p+\cdots\]
that the initial term \(e_{0}e_{0}'\) of \(EE'\) cannot be divisible by \(p\) if the same is true of the initial terms of \(E\) and \(E'\).

\NFolio{HN08}{28}Corollary 3. The order number of a product is always equal to the sum of the order numbers of its factors.

For if
\[A=p^{\alpha}E,\quad B=p^{\beta}E',\]
then we do indeed have
\[AB=p^{\alpha+\beta}EE'=p^{\alpha+\beta}\overline{E},\]
where \(\overline{E}\) is again a unit.

Corollary 4. The product of two or more numbers is equal to zero if and only if at least one of the factors is zero.

For if, for example, neither factor in the product \(AB\) is zero, so that \(A=p^{\alpha}E\) and \(B=p^{\beta}E'\), their product is equal to \(p^{\alpha+\beta}\overline{E}\) and is therefore certainly not zero.

Corollary 5. Every number in our domain can be represented as the sum of a positive integer and a number arbitrarily small for the domain of \(p\).

For if \(A\) is an arbitrary \(p\)-adic number and \(A_{k}\) its \(k\)th approximate value, then for every value of \(k\), however large, we have
\[\begin{aligned} A&=A_{k}+p^{k+1}(a_{k+1}+a_{k+2}p+\cdots)\\ &=A_{k}+\bar{A}_{k} \end{aligned},\]
and \(\bar{A}_{k}\) has order at least \((k+1)\), so it can indeed be made arbitrarily small by increasing \(k\).

If \(n\) is an arbitrary composite integer, we could also represent any positive integer \(A\) in the \(n\)-adic number system, that is, in the form
\[A=a_{0}+a_{1}n+a_{2}n^{2}+\cdots+a_{k}n^{k}=a_{0},a_{1}a_{2}\cdots a_{k}\quad(n),\]
and then extend the domain by adjoining the nonterminating \(n\)-adic numbers
\[B=b_{0}+b_{1}n+\cdots+b_{k}n^{k}+\cdots=b_{0},b_{1}\cdots b_{k}\cdots\quad(n).\]
If we then defined equality of two such numbers, and on that basis the elementary operations of arithmetic, so that they remained valid for terminating series, we would likewise arrive at a perfectly consistent arithmetic, but one in which the fundamental theorem just proved as Corollary 4 need not hold. Thus, for example, for the base number ten the product of the two numbers
\[A=5,213023\cdots\text{ and }B=2,110100\cdots\]
is equal to zero, as the following simple calculation shows: \NFolio{HN08}{29}\[\begin{array}{rrrrrrrl} 5, & 2 & 1 & 3 & 0 & 2 & 3 & \ldots \\ 2, & 1 & 1 & 0 & 1 & 0 & 0 & \ldots \\ \hline 10, & 4 & 2 & 6 & 0 & 4 & 6 & \ldots \\ & 5 & 2 & 1 & 3 & 0 & 2 & \ldots \\ & & 5 & 2 & 1 & 3 & 0 & \ldots \\ & & & & 5 & 2 & 1 & \ldots \\ \hline 0, & 0 & 0 & 0 & 0 & 0 & 0 & \ldots. \end{array}\]
The reason for this curious fact is this: of the two numbers
\[\begin{aligned} A&=5,213023\cdots=5+2\cdot 10+1\cdot 10^{2}+\cdots,\\ B&=2,110100\cdots=2+1\cdot 10+1\cdot 10^{2}+\cdots \end{aligned},\]
the first, considered as an unreduced pentadic number, is equal to zero; the second is also zero if we write it as an unreduced dyadic number. This follows directly from the representation
\[\EqKey{en-eq-471-5}\begin{aligned} A&=5+(2\cdot 2)\cdot 5+(1\cdot 2^{2})\cdot 5^{2}+(3\cdot 2^{3})\cdot 5^{3}+(0\cdot 2^{4})\cdot 5^{4}+(2\cdot 2^{5})\cdot 5^{5}+\cdots,\\ B&=2+(1\cdot 5)\cdot 2+(1\cdot 5^{2})\cdot 2^{2}+(0\cdot 5^{3})\cdot 2^{3}+(1\cdot 5^{4})\cdot 2^{4}+(0\cdot 5^{5})\cdot 2^{5}+\cdots. \end{aligned}\tag{5}\]
Thus, by the theorem just proved, the product \(AB\) is equal to zero for the domain of each of the two numbers \(2\) and \(5\), and from this it follows easily that the same is true for the domain of \(10\)\Fn{From the representation \Go{en-eq-471-5}{(5)} it also follows how the subsequent digits of \(A\) and \(B\) must be chosen so that the equation \(AB=0\) \((10)\) is satisfied to any given accuracy.}.

Now the theorem proved for the \(p\)-adic numbers in the fourth corollary is the foundation of all arithmetic. Bringing in the more general \(n\)-adic numbers, for which this theorem no longer holds in general, would therefore make the investigation substantially more difficult at the outset. For this reason, from now on we will study only the \(p\)-adic numbers whose base number is a prime.

\Head{\SecKey{B2-s3}\HeadMark{B2-h473}{§ 3. Division. Integral and Fractional p-Adic Numbers}§ 3. Division. Integral and Fractional \(p\)-Adic Numbers.}
By the quotient \(\frac{A}{B}\) of two \(p\)-adic numbers \(A\) and \(B\) I mean a number \(C\) that satisfies the equation
\[\EqKey{en-eq-474-1}BC=A\quad(p).\tag{1}\]
We exclude the case \(B=0\) from the outset, since the equation \(0\cdot C=0\), which holds for every value of \(C\), means that this case cannot lead to definite results. Suppose first that the denominator \(B\) is a unit. Then \(C\) is uniquely determined as a number in our domain. For if
\[A=a_{0},a_{1}a_{2}\cdots\text{ and }B=b_{0},b_{1}b_{2}\cdots\]
\NFolio{HN08}{30}are given arbitrarily, the as yet unknown digits of the number
\[C=c_{0},c_{1}c_{2}\cdots\quad(p)\]
are determined by the equation
\[\EqKey{en-eq-474-2}b_{0}c_{0}+(b_{0}c_{1}+b_{1}c_{0})p+(b_{0}c_{2}+b_{1}c_{1}+b_{2}c_{0})p^{2}+\cdots=a_{0}+a_{1}p+a_{2}p^{2}+\cdots.\tag{2}\]

Solving the equations
\[\begin{array}{ll} b_{0}c_{0}&=a_{0}\\ b_{1}c_{0}+b_{0}c_{1}&=a_{1}\\ b_{2}c_{0}+b_{1}c_{1}+b_{0}c_{2}&=a_{2}\\ \hdotsfor{2} \end{array}\]
for the unknown coefficients \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) determines them uniquely, as we know:
\[c_{0}=\frac{a_{0}}{b_{0}},\quad c_{1}=\frac{a_{1}b_{0}-a_{0}b_{1}}{b_{0}^{2}},\quad c_{2}=\frac{a_{0}b_{1}^{2}-a_{0}b_{0}b_{2}-a_{1}b_{0}b_{1}+a_{2}b_{0}^{2}}{b_{0}^{3}},\cdots.\]
Since the denominators of these rational fractions do not contain \(p\), being always powers of \(b_{0}\), they are all integral modulo \(p\). That is, the resulting number
\[C=\frac{A}{B}=c_{0}+c_{1}p+c_{2}p^{2}+\cdots\]
is an unreduced \(p\)-adic number in the broader sense made precise on p. 24, and would then have to be converted into the uniquely determined reduced \(p\)-adic number equal to it.

But if we want to represent the quotient \(C\) directly in reduced form, the following argument gives the simplest way to do it. If we write the right-hand side of equation \Go{en-eq-474-2}{(2)} in the unreduced form
\[(a_{0}+p\varepsilon_{1})+(a_{1}-\varepsilon_{1}+p\varepsilon_{2})p+(a_{2}-\varepsilon_{2}+p\varepsilon_{3})p^{2}+\cdots,\]
we can determine the numbers \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\), reduced modulo \(p\), and the integers \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\), \(\ldots\) in a single way so that the coefficients of \(1\), \(p\), \(p^{2}\), \(\ldots\) are equal on the two sides, that is, so that the equations
\[\begin{array}{rlll} b_{0}c_{0}&=a_{0}&&+p\varepsilon_{1}\\ b_{0}c_{1}+b_{1}c_{0}&=a_{1}&-\varepsilon_{1}&+p\varepsilon_{2}\\ b_{0}c_{2}+b_{1}c_{1}+b_{2}c_{0}&=a_{2}&-\varepsilon_{2}&+p\varepsilon_{3}\\ \hdotsfor{4} \end{array}\tag{3}\]
are satisfied. Indeed, solving this system of equations gives: \NFolio{HN08}{31}\[\EqKey{en-eq-476-3a}\begin{aligned} c_{0}&=\frac{a_{0}+p\varepsilon_{1}}{b_{0}},\\ c_{1}&=\frac{a_{1}-\varepsilon_{1}+p\varepsilon_{2}-b_{1}c_{0}}{b_{0}},\\ c_{2}&=\frac{a_{2}-\varepsilon_{2}+p\varepsilon_{3}-(b_{1}c_{1}+b_{2}c_{0})}{b_{0}},\\ &\ldots. \end{aligned}\tag{3a}\]
Since \(b_{0}\) is nonzero and not divisible by \(p\), we can always choose \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\), \(\ldots\) as integers so that the first, second, \(\ldots\) fraction is an integer reduced modulo \(p\). For in general we can write \(c_{i}\) in \Go{en-eq-476-3a}{(3a)} in the form
\[\EqKey{en-eq-476-3b}c_{i}=\frac{\alpha_{i}+p\varepsilon_{i+1}}{b_{0}},\tag{3b}\]
where \(\alpha_{i}\) is made up of given quantities and the numbers \(c_{0}\), \(\ldots\), \(c_{i-1}\), \(\varepsilon_{1}\), \(\ldots\), \(\varepsilon_{i}\) already calculated before \(c_{i}\), and so is known as soon as the earlier equations have been solved. But since \(b_{0}\) and \(p\) are coprime, we can, as we know, use the so-called Euclidean algorithm for finding the greatest common divisor to determine two multipliers \(c\) and \(\varepsilon\) so that
\[cb_{0}-\varepsilon p=1.\]
If we now multiply this equation by \(\alpha_{i}\) and set
\[c\alpha_{i}=\bar{c}_{i},\quad\varepsilon\alpha_{i}=\bar{\varepsilon}_{i+1},\]
we get
\[\EqKey{en-eq-476-3c}\bar{c}_{i}b_{0}-\bar{\varepsilon}_{i+1}p=\alpha_{i}.\tag{3c}\]
Finally, if we write equation \Go{en-eq-476-3c}{(3c)} in the form
\[(\bar{c}_{i}-\varrho p)b_{0}-(\bar{\varepsilon}_{i+1}-\varrho b_{0})p=c_{i}b_{0}-\varepsilon_{i+1}p=\alpha_{i},\tag{3d}\]
we can still determine the multiplier \(\varrho\) uniquely so that \(\bar{c}_{i}-\varrho p=c_{i}\) is reduced modulo \(p\). This solves equation \Go{en-eq-476-3b}{(3b)} above completely, that is, it determines \(c_{i}\) and \(\varepsilon_{i+1}\) in accordance with the conditions imposed.

So there is always a number \(C\) that satisfies equation \Go{en-eq-474-1}{(1)}. But it is easy to see that there can be only \Sp{one} such number. For if there were another number \(C'\) in our domain satisfying equation \Go{en-eq-474-1}{(1)}, we would have
\[BC=BC'=A\quad(p),\]
and from this we infer at once that
\[BC-BC'=B(C-C')=0\quad(p).\]
Since by hypothesis \(B\) is nonzero, we must have
\[C-C'=0\text{ or }C=C'\quad(p).\]

\NFolio{HN08}{32}In practice division is carried out exactly as with decimal fractions; here too, however, the operation must begin with the initial terms \(a_{0}\) and \(b_{0}\) and then continue step by step from left to right. To divide \(a_{0},a_{1}a_{2}\ldots\) by \(b_{0},b_{1}b_{2}\ldots\), first divide \(a_{0}\) by \(b_{0}\): that is, find, most easily by trial, the reduced number \(c_{0}\) for which \(b_{0}c_{0}\equiv a_{0} \ModB{\mon{p}}\), then form the difference \(A-Bc_{0}\), or, written out,
\[\begin{array}{rcccl} & a_{0}, & a_{1} & a_{2} & \ldots \\ - & b_{0}c_{0}, & b_{1}c_{0} & b_{2}c_{0} & \ldots \\ \cline{2-5} & 0, & a_{1}' & a_{2}' & \ldots, \end{array}\quad(p),\]
and continue with this difference in exactly the same way. Thus, for example, for the base number \(5\) we have
\[\begin{array}{llllllllllll} 3, & 1 & 2 & \multicolumn{9}{l}{:4,21=2,\overline{4220}\ \overline{4220}\ldots\quad(5)} \\ 3 & 0 & 3 & & & & & & & & & \\ \cline{1-5} & 1 & 4 & 4 & 4 & \ldots & & & & & & \\ & 1 & 1 & 1 & 1 & & & & & & & \\ \cline{2-6} & & 3 & 3 & 3 & 4 & 4 & \ldots & & & & \\ & & 3 & 0 & 3 & & & & & & & \\ \cline{3-7} & & & 3 & 0 & 4 & 4 & \ldots & & & & \\ & & & 3 & 0 & 3 & & & & & & \\ \cline{4-9} & & & & 0 & 1 & 4 & 4 & 4 & \ldots & & \\ & & & & & 1 & 1 & 1 & 1 & & & \\ \cline{5-11} & & & & & & 3 & 3 & 3 & 4 & 4 & \ldots \\ & & & & & & \multicolumn{6}{l}{\ldots,} \end{array},\]
and we can see, as we may note in passing, that the quotient is periodic.

It follows immediately from the equation \(BC=A\) that the quotient \(C=\frac{A}{B}\) is a unit if the numerator is one too. So we have the theorem:

The product and the quotient of two units are each a unit.

If, on the other hand, \(A\) and \(B\) are not units, so that we have, say,
\[A=p^{\alpha}E,\quad B=p^{\beta}E',\]
and if we again define the quotient \(\frac{A}{B}\) by equation \Go{en-eq-474-1}{(1)}, it now follows that the equation
\[BC=A\]
\NFolio{HN08}{33}or
\[p^{\beta}E'C=p^{\alpha}E\]
is satisfied by
\[C=p^{\alpha-\beta}\frac{E}{E'}.\]
If the order \(\beta\) of the denominator is no greater than that of the numerator, then the quotient of two numbers \(A\) and \(B\) is still in our domain even when the denominator is not a unit. But if \(\beta>\alpha\), there is a quantity equal to \(\frac{A}{B}\) if and only if we adjoin to our domain numbers of negative order as well, that is, quantities of the form
\[D=\frac{d_{-\varrho}}{p^{\varrho}}+\frac{d_{-(\varrho-1)}}{p^{\varrho-1}}+\cdots+\frac{d_{-1}}{p}+d_{0}+d_{1}p+d_{2}p^{2}+\cdots\tag{4}\]
whose coefficients are again integers reduced modulo \(p\).

We will do this and carry over all the notions introduced so far to this new class of numbers. They thus have a negative order number, and we can write them in the form
\[D=p^{-\varrho}E,\tag{4a}\]
where \(E\) is again a unit and \(\varrho\) is a positive integer. These too we will write in the abbreviated form
\[\EqKey{en-eq-482-4b}D=d_{-\varrho}d_{-(\varrho-1)}\cdots d_{-1}d_{0},d_{1}d_{2}\cdots\quad(p)\tag{4b}\]
and call \(p\)-adic numbers as well. But we call them \Sp{fractional \(p\)-adic numbers}, while the only quantities we have considered until now,
\[A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots=a_{0},a_{1}a_{2}\ldots,\]
are to be called \Sp{integral \(p\)-adic numbers}. The fractional \(p\)-adic numbers thus differ from the integral ones only in having more than one digit to the left of the comma. Every integral number can be written in the form of a fractional one by adding an arbitrary number of zeros to the left of the comma, that is, by setting
\[A=00\cdots a_{0},a_{1}a_{2}\cdots.\]

We will call the rational fractions \NFolio{HN08}{34}\[\begin{aligned} D_{-\varrho} &= d_{-\varrho}\, 0\cdots \quad 0,00\cdots = \frac{d_{-\varrho}}{p^{\varrho}}, \\ D_{-(\varrho-1)} &= d_{-\varrho} d_{-(\varrho-1)} 0\cdots 0,00\cdots = \frac{d_{-\varrho}}{p^{\varrho}}+\frac{d_{-(\varrho-1)}}{p^{\varrho-1}}, \\ \vdots \quad & \quad \vdots \\ D_{0} &= d_{-\varrho} d_{-(\varrho-1)}\cdots d_{0},00\cdots = \frac{d_{-\varrho}}{p^{\varrho}}+\frac{d_{-(\varrho-1)}}{p^{\varrho-1}}+\cdots+d_{0}, \\ D_{1} &= d_{-\varrho} d_{-(\varrho-1)}\cdots d_{0}, d_{1} 0\cdots = \frac{d_{-\varrho}}{p^{\varrho}}+\frac{d_{-(\varrho-1)}}{p^{\varrho-1}}+\cdots+d_{0}+d_{1}p, \\ \vdots \quad & \quad \vdots \quad \quad \vdots \end{aligned}, \tag{5}\]
which we get by dropping all the digits after \(d_{-\varrho}\), \(d_{-(\varrho-1)}\), \(\ldots\), respectively, from equation \Go{en-eq-482-4b}{(4b)} for \(D\), the approximate values of orders \((-\varrho)\), \(-(\varrho-1)\), \(\ldots\) of the fractional \(p\)-adic number \(D\). They form a well-defined sequence of rational fractions with denominator \(p^{\varrho}\), related for every positive or negative \(k\) by the equation
\[D_{k}=D_{k-1}+d_{k}\cdot p^{k} \quad (k=-(\varrho-1), -(\varrho-2), \cdots).\]
Thus here too, for every \(k\), however large, we have an equation
\[D=D_{k}+p^{k+1}\overline{D}_{k} \quad (p),\]
where \(p^{k+1}\overline{D}_{k}\) is a number whose order is at least \((k+1)\). We therefore have the following theorem for the fractions in our domain:

A fractional \(p\)-adic number is not in general itself a positive rational fraction, but it is represented to any given accuracy by a positive rational fraction whose denominator is exactly \(p^{\varrho}\) when the number has order \(-\varrho\). So here too we have the equation
\[D=\lim_{k=\infty} D_{k}. \tag{6}\]

We will call the \((-1)\)st approximate value of a fractional number,
\[\begin{aligned} D_{-1} &= d_{-\varrho} d_{-(\varrho-1)}\cdots d_{-1} 0,00\cdots \\ &= \frac{d_{-\varrho}}{p^{\varrho}}+\frac{d_{-(\varrho-1)}}{p^{\varrho-1}}+\cdots+\frac{d_{-1}}{p}, \end{aligned} \tag{7}\]
that is, the sum of the terms multiplied by negative powers of \(p\), ``\Sp{the principal part of \(D\) for the domain of \(p\)}''; this principal part is zero for all integral numbers and a positive proper fraction for the fractional ones, and from the equation \NFolio{HN08}{35}\[D=D_{-1}+d_{0}, d_{1}d_{2}\cdots\]
it follows that every fractional number in our domain is equal to its principal part plus an integral number.

Two fractional numbers \(D\) and \(D'\) are likewise called \Sp{congruent for the modulus} \(p^{k+1}\) if their \(k\)th approximate values \(D_{k}\) and \(D_{k}'\) are equal, and this definition is to hold for positive and negative values of the exponent \(k\) alike. Subtracting the equations
\[D=D_{k}+p^{k+1}\overline{D}_{k}, \quad D'=D_{k}+p^{k+1}\overline{D}_{k}',\]
which hold under the assumption \(D_{k}=D_{k}'\), immediately gives
\[D-D'=p^{k+1}(\overline{D}_{k}-\overline{D}_{k}').\]

Thus two fractional numbers are congruent modulo \(p^{k+1}\) if and only if their difference is an integral multiple of \(p^{k+1}\), or is divisible by \(p^{k+1}\).

Thus, for example, for the domain of \(5\) the two numbers
\[D=3210,2 \text{ and } D'=3222,\overline{431}\,431\cdots\]
are congruent to each other modulo \(\frac{1}{5}\), for we have
\[\begin{aligned} D &= 3200,00\cdots+\left(\frac{1}{5}+2\cdot 5\right), \quad (5) \\ D' &= 3200,00\cdots+\left(\frac{2}{5}+2+4\cdot 5+3\cdot 5^{2}+\cdots\right) \quad (5), \end{aligned}\]
and their difference really is an integral multiple of \(\frac{1}{5}\), as carrying out the subtraction also shows:
\[\begin{array}{rl} & \phantom{3210,2}{\scriptstyle 54444} \\ & 3210,2 \\ - & 3222,431431\cdots \\ \hline & \phantom{32}42,213013\ldots. \end{array}\]

We should also point out that the fractions of our domain are not the same as the fractions of the ordinary theory of numbers. For here we call a number fractional or integral for the domain of \(p\) according as it has negative order or not, or, what amounts to the same thing, according as its approximate values contain negative powers of \(p\) or not. Thus a rational fraction \(\frac{A}{B}\) in reduced form is fractional or integral for the domain of \(p\) according as its denominator is divisible by \(p\) or not.

We will now call the totality of all integral and fractional \(p\)-adic numbers the \Sp{number field belonging} to \(p\) and denote it by \(K(p)\).

\NFolio{HN08}{36}It follows, then, from the considerations so far that this domain \(K(p)\) is large enough for the four elementary operations of addition, subtraction, multiplication, and division to be carried out in it without restriction, the last of course only on the self-evident condition that the divisor is nonzero. The simple rules for carrying out these operations remain unchanged for fractions as well. Only, when multiplying and dividing by numbers of positive or negative order, we must shift the comma to the right or left by as many places as there are units in the order number of the multiplier or divisor.

We should add a few more remarks about division. If the divisor \(B=p^{\beta}E'\) is not a unit, we first divide by \(E'\) and then multiply the result by \(p^{-\beta}\), which gives the quotient \(\frac{A}{B}\) we were looking for.

As with addition, subtraction, and multiplication, in division we can also define the quotient as the limit of the fractions formed from the approximate values, that is, set
\[\frac{A}{B}=\lim_{k=\infty}\left(\frac{A_{k}}{B_{k}}\right) \quad (p).\]
For if \(C=\frac{A}{B}\) and thus \(A=BC\), passing to the approximate values gives for every \(k\) the congruence
\[B_{k}\cdot C_{k}\equiv A_{k} \quad \ModB{\mon{p^{k+1}}}\]
or
\[B_{k}\left(C_{k}-\frac{A_{k}}{B_{k}}\right)\equiv 0 \quad \ModB{\mon{p^{k+1}}}.\]
Now if \(B\), and hence \(B_{k}\) too, has order \(\beta\), the last congruence is possible only if \(C_{k}-\frac{A_{k}}{B_{k}}\) is divisible by \(p^{k-\beta+1}\). Thus for every \(k\), however large, we have
\[C_{k}\equiv\frac{A_{k}}{B_{k}} \quad \ModB{\mon{p^{k-\beta+1}}}.\]
That is, \(C\) is equal to the quotient \(\frac{A}{B}\) if and only if, for every power \(p^{M}\) of \(p\) as modulus, however high, the congruence
\[C_{k}\equiv\frac{A_{k}}{B_{k}} \quad \ModB{\mon{p^{M}}}\]
holds as soon as we choose sufficiently accurate approximate values, that is, as soon as \(k\) is large enough. We must, in fact, choose \(k\) at least equal to \(M+\beta-1\).

\NFolio{HN08}{37}With the equation
\[C=\frac{A}{B}=\lim_{k=\infty}\left(\frac{A_{k}}{B_{k}}\right) \quad (p)\]
now established, our definition of equality thus still holds: two numbers are called equal if and only if their approximate values are congruent for every power of \(p\), however high, as long as we choose their order sufficiently large.

If we combine a finite number of numbers of the field \(K(p)\) by the elementary operations of arithmetic, we get a rational expression \(R(A,\penalty300  B,\penalty300  C,\penalty300  \cdots D)\) that again represents a number of our field. This number is uniquely defined by the equation
\[R=R(A, B, C, \cdots D)=\lim_{k=\infty} R(A_{k}, B_{k}, C_{k}, \cdots D_{k}) \quad (p).\]
For here too we have the theorem that
\[\EqKey{en-eq-495-8}R_{k}\equiv R(A_{k}, B_{k}, \cdots D_{k}) \quad \ModB{\mon{p^{M}}}, \tag{8}\]
where \(M\) denotes a number that grows arbitrarily large as \(k\) increases. Congruence \Go{en-eq-495-8}{(8)} does not always hold for the modulus \(p^{k+1}\), since, as we saw above, division can lower the order of the modulus of the congruence. In any case, though, it falls by only a definite finite number of units, so it can still be made arbitrarily large by increasing \(k\).

\Head{\SecKey{B2-s4}\HeadMark{B2-h496}{§ 4. The Field K(p) of p-Adic Numbers and the Field K(1) of Rational Numbers}§ 4. The Field \(K(p)\) of \(p\)-Adic Numbers and the Field \(K(1)\) of Rational Numbers.}
The rational numbers also form a closed domain whose elements are reproduced by the four elementary operations. Following Dedekind, we call every such closed domain a \Sp{field}, and we will denote this one by \(K(1)\), because it contains all and only the numbers that arise from the number \(1\) by applying the operations of addition, subtraction, multiplication, and division as often as we like, but only finitely many times. Every number of the field \(K(1)\), that is, every positive or negative rational fraction, is equal for the domain of \(p\) to a number of the field \(K(p)\), as we have just shown. The converse, however, does not hold, as we will show in a moment. We will therefore call the field \(K(1)\) a \Sp{subfield of} \(K(p)\).

We will now investigate what a number of the field \(K(p)\) must be like to be equal for the domain of \(p\) to a rational fraction, and hence to belong to the subfield \(K(1)\). The following theorem solves this problem completely:

\NFolio{HN08}{38}A number of the domain \(K(p)\) is equal to a rational number for the domain of \(p\) if and only if it is periodic.

First, we know that the positive integers, and only those, are represented by terminating series. If we write them formally as infinite series, they acquire the period \(0\). We get the negative integers by subtracting the corresponding positive integer from zero. If \(A=a_{0}, a_{1}a_{2}\cdots a_{\varrho}\), the corresponding negative number is
\[-A=(p-a_{0}), (p-1-a_{1})(p-1-a_{2})\cdots(p-1-a_{\varrho})(p-1)(p-1)\cdots.\]
Thus every negative integer is periodic with period \((p-1)\); and conversely, it is obvious that every such number is equal for the domain of \(p\) to a negative integer.

So we need only prove the theorem for rational fractions. Here we can restrict ourselves from the outset to numbers that are integral for the domain of \(p\) and purely periodic,
\[\EqKey{en-eq-501-1}x=\overline{a_{0}, a_{1}a_{2}\cdots a_{\nu-1}}\,\overline{a_{0}a_{1}\cdots a_{\nu-1}}\cdots \quad (p), \tag{1}\]
for every number fractional for the domain of \(p\) can of course be made integral by multiplying by a suitable power of \(p\), and a mixed-periodic number
\[b_{0}, b_{1}\ldots b_{\sigma-1}\,\overline{a_{0}a_{1}\ldots a_{\nu-1}}\ldots\]
can be brought to the form \Go{en-eq-501-1}{(1)} by subtracting the positive integer \(b_{0}, b_{1}\ldots b_{\sigma-1}\) and then dividing by \(p^{\sigma}\). Finally, we may suppose that the \(\nu\)-term period above is the shortest period that \(x\) has. It follows from equation \Go{en-eq-501-1}{(1)}, after multiplication by \(p^{\nu}\), that
\[p^{\nu}x=0,0\cdots 0\,\overline{a_{0}a_{1}\cdots a_{\nu-1}}\cdots \quad (p),\]
and then, by subtracting \Go{en-eq-501-1}{(1)}, that
\[x(1-p^{\nu})=a_{0}, a_{1}\cdots a_{\nu-1}=m=a_{0}+a_{1}p+\cdots+a_{\nu-1}p^{\nu-1},\]
where \(m\) is an ordinary integer less than \(p^{\nu}-1\). Indeed, \(m\) would equal \(p^{\nu}-1\) only if every \(a_{i}=p-1\), and that is incompatible with the assumption that the number \(x\) in \Go{en-eq-501-1}{(1)} is to have no period of fewer than \(\nu\) terms. Thus we have
\[x=-\frac{m}{p^{\nu}-1} \quad (p),\]
so it is a negative proper fraction; and \(p^{\nu}-1\) is obviously the smallest of the numbers \(p^{\overline{\nu}}-1\) for which the number \(x(1-p^{\overline{\nu}})\) is an integer, since otherwise \(x\) would have a shorter period. Conversely, suppose \NFolio{HN08}{39}\[x=-\frac{m_{1}}{n_{1}}\]
is a negative proper fraction in reduced form whose denominator does not contain \(p\). If \(p\) belongs to the exponent \(\nu\) modulo \(n_{1}\), so that
\[p^{\nu}-1=n_{1}\overline{n},\]
we have the equation
\[x=-\frac{m_{1}\overline{n}}{p^{\nu}-1}=\frac{m}{1-p^{\nu}}=m(1+p^{\nu}+p^{2\nu}+\cdots), \quad (p),\]
where we may put \(m=a_{0}+a_{1}p+\cdots+a_{\nu-1}p^{\nu-1}\) because \(m<p^{\nu}-1\). Thus for the arbitrarily chosen negative proper fraction \(x\), provided it is integral modulo \(p\), we get a \(p\)-adic representation of the form
\[x=\overline{a_{0}, a_{1}\cdots a_{\nu-1}}\,\overline{a_{0}a_{1}\cdots a_{\nu-1}}\cdots.\]

Every negative proper fraction that in reduced form does not contain \(p\) in its denominator is thus equal for the domain of \(p\) to a purely periodic \(p\)-adic number, and conversely every purely periodic \(p\)-adic number is equal to such a rational fraction.

But every other rational fraction arises from a proper fraction of this kind by multiplying by a power of \(p\) and adding a positive or negative integer. Hence every rational fraction is equal to a purely periodic or mixed-periodic \(p\)-adic number, and conversely every periodic \(p\)-adic number is equal to a rational fraction. We can therefore state the theorem:

The subdomain \(K(1)\) of \(K(p)\) contains all and only the periodic reduced \(p\)-adic numbers.

\Head{\SecKey{B2-s5}\HeadMark{B2-h505}{§ 5. Examining Unreduced p-Adic Numbers in Terms of Their Magnitude. The p-Adic Representation of Rational Numbers}§ 5. Examining Unreduced \(p\)-Adic Numbers in Terms of Their Magnitude. The \(p\)-Adic Representation of Rational Numbers.}
Reduced \(p\)-adic numbers are pure symbols with which we calculate according to certain rules, and the definition we have given for equality of two \(p\)-adic numbers is completely different from the ordinary definition of this notion.

But if we consider unreduced \(p\)-adic numbers alongside the reduced ones, we find among them series
\[\overline{a}_{0}+\overline{a}_{1}p+\overline{a}_{2}p^{2}+\cdots\]
that converge to a definite limit in the ordinary sense, that is, in magnitude. If, for example, the coefficients \(\overline{a}_{i}\) are rational fractions decreasing fast enough whose denominators do not \NFolio{HN08}{40}contain \(p\), then these numbers are integral modulo \(p\), and so the series has a definite finite value in magnitude, while for the domain of \(p\), by the remark made at the top of p. 24, it is equal to a likewise definite \(p\)-adic number.

For example, if \(n\) is any number not divisible by \(p\) that is greater than \(p\), and \(a\) is a rational number integral modulo \(p\), then the unreduced \(p\)-adic number
\[a+a\frac{p}{n}+a\left(\frac{p}{n}\right)^{2}+\cdots\]
is equal to the rational fraction
\[\frac{a}{1-\frac{p}{n}}\]
both in magnitude and for the domain of \(p\), because its \(k\)th approximate value
\[a\left(1+\frac{p}{n}+\cdots+\left(\frac{p}{n}\right)^{k}\right)=a\cdot\frac{1-\left(\frac{p}{n}\right)^{k+1}}{1-\frac{p}{n}}\]
differs from that rational fraction by the number
\[a\frac{\left(\frac{p}{n}\right)^{k+1}}{1-\frac{p}{n}},\]
which can be made arbitrarily small, both in magnitude and for the domain of \(p\), by increasing \(k\). Thus, for example, the infinite series
\[\frac{1}{5}+\frac{1}{5}\left(\frac{2}{5}\right)+\frac{1}{5}\left(\frac{2}{5}\right)^{2}+\cdots\]
represents the fraction \(\frac{1}{3}\) both in magnitude and for the domain of \(2\), that is, its approximate values of sufficiently high order differ from \(\frac{1}{3}\) by arbitrarily small fractions in reduced form whose numerators are divisible by an arbitrarily high power of \(2\).

I will show that we can expand all rational numbers, and all algebraic numbers too, into \Sp{convergent} \(p\)-adic series, and how to do so, in such a way that the series represent them both in magnitude and for the domain of the prime \(p\) to any given accuracy, and that every rational equation with rational coefficients that holds among them in magnitude also holds for the domain of \(p\), and conversely.

\NFolio{HN08}{41}First, though, I prove the important theorem that any rational or irrational number \(B\) can always be expanded into a convergent \(p\)-adic series equal, for the domain of \(p\), to an entirely arbitrary given reduced \(p\)-adic number
\[\EqKey{en-eq-510-1}\overline{B}=\overline{b}_{0}+\overline{b}_{1}p+\overline{b}_{2}p^{2}+\cdots. \tag{1}\]
A rational number \(B\), for example, has infinitely many convergent \(p\)-adic expansions, but only one of them is also equal to the same number \(B\) for the domain of \(p\), and it is this one alone that we will later call the \(p\)-adic representation of this rational number \(B\).

It is easy to find series that converge in magnitude to quite a different limit from the one they converge to for the domain of \(p\). For example, the series
\[\EqKey{en-eq-511-2}\frac{2}{3}+\frac{2^{2}}{13}+\frac{2^{3}}{313}+\frac{2^{4}}{195313}+\cdots, \tag{2}\]
that is, the infinite series
\[\sum_{1}^{\infty}\frac{2^{k}}{a_{k}}, \text{ where } a_{1}=3 \text{ and } a_{k+1}=2a_{k}(a_{k}-1)+1, \tag{2a}\]
converges in magnitude to \(1\), as an easy calculation shows. Indeed, the recurrence formula above gives
\[a_{k+1}=2^{k+1}a_{1}a_{2}\cdots a_{k}+1,\]
and it follows by induction that the \(k\)th approximate value of our series must be given by
\[S_{k}=\frac{2}{a_{1}}+\frac{2^{2}}{a_{2}}+\cdots+\frac{2^{k}}{a_{k}}=1-\frac{1}{a_{1}\cdots a_{k}}.\]
For under this assumption for a particular \(k\) we do indeed get
\[\begin{aligned} S_{k+1} &= 1-\frac{1}{a_{1}\cdots a_{k}}+\frac{2^{k+1}}{a_{k+1}}=1-\frac{a_{k+1}-2^{k+1}a_{1}\cdots a_{k}}{a_{1}\cdots a_{k}a_{k+1}} \\ &= 1-\frac{1}{a_{1}\cdots a_{k+1}} \end{aligned},\]
and the equation holds for \(k=1\). Thus, while this series converges in magnitude to \(1\), for the domain of the prime \(2\) it is equal to the reduced dyadic number
\[0,10001001\cdots=2+2^{5}+2^{8}+\cdots \quad (2),\]
so it is certainly not equal to one. Further, the infinite series
\[1+\frac{3}{1}+\frac{3^{2}}{1\cdot 2}+\cdots\]
\NFolio{HN08}{42}is well known to converge in magnitude to \(e^{3}\), and an easy calculation shows that for the domain of \(3\) it is equal to the reduced triadic number
\[1,1122011001\cdots(3).\]

We can now carry out the expansion of the real number \(B\) into a convergent \(p\)-adic series equal for the domain of \(p\) to the arbitrarily given number \(\overline{B}\) in \Go{en-eq-510-1}{(1)}, for example, as follows.

Let \(n\) again be a number not divisible by \(p\) and greater than \(p\). If \(\frac{\gamma}{n}\) is the largest multiple of \(\frac{1}{n}\) still less than \(B\), then the \(p\) consecutive fractions
\[\frac{\gamma}{n}, \frac{\gamma-1}{n}, \cdots \frac{\gamma-(p-1)}{n}\]
form a complete residue system modulo \(p\), since they are all incongruent modulo \(p\). Thus exactly one fraction among them, say \(\frac{c_{0}}{n}\), is congruent modulo \(p\) to the zeroth approximate value \(\overline{b}_{0}\) of the number \(\overline{B}\) given in \Go{en-eq-510-1}{(1)}. And since the whole interval
\[\left(\frac{\gamma-(p-1)}{n}, \cdots \frac{\gamma-1}{n}, \frac{\gamma}{n}, B\right)\]
is at most \(\frac{p}{n}\) long, wherever the fraction \(\frac{c_{0}}{n}\) may lie in this interval we have
\[0<B-\frac{c_{0}}{n}\leqq\frac{p}{n}.\]
If, then, we set
\[B=\frac{c_{0}}{n}+\frac{p}{n}\cdot B_{1},\]
\(B_{1}\) is a positive number at most equal to one. In the same way I now choose a new fraction \(\frac{c_{1}}{n}\) so that
\[0<B_{1}-\frac{c_{1}}{n}\leqq\frac{p}{n}\]
and at the same time
\[\frac{c_{0}}{n}+\frac{p}{n}\cdot\frac{c_{1}}{n}\equiv\overline{b}_{0}+\overline{b}_{1}p \quad \ModB{\mon{p^{2}}}.\]
This last condition again determines \(c_{1}\) only modulo \(p\). Continuing in the same way gives a sequence of equations of the following form: \NFolio{HN08}{43}\[\EqKey{en-eq-513-3}\begin{aligned} B &= \frac{c_{0}}{n}+\frac{p}{n}\cdot B_{1}, \\ B_{1} &= \frac{c_{1}}{n}+\frac{p}{n}\cdot B_{2}, \\ \vdots \quad & \\ B_{\varrho} &= \frac{c_{\varrho}}{n}+\frac{p}{n}\cdot B_{\varrho+1}, \end{aligned} \tag{3}\]
where in general
\[0<B_{i}\leqq 1 \quad (i=1,2,\cdots\varrho+1),\]
and the numerators \(c_{i}\) are chosen so that in general
\[\EqKey{en-eq-513-4}\frac{c_{0}}{n}+\frac{c_{1}}{n}\left(\frac{p}{n}\right)+\frac{c_{2}}{n}\left(\frac{p}{n}\right)^{2}+\cdots+\frac{c_{i}}{n}\left(\frac{p}{n}\right)^{i}\equiv\overline{b}_{0}+\overline{b}_{1}p+\cdots+\overline{b}_{i}p^{i} \quad \ModB{\mon{p^{i+1}}}. \tag{4}\]

Equations \Go{en-eq-513-3}{(3)} thus give a representation of \(B\):
\[B=\frac{c_{0}}{n}+\frac{c_{1}}{n}\left(\frac{p}{n}\right)+\cdots+\frac{c_{\varrho}}{n}\left(\frac{p}{n}\right)^{\varrho}+B_{\varrho+1}\left(\frac{p}{n}\right)^{\varrho+1},\]
in which the term \(B_{\varrho+1}\) is positive and at most equal to one. By hypothesis \(\frac{p}{n}<1\), so the remainder term of \(B\) becomes infinitely small as \(\varrho\) increases; thus the infinite \(p\)-adic series so determined,
\[\frac{c_{0}}{n}+\frac{c_{1}}{n}\cdot\left(\frac{p}{n}\right)+\frac{c_{2}}{n}\left(\frac{p}{n}\right)^{2}+\cdots,\]
converges in magnitude to \(B\). Furthermore, since the integers \(c_{k}\) have been chosen so that, by \Go{en-eq-513-4}{(4)}, the \(i\)th approximate value of this series is always congruent to the \(i\)th approximate value of the \(p\)-adic series \(\overline{B}\) modulo \(p^{i+1}\), the same \(p\)-adic series is equal for the domain of \(p\) to the reduced \(p\)-adic number \(\overline{B}\). That is, the two equations
\[\sum_{0}^{\infty}\frac{c_{i}}{n}\left(\frac{p}{n}\right)^{i}=B; \quad \sum_{0}^{\infty}\frac{c_{i}}{n}\left(\frac{p}{n}\right)^{i}=\overline{B}, \quad (p) \tag{5}\]
really do hold, as was to be proved\Fn{An entirely analogous calculation evidently solves this problem even when the given \(p\)-adic number
\[\overline{B}=\overline{b}_{k}p^{k}+\overline{b}_{k+1}p^{k+1}+\cdots\]
has arbitrary positive or negative order.}. For example, if we set \(B=\pi\), \(\overline{B}=0\), \(n=100\), \(p=3\), an easy calculation shows that the first four terms of the unreduced triadic series
\[\frac{312}{100}+\frac{70}{100}\cdot\frac{3}{100}+\frac{65}{100}\cdot\left(\frac{3}{100}\right)^{2}+\frac{27}{100}\cdot\left(\frac{3}{100}\right)^{3}+\cdots\]
already give the number \(\pi\) in magnitude to the seventh place, while for the domain of \(3\) they give zero exactly to the third place.

The representation given here can of course be varied in many ways. But in every case the resulting infinite series is uniquely determined, both in magnitude and for the domain of \(p\), by \NFolio{HN08}{44}the requirement that it converge in magnitude to \(B\) and for the domain of \(p\) to \(\overline{B}\).

In exactly the same way we prove that every complex number \(B+Ci\) can also be expanded into a convergent \(p\)-adic series
\[\EqKey{en-eq-516-6}B+Ci=\frac{b_{0}+c_{0}i}{n}+\frac{b_{1}+c_{1}i}{n}\left(\frac{p}{n}\right)+\frac{b_{2}+c_{2}i}{n}\left(\frac{p}{n}\right)^{2}+\cdots \tag{6}\]
with complex coefficients so that, for the domain of \(p\), it is equal to an arbitrary reduced \(p\)-adic number
\[\overline{B}=\overline{b}_{0}+\overline{b}_{1}p+\overline{b}_{2}p^{2}+\cdots.\]
For equating the real and imaginary parts in \Go{en-eq-516-6}{(6)} gives the two real equations
\[\sum\frac{b_{k}}{n}\cdot\left(\frac{p}{n}\right)^{k}=B, \quad \sum\frac{c_{k}}{n}\cdot\left(\frac{p}{n}\right)^{k}=C.\]

If we now choose the coefficients \(b_{k}\) and \(c_{k}\) by the method just given so that these two equations are satisfied and so that, in addition,
\[\begin{aligned} \sum\frac{b_{k}}{n}\left(\frac{p}{n}\right)^{k} &= \overline{B}=\sum\overline{b}_{k}p^{k}, \quad (p) \\ \sum\frac{c_{k}}{n}\left(\frac{p}{n}\right)^{k} &= 0 \quad (p) \end{aligned},\]
then both requirements are met. Here too the series \Go{en-eq-516-6}{(6)} is uniquely determined both in magnitude and for the domain of \(p\).

Thus every real or complex number can be expanded into a convergent \(p\)-adic series in such a way that it is equal for the domain of \(p\) to an arbitrarily given \(p\)-adic number.

Now let
\[\beta=\sum b_{i}p^{i}, \quad \gamma=\sum c_{i}p^{i}\]
be two convergent \(p\)-adic series, and suppose that in magnitude
\[\beta=B, \quad \gamma=C,\]
while for the domain of \(p\)
\[\beta=\overline{B}, \quad \gamma=\overline{C} \quad (p).\]
Then, by our definition of the elementary operations of arithmetic, for the domain of \(p\) we have
\[\begin{aligned} \beta\pm\gamma &= \sum(b_{i}\pm c_{i})p^{i}=\overline{B}\pm\overline{C} \quad (p), \\ \beta\gamma &= b_{0}c_{0}+p(b_{0}c_{1}+b_{1}c_{0})+\cdots=\overline{B}\,\overline{C} \quad (p), \\ \frac{\beta}{\gamma} &= \frac{b_{0}}{c_{0}}+\frac{b_{1}c_{0}-b_{0}c_{1}}{c_{0}^{2}}p+\cdots=\frac{\overline{B}}{\overline{C}} \quad (p). \end{aligned}\]
\NFolio{HN08}{45}But as we know, the same series also converge in magnitude, namely to the numbers \(B\pm C\), \(BC\), and \(\frac{B}{C}\). In division, of course, we must exclude the case where \(\overline{C}\) or \(C\) is zero.

Thus if \(\beta\) and \(\gamma\) are two convergent \(p\)-adic series equal in magnitude to \(B\) and \(C\), and for the domain of \(p\) to \(\overline{B}\) and \(\overline{C}\), then \(\beta\pm\gamma\), \(\beta\gamma\), \(\frac{\beta}{\gamma}\) are likewise convergent \(p\)-adic series, which converge in magnitude to \(B\pm C\), \(BC\), \(\frac{B}{C}\), and for the domain of \(p\) to \(\overline{B}\pm\overline{C}\), \(\overline{B}\,\overline{C}\), \(\frac{\overline{B}}{\overline{C}}\).

\noindent Finally, by generalizing these results we get the theorem:

If \(\beta\) and \(\gamma\) have the meaning given above and \(\varphi(x, y)\) is any rational function of \(x\) and \(y\) with rational coefficients, then we always have
\[\begin{aligned} \varphi(\beta, \gamma) &= \varphi(B, C), \\ \varphi(\beta, \gamma) &= \varphi(\overline{B}, \overline{C}) \quad (p), \end{aligned}\]
with only the case excluded in which the denominator of \(\varphi(x, y)\) vanishes in magnitude for \(x=B\), \(y=C\), or vanishes for the domain of \(p\) for \(x=\overline{B}\), \(y=\overline{C}\).

I now consider specifically the positive and negative \Sp{rational} numbers. As we saw, any such number \(B\) can be expanded into a convergent \(p\)-adic series in infinitely many ways: we can make the series equal in addition, for the domain of \(p\), to any given reduced or even unreduced \(p\)-adic number \(\overline{B}\). Among these expansions I now always choose the one that is also equal for the domain of \(p\) to the \Sp{same} rational number \(B\), and call it alone \Sp{the \(p\)-adic representation of the rational number} \(B\). If, then,
\[\beta=\sum b_{i}p^{i}\]
is this \(p\)-adic expansion of the rational number \(B\), it is uniquely characterized, both in magnitude and for the domain of \(p\), by the two equations
\[\beta=B \quad (p), \quad \beta=B.\]
Thus, for example, the geometric series given on p. 40 is the \(p\)-adic representation of the rational number \(\frac{a}{1-\frac{p}{n}}\); but \NFolio{HN08}{46}series \Go{en-eq-511-2}{(2)} on p. 41 is not the dyadic representation of the number \(1\), because it is not equal to one for the domain of \(2\). Of course, there are infinitely many formally different \(p\)-adic representations of the same rational number \(B\), but they are all equal to one another both in magnitude and for the domain of \(p\), so they can be transformed into one another.

A rational equation
\[\varphi(x)=0\]
with rational coefficients holds for the \(p\)-adic expansion
\[x=\beta=\sum b_{i}p^{i}\]
of the rational number \(B\) if and only if the same equation holds for the domain of \(p\), and conversely; and this is always and only the case when \(\varphi(B)=0\).

For the number \(\varphi(\beta)=\varphi\left(\sum b_{i}p^{i}\right)\) does indeed converge in magnitude and for the domain of \(p\) to one and the same limit, namely the rational number \(\varphi(B)\), and this is zero in magnitude if and only if it is also zero for the domain of \(p\). In exactly the same way we finally prove the following more general theorem:

A rational equation
\[\varphi(x, y, \cdots z)=0\]
with rational coefficients holds for the \(p\)-adic expansions
\[x=\beta=\sum b_{i}p^{i}, \quad y=\gamma=\sum c_{i}p^{i}, \cdots z=\delta=\sum d_{i}p^{i}\]
of the rational numbers \(B\), \(C\), \(\ldots\), \(D\) if and only if the same equation holds for the domain of \(p\), and conversely; and this is always and only the case when the rational number \(\varphi(B, C, \ldots D)=0\).

\selectlanguage{english}\frenchspacing
\UnitStart{B3}{CHAPTER 3}{Polynomials}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~47--61}
\PaperTitle{\NFolio{HN08}{47}Chapter Three.\NL Polynomials with \(p\)-Adic Coefficients.}
\Head{\SecKey{B3-s1}\HeadMark{B3-h527}{§ 1. Definitions. The Field K(p, x) of Rational Functions of x}§ 1. Definitions. The Field \(K(p, x)\) of Rational Functions of \(x\).}
I now consider the polynomials
\[f(x)=A_{0}x^{n}+A_{1}x^{n-1}+\cdots+A_{n} \tag{1}\]
in one variable \(x\) with arbitrary integral or fractional \(p\)-adic coefficients, and begin by giving some definitions and theorems for them that follow at once from the results found for \(p\)-adic numbers.

The function \(f(x)\) is called \Sp{integral for the domain of} \(p\) if all the coefficients \(A_{i}\) are \Sp{integral} \(p\)-adic numbers. A polynomial \(f(x)\) with integral coefficients is called \Sp{primitive} if not all its coefficients \(A_{i}\) are divisible by \(p\), that is, if at least one of them is a unit. Every polynomial \(f(x)\) can be written in just one way in the form
\[f(x)=p^{\delta}\cdot f_{0}(x), \tag{2}\]
where \(p^{\delta}\) is the highest power of \(p\) contained in all the coefficients \(A_{i}\) and \(f_{0}(x)\) is a primitive function. We will then call \(p^{\delta}\) \Sp{the numerical divisor} and \(f_{0}(x)\) \Sp{the primitive function of} \(f(x)\). The numerical divisor is a negative power of \(p\) if and only if \(f(x)\) is not integral.

Let \(f(x)\) be an arbitrary polynomial in \(x\) with integral coefficients, and let
\[\begin{aligned} A_{0} &= a_{0}^{(0)}, a_{1}^{(0)}a_{2}^{(0)}\cdots, \\ A_{1} &= a_{0}^{(1)}, a_{1}^{(1)}a_{2}^{(1)}\cdots, \\ \vdots \quad & \\ A_{n} &= a_{0}^{(n)}, a_{1}^{(n)}a_{2}^{(n)}\cdots \end{aligned} \quad (p) \tag{3}\]
\NFolio{HN08}{48}be the representations of its coefficients. If we then replace all the coefficients \(A_{i}\) by their approximate values \(A_{i}^{(k)}\) of one and the same order \(k\), we get a polynomial of degree \(n\),
\[f^{(k)}(x)=A_{0}^{(k)}x^{n}+A_{1}^{(k)}x^{n-1}+\cdots+A_{n}^{(k)}, \tag{4}\]
with positive integer coefficients, which will be called \Sp{the \(k\)th approximate value of} \(f(x)\). The approximate values found in this way,
\[\begin{array}{llll} f^{(0)}(x)=a_{0}^{(0)}x^{n} & +a_{0}^{(1)}x^{n-1} & +\cdots+a_{0}^{(n)}, \\ f^{(1)}(x)=a_{0}^{(0)}, a_{1}^{(0)}x^{n} & +a_{0}^{(1)}, a_{1}^{(1)}x^{n-1} & +\cdots+a_{0}^{(n)}, a_{1}^{(n)} \\ \hdotsfor{3} \end{array}, \tag{5}\]
form a well-defined sequence of polynomials with positive numerical coefficients, for which the same definitions and theorems hold as for the approximate values of \(p\)-adic numbers.

Two functions \(f(x)\) and \(\overline{f}(x)\) are called \Sp{congruent for the modulus} \(p^{k+1}\) if their \(k\)th approximate values \(f^{(k)}(x)\) and \(\overline{f}^{(k)}(x)\) still agree, or, what is the same thing, if all corresponding coefficients \(A_{i}\) and \(\overline{A}_{i}\) are congruent modulo \(p^{k+1}\). Two functions are called \Sp{equal} for the domain of \(p\) if, for every power of \(p\), however high, their approximate values of sufficiently high order are congruent, that is, if each pair of corresponding coefficients is equal.

If \(f^{(0)}(x)\), \(f^{(1)}(x)\), \(\ldots\) are the successive approximate values of \(f(x)\), then in general
\[f^{(k+1)}(x)=f^{(k)}(x)+p^{k+1}\mathfrak{f}^{(k+1)}(x), \tag{6}\]
where
\[\mathfrak{f}^{(k+1)}(x)=a_{k+1}^{(0)}x^{n}+a_{k+1}^{(1)}x^{n-1}+\cdots+a_{k+1}^{(n)} \tag{6a}\]
is the aggregate of all the terms of \(f(x)\) that are multiplied by \(p^{k+1}\), and this equation can be written as a congruence in the form
\[f^{(k+1)}(x)\equiv f^{(k)}(x) \quad \ModB{\mon{p^{k+1}}}.\]
More generally, for an arbitrary \(k\) the congruence
\[f(x)\equiv f^{(k)}(x) \quad \ModB{\mon{p^{k+1}}}\]
also holds, precisely because the \(k\)th approximate value of \(f(x)\) is identical with \(f^{(k)}(x)\). So here too we can write
\[f(x)=\lim_{k=\infty}(f^{(k)}(x)) \quad (p).\]

A polynomial \(f_{0}(x)\) with integral coefficients is plainly primitive, and so has no numerical divisor, if and only if its zeroth approximate value
\[f_{0}^{(0)}(x)=a_{0}^{(\lambda)}x^{\lambda}+\cdots+a_{0}^{(0)} \quad (a_{0}^{(\lambda)}>0)\]
\NFolio{HN08}{49}is not zero. If \(g_{0}(x)\) is another primitive function, so that its zeroth approximate value
\[g_{0}^{(0)}(x)=b_{0}^{(\mu)}x^{\mu}+\cdots+b_{0}^{(0)} \quad (b_{0}^{(\mu)}>0)\]
is also different from zero, then their product \(h_{0}(x)=f_{0}(x)g_{0}(x)\) is primitive as well, for the zeroth approximate value of this product satisfies the congruence
\[h_{0}^{(0)}(x)\equiv f_{0}^{(0)}(x)g_{0}^{(0)}(x)\equiv a_{0}^{(\lambda)}b_{0}^{(\mu)}x^{\lambda+\mu}+\cdots \quad \ModB{\mon{p}},\]
and here the coefficient \(a_{0}^{(\lambda)}b_{0}^{(\mu)}\) of \(x^{\lambda+\mu}\) is certainly not divisible by \(p\) if \(a_{0}^{(\lambda)}\) and \(b_{0}^{(\mu)}\) are nonzero, as we assumed. We thus have the theorem:

The product of two primitive functions is again primitive. If \(\lambda\) and \(\mu\) are the degrees of the zeroth approximate values of the factors, then the degree of the zeroth approximate value of their product is \(\lambda+\mu\).

If
\[f(x)=p^{\delta}f_{0}(x), \quad g(x)=p^{\varepsilon}g_{0}(x)\]
are two arbitrary polynomials, and \(f_{0}(x)\) and \(g_{0}(x)\) are their corresponding primitive functions, then
\[f(x)g(x)=p^{\delta+\varepsilon}f_{0}(x)g_{0}(x)=p^{\delta+\varepsilon}h_{0}(x),\]
and since \(h_{0}(x)\) is again primitive, we have the more general theorem:

The numerical divisor of a product is equal to the product of the numerical divisors of its factors.

The totality of all rational functions with \(p\)-adic coefficients, whether polynomial or fractional, plainly also forms a domain or field whose elements are reproduced by the elementary operations of arithmetic, for the sum, difference, product, and quotient of two rational functions are again rational functions. I denote this field simply by \(K(p, x)\). Similarly, \(K(1, x)\) will denote the totality, or field, of all rational functions of \(x\) with ordinary rational fractions as coefficients, that is, with numbers from \(K(1)\) as coefficients. Here too \(K(1, x)\) is a subfield of \(K(p, x)\), for it contains precisely those functions of \(K(p, x)\) whose coefficients are periodic.

\Head{\SecKey{B3-s2}\HeadMark{B3-h538}{§ 2. Simple and Multiple Roots of Equations. The Euclidean Algorithm for Finding the Greatest Common Divisor}§ 2. Simple and Multiple Roots of Equations. The Euclidean Algorithm for Finding the Greatest Common Divisor.}
All the results and methods of elementary algebra plainly hold for polynomials with \(p\)-adic coefficients insofar as they presuppose only the four elementary operations, since \NFolio{HN08}{50}these are defined for \(p\)-adic numbers in just the same way as for ordinary numbers. Only the most important of these theorems will therefore be stated, and stated briefly.

A polynomial \(f(x)=A_{0}x^{n}+A_{1}x^{n-1}+\cdots+A_{n}\) of the domain \(K(p, x)\) can always be expanded in powers of an arbitrary linear factor \(x-\xi\), where \(\xi\) denotes an arbitrary \(p\)-adic number. For if we replace the variable \(x\) in \(f(x)\) by \(\xi+(x-\xi)\), the binomial theorem alone gives
\[\EqKey{en-eq-540-1}\begin{aligned} f(x)=f(\xi+\overline{x-\xi})=f(\xi) &+\frac{f'(\xi)}{1!}(x-\xi)+\frac{f''(\xi)}{2!}(x-\xi)^{2}+\cdots \\ &+\frac{f^{(n)}(\xi)}{n!}(x-\xi)^{n} \quad (p), \end{aligned} \tag{1}\]
where, in general, \(f^{(i)}(\xi)\) is the value of the \(i\)th derivative of \(f(x)\) at \(x=\xi\).

A \(p\)-adic number \(\xi\) is called \Sp{a root} of the equation
\[f(x)=0, \quad (p) \tag{2}\]
if the \(p\)-adic number \(f(\xi)\) is equal to zero for the domain of \(p\), that is, if its approximate values of sufficiently high order are divisible by every power of \(p\), however high.

Thus, for example, the equation
\[f(x)=x^{2}+1=0 \quad (5)\]
has the two roots
\[x_{1}=2,12134\cdots, \quad x_{2}=3,32310\cdots,\]
which can be uniquely determined as far as we please by a procedure entirely analogous to extracting roots from decimal fractions. The equation
\[x^{2}-2=0 \quad (5)\]
has no root for the domain of \((5)\), while the cubic equation
\[f(x)=x^{3}-2=0 \quad (5)\]
has the one root \(\sqrt[3]{2}=3,0221\cdots\), which can likewise be calculated as far as we please by analogy with the ordinary method.

This equation, on the other hand, has no other pentadic root; we will show later that the domain of pentadic numbers must be extended, and how it must be extended, for the equation to have exactly three roots, in keeping with its degree.

Now from the expansion \Go{en-eq-540-1}{(1)} we get, just as in elementary algebra, the theorem:

\NFolio{HN08}{51}If the equation \(f(x)=0\) has the root \(x=\xi\), its left-hand side is divisible by the corresponding linear factor \((x-\xi)\).

Indeed, on the assumption \(f(\xi)=0\), \Go{en-eq-540-1}{(1)} gives
\[f(x)=(x-\xi)\left(f'(\xi)+\frac{f''(\xi)}{2!}(x-\xi)+\cdots\right)=(x-\xi)f_{1}(x), \tag{3}\]
where \(f_{1}(x)\) is a polynomial of degree \((n-1)\) with \(p\)-adic coefficients. Thus, for example, the following are identities:
\[\begin{aligned} x^{2}+1 &= (x-2,12134\cdots)(x-3,32310\cdots), \quad (5) \\ x^{3}-2 &= (x-3,0221\cdots)(x^{2}+3,0221\cdots x+4,1240\cdots). \quad (5) \end{aligned}.\]
In every case we can find the complementary divisor \(f_{1}(x)\) by ordinary division or from the equation
\[\begin{aligned} \frac{f(x)}{x-\xi}=\frac{f(x)-f(\xi)}{x-\xi}=A_{0}x^{n-1} &+(A_{0}\xi+A_{1})x^{n-2} \\ &+(A_{0}\xi^{2}+A_{1}\xi+A_{2})x^{n-3}+\cdots \quad (p) \end{aligned}.\]

The number \(\xi\) is called a root of multiplicity \(h\) of the equation
\[f(x)=0 \quad (p)\]
if its left-hand side is divisible by \((x-\xi)^{h}\) exactly; as follows immediately from \Go{en-eq-540-1}{(1)}, this is the case if and only if \(f(x)\) itself and its first \((h-1)\) derivatives vanish at \(x=\xi\), while \(f^{(h)}(\xi)\) is different from zero. From now on, a root of multiplicity \(h\) will always be treated as equivalent to \(h\) equal simple roots. If the equation \(f(x)=0\) has the root \(\xi\) of multiplicity \(h\), it follows from \Go{en-eq-540-1}{(1)} that
\[\begin{aligned} f(x) &= (x-\xi)^{h}\left(\frac{f^{(h)}(\xi)}{h!}+\frac{f^{(h+1)}(\xi)}{(h+1)!}(x-\xi)+\cdots\right) \\ &= (x-\xi)^{h}f_{1}(x) \quad (p), \end{aligned}\]
where \(f_{1}(x)\) is a polynomial of degree \((n-h)\) that plainly no longer contains the linear factor \((x-\xi)\). It follows that a function of degree \(n\) can contain a root with multiplicity at most \(n\).

Following on from these considerations, we prove the following general theorem:

If the equation \(f(x)=0\) has the \(k\) roots \(\xi_{1}\), \(\xi_{2}\), \(\ldots\) \(\xi_{k}\), whether equal or distinct, for the domain of \(p\), then its left-hand side is divisible by the product of the \(k\) corresponding linear factors \((x-\xi_{1})(x-\xi_{2})\ldots(x-\xi_{k})\).

We have just proved this theorem for \(k=1\), and by the definition of multiple roots it also holds for an arbitrary \(k\) if \NFolio{HN08}{52}all \(k\) roots are equal to one another. Now suppose the theorem has already been proved for one value of \(k\). If \(\xi_{1}\), \(\xi_{2}\), \(\ldots\) \(\xi_{k}\) are then \(k\) roots of \(f(x)=0\), whether equal or distinct, the equation
\[\EqKey{en-eq-550-4}f(x)=(x-\xi_{1})(x-\xi_{2})\cdots(x-\xi_{k})f_{k+1}(x) \quad (p). \tag{4}\]
holds. We can further assume that each of these roots has already been included as many times as it occurs in \(f(x)\) at all. If \(\xi_{k+1}\) is then a further root of our equation, it is distinct from all of \(\xi_{1}\), \(\xi_{2}\), \(\ldots\) \(\xi_{k}\). Now if we replace \(x\) in equation \Go{en-eq-550-4}{(4)} by \(\xi_{k+1}\), it follows that
\[0=(\xi_{k+1}-\xi_{1})(\xi_{k+1}-\xi_{2})\cdots(\xi_{k+1}-\xi_{k})f_{k+1}(\xi_{k+1}) \quad (p),\]
and this product can be zero only if at least one of its factors is zero. But since by hypothesis all the differences \((\xi_{k+1}-\xi_{i})\) are different from zero, we must have \(f_{k+1}(\xi_{k+1})=0\), that is, \(f_{k+1}(x)=(x-\xi_{k+1})f_{k+2}(x)\), and so by \Go{en-eq-550-4}{(4)} we have
\[f(x)=(x-\xi_{1})\cdots(x-\xi_{k})(x-\xi_{k+1})f_{k+2}(x) \quad (p).\]
This proves our assertion by passing from \(k\) to \(k+1\).

If, in particular, our equation has \(n\) roots \(\xi_{1}\), \(\xi_{2}\), \(\ldots\) \(\xi_{n}\), whether equal or distinct, then
\[\EqKey{en-eq-551-5}f(x)=A_{0}(x-\xi_{1})(x-\xi_{2})\cdots(x-\xi_{n}) \quad (p), \tag{5}\]
where \(A_{0}\) is plainly the coefficient of \(x^{n}\) in \(f(x)\). Thus, since \(f(x)\) can have an \((n+1)\)st root \(\xi_{n+1}\) only if \(A_{0}=0\) in identity \Go{en-eq-551-5}{(5)}, we finally have the theorem:

An equation of degree \(n\) can have no more than \(n\) roots within the domain \(K(p)\), unless all its coefficients are zero.

We can also develop the theory of divisibility of polynomials in full for the domain \(K(p)\) of the \(p\)-adic numbers, since it presupposes only the elementary operations. A function \(f(x)\) is called \Sp{divisible} by another function \(\delta(x)\) if \(f(x)=\delta(x)f_{1}(x)\) and \(f_{1}(x)\) is also a polynomial. A simple division will always show whether \(\delta(x)\) is contained in \(f(x)\) or not.

Two polynomials \(f(x)\) and \(g(x)\) have the common divisor \(\delta(x)\) if \(\delta(x)\) is contained in both \(f(x)\) and \(g(x)\). The common divisors \(\delta(x)\) of \(f(x)\) and \(g(x)\) are precisely the divisors of their greatest common divisor \(d(x)\); as is well known, this can be found by what is called the Euclidean algorithm for finding the greatest common divisor. Taking the proofs in question as known, I will describe the procedure itself \NFolio{HN08}{53}briefly: let \(f(x)\) and \(g(x)\) be of degrees \(\mu\) and \(\nu\), respectively, and let \(\mu\geqq\nu\). By successive divisions I then form the equations
\[\EqKey{en-eq-554-6}\begin{aligned} f(x) &= g(x)g_{1}(x)+h(x), \\ g(x) &= h(x)h_{1}(x)+k(x), \\ h(x) &= k(x)k_{1}(x)+l(x), \\ \vdots \quad & \\ q(x) &= r(x)r_{1}(x)+s(x), \\ r(x) &= s(x)s_{1}(x), \end{aligned} \quad (p), \tag{6}\]
where, for example, \(g_{1}(x)\) is the quotient and \(h(x)\) the remainder when \(f(x)\) is divided by \(g(x)\). Since the degrees of the remainders \(h(x)\), \(k(x)\), \(l(x)\), \(\ldots\) steadily decrease, the process must come to an end after a finite number of divisions, and it is then easy to show that the last nonzero remainder \(s(x)=d(x)\) is the greatest common divisor we are looking for of \(f(x)\) and \(g(x)\). If this divisor \(d(x)\) is of degree zero, and so is a number, then \(f(x)\) and \(g(x)\) are called \Sp{coprime} or \Sp{relatively prime}.

If we write equations \Go{en-eq-554-6}{(6)} in the form
\[\begin{gathered} h(x)=f(x)-g(x)g_{1}(x), \\ k(x)=g(x)-h(x)h_{1}(x), \\ \hdotsfor{1} \\ s(x)=q(x)-r(x)r_{1}(x), \end{gathered} \quad (p), \tag{6a}\]
then by successively eliminating \(h(x)\), \(k(x)\), \(\ldots\) we end up with a homogeneous linear expression for the greatest common divisor \(s(x)=d(x)\) in terms of \(f(x)\) and \(g(x)\), which can be written in the form
\[\EqKey{en-eq-555-7}f(x)\overline{g}(x)+g(x)\overline{f}(x)=d(x) \quad (p). \tag{7}\]

Thus, if \(f(x)\) and \(g(x)\) are two arbitrary polynomials and \(d(x)\) is their greatest common divisor for the domain of \(p\), we can always determine two multipliers \(\overline{f}(x)\) and \(\overline{g}(x)\) so that equation \Go{en-eq-555-7}{(7)} holds identically.

If, in particular, \(f(x)\) and \(g(x)\) are coprime, so that their greatest common divisor \(d(x)=d\) is a number, we can divide equation \Go{en-eq-555-7}{(7)} by \(d\). If we then replace the multipliers \(\frac{\overline{f}(x)}{d}\) and \(\frac{\overline{g}(x)}{d}\) by \(\overline{f}(x)\) and \(\overline{g}(x)\) again, we get the more special theorem:

If \(f(x)\) and \(g(x)\) are two coprime polynomials, we can determine two multipliers \(\overline{f}(x)\) and \(\overline{g}(x)\) by rational operations so that
\[f(x)\overline{g}(x)+g(x)\overline{f}(x)=1. \tag{7a}\]

\NFolio{HN08}{54}\Head{\SecKey{B3-s3}\HeadMark{B3-h559}{§ 3. The Resultant of Two Functions}§ 3. The Resultant of Two Functions.}
Using the results found in the preceding section, we will now give an expression \(R(f, g)\) formed from the coefficients of two functions
\[\begin{aligned} f(x) &= A_{0}x^{\mu}+A_{1}x^{\mu-1}+\cdots+A_{\mu}, \\ g(x) &= B_{0}x^{\nu}+B_{1}x^{\nu-1}+\cdots+B_{\nu} \end{aligned}, \tag{1}\]
whose vanishing is the necessary and sufficient condition for the two functions to have a common divisor. This expression is called \Sp{the resultant} of the two functions and is of particular importance in what follows.

The two functions \(f(x)\) and \(g(x)\) have a common divisor if and only if two multipliers \(f_{1}(x)\) and \(g_{1}(x)\) of degrees less than \(\mu\) and \(\nu\), respectively, can be chosen so that
\[\EqKey{en-eq-561-2}f(x)g_{1}(x)+g(x)f_{1}(x)=0 \quad (p). \tag{2}\]

For if \(d(x)\) is that common divisor and we set
\[f(x)=d(x)f_{1}(x), \quad g(x)=-d(x)g_{1}(x),\]
the equation above follows immediately on eliminating \(d(x)\). Conversely, if equation \Go{en-eq-561-2}{(2)} holds and we assume that \(f(x)\) and \(g(x)\) are coprime, then, as shown above, we can determine two other multipliers \(\overline{f}(x)\) and \(\overline{g}(x)\) so that
\[\EqKey{en-eq-562-2a}f(x)\overline{g}(x)+g(x)\overline{f}(x)=1 \quad (p). \tag{2a}\]
Now if we eliminate \(f(x)\) from \Go{en-eq-561-2}{(2)} and \Go{en-eq-562-2a}{(2a)}, we would get
\[\EqKey{en-eq-562-2b}g(x)(f_{1}(x)\overline{g}(x)-g_{1}(x)\overline{f}(x))=-g_{1}(x) \quad (p); \tag{2b}\]
so either \(g_{1}(x)\) would have to be divisible by \(g(x)\), which is impossible since \(g_{1}(x)\) has degree at most \(\nu-1\), or the coefficient of \(g(x)\) in \Go{en-eq-562-2b}{(2b)} would have to be zero. But this too is impossible, since then \(g_{1}(x)\) would also be zero.

Now let
\[\begin{aligned} f_{1}(x) &= C_{0}x^{\mu-1}+C_{1}x^{\mu-2}+\cdots+C_{\mu-1}, \\ g_{1}(x) &= D_{0}x^{\nu-1}+D_{1}x^{\nu-2}+\cdots+D_{\nu-1} \end{aligned} \tag{3}\]
be two as yet unknown functions of degrees \(\mu-1\) and \(\nu-1\), respectively. If we try to determine the coefficients \(C_{i}\) and \(D_{k}\) so that equation \Go{en-eq-561-2}{(2)} holds identically, we get just as many homogeneous linear equations for these \(\mu+\nu\) coefficients: \NFolio{HN08}{55}\[\begin{array}{lll} A_{0}D_{0} & +B_{0}C_{0} & =0, \\ A_{1}D_{0}+A_{0}D_{1} & +B_{1}C_{0}+B_{0}C_{1} & =0, \\ \hdotsfor{3} \\ \hdotsfor{3} \end{array}. \tag{4}\]
These say that the coefficients of \(x^{\mu+\nu-1}\), \(x^{\mu+\nu-2}\), \(\cdots\), \(x\), \(1\) must each be zero. But since such a system of equations can be satisfied by values of the unknowns \(C_{i}\), \(D_{k}\) that do not all vanish if and only if its determinant is zero, the vanishing of that determinant gives the necessary and sufficient condition for \(f(x)\) and \(g(x)\) to have a common divisor. The determinant is therefore the resultant we are looking for.

If we now interchange its rows and columns, the elimination resultant of the two functions \(f(x)\) and \(g(x)\) can be written as follows:
\[R(f, g)=\left|\begin{array}{ll} A_{0}, & A_{1}, \ldots A_{\mu}\ 0\ldots\ldots 0 \\ 0 & A_{0}, A_{1}\ldots A_{\mu}\ldots\ldots 0 \\ \vdots & \\ 0 & 0\ldots 0\ A_{0}, A_{1}\ldots\ldots A_{\mu} \\ B_{0}, & B_{1}, \ldots\ldots B_{\nu}\ 0\ldots 0 \\ 0 & B_{0}, B_{1}\ldots\ldots B_{\nu}\ldots 0 \\ \vdots & \\ 0 & 0\ldots 0\ B_{0}, B_{1}\ldots\ldots B_{\nu}. \end{array}\right|\begin{array}{l} \left.\vphantom{\begin{array}{l} A_{0} \\ 0 \\ \vdots \\ 0 \end{array}}\right\}(\nu\text{ rows}) \\ \left.\vphantom{\begin{array}{l} B_{0} \\ 0 \\ \vdots \\ 0 \end{array}}\right\}(\mu\text{ rows}) \end{array}. \tag{5}\]

From this form of the resultant I first draw some conclusions that will be used later. Let, in particular,
\[f(x)=x-\xi\]
be a linear function, so that
\[A_{0}=1, \quad A_{1}=-\xi, \quad \mu=1.\]
Then
\[R(x-\xi, g(x))=\begin{vmatrix} 1, & -\xi & 0 & \ldots & & 0 \\ 0 & 1, & -\xi & \ldots & & 0 \\ \vdots & & & & & \\ 0 & 0 & 0 & \ldots & 1, & -\xi \\ B_{0} & B_{1} & B_{2} & \ldots & B_{\nu-1}, & B_{\nu} \end{vmatrix}. \tag{5a}\]
It is very easy to see that the determinant on the right has value \(g(\xi)\). For if we add the first column multiplied by \(\xi\) to the second, then add the second column multiplied by \(\xi\) to the third, and continue in this way, all the entries \NFolio{HN08}{56}\(-\xi\) to the right of the diagonal eventually drop out, and the determinant takes the value
\[R((x-\xi), g(x))=\begin{vmatrix} 1 & 0 & 0 & \ldots & 0 & 0 \\ 0 & 1 & 0 & \ldots & 0 & 0 \\ \vdots & & & & & \\ 0 & 0 & 0 & \ldots & 1 & 0 \\ \overline{B}_{0} & \overline{B}_{1} & \overline{B}_{2} & \ldots & \overline{B}_{\nu-1} & \overline{B}_{\nu} \end{vmatrix}=\overline{B}_{\nu},\]
where in general \(\overline{B}_{i}\) is the value into which \(B_{i}\) is changed by these operations. But since plainly
\[\overline{B}_{\nu}=B_{0}\xi^{\nu}+B_{1}\xi^{\nu-1}+\cdots+B_{\nu}=g(\xi),\]
we do indeed get
\[R(x-\xi, g(x))=g(\xi). \tag{6}\]
In fact, \(g(\xi)\) is zero if and only if \(x-\xi\) and \(g(x)\) have the common divisor \(x-\xi\).

A particularly important special case of resultants arises when we assume that the second function
\[g(x)=f'(x)=\mu A_{0}x^{\mu-1}+(\mu-1)A_{1}x^{\mu-2}+\cdots+A_{\mu-1}\]
is the derivative of the first. This resultant
\[R(f(x), f'(x))=\left|\begin{array}{l} A_{0}\ldots\ldots A_{\mu}\ 0\ldots\ldots 0 \\ 0\ A_{0}\ldots\ldots A_{\mu}\ldots\ldots 0 \\ \hdotsfor{1} \\ 0\ 0\ldots A_{0}\ldots\ldots A_{\mu} \\ \mu A_{0}\ldots\ldots A_{\mu-1}\ 0\ldots\ldots 0 \\ 0\ \mu A_{0}\ldots\ldots A_{\mu-1}\ldots 0 \\ \quad\quad\ddots \\ 0\ 0\ldots\ldots\mu A_{0}\ldots A_{\mu-1} \end{array}\right|\begin{array}{l} \left.\vphantom{\begin{array}{l} A_{0} \\ 0 \\ \vdots \\ 0 \end{array}}\right\}(\mu-1)\text{ rows} \\ \left.\vphantom{\begin{array}{l} A_{0} \\ 0 \\ \ddots \\ 0 \end{array}}\right\}\mu\text{ rows} \end{array} \tag{7}\]
is called \Sp{the discriminant of the function} \(f(x)\) and is denoted by \(D(f(x))\). Thus it vanishes if and only if \(f(x)\) has a common divisor with its derivative, and this always happens if \(f(x)\) has even a single square factor. For if this is the case and
\[f(x)=(d(x))^{2}f_{1}(x),\]
then the derivative
\[f'(x)=2d(x)d'(x)f_{1}(x)+(d(x))^{2}f_{1}'(x)\]
is plainly divisible by \(d(x)\) as well; that is, we do indeed have
\[R(f(x), f'(x))=0.\]

\NFolio{HN08}{57}\Head{\SecKey{B3-s4}\HeadMark{B3-h567}{§ 4. Elementary Properties of Resultants and Discriminants}§ 4. Elementary Properties of Resultants and Discriminants.}
I first give some simple properties of the resultant \(R(f, g)\) that can be read off almost immediately from the form of the determinant \Go{en-eq-577-5}{(5)} on p. 55 that represents it.

I. If we interchange the first function \(f(x)\) and the second function \(g(x)\) in this determinant, we get at once
\[\EqKey{en-eq-569-1}R(g, f)=(-1)^{\mu\nu}R(f, g), \tag{1}\]
since this interchange plainly corresponds to \(\mu\nu\) interchanges of rows in the determinant.

II. Suppose further that \(\nu>\mu\). If we form the elimination resultant
\[R(f(x), g(x)+cx^{\nu-\mu-\lambda}f(x))\]
of the two functions
\[\begin{gathered} f(x)=A_{0}x^{\mu}+A_{1}x^{\mu-1}+\cdots+A_{\mu}, \\ \overline{g}(x)=g(x)+cx^{\nu-\mu-\lambda}f(x)=B_{0}x^{\nu}+\cdots+(B_{\lambda}+cA_{0})x^{\nu-\lambda}+ \\ +(B_{\lambda+1}+cA_{1})x^{\nu-\lambda-1}+\cdots, \end{gathered}\]
where \(\lambda\) can be any of the numbers \(0\), \(1\), \(\ldots\), \(\nu-\mu\), the coefficients of \(\overline{g}(x)\) differ from the corresponding coefficients of \(g(x)\) only in that \(B_{\lambda}\), \(B_{\lambda+1}\), \(\ldots\) \(B_{\lambda+\mu}\) are increased by \(cA_{0}\), \(cA_{1}\), \(\ldots\) \(cA_{\mu}\), respectively. The determinant for \(R(f, \overline{g})\) is thus found simply from \(R(f, g)\) in \Go{en-eq-577-5}{(5)} by adding to the first, second, \(\ldots\), \(\mu\)th of the \(B\) rows, respectively, \(c\) times the \((\lambda+1)\)st, \((\lambda+2)\)nd, \(\ldots\), \((\lambda+\mu)\)th of the \(A\) rows. But these operations do not change the value of a determinant, so we get the equation
\[R(f(x), g(x)+cx^{\nu-\mu-\lambda}f(x))=R(f(x), g(x)).\]

Now let, more generally,
\[h(x)=C_{0}x^{\nu-\mu}+C_{1}x^{\nu-\mu-1}+\cdots+C_{\nu-\mu}\]
be an arbitrary polynomial of degree no greater than \((\nu-\mu)\). It follows at once from the theorem just proved that
\[R(f(x), g(x)+h(x)f(x))=R(f(x), g(x)), \tag{2}\]
for we need only apply that theorem in succession for
\[\lambda=0, 1, \ldots\nu-\mu\]
to prove the last equation. The same theorem also holds when \(h(x)\) is a polynomial in \(x\) of arbitrary degree, except that in this case a certain power of \(A_{0}\) or \(B_{0}\), as the case may be, appears as an additional factor. The simple proof of this fact, which proceeds by an entirely analogous argument, may be left to the reader.

III. The following third property of the resultant can be proved almost as simply.

\NFolio{HN08}{58}If
\[\begin{aligned} h(x) &= H_{0}x^{\alpha}+H_{1}x^{\alpha-1}+\cdots+H_{\alpha}, \\ k(x) &= K_{0}x^{\beta}+K_{1}x^{\beta-1}+\cdots+K_{\beta} \end{aligned}\]
are two arbitrary functions, the equation
\[\EqKey{en-eq-573-3}R(h(x)k(x), g(x))=R(h(x), g(x))\cdot R(k(x), g(x)). \tag{3}\]
holds. To prove this theorem, we write the two resultants on the right-hand side of \Go{en-eq-573-3}{(3)}, following E. \Sp{Netto}, Algebra, § 152, as determinants of order \((\alpha+\beta+\nu)\) and prove that their product, formed by the rule for multiplying determinants, is equal to the resultant on the left. We have, in fact,
\[B_{\nu}^{\beta}\cdot R(h(x), g(x))=\left|\begin{array}{lll|lll} H_{0} & \ldots\ldots H_{\alpha} & \ldots & & & \\ \vdots & & & & & \\ 0 & \ldots H_{0}\ldots\ldots & H_{\alpha} & \ldots & \ldots & \ldots \\ B_{0} & \ldots\ldots B_{\nu} & \ldots & \ldots & \ldots & \ldots \\ \vdots & & & & & \\ 0 & \ldots B_{0}\ldots\ldots & B_{\nu} & \ldots & \ldots & \ldots \\ \cline{1-3} 0 & \quad 0\ldots\ldots & \multicolumn{1}{l}{0} & B_{\nu} & & \\ & & \multicolumn{1}{l}{} & & \ddots & \\ 0 & \ldots 0\ldots\ldots & \multicolumn{1}{l}{0} & & & B_{\nu} \end{array}\right|\begin{array}{l} \left.\vphantom{\begin{array}{l} H_{0} \\ \vdots \\ 0 \end{array}}\right\}\nu\text{ rows} \\ \left.\vphantom{\begin{array}{l} B_{0} \\ \vdots \\ 0 \end{array}}\right\}\alpha\text{ rows} \\ \left.\vphantom{\begin{array}{l} 0 \\ \ddots \\ 0 \end{array}}\right\}\beta\text{ rows} \end{array}\]
for the determinant on the right is formed from the determinant for \(R(h(x), g(x))\) by bordering it with \(\beta\) rows and columns that contain the entry \(B_{\nu}\) only on the diagonal and nothing but zeros elsewhere. It is just as easy to see that
\[K_{0}^{\alpha}\cdot R(k(x), g(x))=\left|\begin{array}{lll|lll} K_{0} & \ldots K_{\beta} & \multicolumn{1}{l}{} & & & \\ & K_{0}\ldots\ldots & \multicolumn{1}{l}{K_{\beta}} & & & \\ & \quad\ddots & \multicolumn{1}{l}{} & & & \\ & & \multicolumn{1}{l}{K_{0}} & \ldots\ldots K_{\beta} & & \\ \cline{4-6} & & & K_{0} & \ldots\ldots K_{\beta} & \\ & & & \quad\ddots & & \\ & & & & K_{0}\ldots & K_{\beta} \\ & & & B_{0} & \ldots\ldots B_{\nu} & \\ & & & \quad\ddots & & \\ & & & & B_{0}\ldots\ldots & B_{\nu} \end{array}\right|\begin{array}{l} \left.\vphantom{\begin{array}{l} K_{0} \\ K_{0} \\ \ddots \\ K_{0} \end{array}}\right\}\alpha\text{ rows} \\ \left.\vphantom{\begin{array}{l} K_{0} \\ \ddots \\ K_{0} \end{array}}\right\}\nu\text{ rows} \\ \left.\vphantom{\begin{array}{l} B_{0} \\ \ddots \\ B_{0} \end{array}}\right\}\beta\text{ rows} \end{array}\]
for here the subdeterminant formed by the last \((\nu+\beta)\) rows and columns is equal to \(R(k(x), g(x))\), and the \(\alpha\) bordering columns and rows are attached to it on the left and above.

\NFolio{HN08}{59}If we now multiply these two determinants in the usual way, multiplying the rows of the first by the columns of the second, we get a determinant of order \((\alpha+\beta+\nu)\) whose first \(\nu\) rows agree completely with those of the resultant of
\[h(x)k(x)=H_{0}K_{0}x^{\alpha+\beta}+(H_{0}K_{1}+H_{1}K_{0})x^{\alpha+\beta-1}+\cdots+H_{\alpha}K_{\beta}\]
and \(g(x)\); but the last \(\alpha+\beta\) rows, too, can readily be turned into the corresponding rows of that resultant \(R(h(x)k(x), g(x))\) by combining rows and taking out a factor of \(K_{0}^{\alpha}B_{\nu}^{\beta}\). And that completes the proof of the theorem.

By the interchange theorem (I), the same equation also holds if it is the second function \(g(x)\) that is equal to a product of two factors of lower degree, and the theorem can plainly be extended to more than two factors.

I first give some simple applications of this important theorem. If \(f(x)=(f_{0}(x))^{s}\) is a power of another function, it follows from the theorem just proved that
\[R(f_{0}(x)^{s}, g(x))=R(f_{0}(x), g(x))^{s}, \tag{4}\]
and hence, in particular, for \(f_{0}(x)=x-\xi\), by \Go{en-eq-579-6}{(6)} on p. 56,
\[R((x-\xi)^{s}, g(x))=g(\xi)^{s}. \tag{4a}\]

The expression for the resultant of two functions becomes particularly simple if one of them, say the first, splits entirely into linear factors. For if
\[f(x)=(x-\xi_{1})(x-\xi_{2})\cdots(x-\xi_{\mu}),\]
theorem \Go{en-eq-573-3}{(3)} gives
\[\EqKey{en-eq-577-5}\begin{aligned} R(f(x), g(x)) &= R\left(\prod_{i}(x-\xi_{i}), g(x)\right)=\prod_{i}R(x-\xi_{i}, g(x)) \\ &= \prod_{i}g(\xi_{i})=g(\xi_{1})g(\xi_{2})\cdots g(\xi_{\mu}). \end{aligned} \tag{5}\]
If \(g(x)\), too, is equal to the product of \(\nu\) linear factors, so that
\[g(x)=B_{0}(x-\eta_{1})(x-\eta_{2})\cdots(x-\eta_{\nu}),\]
the formula just found gives
\[R(f(x), g(x))=B_{0}^{\mu}\cdot\prod_{i=1}^{\mu}\prod_{k=1}^{\nu}(\xi_{i}-\eta_{k}).\]

If we also take the coefficient \(A_{0}\) in \(f(x)\) to be different from one, the interchange theorem \Go{en-eq-569-1}{(1)} readily gives the general theorem:

\NFolio{HN08}{60}The resultant of two functions that can be decomposed into linear factors,
\[f(x)=A_{0}(x-\xi_{1})\cdots(x-\xi_{\mu}), \quad g(x)=B_{0}(x-\eta_{1})\cdots(x-\eta_{\nu}),\]
is given by the simple equations
\[\EqKey{en-eq-579-6}\begin{aligned} R(f(x), g(x)) &= A_{0}^{\nu}B_{0}^{\mu}\prod_{i=1}^{\mu}\prod_{k=1}^{\nu}(\xi_{i}-\eta_{k})=A_{0}^{\nu}\cdot\prod_{i=1}^{\mu}g(\xi_{i}) \\ &= (-1)^{\mu\nu}\cdot B_{0}^{\mu}\prod_{k=1}^{\nu}f(\eta_{k}) \end{aligned}. \tag{6}\]

In these forms we can see at once that \(R(f, g)\) vanishes if and only if \(f(x)\) and \(g(x)\) have at least one linear factor in common, that is, if at least one \(\xi_{i}=\eta_{k}\). The three fundamental properties of the resultant proved above by determinant arguments, very simple ones to be sure, all become trivial in this case as well. Only later will we prove that \Sp{every} function \(f(x)\) with arbitrary \(p\)-adic coefficients can be decomposed in just one way into a product of \(p\)-adic linear factors \(x-\xi_{i}\). But since it is precisely these three properties of the resultant that we will use to prove this, we have proved them directly here.

A result particularly important for the investigations that follow comes from applying the theorems just proved to discriminants, which are, after all, special resultants.

If
\[f(x)=h(x)k(x)\]
is a function of degree \(n\) equal to the product of two factors of degrees \(\alpha\) and \(\beta\), the theorems mentioned give the equation
\[\begin{aligned} D(f(x)) &= R(f(x), f'(x))=R(h(x)k(x), h(x)k'(x)+k(x)h'(x)) \\ &= R(h(x), h(x)k'(x)+k(x)h'(x))\cdot R(k(x), h(x)k'(x)+k(x)h'(x)) \\ &= R(h(x), k(x)h'(x))\cdot R(k(x), h(x)k'(x)) \\ &= R(h(x), h'(x))\cdot R(k(x), k'(x))\cdot R(h(x), k(x))\cdot R(k(x), h(x)), \end{aligned}\]
so the important equation
\[\EqKey{en-eq-582-7}D(h(x)\cdot k(x))=(-1)^{\alpha\beta}D(h(x))D(k(x))R^{2}(h(x), k(x)). \tag{7}\]
holds.

If, in particular,
\[f(x)=A_{0}(x-\xi_{1})\cdots(x-\xi_{\mu})\]
\NFolio{HN08}{61}is a function that splits entirely into linear factors, it follows from equation \Go{en-eq-579-6}{(6)} on p. 60 that
\[\begin{aligned} D(f(x))=R(f(x), f'(x)) &= A_{0}^{\mu-1}f'(\xi_{1})f'(\xi_{2})\cdots f'(\xi_{\mu}) \\ &= A_{0}^{2\mu-1}(\xi_{1}-\xi_{2})(\xi_{1}-\xi_{3})\cdots(\xi_{\mu}-\xi_{\mu-1}), \end{aligned} \tag{8}\]
or, collecting the factors that differ only in sign,
\[D(f(x))=(-1)^{\frac{\mu(\mu-1)}{2}}\cdot A_{0}^{2\mu-1}(\xi_{1}-\xi_{2})^{2}(\xi_{1}-\xi_{3})^{2}\cdots(\xi_{\mu-1}-\xi_{\mu})^{2}. \tag{8a}\]
Here we see at once that \(D(f(x))\) vanishes if and only if at least two of the \(\mu\) roots \(\xi_{1}\), \(\ldots\) \(\xi_{\mu}\) are equal to one another. Under this assumption equation \Go{en-eq-582-7}{(7)}, too, is almost evidently correct; I will, however, leave its proof to the reader.

\selectlanguage{english}\frenchspacing
\UnitStart{B4}{CHAPTER 4}{Factoring polynomials}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~62--94}
\PaperTitle{\NFolio{HN08}{62}Chapter Four.\NL The Decomposition of Polynomials with \(p\)-Adic Coefficients into Their Irreducible Factors.}
\Head{\SecKey{B4-s1}\HeadMark{B4-h584}{§ 1. Proof of a Lemma}§ 1. Proof of a Lemma.}
I will now use the determinant form of the resultant \(R(f, g)\) to prove a theorem of fundamental importance for what follows.

Let
\[\begin{aligned} f(x) &= A_{0}x^{\mu}+A_{1}x^{\mu-1}+\cdots+A_{\mu}, \\ g(x) &= B_{0}x^{\nu}+B_{1}x^{\nu-1}+\cdots+B_{\nu} \end{aligned} \tag{1}\]
again be two coprime polynomials in \(x\) of degrees \(\mu\) and \(\nu\), with integral \(p\)-adic coefficients. Their resultant,
\[R(f, g)=p^{\varrho}E, \tag{2}\]
is then a nonzero integral \(p\)-adic number; let \(\varrho\) be its order number.

Now let
\[F(x)=F_{0}x^{\mu+\nu-1}+F_{1}x^{\mu+\nu-2}+\cdots+F_{\mu+\nu-1} \tag{3}\]
be an arbitrary function with integral \(p\)-adic coefficients. We can always determine, and in just one way, two multipliers
\[\begin{aligned} f_{1}(x) &= C_{0}x^{\mu-1}+C_{1}x^{\mu-2}+\cdots+C_{\mu-1}, \\ g_{1}(x) &= D_{0}x^{\nu-1}+D_{1}x^{\nu-2}+\cdots+D_{\nu-1} \end{aligned}\]
of degrees \((\mu-1)\) and \((\nu-1)\), respectively, with \(p\)-adic coefficients, so that
\[\EqKey{en-eq-587-4}f(x)g_{1}(x)+g(x)f_{1}(x)=F(x). \tag{4}\]
For if we multiply out the left-hand side and equate the coefficients of \(x^{\mu+\nu-1}\), \(x^{\mu+\nu-2}\), \(\ldots\) \(x\), \(1\) on the two sides, then just as on p. 55 we get the \(\mu+\nu\) equations: \NFolio{HN08}{63}\[\EqKey{en-eq-587-4a}\begin{array}{lll} A_{0}D_{0} & +B_{0}C_{0} & =F_{0}, \\ A_{1}D_{0}+A_{0}D_{1} & +B_{1}C_{0}+B_{0}C_{1} & =F_{1}, \\ \hdotsfor{3} \end{array}. \tag{4a}\]
Their determinant is precisely the resultant \(R(f, g)\) and is therefore different from zero. So however the coefficients \(F_{i}\) of \(F(x)\) are chosen, this function can always be expressed in just one way in the form \Go{en-eq-587-4}{(4)}.

The linear equations \Go{en-eq-587-4a}{(4a)} give the coefficients \(C_{i}\) and \(D_{k}\) as fractions whose common denominator is the resultant \(R(f, g)=p^{\varrho}E\) and whose numerators are homogeneous linear functions of \(F_{0}\), \(F_{1}\), \(\ldots\) \(F_{\mu+\nu-1}\) with integral coefficients. So if \(F(x)\) has numerical divisor \(p^{r}\), that is, if
\[F(x)=p^{r}F_{0}(x),\]
where \(F_{0}(x)\) is a primitive function, all the coefficients \(F_{i}\) are divisible by \(p^{r}\). Hence all the coefficients \(C_{i}\) and \(D_{k}\) are divisible by at least \(p^{r-\varrho}\), that is, the multipliers \(f_{1}(x)\) and \(g_{1}(x)\) have numerical divisors at least \(p^{r-\varrho}\). So if \(r\geqq\varrho\), the multipliers \(f_{1}(x)\) and \(g_{1}(x)\) are certain to have integral \(p\)-adic coefficients as well. This gives the following important theorem:

If \(f(x)\) and \(g(x)\) are two coprime polynomials with integral coefficients, of degrees \(\mu\) and \(\nu\), whose elimination resultant has order number \(\varrho\), then every function
\[F(x)=p^{r}F_{0}(x) \tag{3}\]
whose degree is less than \(\mu+\nu\) and whose numerical divisor \(p^{r}\) is equal to or greater than \(p^{\varrho}\) can be written in just one way in the form
\[F(x)=f(x)g_{1}(x)+g(x)f_{1}(x), \tag{4}\]
with the degrees of the multipliers \(f_{1}(x)\) and \(g_{1}(x)\) less than \(\mu\) and \(\nu\), respectively, and their numerical divisors at least \(p^{r-\varrho}\).

\Head{\SecKey{B4-s2}\HeadMark{B4-h590}{§ 2. Primary and Irreducible Functions with p-Adic Coefficients}§ 2. Primary and Irreducible Functions with \(p\)-Adic Coefficients.}
The lemma proved in the preceding section now makes it possible to decompose polynomials in \(x\) into their simplest constituents, the irreducible \(p\)-adic factors. In keeping with the definitions of ordinary algebra, we call a function \(f(x)\) \Sp{indecomposable or irreducible in the} \NFolio{HN08}{64}\Sp{domain of the \(p\)-adic numbers} if it cannot be decomposed into factors of lower degree with \(p\)-adic coefficients. Thus, for example, all linear factors \(Ax-B\) are plainly irreducible. The quadratic function \(x^{2}-A\), on the other hand, is irreducible for the domain of \(p\) only if the square root of \(A\) cannot be extracted in that domain. Thus, for example,
\[x^{2}+1=(x-2,121\cdots)(x-3,323\cdots) \quad (5)\]
is decomposable within \(K(5)\), whereas \(x^{2}-2\) is indecomposable in the same domain. Further,
\[x^{3}-2=(x-3,0221\cdots)(x^{2}+3,0221\cdots x+4,1240\cdots) \quad (5)\]
is decomposable within \(K(5)\), whereas the function of degree two on the right-hand side is irreducible for this domain. The examples show that a function irreducible for the domain \(K(1, x)\) can still split into factors of lower degree within the domain of the \(p\)-adic numbers, for here the restriction that the coefficients be rational, that is, periodic \(p\)-adic numbers, no longer applies. Our notion of irreducibility is thus narrower than the ordinary one.

To begin with, an irreducible function is determined only up to a multiplicative numerical factor. We will fix this numerical factor too, once and for all, for every reducible and irreducible function, by designating a particular one of these various functions as \Sp{primary}:

A function
\[F(x)=p^{\alpha}x^{m}+A_{1}x^{m-1}+\cdots+A_{m} \tag{1}\]
is to be called primary if it is primitive and if, at the same time, the coefficient of the highest power, \(A_{0}=p^{\alpha}\), is a pure power of \(p\).

Every function \(F(x)\) can then plainly be written in just one way in the form
\[F(x)=A\cdot F_{0}(x), \tag{1a}\]
where \(A=p^{\delta}\cdot E\) is a numerical factor and \(F_{0}(x)\) is a primary function. The product
\[F_{0}(x)G_{0}(x)=(p^{\alpha}x^{m}+\cdots)(p^{\beta}x^{n}+\cdots)=p^{\alpha+\beta}x^{m+n}+\cdots\]
of two primary functions is again primary, since it too has no numerical divisor. Finally, if a primary function \(F_{0}(x)\) splits into a product of two factors of lower degree, that is, if
\[\EqKey{en-eq-594-2}F_{0}(x)=f(x)g(x), \tag{2}\]
\NFolio{HN08}{65}the same function is also equal to the product of two \Sp{primary} factors of the same degrees. Indeed, suppose \(f(x)\) is not yet primary, and let \(f(x)=af_{0}(x)\), where \(f_{0}(x)\) is primary. If we then write \Go{en-eq-594-2}{(2)} in the form
\[F_{0}(x)=f_{0}(x)(ag(x))=f_{0}(x)g_{0}(x),\]
\(ag(x)=g_{0}(x)\) must also be primary. For one thing, \(g_{0}(x)\) has no numerical divisor, since otherwise the product \(f_{0}(x)g_{0}(x)\) would have the same numerical divisor. For another, comparing coefficients in the equation
\[(p^{\alpha}x^{n}+\cdots)=(p^{\beta}x^{\mu}+\cdots)(g_{0}x^{\nu}+g_{1}x^{\nu-1}+\cdots)\]
shows that the coefficient \(g_{0}=p^{\gamma}\) must be a pure power of \(p\).

If in particular \(p^{\alpha}=1\), comparing coefficients shows that we must also have \(p^{\beta}=p^{\gamma}=1\); but if \(p^{\alpha}>1\), at least one of the two powers \(p^{\beta}\) and \(p^{\gamma}\) must still be greater than one.

The same theorems now hold for irreducible functions \(P(x)\) with \(p\)-adic coefficients as for those with rational coefficients; we will derive the following in particular:

I) An irreducible \(p\)-adic function \(P(x)\) either is a divisor of another function \(F(x)\) or is coprime to it.

For if \(P(x)\) and \(F(x)\) had a common divisor, we could find their greatest common divisor \(D(x)\) by rational operations using the Euclidean algorithm, and \(D(x)\) would also be a polynomial with \(p\)-adic coefficients. But then, contrary to our hypothesis, \(P(x)=D(x)\overline{P}(x)\) would be expressed as a product of two functions of lower degree.

II) An irreducible function divides the product of two or more functions only if it divides one of those factors.

For if \(f(x)\cdot f_{1}(x)\) contains the divisor \(P(x)\) but \(f(x)\) does not, then \(f(x)\) and \(P(x)\) are coprime; so we can determine polynomials \(\overline{f}(x)\) and \(\overline{P}(x)\) so that
\[f(x)\overline{f}(x)+P(x)\overline{P}(x)=1 \quad (p).\]
Multiplying this equation by \(f_{1}(x)\) gives
\[(f(x)\cdot f_{1}(x))\overline{f}(x)+P(x)f_{1}(x)\overline{P}(x)=f_{1}(x) \quad (p),\]
and here by hypothesis the left-hand side is divisible by \(P(x)\), so \(f_{1}(x)\) too must be a multiple of \(P(x)\).

III) Two products of irreducible functions can be equal only if they are identical.

\NFolio{HN08}{66}For suppose
\[AP_{1}(x)P_{2}(x)\cdots P_{h}(x)=BQ_{1}(x)Q_{2}(x)\cdots Q_{k}(x) \quad (p),\]
where \(A\) and \(B\) are numbers and the \(P_{i}(x)\) and \(Q_{l}(x)\) are irreducible functions. Then the function \(P_{1}(x)\), for example, must be identical, apart from a numerical factor, with one of the factors \(Q_{l}(x)\), since it is a divisor of the product on the right. But if \(P_{1}(x)\) is, for example, equal to \(Q_{1}(x)\), we can divide the equation above by \(P_{1}(x)\) and then argue in the same way for \(P_{2}(x)\), and so on. In the end we get \(A=B\), and that completes the proof of our assertion.

\Head{\SecKey{B4-s3}\HeadMark{B4-h603}{§ 3. The Decomposition of Polynomials with p-Adic Coefficients into Their Irreducible Factors}§ 3. The Decomposition of Polynomials with \(p\)-Adic Coefficients into Their Irreducible Factors.}
I now prove the theorem that is fundamental to the whole theory:

IV) A function \(F(x)\) with \(p\)-adic coefficients can be decomposed in one and only one way into irreducible \(p\)-adic factors, and there is a finite procedure for calculating these factors to any prescribed accuracy.

Once decomposability has been proved, theorem III) implies that the decomposition into irreducible factors is possible in only one way. Further, we need only give a finite procedure for either decomposing an arbitrary function into \Sp{two} factors of lower degree or proving that such a decomposition is impossible. For if
\[\EqKey{en-eq-606-1}F(x)=f(x)\cdot g(x) \quad (p), \tag{1}\]
we can examine each factor on its own and carry on in the same way until no further decomposition is possible.

For simplicity we will, as we may, assume that the polynomial \(F(x)\) with integral coefficients is primary; let it therefore be
\[F(x)=p^{\alpha_{0}}x^{n}+A_{1}x^{n-1}+\cdots+A_{n}. \tag{2}\]
Then if a decomposition \Go{en-eq-606-1}{(1)} is possible at all, the theorem proved on p. 65 lets us take the two functions \(f(x)\) and \(g(x)\) to be primary as well, so they will have the form
\[\begin{aligned} f(x) &= p^{\beta_{0}}x^{\mu}+B_{1}x^{\mu-1}+\cdots+B_{\mu}, \\ g(x) &= p^{\gamma_{0}}x^{\nu}+C_{1}x^{\nu-1}+\cdots+C_{\nu}. \end{aligned} \tag{3}\]

Now if a decomposition \Go{en-eq-606-1}{(1)} holds for \(F(x)\), then on passing to approximate values we find, for an arbitrarily large \(k\), the congruence
\[F^{(k)}(x)\equiv f^{(k)}(x)\cdot g^{(k)}(x) \quad \ModB{\mon{p^{k+1}}}. \tag{4}\]
\NFolio{HN08}{67}Thus as soon as \(F(x)\) splits into two factors of degrees \(\mu\) and \(\nu\), an analogous decomposition holds for every one of its approximate values \(F^{(k)}(x)\). So our first result is that a decomposition of the primary function \(F(x)\) into two factors of degrees \(\mu\) and \(\nu\) is possible only if every one of its approximate values \(F^{(k)}(x)\) splits modulo \(p^{k+1}\) into two primary factors of the same degrees with integer coefficients.

Whether a polynomial \(F^{(k)}(x)\) with integer coefficients splits at all into two factors for the modulus \(p^{k+1}\) can be decided, for each value of \(k\), by a finite number of trials. We need only write down all the polynomials with integer coefficients of degree \((n-1)\) or less that are incongruent modulo \(p^{k+1}\); there are always finitely many of them. We then multiply every pair whose degrees add to \(n\). If one of those products is congruent to \(F^{(k)}(x)\) modulo \(p^{k+1}\), then \(F^{(k)}(x)\) is decomposable for this modulus. Otherwise \(F^{(k)}(x)\) is indecomposable, and it follows at once that \(F(x)\) cannot be decomposed into two factors of lower degree with integral \(p\)-adic coefficients either. On the other hand, as yet it by no means follows from the decomposability of the approximate function \(F^{(k)}(x)\) modulo \(p^{k+1}\) that \(F(x)\) itself is decomposable. The following considerations, however, will reduce the latter problem entirely to solving the former.

We will assume that the discriminant \(D(F)\) of \(F(x)\) is different from zero. This is no restriction: for if \(D(F)=0\), the function \(F(x)\) has a common divisor \(D(x)\) with its first derivative \(F'(x)\), and we can find it by the Euclidean algorithm. That would give us at once a decomposition of \(F(x)\) into two factors of lower degree. Let, then,
\[D(F)=p^{\delta}E, \tag{5}\]
where the order number \(\delta\) is a nonnegative integer and, we may note in passing, must be equal to or greater than \(\alpha_{0}\). For the determinant form \Go{en-eq-616-7}{(7)} of \(D(F)\) given on p. 56 shows that \(D(F)\) is divisible by \(A_{0}=p^{\alpha_{0}}\), since the only two nonzero entries in the first column are multiples of \(A_{0}\).

Now if \(F^{(r)}(x)\) is an approximate value of \(F(x)\) with index \(r\geqq\delta\), then
\[\EqKey{en-eq-611-4a}D(F^{(r)})\equiv D(F) \quad \ModB{\mon{p^{r+1}}}; \tag{4a}\]
that is, the discriminant of \(F^{(r)}(x)\) also has order exactly \(\delta\).

\NFolio{HN08}{68}The question of whether \(F(x)\) is decomposable is now settled completely by the following important theorem:

If the discriminant of \(F(x)\) has order \(\delta\), then the function \(F(x)\) splits into factors of lower degree if and only if its \(\delta\)th approximate value \(F^{(\delta)}(x)\) splits modulo \(p^{\delta+1}\). More precisely, to every decomposition
\[F^{(\delta)}(x)\equiv\overline{f}(x)\overline{g}(x) \quad \ModB{\mon{p^{\delta+1}}}\]
there corresponds a uniquely determined decomposition of \(F(x)\) into \(p\)-adic factors
\[F(x)=f(x)g(x) \quad (p),\]
with \(\overline{f}(x)\) and \(\overline{g}(x)\) as approximate values of \(f(x)\) and \(g(x)\).

To give the proof in general, I assume that we already know a decomposition
\[\EqKey{en-eq-614-6}F^{(r)}(x)\equiv f_{0}(x)g_{0}(x) \quad \ModB{\mon{p^{r+1}}} \tag{6}\]
of some approximate value of \(F(x)\) into two factors of degrees \(\mu\) and \(\nu\) at an index \(r\) greater than or equal to \(\delta\). I will then show that we can determine two correction functions \(f_{1}(x)\) and \(g_{1}(x)\) of degrees less than \(\mu\) and \(\nu\), and how to determine them, so that for the next approximate value \(F^{(r+1)}(x)\) the corresponding congruence also holds:
\[\EqKey{en-eq-614-6a}F^{(r+1)}(x)\equiv(f_{0}(x)+f_{1}(x))(g_{0}(x)+g_{1}(x)) \quad \ModB{\mon{p^{r+2}}}. \tag{6a}\]
As we will see in a moment, the correction functions \(f_{1}(x)\) and \(g_{1}(x)\) come out with numerical divisors at least \(p^{r+1-\delta}\), that is,
\[f_{1}(x)=p^{r+1-\delta}\mathfrak{f}_{1}(x), \quad g_{1}(x)=p^{r+1-\delta}\mathfrak{g}_{1}(x).\]
If we apply the same procedure in turn for \(r=\delta\), \(\delta+1\), \(\delta+2\) \(\cdots\), we eventually find, to any prescribed accuracy, two well-defined functions
\[\begin{aligned} f(x) &= \mathfrak{f}_{0}(x)+p\mathfrak{f}_{1}(x)+p^{2}\mathfrak{f}_{2}(x)+\cdots \\ g(x) &= \mathfrak{g}_{0}(x)+p\mathfrak{g}_{1}(x)+p^{2}\mathfrak{g}_{2}(x)+\cdots \end{aligned} \quad (p)\]
of degrees \(\mu\) and \(\nu\) in the domain \(K(p, x)\), for which the equation
\[F(x)=f(x)\cdot g(x) \quad (p)\]
holds; and that completes the solution of our problem.

To prove that congruence \Go{en-eq-614-6a}{(6a)} can be derived from \Go{en-eq-614-6}{(6)}, I write the former in the form
\[\begin{aligned} F^{(r+1)}(x)-f_{0}(x)g_{0}(x) &= (F^{(r+1)}(x)-F^{(r)}(x))+(F^{(r)}(x)-f_{0}(x)g_{0}(x)) \\ &\equiv f_{0}(x)g_{1}(x)+f_{1}(x)g_{0}(x)+f_{1}(x)g_{1}(x) \quad \ModB{\mon{p^{r+2}}}. \end{aligned} \tag{6b}\]
\NFolio{HN08}{69}The left-hand side is then a given polynomial with integer coefficients of degree less than \(n=(\mu+\nu)\), since the terms of order \(n\), all equal to \(\pm p^{\alpha_{0}}x^{n}\), cancel. It has numerical divisor \(p^{r+1}\), since this is so for both \(F^{(r+1)}(x)-F^{(r)}(x)\) and \(F^{(r)}(x)-f_{0}(x)g_{0}(x)\); the first follows, of course, from the definition of approximate values, the second from the assumed congruence \Go{en-eq-614-6}{(6)}. If we set this known function equal to \(p^{r+1}\mathfrak{F}_{0}(x)\), we therefore have to determine
\[f_{1}(x)=p^{r+1-\delta}\mathfrak{f}_{1}(x), \quad g_{1}(x)=p^{r+1-\delta}\mathfrak{g}_{1}(x)\]
so that
\[\begin{gathered} p^{r+1-\delta}(f_{0}(x)\mathfrak{g}_{1}(x)+g_{0}(x)\mathfrak{f}_{1}(x))+p^{2r+2-2\delta}\mathfrak{f}_{1}(x)\mathfrak{g}_{1}(x) \\ \equiv p^{r+1}\mathfrak{F}_{0}(x) \quad \ModB{\mon{p^{r+2}}} \end{gathered}\]
holds, or, after dividing by \(p^{r+1-\delta}\), so that
\[\EqKey{en-eq-615-6c}f_{0}(x)\mathfrak{g}_{1}(x)+g_{0}(x)\mathfrak{f}_{1}(x)+p^{r+1-\delta}\mathfrak{f}_{1}(x)\mathfrak{g}_{1}(x)\equiv p^{\delta}\mathfrak{F}_{0}(x) \quad \ModB{\mon{p^{\delta+1}}}. \tag{6c}\]
holds.

But this problem can always be solved. For if \(\varrho\) is the order number of the elimination resultant \(R(f_{0}, g_{0})\) of \(f_{0}\) and \(g_{0}\), equation \Go{en-eq-616-7}{(7)}, proved on p. 60, gives
\[D(f_{0}\cdot g_{0})=\pm D(f_{0})D(g_{0})R^{2}(f_{0}, g_{0}),\]
and together with congruence \Go{en-eq-614-6}{(6)} it gives the new congruence
\[D(F^{(r)}(x))\equiv\pm D(f_{0})D(g_{0})R^{2}(f_{0}, g_{0}) \quad \ModB{\mon{p^{r+1}}}.\]
Since the discriminants \(D(f_{0})\) and \(D(g_{0})\) of \(f_{0}(x)\) and \(g_{0}(x)\) are numbers of nonnegative order, it follows that the order number \(2\varrho\) of \(R^{2}(f_{0}, g_{0})\) is at most equal to the order number \(\delta\) of \(D(F^{(r)})\), that is, we must have
\[\EqKey{en-eq-616-7}\varrho\leqq\frac{\delta}{2}. \tag{7}\]

Consequently the function \(p^{\delta}\mathfrak{F}_{0}(x)\) on the right of congruence \Go{en-eq-615-6c}{(6c)} has degree less than \((\mu+\nu)\) and its numerical divisor is greater than \(p^{\varrho}\). But in this case, by the lemma proved on p. 63, we can determine two multipliers \(\overline{\mathfrak{f}}_{1}(x)\) and \(\overline{\mathfrak{g}}_{1}(x)\), of degrees at most \((\mu-1)\) and \((\nu-1)\), respectively, and with numerical divisors at least \(p^{\delta-\varrho}\), so that for the domain of \(p\) we have
\[f_{0}(x)\overline{\mathfrak{g}}_{1}(x)+g_{0}(x)\overline{\mathfrak{f}}_{1}(x)=p^{\delta}\mathfrak{F}_{0}(x) \quad (p).\]
If we treat this equation as a congruence for the modulus \(p^{\delta+1}\) and denote the \(\delta\)th approximate values of \(\overline{\mathfrak{f}}_{1}(x)\) and \(\overline{\mathfrak{g}}_{1}(x)\) by \(\mathfrak{f}_{1}(x)\) and \(\mathfrak{g}_{1}(x)\), respectively, they too have numerical divisors at least \(p^{\delta-\varrho}\)\Fn{Thus the correction functions \(f_{1}(x)\) and \(g_{1}(x)\) in \Go{en-eq-614-6a}{(6a)} have numerical divisors at least \(p^{r+1-\delta}\cdot p^{\delta-\varrho}=p^{r+1-\varrho}\), so \(f_{0}(x)\) is an approximate value of order \((r-\varrho)\) of \(f(x)=f_{0}(x)+f_{1}(x)+\cdots\).}, and the following congruence holds for them:
\[f_{0}(x)\mathfrak{g}_{1}(x)+g_{0}(x)\mathfrak{f}_{1}(x)\equiv p^{\delta}\mathfrak{F}_{0}(x) \quad \ModB{\mon{p^{\delta+1}}}.\]
\NFolio{HN08}{70}The same functions, however, also satisfy the required congruence \Go{en-eq-615-6c}{(6c)}, for \(\mathfrak{f}_{1}(x)\) and \(\mathfrak{g}_{1}(x)\) are divisible by at least \(p^{\delta-\varrho}\), so the term \(p^{r+1-\delta}\mathfrak{f}_{1}(x)\mathfrak{g}_{1}(x)\) still on the left is divisible by at least \(p^{r+1+\delta-2\varrho}\). Now since by \Go{en-eq-616-7}{(7)} \(\delta-2\varrho\geqq 0\), and by hypothesis \(r\geqq\delta\), that additional term is divisible by at least \(p^{\delta+1}\) and can therefore be dropped.

This completes the solution of the problem of decomposing an arbitrary function of degree \(n\) into irreducible \(p\)-adic factors, and it is easy to carry out such a decomposition. To do so, first find the power \(p^{\delta}\) of \(p\) contained in the discriminant of the given function \(F(x)\) and check whether the \(\delta\)th approximate value \(F^{(\delta)}(x)\) of \(F(x)\) has divisors for the modulus \(p^{\delta+1}\). If it has no divisors, \(F(x)\) is irreducible for the domain of \(p\). But if \(F^{(\delta)}(x)\) is decomposable for the modulus \(p^{\delta+1}\) and \(P_{1}^{0}(x)\) is \Sp{the}, or at least \Sp{a}, divisor of lowest degree, then by the theorem just proved it follows from the congruence
\[F^{(\delta)}(x)\equiv P_{1}^{0}(x)F_{1}^{0}(x) \quad \ModB{\mon{p^{\delta+1}}}\]
that \(F(x)\) has a divisor \(P_{1}(x)\) whose approximate value is \(P_{1}^{0}(x)\); that is, we get an equation
\[\EqKey{en-eq-618-8}F(x)=P_{1}(x)F_{1}(x) \quad (p). \tag{8}\]
The factor \(P_{1}(x)\) determined in this way really is a prime function. For if, say, \(P_{1}(x)\) split into the product \(p_{1}(x)p_{2}(x)\) of two factors of lower degree, then by what precedes \(P_{1}^{0}(x)\) would also be decomposable. Since by hypothesis it is not, \(P_{1}(x)\) must be a prime function. Further, \(P_{1}(x)\) is a prime factor of lowest degree of \(F(x)\), since otherwise \(F^{(\delta)}(x)\) too would have a factor of lower degree modulo \(p^{\delta+1}\). Applying the same procedure to \(F_{1}(x)\) in \Go{en-eq-618-8}{(8)} and continuing in this way, we finally get the complete decomposition of \(F(x)\) into prime factors:
\[F(x)=P_{1}(x)P_{2}(x)\ldots P_{h}(x) \quad (p),\]
where the functions \(P_{i}(x)\) are arranged in increasing order of degree. The uniqueness of this decomposition apart from numerical factors was proved earlier, in III on p. 65.

\Head{\SecKey{B4-s4}\HeadMark{B4-h619}{§ 4. Consequences. Simpler Criteria for the Decomposability of Polynomials. Eisenstein Functions}§ 4. Consequences. Simpler Criteria for the Decomposability of Polynomials. Eisenstein Functions.}
By the fundamental theorem proved in the preceding section, the problem of decomposing a function \(F(x)\) with \(p\)-adic coefficients into its irreducible \(p\)-adic factors is completely solved in theory. But if the order number \(\delta\) of the discriminant \(D(f)\) is rather \NFolio{HN08}{71}large, the decomposition of \(f(x)\) modulo \(p^{\delta+1}\) is not always easy to carry out. For this reason we will consider a few more cases important for what follows, in which either this question can be settled more simply or the irreducibility of the function \(f(x)\) can be recognized directly.

To begin with, the considerations of the preceding section give us the following theorem at once:

If we know that the function \(F(x)\) satisfies a congruence
\[\EqKey{en-eq-622-1}F(x)\equiv f_{0}(x)g_{0}(x) \quad \ModB{\mon{p^{r+1}}} \tag{1}\]
for a power of \(p\) as modulus whose exponent \((r+1)\) is greater than the order number \(2\varrho\) of the square \(R^{2}(f_{0}(x), g_{0}(x))\) of the elimination resultant of the two factors, then there is also a decomposition
\[F(x)=f(x)g(x) \quad (p) \tag{1a}\]
of \(F(x)\) into two \(p\)-adic factors of the same degrees, whose \((r-\varrho)\)th approximate values are \(f_{0}(x)\) and \(g_{0}(x)\), respectively.

In fact, by the note on p. 69, the correction functions \(f_{1}(x)\) and \(g_{1}(x)\) in \Go{en-eq-614-6a}{(6a)} on p. 68, when determined as they were there, have numerical divisors at least \(p^{r+1-\varrho}\). So under our present assumption \(r+1>2\varrho\) they satisfy that congruence \Go{en-eq-614-6a}{(6a)} just as before, since their product \(f_{1}(x)g_{1}(x)\) can again be dropped modulo \(p^{r+2}\).

The most important application of this theorem comes when we take one of the two factors, \(f(x)=x-\xi\), to be linear, that is, when we ask under what condition a given function \(F(x)\) has a \(p\)-adic linear factor \(x-\xi\), or, what amounts to the same thing, when a given equation
\[F(x)=0 \quad (p) \tag{2}\]
has a \(p\)-adic root \(x=\xi\). The following theorem answers this question:

If a positive integer \(\xi_{0}\) can be found such that the quotient
\[\frac{F(\xi_{0})}{(F'(\xi_{0}))^{2}} \tag{3}\]
has positive order, then the equation \(F(x)=0\) has a \(p\)-adic root \(x=\xi\) whose approximate value is \(\xi_{0}\) and which can be calculated to any prescribed accuracy.

\noindent Indeed, let \(F(\xi_{0})\) be divisible by \(p^{r+1}\) but by no higher power. Then for variable \(x\) the congruence
\[\EqKey{en-eq-626-4}F(x)\equiv F(x)-F(\xi_{0})\equiv(x-\xi_{0})g_{0}(x) \quad \ModB{\mon{p^{r+1}}} \tag{4}\]
holds; \NFolio{HN08}{72}that is, \(F(x)\) splits modulo \(p^{r+1}\) into the product of a linear factor and the other factor \(g_{0}(x)\). If, then, \(p^{r+1}\) or \(F(\xi_{0})\) is of higher order than
\[R^{2}(x-\xi_{0}, g_{0}(x))=g_{0}(\xi_{0})^{2}, \tag{5}\]
the general theorem we have just proved says that to the above decomposition modulo \(p^{r+1}\) there corresponds another,
\[F(x)=(x-\xi)g(x) \quad (p),\]
into \(p\)-adic factors. But this condition is satisfied, for if we differentiate congruence \Go{en-eq-626-4}{(4)} with respect to \(x\) and then set \(x=\xi_{0}\), we get
\[F'(\xi_{0})\equiv g_{0}(\xi_{0})\equiv R(x-\xi_{0}, g_{0}(x)) \quad \ModB{\mon{p^{r+1}}};\]
and since by hypothesis \(F'(\xi_{0})^{2}\), and so also \(R^{2}(x-\xi_{0}, g_{0}(x))\), has order less than \((r+1)\), our assertion is fully proved.

Useful as this theorem is in most cases, we nevertheless want to replace it by a substantially sharper one, which can now be derived very simply. The approximate calculation of the \(p\)-adic roots of equations that follows from it is nothing other than the familiar method of approximation due to \Sp{Newton}, carried over to the \(p\)-adic numbers. Let \(\xi_{0}\) be a \(p\)-adic number that approximately satisfies the given equation of degree \(\nu\), \(F(x)=0\), and let \(F(\xi_{0})\) have order \(\varrho\), so that
\[F(\xi_{0})=a_{\varrho}p^{\varrho}+a_{\varrho+1}p^{\varrho+1}+\cdots.\]
Our problem is to determine the \(p\)-adic number \(h\) so that \(\xi_{0}+h\) is a more accurate approximate value of the root, that is, so that the order number of
\[\EqKey{en-eq-627-6}F(\xi_{0}+h)=F(\xi_{0})+F'(\xi_{0})h+\frac{F''(\xi_{0})}{2!}h^{2}+\cdots+\frac{F^{(\nu)}(\xi_{0})}{\nu!}h^{\nu} \tag{6}\]
is greater than \(\varrho\), hence at least \(\varrho+1\). Let the order numbers of
\[F(\xi_{0}), \quad F'(\xi_{0}), \quad \frac{F''(\xi_{0})}{2!}, \cdots \frac{F^{(\nu)}(\xi_{0})}{\nu!}\]
be
\[\varrho, \quad \varrho', \quad \varrho'', \quad \ldots \quad \varrho^{(\nu)},\]
respectively.

If the approximate value \(\xi_{0}\) is accurate enough, so that the order number \(\varrho\) of \(F(\xi_{0})\) is large enough for the correction term \(h\) to have a high order number already, we will get a better approximate value by dropping the terms multiplied by \(h^{2}\), \(\ldots\) \(h^{\nu}\) in equation \Go{en-eq-627-6}{(6)} and calculating the correction term \(h\) from the linear equation \NFolio{HN08}{73}\[F(\xi_{0})+hF'(\xi_{0})=0, \quad h=-\frac{F(\xi_{0})}{F'(\xi_{0})} \quad (p).\]
This way of determining it, which is precisely Newton's method of approximation, will give a more accurate approximate value in the number \(\xi_{0}'=\xi_{0}+h\) here if and only if, for the \(h\) so determined, all the additional terms
\[\frac{F''(\xi_{0})}{2!}h^{2}, \quad \frac{F'''(\xi_{0})}{3!}h^{3}, \cdots, \quad \frac{F^{(\nu)}(\xi_{0})}{\nu!}h^{\nu}\]
have order greater than \(\varrho\); for the coefficient of \(p^{\varrho}\) in the expansion of \(F(\xi_{0}+h)\) will then be zero, that is, \(F(\xi_{0}+h)\) will have order number at least \((\varrho+1)\).

Now the order number of \(h=-\frac{F(\xi_{0})}{F'(\xi_{0})}\) is \(\varrho-\varrho'\), and that of \(\frac{F^{(i)}(\xi_{0})}{i!}\) is \(\varrho^{(i)}\); so \(\varrho\) must be large enough that we have, in general,
\[\EqKey{en-eq-629-7}\begin{gathered} \varrho^{(i)}+i(\varrho-\varrho')>\varrho \quad (i=2, 3, \ldots\nu) \\ \varrho>\frac{i\varrho'-\varrho^{(i)}}{i-1} \end{gathered}. \tag{7}\]
Thus if \(\xi_{0}\) is already so accurate an approximate value of our root that the order number \(\varrho\) of \(F(\xi_{0})\) satisfies
\[\varrho>\operatorname{Max.}\left(\frac{2\varrho'-\varrho''}{1}, \quad \frac{3\varrho'-\varrho'''}{2}, \cdots \frac{\nu\varrho'-\varrho^{(\nu)}}{\nu-1}\right), \tag{7a}\]
determining \(h\) by the rational operations given here gives a more accurate approximate value
\[\xi_{0}'=\xi_{0}+h.\]

Now if we replace the approximate value \(\xi_{0}\) by the more accurate \(\xi_{0}'=\xi_{0}+h\), the first thing we have to prove is that the same method gives a still closer approximation from it. This is easily seen to be always so if \(\varrho\) is large enough, that is, if the first approximate value \(\xi_{0}\) is already accurate enough. And it certainly is so if we can prove that the order numbers \(\varrho'\), \(\varrho''\), \(\ldots\) \(\varrho^{(\nu)}\) remain unchanged when \(\xi_{0}\) is replaced by \(\xi_{0}+h\). In the important application of Newton's method of approximation that will be made in Chapter Eight, it follows from the nature of the given equation that the order numbers \(\varrho'\), \(\varrho''\), \(\ldots\) \(\varrho^{(\nu)}\) remain unchanged; for this equation, then, the method determines the root \(\xi\) to any prescribed accuracy. We can therefore state the theorem just proved as follows:

If \(\xi_{0}\) is an approximate value for the equation of degree \(\nu\), \(F(x)=0\), such that \NFolio{HN08}{74}\[F(\xi_0)\equiv 0 \Mod{p^{\varrho}}\]
and
\[\varrho > \operatorname{Max}\left(\frac{i\varrho'-\varrho^{(i)}}{i-1}\right) \quad (i=2,3,\cdots\nu),\]
where in general \(\varrho^{(i)}\) is the order number of \(\frac{F^{(i)}(\xi_0)}{i!}\), then the equation above has a \(p\)-adic root for which
\[\xi\equiv\xi_0 \Mod{p^{\varrho-\varrho'}}\]
holds and which can be found to any prescribed accuracy by Newton's method of approximation, provided that the order numbers \(\varrho'\), \(\varrho''\), \(\ldots\) \(\varrho^{(\nu)}\) remain unchanged during the successive approximations.

We now draw one more important conclusion from the first theorem of this section.

If
\[F(x)=A_{\lambda}x^{\lambda}+A_{\lambda-1}x^{\lambda-1}+\cdots+A_0\]
is a primitive polynomial with integral coefficients that is irreducible, and if one of its end coefficients \(A_0\) or \(A_{\lambda}\) is divisible by \(p\), then all the interior coefficients
\[A_{\lambda-1}, A_{\lambda-2}, \ldots A_1\]
must also contain \(p\), so that the other end coefficient alone is a unit. Thus in an irreducible primitive function the end coefficients cannot \Sp{both} be divisible by \(p\).

\noindent In proving this theorem, which will be important in what follows, I can and will assume that \(A_0\) is divisible by \(p\). For if it were \(A_{\lambda}\) that contained this prime, I could consider, in place of \(F(x)\), the other function
\[\overline{F}(\overline{x})=A_0\overline{x}^{\lambda}+A_1\overline{x}^{\lambda-1}+\cdots+A_{\lambda},\]
which is plainly decomposable if and only if \(F(x)\) is.

Suppose now that \(A_0\) is a multiple of \(p\) and that, contrary to our assertion, not all the coefficients \(A_{\lambda-1}\), \(\ldots\) \(A_1\) are divisible by \(p\). Let \(A_{\mu}\) be the last coefficient in this list that does not contain \(p\). We then have the following congruence for \(F(x)\) modulo \(p\):
\[\EqKey{en-eq-635-8}F(x)\equiv(A_{\lambda}x^{\lambda-\mu}+\cdots+A_{\mu})x^{\mu}=\varphi(x)x^{\mu} \Mod{p}; \tag{8}\]
that is, \(F(x)\) splits modulo \(p\) into two factors of degrees \((\lambda-\mu)\) and \(\mu\). The resultant
\[R(x^{\mu}, \varphi(x))=R((x-0)^{\mu}, \varphi(x))\]
of those two factors is not divisible by \(p\), since by the theorem \Go{en-eq-611-4a}{(4a)} proved on p. 59 it equals \(\varphi(0)^{\mu}=A_{\mu}^{\mu}\). If we now apply theorem \Go{en-eq-622-1}{(1)} to congruence \Go{en-eq-635-8}{(8)} and note that here \(2\varrho=0\), \(r+1=1\), it would follow from it that \(F(x)\) splits into two \(p\)-adic \NFolio{HN08}{75}factors, contrary to our hypothesis. This proves our assertion.

The same theorem also holds when
\[F(x)=A_{\lambda}x^{\lambda}+\cdots+A_0\]
is \Sp{a power} of an irreducible function, and thus has irreducible factors that are all equal;

\noindent for if \(A_0\equiv 0 \Mod{p}\) and \(A_{\mu}\) were again the last coefficient not containing \(p\), congruence \Go{en-eq-635-8}{(8)} would give an equation
\[F(x)=\varphi(x)\psi(x) \quad (p),\]
the factors in it having zeroth approximate values \(\varphi_0(x)\) and \(x^{\mu}\). And these two factors are coprime, since their resultant
\[R(\psi(x), \varphi(x))\equiv R(x^{\mu}, \varphi_0(x))\equiv A_{\mu}^{\mu} \Mod{p}\]
is not divisible by \(p\). This conclusion, however, contradicts the assumption that the irreducible factors of \(F(x)\) are all \Sp{equal}.

Now let
\[F(x)=a_0x^{\lambda}+pa_1x^{\lambda-1}+\cdots+pa_{\lambda} \tag{9}\]
be a primitive function all of whose coefficients except the first, \(a_0\), are divisible by \(p\). For a reason to be given in a moment, such a function will be called an \Sp{Eisenstein function}. If an Eisenstein function splits into \(p\)-adic factors at all, these too must be Eisenstein functions. Indeed, if an equation
\[F(x)=G(x)H(x) \quad (p)\]
holds, in which \(G(x)\) and \(H(x)\) can again be taken to be polynomials with integral coefficients, treating it as a congruence for the prime \(p\) as modulus gives
\[a_0x^{\lambda}\equiv(b_0x^{\mu}+\cdots+b_{\varrho}x^{\mu-\varrho})(c_0x^{\nu}+\cdots+c_{\sigma}x^{\nu-\sigma}) \Mod{p},\]
where \(b_{\varrho}\) and \(c_{\sigma}\) are the last coefficients of \(G(x)\) and \(H(x)\) that are not divisible by \(p\). Plainly this congruence is possible only when \(b_{\varrho}\) coincides with \(b_0\) and \(c_{\sigma}\) with \(c_0\), that is, when all the coefficients of \(G(x)\) and \(H(x)\) except \(b_0\) and \(c_0\) really are divisible by \(p\). The same theorem of course also holds if \(F(x)\) is decomposed into more than two factors.

If the Eisenstein function \(F(x)\) can be decomposed into \(h\) factors, and if
\[F(x)=G_1(x)G_2(x)\ldots G_h(x) \quad (p)\]
is this decomposition, then all the constant terms on the right are divisible by at least \(p\), so their product is divisible by at least \(p^h\). And since this \NFolio{HN08}{76}product is equal to the constant term of \(F(x)\), we have this further theorem:

An Eisenstein function whose constant term is divisible by exactly \(p^h\) can split into at most \(h\) factors of lower degree.

\noindent A special case of this theorem is Eisenstein's famous theorem, which thus holds in the domain of the \(p\)-adic numbers as well:

A primitive function of the form
\[F(x)=A_0x^{\lambda}+pA_1x^{\lambda-1}+\cdots+pA_{\lambda}\]
whose constant term is divisible by no higher than the first power of \(p\) is irreducible.

\Head{\SecKey{B4-s5}\HeadMark{B4-h643}{§ 5. Study of Polynomials with Integer Coefficients Modulo p}§ 5. Study of Polynomials with Integer Coefficients Modulo \(p\).}
The simple and beautiful laws that hold for the divisibility and decomposability of polynomials with integral \(p\)-adic coefficients remain unchanged when we examine only their zeroth approximate values with the \Sp{first} power of \(p\) as modulus, and their proofs are word for word the same. It will therefore suffice if I briefly collect the theorems that arise here and will be used later.

Since an arbitrary \(p\)-adic polynomial with integral coefficients, considered modulo \(p\), is congruent to its zeroth approximate value, in this investigation we need consider only the polynomials with integer coefficients
\[f(x)=a_0x^n+a_1x^{n-1}+\cdots+a_n\]
whose coefficients are numbers from the list \(0\), \(1\), \(\ldots\) \(p-1\). If we combine two or more of these functions by the elementary operations, we can again reduce the resulting integral or fractional numerical coefficients modulo \(p\) to their least residues, each of which is always one of these \(p\) numbers.

If we divide one function \(f(x)\) by another \(g(x)\) and reduce all the numerical coefficients in this way modulo \(p\) to their least residues, we get a congruence
\[\EqKey{en-eq-646-1}f(x)\equiv g(x)g_1(x)+h(x) \Mod{p} \tag{1}\]
in which \(h(x)\) has lower degree than \(g(x)\); \(f(x)\) \Sp{is said to be divisible modulo \(p\) by \(g(x)\)} if \(h(x)=0\).

Two functions \(f(x)\) and \(g(x)\) have a greatest common divisor \(d(x)\), which can plainly be found again by the Euclidean algorithm given on p. 53, with the modification described here. If this divisor \(d(x)\) is a \Sp{number} not divisible by \(p\), then \(f(x)\) and \NFolio{HN08}{77}\(g(x)\) are called \Sp{coprime modulo \(p\)}. In this and only this case can we determine two multipliers \(f_1(x)\) and \(g_1(x)\) so that
\[f(x)g_1(x)+g(x)f_1(x)\equiv 1 \Mod{p}. \tag{2}\]
The proof on p. 55 now gives the following important theorem at once:

Two functions \(f(x)\) and \(g(x)\) are coprime modulo \(p\) if and only if their resultant \(R(f(x), g(x))\) is not divisible by \(p\).

Indeed, only when the determinant representing the resultant is not divisible by \(p\) can we determine two multipliers \(f_1(x)\) and \(g_1(x)\) of lower degrees than \(f(x)\) and \(g(x)\) that satisfy the congruence
\[\EqKey{en-eq-649-3}f(x)g_1(x)+g(x)f_1(x)\equiv 1 \Mod{p}; \tag{3}\]
for by comparing coefficients in \Go{en-eq-649-3}{(3)} we get a system of linear congruences modulo \(p\) whose left-hand sides are the same as those of equations \Go{en-eq-653-4}{(4)} on p. 55 and whose determinant is precisely \(R(f, g)\).

A function \(P(x)\) is called \Sp{irreducible modulo \(p\)}, or a \Sp{prime function modulo \(p\)}, if it is not congruent modulo \(p\) to a product of two functions of lower degree. Since the Euclidean algorithm for finding the greatest common divisor also applies to functions modulo \(p\), the three fundamental theorems given on p. 65 hold for prime functions modulo \(p\), and the main theorem follows at once:

Every function \(f(x)\), considered modulo \(p\), can be expressed as a product of prime functions in one way and, apart from numerical factors, in only one way.

If \(P_1(x)\) and \(P_2(x)\) are two prime functions modulo \(p\), then their resultant \(R(P_1(x), P_2(x))\) is divisible by \(p\) if and only if they are congruent modulo \(p\) apart from a numerical factor. For if \(R(P_1, P_2)\equiv 0 \Mod{p}\), then \(P_1(x)\) and \(P_2(x)\) must have a common divisor modulo \(p\), and since both are prime functions modulo \(p\), they must be congruent for this modulus.

A polynomial \(f(x)=a_0+a_1x+\ldots+a_{\nu}x^{\nu}\) has a derivative
\[f'(x)=a_1+2a_2x+\cdots+\nu a_{\nu}x^{\nu-1}\]
whose coefficients are not, in general, all divisible by \(p\). For if all the products \(ia_i\) are to contain the prime \(p\), then all coefficients \(a_i\) whose index \(i\) is not a multiple of \(p\) must \NFolio{HN08}{78}be divisible by \(p\); that is, \(f(x)\) must be congruent modulo \(p\) to a polynomial in \(x^p\). Conversely, if
\[\EqKey{en-eq-653-4}f(x)\equiv\alpha_0+\alpha_1x^p+\alpha_2x^{2p}+\cdots+\alpha_{\varrho}x^{\varrho p} \Mod{p}, \tag{4}\]
then \(f'(x)\equiv 0 \Mod{p}\). But for variable \(x\) we have the congruence
\[(\alpha_0+\alpha_1x+\cdots+\alpha_{\varrho}x^{\varrho})^p\equiv\alpha_0^p+\alpha_1^px^p+\cdots+\alpha_{\varrho}^px^{p\varrho} \Mod{p},\]
for all the other terms can be dropped modulo \(p\), since in the corresponding multinomial coefficients
\[\frac{p!}{a!\, b!\cdots c!} \quad (a+b+\cdots+c=p)\]
the numerator is divisible by \(p\) but the denominator is not. Moreover, by Fermat's theorem, for every integer \(\alpha\) we have \(\alpha^p\equiv\alpha \Mod{p}\), so the congruence above can also be written in the form
\[\EqKey{en-eq-653-4a}(\alpha_0+\alpha_1x+\cdots+\alpha_{\varrho}x^{\varrho})^p\equiv\alpha_0+\alpha_1x^p+\cdots+\alpha_{\varrho}x^{\varrho p} \Mod{p}. \tag{4a}\]
Applying this important congruence to the right-hand side of \Go{en-eq-653-4}{(4)} proves the following theorem:

The derivative of a polynomial \(f(x)\) with integer coefficients is divisible by the prime \(p\) if and only if
\[f(x)\equiv f_0(x)^p \Mod{p}, \tag{4b}\]
where \(f_0(x)\) denotes another polynomial with integer coefficients. Thus the derivative of a prime function is never divisible by \(p\).

\noindent It follows at once that the discriminant
\[D(P(x))=R(P(x), P'(x))\]
of a prime function \(P(x)\) can never be divisible by \(p\). For if \(P(x)\) is a prime function, then \(P'(x)\) is a polynomial of lower degree with integer coefficients, which by the theorem just proved are not all divisible by \(p\). If \(R(P, P')\) were divisible by \(p\), then \(P(x)\) and \(P'(x)\) would have to have a common divisor modulo \(p\), and this contradicts the assumption that \(P(x)\) is a prime function.

An arbitrary polynomial \(F(x)\) with integer coefficients, considered modulo \(p\), may have prime factors that are all distinct, or it may have some of them more than once. The latter happens if and only if it has a common divisor with its derivative \(F'(x)\) when considered modulo \(p\), or, what is the same thing, if its discriminant
\[D(F(x))=R(F(x), F'(x))\]
is divisible by \(p\). For if
\[F(x)\equiv P_1(x)P_2(x)\cdots P_{\nu}(x) \Mod{p}\]
\NFolio{HN08}{79}is the decomposition of the function \(F(x)\) into its equal or distinct prime factors modulo \(p\), then on passing to discriminants, theorem \Go{en-eq-629-7}{(7)} on p. 60 gives
\[D(F)\equiv\pm\prod_{i=1}^{\nu}D(P_i(x))\cdot\prod_{i>k}R^2(P_i(x), P_k(x)) \Mod{p}.\]
Now by the theorem just proved none of the discriminants \(D(P_i(x))\) contains \(p\), and further, a resultant \(R(P_i, P_k)\) is divisible by \(p\) if and only if \(P_i(x)\) is congruent to \(P_k(x)\). It follows that \(D(F(x))\) really is divisible by \(p\) if and only if \(F(x)\) contains at least one prime divisor more than once.

I use the theorems just proved to derive an important property of functions that are irreducible for the domain of \(p\). Let \(F(x)\) be a polynomial with integral \(p\)-adic coefficients and \(F_0(x)\) its zeroth approximate value, so that
\[\EqKey{en-eq-657-5}F(x)\equiv F_0(x) \Mod{p}. \tag{5}\]
If the prime factors of \(F_0(x)\), considered modulo \(p\), are not all equal, then \(F(x)\) is sure to split into two \(p\)-adic factors of lower degree and is thus reducible. Indeed, under the assumption we have just made, \(F_0(x)\) can be expressed modulo \(p\) as a product \(f_0(x)g_0(x)\) of two functions that do not have a single prime factor modulo \(p\) in common. We need only assign each repeated factor \(P^{\alpha}(x)\) of \(F_0(x)\) in its entirety to either \(f_0(x)\) or \(g_0(x)\). Then from \Go{en-eq-657-5}{(5)} we have the congruence
\[\EqKey{en-eq-657-5a}F(x)\equiv f_0(x)g_0(x) \Mod{p}, \tag{5a}\]
and \(R(f_0(x), g_0(x))\) is not divisible by \(p\), since these functions are coprime. By the theorem \Go{en-eq-646-1}{(1)} proved on p. 71, to this congruence \Go{en-eq-657-5a}{(5a)} there therefore corresponds a decomposition
\[F(x)=f(x)g(x) \quad (p) \tag{5b}\]
of \(F(x)\) into two \(p\)-adic factors \(f(x)\) and \(g(x)\) whose approximate values are precisely those functions \(f_0(x)\) and \(g_0(x)\). This gives the following important theorem:

A polynomial with integral \(p\)-adic coefficients is certainly reducible if its zeroth approximate value still has prime factors that differ from one another modulo \(p\).

The zeroth approximate value of an irreducible \(p\)-adic function, considered modulo \(p\), is thus either itself irreducible or a power of a function irreducible modulo \(p\). \NFolio{HN08}{80}Thus, for example, an irreducible Eisenstein function
\[f(x)=A_0x^{\lambda}+pA_1x^{\lambda-1}+\cdots+pA_{\lambda}\]
is congruent to \(A_0x^{\lambda}\) modulo \(p\), that is, it is congruent to the \(\lambda\)th power of the linear factor \(x\).

\Head{\SecKey{B4-s6}\HeadMark{B4-h660}{§ 6. Applications. The (p − 1)th Roots of Unity in the Domain of the p-Adic Numbers}§ 6. Applications. The \((p-1)^{\text{th}}\) Roots of Unity in the Domain of the \(p\)-Adic Numbers.}
As an application of the theorems proved in this chapter, I will now examine some particular equations, some of which we will use later. I consider first the pure equation
\[\EqKey{en-eq-661-1}x^{p-1}-1=0 \quad (p) \tag{1}\]
and show that its left-hand side is equal, in the domain of the \(p\)-adic numbers, to a product of \(p-1\) linear factors. For by Fermat's theorem its zeroth approximate value, considered modulo \(p\), splits into \(p-1\) linear factors. Indeed, for a variable \(x\) we have the familiar congruence
\[x^{p-1}-1\equiv(x-1)(x-2)\ldots(x-\overline{p-1}) \Mod{p}. \tag{1a}\]
All these linear factors are pairwise coprime modulo \(p\), since in general
\[R(x-i, x-k)=i-k\]
is not divisible by \(p\). So it follows from the theorem proved at the bottom of p. 79 that \(x^{p-1}-1\) also splits for the domain of \(p\) into \(p-1\) \(p\)-adic linear factors \((x-\omega_k)\), whose zeroth approximate values are, in order, \((x-1)\), \((x-2)\), \(\ldots\), \((x-\overline{p-1})\). Thus for a variable \(x\) we have the equation
\[x^{p-1}-1=(x-\omega_1)(x-\omega_2)\ldots(x-\omega_{p-1}) \quad (p), \tag{2}\]
where in general
\[\omega_k=k+pa_k \tag{2a}\]
and \(a_k\) is an integral \(p\)-adic number. In particular,
\[\omega_1=1;\]
that is, \(a_1=0\), since \(1^{p-1}=1\). The other numbers \(a_2\), \(a_3\), \(\ldots\), on the other hand, are nonzero, since although \(k^{p-1}\equiv 1 \Mod{p}\), it is not \Sp{equal} to one.

The equation
\[x^{p-1}-1=0\]
thus has exactly \(p-1\) \(p\)-adic roots, whose initial digits are \(1\), \(2\), \(\ldots\), \(p-1\), respectively, and which can easily be calculated to any prescribed accuracy. These numbers are called \Sp{the \((p-1)^{\text{th}}\) \(p\)-adic roots of unity}.

\NFolio{HN08}{81}For example, the equation
\[x^6-1=0 \quad (7)\]
has six heptadic roots, whose values, accurate through the second place, are as follows:
\[\begin{aligned} \omega_1&=1{,}00\ldots & \omega_4&=4{,}20\ldots \\ \omega_2&=2{,}46\ldots & \omega_5&=5{,}20\ldots \\ \omega_3&=3{,}46\ldots & \omega_6&=6{,}66\ldots, \end{aligned} \quad (7);\]
and the equation
\[x^{12}-1=0 \quad (13)\]
has the following twelve roots:
\[\begin{array}{llll} \omega_1=1,\ 0\ 0\ldots, & \omega_4=4,\ 11\ 6\ldots, & \omega_7=7,\ 11\ 3\ldots, & \omega_{10}=10,\ 1\ 6\ldots \\ \omega_2=2,\ 6\ 2\ldots, & \omega_5=5,\ 5\ 1\ldots, & \omega_8=8,\ 7\ 11\ldots, & \omega_{11}=11,\ 6\ 10\ldots \\ \omega_3=3,\ 11\ 6\ldots, & \omega_6=6,\ 1\ 9\ldots, & \omega_9=9,\ 1\ 6\ldots, & \omega_{12}=12,\ 12\ 12\ldots, \end{array} \quad (13).\]
Note that with base number 13 the numbers 10, 11, 12 again stand for single digits. If \(p\) is odd, the only periodic root apart from \(\omega_1=1{,}00\ldots\) is
\[\omega_{p-1}=p-1,\ p-1\ p-1\ldots=-1,\]
while the other roots are obviously not periodic.

Now let \(\omega\) be any one of the \(p-1\) roots of our equation. Then all the \(p\)-adic numbers
\[\EqKey{en-eq-664-3}1, \omega, \omega^2, \ldots \tag{3}\]
are also roots of the same equation, since in general
\[(\omega^k)^{p-1}=(\omega^{p-1})^k=1 \quad (p).\]
As this equation has only \(p-1\) distinct roots, the powers of \(\omega\) cannot all be distinct. If \(\omega^r\) and \(\omega^{r+d}\) are the first two roots in this series that are equal to one another, it follows at once from the equation
\[\omega^{r+d}=\omega^r \quad (p)\]
that \(\omega^d=1\). Thus 1 is the first root to recur in the series \Go{en-eq-664-3}{(3)}, which plainly consists of the continually repeated cycle
\[1, \omega, \omega^2, \ldots \omega^{d-1}, 1, \omega, \omega^2, \ldots \omega^{d-1}, \ldots, \tag{3a}\]
in which only the first \(d\) roots are distinct. We say that the root \(\omega\) \Sp{belongs to the exponent \(d\)} if \(\omega^d\) is the least power of \(\omega\) that is equal to one. If \(\omega\) belongs to the exponent \(d\), the powers \(1\), \(\omega^d\), \(\omega^{2d}\), \(\ldots\) are the only ones equal to one; that is, a power of \(\omega\) is equal to \NFolio{HN08}{82}one if and only if its exponent is divisible by \(d\). But since all the numbers \(\omega\) satisfy the equation \(\omega^{p-1}=1\), it follows finally that each of the exponents \(d\) must be a divisor of \(p-1\).

Thus each of the \(p-1\) \((p-1)^{\text{th}}\) \(p\)-adic roots of unity belongs to an exponent that is a divisor of \(p-1\).

If
\[\omega_k=k+pa_k\]
belongs to the exponent \(d\), then
\[\omega_k^d\equiv k^d\equiv 1, \Mod{p},\]
while none of the lower powers of \(\omega_k\), and hence none of those of \(k\), is congruent to one, since \(\omega\), \(\omega^2\), \(\ldots\), \(\omega^{d-1}\) have initial terms other than 1. We can therefore say:

A root \(\omega_k\) belongs to an exponent \(d\) if and only if its initial term \(k\) belongs to the same exponent modulo \(p\), in the sense of elementary arithmetic.

Now, as is well known, there are always \(\varphi(d)\) numbers \(k\), pairwise incongruent modulo \(p\), that belong to a given divisor \(d\) of \(p-1\) as exponent.

Thus there are always exactly \(\varphi(d)\) distinct \((p-1)^{\text{th}}\) roots of unity that belong to a given divisor \(d\) of \(p-1\) as exponent.

In particular, there are exactly \(\varphi(p-1)\) so-called \Sp{primitive} \((p-1)^{\text{th}}\) roots of unity, that is, roots \(\omega\) that belong to the exponent \(p-1\) itself. A root
\[\omega=g+pa_g\]
is a primitive root of unity if and only if its initial term \(g\) is a primitive root modulo \(p\).

If \(\omega\) is a primitive root of unity, then the \(p-1\) powers
\[1, \omega, \omega^2, \ldots \omega^{p-2}\]
are all distinct roots of our equation, and since the equation has no more than \(p-1\) roots, we have the following theorem:

If \(\omega\) is one of the \(\varphi(p-1)\) primitive \((p-1)^{\text{th}}\) roots of unity, then all the others occur in the series \(1\), \(\omega\), \(\omega^2\), \(\ldots\), \(\omega^{p-2}\).

\noindent Of course, the existence of the primitive roots \(g\) modulo \(p\) could also have been established directly here, without assuming the corresponding results of elementary arithmetic; but this is left to the reader.

Thus, among the sixth roots of unity for the domain of 7,
\[\omega=3{,}46\ldots \quad (7)\]
\NFolio{HN08}{83}is a primitive root, and it is easy to check by simple multiplication that
\[\begin{aligned} 1&=1{,}00\ldots, & \omega^3&=6{,}66\ldots, \\ \omega&=3{,}46\ldots, & \omega^4&=4{,}20\ldots, \\ \omega^2&=2{,}46\ldots, & \omega^5&=5{,}20\ldots. \end{aligned} \quad (7).\]
Likewise, among the twelfth roots of unity for the domain of 13,
\[\omega=2{,}62\ldots \quad (13)\]
is a primitive root, and here we find all the roots in the following order:
\[\begin{aligned} 1&=1,\ 0\ 0\ldots, & \omega^4&=3,\ 11\ 6\ldots, & \omega^8&=9,\ 1\ 6\ldots, \\ \omega&=2,\ 6\ 2\ldots, & \omega^5&=6,\ 1\ 9\ldots, & \omega^9&=5,\ 5\ 1\ldots, \\ \omega^2&=4,\ 11\ 6\ldots, & \omega^6&=12,\ 12\ 12\ldots, & \omega^{10}&=10,\ 1\ 6\ldots, \\ \omega^3&=8,\ 7\ 11\ldots, & \omega^7&=11,\ 6\ 10\ldots, & \omega^{11}&=7,\ 11\ 3\ldots. \end{aligned} \quad (13).\]

As is well known, the \(p-1\) roots \(\overline{\omega}_0\), \(\overline{\omega}_1\), \(\ldots\), \(\overline{\omega}_{p-2}\) of the cyclotomic equation \Go{en-eq-661-1}{(1)} can be represented \Sp{in magnitude} as follows:
\[\overline{\omega}_0=1, \quad \overline{\omega}_1=\cos\frac{2\pi}{p-1}+i\sin\frac{2\pi}{p-1}, \cdots \quad \overline{\omega}_k=\cos\frac{2k\pi}{p-1}+i\sin\frac{2k\pi}{p-1}, \cdots.\]
This alone gives us, by de Moivre's theorem,
\[\overline{\omega}_k=\overline{\omega}_1^k \quad (k=0, 1, \cdots p-2).\]
But we can reach the same conclusion just as we did for the \(p\)-adic roots: if \(\overline{\omega}\) is any one of the \(p-1\) roots, then all the complex numbers \((1,\penalty300  \overline{\omega},\penalty300  \overline{\omega}^2,\penalty300  \ldots)\) are also roots, and from this, just as before, we have the theorem:

Every \((p-1)^{\text{th}}\) root of unity belongs to an exponent that is a divisor of \((p-1)\). Conversely, if \(d\) is any divisor of \(p-1\), there are exactly \(\varphi(d)\) \((p-1)^{\text{th}}\) roots of unity that belong to the exponent \(d\). In particular, there are exactly \(\sigma=\varphi(p-1)\) so-called \Sp{primitive} \((p-1)^{\text{th}}\) roots of unity, which belong to the exponent \(p-1\). If \(\overline{\omega}\) is one of them, then all \(p-1\) roots of unity occur in the series \((1,\penalty300  \overline{\omega},\penalty300  \overline{\omega}^2,\penalty300  \ldots \overline{\omega}^{p-2})\).

One of these primitive \((p-1)^{\text{th}}\) roots of unity is precisely
\[\overline{\omega}_1=\cos\frac{2\pi}{p-1}+i\sin\frac{2\pi}{p-1}.\]
If \(\overline{\omega}^{(1)}\), \(\overline{\omega}^{(2)}\), \(\ldots\), \(\overline{\omega}^{(\sigma)}\) are all \(\sigma=\varphi(p-1)\) primitive \((p-1)^{\text{th}}\) roots of unity, \NFolio{HN08}{84}then, as is shown very simply in algebra\Fn{Cf., for example, H. Weber, Algebra, vol. I, §§ 141 and 174.}, they satisfy an equation
\[g(x)=(x-\overline{\omega}^{(1)})(x-\overline{\omega}^{(2)})\cdots(x-\overline{\omega}^{(\sigma)})=0 \tag{4}\]
with ordinary integer coefficients, whose left-hand side is of course a divisor of \(x^{p-1}-1\) and is also irreducible in the domain of the rational numbers. The same equation, considered for the domain of \(p\), has all and only the \(\varphi(p-1)\) primitive \(p\)-adic roots \(\omega^{(1)}\), \(\omega^{(2)}\), \(\ldots\), \(\omega^{(\sigma)}\); that is, for the domain of \(p\) we have
\[g(x)=(x-\omega^{(1)})(x-\omega^{(2)})\cdots(x-\omega^{(\sigma)}) \quad (p). \tag{4a}\]
The simple proof of this theorem is left to the reader.

The functions \(x^{p-1}-1\) considered here, or, what is essentially the same thing, the functions
\[H_1(x)=x^p-x=x(x-1)(x-\omega)\cdots(x-\omega^{p-2}) \quad (p), \tag{5}\]
have a generalization in the functions
\[H_f(x)=x^{p^f}-x, \tag{5a}\]
which we will meet later in the theory of algebraic numbers. Since their derivative is
\[H_f'(x)=p^fx^{p^f-1}-1\equiv-1 \Mod{p},\]
\(H_f(x)\) cannot have any repeated prime divisor modulo \(p\), for otherwise that divisor would also have to divide \(-1\). So the discriminant of \(H_f(x)\) is not divisible by \(p\) (see p. 78, last paragraph).

It follows that the prime factors of \(H_f\) modulo \(p\) are all distinct, and hence that in the decomposition
\[H_f(x)=g_1(x)g_2(x)\cdots g_{\nu}(x) \quad (p)\]
of \(H_f(x)\) into irreducible \(p\)-adic factors, all the functions \(g_i(x)\) are irreducible and pairwise coprime even when considered modulo \(p\).

While the simplest functions we considered before,
\[H_1(x)=x^p-x,\]
split into \(p\) \(p\)-adic linear factors, the functions \(H_f(x)\), as we will see, have only irreducible \(p\)-adic factors whose degree is either \(f\) or a divisor of \(f\). Already this shows that the roots of the equation
\[H_f(x)=x^{p^f}-x=x(x^{p^f-1}-1)=0 \quad (p),\]
that is, the \((p^f-1)^{\text{th}}\) roots of unity, cannot all be represented as \(p\)-adic numbers. We will see later how the domain \NFolio{HN08}{85}of the \(p\)-adic numbers must be extended to include them as well.

\Head{\SecKey{B4-s7}\HeadMark{B4-h681}{§ 7. Solving Pure Equations in the Domain of the p-Adic Numbers. Theory of Power Residues}§ 7. Solving Pure Equations in the Domain of the \(p\)-Adic Numbers. Theory of Power Residues.}
I return first to the \((p-1)^{\text{th}}\) roots of unity, in order to use them to represent the \(p\)-adic numbers in a way particularly well suited to combining them by multiplication. For this purpose I introduce the new concept of \Sp{the principal unit}, and give this name to any unit
\[e=1,\ a_1\ a_2\cdots\]
whose initial term is one. The product and the quotient of two principal units are obviously again principal units. Every other unit
\[B_0=b_0,\ b_1\ b_2\cdots\]
differs from this principal unit only by a \((p-1)^{\text{th}}\) root of unity as a factor. For if \(\omega\) is a primitive \((p-1)^{\text{th}}\) root of unity and
\[\omega^{\beta}=b_0+p\overline{b}\]
is the root of unity that has the same initial digit as \(B_0\), then the quotient
\[\frac{B_0}{\omega^{\beta}}=\frac{b_0,\ b_1\ b_2\ldots}{b_0+p\overline{b}}=1,\ a_1\ a_2\ldots \quad (p)\]
is a principal unit, since its zeroth approximate value is congruent modulo \(p\) to \(\frac{b_0}{b_0}=1\). This gives the theorem:

Every \(p\)-adic unit \(B_0\) can be written in the form
\[B_0=\omega^{\beta}e, \tag{1}\]
where \(e\) is a principal unit and \(\omega\) is a primitive \((p-1)^{\text{th}}\) root of unity. More generally, then, any \(p\)-adic number \(B=p^{\varrho}B_0\) can be written in the form
\[B=p^{\varrho}\omega^{\beta}e. \tag{1a}\]

Two numbers written in this form,
\[B=p^{\varrho}\omega^{\beta}e, \quad B'=p^{\varrho'}\omega^{\beta'}e',\]
are equal to one another if and only if
\[\EqKey{en-eq-684-1b}\varrho=\varrho', \quad \beta\equiv\beta' \Mod{p-1} \text{ and } e=e' \quad (p). \tag{1b}\]

\NFolio{HN08}{86}Before I use these considerations to solve the general binomial equation in the domain of the \(p\)-adic numbers, I will prove the following lemma:

If \(e=1,\ e_1\ e_2\cdots\) is any principal unit and \(\mu\) is a number not divisible by \(p\), then there is a single principal unit \(\varepsilon=1,\ \varepsilon_1\ \varepsilon_2\cdots\) equal to \(\sqrt[\mu]{e}\), that is, one that satisfies the equation
\[\varepsilon^{\mu}=e \quad (p).\]

For if we set \(x=1\) in the equation
\[f(x)=x^{\mu}-e=0,\]
then \(f(1)=1-e=-0,\ e_1\ e_2\cdots\) is divisible by \(p\). But since by hypothesis \(f'(1)=\mu\) is not divisible by \(p\), so that \(\frac{f(1)}{(f'(1))^2}\) is of positive order, it follows from the theorem proved on p. 71 \Go{en-eq-694-3}{(3)} that the equation above has a single root whose zeroth approximate value is 1. That is, there is a single principal unit \(\varepsilon=1,\ \varepsilon_1\ \varepsilon_2\cdots\) whose \(\mu^{\text{th}}\) power is \(e\).

I use this result to solve the general pure equation
\[\EqKey{en-eq-688-2}x^{\mu}=B \quad (p) \tag{2}\]
in the domain of the \(p\)-adic numbers when the exponent \(\mu\) is not divisible by \(p\). Let
\[B=p^{\varrho}\omega^{\beta}e \tag{2a}\]
and set the unknown number \(x\) equal to
\[x=p^{\sigma}\omega^{\xi}\varepsilon. \tag{2b}\]
Substituting these values in \Go{en-eq-688-2}{(2)} gives the equation
\[p^{\sigma\mu}\omega^{\xi\mu}\varepsilon^{\mu}=p^{\varrho}\omega^{\beta}e \quad (p)\]
for the unknowns \(\sigma\), \(\xi\), and \(\varepsilon\). By \Go{en-eq-684-1b}{(1b)}, this equation is satisfied if and only if
\[\sigma\mu=\varrho, \quad \mu\xi\equiv\beta \mon{(p-1)}, \quad \varepsilon^{\mu}=e \quad (p).\]
By the proof just given, the third equation can always be solved and uniquely determines the principal unit \(\varepsilon\); the first gives an integral \(\sigma\) if and only if \(\varrho\) is divisible by \(\mu\). To solve the middle congruence completely, let \(d=(\mu, p-1)\) denote the greatest common divisor of \(\mu\) and \(p-1\). Then, as is well known, this congruence has a \NFolio{HN08}{87}solution if and only if \(\beta\) is also divisible by \(d\). If this is the case and we put
\[\mu=d\mu_0, \quad \beta=d\beta_0, \quad p-1=dd_0,\]
then canceling this common factor gives the simple congruence for \(\xi\):
\[\mu_0\xi\equiv\beta_0 \Mod{d_0},\]
where \(\mu_0\) and \(d_0\) are now coprime. As is well known, such a congruence has a solution uniquely determined modulo \(d_0\):
\[\xi_0\equiv\frac{\beta_0}{\mu_0} \Mod{d_0}.\]
From it we find exactly \(d\) incongruent solutions of the original congruence modulo \(p-1=dd_0\), namely:
\[\xi_0, \quad \xi_0+d_0, \quad \xi_0+2d_0, \cdots \xi_0+(d-1)d_0.\]

We will call a number \(B\) \Sp{a \(\mu^{\text{th}}\) power residue for the domain of \(p\)} if it is the \(\mu^{\text{th}}\) power of a \(p\)-adic number, that is, if the equation \(x^{\mu}=B\) has a \(p\)-adic solution. We can then state the result we have just found in the following simple theorem:

If \(\mu\) is not divisible by \(p\), then the number \(B=p^{\varrho}\omega^{\beta}e\) is a \(\mu^{\text{th}}\) power residue for the domain of \(p\) if and only if its order number \(\varrho\) is divisible by \(\mu\) and at the same time the exponent \(\beta\) is divisible by \(d=(\mu, p-1)\). In that case \(\sqrt[\mu]{B}\) has exactly \(d\) distinct \(p\)-adic values, which differ from one another only by factors that are powers of \(\omega^{\frac{p-1}{d}}\).

For \(\mu=2\) and \(\mu=3\), this general theorem takes the following simpler form:

A number \(B=p^{\varrho}\omega^{\beta}e\) is a quadratic residue for the domain of an odd prime \(p\) if and only if the two exponents \(\varrho\) and \(\beta\) are even.

A number \(B=p^{\varrho}\omega^{\beta}e\) is a cubic residue if \(\varrho\) is divisible by 3 and \(\beta\) by \(d=(3, p-1)\), and in that case the equation
\[x^3-B=0 \quad (p)\]
has exactly \(d\) distinct \(p\)-adic roots. Thus if \(p\) is of the form \(3n+1\), then \(d=3\); that is, \(B\) is a cubic residue if \(\varrho\) and \(\beta\) are divisible by three, and \(\sqrt[3]{B}\) has three \(p\)-adic numerical values. If, on the other hand, \(p=3n+2\), so that \(d=1\), then \(B\) is a cubic residue for \(p\) if \(\varrho\) is a multiple of 3, while \(\beta\) can be arbitrary. In this \NFolio{HN08}{88}case, \(x^3-B\) does not split into three \(p\)-adic linear factors, but into just one factor of degree one and one of degree two.

To finish these exercises, I will examine under what condition a number \(B=p^{\varrho}\omega^{\beta}e\) is a \(p^{\text{th}}\) power residue, that is, when the equation
\[\EqKey{en-eq-694-3}x^p-B=0 \quad (p) \tag{3}\]
has a root. If we again put \(x=p^{\sigma}\omega^{\xi}\varepsilon\), then here too we must have
\[\sigma p=\varrho, \quad \omega^{p\xi}=\omega^{\beta}, \quad \varepsilon^p=e. \tag{3a}\]
But since \(\omega^p=\omega\), we must have precisely \(\xi=\beta\), which always determines \(\xi\) uniquely. Thus there are only two conditions: \(\varrho\) must be divisible by \(p\), and it must be possible to choose the principal unit \(\varepsilon\) so that it satisfies the equation
\[\EqKey{en-eq-694-3b}f(x)=x^p-e=0 \quad (p), \tag{3b}\]
where \(e=1,\ e_1\ e_2\ldots\). But here this equation cannot always be solved; in general it can be solved only if \(e=1{,}0e_2\ldots\), that is, if \(e_1=0\). For if we put \(x=y+1\), then \(y\) satisfies the equation
\[(y+1)^p-1,\ e_1e_2\ldots=y^p+py^{p-1}+\frac{p(p-1)}{1\cdot 2}y^{p-2}+\cdots+py-0,\ e_1e_2\cdots=0,\]
whose left-hand side is an Eisenstein polynomial, since all its coefficients are divisible at least by \(p\). Thus if \(e_1>0\), the constant term is divisible by only the first power of \(p\), so by the theorem proved at the top of p. 76 its left-hand side is then irreducible; it therefore has no \(p\)-adic linear factor.

Now let \(e=1{,}0\ e_2\ldots\). I will again show that equation \Go{en-eq-694-3b}{(3b)} has a single principal unit \(\varepsilon\) as its solution for every \Sp{odd} prime \(p\). Indeed, the approximate congruence
\[\EqKey{en-eq-695-4}f^{(2)}(x)=x^p-1{,}0e_2\equiv 0 \Mod{p^3} \tag{4}\]
has the solution \(\xi_0=1,\ e_2\), for
\[\begin{aligned} \xi_0^p&=(1+pe_2)^p=1+p^2e_2+\frac{p(p-1)}{1\cdot 2}p^2e_2^2+\cdots \\ &\equiv 1+p^2e_2=1{,}0\ e_2 \Mod{p^3}, \end{aligned}\]
since all the remaining terms are divisible by at least \(p^3\).

Thus \(1,\ e_2=\xi_0\) is a number for which \(f(\xi_0)\) is divisible by \(p^3\). But since \(f'(\xi_0)=p\xi_0^{p-1}\) is divisible by exactly the first power of \(p\), so that \(\frac{f(\xi_0)}{f'(\xi_0)^2}\) is of positive order, the equation above has a single root \(\xi\) with approximate value \(\xi_0=1,\ e_2\), and this root is therefore a principal unit. Since \NFolio{HN08}{89}the equation above thus always admits one and only one solution in this case, we have the following so-called \Sp{supplementary theorem in the theory of power residues}:

A number \(B=p^{\varrho}\omega^{\beta}e\) is a \(p^{\text{th}}\) power residue for the odd prime \(p\) if and only if the order number \(\varrho=p\varrho_0\) is a multiple of \(p\) and the principal unit \(e\) has the form
\[e=1{,}0e_2\cdots=1+p^2g.\]
In that case there is only \Sp{one} \(p\)-adic number
\[p^{\varrho_0}\omega^{\beta}\cdot e^{\frac{1}{p}}\]
that is equal to \(\sqrt[p]{B}\) for the domain of \(p\).

A slight change is needed only for \(p=2\), for in that case the approximate congruence \Go{en-eq-695-4}{(4)},
\[f^{(2)}(x)=x^2-1{,}0e_2\equiv 0 \Mod{2^3},\]
has a solution only if \(e_2=0\) as well. For if we put \(x=1+2g\), then
\[x^2-1{,}0e_2=(1+2g)^2-1{,}0e_2=1+4g+4g^2-1{,}0e_2=4g(g+1)-4e_2,\]
and the number \(4(g(g+1)-e_2)\), however \(g\) is chosen, is not divisible by \(2^3\) if \(e_2=1\). But if \(e_2=0\), then \(g=0\) and \(g=1\) each give an approximate value for our congruence. Thus here we must have \(e_2=0\) as well, and since for \(p=2\) every unit is a principal unit, so that \(\omega=1\), we have this further statement for this prime:

A number \(B=2^{\varrho}\cdot e\) is a quadratic residue with respect to 2 if \(\varrho\) is even and the unit \(e\) has the form
\[e=1{,}00e_3\cdots=1+8a,\]
and in this case \(\sqrt{B}\) has two dyadic values.

Similar theorems hold when \(\mu=p^2\) or when the exponent is equal to a higher power of \(p\), but we will not go into their derivation here.

\Head{\SecKey{B4-s8}\HeadMark{B4-h701}{§ 8. The Representation of the Roots of Equations for the Domain of p and in Magnitude}§ 8. The Representation of the Roots of Equations for the Domain of \(p\) and in Magnitude.}
In \Go{en-B4-s5}{§ 5} of the second chapter it was shown how every \Sp{rational} number can be expanded in one and only one way into a series
\[a_{\varrho}p^{\varrho}+a_{\varrho+1}p^{\varrho+1}+a_{\varrho+2}p^{\varrho+2}+\cdots\]
that converges in the ordinary sense, with rational coefficients integral modulo \(p\), so that the series is equal to that rational number both in magnitude and for the domain \NFolio{HN08}{90}of \(p\). Exactly the same theorem holds for the \Sp{algebraic} numbers, that is, for the roots, real or complex, of an arbitrary equation with integer coefficients
\[f(x)=0, \tag{1}\]
but only on the assumption that the equation
\[\EqKey{en-eq-702-1a}f(x)=0 \quad (p) \tag{1a}\]
has at least one \(p\)-adic root, that is, that its left-hand side has at least one \(p\)-adic linear factor for the domain of \(p\).

Indeed, suppose
\[f(x)=(x-\xi)f_1(x) \quad (p), \tag{2}\]
where
\[\xi=\xi_0+\xi_1p+\cdots \tag{2a}\]
denotes a reduced \(p\)-adic number, which for simplicity I take to be integral modulo \(p\). Let \(\alpha\) also be one of the \(n\) roots that the irreducible equation \(f(x)=0\) has in magnitude, and suppose first that \(\alpha\) is an ordinary \Sp{real} number. Then it follows from the theorem proved on p. 43 that we can always expand it into a \Sp{convergent} series
\[\alpha=\alpha_0+\alpha_1p+\cdots\]
whose coefficients \(\alpha_i\) are rational numbers but integral modulo \(p\), and are also chosen so that for the domain of \(p\) we have
\[\alpha=\xi \quad (p); \tag{3}\]
that is, so that all the congruences
\[\begin{gathered} \alpha_0\equiv\xi_0 \Mod{p}, \\ \alpha_0+\alpha_1p\equiv\xi_0+\xi_1p \Mod{p^2}, \\ \alpha_0+\alpha_1p+\alpha_2p^2\equiv\xi_0+\xi_1p+\xi_2p^2 \Mod{p^3}, \\ \hdotsfor{1} \end{gathered} \tag{3a}\]
are satisfied. Exactly the same is possible if
\[\alpha=\beta+\gamma i\]
is a complex root of our equation. Here too we can expand \(\alpha\) into a convergent series
\[\alpha=(\beta_0+\gamma_0i)+p(\beta_1+\gamma_1i)+\cdots \tag{3b}\]
whose coefficients are rational complex fractions integral modulo \(p\), and for which all the successive congruences
\[\begin{aligned} \beta_0+\gamma_0i&\equiv\xi_0 &&\Mod{p}, \\ (\beta_0+\gamma_0i)+p(\beta_1+\gamma_1i)&\equiv\xi_0+\xi_1p &&\Mod{p^2}, \\ \hdotsfor{4} \end{aligned} \tag{3c}\]
are satisfied.

\NFolio{HN08}{91}If, on the other hand, equation \Go{en-eq-702-1a}{(1a)} has no \(p\)-adic root \(\xi\) for the domain of \(p\), then it is also impossible to expand any of the roots \(\alpha\) of the equation into a convergent \(p\)-adic series \(\alpha_0+\alpha_1p+\cdots\) whose approximate values satisfy the equation
\[\EqKey{en-eq-704-3d}f(x)=0 \quad (p) \tag{3d}\]
to any prescribed degree of approximation. For if this were the case for the unreduced \(p\)-adic number
\[\alpha=\sum\alpha_ip^i,\]
and if for the domain of \(p\)
\[\alpha=\sum\alpha_ip^i=\sum\xi_ip^i=\xi \quad (p)\]
gives the reduced form of that number, then the reduced number \(\xi\) is also a root of our equation \Go{en-eq-704-3d}{(3d)}. That is, contrary to our hypothesis, the function \(f(x)\) would have the linear factor \(x-\xi\) for the domain of \(p\). Thus we have the theorem:

If
\[f(x)=0\]
is an arbitrary equation of degree \(n\), then its roots \(\alpha\) can all be expanded into convergent \(p\)-adic series that are also roots of that equation for the domain of \(p\) if and only if the equation has at least one \(p\)-adic root \(\xi\) for the domain of \(p\); and in that case each of the \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) can be expanded so that it is equal to \(\xi\) for the domain of \(p\).

\noindent The cyclotomic equation of degree \((p-1)\),
\[\EqKey{en-eq-706-4}x^{p-1}-1=0, \tag{4}\]
for example, has in magnitude the \(p-1\) roots
\[\EqKey{en-eq-706-4a}1, \overline{\omega}, \overline{\omega}^2, \ldots \overline{\omega}^{p-2}, \tag{4a}\]
where
\[\overline{\omega}=\cos\frac{2\pi}{p-1}+i\sin\frac{2\pi}{p-1}. \tag{4b}\]
It was also proved at the bottom of p. 82 that the same equation has exactly \(p-1\) \(p\)-adic roots for the domain of the prime \(p\), which can be taken to be, in order,
\[\EqKey{en-eq-706-4c}1, \omega, \omega^2, \cdots \omega^{p-2}, \tag{4c}\]
if \(\omega\) is any one of the \(\varphi(p-1)\) primitive \(p\)-adic roots of this equation.

For our case, the result just found can now be stated as follows:

\NFolio{HN08}{92}The \(p-1\) \((p-1)^{\text{th}}\) roots of unity
\[\omega_0, \omega_1, \ldots \omega_{p-2}\]
can always be expanded into convergent \(p\)-adic series so that in general for the domain of \(p\) we have
\[\omega_0=\omega^{i_0}, \omega_1=\omega^{i_1}, \ldots \omega_{p-2}=\omega^{i_{p-2}} \quad (p),\]
and so that in magnitude we also have
\[\omega_0=\overline{\omega}^{k_0}, \omega_1=\overline{\omega}^{k_1}, \cdots \omega_{p-2}=\overline{\omega}^{k_{p-2}},\]
where \((i_0, i_1, \ldots i_{p-2})\) and \((k_0, k_1, \ldots k_{p-2})\) are two arbitrary permutations of the numbers \(0\), \(1\), \(\ldots\), \(p-2\).

This would give us \((p-1)!\) different possible expansions of the \((p-1)\) roots \(\omega_i\) into \(p\)-adic series. But among these, just as at the bottom of p. 45 for the rational numbers, we can and will take as \Sp{the \(p\)-adic series for these algebraic numbers} only those expansions of \(\omega_0\), \(\omega_1\), \(\ldots\), \(\omega_{p-2}\) for which every rational equation
\[\EqKey{en-eq-709-5}\varphi(\omega_0, \omega_1, \ldots \omega_{p-2})=0 \tag{5}\]
with rational coefficients that holds in magnitude remains true for the domain of \(p\), and conversely.

For this to be the case, first, if \(\omega_0\) is equal to 1 in magnitude, the same root must be equal to 1 for the domain of \(p\) as well; otherwise the equation \(\omega_0-1=0\) would indeed be satisfied in magnitude, but not for the domain of \(p\). Second, if \(\omega_1\) is, say, equal in magnitude to the primitive root \(\overline{\omega}\) in \Go{en-eq-706-4a}{(4a)}, then for the domain of \(p\) the root \(\omega_1\) must be equal to a primitive root, say to \(\omega\) in \Go{en-eq-706-4c}{(4c)}. For if \(\omega_1\) belonged, for the domain of \(p\), to a divisor \(d\) of \(p-1\) as exponent, then for the domain of \(p\) we would have the equation with integer coefficients
\[\omega_1^d=1 \quad (p),\]
whereas this equation would not be satisfied in magnitude. Finally, if the roots \(\omega_0\), \(\omega_1\), \(\ldots\), \(\omega_{p-2}\) are labeled from the outset so that in general in magnitude
\[\omega_i=\overline{\omega}^i \quad (i=0, 1\cdots p-2),\]
then we must also have for the domain of \(p\)
\[\omega_i=\omega^i \quad (i=0, 1\cdots p-2),\]
since otherwise the equation with integer coefficients
\[\omega_i-\omega_1^i=0\]
would be satisfied in magnitude, but not for the domain of \(p\).

Now if we expand the \(p-1\) roots \((\omega_0, \omega_1, \ldots \omega_{p-2})\) of the cyclotomic equation so that in general the equations \NFolio{HN08}{93}\[\omega_i=\overline{\omega}^i, \quad \omega_i=\omega^i \quad (p) \quad (i=0, 1\cdots p-2) \tag{6}\]
are satisfied, where \(\overline{\omega}\) and \(\omega\) are two primitive roots of the cyclotomic equation in magnitude and for the domain of \(p\), respectively, then it is easy to show that every equation \Go{en-eq-709-5}{(5)} really does hold in magnitude if and only if it is satisfied for the domain of \(p\), and conversely.

We can first assume that the left-hand side of equation \Go{en-eq-709-5}{(5)} is a \Sp{polynomial} in the \(\omega_i\), since we can clear any common denominator by multiplying. Now suppose there is a rational equation
\[\EqKey{en-eq-712-7}\varphi(\omega_0, \omega_1, \ldots \omega_{p-2})=0 \tag{7}\]
with rational numerical coefficients relating the \((p-1)^{\text{th}}\) roots of unity in magnitude. If we replace these roots \(\omega_i\) by their series expansions \(\overline{\omega}^i\), this equation becomes
\[\varphi(1, \overline{\omega}, \overline{\omega}^2, \ldots \overline{\omega}^{p-2})=0. \tag{7a}\]
If
\[g(x)=0\]
is again the irreducible equation \Go{en-eq-706-4}{(4)} on p. 84 satisfied by the primitive root \(\overline{\omega}\) along with its \(\varphi(p-1)\) conjugates, then equation \Go{en-eq-712-7}{(7)} is satisfied if and only if for a variable \(x\) we have
\[\EqKey{en-eq-712-7b}\varphi(1, x, \ldots x^{p-2})=g(x)h(x), \tag{7b}\]
where \(h(x)\) is obviously also a polynomial in \(x\) with rational numerical coefficients. Now consider this \Sp{identity} \Go{en-eq-712-7b}{(7b)} for the domain of \(p\), replace \(x\) by the primitive \(p\)-adic root \(\omega\), and note that by the observation \Go{en-eq-706-4a}{(4a)} on p. 84 we have \(g(\omega_1)=0\) \((p)\). We then do get
\[\varphi(1, \omega, \omega^2\ldots\omega^{p-2})=0 \quad (p),\]
that is, equation \Go{en-eq-712-7}{(7)} holds for the domain of \(p\) as well.

Conversely, suppose equation \Go{en-eq-712-7}{(7)} holds for the domain of \(p\). If we replace the roots \(\omega_i\) by their \(p\)-adic expansions \(\omega^i\), we get the \(p\)-adic equation
\[\varphi(1, \omega, \omega^2, \ldots \omega^{p-2})=0 \quad (p).\]
That is, the equation with rational numerical coefficients
\[\varphi(1, x, \ldots x^{p-2})=0 \quad (p)\]
has at least the one \(p\)-adic root \(x=\omega\) in common with the equation with integer coefficients
\[g(x)=0 \quad (p).\]
It follows that the two functions \(g(x)\) and \(\varphi(1, x, \ldots x^{p-2})\) must have a \NFolio{HN08}{94}greatest common \(p\)-adic divisor of at least the first degree. Since it can be found from \(\varphi(1, x, \ldots x^{p-2})\) and \(g(x)\) by the Euclidean algorithm, it too must have \Sp{rational} numerical coefficients. But since \(g(x)\) is irreducible in the field of rational numbers and thus can have no such divisor, that divisor must be \(g(x)\) itself. That is, we again have an identity \Go{en-eq-712-7b}{(7b)}, and if we now put \(x=\overline{\omega}\) in it, then in magnitude, too, we do have
\[\varphi(1, \overline{\omega}, \ldots, \overline{\omega}^{p-2})=0.\]
This completes the proof of our assertion.

The proof shows that the second requirement we set in the middle of p. 92 is met if and only if the first root \(\omega_1\) is set equal in magnitude to a primitive root \(\overline{\omega}\) of the equation, and for the domain of \(p\) to any primitive \(p\)-adic root \(\omega\). Since there are exactly \(\varphi(p-1)\) such correspondences, we have the theorem:

The \(p-1\) \((p-1)^{\text{th}}\) roots of unity can be expanded into \(p\)-adic series in exactly \(\varphi(p-1)\) different ways so that every rational equation with rational coefficients between them that holds for the domain of \(p\) holds in magnitude as well, and conversely.

From the example we have just discussed, and only very briefly, it follows that the roots of the particular simple cyclotomic equation \Go{en-eq-706-4}{(4)} can be expanded into \(p\)-adic series so that every rational equation that holds between them is also satisfied for the domain of \(p\), and conversely. I will show in what follows that the same fundamental theorem holds for all algebraic numbers. With its help we can then fathom the arithmetic properties of all algebraic numbers with wonderful simplicity and completeness, and we will see that these numbers stand in exactly the same relation to the rational numbers as the algebraic functions do to the rational functions.

But to derive this result, I must first show that the domain of the \(p\)-adic numbers can be extended so that, for the domain of an arbitrary prime \(p\), every algebraic number is equal to a single \(p\)-adic number in this extended domain. This result will be derived in the next chapters.

\selectlanguage{english}\frenchspacing
\UnitStart{B5}{CHAPTER 5}{Algebraic numbers, their size}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~95--117}
\PaperTitle{\NFolio{HN08}{95}Chapter Five.\NL A Study of Algebraic Numbers with Respect to Their Magnitude.}
\Head{\SecKey{B5-s1}\HeadMark{B5-h718}{§ 1. Introduction}§ 1. Introduction.}
The examples we considered at the end of the preceding chapter have already shown that the large domain of the \(p\)-adic numbers is still far from meeting a demand that the theory of numbers must make: that all arithmetic operations can be carried out within it without restriction. Even the simple operation of extracting a root took us, in general, outside the domain of the \(p\)-adic operations, for we saw that the \(\mu^{\text{th}}\) root of a number \(B\) exists in the domain of the \(p\)-adic numbers only under very restrictive assumptions. But it is not only the pure equations
\[x^{\mu}-B=0\]
that in general have no roots in the domain of the \(p\)-adic numbers; the same is true to a much greater extent of the algebraic equations
\[B_0x^{\mu}+B_1x^{\mu-1}+\cdots+B_{\mu}=0\]
with arbitrary integer coefficients. So far it has been proved only that their left-hand sides can be decomposed in one and only one way into irreducible factors with \(p\)-adic coefficients for the domain of \(p\). But in general these are not linear, that is, such an equation in general has no \(p\)-adic roots.

But the domain of the \(p\)-adic numbers can be extended in a very simple way so that all the laws that hold for them continue to hold quite unchanged in the larger domain of numbers, and so that in this domain every function of degree \(\mu\) splits in one and only one way into a product of \(\mu\) linear factors. From the equation that then holds,
\[F(x)=B_0(x-x_1)(x-x_2)\cdots(x-x_{\mu})=0 \quad (p),\]
\NFolio{HN08}{96}it follows at once that in this larger domain every equation has exactly as many roots as its degree indicates, and that these \(\mu\) more general \(p\)-adic numbers \(x_i\) have exactly the same algebraic properties as the roots of the equation represented in magnitude by real or complex decimal fractions.

In the next chapter this extension of the domain of the \(p\)-adic numbers will be set out in detail. In the present chapter I will first investigate the algebraic numbers, that is, the roots of algebraic equations, \Sp{with respect to their magnitude}, without relating them to any particular prime \(p\).

\Head{\SecKey{B5-s2}\HeadMark{B5-h722}{§ 2. Algebraic Numbers}§ 2. Algebraic Numbers.}
A number \(\alpha\) that satisfies in magnitude an algebraic equation
\[F(x)=x^m+B_1x^{m-1}+\cdots+B_m=0 \tag{1}\]
whose coefficients are integers or rational fractions is called an \Sp{algebraic number}. Since the roots of such an equation do not change if we divide its left-hand side by a nonzero constant, the coefficient of the highest power of \(x\) can be taken equal to one, as it is here. \Sp{Gauss} was the first to give a rigorous proof that every such equation has exactly \(m\) roots in the domain of the ordinary complex numbers. In our later investigations we will mostly deal with very simple equations, usually only with pure equations
\[x^m-B_0=0,\]
whose roots can be expressed explicitly by extracting roots. But we will carry out the following investigations for the roots of arbitrary equations, and so take \Sp{Gauss}'s existence proof for them as established.

An algebraic number satisfies not just one equation but infinitely many. For if \(F(\alpha)=0\) and \(G(x)\) is any other function of \(x\), then \(x=\alpha\) is also a root of the equation \(H(x)=F(x)G(x)=0\), since \(H(\alpha)=F(\alpha)G(\alpha)=0\).

Among all the equations that an algebraic number satisfies, there must be one whose degree is as small as possible. If
\[f(x)=x^{\lambda}+a_1x^{\lambda-1}+\cdots+a_{\lambda}=0 \tag{2}\]
is such an equation of lowest degree, then it is uniquely determined. For if there were another equation of the same degree,
\[\overline{f}(x)=x^{\lambda}+\overline{a}_1x^{\lambda-1}+\cdots+\overline{a}_{\lambda}=0,\]
\NFolio{HN08}{97}also satisfied by \(\alpha\), then their difference
\[f(x)-\overline{f}(x)=(a_1-\overline{a}_1)x^{\lambda-1}+\cdots+(a_{\lambda}-\overline{a}_{\lambda})=0\]
would be an equation of degree lower than \(\lambda\) that would also be satisfied by \(x=\alpha\), contrary to our hypothesis.

This function \(f(x)\) of lowest degree is irreducible in the domain \(K(1)\) of the rational numbers, that is, it is not equal to the product \(g(x)h(x)\) of two functions of lower degree. For if
\[f(x)=g(x)h(x), \quad \text{ hence } \quad f(\alpha)=g(\alpha)h(\alpha)=0,\]
then \(\alpha\) would satisfy one of the two equations of lower degree, \(g(x)=0\) or \(h(x)=0\). If \(\lambda\) is the degree of the equation of lowest order for \(\alpha\), I call \(\alpha\) \Sp{an algebraic number of degree \(\lambda\)}.

Let \(\alpha\) be an algebraic number of degree \(\lambda\), and let \(f(x)=0\) be the irreducible equation of degree \(\lambda\) satisfied by \(\alpha\). If \(F(x)=0\) is any other equation for \(\alpha\), then the two functions \(f(x)\) and \(F(x)\) certainly have the linear factor \((x-\alpha)\) in common. They therefore have a greatest common divisor, which we can find by the Euclidean algorithm. But since \(f(x)\) is irreducible, this divisor must be \(f(x)\) itself. Thus we have the theorem:

If \(\alpha\) is an algebraic number that is a root of the irreducible equation \(f(x)=0\), then \(\alpha\) satisfies another equation \(F(x)=0\) if and only if its left-hand side is divisible by \(f(x)\).

Every equation of degree \(m\), reducible or irreducible, always has \(m\) equal or distinct roots \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_m\), and for a variable \(x\) we then have the decomposition
\[F(x)=x^m+B_1x^{m-1}+\cdots+B_m=(x-\alpha_1)\cdots(x-\alpha_m). \tag{3}\]
If \(x=\alpha_1\) is an algebraic number of degree \(\lambda\) and
\[f(x)=x^{\lambda}+a_1x^{\lambda-1}+\cdots+a_{\lambda}=(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_{\lambda})\]
is the decomposition of the corresponding irreducible equation into its linear factors, then we call \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_{\lambda}\) the \(\lambda\) \Sp{algebraic numbers conjugate} to \(\alpha_1\).

If \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_{\lambda}\) are the \(\lambda\) conjugate roots of an equation \(f(x)=0\) irreducible in \(K(1)\), and one of them, say \(\alpha_1\), satisfies another equation \(F(x)=0\), then by the theorem just proved we must have \(F(x)=f(x)g(x)\). Replacing \(x\) in this equation in turn by \(\alpha_2\), \(\alpha_3\), \(\ldots\), \(\alpha_{\lambda}\) gives, in general,
\[F(\alpha_i)=0 \quad (i=1, 2, \cdots\lambda).\]

\NFolio{HN08}{98}An equation in the domain \(K(1)\) for an algebraic number thus remains true when that number is replaced by any of its \(\lambda\) conjugates.

\noindent Finally, elementary algebra gives the theorem:

Every symmetric function of the roots \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_m\) of an equation \(F(x)=0\) is a rational function of its coefficients \(B_1\), \(B_2\), \(\ldots\), \(B_m\), and so is a rational number.

\Head{\SecKey{B5-s3}\HeadMark{B5-h734}{§ 3. Algebraic Integers}§ 3. Algebraic Integers.}
An algebraic number \(\alpha\) is called an \Sp{algebraic integer} if it satisfies \Sp{at least one} equation
\[\EqKey{en-eq-735-1}\alpha^m+B_1\alpha^{m-1}+\cdots+B_m=0 \tag{1}\]
whose coefficients \(B_1\), \(B_2\), \(\cdots\), \(B_m\) are rational \Sp{integers}.

This definition is particularly convenient because it requires only one of the infinitely many equations for \(\alpha\) to have integer coefficients.

The algebraic integers are a generalization of the rational integers, for a rational integer \(a\) satisfies the linear equation \(x-a=0\) with integer coefficients. But we can also state the more precise theorem:

An algebraic integer that is also rational must be a rational \Sp{integer}.

For let \(\alpha\) be an algebraic integer, and let \Go{en-eq-735-1}{(1)} be an equation with integer coefficients that \(\alpha\) satisfies. If we also know that \(\alpha=\frac{M}{N}\) is a rational fraction whose numerator and denominator are coprime, then substituting this value in \Go{en-eq-735-1}{(1)} gives the equation
\[\EqKey{en-eq-739-2}M^m+B_1M^{m-1}N+\cdots+B_mN^m=0. \tag{2}\]

Now if \(N\) had even a single prime divisor \(p\), it would follow from this equation that this prime also divides \(M^m\), and hence \(M\), contrary to our hypothesis. Thus we must have \(N=\pm 1\), so that \(\alpha=\pm M\) is an integer.

Like the rational integers, the algebraic integers form a domain whose members, when combined by the three elementary operations of addition, subtraction, and multiplication, again give members of the same domain. For we have the theorem:

If \(\alpha\) and \(\beta\) are two algebraic integers, then the three numbers \(\alpha+\beta\), \(\alpha-\beta\), and \(\alpha\beta\) are also algebraic integers. \NFolio{HN08}{99}For let
\[\EqKey{en-eq-742-3}\begin{aligned} F(\alpha)&=\alpha^m+A_1\alpha^{m-1}+\cdots+A_m=0, \\ G(\beta)&=\beta^n+B_1\beta^{n-1}+\cdots+B_n=0 \end{aligned} \tag{3}\]
be the equations with integer coefficients that \(\alpha\) and \(\beta\) satisfy, and let
\[\gamma=(\alpha+\beta, \quad \alpha-\beta, \quad \alpha\beta)\]
denote one of the three numbers to be examined. To show that \(\gamma\) also satisfies an equation with integer coefficients, put \(mn=r\) and denote the \(r\) products
\[\alpha^i\beta^k \quad \left(\begin{aligned} i&=0, 1, \cdots m-1 \\ k&=0, 1, \cdots n-1 \end{aligned}\right), \tag{4}\]
in any order, by \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_r\). If we then form the \(r\) products
\[\gamma\gamma_1, \gamma\gamma_2, \ldots \gamma\gamma_r, \tag{5}\]
we can express them, either directly or by means of equations \Go{en-eq-742-3}{(3)}, as homogeneous linear expressions in \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_r\) with integer coefficients. That is, there are \(r\) equations of the form
\[\begin{aligned} \gamma\gamma_1&=g_{11}\gamma_1+g_{12}\gamma_2+\cdots+g_{1r}\gamma_r, \\ \gamma\gamma_2&=g_{21}\gamma_1+g_{22}\gamma_2+\cdots+g_{2r}\gamma_r, \\ \vdots& \\ \gamma\gamma_r&=g_{r1}\gamma_1+g_{r2}\gamma_2+\cdots+g_{rr}\gamma_r, \end{aligned} \tag{6}\]
where the \(g_{ik}\) are rational \Sp{integers}. If we now eliminate \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_r\) from these \(r\) equations, we get the equation for \(\gamma\):
\[\begin{vmatrix} g_{11}-\gamma, & g_{12} & \cdots & g_{1r} \\ g_{21}, & g_{22}-\gamma & \cdots & g_{2r} \\ \vdots & \vdots & & \vdots \\ g_{r1}, & g_{r2} & \cdots & g_{rr}-\gamma \end{vmatrix}=0, \tag{7}\]
or, on expanding, the equation
\[\gamma^r+G_1\gamma^{r-1}+\cdots+G_r=0, \tag{7a}\]
whose coefficients \(G_1\), \(G_2\), \(\ldots\), \(G_r\) are obviously rational \Sp{integers}. This proves that \(\gamma\) is indeed an algebraic \Sp{integer}. The following corollary follows at once from this theorem:

Every polynomial \(F(\alpha, \beta, \ldots k)\) in arbitrarily many algebraic \Sp{integers}, with integer coefficients, is again an algebraic integer.

Now let \(\alpha\) be an algebraic \Sp{integer} of degree \(\lambda\), and let
\[f(x)=x^{\lambda}+a_1x^{\lambda-1}+\cdots+a_{\lambda}=0 \tag{8}\]
be the irreducible equation of lowest degree that \(\alpha\) satisfies. Its coefficients might then be rational fractions, for at first \NFolio{HN08}{100}all we are assuming is that \Sp{one} of the infinitely many equations for \(\alpha\) has integer coefficients. But it is now easy to prove the theorem:

A number \(\alpha\) is an algebraic integer if and only if the irreducible equation of \Sp{lowest} degree for \(\alpha\) has integer coefficients.

For if the equation \(f(x)=0\) has integer coefficients, then by our definition \(\alpha\) is an algebraic integer. Conversely, if \(\alpha\) is an algebraic integer, then there is \Sp{an equation with integer coefficients}
\[F(x)=x^m+A_1x^{m-1}+\cdots+A_m=0 \tag{8a}\]
that \(\alpha\) satisfies. Thus the irreducible function \(f(x)\) and this function \(F(x)\) have a root in common. So \(F(x)\) is divisible by \(f(x)\); that is, all the roots \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_{\lambda}\) of \(f(x)=0\) are algebraic integers, since they are also roots of the equation \(F(x)=0\).

If we now note that the coefficients \(a_1\), \(a_2\), \(\ldots\), \(a_{\lambda}\) of \(f(x)\) are the elementary symmetric functions, and hence polynomials with integer coefficients, in the algebraic integers \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_{\lambda}\), our general theorem at the bottom of p. 99 tells us that these coefficients too are algebraic integers. And since they are also rational, by \Go{en-eq-739-2}{(2)} they must be rational \Sp{integers}, as was to be proved.

The same theorem holds here as for the rational numbers:

Every fractional algebraic number can be written as a quotient of two algebraic integers.

\noindent Indeed, let \(\beta\) be a fractional algebraic number and
\[\EqKey{en-eq-750-9}\beta^m+B_1\beta^{m-1}+\cdots+B_m=0 \tag{9}\]
an equation it satisfies. The coefficients \(B_i\) are then not all integers, and we write them in general as \(B_i=\frac{b_i}{b_0}\), where \(b_0\) is the common denominator of the \(m\) numbers \(B_i\). If we then multiply the whole of equation \Go{en-eq-750-9}{(9)} by \(b_0^m\) and write it in the form
\[\EqKey{en-eq-750-9a}\begin{aligned} &(b_0\beta)^m+B_1b_0(b_0\beta)^{m-1}+B_2b_0^2(b_0\beta)^{m-2}+\cdots+B_mb_0^m \\ =&(b_0\beta)^m+b_1(b_0\beta)^{m-1}+b_2b_0(b_0\beta)^{m-2}+\cdots+b_mb_0^{m-1}=0, \end{aligned} \tag{9a}\]
we see that the number \(\gamma=b_0\beta\) is an algebraic integer, since it satisfies equation \Go{en-eq-750-9a}{(9a)}, which has degree \(m\) and integer coefficients. Thus we do have
\[\beta=\frac{\gamma}{b_0}, \tag{9b}\]
and both the numerator and the denominator are algebraic integers, the latter because \(b_0\) is a rational integer.

\NFolio{HN08}{101}Finally, let us single out one more important theorem, which will often be used in what follows:

The roots of an equation
\[h(\alpha)=\alpha^r+\gamma_1\alpha^{r-1}+\cdots+\gamma_r=0 \tag{10}\]
of arbitrary degree whose coefficients are algebraic integers are themselves algebraic integers.

For the proof, imagine forming all the functions
\[h(\alpha), h_1(\alpha), h_2(\alpha)\ldots h_{\mu-1}(\alpha)\]
that arise from \(h(\alpha)\) when the \(r\) algebraic integers \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_r\) are independently replaced by their conjugates \(\gamma_1\), \(\gamma_1'\), \(\ldots\); \(\gamma_2\), \(\gamma_2'\), \(\ldots\); \(\ldots\), which are also algebraic \Sp{integers}. Then \(\alpha\) also satisfies the equation
\[H(\alpha)=h(\alpha)h_1(\alpha)\ldots h_{\mu-1}(\alpha)=0, \tag{10a}\]
since for its first factor we have \(h(\alpha)=0\). Now the coefficients of \(H(\alpha)\) are rational \Sp{integers}, since the product on the right is a polynomial with integer coefficients in all the conjugate numbers \(\gamma_i\), \(\gamma_i'\), \(\ldots\), and is obviously symmetric in them. Thus \(\alpha\) also satisfies the equation \(H(\alpha)=0\) with \Sp{rational} integer coefficients, and so really is an algebraic integer.

An algebraic number \(\alpha\) is called \Sp{divisible} by another, \(\beta\), if the quotient \(\frac{\alpha}{\beta}\) is an algebraic integer. This definition of divisibility agrees exactly with the corresponding definition for rational numbers.

If \(\alpha\) is divisible by \(\beta\) and, conversely, \(\beta\) by \(\alpha\), then these two numbers are called \Sp{equivalent}. If, in particular, \(\alpha\) and \(\beta\) are \Sp{rational} numbers, then by this definition they are obviously equivalent if and only if they are equal apart from sign, that is, if \(\alpha=\varepsilon\beta\), where \(\varepsilon=\pm 1\).

If we also put \(\frac{\alpha}{\beta}=\varepsilon\) in our case, then \(\alpha\) is equivalent to \(\beta\) only if both \(\varepsilon=\frac{\alpha}{\beta}\) and \(\frac{1}{\varepsilon}=\frac{\beta}{\alpha}\) are algebraic integers.

An algebraic integer \(\varepsilon\) whose reciprocal \(\frac{1}{\varepsilon}\) is again an algebraic integer is called \Sp{a unit}. The algebraic units generalize the two rational units \(+1\) and \(-1\).

From this we now have at once the theorem:

Two numbers \(\alpha\) and \(\beta\) are equivalent with respect to divisibility if and only if they differ only by \NFolio{HN08}{102}a unit, that is, if \(\beta=\alpha\varepsilon\), where \(\varepsilon\) is a unit.

If
\[f(\varepsilon)=\varepsilon^{\lambda}+g_1\varepsilon^{\lambda-1}+\cdots+g_{\lambda}=0\]
is the irreducible equation with integer coefficients satisfied by the unit \(\varepsilon\), then dividing by \(g_{\lambda}\varepsilon^{\lambda}\) shows at once that \(\frac{1}{\varepsilon}\) is a root of the irreducible equation
\[\left(\frac{1}{\varepsilon}\right)^{\lambda}+\frac{g_{\lambda-1}}{g_{\lambda}}\left(\frac{1}{\varepsilon}\right)^{\lambda-1}+\cdots+\frac{1}{g_{\lambda}}=0,\]
and this equation also has integer coefficients if and only if \(g_{\lambda}=\pm 1\). Thus we have the theorem:

A number \(\varepsilon\) is an algebraic unit if and only if the constant term of its equation of lowest degree with integer coefficients is \(\pm 1\).

\Head{\SecKey{B5-s4}\HeadMark{B5-h762}{§ 4. Algebraic Number Fields}§ 4. Algebraic Number Fields.}
Let \(\alpha\) now be any algebraic number, let \(\lambda\) be its degree, and let
\[\EqKey{en-eq-763-1}f(x)=x^{\lambda}+a_1x^{\lambda-1}+\cdots+a_{\lambda}=0 \tag{1}\]
be the irreducible equation of degree \(\lambda\) that \(\alpha\) and its conjugates satisfy. In what follows we denote the \(\lambda\) conjugate roots of equation \Go{en-eq-763-1}{(1)} by \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_{\lambda}\), and take \(\alpha\) to be any one of these numbers.

I now consider all the numbers that can be obtained from \(\alpha\) by the four elementary operations of addition, subtraction, multiplication, and division, that is, the totality of all rational functions of \(\alpha\),
\[\EqKey{en-eq-764-2}\beta=\varphi(\alpha)=\frac{g(\alpha)}{h(\alpha)} \tag{2}\]
with rational coefficients. I call the totality of all these rational functions of \(\alpha\) \Sp{the number field generated by \(\alpha\)} and denote it by \(K(\alpha)\). In this way the \(\lambda\) conjugate algebraic numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_{\lambda}\) generate the \(\lambda\) conjugate fields \(K(\alpha_1)\), \(K(\alpha_2)\), \(\ldots\), \(K(\alpha_{\lambda})\); I denote any one of them by \(K(\alpha)\).

Of the numbers \(\beta\) in \Go{en-eq-764-2}{(2)}, we need exclude only those that are infinitely large; this could happen only for a denominator with \(h(\alpha)=0\). By the theorem proved in the middle of p. 97, this happens only if the corresponding function \(h(x)\) is divisible by the irreducible function \(f(x)\) of which \(\alpha\) is a root.

\NFolio{HN08}{103}If we replace \(\alpha\) in \Go{en-eq-764-2}{(2)} in turn by \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_{\lambda}\), we get the \(\lambda\) algebraic numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{\lambda}\), where in general
\[\beta_i=\varphi(\alpha_i) \quad (i=1, 2, \cdots\lambda). \tag{3}\]
These too are to be called the \(\lambda\) \Sp{conjugates of \(\beta\)}; they belong to the \(\lambda\) conjugate fields \(K(\alpha_1)\), \(\ldots\), \(K(\alpha_{\lambda})\).

Every symmetric function
\[S(\beta_1, \beta_2, \ldots \beta_{\lambda})=S(\varphi(\alpha_1), \varphi(\alpha_2), \ldots \varphi(\alpha_{\lambda}))\]
of the \(\lambda\) conjugate number \(\beta_i\) is a rational number, because it is also a symmetric function of \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_{\lambda}\).

\noindent This gives us the following important theorem at once:

Every number \(\beta_1=\varphi(\alpha_1)\) of the field \(K(\alpha_1)\), together with its conjugates, satisfies an equation of degree \(\lambda\),
\[\EqKey{en-eq-769-4}g(y)=(y-\beta_1)\cdots(y-\beta_{\lambda})=y^{\lambda}+b_1y^{\lambda-1}+\cdots+b_{\lambda}=0 \tag{4}\]
with rational coefficients, which is either itself irreducible or a power of an irreducible function.

The first part of our assertion follows because the coefficients \(b_i\) are symmetric functions of the conjugate numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{\lambda}\); the second part is an immediate consequence of the following theorem:

If the algebraic number \(\beta_1\) satisfies any equation
\[\overline{g}(y)=0,\]
then all \(\lambda\) conjugate numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{\lambda}\) satisfy the same equation.

Indeed, by the theorem proved at the top of p. 98, the equation
\[\overline{g}(\beta_1)=\overline{g}(\varphi(\alpha_1))=0\]
remains true if we replace \(\alpha_1\) by \(\alpha_2\), \(\ldots\), \(\alpha_{\lambda}\); that is, \(\overline{g}(\beta_i)=0\) in general, as was to be proved.

Now if the equation \(g(y)=0\) of degree \(\lambda\) for \(\beta\) in \Go{en-eq-769-4}{(4)} is reducible, and if \(\overline{g}(y)\) and \(\overline{\overline{g}}(y)\) are, say, two of the irreducible factors of \(g(y)\), then by the theorem just proved both equations
\[\overline{g}(y)=0 \text{ and } \overline{\overline{g}}(y)=0\]
are satisfied by all the conjugate numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{\lambda}\), since each equation must have at least one of these numbers as a root. Thus the two irreducible functions \(\overline{g}(y)\) and \(\overline{\overline{g}}(y)\) have a common divisor, so they must be identical. For every function \(g(y)\), then, there is always a decomposition
\[g(y)=(\overline{g}(y))^{\nu}=(y-\beta_1)(y-\beta_2)\cdots(y-\beta_{\lambda}),\]
where \(\overline{g}(y)\) is an irreducible function with rational coefficients.

\NFolio{HN08}{104}Now let the \Sp{irreducible} function corresponding to the algebraic number \(\beta\) have degree \(\overline{\lambda}\), and let the \(\lambda\) conjugate numbers \(\beta\) be labeled so that \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_{\overline{\lambda}}\) are all the roots of \(\overline{g}(y)=0\), so that
\[\overline{g}(y)=(y-\beta_1)(y-\beta_2)\cdots(y-\beta_{\overline{\lambda}}).\]
Then all \Sp{these} roots are distinct. For if even two of them were equal, so that \(\overline{g}(y)\) had even one square factor, \(\overline{g}(y)\) would of course have a common divisor with its derivative \(\overline{g}'(y)\) and so would not be irreducible. On the other hand, the equation
\[g(y)=(\overline{g}(y))^{\nu}=((y-\beta_1)(y-\beta_2)\cdots(y-\beta_{\overline{\lambda}}))^{\nu}\]
shows that the \(\lambda=\nu\overline{\lambda}\) conjugate numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{\lambda}\) are then equal in groups of \(\nu\). The following important theorem also follows at once:

The equation of degree \(\lambda\) for a number \(\beta\) of the field \(K(\alpha)\) is irreducible if and only if the \(\lambda\) conjugate numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{\lambda}\) are all distinct.

If \(\beta_1=\varphi(\alpha_1)\) is any number of \(K(\alpha_1)\), and \(\beta_2\), \(\beta_3\), \(\ldots\), \(\beta_{\lambda}\) are its \(\lambda-1\) conjugate numbers, then the rational number
\[\EqKey{en-eq-776-5}n(\beta)=\beta_1\beta_2\cdots\beta_{\lambda} \tag{5}\]
is called \Sp{the norm of the number \(\beta\)}. Later we will sometimes also call this product over \Sp{all} the conjugate numbers \(\beta_i\) the \Sp{full norm of \(\beta\)}, to distinguish it from \Sp{partial norms}, in which the product is taken over only certain ones of these conjugate numbers. If
\[g(y)=y^{\lambda}+b_1y^{\lambda-1}+\cdots+b_{\lambda}=0\]
is the equation for \(\beta\), then obviously
\[n(\beta)=(-1)^{\lambda}b_{\lambda}.\]

If \(\beta\) and \(\gamma\) are two numbers of \(K(\alpha)\), the defining equation \Go{en-eq-776-5}{(5)} for \(n(\beta)\) shows at once that both of the following equations hold:
\[\begin{gathered} n(\beta\cdot\gamma)=\beta_1\cdots\beta_{\lambda}\cdot\gamma_1\cdots\gamma_{\lambda}=n(\beta)\cdot n(\gamma), \\ n\left(\frac{\beta}{\gamma}\right)=\frac{n(\beta)}{n(\gamma)}. \end{gathered}\]

The norm of a product is equal to the product of the norms of its factors. The norm of a quotient is equal to the quotient of the norms of its numerator and denominator. \NFolio{HN08}{105}If \(\beta=m\) is a rational number, all \(\lambda\) conjugate numbers are equal to \(m\), that is,
\[n(m)=m^{\lambda}. \tag{5a}\]

Again, let \(\beta_1\) be any number of \(K(\alpha_1)\) and let \(\beta_2\), \(\ldots\), \(\beta_{\lambda}\) be its \(\lambda-1\) conjugates. Following Hilbert, I call the product
\[\EqKey{en-eq-779-6}\delta(\beta_1)=(\beta_1-\beta_2)\cdots(\beta_1-\beta_{\lambda}) \tag{6}\]
\Sp{the different of \(\beta_1\)}. This number too belongs to the field \(K(\alpha_1)\), since it is symmetric in the conjugate numbers \(\beta_2\), \(\cdots\), \(\beta_{\lambda}\). This last fact also follows from the equation for \(\delta(\beta_1)\),
\[\delta(\beta_1)=g'(\beta_1), \tag{6a}\]
which we get at once by differentiating equation \Go{en-eq-769-4}{(4)} and setting \(y=\beta_1\).

Finally I consider the product
\[\EqKey{en-eq-780-7}d(\beta)=\prod_{i<k}(\beta_i-\beta_k)^2=(\beta_1-\beta_2)^2(\beta_1-\beta_3)^2(\beta_2-\beta_3)^2\cdots(\beta_{\lambda-1}-\beta_{\lambda})^2 \tag{7}\]
of the squared differences of the roots. This number is called \Sp{the discriminant of the number \(\beta\)}. It is a rational number, since it is a symmetric function of \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{\lambda}\). As is well known, it can be written as the square of a determinant, namely in the form
\[\EqKey{en-eq-780-7a}d(\beta)=\begin{vmatrix} 1 & \beta_1 & \beta_1^2 & \ldots & \beta_1^{\lambda-1} \\ 1 & \beta_2 & \beta_2^2 & \ldots & \beta_2^{\lambda-1} \\ \vdots & & & & \\ 1 & \beta_{\lambda} & \beta_{\lambda}^2 & \ldots & \beta_{\lambda}^{\lambda-1} \end{vmatrix}^2. \tag{7a}\]
Finally, if we form the \(\lambda\) conjugate differents \(\delta(\beta_1)\), \(\delta(\beta_2)\), \(\ldots\), \(\delta(\beta_{\lambda})\), we see easily from \Go{en-eq-779-6}{(6)} that \(d(\beta)\) agrees with their product up to sign; indeed, we plainly have
\[d(\beta)=(-1)^{\frac{\lambda(\lambda-1)}{2}}n(\delta(\beta)). \tag{7b}\]

Likewise, by \Go{en-eq-780-7}{(7)} and by formula \Go{en-eq-784-8a}{(8a)} on p. 61,
\[\EqKey{en-eq-781-7c}d(\beta)=(-1)^{\frac{\lambda(\lambda-1)}{2}}D(g(y))=(-1)^{\frac{\lambda(\lambda-1)}{2}}R(g(y), g'(y)); \tag{7c}\]
that is, the discriminant of \(\beta\) differs from the discriminant of the equation for \(\beta\) at most in sign. The discriminant \(d(\beta)\) is zero if and only if at least two of the conjugate numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{\lambda}\) are equal.

Thus the discriminant \(d(\beta)\) is nonzero if and only if the equation of degree \(\lambda\) for \(\beta\) is irreducible.

\NFolio{HN08}{106}Every number \(\gamma\) of the field \(K(\alpha)\) can be represented in exactly one way in the form
\[\EqKey{en-eq-783-8}\gamma=u_0+u_1\alpha+\cdots+u_{\lambda-1}\alpha^{\lambda-1}, \tag{8}\]
where \(u_0\), \(u_1\), \(\ldots\), \(u_{\lambda-1}\) are rational numbers.

For if this equation is to hold, then by the theorem proved at the top of p. 98 it must remain true when we replace \(\gamma\) and \(\alpha\) by their \(\lambda\) conjugate values. To determine the unknown coefficients \(u_0\), \(u_1\), \(\ldots\), \(u_{\lambda-1}\), we thus have the \(\lambda\) linear equations
\[\EqKey{en-eq-784-8a}\begin{aligned} \gamma_1&=u_0+u_1\alpha_1+\cdots+u_{\lambda-1}\alpha_1^{\lambda-1}, \\ \gamma_2&=u_0+u_1\alpha_2+\cdots+u_{\lambda-1}\alpha_2^{\lambda-1}, \\ \vdots& \\ \gamma_{\lambda}&=u_0+u_1\alpha_{\lambda}+\cdots+u_{\lambda-1}\alpha_{\lambda}^{\lambda-1}. \end{aligned} \tag{8a}\]
They determine the unknowns \(u_r\) uniquely provided the determinant of the coefficients,
\[|1, \alpha, \alpha^2, \cdots \alpha^{\lambda-1}|=\begin{vmatrix} 1 & \alpha_1 & \alpha_1^2 & \cdots & \alpha_1^{\lambda-1} \\ 1 & \alpha_2 & \alpha_2^2 & \cdots & \alpha_2^{\lambda-1} \\ \vdots & & & & \\ 1 & \alpha_{\lambda} & \alpha_{\lambda}^2 & \cdots & \alpha_{\lambda}^{\lambda-1} \end{vmatrix}, \tag{8b}\]
is nonzero. This is indeed so, since by \Go{en-eq-780-7a}{(7a)} its square is \(d(\alpha)=\Pi(\alpha_i-\alpha_k)^2\), and the \(\lambda\) roots \(\alpha_i\) are distinct.

Thus in general we have the equation for \(u_r\),
\[\EqKey{en-eq-785-8c}u_r=\frac{|1, \alpha_i, \cdots \alpha_i^{r-1}, \gamma_i, \alpha_i^{r+1}, \cdots \alpha_i^{\lambda-1}|}{|1, \alpha_i, \cdots \alpha_i^{r-1}, \alpha_i^r, \alpha_i^{r+1}, \cdots \alpha_i^{\lambda-1}|} \quad \left(\begin{aligned} i&=1, 2, \cdots\lambda \\ r&=0, 1, \cdots\lambda-1 \end{aligned}\right), \tag{8c}\]
where the determinant in the numerator is obtained from the determinant in the denominator by replacing the entries \(\alpha_i^r\) in the \(r\)th column with \(\gamma_i\). Each coefficient is therefore a rational function of \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_{\lambda}\), and it is easy to see that it is symmetric in these quantities, since it is unchanged whenever any two roots are interchanged. For if, for example, we interchange \(\alpha_1\) and \(\alpha_2\), only the first two rows of the determinants are interchanged, in the numerator as well as in the denominator, so both determinants are multiplied by \((-1)\); that is, their quotient is unchanged. Thus the coefficients \(u_i\) determined by equations \Go{en-eq-784-8a}{(8a)} really are rational numbers. And the uniqueness of the representation \Go{en-eq-783-8}{(8)} follows at once from the fact that the coefficients \(u_i\) are uniquely determined by the \(\lambda\) equations \Go{en-eq-784-8a}{(8a)}.

Exactly the same reasoning shows, however, that every number \(\gamma\) of the field \(K(\alpha)\) can be represented not just by means of \(\alpha\) in the form \Go{en-eq-783-8}{(8)}, but also in \NFolio{HN08}{107}the same way by means of any other number \(\beta\) of the field \(K(\alpha)\), provided only that the \(\lambda\) conjugate numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{\lambda}\) are distinct, or, what comes to the same thing, provided only that the discriminant \(d(\beta)\) of the number \(\beta\) is not zero. For if we are to be able to determine the quantities \(v_0\), \(v_1\), \(\ldots\), \(v_{\lambda-1}\) as \Sp{rational numbers} so that
\[\gamma=v_0+v_1\beta+\cdots+v_{\lambda-1}\beta^{\lambda-1}, \tag{9}\]
this equation too must remain true when we replace \(\alpha\), and thus \(\beta\) and \(\gamma\), by their \(\lambda\) conjugate values. If we do this, passing to the conjugate numbers again gives us the \(\lambda\) linear equations for \(v_0\), \(v_1\), \(\ldots\), \(v_{\lambda-1}\):
\[\EqKey{en-eq-786-9a}\gamma_k=v_0+v_1\beta_k+\cdots+v_{\lambda-1}\beta_k^{\lambda-1} \quad (k=1, 2, \cdots\lambda). \tag{9a}\]
These equations determine the coefficients \(v_i\), and determine them uniquely, if and only if the determinant satisfies
\[\EqKey{en-eq-786-9b}|1, \beta, \ldots \beta^{\lambda-1}|=\sqrt{d(\beta)}\gtrless 0. \tag{9b}\]
If that is so, the reasoning used earlier at \Go{en-eq-785-8c}{(8c)} shows that the quantities \(v_i\) calculated from equations \Go{en-eq-786-9a}{(9a)} really are rational numbers.

A number \(\beta\) whose \(\lambda\) conjugates are all distinct, or, what comes to the same thing, whose defining equation is irreducible, is to be called \Sp{a primitive number of the field \(K(\alpha)\)}. With this terminology we can state what we have found as follows:

Every number of the field \(K(\alpha)\) can be represented in exactly one way in the form
\[u_0+u_1\alpha+\cdots+u_{\lambda-1}\alpha^{\lambda-1}\]
with rational coefficients. Any other primitive number \(\beta\) of the field \(K(\alpha)\) can take the place of \(\alpha\).

Every primitive or nonprimitive number \(\beta\) of the field \(K(\alpha)\) determines a new field \(K(\beta)\), which consists of all rational functions of \(\beta\) with rational coefficients. If the irreducible equation \(\overline{g}(y)=0\) for \(\beta\) has degree \(\overline{\lambda}\), then, as we proved above, \(\overline{\lambda}\) is either equal to \(\lambda\) or a divisor of \(\lambda\), according as \(\beta\) is a primitive or a nonprimitive number of \(K(\alpha)\). Since \(\beta\), and thus every rational function of \(\beta\), is itself a rational function of \(\alpha\), every element of \(K(\beta)\) also belongs to the field \(K(\alpha)\). The field \(K(\beta)\) is therefore what is called a \Sp{divisor} or \Sp{subfield of \(K(\alpha)\)}.

If the degree \(\overline{\lambda}\) of \(K(\beta)\) is not equal to \(\lambda\), so that \(\overline{\lambda}\) is a proper divisor of \(\lambda\), then the field \(K(\beta)\) certainly does not contain all the numbers \NFolio{HN08}{108}of \(K(\alpha)\), for the number \(\alpha\) itself, whose degree is \(\lambda\), cannot belong to \(K(\beta)\); in this case \(K(\beta)\) is called a \Sp{proper} divisor of \(K(\alpha)\). If, on the other hand, \(\overline{\lambda}=\lambda\), then by the theorem above every number of \(K(\alpha)\) can also be expressed rationally in terms of \(\beta\), so that \(K(\beta)=K(\alpha)\). Thus we have the theorem:

If \(\beta\) is a number of the field \(K(\alpha)\), then the field \(K(\beta)\) generated by \(\beta\) is equal to \(K(\alpha)\) or to a proper divisor of \(K(\alpha)\), according as \(\beta\) is a primitive or a nonprimitive number of \(K(\alpha)\).

By exactly the same reasoning we now arrive at a completely general representation of all the numbers of the field \(K(\alpha)\). Let
\[\EqKey{en-eq-792-10}\beta^{(1)}, \beta^{(2)}\ldots\beta^{(\lambda)} \tag{10}\]
be any \(\lambda\) numbers of the field \(K(\alpha)\), and let
\[\beta_i^{(1)}, \beta_i^{(2)}, \ldots \beta_i^{(\lambda)} \quad (i=1, 2, \cdots\lambda) \tag{10a}\]
denote in general their conjugate numbers in the field \(K(\alpha_i)\), that is, the numbers obtained from the \(\lambda\) numbers \Go{en-eq-792-10}{(10)} by replacing \(\alpha\) in them by \(\alpha_i\). If we then form the square of the determinant
\[d(\beta^{(1)}, \beta^{(2)}, \ldots \beta^{(\lambda)})=\begin{vmatrix} \beta_1^{(1)}, & \beta_1^{(2)}, & \ldots & \beta_1^{(\lambda)} \\ \beta_2^{(1)}, & \beta_2^{(2)}, & \ldots & \beta_2^{(\lambda)} \\ \hdotsfor{4} \\ \beta_{\lambda}^{(1)}, & \beta_{\lambda}^{(2)}, & \ldots & \beta_{\lambda}^{(\lambda)} \end{vmatrix}^2, \tag{10b}\]
we can show just as before that \(d(\beta^{(1)}, \ldots \beta^{(\lambda)})\) is a symmetric function of \((\alpha_1, \alpha_2, \ldots \alpha_{\lambda})\) and hence a rational number. This number is to be called \Sp{the discriminant of the system} \((\beta^{(1)}, \ldots \beta^{(\lambda)})\). The discriminant \(d(\beta)\) of a number \(\beta\) that we considered before is a special case of the discriminant just introduced, for obviously
\[d(\beta)=d(1, \beta, \beta^2, \ldots \beta^{\lambda-1}). \tag{10c}\]

There certainly are systems \((\beta^{(1)}, \ldots \beta^{(\lambda)})\) whose discriminant is nonzero. This holds, for example, for every system \((1, \beta, \ldots \beta^{\lambda-1})\) when \(\beta\) is a primitive number of the field \(K(\alpha)\). Every such system is to be called \Sp{a basis for the field \(K(\alpha)\)}. This name is justified by the following theorem, which is proved in exactly the same way as for the special basis \((1, \beta, \ldots \beta^{\lambda-1})\) above:

Every number \(\gamma\) of the domain \(K(\alpha)\) can be represented in exactly one way as a homogeneous linear expression in the elements \((\beta^{(1)}, \ldots \beta^{(\lambda)})\) of a basis, with rational coefficients.

To see this, determine the unknown numbers \(v_1\), \(v_2\), \(\ldots\), \(v_{\lambda}\) by requiring that the \(\lambda\) linear equations \NFolio{HN08}{109}\[\gamma_i=v_1\beta_i^{(1)}+v_2\beta_i^{(2)}+\cdots+v_{\lambda}\beta_i^{(\lambda)} \quad (i=1, 2, \cdots\lambda) \tag{11}\]
be satisfied. They have a unique solution if the determinant satisfies
\[|\beta_i^{(1)}, \beta_i^{(2)}, \ldots \beta_i^{(\lambda)}|=\sqrt{d(\beta^{(1)}, \ldots \beta^{(\lambda)})}\gtrless 0, \tag{11a}\]
that is, if the system \((\beta^{(1)}, \ldots \beta^{(\lambda)})\) is a basis. In that case the coefficients
\[v_k=\frac{|\beta_i^{(1)}, \ldots \gamma_i, \ldots \beta_i^{(\lambda)}|}{|\beta_i^{(1)}, \ldots \beta_i^{(k)}, \ldots \beta_i^{(\lambda)}|} \quad (i, k=1, 2, \cdots\lambda) \tag{11b}\]
are again symmetric functions of the \(\alpha_i\), that is, rational numbers, as was to be proved.

There are infinitely many bases \((\beta^{(1)}, \ldots \beta^{(\lambda)})\) for a field \(K(\alpha)\); every system \((1, \beta, \ldots \beta^{\lambda-1})\) is one, provided \(\beta\) is a primitive number of the field \(K(\alpha)\).

Now let \((\beta^{(1)}, \beta^{(2)}, \ldots \beta^{(\lambda)})\) be a basis for the field \(K(\alpha)\), and let \((\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(\lambda)})\) be any system of \(\lambda\) numbers of the same field. Then the \(\lambda\) elements \(\gamma^{(i)}\) can be expressed homogeneously and linearly in terms of the basis \((\beta^{(1)}, \ldots \beta^{(\lambda)})\), with rational coefficients, and these representations hold for all the conjugate numbers \(\gamma_{\iota}^{(1)}\), \(\gamma_{\iota}^{(2)}\), \(\ldots\), \(\gamma_{\iota}^{(\lambda)}\). This gives the \(\lambda^2\) linear equations
\[\begin{aligned} \gamma_{\iota}^{(1)}&=c_{11}\beta_{\iota}^{(1)}+c_{12}\beta_{\iota}^{(2)}+\cdots+c_{1\lambda}\beta_{\iota}^{(\lambda)}, \\ \gamma_{\iota}^{(2)}&=c_{21}\beta_{\iota}^{(1)}+c_{22}\beta_{\iota}^{(2)}+\cdots+c_{2\lambda}\beta_{\iota}^{(\lambda)} \\ \vdots& \\ \gamma_{\iota}^{(\lambda)}&=c_{\lambda 1}\beta_{\iota}^{(1)}+c_{\lambda 2}\beta_{\iota}^{(2)}+\cdots+c_{\lambda\lambda}\beta_{\iota}^{(\lambda)}. \end{aligned} \quad (\iota=1, 2\ldots\lambda). \tag{12}\]

By the multiplication theorem for determinants, this gives the following important determinant relation:
\[\EqKey{en-eq-798-12a}\begin{vmatrix} \gamma_1^{(1)}, & \gamma_1^{(2)}, & \ldots & \gamma_1^{(\lambda)} \\ \hdotsfor{4} \\ \gamma_{\iota}^{(1)}, & \gamma_{\iota}^{(2)}, & \ldots & \gamma_{\iota}^{(\lambda)} \\ \hdotsfor{4} \\ \gamma_{\lambda}^{(1)}, & \gamma_{\lambda}^{(2)}, & \ldots & \gamma_{\lambda}^{(\lambda)} \end{vmatrix}=\begin{vmatrix} c_{11} & c_{12} & \ldots & c_{1\lambda} \\ c_{21} & c_{22} & \ldots & c_{2\lambda} \\ \vdots & & & \\ \vdots & & & \\ c_{\lambda 1} & c_{\lambda 2} & \ldots & c_{\lambda\lambda} \end{vmatrix}\begin{vmatrix} \beta_1^{(1)}, & \beta_1^{(2)}, & \ldots & \beta_1^{(\lambda)} \\ \hdotsfor{4} \\ \beta_{\iota}^{(1)}, & \beta_{\iota}^{(2)}, & \ldots & \beta_{\iota}^{(\lambda)} \\ \vdots & & & \\ \beta_{\lambda}^{(1)}, & \beta_{\lambda}^{(2)}, & \ldots & \beta_{\lambda}^{(\lambda)} \end{vmatrix}, \tag{12a}\]
for we get the \(\lambda\) entries \(\gamma_{\iota}^{(1)}\), \(\ldots\), \(\gamma_{\iota}^{(\lambda)}\) of the \(\iota\)th row of \(|\gamma_{\iota}^{(i)}|\) by multiplying the \(\lambda\) entries \(\beta_{\iota}^{(1)}\), \(\ldots\), \(\beta_{\iota}^{(\lambda)}\) of \(|\beta_{\iota}^{(i)}|\) in turn by the corresponding entries of the first, second, \(\ldots\), \(\lambda\)th row of the determinant \(|c_{ik}|\).

If we square equation \Go{en-eq-798-12a}{(12a)} and reintroduce \NFolio{HN08}{110}the discriminants of the systems \((\gamma^{(i)})\) and \((\beta^{(i)})\), we get the fundamental equation
\[d(\gamma^{(1)}, \ldots \gamma^{(\lambda)})=|c_{ik}|^2\cdot d(\beta^{(1)}, \ldots \beta^{(\lambda)}). \tag{12b}\]

If the system \((\gamma^{(1)}, \ldots \gamma^{(\lambda)})\) is obtained from the basis system \((\beta^{(1)}, \ldots \beta^{(\lambda)})\) by a substitution with the rational coefficients \((c_{ik})\), its discriminant is equal to that of the basis system multiplied by the square of the determinant of the substitution.

A number of important consequences now follow from this theorem:

A system \((\gamma^{(1)}, \ldots \gamma^{(\lambda)})\) of \(\lambda\) algebraic numbers is a basis for the field \(K(\alpha)\) if and only if it is obtained from another basis by a substitution whose determinant does not vanish.

\noindent For only in this case is \(d(\gamma^{(1)}, \ldots \gamma^{(\lambda)})\) nonzero.

As a second consequence I mention the following theorem, though we will not need it in what follows:

If the system \((\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(\lambda)})\) is not a basis, so that \(d(\gamma^{(1)}, \ldots \gamma^{(\lambda)})=0\), then the \(\lambda\) numbers \(\gamma^{(1)}\), \(\gamma^{(2)}\), \(\ldots\), \(\gamma^{(\lambda)}\) are \Sp{rationally dependent}; that is, we can choose \(\lambda\) \Sp{rational} numbers \(v_1\), \(v_2\), \(\ldots\), \(v_{\lambda}\), not all zero, so that the equation
\[\EqKey{en-eq-805-13}v_1\gamma^{(1)}+v_2\gamma^{(2)}+\cdots+v_{\lambda}\gamma^{(\lambda)}=0. \tag{13}\]
holds. In this case, then, if we assume, for example, that \(v_{\lambda}\gtrless 0\), we have
\[\gamma^{(\lambda)}=-\left(\frac{v_1}{v_{\lambda}}\gamma^{(1)}+\cdots+\frac{v_{\lambda-1}}{v_{\lambda}}\gamma^{(\lambda-1)}\right); \tag{13a}\]
that is, at least one of those \(\lambda\) numbers can be expressed homogeneously and linearly in terms of the others.

To prove relation \Go{en-eq-805-13}{(13)}, I express the elements \(\gamma^{(i)}\) in terms of a basis \((\beta^{(1)}, \ldots \beta^{(\lambda)})\). If
\[\gamma^{(i)}=\sum_{k}c_{ik}\beta^{(k)}\]
are the equations expressing them, then \(|c_{ik}|=0\), because \((\gamma^{(1)}, \ldots \gamma^{(\lambda)})\) is not a basis. Now for the sum \Go{en-eq-805-13}{(13)},
\[\sum_{i}v_i\gamma^{(i)}=\sum_{i}\sum_{k}c_{ik}v_i\beta^{(k)},\]
to be zero, the coefficients \(v_i\) must be chosen so that all the coefficients of \(\beta^{(1)}\), \(\ldots\), \(\beta^{(\lambda)}\) on the right are zero. But the \(\lambda\) homogeneous linear equations that result, \NFolio{HN08}{111}\[\sum_{i}v_ic_{ik}=0 \quad (k=1, 2, \cdots\lambda), \tag{14}\]
always have at least one solution for \(v_1\), \(\ldots\), \(v_{\lambda}\) besides the obvious one \(v_1=v_2=\ldots=v_{\lambda}=0\), since the determinant \(|c_{ik}|\) is zero; and this proves our assertion.

\Head{\SecKey{B5-s5}\HeadMark{B5-h807}{§ 5. Algebraic Integers and Their Representation by a Fundamental System}§ 5. Algebraic Integers and Their Representation by a Fundamental System.}
In each field \(K(\alpha)\) the algebraic integers form a subdomain whose elements, as was shown at the bottom of p. 98, again give elements of the same subdomain when added, subtracted, or multiplied. Since, moreover, every fraction in \(K(\alpha)\) can be represented as the quotient of two integers of the same field, by the theorem proved in the middle of p. 100, we need only examine the algebraic integers of \(K(\alpha)\) more closely.

If \(\beta\) is any algebraic integer in the domain \(K(\alpha)\), then \(n(\beta)=\beta_1\beta_2\ldots\beta_{\lambda}\) is a rational integer, and more generally every symmetric polynomial with integer coefficients in \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{\lambda}\) is also a rational \Sp{integer}. It follows at once that the discriminant \(d(\beta)\) of \(\beta\) is rational and integral, and the same holds for the discriminant \(d(\beta^{(1)}, \beta^{(2)}, \ldots \beta^{(\lambda)})\) of any algebraic integers. The discriminant \(d(\beta)\) of an algebraic integer is a nonzero rational integer or zero, according as \(\beta\) is or is not a primitive number of \(K(\alpha)\).

One can always find a primitive algebraic \Sp{integer} in the field \(K(\alpha)\). For if \(\beta\) is primitive but not integral, then by \Go{en-eq-786-9b}{(9b)} on p. 100 we can write \(\beta\) in the form \(\frac{\gamma}{b}\), where \(\gamma\) is an algebraic integer and \(b\) is a rational integer; then \(\gamma=b\beta\) is a primitive integer, since the \(\lambda\) conjugate numbers \(\gamma_i=b\beta_i\) are obviously all distinct.

Before we examine the integers of \(K(\alpha)\) more closely, let us show how to represent them all by a suitably chosen basis of algebraic integers. This representation forms the foundation for all the investigations that follow.

It is very easy to begin by giving a basis in terms of which, though not all the integers of \(K(\alpha)\) can be represented homogeneously and linearly with integer coefficients, infinitely many can. For if \(\beta\) is any primitive integer of \(K(\alpha)\), then the \(\lambda\) numbers
\[1, \beta, \beta^2, \ldots \beta^{\lambda-1}\]
\NFolio{HN08}{112}are all algebraic integers, and it follows that every number
\[\EqKey{en-eq-812-1}\gamma=u_0+u_1\beta+u_2\beta^2+\cdots+u_{\lambda-1}\beta^{\lambda-1} \tag{1}\]
is certainly an algebraic integer as soon as the \(\lambda\) coefficients \(u_0\), \(u_1\), \(\ldots\), \(u_{\lambda-1}\) are rational \Sp{integers}. Since every number of the field \(K(\alpha)\) can be represented in the form \Go{en-eq-812-1}{(1)} with rational coefficients that are integers or fractions, all that remains is to see whether there are also algebraic \Sp{integers} \(\gamma\) whose rational coefficients in the representation \Go{en-eq-812-1}{(1)} are \Sp{fractions}. In general this is indeed always so, but it is easy to show that for such an integer the least common denominator of the coefficients \(u_i\) must be a divisor of the discriminant \(d=d(\beta)\) of the algebraic number \(\beta\).

Indeed, by the theorem proved on p. 106 at \Go{en-eq-785-8c}{(8c)}, the coefficients \(u_k\) in the representation \Go{en-eq-812-1}{(1)} of an arbitrary algebraic number have the values
\[\begin{aligned} u_k&=\frac{|1, \beta_i, \beta_i^2\cdots\gamma_i\cdots\beta_i^{\lambda-1}|}{|1, \beta_i, \beta_i^2\cdots\beta_i^k\cdots\beta_i^{\lambda-1}|}=\frac{|1, \beta_i\cdots\gamma_i\cdots\beta_i^{\lambda-1}||1, \beta_i\cdots\beta_i^k\cdots\beta_i^{\lambda-1}|}{|1, \beta_i\cdots\beta_i^k\cdots\beta_i^{\lambda-1}|^2} \\ &=\frac{v_k}{d}, \end{aligned}\]
where the numerators \(v_k\), being symmetric functions of \((\beta_1,\penalty300  \ldots \beta_{\lambda},\penalty300  \gamma_1,\penalty300  \ldots \gamma_{\lambda})\), are rational numbers, and \(d=d(\beta)\) is the discriminant of \(\beta\). If, in particular, the number \(\gamma\) to be represented is, like \(\beta\), an algebraic integer, then the numerator \(v_k\), as a symmetric polynomial \Sp{with integer coefficients} in the \(\beta_i\) and \(\gamma_i\), is a rational \Sp{integer}. We thus do indeed get the result:

A number \(\gamma\) of the field \(K(\alpha)\) can be an algebraic integer only if it can be represented in terms of the basis \((1, \beta, \ldots \beta^{\lambda-1})\) in the form
\[\EqKey{en-eq-814-1a}\gamma=\frac{v_0+v_1\beta+v_2\beta^2+\cdots+v_{\lambda-1}\beta^{\lambda-1}}{d}, \tag{1a}\]
where the coefficients \(v_i\) are rational integers and \(d=d(\beta)\) is the discriminant of \(\beta\).

\noindent This form of course includes the integers \Go{en-eq-812-1}{(1)} as well; for them, every coefficient \(v_i=du_i\) is divisible by \(d\).

Not all the numbers represented in the form \Go{en-eq-814-1a}{(1a)} are algebraic integers, but for each one we can decide whether it is an algebraic integer by forming the corresponding equation. We need make this last test for at most the \(d^{\lambda}\) algebraic numbers \(\gamma\) for which all the coefficients \(v_i\) in their representation \NFolio{HN08}{113}in the form \Go{en-eq-814-1a}{(1a)} are nonnegative and less than \(d\). For if this is not true of every coefficient for a number \(\gamma\), and we write each of the \(\lambda\) coefficients \(v_i\) in the form
\[v_i=du_i+v_i^{(0)},\]
where \(v_i^{(0)}\) is the least nonnegative remainder of \(v_i\) on division by \(d\), then \(\gamma\) is the sum of two algebraic numbers
\[\begin{aligned} \gamma&=(u_0+u_1\beta+\cdots+u_{\lambda-1}\beta^{\lambda-1})+\frac{v_0^{(0)}+v_1^{(0)}\beta+\cdots+v_{\lambda-1}^{(0)}\beta^{\lambda-1}}{d} \\ &=\overline{\gamma}+\gamma_0 \end{aligned},\]
of which the first, \(\overline{\gamma}\), is certainly an algebraic integer by \Go{en-eq-812-1}{(1)}. Since, then, the two numbers \(\gamma\) and \(\gamma_0\) differ by the algebraic integer \(\overline{\gamma}\), either is an algebraic integer if and only if the other is.

So to know all the algebraic integers of the field, we need only test a finite number of numbers, namely the \(d^{\lambda}\) numbers
\[\EqKey{en-eq-817-1b}\frac{v_0+v_1\beta+\cdots+v_{\lambda-1}\beta^{\lambda-1}}{d} \quad (v_i=0, 1, \cdots d-1), \tag{1b}\]
to see whether they are algebraic integers; for each one we can do this by forming the corresponding equation. I suppose this test carried out and all the algebraic \Sp{integers} of the form \Go{en-eq-817-1b}{(1b)} written down.

With this result we can now always find a basis of \(\lambda\) algebraic \Sp{integers}
\[\beta^{(0)}, \beta^{(1)}, \ldots \beta^{(\lambda-1)}\]
such that all and only the algebraic integers \(\beta\) of the field \(K(\alpha)\) are represented in the form
\[\beta=u_0\beta^{(0)}+u_1\beta^{(1)}+\cdots+u_{\lambda-1}\beta^{(\lambda-1)}\]
with \Sp{integer} coefficients \(u_i\).

To do so, I consider all the algebraic integers of the field \(K(\alpha)\) which, when represented in terms of \(\beta\) in the form \Go{en-eq-814-1a}{(1a)}, are polynomials of a given degree \(s\), where \(s\) is one of the numbers \(0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\); that is, all algebraic integers \(\gamma^{(s)}\) of the form
\[\gamma^{(s)}=\frac{v_0+v_1\beta+\cdots+v_s\beta^s}{d}. \tag{1c}\]

From among these I choose the one, or one of those, in which the coefficient \(v_s\) of the highest power of \(\beta\) is positive and as small as possible. Let this number be \NFolio{HN08}{114}\[\beta^{(s)}=\frac{v_0^{(s)}+v_1^{(s)}\beta+\cdots+v_s^{(s)}\beta^s}{d}; \tag{1d}\]
it can always be found, since the only numbers \Go{en-eq-817-1b}{(1b)} with coefficients reduced modulo \(d\) that need be considered are those of degree \(s\) in \(\beta\). If not a single one of them were an algebraic integer, then the number
\[\beta^s=\frac{0+0\cdot\beta+\cdots+d\beta^s}{d}\]
would have to be chosen for \(\beta^{(s)}\). This smallest coefficient \(v_s^{(s)}\) is therefore always one of the numbers \(1\), \(2\), \(\ldots\), \(d\).

Now if \(\beta^{(s)}\) is the integer of degree \(s\) determined in this way, and
\[\gamma^{(s)}=\frac{w_0+w_1\beta+\cdots+w_s\beta^s}{d}\]
is any other integer of degree \(s\), then the coefficient \(w_s\) must be a multiple of the smallest coefficient \(v_s^{(s)}\). For if \(\lambda\) is any rational integer, the difference
\[\gamma^{(s)}-\lambda\beta^{(s)}=\frac{(w_0-\lambda v_0^{(s)})+(w_1-\lambda v_1^{(s)})\beta+\cdots+(w_s-\lambda v_s^{(s)})\beta^s}{d}\]
is again an algebraic integer. It fails to be of degree \(s\) if and only if \(\lambda\) is chosen so that \(w_s-\lambda v_s^{(s)}=0\), and this is possible only if \(w_s\) is a multiple of \(v_s^{(s)}\). But if \(w_s\) were not divisible by \(v_s^{(s)}\), we could choose \(\lambda\) so that \(w_s-\lambda v_s^{(s)}\) was positive and less than \(v_s^{(s)}\). Then \(\gamma^{(s)}-\lambda\beta^{(s)}\) would be an algebraic integer of degree \(s\) for which the coefficient of \(\beta^s\) was less than \(v_s^{(s)}\), contrary to the hypothesis on \(v_s^{(s)}\); this proves the assertion about \(v_s^{(s)}\).

Now let
\[\EqKey{en-eq-822-2}\begin{aligned} \beta^{(0)}&=\frac{v_0^{(0)}}{d}, \\ \beta^{(1)}&=\frac{v_0^{(1)}+v_1^{(1)}\beta}{d}, \\ \beta^{(2)}&=\frac{v_0^{(2)}+v_1^{(2)}\beta+v_2^{(2)}\beta^2}{d}, \\ \hdotsfor{2} \\ \beta^{(\lambda-1)}&=\frac{v_0^{(\lambda-1)}+v_1^{(\lambda-1)}\beta+\cdots+v_{\lambda-1}^{(\lambda-1)}\beta^{\lambda-1}}{d} \end{aligned} \tag{2}\]
be a complete system of algebraic integers of degrees zero, one, \(\ldots\), \(\lambda-1\), in each of which the coefficient of the highest power of \(\beta\) is positive and as small as possible. Then the numbers \((\beta^{(0)}, \beta^{(1)}, \ldots \beta^{(\lambda-1)})\) form a basis for the field \(K(\alpha)\) such that all \NFolio{HN08}{115}and only its algebraic integers are represented in exactly one way in the form
\[\EqKey{en-eq-822-3}u_0\beta^{(0)}+u_1\beta^{(1)}+\cdots+u_{\lambda-1}\beta^{(\lambda-1)} \tag{3}\]
with \Sp{integer} coefficients.

Indeed, let
\[\gamma=\frac{v_0+v_1\beta+\cdots+v_{\lambda-1}\beta^{\lambda-1}}{d}\]
be any algebraic integer of \(K(\alpha)\). By the proof just given, \(v_{\lambda-1}\) must be a multiple of \(v_{\lambda-1}^{(\lambda-1)}\). Now if \(v_{\lambda-1}=u_{\lambda-1}v_{\lambda-1}^{(\lambda-1)}\), the difference
\[\gamma-u_{\lambda-1}\beta^{(\lambda-1)}=\frac{v_0'+v_1'\beta+\cdots+v_{\lambda-2}'\beta^{\lambda-2}}{d}\]
is an algebraic integer of degree \(\lambda-2\) or lower in \(\beta\), since the coefficient of \(\beta^{\lambda-1}\) becomes zero. By the same theorem, then, \(v_{\lambda-2}'=u_{\lambda-2}v_{\lambda-2}^{(\lambda-2)}\) is an integer multiple of \(v_{\lambda-2}^{(\lambda-2)}\); so \(\gamma-(u_{\lambda-1}\beta^{(\lambda-1)}+u_{\lambda-2}\beta^{(\lambda-2)})\) is again an algebraic integer, now of degree at most \(\lambda-3\) in \(\beta\), and so on. Continuing in the same way, we find at last that
\[\gamma-(u_{\lambda-1}\beta^{(\lambda-1)}+\cdots+u_1\beta^{(1)}+u_0\beta^{(0)})=0,\]
where the \(u_i\) are all integers; and this proves that every integer \(\gamma\) can be represented in the form \Go{en-eq-822-3}{(3)} with integer coefficients.

The \(\lambda\) integers \((\beta^{(0)}, \beta^{(1)}, \ldots \beta^{(\lambda-1)})\) in \Go{en-eq-822-2}{(2)} also form a basis for the field \(K(\alpha)\), for they come from the basis \((1,\penalty300  \beta,\penalty300  \beta^2,\penalty300  \ldots \beta^{\lambda-1})\) by the substitution \Go{en-eq-822-2}{(2)}, whose determinant
\[\begin{vmatrix} \frac{v_0^{(0)}}{d}, & 0, & 0, & \cdots & 0 \\ \frac{v_0^{(1)}}{d}, & \frac{v_1^{(1)}}{d}, & 0, & \cdots & 0 \\ \hdotsfor{5} \\ \frac{v_0^{(\lambda-1)}}{d}, & \frac{v_1^{(\lambda-1)}}{d}, & & \cdots & \frac{v_{\lambda-1}^{(\lambda-1)}}{d} \end{vmatrix}=\frac{v_0^{(0)}v_1^{(1)}\cdots v_{\lambda-1}^{(\lambda-1)}}{d^{\lambda}} \tag{4}\]
is certainly nonzero. This proves every part of our assertion.

\NFolio{HN08}{116}A basis of \(\lambda\) algebraic integers \((\gamma^{(1)}, \gamma^{(2)}, \cdots \gamma^{(\lambda)})\) in terms of which all integers of \(K(\alpha)\) can be represented in exactly one way in the form
\[u_1\gamma^{(1)}+u_2\gamma^{(2)}+\cdots+u_{\lambda}\gamma^{(\lambda)}\]
with rational integer coefficients \(u_i\) is to be called \Sp{a fundamental system} for this field.

We have proved that \Sp{a} fundamental system exists for every field \(K(\alpha)\), namely the system \((\beta^{(0)}, \beta^{(1)}, \cdots \beta^{(\lambda-1)})\) in \Go{en-eq-822-2}{(2)}. It is now easy to show that infinitely many fundamental systems can be derived from such a system. For we have the following theorem:

If \((\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(\lambda)})\) is a fundamental system, then every other fundamental system \((\delta^{(1)}, \delta^{(2)}, \ldots \delta^{(\lambda)})\) is obtained from it by an integral substitution
\[\EqKey{en-eq-827-5}\delta^{(i)}=\sum_{k}c_{ik}\gamma^{(k)} \quad (i=1, 2, \cdots\lambda) \tag{5}\]
whose determinant satisfies \(|c_{ik}|=\pm 1\).

For if \((\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(\lambda)})\) is a fundamental system for \(K(\alpha)\) and \((\delta^{(1)}, \delta^{(2)}, \ldots \delta^{(\lambda)})\) is any integral system, then all the elements \(\delta^{(i)}\) can be expressed with integer coefficients in terms of the system \((\gamma^{(1)}, \ldots \gamma^{(\lambda)})\). Thus we have the \(\lambda\) linear equations with integer coefficients
\[\delta^{(i)}=\sum_{k=1}^{\lambda}c_{ik}\gamma^{(k)}. \quad (i=1, 2, \cdots\lambda).\]

If the determinant of the substitution satisfies \(|c_{ik}|=0\), then also
\[d(\delta^{(1)}, \ldots \delta^{(\lambda)})=|c_{ik}|^2d(\gamma^{(1)}, \ldots \gamma^{(\lambda)})=0, \tag{5a}\]
so the second system is not a basis for \(K(\alpha)\). If, however, \(|c_{ik}|\gtrless 0\), then solving the equations above gives
\[\EqKey{en-eq-829-5b}\gamma^{(i)}=\sum_{k=1}^{\lambda}c_{ik}'\delta^{(k)}, \quad (i=1, 2, \cdots\lambda), \tag{5b}\]
where the numbers \(c_{ik}'\) are the entries of the system inverse to \((c_{ik})\). As is well known, they are the corresponding minors of order \(\lambda-1\) of the \(c_{ik}\) divided by the determinant \(|c_{ik}|\). Now if
\[|c_{ik}|=\pm 1,\]
all the entries \(c_{ik}'\) are integers too. Thus the \(\lambda\) numbers \(\gamma^{(i)}\) can be represented with integer coefficients in terms of \((\delta^{(1)}, \ldots \delta^{(\lambda)})\), and hence every algebraic integer \((u_1\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)})\) with integer coefficients \NFolio{HN08}{117}is also a linear function of the \((\delta^{(k)})\) with integer coefficients. If, on the other hand, the common denominator \(|c_{ik}|\) of all the \(c_{ik}'\) has absolute value greater than one, then not all the entries \(c_{ik}'\) in \Go{en-eq-829-5b}{(5b)} can be integers. For otherwise their determinant \(|c_{ik}'|\) would also have to be an integer, and since, as is well known, \(|c_{ik}'|=\frac{1}{|c_{ik}|}\), this is so if and only if \(|c_{ik}|=\pm 1\). Thus only in this case can the elements \(\gamma^{(i)}\), and hence all the integers of \(K(\alpha)\), be represented with integer coefficients in terms of the system \((\delta^{(1)}, \ldots \delta^{(\lambda)})\), and our assertion is therefore proved.

If \((\delta^{(1)}, \delta^{(2)}, \ldots \delta^{(\lambda)})\) is any integral system of \(K(\alpha)\) and \((\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(\lambda)})\) is a fundamental system, then by \Go{en-eq-798-12a}{(12a)} on p. 109 we have
\[\EqKey{en-eq-830-6}d(\delta^{(1)}, \delta^{(2)}, \ldots \delta^{(\lambda)})=|c_{ik}|^2d(\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(\lambda)}), \tag{6}\]
where \(|c_{ik}|\) again denotes the determinant of the substitution in equations \Go{en-eq-827-5}{(5)}. Since this determinant is always an integer and is equal to \(\pm 1\) if and only if \((\delta^{(1)}, \ldots \delta^{(\lambda)})\) too is a fundamental system, we always have \(|d(\delta^{(i)})|\geqq|d(\gamma^{(i)})|\), and thus we have the theorem:

A system of algebraic integers \((\gamma^{(1)}, \ldots \gamma^{(\lambda)})\) is a fundamental system if and only if the absolute value of its discriminant is as small as possible. The discriminant of a fundamental system is to be called \Sp{the discriminant of the field}.

\noindent Finally, equation \Go{en-eq-830-6}{(6)} gives at once:

The discriminant of the field is the greatest common divisor of the discriminants \(d(\delta^{(1)}, \ldots \delta^{(\lambda)})\) of all integral systems of the field \(K(\alpha)\). In particular, then, it is also a common divisor of the discriminants \(d(\beta)=d(1, \beta, \cdots \beta^{\lambda-1})\) of all integers of the field.

Since by \Go{en-eq-781-7c}{(7c)} on p. 105 the discriminants \(d(\beta)\) agree up to sign with the discriminants of the equations for the integers \(\beta\), the discriminant of the field is also \Sp{a} common divisor of the discriminants of all equations that the algebraic integers of \(K(\alpha)\) satisfy. But it will turn out not to be their \Sp{greatest} common divisor. Rather, besides the discriminant of the field, the so-called \Sp{essential divisor}, all these equation discriminants in general have a further common divisor, the so-called \Sp{inessential} common divisor, which used to be very difficult to determine completely. The methods introduced here will make it very easy in what follows to determine these inessential divisors completely as well.

\selectlanguage{english}\frenchspacing
\UnitStart{B6}{CHAPTER 6}{Algebraic numbers for the domain of p}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~118--152}
\PaperTitle{\NFolio{HN08}{118}Chapter Six.\NL The Study of Algebraic Numbers for the Domain of an Arbitrary Prime. The \(p\)-Adic Algebraic Numbers.}
\Head{\SecKey{B6-s1}\HeadMark{B6-h835}{§ 1. Algebraic Integers Modulo p; Their Representation by a Fundamental System}§ 1. Algebraic Integers Modulo \(p\); Their Representation by a Fundamental System.}
I will now investigate the numbers of an algebraic field \(K(\alpha)\) for the domain of an arbitrary prime \(p\), in exactly the same way as was done in the first chapter for the numbers of the field \(K(1)\), that is, for the rational numbers.

A rational number \(a=\frac{m}{n}\) of the field \(K(1)\) was called ``\Sp{integral modulo \(p\)}'' if its denominator \(n\) is not divisible by \(p\), the fraction being assumed to be written in reduced form. We want to generalize this notion to algebraic numbers as follows:

An algebraic number \(\beta\) is called ``integral modulo \(p\)'' if it satisfies at least one equation
\[\EqKey{en-eq-838-1}\beta^{m}+B_{1}\beta^{m-1}+\cdots+B_{m}=0 \tag{1}\]
with rational coefficients integral modulo \(p\), and ``absolutely integral'' (cf. p. 98 \Go{en-eq-838-1}{(1)}) if those coefficients \(B_{i}\) have no denominators at all. In particular, then, \Sp{rational} numbers integral modulo \(p\) are also \Sp{algebraic} integers for this prime.

If an algebraic number is absolutely integral, it is an algebraic integer with respect to \Sp{every} prime \(p\). But the converse obviously does not hold, for the equation \Go{en-eq-838-1}{(1)} satisfied by a number integral modulo \(p\) may very well have fractional coefficients; all that is required is that their denominators not be divisible by \(p\). The domain of all algebraic integers modulo \(p\) thus contains the domain of absolutely integral numbers as a subdomain, and for this larger domain \NFolio{HN08}{119}all the theorems and proofs that we found in \Go{en-B6-s3}{§ 3} of the fifth chapter for the absolutely integral algebraic numbers still hold. So let us simply state these briefly once again.

I) An algebraic integer modulo \(p\) that is also rational must be a rational number integral modulo \(p\).

For if the reduced rational fraction \(\beta=\frac{M}{N}\) satisfies equation \Go{en-eq-838-1}{(1)} with coefficients integral modulo \(p\), substituting \(\beta\) again gives the equation
\[M^{m}+B_{1}M^{m-1}N+\cdots+B_{m}N^{m}=0, \tag{2}\]
from which we see that the denominator \(N\) cannot contain the prime \(p\): otherwise \(M^{m}\), and hence \(M\) itself, would have to be divisible by \(p\), even though \(M\) and \(N\) are coprime.

II) If \(\alpha\) and \(\beta\) are two algebraic integers modulo \(p\), then the numbers \(\alpha+\beta\), \(\alpha-\beta\), and \(\alpha\beta\) are also algebraic integers modulo \(p\).

The proof is word for word the same as on p. 99. Just as on p. 100, we get the following theorem as an immediate consequence of II):

III) A number \(\beta\) is an algebraic integer modulo \(p\) if and only if the (irreducible) equation of \Sp{lowest degree} that \(\beta\) satisfies has coefficients integral modulo \(p\).

IV) Every number \(\beta\) that is fractional modulo \(p\) can be represented in the form
\[\EqKey{en-eq-845-3}\beta=\frac{\gamma}{p^{\varrho}}, \tag{3}\]
where the numerator \(\gamma\) is integral modulo \(p\) and \(p^{\varrho}\) is a power of \(p\) with a positive integer exponent.

For if \(\beta\) is an algebraic number that is fractional modulo \(p\), and
\[\beta^{m}+B_{1}\beta^{m-1}+\cdots+B_{m}=0 \tag{4}\]
is one of the equations that \(\beta\) satisfies, then its coefficients \(B_{i}\) are certainly not all integral modulo \(p\). If we then write these coefficients \(B_{i}\) in the form
\[B_{i}=\frac{b_{i}}{p^{\varrho}}, \tag{5}\]
where all the \(b_{i}\) are now integral modulo \(p\), we can show, just as on p. 100, that the algebraic number \(\gamma=p^{\varrho}\beta\) is integral modulo \(p\), so that \(\beta\) really can be represented in the form \Go{en-eq-845-3}{(3)}.

Finally, let me mention the following theorem, which is proved in exactly the same way as the corresponding theorem at the top of p. 101:

\NFolio{HN08}{120}V) The roots of an equation
\[\alpha^{r}+\gamma_{1}\alpha^{r-1}+\cdots+\gamma_{r}=0\]
whose coefficients are algebraic integers modulo \(p\) are themselves algebraic integers modulo \(p\).

\noindent If the quotient \(\frac{\alpha}{\beta}=\gamma\) of two numbers is an algebraic integer modulo \(p\), then we say that \Sp{the number \(\alpha\) is divisible by \(\beta\) for the domain of \(p\)}.

I now consider the numbers of a field \(K(\alpha)\) of degree \(\lambda\) and seek to represent its numbers integral modulo \(p\) by a so-called ``fundamental system modulo \(p\).'' The numbers of \(K(\alpha)\) that are integral \Sp{modulo} \(p\) also form a subdomain of this field, whose elements again give elements of the same subdomain when added, subtracted, or multiplied, by II. Thus if \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) are \(\lambda\) algebraic integers modulo \(p\) that form a basis for the field \(K(\alpha)\), then every number \(\gamma\) of the field can be represented in exactly one way in the form
\[\EqKey{en-eq-850-6}\gamma=u_{1}\gamma^{(1)}+u_{2}\gamma^{(2)}+\cdots+u_{\lambda}\gamma^{(\lambda)}. \tag{6}\]
If the coefficients \(u_{i}\) are rational numbers \Sp{integral modulo \(p\)}, then \(\gamma\) is an algebraic integer modulo \(p\); but \(\gamma\) might also be an algebraic integer for \(p\) even if the numbers \(u_{i}\) are fractional modulo \(p\). Here too, though, we can always choose the basis \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) so that this second possibility cannot arise.

If the number \(\gamma\) is integral modulo \(p\), the form of the expressions found on p. 109 at (11b) for the coefficients \(u_{i}\) again shows that they can have at most \(d(\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) as a common denominator, that is, that the algebraic integers modulo \(p\) can be represented in the form
\[\frac{v_{1}\gamma^{(1)}+v_{2}\gamma^{(2)}+\cdots+v_{\lambda}\gamma^{(\lambda)}}{d}, \tag{7}\]
where the \(v_{i}\) are rational numbers integral modulo \(p\) and \(d=d(\gamma^{(i)})\). In particular, then, if \(d\) is not divisible by \(p\), that is, if it is a unit modulo \(p\), the numbers \(\frac{v_{i}}{d}\) are integral modulo \(p\) too, and this gives the following special theorem:

VI) Every system \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) of algebraic integers modulo \(p\) whose discriminant \(d(\gamma^{(1)},\ldots\gamma^{(\lambda)})\) is not divisible by \(p\) is a fundamental system for the algebraic integers modulo \(p\).

In particular, if \(\beta\) is an algebraic integer modulo \(p\) whose discriminant \(d(\beta)=d(1,\beta,\ldots\beta^{\lambda-1})\) is not divisible by \(p\), then the \(\lambda\) numbers \((1,\beta,\ldots\beta^{\lambda-1})\) form such a fundamental system modulo \(p\). That is, we have the theorem:

\NFolio{HN08}{121}VII) If \(\beta\) is a number of \(K(\alpha)\) that is integral modulo \(p\) and whose discriminant does not contain \(p\), then all the algebraic integers modulo \(p\), and only they, can be represented in exactly one way in the form
\[u_{0}+u_{1}\beta+\cdots+u_{\lambda-1}\beta^{\lambda-1}\]
with rational coefficients integral modulo \(p\).

But we will show very soon that for certain primes \(p\) no such integer \(\beta\) exists in the domain \(K(\alpha)\), and indeed, more generally, that every discriminant \(d(\gamma^{(1)},\ldots\gamma^{(\lambda)})\) of any numbers integral modulo \(p\) is divisible by \(p\). Even in this case we can always find a fundamental system modulo \(p\) by using the method set out on p. 113. But any absolute fundamental system will do for this too. For we have the theorem:

VIII) Every absolute fundamental system is also a fundamental system for an arbitrary prime \(p\).

For if \((\gamma^{(1)},\gamma^{(2)}\ldots\gamma^{(\lambda)})\) is an absolute fundamental system, then of course its elements are also integral modulo \(p\), and so, to begin with, every number
\[\gamma=u_{1}\gamma^{(1)}+u_{2}\gamma^{(2)}+\cdots+u_{\lambda}\gamma^{(\lambda)}\]
is also integral modulo \(p\) if the coefficients \(u_{i}\) are rational numbers integral modulo \(p\).

On the other hand, it is easy to show that a number
\[\delta=\frac{v_{1}\gamma^{(1)}+v_{2}\gamma^{(2)}+\cdots+v_{\lambda}\gamma^{(\lambda)}}{p}\]
with coefficients \(v_{i}\) integral modulo \(p\), and with even just the first power of \(p\) in the denominator, can be integral only if all the coefficients \(v_{i}\) are divisible by \(p\), so that \(p\) simply cancels. For if \(v_{i}\) is any one of the \(\lambda\) numbers that are rational but integral modulo \(p\), we can write it in the form
\[v_{i}=v_{i}^{(0)}+p\overline{v}_{i}, \quad (i=1,2,\cdots\lambda),\]
where \(v_{i}^{(0)}\) is the least positive integer residue of \(v_{i}\) modulo \(p\), that is, one of the \(p\) \Sp{integers} \(0\), \(1\), \(\ldots\), \(p-1\), and \(\overline{v}_{i}=\frac{v_{i}-v_{i}^{(0)}}{p}\) is a rational fraction integral modulo \(p\). Substituting these values for the \(v_{i}\) gives the decomposition of the number \(\delta\):
\[\begin{aligned}\delta&=\frac{v_{1}^{(0)}\gamma^{(1)}+\cdots+v_{\lambda}^{(0)}\gamma^{(\lambda)}}{p}+\overline{v}_{1}\gamma^{(1)}+\cdots+\overline{v}_{\lambda}\gamma^{(\lambda)}\\&=\delta^{(0)}+\overline{\delta},\end{aligned}\]
\NFolio{HN08}{122}and here \(\overline{\delta}\), as we have just shown, is integral modulo \(p\). Since, then, the two numbers \(\delta\) and \(\delta^{(0)}\) differ by the number \(\overline{\delta}\), which is integral modulo \(p\), they are either both integral or both fractional modulo \(p\). But the reduced number
\[\delta^{(0)}=\frac{v_{1}^{(0)}\gamma^{(1)}+\cdots+v_{\lambda}^{(0)}\gamma^{(\lambda)}}{p}\]
with absolutely integral coefficients \(v_{i}^{(0)}\) can be integral modulo \(p\) only if all its coefficients are zero. For if they are not, then \(\delta^{(0)}\) is not absolutely integral, because \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) is an absolute fundamental system. So the coefficients of the equation for \(\delta^{(0)}\) must have at least \Sp{one} denominator, and in view of the form of \(\delta^{(0)}\) it can only be \(p\). Thus \(\delta^{(0)}\) is integral modulo \(p\) only if \(\delta^{(0)}=0\), that is, if \(\delta=\overline{\delta}\); and this completes our proof.

It is thus proved that in every field \(K(\alpha)\) we can find a fundamental system \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) for an arbitrary prime \(p\). If \((\delta^{(1)},\delta^{(2)},\ldots\delta^{(\lambda)})\) is any other system of numbers integral modulo \(p\), then it is related to the fundamental system \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) by a substitution with rational coefficients,
\[\EqKey{en-eq-859-8}\delta^{(i)}=\sum_{k}c_{ik}\gamma^{(k)} \quad (i=1,2,\cdots\lambda), \tag{8}\]
whose coefficients need no longer be \Sp{absolutely} integral, but must be rational numbers \Sp{integral modulo \(p\)}, since \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) is a fundamental system modulo \(p\).

The determinant \(|c_{ik}|\) is therefore also a rational number integral modulo \(p\), and from the solution of the \(\lambda\) equations \Go{en-eq-859-8}{(8)},
\[\gamma^{(i)}=\sum_{k}c_{ik}'\delta^{(k)}, \quad (i=1,2,\cdots\lambda), \tag{8a}\]
where the \(c_{ik}'\) are again the entries of the system inverse to \((c_{ik})\), we get the following theorem, just as on p. 116:

IX) If \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) is any fundamental system modulo \(p\), every other fundamental system for the same prime is obtained from it by a linear substitution with coefficients integral modulo \(p\),
\[\delta^{(i)}=\sum_{k}c_{ik}\gamma^{(k)},\]
whose determinant \(|c_{ik}|\) is a unit modulo \(p\).

\noindent Equation \Go{en-eq-850-6}{(6)} on p. 117 gives, just as in the place cited, the theorem:

X) A system of algebraic integers modulo \(p\) is a fundamental system modulo \(p\) if and only if its discriminant is divisible by as low a power of this \NFolio{HN08}{123}prime as possible; its discriminant is therefore the greatest common divisor modulo \(p\) of the discriminants of all the systems \((\delta^{(1)},\delta^{(2)},\ldots\delta^{(\lambda)})\) that are integral modulo \(p\).

\Head{\SecKey{B6-s2}\HeadMark{B6-h864}{§ 2. Representation of the Numbers of the Field K(α) for the Domain of p. The Numbers of the Domain K(p,α)}§ 2. Representation of the Numbers of the Field \(K(\alpha)\) for the Domain of \(p\). The Numbers of the Domain \(K(p,\alpha)\).}
Now let
\[\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)} \tag{1}\]
be any fundamental system of \(K(\alpha)\) for the domain of \(p\). Then we have the following simple theorem about the conditions for a number to be divisible by a power of \(p\) with an integer exponent:

A number
\[\EqKey{en-eq-866-2}\gamma=u_{1}\gamma^{(1)}+u_{2}\gamma^{(2)}+\cdots+u_{\lambda}\gamma^{(\lambda)} \tag{2}\]
is algebraically divisible by an integer power \(p^{\delta}\) of \(p\) if and only if all its coefficients \(u_{i}\) are divisible by \(p^{\delta}\).

For if we are to have \(\gamma=p^{\delta}\overline{\gamma}\), where \(\overline{\gamma}=\overline{u}_{1}\gamma^{(1)}+\cdots+\overline{u}_{\lambda}\gamma^{(\lambda)}\) is integral modulo \(p\) and thus has coefficients integral modulo \(p\) \(\overline{u}_{i}\), it follows from the equation
\[u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}=p^{\delta}(\overline{u}_{1}\gamma^{(1)}+\cdots+\overline{u}_{\lambda}\gamma^{(\lambda)})\]
that in general \(u_{i}=p^{\delta}\overline{u}_{i}\) must hold, as was to be proved. This proof also applies to powers \(p^{\delta}\) of \(p\) with negative exponents.

Two numbers \(\gamma\) and \(\gamma'\) are called \Sp{congruent modulo \(p^{\delta}\)} if their difference \(\gamma-\gamma'\) is algebraically divisible by \(p^{\delta}\).

If
\[\gamma=u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}, \quad \gamma'=u_{1}'\gamma^{(1)}+\cdots+u_{\lambda}'\gamma^{(\lambda)}, \tag{3}\]
then \(\gamma-\gamma'\) is divisible by \(p^{\delta}\) only if the same is true of all the differences \(u_{i}-u_{i}'\), that is, only if the \(\lambda\) congruences
\[u_{i}\equiv u_{i}' \quad \ModB{\mon{p^{\delta}}} \tag{3a}\]
hold.

An integer
\[\varepsilon=e_{1}\gamma^{(1)}+e_{2}\gamma^{(2)}+\cdots+e_{\lambda}\gamma^{(\lambda)}\]
whose \(\lambda\) coefficients are integers reduced modulo \(p\), that is, numbers in the list \(0\), \(1\), \(\ldots\), \(p-1\), is to be called \Sp{a reduced integer modulo \(p\) of the domain} \(K(\alpha)\). Two such reduced numbers \(\varepsilon\) and
\[\varepsilon'=e_{1}'\gamma^{(1)}+e_{2}'\gamma^{(2)}+\cdots+e_{\lambda}'\gamma^{(\lambda)}\]
are congruent modulo \(p\) only if they are equal, since each congruence \(e_{i}\equiv e_{i}' \ModB{\mon{p}}\) holds only if \(e_{i}=e_{i}'\). Since each of the numbers \(e_{i}\) can take the values \(0\), \(1\), \(\ldots\), \(p-1\) \NFolio{HN08}{124}independently of the others, there are exactly \(p^{\lambda}\) distinct integers reduced modulo \(p\).

Every algebraic integer modulo \(p\) is congruent modulo \(p\) to one and only one reduced number.

For if \(\gamma=u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}\), where the \(u_{i}\) are rational numbers integral modulo \(p\), then for each coefficient \(u_{i}\) there is an equation
\[u_{i}=e_{i}^{(0)}+pu_{i}', \quad (i=1,2,\cdots\lambda),\]
where \(e_{i}^{(0)}\) is one of the numbers \(0\), \(1\), \(\ldots\), \(p-1\), and \(u_{i}'\) is integral modulo \(p\). Thus multiplying these equations by \(\gamma^{(i)}\) and adding all \(\lambda\) equations gives
\[u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}=e_{1}^{(0)}\gamma^{(1)}+\cdots+e_{\lambda}^{(0)}\gamma^{(\lambda)}+p(u_{1}'\gamma^{(1)}+\cdots+u_{\lambda}'\gamma^{(\lambda)})\]
or
\[\EqKey{en-eq-872-4}\gamma=\varepsilon^{(0)}+p\gamma', \tag{4}\]
where
\[\varepsilon^{(0)}=\sum_{i}e_{i}^{(0)}\gamma^{(i)}\]
is a uniquely determined reduced number and \(\gamma'\) is a number integral modulo \(p\).

With this result I derive a representation of the algebraic integers modulo \(p\) that is a direct generalization of the representation given in \Go{en-eq-866-2}{(2)} on p. 5 for all rational integers in the \(p\)-adic number system.

For if we now represent \(\gamma'\) in \Go{en-eq-872-4}{(4)} as we did \(\gamma\) before, and continue, we get a series of equations
\[\EqKey{en-eq-874-4a}\begin{aligned}\gamma'&=\varepsilon^{(1)}+p\gamma'',\\ \gamma''&=\varepsilon^{(2)}+p\gamma''',\\ \vdots&\\ \gamma^{(\nu)}&=\varepsilon^{(\nu)}+p\gamma^{(\nu+1)}.\end{aligned} \tag{4a}\]
Multiplying equations \Go{en-eq-872-4}{(4)} and \Go{en-eq-874-4a}{(4a)} in turn by \(1\), \(p\), \(p^{2}\ldots p^{\nu}\), adding them, and dropping the terms that cancel on the two sides gives, for any \(\nu\), an equation
\[\gamma=\varepsilon^{(0)}+p\varepsilon^{(1)}+p^{2}\varepsilon^{(2)}+\cdots+p^{\nu}\varepsilon^{(\nu)}+p^{\nu+1}\gamma^{(\nu+1)}, \tag{5}\]
where the coefficients \(\varepsilon^{(0)}\), \(\varepsilon^{(1)}\ldots\) are uniquely determined reduced numbers and \(\gamma^{(\nu+1)}\) is an algebraic integer modulo \(p\).

An algebraic number \(\gamma\) that is integral modulo \(p\) is thus congruent, modulo any power \(p^{\nu+1}\) of \(p\), however high, to a number
\[\varepsilon^{(0)}+\varepsilon^{(1)}p+\varepsilon^{(2)}p^{2}+\cdots+\varepsilon^{(\nu)}p^{\nu}\]
whose coefficients \(\varepsilon^{(i)}\) are uniquely determined reduced numbers of \(K(\alpha)\).

\NFolio{HN08}{125}Since every fraction has the form \(\delta=\frac{\gamma}{p^{\varrho}}\), where \(\gamma\) is an algebraic integer, we get an equation for every fraction at once:
\[\delta=\frac{\varepsilon^{(-\varrho)}}{p^{\varrho}}+\frac{\varepsilon^{-(\varrho-1)}}{p^{\varrho-1}}+\cdots+\frac{\varepsilon^{(-1)}}{p}+\varepsilon^{(0)}+\cdots+\varepsilon^{(\nu)}p^{\nu}+\gamma^{(\nu+1)}p^{\nu+1}. \tag{5a}\]
This gives the following theorem:

Every number of \(K(\alpha)\) is congruent, modulo an arbitrarily high power \(p^{\nu+1}\) of \(p\), to a series
\[\varepsilon^{(r)}p^{r}+\varepsilon^{(r+1)}p^{r+1}+\cdots+\varepsilon^{(\nu)}p^{\nu}\]
whose coefficients are uniquely determined reduced numbers of \(K(\alpha)\), and this series begins with a finite number of negative powers of \(p\) if and only if the number under consideration is fractional modulo \(p\).

\noindent If we expand the \(\lambda\) rational coefficients \(u_{i}\) of a number of \(K(\alpha)\),
\[\gamma=u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}, \tag{6}\]
in powers of \(p\), so that
\[\EqKey{en-eq-878-6a}u_{i}=e_{i}^{(r)}p^{r}+e_{i}^{(r+1)}p^{r+1}+\cdots \quad (p) \quad (i=1,2,\cdots\lambda), \tag{6a}\]
and then collect the terms multiplied by the same powers \(p^{r}\), \(p^{r+1}\ldots\) of \(p\), we get a series
\[\EqKey{en-eq-878-7}\varepsilon^{(r)}p^{r}+\varepsilon^{(r+1)}p^{r+1}+\cdots+\varepsilon^{(\nu)}p^{\nu}+\cdots \tag{7}\]
with uniquely determined coefficients reduced modulo \(p\), which in general continues indefinitely. We see at once that for every power \(p^{\nu+1}\) of \(p\) we have
\[\EqKey{en-eq-878-7a}\gamma\equiv\varepsilon^{(r)}p^{r}+\varepsilon^{(r+1)}p^{r+1}+\cdots+\varepsilon^{(\nu)}p^{\nu} \quad \ModB{\mon{p^{\nu+1}}}, \tag{7a}\]
where on the right is the part of our series \Go{en-eq-878-7}{(7)} that remains when we omit all terms multiplied by \(p^{\nu+1}\), \(p^{\nu+2}\), \(\ldots\).

Since the coefficients \(u_{i}\) of \(\gamma\) are rational numbers, their expansions \Go{en-eq-878-6a}{(6a)} give only \(p\)-adic series that are either purely periodic or mixed periodic. It follows easily that the algebraic numbers \(\varepsilon^{(r)}\), \(\varepsilon^{(r+1)}\), \(\ldots\) reduced modulo \(p\) also give a series that is purely periodic or mixed periodic. Thus every algebraic number \(\gamma\) of \(K(\alpha)\) stands in the relation expressed by congruences \Go{en-eq-878-7a}{(7a)} to just one such periodic series. Conversely, one could verify very easily that every periodic series
\[\varepsilon^{(r)}p^{r}+\varepsilon^{(r+1)}p^{r+1}+\cdots\]
\NFolio{HN08}{126}uniquely determines an algebraic number of the domain \(K(\alpha)\) for which congruences \Go{en-eq-878-7a}{(7a)} hold modulo every power \(p^{\nu+1}\) of \(p\), however high.

Starting from this fact, we extended the domain \(K(1)\) of \Sp{rational} numbers in the second chapter in the following way. We defined the totality of all series
\[e^{(r)}p^{r}+e^{(r+1)}p^{r+1}+\cdots\]
with coefficients \(e^{(i)}\) that are \Sp{rational} integers reduced modulo \(p\) as the so-called \(p\)-adic numbers, that is, number-quantities of a larger domain \(K(p)\). For these we defined what it means for two number-quantities to be equal and, on the basis of this definition, defined the elementary operations rigorously and in such a way that they remain valid for the narrower domain \(K(1)\) of the rational numbers.

In exactly the same way I now want to extend the domain \(K(\alpha)\) of rational functions of \(\alpha\). Let \(\alpha\) be as before an algebraic number of order \(\lambda\), let \(K(\alpha)\) be the field generated by \(\alpha\), and let \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) be a fundamental system modulo \(p\) chosen once and for all; let
\[\varepsilon=e_{1}\gamma^{(1)}+e_{2}\gamma^{(2)}+\cdots+e_{\lambda}\gamma^{(\lambda)} \quad (e_{i}=0,1,\cdots p-1)\]
denote in general any algebraic number reduced modulo \(p\). I then consider the domain of all number-quantities
\[\EqKey{en-eq-881-8}\gamma=\varepsilon^{(r)}p^{r}+\varepsilon^{(r+1)}p^{r+1}+\cdots \tag{8}\]
whose coefficients \(\varepsilon^{(i)}\) are numbers of \(K(\alpha)\) reduced modulo \(p\) that can be calculated as far as we please according to a given rule of formation. I call the totality of all these number-quantities \Sp{the \(p\)-adic algebraic numbers of the field} \(K(\alpha)\), or, more briefly, \Sp{the numbers of the field \(K(p,\alpha)\)}. These algebraic \(p\)-adic numbers differ from the rational \(p\)-adic numbers
\[e^{(r)}p^{r}+e^{(r+1)}p^{r+1}+\cdots \quad (e^{(k)}=0,1,\cdots p-1),\]
the only ones we considered in the second chapter, solely in that the coefficients \(e^{(k)}\) there were well-defined \Sp{rational} integers reduced modulo \(p\), while the coefficients \(\varepsilon^{(k)}\) now appearing are well-defined \Sp{algebraic} integers of the field \(K(\alpha)\) reduced modulo \(p\). But it will turn out that all the rules of calculation for the rational \(p\)-adic numbers remain valid unchanged for the algebraic \(p\)-adic numbers.

A \(p\)-adic algebraic number \(\gamma\) is called \Sp{fractional} or \Sp{integral} according as its expansion \Go{en-eq-881-8}{(8)} begins with a negative power of \(p\) or not. For simplicity, I will first consider only integers \NFolio{HN08}{127}\[\gamma=\varepsilon^{(0)}+\varepsilon^{(1)}p+\varepsilon^{(2)}p^{2}+\cdots+\varepsilon^{(k)}p^{k}+\cdots \quad (p),\]
some of whose initial coefficients \(\varepsilon^{(0)}\), \(\varepsilon^{(1)}\), \(\ldots\) may be zero. But I note that all the definitions and theorems hold word for word for numbers fractional modulo \(p\) as well. I write these number-quantities in the abbreviated form
\[\gamma=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots \tag{8a}\]
and again call the reduced algebraic numbers \(\varepsilon^{(0)}\), \(\varepsilon^{(1)}\), \(\ldots\) the \Sp{digits} of the number \(\gamma\). The fractions
\[\delta=\varepsilon^{(-\varrho)}\ldots\varepsilon^{(-1)}\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots \tag{8b}\]
differ from the \(p\)-adic integers only in that more than one digit stands before the comma.

I call the ordinary algebraic number of the domain \(K(\alpha)\),
\[\gamma^{(k)}=\varepsilon^{(0)}+\varepsilon^{(1)}p+\cdots+\varepsilon^{(k)}p^{k}=\varepsilon^{(0)},\varepsilon^{(1)}\cdots\varepsilon^{(k)},\]
which is obtained from the \(p\)-adic number \(\gamma\) by omitting all terms divisible by \(p^{k+1}\), the \(k\)th \Sp{approximate value of \(\gamma\)}. These approximate values
\[\gamma^{(0)}=\varepsilon^{(0)}, \quad \gamma^{(1)}=\varepsilon^{(0)},\varepsilon^{(1)}, \quad \gamma^{(2)}=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)},\cdots \tag{9}\]
then form a uniquely determined sequence of well-defined algebraic integers of the domain \(K(\alpha)\), for which we have in general
\[\gamma^{(k)}=\gamma^{(k-1)}+\varepsilon^{(k)}p^{k}\]
or
\[\gamma^{(k)}\equiv\gamma^{(k-1)} \quad \ModB{\mon{p^{k}}}. \tag{9a}\]
If \(\delta=\varepsilon^{(-r)}\ldots\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots\) is a fraction, it also has nonzero approximate values of negative order,
\[\delta^{(-r)}=\frac{\varepsilon^{(-r)}}{p^{r}}, \quad \delta^{-(r-1)}=\frac{\varepsilon^{(-r)}}{p^{r}}+\frac{\varepsilon^{-(r-1)}}{p^{r-1}},\cdots, \tag{9b}\]
and we see at once that the following theorem holds:

A \(p\)-adic algebraic number is fractional or integral according as all its approximate values are fractions or integers of the domain \(K(\alpha)\).

Two numbers of the domain \(K(p,\alpha)\),
\[\gamma=\varepsilon^{(0)},\varepsilon^{(1)}\ldots\varepsilon^{(k)}\varepsilon^{(k+1)}\ldots; \quad \gamma'=\varepsilon^{(0)},\varepsilon^{(1)}\ldots\varepsilon^{(k)}\overline{\varepsilon}^{(k+1)}\ldots,\]
are called \Sp{congruent modulo \(p^{k+1}\)} if their \(k\)th approximate values \(\gamma^{(k)}\) and \(\gamma'^{(k)}\) are still equal, while \(\gamma^{(k+1)}\) and \(\gamma'^{(k+1)}\) may already differ. This is the case if and only if the digits \(\varepsilon^{(0)}\), \(\varepsilon^{(1)}\), \(\ldots\) up to \(\varepsilon^{(k)}\) are the same in both numbers.

\NFolio{HN08}{128}Two numbers \(\gamma\) and \(\gamma'\) of the domain \(K(p,\alpha)\) are to be called \Sp{equal for the domain of \(p\)} if, for every power of \(p\), however high, their approximate values
\[\gamma^{(0)},\gamma^{(1)},\gamma^{(2)},\ldots; \quad \gamma'^{(0)},\gamma'^{(1)},\gamma'^{(2)},\ldots\]
are congruent modulo that power once their order is sufficiently high; and again this is obviously the case only if their coefficients of expansion \(\varepsilon^{(r)}\) and \(\varepsilon'^{(r)}\) agree for every index \(r\). In particular, a number \(\gamma\) is zero if its approximate values \(\gamma^{(r)}\) are divisible by any power of \(p\), however high, provided only that we choose the index \(r\) large enough.

With this definition of equality, a number \(\gamma=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots\) with approximate values \(\gamma^{(0)}\), \(\gamma^{(1)}\), \(\ldots\) can also be defined as the limit of its approximate values, that is, by the equation
\[\gamma=\lim_{k=\infty}\gamma^{(k)} \quad (p).\]

We will sometimes set aside the restriction that the digits \(\varepsilon^{(i)}\) be integers \Sp{reduced} modulo \(p\), and widen our discussion to include numbers
\[\gamma=\overline{\varepsilon}^{(0)}+\overline{\varepsilon}^{(1)}p+\cdots\]
whose coefficients are arbitrary, but well-defined, numbers of the domain \(K(\alpha)\) integral modulo \(p\). By the methods used on p. 21 ff., we can then prove the following theorem here as well:

Every unreduced number is equal for the domain of \(p\) to a uniquely determined reduced number.

Just as within the domain \(K(p)\), we define here too the sum, difference, and product of two \(p\)-adic algebraic numbers
\[\gamma=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots \quad \delta=\xi^{(0)},\xi^{(1)}\xi^{(2)}\ldots \quad (p)\]
by the equations
\[\begin{aligned}\gamma\pm\delta&=\lim_{k=\infty}(\gamma^{(k)}\pm\delta^{(k)})\\ \gamma\delta&=\lim_{k=\infty}(\gamma^{(k)}\delta^{(k)})\end{aligned} \quad (p), \tag{10}\]
and we prove, as on p. 24 ff. in the place cited, that each of these three elementary operations leads to a uniquely determined \(p\)-adic number.

Indeed, these definitions show that the sum, difference, and product of two numbers of the domain \(K(p,\alpha)\),
\[\gamma=\varepsilon^{(0)}+\varepsilon^{(1)}p+\varepsilon^{(2)}p^{2}+\cdots; \quad \delta=\xi^{(0)}+\xi^{(1)}p+\cdots \quad (p),\]
\NFolio{HN08}{129}have the following unreduced forms:
\[\begin{aligned}\gamma\pm\delta&=(\varepsilon^{(0)}\pm\xi^{(0)})+p(\varepsilon^{(1)}\pm\xi^{(1)})+\cdots\\ \gamma\delta&=\varepsilon^{(0)}\xi^{(0)}+p(\varepsilon^{(0)}\xi^{(1)}+\varepsilon^{(1)}\xi^{(0)})+\cdots.\end{aligned}\]
These uniquely determine their reduced form.

\Head{\SecKey{B6-s3}\HeadMark{B6-h892}{§ 3. The Field K(p,α) Whose Defining Equation Is Indecomposable for the Domain of p}§ 3. The Field \(K(p,\alpha)\) Whose Defining Equation Is Indecomposable for the Domain of \(p\).}
For the closer study of the \(p\)-adic algebraic numbers, to which I now turn, another representation of them is especially important. In the preceding section I showed that all \(p\)-adic algebraic numbers can be represented in the form
\[\EqKey{en-eq-893-1}\gamma=u_{1}\gamma^{(1)}+u_{2}\gamma^{(2)}+\cdots+u_{\lambda}\gamma^{(\lambda)} \quad (p), \tag{1}\]
where \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) are the elements of a fundamental system for the field \(K(\alpha)\) and the coefficients \(u_{i}\) are arbitrary rational \(p\)-adic numbers. Now each of the \(\lambda\) algebraic numbers \(\gamma^{(i)}\) is a rational function of \(\alpha\) with ordinary rational coefficients, so we see that every \(p\)-adic number of the domain can be represented in the form
\[\EqKey{en-eq-893-2}\gamma=\varphi(\alpha), \tag{2}\]
where \(\varphi(\alpha)\) denotes a rational function of \(\alpha\) with rational \Sp{\(p\)-adic} coefficients. Conversely, as I will show on p. 133, every such rational function whose denominator is nonzero is equal to a \(p\)-adic number \Go{en-eq-893-1}{(1)}. Thus the study of the numbers \Go{en-eq-893-2}{(2)} coincides completely with that of the \(p\)-adic algebraic numbers \Go{en-eq-893-1}{(1)}, and in what follows I will start from the representation \Go{en-eq-893-2}{(2)} of the numbers of the domain \(K(p,\alpha)\).

This study of the \(p\)-adic algebraic numbers \Go{en-eq-893-2}{(2)} of the domain \(K(p,\alpha)\), that is, of the rational functions of \(\alpha\) with \(p\)-\Sp{adic} coefficients, now leads to essentially the same results as the study in the fifth chapter of the algebraic numbers of the field \(K(\alpha)\), that is, of the rational functions of \(\alpha\) with ordinary \Sp{rational} coefficients. The only difference, but a very important one, is that in the place cited we assumed from the outset that the defining equation for \(\alpha\),
\[\EqKey{en-eq-894-3}f(x)=x^{\lambda}+a_{1}x^{\lambda-1}+\cdots+a_{\lambda}=0, \tag{3}\]
was irreducible in the domain \(K(1)\) of the rational numbers. For in general it by no means follows that this equation must also be \NFolio{HN08}{130}indecomposable for the larger domain \(K(p)\) of the \(p\)-adic numbers. But even this difference disappears if we can assume that \(f(x)\) cannot be decomposed into factors of lower degree, not just within the field \(K(1)\) but also within the field \(K(p)\).

We can and will make this assumption for the rest of our study: first, the results of the fourth chapter enable us to decide whether a given function \(f(x)\) is irreducible within \(K(p)\) or not; and second, all the defining equations \Go{en-eq-894-3}{(3)} we will study later will indeed turn out to be indecomposable for the domain of \(p\) as well.

Suppose, then, that the defining equation \Go{en-eq-894-3}{(3)} is now irreducible for the domain of \(p\) as well; let \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\lambda}\) again be its roots, and let \(\alpha\) denote any one of them. The reason why all the theorems about the numbers of the field \(K(p,\alpha)\) now agree with the corresponding theorems for the field \(K(\alpha)\) is that, under the assumption we have just made, the fundamental theorem also holds for the domain \(K(p,\alpha)\):

A root \(\alpha\) of the irreducible equation \Go{en-eq-894-3}{(3)} satisfies, for the domain of \(p\), another equation
\[\EqKey{en-eq-897-4}g(x)=g_{0}x^{m}+g_{1}x^{m-1}+\cdots+g_{m}=0 \quad (p), \tag{4}\]
whose coefficients are rational \(p\)-adic numbers, if and only if its left-hand side is divisible by \(f(x)\) for the domain of \(p\), that is, if
\[g(x)=f(x)h(x) \quad (p).\]

But let me point out once more that saying that \(\alpha\) is \Sp{for the domain of \(p\)} a root of equation \Go{en-eq-897-4}{(4)} with \(p\)-adic coefficients means something entirely different from saying that \(\alpha\) satisfies an equation with rational coefficients \Sp{in magnitude}. For by the definition given at the top of p. 128,
\[g(\alpha)=0, \quad (p)\]
if the approximate values of \(g(\alpha)\) of sufficiently high order are \Sp{algebraically} divisible by every power of \(p\), however high.

The proof of this theorem is very simple. Suppose that \(g(x)\) were not divisible by \(f(x)\). Since \(f(x)\) is irreducible, the two functions \(f(x)\) and \(g(x)\) are coprime, so we can use the Euclidean algorithm to find two multipliers \(f_{1}(x)\) and \(g_{1}(x)\) such that
\[f(x)f_{1}(x)+g(x)g_{1}(x)=1 \quad (p).\]
But substituting \(x=\alpha\) in this equation would give \(0=1\). Since our last assumption thus leads to a contradiction, the theorem is proved. Two theorems follow at once:

\NFolio{HN08}{131}An equation
\[\EqKey{en-eq-900-5}g(\alpha_{1})=0 \quad (p) \tag{5}\]
with rational \(p\)-adic coefficients remains true when we replace \(\alpha_{1}\) in turn by the conjugate numbers \(\alpha_{2}\), \(\ldots\) \(\alpha_{\lambda}\).

An equation of degree less than \(\lambda\),
\[g(x)=g_{1}x^{\lambda-1}+\cdots+g_{\lambda}=0 \quad (p),\]
with \(p\)-adic coefficients can have the root \(x=\alpha\) only if all its coefficients \(g_{i}\) are equal to zero for the domain of \(p\).

I now consider the totality of all rational functions of \(\alpha\),
\[\beta=\varphi(\alpha) \quad (p), \tag{6}\]
with arbitrary \(p\)-adic coefficients, and show that they obey literally the same laws as the field \(K(\alpha)\) of rational functions of \(\alpha\) with ordinary rational coefficients.

To every number \(\beta_{1}=\varphi(\alpha_{1})\) there correspond the \(\lambda\) conjugate numbers \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) \(\beta_{\lambda}\), where in general
\[\beta_{i}=\varphi(\alpha_{i}) \quad (p), \tag{6a}\]
and these satisfy the equation of degree \(\lambda\):
\[g(y)=(y-\beta_{1})(y-\beta_{2})\cdots(y-\beta_{\lambda})=y^{\lambda}+b_{1}y^{\lambda-1}+\cdots+b_{\lambda}=0 \quad (p). \tag{6b}\]
Its coefficients, being symmetric functions of \((\alpha_{1},\alpha_{2},\ldots\alpha_{\lambda})\) with rational \(p\)-adic coefficients, are obviously also rational \(p\)-adic numbers (cf. the top of p. 98).

The left-hand side \(g(y)\) of this equation is either itself irreducible for the domain of the rational \(p\)-adic numbers or a power of an irreducible function of the same domain. For suppose that \(g(y)\) splits into several factors, as we can ascertain by a finite number of trials using the theorem just mentioned at the top of p. 68, and let \(g_{1}(y)\) be, say, the irreducible factor that becomes equal to zero for the domain of \(p\) at \(y=\beta_{1}=\varphi(\alpha_{1})\). It follows from the theorem \Go{en-eq-900-5}{(5)} just proved that the equation \(g_{1}(\beta_{1})=g_{1}(\varphi(\alpha_{1}))=0\) remains true when we replace \(\alpha_{1}\) in it by \(\alpha_{2}\), \(\ldots\) \(\alpha_{\lambda}\). So the irreducible function \(g_{1}(y)\) has each of the roots \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) \(\beta_{\lambda}\), and since the same holds for all the irreducible factors, they are all equal. That is,
\[\EqKey{en-eq-904-6c}g(y)=(g_{1}(y))^{\nu} \quad (p), \tag{6c}\]
where \(g_{1}(y)\) is a function of degree \(\mu\) that is irreducible for the domain of \(p\), and \(\mu\nu=\lambda\).

\NFolio{HN08}{132}A \(p\)-adic number-quantity \(\beta=\varphi(\alpha)\) is again called an \Sp{algebraic integer} if the coefficients of the equation \(g(y)=0\) or, what amounts to the same thing, the coefficients of the irreducible equation \(g_{1}(y)=0\) in \Go{en-eq-904-6c}{(6c)}, which \(\beta\) and its conjugates satisfy, are \(p\)-adic \Sp{integers}. In particular, if \(\beta\) is a number of the domain \(K(\alpha)\) that is an integer modulo \(p\) (cf. p. 119 (III)), then it is obviously an algebraic integer by the definition given here as well. Finally, the arguments on p. 99 show that the sum, difference, and product of algebraic integers are again algebraic integers.

Here, too, we can represent all number-quantities that are algebraic integers by a fundamental system. For if
\[\EqKey{en-eq-906-7}\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)} \tag{7}\]
is again a fundamental system modulo \(p\) for the algebraic integers of the domain \(K(\alpha)\), its elements are of course algebraic integers by the definition just given, and hence every number
\[u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}\]
is also an algebraic integer if its coefficients \(u_{i}\) are rational \(p\)-adic integers. On the other hand, exactly as in the middle of p. 121, we can show that a number-quantity
\[\frac{v_{1}\gamma^{(1)}+\cdots+v_{\lambda}\gamma^{(\lambda)}}{p}\]
with \(p\)-adic integer coefficients \(v_{i}\) can be an algebraic integer only if all the coefficients \(v_{i}\) are divisible by \(p\), which proves our assertion.

We also prove, exactly as at the bottom of p. 122, that a system \((\delta^{(1)},\delta^{(2)},\ldots\delta^{(\lambda)})\) of \(\lambda\) \(p\)-adic integers of the domain \(K(p,\alpha)\) is a fundamental system if and only if the determinant \(|c_{ik}|\) of the integral substitution
\[\delta^{(i)}=\sum_{k}c_{ik}\gamma^{(k)} \quad (p) \quad (i=1,2,\cdots\lambda)\]
that relates the system \((\delta^{(i)})\) to the fundamental system \((\gamma^{(i)})\) is a unit for the domain of \(p\).

Now let \(\beta=\varphi(\alpha)\) be any rational function of \(\alpha\) with coefficients in the domain \(K(p)\). If \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) is the fundamental system introduced above in \Go{en-eq-906-7}{(7)}, the proof just given shows that the quantity \(\beta\) can be represented by means of it in the form
\[\beta=u_{1}\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)},\]
where the coefficients
\[u_{i}=e_{i}^{(r)}p^{r}+e_{i}^{(r+1)}p^{r+1}+\cdots \quad (i=1,2,\cdots\lambda)\]
\NFolio{HN08}{133}are integers or fractions of \(K(p)\), and \(r\) is the lowest order number of the \(\lambda\) coefficients \(u_{i}\). If we substitute these values and collect the terms multiplied by \(p^{r}\), \(p^{r+1}\), \(\ldots\), we get for \(\beta\) the representation
\[\EqKey{en-eq-908-8}\beta=\varepsilon^{(r)}p^{r}+\varepsilon^{(r+1)}p^{r+1}+\cdots \quad (p), \tag{8}\]
where the coefficients \(\varepsilon^{(r)}\), \(\varepsilon^{(r+1)}\ldots\) are uniquely determined numbers reduced modulo \(p\). Thus every rational function \(\beta=\varphi(\alpha)\) can be expanded in powers of \(p\) so that the coefficients are numbers of \(K(\alpha)\) reduced modulo \(p\). Every such rational function of \(\alpha\) with \(p\)-adic coefficients is therefore equal to a uniquely determined \(p\)-adic algebraic number \(\sum\varepsilon^{(i)}p^{i}\).

Conversely, as was proved on p. 129 at \Go{en-eq-893-1}{(1)}, every \(p\)-adic algebraic number \(\sum\varepsilon^{(i)}p^{i}\) of the domain \(K(p,\alpha)\) is equal to a rational function \(\varphi(\alpha)\) of \(\alpha\) with rational \(p\)-adic coefficients. This gives the theorem already announced on p. 129:

The field \(K(p,\alpha)\) of all \(p\)-adic algebraic numbers \(\sum\varepsilon^{(k)}p^{k}\) is identical with the totality \(\beta=\varphi(\alpha)\) of all rational functions of \(\alpha\) with rational \(p\)-adic coefficients.

\noindent The domain \(K(\alpha)\) of all rational functions of \(\alpha\) with rational numerical coefficients in the domain \(K(1)\) forms a subdomain of \(K(p,\alpha)\), namely the one in which all the numerical coefficients are periodic.

If we also note that equation \Go{en-eq-908-8}{(8)} for \(\beta\) remains true when we replace \(\alpha\) in it in turn by \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\lambda}\), and that under these substitutions \(\beta\) and the \(\varepsilon^{(k)}\) are replaced by the conjugate numbers \(\beta_{1}\), \(\ldots\) \(\beta_{\lambda}\) and \(\varepsilon_{1}^{(k)}\), \(\ldots\) \(\varepsilon_{\lambda}^{(k)}\), respectively, we arrive at the following result:

If \(\beta=\varphi(\alpha)\) is any rational function of \(\alpha\) whose coefficients are rational \(p\)-adic numbers, then the \(\lambda\) conjugate numbers \(\beta_{i}\) can be expanded in a cycle of conjugate series
\[\beta_{i}=\varepsilon_{i}^{(r)}p^{r}+\varepsilon_{i}^{(r+1)}p^{r+1}+\cdots \quad (i=1,2,\cdots\lambda) \tag{9}\]
that proceed in integer powers of \(p\) and whose coefficients are uniquely determined numbers of \(K(\alpha_{i})\) reduced modulo \(p\).

\Head{\SecKey{B6-s4}\HeadMark{B6-h914}{§ 4. The Units of the Algebraic Field K(p,α)}§ 4. The Units of the Algebraic Field \(K(p,\alpha)\).}
The study of the \(p\)-adic algebraic numbers \(\beta=\varphi(\alpha)\) of the field \(K(p,\alpha)\) at the prime number \(p\) now turns out to be wonderfully simple:

\NFolio{HN08}{134}Every number \(\beta\), along with its \(\lambda\) conjugates, satisfies an equation of degree \(\lambda\), which I now write in its primitive form:
\[\EqKey{en-eq-916-1}G(y)=B_{0}y^{\lambda}+B_{1}y^{\lambda-1}+\cdots+B_{\lambda}=0 \quad (p). \tag{1}\]
So its coefficients \(B_{i}\) are integers of \(K(p)\) that are not all divisible by \(p\). The function \(G(y)\) is either irreducible or a power of an irreducible function. The reciprocal number \(\beta'=\frac{1}{\beta}\) satisfies the equation
\[G'(z)=B_{\lambda}z^{\lambda}+B_{\lambda-1}z^{\lambda-1}+\cdots+B_{0}=0 \quad (p), \tag{1a}\]
in which the coefficients are in reverse order.

Now the number \(\beta\) is an algebraic integer if and only if the coefficient \(B_{0}\) is a unit, for only then are all the coefficients in the equation for \(\beta\),
\[\EqKey{en-eq-917-1b}y^{\lambda}+\frac{B_{1}}{B_{0}}y^{\lambda-1}+\cdots+\frac{B_{\lambda}}{B_{0}}=0, \tag{1b}\]
integers modulo \(p\). The number \(\frac{1}{\beta}\) is an algebraic integer or a fraction according as \(B_{\lambda}\) is a unit or not.

But by the theorem proved in the middle of p. 74, \(G(y)\) can itself be irreducible or a power of an irreducible function only if at least one of the two outer coefficients \(B_{0}\) and \(B_{\lambda}\) is a unit modulo \(p\). Together with the observations just made, this gives the simple and very important theorem:

I) Of any two reciprocal algebraic numbers \(\beta\) and \(\frac{1}{\beta}\), at least one is always an algebraic integer for the domain of \(p\).

This theorem also holds for every rational \(p\)-adic number, for of two reciprocal rational numbers
\[\EqKey{en-eq-920-2}B=p^{b}\cdot E, \quad \frac{1}{B}=p^{-b}\cdot\frac{1}{E}=p^{-b}\cdot\overline{E}, \tag{2}\]
of course the one for which the exponent of \(p\) is not negative is an integer. In the domain of ordinary numbers, by contrast, this theorem no longer holds if we call one number divisible by another when the quotient is a rational integer. Thus in this sense \Sp{both} reciprocal numbers \(\frac{4}{9}\) and \(\frac{9}{4}\) are fractions. But for the domain of the prime number 3 the first is a fraction and the second an integer; for the domain of 2 the first is an integer and the second a fraction.

The same simple theorem holds for the domain \(K(p,\alpha)\) considered here as for the domain \(K(p)\) only because we \NFolio{HN08}{135}were able to assume that the defining equation for \(\alpha\) was irreducible \Sp{for the domain of \(p\) as well}.

If the number \(\beta\) satisfies equation \Go{en-eq-916-1}{(1)}, then
\[n(\beta)=\beta_{1}\beta_{2}\cdots\beta_{\lambda}=(-1)^{\lambda}\cdot\frac{B_{\lambda}}{B_{0}}, \tag{2a}\]
and this number is an integer or a fraction according as \(B_{0}\) is a unit or is divisible by \(p\), that is, according as \(\beta\) is an algebraic integer or not. We can therefore state the following simple theorem:

II) An algebraic \(p\)-adic number \(\beta\) of the domain \(K(p,\alpha)\) is an integer if and only if its norm \(n(\beta)\) is a \(p\)-adic \Sp{integer}\Fn{Thus all the coefficients of equation \Go{en-eq-917-1b}{(1b)} for \(\beta\) are integers if and only if its constant term \(n(\beta)\) is an integer.}.

With these theorems we can now divide the algebraic \(p\)-adic numbers, just like the rational ones, into two classes, namely \Sp{units} and \Sp{nonunits}.

III) A \(p\)-adic algebraic number \(\varepsilon\) is called a \Sp{unit} if both it and its reciprocal \(\frac{1}{\varepsilon}\) are integers.

\noindent The same definition also holds for the domain of the rational \(p\)-adic numbers, for the numbers \(B\) and \(\frac{1}{B}\) in \Go{en-eq-920-2}{(2)} are both integers if and only if \(b=0\), so that \(B=E\).

By theorems II) and III) just proved, \(\varepsilon\) is an algebraic unit if and only if
\[n(\varepsilon)\text{ and }n\left(\frac{1}{\varepsilon}\right)=\frac{1}{n(\varepsilon)}\]
are both \(p\)-adic integers, and this is the case if and only if \(n(\varepsilon)=e_{0}+e_{1}p+\cdots\) is a unit.

IV) So the numbers \(\varepsilon\) that are algebraic units are precisely those whose norms are rational units.

If \(\varepsilon\) and \(\varepsilon'\) are two algebraic units, so that \(n(\varepsilon)=E\) and \(n(\varepsilon')=E'\) are rational units, then
\[\begin{gathered}n(\varepsilon\varepsilon')=n(\varepsilon)n(\varepsilon')=EE',\\ n\left(\frac{\varepsilon}{\varepsilon'}\right)=\frac{n(\varepsilon)}{n(\varepsilon')}=\frac{E}{E'}\end{gathered}\]
are again units, and so we have the theorem:

V) The product of any number of units is again a unit, and the quotient of two units is again a unit. In particular, it follows that every positive or negative power of a unit is again a unit.

If any power \(\varepsilon^{\nu}\) of an algebraic number \(\varepsilon\) is a unit, then \(\varepsilon\) itself is a unit; for if \NFolio{HN08}{136}\[n(\varepsilon^{\nu})=(n(\varepsilon))^{\nu}\]
is a unit of \(K(p)\), then of course \(n(\varepsilon)\) can only be a unit of the same domain.

Given two \(p\)-adic algebraic numbers \(\alpha\) and \(\beta\), we say that \Sp{the first is divisible by the second} if the quotient \(\gamma=\frac{\alpha}{\beta}\) is an algebraic integer\Fn{We express this fact again as follows:
\[\alpha\equiv 0 \quad \ModB{\mon{\beta}}.\]
}. Since, as we showed above, at least one of the two numbers
\[\gamma=\frac{\alpha}{\beta}\text{ and }\frac{1}{\gamma}=\frac{\beta}{\alpha}\]
is an algebraic integer, we have the theorem:

VI) Of two \(p\)-adic numbers \(\alpha\) and \(\beta\), at least one is divisible by the other.

If \(\alpha\) is divisible by \(\beta\), so that \(\gamma=\frac{\alpha}{\beta}\) is an algebraic integer, then
\[n(\gamma)=\frac{n(\alpha)}{n(\beta)}\]
must be a rational \Sp{integer}; so \(n(\alpha)\) must have an order in \(p\) greater than or at least equal to that of \(n(\beta)\). The number \(\frac{\beta}{\alpha}=\frac{1}{\gamma}\) is also an integer, so that not only is \(\alpha\) divisible by \(\beta\) but \(\beta\) is divisible by \(\alpha\), if and only if \(\frac{n(\beta)}{n(\alpha)}\) is also an integer, that is, if \(n(\beta)\) and \(n(\alpha)\) have the same order number. Only in this case is \(\frac{\alpha}{\beta}=\varepsilon\) a unit, that is, \(\alpha=\beta\varepsilon\).

VII) Two \(p\)-adic numbers that differ only by a unit factor, so that each is divisible by the other, will be called \Sp{equivalent numbers}.

\noindent Then we have the theorem:

VIII) Of two numbers \(\alpha\) and \(\beta\), it is always the one whose norm is of higher order that is divisible by the other; they are equivalent if and only if their norms are of the same order.

Two numbers \(\alpha\) and \(\alpha'\) of the field \(K(p,\alpha)\) are called \Sp{congruent} modulo a third number \(\beta\) if \(\alpha-\alpha'\) is divisible by \(\beta\), that is, if \(n(\alpha-\alpha')\) is divisible by \(n(\beta)\). If we again write this congruence in the form
\[\EqKey{en-eq-938-3}\alpha\equiv\alpha' \quad \ModB{\mon{\beta}}, \tag{3}\]
it can be replaced entirely by the congruence
\[n(\alpha-\alpha')\equiv 0 \quad \ModB{\mon{n(\beta)}}. \tag{3a}\]
Since \(n(\beta\varepsilon)=n(\beta)E\) has the same order number as \(n(\beta)\), we have:

\NFolio{HN08}{137}IX) Every congruence \Go{en-eq-938-3}{(3)} remains true if we replace the modulus \(\beta\) by any equivalent number \(\beta\varepsilon\). Of course, it remains true a fortiori if we replace \(\beta\) by any divisor of \(\beta\).

We will usually take a power of the prime number \(p\) as modulus. If two integers \(\beta_{1}\) and \(\beta_{1}'\) of the field \(K(p,\alpha_{1})\) are congruent for a power \(p^{h}\) of \(p\) with a positive integer exponent, then the congruence
\[\beta_{1}\equiv\beta_{1}' \quad \ModB{\mon{p^{h}}}\]
stands for an equation
\[\beta_{1}=\beta_{1}'+p^{h}\gamma_{1},\]
where \(\gamma_{1}\) is an integer of \(K(p,\alpha_{1})\). This equation remains true when we pass to the \(\lambda\) conjugate values, so the \(\lambda\) equations
\[\beta_{i}=\beta_{i}'+p^{h}\gamma_{i} \quad (i=1,2,\cdots\lambda)\]
hold. Multiplying these \(\lambda\) equations gives
\[n(\beta)=n(\beta')+p^{h}g_{1}+p^{2h}g_{2}+\cdots,\]
where the numbers \(g_{1}\), \(g_{2}\), \(\ldots\) are symmetric polynomials with integer coefficients in \((\beta_{1}',\penalty300 \ldots\beta_{\lambda}',\penalty300 \gamma_{1},\penalty300 \ldots\gamma_{\lambda})\), and hence integers of \(K(p)\).

X) Thus if two algebraic integers are congruent modulo \(p^{h}\), then their norms too are congruent, at least for the same modulus.

I now want to find which of the numbers of the field \(K(p,\alpha)\) are units. If we write the number under study in the form
\[\beta=p^{\varrho}(\varepsilon^{(0)}+\varepsilon^{(1)}p+\cdots)=p^{\varrho}\gamma,\]
we see first that \(\varrho=0\) must hold. For one thing, \(\varrho\) cannot be negative, since then \(\beta\) would not be an algebraic integer. But \(\varrho\) cannot be positive either, for then
\[n(\beta)=n(p^{\varrho})n(\gamma)=p^{\lambda\varrho}\cdot G\]
would not be a rational unit of \(K(p)\), since the norm \(G\) of the algebraic integer \(\gamma\) is also an integer. So the number \(\beta\) can be a unit only if it has the form
\[\beta=\varepsilon^{(0)}+\varepsilon^{(1)}p+\varepsilon^{(2)}p^{2}+\cdots \quad (p)\]
and the reduced number \(\varepsilon^{(0)}\) is not zero. But not every number of this form need be a unit. Now since
\[\beta\equiv\varepsilon^{(0)} \quad \ModB{\mon{p}},\]
it follows from the theorem X) just proved that
\[n(\beta)\equiv n(\varepsilon^{(0)}) \quad \ModB{\mon{p}}.\]
\NFolio{HN08}{138}That is, \(n(\beta)\) is not divisible by \(p\) if and only if the same is true of \(n(\varepsilon^{(0)})\). This gives the theorem:

XI) A number \(\beta=\varepsilon^{(0)}+\varepsilon^{(1)}p+\cdots\) is a unit if and only if its initial term \(\varepsilon^{(0)}\) is a unit.

So to find all the algebraic units we need only pick out, from the \(p^{\lambda}\) reduced numbers
\[\varepsilon=e_{1}\gamma^{(1)}+e_{2}\gamma^{(2)}+\cdots+e_{\lambda}\gamma^{(\lambda)} \quad (e_{k}=0,1,\cdots p-1), \tag{4}\]
those that are units, which we can do by forming their norms. This gives us a complete system of units incongruent modulo \(p\), and every other unit is congruent modulo \(p\) to exactly one of them.

\Head{\SecKey{B6-s5}\HeadMark{B6-h945}{§ 5. The Prime Number of the Algebraic Field K(p,α)}§ 5. The Prime Number of the Algebraic Field \(K(p,\alpha)\).}
I now want to study the algebraic numbers \(\beta\) that are not units. Since at least one of the two numbers \(\beta\) and \(\frac{1}{\beta}\) is an algebraic integer, I can take \(\beta\) to be an algebraic integer and assume it is not a unit, so that \(n(\beta)\) is divisible by \(p\).

The prime number \(p\) itself is among these numbers \(\beta\), since \(n(p)=p^{\lambda}\) is divisible by \(p\). But in the domain of the \(p\)-adic algebraic numbers, the number \(p\) generally loses the characteristic property of a prime number: that it has no divisor apart from itself and the unit. For if \(\beta\) is any number whose norm \(n(\beta)=p^{b}E\) is of lower order than \(\lambda\), then \(\frac{p}{\beta}\) is an algebraic integer, so \(\beta\) is a divisor of \(p\). But \(\beta\) is a \Sp{proper} divisor of \(p\), that is, not equivalent to \(p\), since of course \(\frac{\beta}{p}\) is not an integer.

As we will see in a moment, the prime number that takes the place of \(p\) is the algebraic integer \(\pi\) for which
\[n(\pi)=p^{f}E \tag{1}\]
is of the lowest possible but \Sp{positive} order \(f\). There must be such a number \(\pi\), for the order number of \(n(\beta)\) for every algebraic integer \(\beta\) is a positive integer or zero, and among the positive order numbers there must be a least one. Now there are indeed infinitely many algebraic numbers besides \(\pi\) whose norms have this least positive order number, but as we saw, every other such number \(\pi'\) is equivalent to \(\pi\), so it differs from it only by a unit factor. Conversely, for every number \(\pi'=\pi\varepsilon\) equivalent to \(\pi\), we also have
\[n(\pi')=n(\pi)n(\varepsilon)=p^{f}\overline{E}. \tag{1a}\]

\NFolio{HN08}{139}We will call such a number \(\pi\), or any \(\pi'\) equivalent to it, \Sp{the prime number of the domain} \(K(p,\alpha)\), with every prime number \(\pi'\) equivalent to \(\pi\) counting as the same as \(\pi\). The following theorems, which are very easy to prove, justify this name:

I) In the domain of algebraic integers, the prime number \(\pi\) has no proper divisor apart from the units.

\noindent For if \(\beta\) is an integer but not a unit, then the order of \(n(\beta)\) is greater than or equal to that of \(n(\pi)\). In the first case \(\pi\) is a proper divisor of \(\beta\); in the second \(\beta=\pi\varepsilon\).

This immediately gives the theorem:

II) Every algebraic integer is either a unit or divisible by \(\pi\).

We also have the fundamental theorem that brings out the characteristic prime property of the number \(\pi\):

III) The product of two integers is divisible by the prime number \(\pi\) if and only if at least one of the factors is a multiple of \(\pi\).

For if neither of the two integers \(\gamma\) and \(\gamma'\) is divisible by \(\pi\), then by the preceding theorem both are units, and so their product \(\gamma\gamma'\) is also a unit.

So apart from the numbers equivalent to \(\pi\), there is only a single prime number in the domain of the algebraic \(p\)-adic numbers. It is just that this prime is not \(p\), as it was in the domain of the rational \(p\)-adic numbers, but in general a number \(\pi\) that is a divisor of \(p\). But within \(K(p,\alpha)\) this prime number \(\pi\) has exactly the same properties as \(p\) does in the domain \(K(p)\). Above all, the fundamental theorem holds here too:

IV) Every algebraic number \(\beta\), integer or fraction, has just one representation of the form
\[\beta=\varepsilon\pi^{\varrho}, \tag{2}\]
where \(\varrho\) is a positive or negative integer or zero, and \(\varepsilon\) denotes a unit of our domain.

\noindent Indeed, let
\[n(\beta)=p^{b}\cdot E.\]
We can always write the exponent \(b\) in the form
\[b=\varrho f+f_{0},\]
where \(f_{0}\) is either zero or one of the numbers \(1\), \(2\), \(\cdots\) \(f-1\). Then \NFolio{HN08}{140}we see at once that \(f_{0}=0\), so that \(b\) must be a multiple of \(f\). For if we form the number
\[\pi'=\frac{\beta}{\pi^{\varrho}},\]
then of course
\[n(\pi')=\frac{n(\beta)}{(n(\pi))^{\varrho}}=p^{b-\varrho f}\cdot E_{0}=p^{f_{0}}E_{0}.\]
So if \(f_{0}>0\), then \(\pi'\) would be an integer of our domain whose norm would have order number \(f_{0}\), and thus a lower order number than that for \(\pi\), contrary to the assumption we made about \(\pi\). So \(f_{0}=0\), and hence
\[\pi'=\frac{\beta}{\pi^{\varrho}}=\varepsilon\]
must be a unit. Thus we do indeed have
\[\beta=\varepsilon\pi^{\varrho},\]
as was to be proved.

Here too I will call the integer exponent \(\varrho\) \Sp{the order number of \(\beta\)}. If \(\varrho\) is positive or zero, then \(\beta\) is an algebraic integer; if \(\varrho\) is negative, then \(\beta\) is a fraction. A number \(\beta'\) is divisible by \(\beta\) if and only if its order number satisfies \(\varrho'\geqq\varrho\); the two numbers are equivalent if their order numbers are equal. So a number \(\pi'\) is also a prime number of the domain \(K(p,\alpha)\) only if it has order number one. In particular, if \(\varrho=0\), then \(\beta\) is a unit. From the equation
\[n(\beta)=n(\pi^{\varrho}\varepsilon)=p^{\varrho f}\cdot E\]
we get the theorem:

V) If the norm of the prime number \(\pi\) has order number \(f\), then the norm of every \(p\)-adic algebraic number \(\beta\) has order number \(\varrho f\), which is equal to \(f\) times the order number \(\varrho\) of \(\beta\).

The number \(p\) itself is exactly divisible by a certain power \(\pi^{e}\) of \(\pi\). Passing to the norm in the equation
\[p=\pi^{e}\varepsilon, \tag{3}\]
we find that \(n(p)=p^{\lambda}=p^{ef}\), so that we must have
\[ef=\lambda. \tag{3a}\]

VI) Thus the domain \(K(p,\alpha)\) of the \(p\)-adic algebraic numbers differs from the domain \(K(p)\) of the rational \(p\)-adic numbers only in that in the former, \(p\) is in \NFolio{HN08}{141}general not itself a prime number, but the \(e\)th power of a prime number \(\pi\), with exponent \(e\) an exact divisor of the degree \(\lambda\) of the field \(K(\alpha)\).

If we choose another prime number \(\pi'\) in place of \(\pi\) and note that the two differ only by a unit factor, we see that neither the order numbers introduced here for the numbers \(\beta\) nor the number \(e\) depends on the choice of \(\pi\).

Since the product and the quotient of two units are again units, multiplying and dividing two numbers
\[\beta=\varepsilon\pi^{\varrho}, \quad \beta'=\varepsilon'\pi^{\varrho'} \tag{4}\]
of orders \(\varrho\) and \(\varrho'\) gives the equations
\[\beta\beta'=\overline{\varepsilon}\pi^{\varrho+\varrho'}, \quad \frac{\beta}{\beta'}=\overline{\overline{\varepsilon}}\pi^{\varrho-\varrho'}, \tag{4a}\]
where \(\overline{\varepsilon}\) and \(\overline{\overline{\varepsilon}}\) are again units.

VII) Thus the order number of the product or quotient of two numbers of our domain is the sum or difference, respectively, of the orders of those numbers.

Since the number zero has order number infinity, the fundamental theorem of the multiplicative theory of numbers also holds for the domain of the \(p\)-adic algebraic numbers:

VIII) The product of two numbers is equal to zero if and only if at least one of the factors is zero.

It is now very easy to choose a prime divisor \(\pi\) of the domain \(K(p,\alpha)\) by a finite number of trials, \Sp{and if we like we can choose it to be an algebraic integer of the smaller domain \(K(\alpha)\)}.

For an integer of the domain \(K(p,\alpha)\) is such a prime number if and only if it divides every algebraic integer
\[\EqKey{en-eq-970-5}\gamma=\varepsilon^{(0)}+\varepsilon^{(1)}p+\cdots \tag{5}\]
of the same domain that is not a unit, that is, every one for which the initial term \(\varepsilon^{(0)}\) is not a unit.

Now suppose first that all the \(p^{\lambda}-1\) reduced numbers modulo \(p\),
\[\varepsilon^{(0)}=e_{1}\gamma^{(1)}+e_{2}\gamma^{(2)}+\cdots+e_{\lambda}\gamma^{(\lambda)} \quad (e_{i}=0,1,\cdots p-1), \tag{6}\]
apart from zero, are units, as we can ascertain by forming the norms \(n(\varepsilon^{(0)})\). Then \(p\) itself is a prime number in the field \(K(p,\alpha)\), for every number \(\gamma\) in \Go{en-eq-970-5}{(5)} of course satisfies
\[\gamma\equiv\varepsilon^{(0)} \quad \ModB{\mon{p}}. \tag{7}\]
\NFolio{HN08}{142}That is, \(p\) divides every integer \(\gamma\) whose initial term is equal to zero, and which is therefore not a unit.

If, on the other hand, not all the reduced numbers \(\varepsilon^{(0)}\) are units, and if \(\pi^{(0)}\) is chosen among them so that its norm has the smallest possible but \Sp{positive} order number, then precisely for that reason \(\pi^{(0)}\) divides all the numbers \(\varepsilon^{(0)}\) reduced modulo \(p\) that are not units. Moreover, \(\pi^{(0)}\) also divides \(p\): by (I) on p. 134, after all, one of the two numbers \(\frac{\pi^{(0)}}{p}\) and \(\frac{p}{\pi^{(0)}}\) must be an integer, and the first could be an integer only if the \Sp{reduced} number \(\pi^{(0)}\) were divisible by \(p\), that is, if all the coefficients \(e_{i}\) of \(\pi^{(0)}\) were equal to zero.

So for every number \(\gamma\) in \Go{en-eq-970-5}{(5)}, the congruence
\[\gamma\equiv\varepsilon^{(0)}, \quad \ModB{\mon{\pi^{(0)}}}\]
holds also modulo \(\pi^{(0)}\). And since \(\varepsilon^{(0)}\) is a multiple of \(\pi^{(0)}\) if \(\varepsilon^{(0)}\) is not a unit, every number \(\gamma\) that is not a unit is indeed a multiple of \(\pi^{(0)}\). That is, \(\pi^{(0)}\) really is the prime number of our domain.

IX) So in the field \(K(p,\alpha)\) the number
\[\pi^{(0)}=e_{1}\gamma^{(1)}+e_{2}\gamma^{(2)}+\cdots+e_{\lambda}\gamma^{(\lambda)}\]
reduced modulo \(p\) whose norm is of lowest but positive order is a prime number. But if all these reduced numbers are units, then \(p\) itself is a prime number in the domain \(K(p,\alpha)\) as well.

\noindent We can therefore always find the prime number \(\pi\) in the domain \(K(p,\alpha)\) by a finite number of trials, and choose it to be an absolute algebraic integer of the smaller domain \(K(\alpha)\).

\Head{\SecKey{B6-s6}\HeadMark{B6-h976}{§ 6. The Prime Divisor p of the Field K(p,α)}§ 6. The Prime Divisor \(\mathfrak{p}\) of the Field \(K(p,\alpha)\).}
There are infinitely many prime numbers \(\pi\), \(\pi'\), \(\ldots\), in the domain \(K(p,\alpha)\), but for all questions of division they can be replaced by one of them. After all, each of the others differs from that one only by a unit factor, which (by p. 137 (IX)) makes no difference at all for questions of divisibility, though choosing it suitably will be important in the more detailed studies to come.

So that I need not keep speaking of these different but equivalent prime numbers, I will assign a single prime divisor \(\mathfrak{p}\) to the domain \(K(p,\alpha)\) from the outset, \NFolio{HN08}{143}and I will define divisibility of a number by a power of \(\mathfrak{p}\) simply as follows:

An integer or fraction \(\beta\) is \Sp{exactly divisible} by the \(\varrho\)th power \(\mathfrak{p}^{\varrho}\) of \(\mathfrak{p}\) if \(\beta\) has order number \(\varrho\), that is, if for every one of the equivalent prime numbers \(\pi\) of the domain \(K(p,\alpha)\) we have
\[\beta=\varepsilon\pi^{\varrho},\]
where \(\varepsilon\) denotes a unit.

More generally, a number \(\beta\) is called \Sp{divisible} by \(\mathfrak{p}^{\varrho_{0}}\) if its order number satisfies \(\varrho\geqq\varrho_{0}\), that is, if \(\beta\) is algebraically divisible by the \(\varrho_{0}\)th power, and possibly by a higher power as well, of any prime number \(\pi\). We will express this last fact by the congruence
\[\beta\equiv 0 \quad \ModB{\mon{\mathfrak{p}^{\varrho_{0}}}}.\]
It stands for the congruence
\[\beta\equiv 0, \quad \ModB{\mon{\pi^{\varrho_{0}}}},\]
where \(\pi\) can denote any one of the equivalent prime numbers.

More generally, two numbers \(\beta\) and \(\beta'\) are called \Sp{congruent modulo \(\mathfrak{p}^{\varrho_{0}}\)} if their difference is divisible by \(\mathfrak{p}^{\varrho_{0}}\); we express this fact by the congruence
\[\beta\equiv\beta' \quad \ModB{\mon{\mathfrak{p}^{\varrho_{0}}}}.\]

Every number \(\beta\) is exactly divisible by a definite power \(\mathfrak{p}^{\varrho}\) of \(\mathfrak{p}\), whose exponent is equal to the order number of \(\beta\). If \(\beta\) and \(\beta'\) are exactly divisible by \(\mathfrak{p}^{\varrho}\) and \(\mathfrak{p}^{\varrho'}\), respectively, then their product \(\beta\beta'\) and their quotient \(\frac{\beta}{\beta'}\) are exactly divisible by \(\mathfrak{p}^{\varrho+\varrho'}\) and \(\mathfrak{p}^{\varrho-\varrho'}\), respectively.

By the \Sp{norm of the divisor} \(\mathfrak{p}\) I will mean the power \(p^{f}\) of the prime number \(p\) by which the norm \(n(\pi)\) of every prime number \(\pi\) of \(K(p,\alpha)\) is exactly divisible. I then call \(f\) the \Sp{degree of the divisor \(\mathfrak{p}\)}. More generally, I set
\[n(\mathfrak{p}^{\varrho})=(n(\mathfrak{p}))^{\varrho}=p^{\varrho f} \tag{1}\]
equal to the power of \(p\) contained in the norms of the powers \(\pi^{\varrho}\) of all prime numbers \(\pi\). If a number \(\beta\) is exactly divisible by \(\mathfrak{p}^{\varrho}\), then its norm is exactly divisible by \(n(\mathfrak{p}^{\varrho})\).

If the real prime number \(p\) is exactly divisible by \(\mathfrak{p}^{e}\), as we assumed before, then \(e\) will be called \Sp{the order of the prime divisor} \(\mathfrak{p}\). Since \(ef=\lambda\), the product of the degree \NFolio{HN08}{144}and the order of a prime divisor \(\mathfrak{p}\) is always equal to the degree of the field \(K(p,\alpha)\).

I now turn to a closer study of the numbers of the domain \(K(p,\alpha)\) for an arbitrary power of the associated prime divisor \(\mathfrak{p}\) as modulus, and I will consider first the algebraic integers of this domain for the modulus \(\mathfrak{p}\) itself.

Every integer \(\gamma=\varepsilon^{(0)}+\varepsilon^{(1)}p+\ldots\) is congruent modulo \(p\) to a single reduced number \(\varepsilon^{(0)}\), that is, to one of the \(p^{\lambda}\) algebraic integers
\[\EqKey{en-eq-986-2}\varepsilon^{(0)}=e_{1}\gamma^{(1)}+e_{2}\gamma^{(2)}+\cdots+e_{\lambda}\gamma^{(\lambda)} \quad (e_{i}=0,1,\cdots p-1), \tag{2}\]
and since \(p\) is exactly divisible by \(\mathfrak{p}^{e}\), the congruence
\[\gamma\equiv\varepsilon^{(0)} \quad \ModB{\mon{\mathfrak{p}^{e}}} \tag{2a}\]
still holds if we replace the modulus \(\mathfrak{p}^{e}\) by its divisor \(\mathfrak{p}\). But the \(p^{\lambda}\) numbers \(\varepsilon^{(0)}\) reduced modulo \(p\), or, what amounts to the same thing, modulo \(\mathfrak{p}^{e}\), need not all be incongruent modulo \(\mathfrak{p}\), though they are incongruent modulo \(\mathfrak{p}^{e}\). Still, we can easily get a complete system of numbers incongruent modulo \(\mathfrak{p}\) from these \(p^{\lambda}\) numbers \Go{en-eq-986-2}{(2)}: from each set of numbers \(\varepsilon^{(0)}\), \(\varepsilon^{(0)\prime}\), \(\ldots\), in this list that are congruent to one another modulo \(\mathfrak{p}\), we keep just one.

Now let the \(\sigma\) algebraic integers
\[\EqKey{en-eq-987-2b}\overset{(0)}{\varepsilon},\overset{(1)}{\varepsilon},\ldots\overset{(\sigma-1)}{\varepsilon} \tag{2b}\]
be the ones among those \(p^{\lambda}\) numbers reduced modulo \(p\) that form a complete system of numbers incongruent modulo \(\mathfrak{p}\). Then only one of them is divisible by \(\pi\), and we can choose zero for it; all the other \(\sigma-1\) are units modulo \(\mathfrak{p}\). Any integer \(\beta\) is then congruent modulo \(\mathfrak{p}\) to one and only one of these \(\sigma\) numbers. I then say that the \(\sigma\) \Sp{numbers \Go{en-eq-987-2b}{(2b)} form a complete residue system modulo \(\mathfrak{p}\)}.

Now let \(\pi\) be any prime number of the domain \(K(p,\alpha)\), chosen once and for all. Then for an arbitrary integer \(\beta\) we have the congruence
\[\beta\equiv\varepsilon^{(0)} \quad \ModB{\mon{\mathfrak{p}}}, \tag{3}\]
which stands for an equation
\[\beta=\varepsilon^{(0)}+\pi\beta^{(1)}, \tag{3a}\]
where \(\varepsilon^{(0)}\) is one of the \(\sigma\) numbers \Go{en-eq-987-2b}{(2b)} above and \(\beta^{(1)}\) is again a definite integer. If we write \(\beta^{(1)}\) in the same way and continue, we get, as on p. 124 \Go{en-eq-989-4}{(4)} and \Go{en-eq-989-4a}{(4a)}, a series of linear equations that we can extend as far as we like: \NFolio{HN08}{145}\[\begin{array}{rcl}\beta&=&\varepsilon^{(0)}+\pi\beta^{(1)},\\ \beta^{(1)}&=&\varepsilon^{(1)}+\pi\beta^{(2)},\\ \hdotsfor{3}\\ \hdotsfor{3}\\ \beta^{(k)}&=&\varepsilon^{(k)}+\pi\beta^{(k+1)},\\ \hdotsfor{3}\end{array}. \tag{3b}\]

If we now multiply these equations in turn by \(1\), \(\pi\), \(\ldots\), \(\pi^{k}\ldots\), add them, and cancel the terms \(\beta^{(i)}\pi^{i}\) that appear on both sides, we get the following uniquely determined representation of \(\beta\) for the domain of \(\mathfrak{p}\):
\[\EqKey{en-eq-989-4}\beta=\varepsilon^{(0)}+\varepsilon^{(1)}\pi+\varepsilon^{(2)}\pi^{2}+\cdots \quad (p), \tag{4}\]
or, if we now use the abbreviated notation for the series proceeding in powers of \(\pi\),
\[\EqKey{en-eq-989-4a}\beta=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots \quad (p). \tag{4a}\]

Here again, the last two equations are to be understood as saying that the series on the right, continued as far as necessary, determines \(\beta\) to any given accuracy, in the sense that the \Sp{approximate values}
\[\beta^{(k)}=\varepsilon^{(0)},\varepsilon^{(1)}\ldots\varepsilon^{(k)}\]
are, for every \(k\), however large, congruent to the number \(\beta\) modulo \(\mathfrak{p}^{k+1}\).

More generally, to represent a number \(\beta=\pi^{\varrho}\varepsilon\) of positive or negative order \(\varrho\), I need only multiply each term of the preceding expansion by \(\pi^{\varrho}\), that is, move the comma \(\varrho\) places to the right or left according as \(\varrho\) is positive or negative. This gives the following important theorem:

Every \(p\)-adic number of the field \(K(p,\alpha)\), and hence in particular every algebraic number of the field \(K(\alpha)\), can be represented for the domain of \(p\) in just one way in the form
\[\beta=\varepsilon^{(\varrho)}\pi^{\varrho}+\varepsilon^{(\varrho+1)}\pi^{\varrho+1}+\cdots \quad (p),\]
where the coefficients \(\varepsilon^{(i)}\) are uniquely determined numbers of the system \((\overset{(0)}{\varepsilon},\overset{(1)}{\varepsilon},\cdots\overset{(\sigma-1)}{\varepsilon})\), and \(\pi\) denotes a prime factor of \(p\) for the domain \(K(\alpha)\).

It is now easy to find the number \(\sigma\) of reduced integers \(\overset{(i)}{\varepsilon}\) in \Go{en-eq-987-2b}{(2b)} that are incongruent modulo \(\mathfrak{p}\). For this purpose I form, in two different ways, a complete system of algebraic integers of the field \(K(\alpha)\) incongruent modulo \(p\sim\mathfrak{p}^{e}\). First, such a system is given by the \(p^{\lambda}\) numbers
\[l_{1}\gamma^{(1)}+l_{2}\gamma^{(2)}+\cdots+l_{\lambda}\gamma^{(\lambda)} \quad (l_{i}=0,1,\cdots p-1)\]
(see the top of p. 124). Second, the numbers \NFolio{HN08}{146}\[\varepsilon^{(0)}+\varepsilon^{(1)}\pi+\cdots+\varepsilon^{(e-1)}\pi^{e-1}\]
also form a complete system of integers incongruent modulo \(\mathfrak{p}^{e}\sim p\) if we let each of the numbers \(\varepsilon^{(i)}\) run through a complete residue system \((\overset{(0)}{\varepsilon},\overset{(1)}{\varepsilon},\cdots\overset{(\sigma-1)}{\varepsilon})\) modulo \(\mathfrak{p}\). Since the number of incongruent numbers in the two systems is the same, we must have
\[\sigma^{e}=p^{\lambda}=p^{ef},\text{ i.e. }\sigma=p^{f}=n(\mathfrak{p}).\]
So we have the theorem:

The number of all incongruent numbers of the field \(K(\alpha)\) modulo \(\mathfrak{p}\) is equal to the norm of that prime divisor \(\mathfrak{p}\).

If we also note that the \(p^{\varrho f}\) numbers
\[\varepsilon^{(0)}+\varepsilon^{(1)}\pi+\cdots+\varepsilon^{(\varrho-1)}\pi^{\varrho-1}\]
obviously form a complete system of algebraic integers incongruent modulo \(\mathfrak{p}^{\varrho}\) when we let each of the \(\varrho\) coefficients \(\varepsilon^{(i)}\) run through the complete residue system \Go{en-eq-987-2b}{(2b)} independently of the others, we get the more general theorem:

The number of all algebraic integers of the field \(K(\alpha)\) incongruent modulo \(\mathfrak{p}^{\varrho}\) is equal to the norm \(n(\mathfrak{p}^{\varrho})\) of this divisor.

\Head{\SecKey{B6-s7}\HeadMark{B6-h997}{§ 7. The Conjugate Fields and the Conjugate Expansions for the Domain of p}§ 7. The Conjugate Fields and the Conjugate Expansions for the Domain of \(\mathfrak{p}\).}
In the studies we have carried out so far, we took an arbitrary field \(K(\alpha)\) among the \(\lambda\) conjugate fields
\[K(\alpha_{1}),K(\alpha_{2}),\ldots K(\alpha_{\lambda})\]
as our starting point. But we can see that the results for this field hold without any change for all these conjugate fields.

An integer \(\pi_{1}\) in the field \(K(\alpha_{1})\) is, after all, characterized as a prime number by the fact that its norm
\[n(\pi)=\pi_{1}\pi_{2}\cdots\pi_{\lambda}=p^{f}E \tag{1}\]
is not a unit and is of the lowest possible order in \(p\). Likewise, a unit \(\varepsilon_{1}\) of \(K(\alpha_{1})\) is characterized solely by the fact that its norm is a unit modulo \(p\). Thus if a number of \(K(\alpha_{1})\) is a prime number or a unit, the corresponding assertion holds for all its conjugates. More generally, every congruence
\[\beta_{1}\equiv\beta_{1}' \quad \ModB{\mon{\pi_{1}^{\delta}}} \tag{2}\]
with an arbitrary power of \(\pi_{1}\) as modulus remains true when we pass to the conjugate fields; so from it we get the \(\lambda\) conjugate congruences \NFolio{HN08}{147}\[\beta_{i}\equiv\beta_{i}' \quad \ModB{\mon{\pi_{i}^{\delta}}} \quad (i=1,2,\cdots\lambda), \tag{2a}\]
for they stand for the equations
\[\beta_{i}=\beta_{i}'+\pi_{i}^{\delta}\gamma_{i} \quad (i=1,2,\cdots\lambda), \tag{2b}\]
in which the \(\gamma_{i}\) are algebraic \Sp{integers} of the fields \(K(\alpha_{i})\), and any one of these \(\lambda\) equations is, of course, a necessary consequence of the others. So we have the following theorem:

If \(\pi_{1}\) is a prime number in the field \(K(\alpha_{1})\), then the \(\lambda\) conjugate numbers \(\pi_{1}\), \(\pi_{2}\), \(\ldots\) \(\pi_{\lambda}\) are also prime numbers in the \(\lambda\) conjugate fields \(K(\alpha_{1})\), \(K(\alpha_{2})\), \(\ldots\) \(K(\alpha_{\lambda})\), respectively. All these conjugate prime numbers have the same order \(e\) and the same degree \(f\). If \(\beta_{1}\) is any number of \(K(\alpha_{1})\) whose order number is \(\varrho\), then all the conjugate numbers \(\beta_{i}\) have the same order number. If
\[\overset{(0)}{\varepsilon}_{1},\overset{(1)}{\varepsilon}_{1},\ldots\overset{(\sigma-1)}{\varepsilon}_{1}\]
form a complete system of integers of the domain \(K(\alpha_{1})\) incongruent modulo \(\pi_{1}\), then in general the \(\sigma\) conjugate numbers of the domain \(K(\alpha_{i})\),
\[\overset{(0)}{\varepsilon}_{i},\overset{(1)}{\varepsilon}_{i},\ldots\overset{(\sigma-1)}{\varepsilon}_{i},\]
form a complete system of numbers incongruent modulo \(\pi_{i}\) for that domain.

If \(\beta_{1}\) is any number of the field \(K(\alpha_{1})\), then by the theorem proved on p. 145 it has a representation of the following form:
\[\beta_{1}=\varepsilon_{1}^{(\varrho)}\pi_{1}^{\varrho}+\varepsilon_{1}^{(\varrho+1)}\pi_{1}^{\varrho+1}+\cdots \quad (p). \tag{3}\]
And since every equation within this domain remains true when we pass to the conjugate numbers, we get from it the following \(\lambda\) representations of the conjugate numbers \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) \(\beta_{\lambda}\):
\[\EqKey{en-eq-1001-3a}\beta_{i}=\varepsilon_{i}^{(\varrho)}\pi_{i}^{\varrho}+\varepsilon_{i}^{(\varrho+1)}\pi_{i}^{\varrho+1}+\cdots \quad (p) \quad (i=1,2,\cdots\lambda). \tag{3a}\]
Thus these conjugate roots form a cycle of \(\lambda\) conjugate \(p\)-adic algebraic numbers that proceed in integer powers of the conjugate prime numbers \(\pi_{i}\).

We will very soon see that in general the common order \(e\) of these prime numbers \(\pi_{i}\) is one, that is, that in general we can take
\[\pi_{1}=\pi_{2}=\cdots=\pi_{\lambda}=p.\]
Then the \(\lambda\) conjugate numbers \(\beta_{i}\) form a cycle of \(p\)-adic numbers that all proceed in \Sp{integer} powers of the \NFolio{HN08}{148}prime number \(p\). Thus they differ from the \Sp{rational} \(p\)-adic numbers
\[e^{(\varrho)}p^{\varrho}+e^{(\varrho+1)}p^{\varrho+1}+\cdots\]
only in that the coefficients \(\varepsilon_{i}^{(r)}\) are uniquely determined numbers from the list \((\overset{(0)}{\varepsilon}_{i},\overset{(1)}{\varepsilon}_{i},\ldots\overset{(\sigma-1)}{\varepsilon}_{i})\) of all \(p^{f}\) integers of the domain \(K(\alpha_{i})\) incongruent modulo \(\mathfrak{p}\), while the \(e^{(r)}\) were uniquely determined numbers from the list \((0,1,\ldots p-1)\) of all \(p\) integers of the domain \(K(1)\) incongruent modulo \(p\). Only in certain special cases, which can always arise, are these \(\lambda\) conjugate prime numbers \(\pi_{i}\) not equal to \(p\); instead we then have
\[p=\pi_{i}^{e}\overline{\varepsilon}_{i}, \tag{4}\]
where \(\overline{\varepsilon}_{i}\) denotes a unit. In other words, the \(\lambda\) conjugate prime numbers \(\pi_{1}\), \(\pi_{2}\), \(\ldots\) \(\pi_{\lambda}\) are roots of the equations of degree \(e\),
\[\pi_{i}^{e}=p\varepsilon_{i}, \tag{4a}\]
where in general \(\varepsilon_{i}=\frac{1}{\overline{\varepsilon}_{i}}\) is again a unit of \(K(\alpha_{i})\).

Thus in this most general case
\[\EqKey{en-eq-1003-4b}\pi_{i}=p^{\frac{1}{e}}\overset{(0)}{\varepsilon}_{i}, \tag{4b}\]
where \(\overset{(0)}{\varepsilon}_{i}=\sqrt[e]{\varepsilon_{i}}\) in general no longer belongs to the field \(K(p,\alpha_{i})\), but is nevertheless an algebraic unit modulo \(p\), since its \(e\)th power is equal to \(\varepsilon_{i}\) and so is a unit (cf. the remark at the bottom of p. 135). But we see that even in this more general case the conjugate prime numbers \(\pi_{1}\), \(\pi_{2}\), \(\ldots\) \(\pi_{\lambda}\) are all equivalent to one another, for they differ only by unit factors, which admittedly in general belong to none of the fields \(K(\alpha_{i})\). Indeed, from the equations
\[\pi_{i}^{e}=p\varepsilon_{i}, \quad \pi_{k}^{e}=p\varepsilon_{k}\]
it follows that
\[\left(\frac{\pi_{i}}{\pi_{k}}\right)^{e}=\frac{\varepsilon_{i}}{\varepsilon_{k}}=\varepsilon_{ik},\]
where \(\varepsilon_{ik}\), as the quotient of the two units \(\varepsilon_{i}\) and \(\varepsilon_{k}\), must also be a unit. Thus
\[\frac{\pi_{i}}{\pi_{k}}=\sqrt[e]{\varepsilon_{ik}}=\overset{(0)}{\varepsilon}_{ik},\]
and \(\overset{(0)}{\varepsilon}_{ik}\) is again a unit. So
\[\pi_{i}=\pi_{k}\overset{(0)}{\varepsilon}_{ik}, \tag{5}\]
and the two prime divisors are indeed equivalent, and by \Go{en-eq-1003-4b}{(4b)} both are equivalent to \(p^{\frac{1}{e}}\).

\NFolio{HN08}{149}In this case, then, the \(\lambda\) conjugate prime numbers \(\pi_{i}\) are not equal to \(p\), but, apart from units, equal to \(p^{\frac{1}{e}}\). So the conjugate series expansions \Go{en-eq-1001-3a}{(3a)} proceed not in integer powers of the prime number \(p\) itself, but in integer powers of \(p^{\frac{1}{e}}\). Thus the cycle of conjugate \(p\)-adic numbers that appears here has much the same character as the cycle of conjugate power series
\[u=\varepsilon^{(\varrho)}(z-\alpha)^{\frac{\varrho}{e}}+\varepsilon^{(\varrho+1)}(z-\alpha)^{\frac{\varrho+1}{e}}+\cdots\]
for the roots \(u\) of an algebraic equation \(f(u,z)=0\) in the neighborhood of an \(e\)-sheeted branch point \((z=\alpha)\). It will be shown later that this correspondence is not a mere analogy, but that the two theories are in fact completely identical here too.

With this connection in mind, we will call the number \(p\) a \Sp{ramification number of order \(e\)} for the field \(K(\alpha)\) if \(p\) is the \(e\)th power of a prime number \(\pi\). If \(e=1\), so that \(p\) itself is a prime number within \(K(\alpha)\), then \(p\) will be called a \Sp{ramification number of the first order} or a \Sp{regular prime number} for the domain \(K(\alpha)\).

All the results on the divisibility of the numbers \(\beta_{i}\) by a power of a prime number \(\pi_{i}\) of the field \(K(\alpha_{i})\) are a necessary consequence of the corresponding facts within one of these fields, \(K(\alpha_{1})\), and all the conjugate prime numbers \(\pi_{1}\), \(\pi_{2}\), \(\ldots\) \(\pi_{\lambda}\) are equivalent to one another. So to make it easier to express the divisibility relations that arise here, I will from now on assign \Sp{the same prime divisor \(\mathfrak{p}\) to all \(\lambda\) conjugate fields}, and I will now define divisibility of an algebraic number by a power of \(\mathfrak{p}\) as follows:

A number \(\beta\) of the domain \(K(\alpha)\) is \Sp{exactly} divisible by \(\mathfrak{p}^{\varrho}\) if \Sp{each} of the \(\lambda\) conjugate numbers \(\beta_{i}\) has order number exactly \(\varrho\), that is, if
\[\beta_{i}=\varepsilon_{i}\pi_{i}^{\varrho} \quad (i=1,2,\cdots\lambda),\]
where \(\pi_{i}\) denotes a prime number of \(K(\alpha_{i})\) and \(\varepsilon_{i}\) is a unit of that field.

More generally, a number \(\beta\) is divisible by \(\mathfrak{p}^{\varrho_{0}}\), or satisfies the congruence
\[\beta\equiv 0 \quad \ModB{\mon{\mathfrak{p}^{\varrho_{0}}}}, \tag{5}\]
if each of the \(\lambda\) conjugate numbers \(\beta_{i}\) is divisible by the \(\varrho_{0}\)th power, and possibly by a higher power as well, of a prime number \(\pi_{i}\) \NFolio{HN08}{150}of the corresponding field \(K(\alpha_{i})\). So this congruence stands for each of the \(\lambda\) congruences
\[\beta_{i}\equiv 0 \quad \ModB{\mon{\pi_{i}^{\varrho_{0}}}} \quad (i=1,2,\cdots\lambda). \tag{5a}\]
The definitions already given of the order, degree, and norm of the prime divisor \(\mathfrak{p}\) remain in force. Two numbers \(\beta\) and \(\beta'\) are called \Sp{congruent modulo \(\mathfrak{p}^{\varrho}\)} if the congruence
\[\beta_{i}\equiv\beta_{i}' \quad \ModB{\mon{\pi_{i}^{\varrho}}}\]
holds for one of the \(\lambda\) conjugate fields \(K(\alpha_{1})\), \(\ldots\) \(K(\alpha_{\lambda})\), and hence for all of them. Two numbers \(\beta\) and \(\beta'\) will be called \Sp{equal for the domain of \(\mathfrak{p}\)} (or for the domain of \(p\)) if they are congruent for every power, however high, of \(\mathfrak{p}\) (or, what amounts to the same thing, of \(p\)) (see the top of p. 128). Let this relation be expressed by the equation
\[\beta=\beta' \quad (\mathfrak{p}).\]

For the domain of \(\mathfrak{p}\), the \(\lambda\) conjugate \(p\)-adic algebraic numbers
\[\beta_{1},\beta_{2},\ldots\beta_{\lambda}\]
can be expanded in conjugate series
\[\beta_{i}=\sum_{\nu=\varrho}^{\infty}\varepsilon_{i}^{(\nu)}\pi_{i}^{\nu} \quad (\mathfrak{p}) \quad (i=1,2,\cdots\lambda)\]
that proceed in integer powers of any conjugate prime numbers \(\pi_{i}\) of the domains \(K(\alpha_{i})\). I will call these \(\lambda\) expansions together \Sp{the \(p\)-adic representations of} \(\beta\) \Sp{associated with the prime divisor \(\mathfrak{p}\)}.

More generally, let
\[\beta_{1}=\varepsilon_{1}\pi_{1}^{\varrho}, \quad \gamma_{2}=\zeta_{2}\pi_{2}^{\sigma} \tag{6}\]
be two numbers of the two conjugate fields \(K(\alpha_{1})\) and \(K(\alpha_{2})\) that are exactly divisible by \(\mathfrak{p}^{\varrho}\) and \(\mathfrak{p}^{\sigma}\), respectively. If we note that the two conjugate prime numbers \(\pi_{1}\) and \(\pi_{2}\) are equivalent, so that
\[\pi_{2}=\varepsilon_{12}\pi_{1}, \tag{6a}\]
where \(\varepsilon_{12}\) is also a unit, then it follows from the equations
\[\begin{aligned}\beta_{1}\gamma_{2}&=\varepsilon_{1}\zeta_{2}\cdot\pi_{1}^{\varrho}\pi_{2}^{\sigma}=(\varepsilon_{1}\zeta_{2}\varepsilon_{12}^{\sigma})\pi_{1}^{\varrho+\sigma},\\ \frac{\beta_{1}}{\gamma_{2}}&=\frac{\varepsilon_{1}}{\zeta_{2}\varepsilon_{12}^{\sigma}}\pi_{1}^{\varrho-\sigma},\\ \beta_{1}\pm\gamma_{2}&=\pi_{1}^{\varrho}(\varepsilon_{1}\pm\zeta_{2}\varepsilon_{12}^{\sigma}\pi_{1}^{\sigma-\varrho}),\end{aligned} \tag{6b}\]
that the product and the quotient of those numbers are exactly divisible by \(\mathfrak{p}^{\varrho+\sigma}\) and \(\mathfrak{p}^{\varrho-\sigma}\), respectively. It also follows from the third equation that the sum or difference of two numbers of orders \(\varrho\) and \(\sigma\) \NFolio{HN08}{151}is divisible at least by \(\mathfrak{p}^{\varrho}\) if \(\varrho\leqq\sigma\). Thus \(\mathfrak{p}\) retains the character of a prime divisor even for those \(p\)-adic algebraic numbers formed by the elementary operations of arithmetic from numbers of \Sp{different} conjugate fields.

I want to use these results to prove one of the most important theorems of our theory right here. What we have found so far is that the series associated with a prime divisor \(\mathfrak{p}\) proceed in integer powers of the conjugate algebraic numbers
\[\pi_{i}=p^{\frac{1}{e}}\varepsilon_{i},\]
that is, in general in fractional powers of the prime number \(p\). But in the vast majority of cases, as was already mentioned at the bottom of p. 147, the denominator \(e\) of the exponent is one, that is,
\[\pi_{1}=\pi_{2}=\cdots=\pi_{\lambda}=p,\]
and those conjugate algebraic numbers \(\beta_{i}\) proceed in integer powers of \(p\), just as the rational \(p\)-adic numbers do, though with algebraic coefficients. For we have the theorem:

If the discriminant \(d(\gamma^{(1)},\ldots\gamma^{(\lambda)})\) of the field \(K(\alpha)\) is not divisible by \(p\), then \(p\) itself is a prime number in that field.

\noindent This theorem is obviously fully proved once we have shown that the following theorem is true:

If \((\gamma_{1}^{(1)},\gamma_{1}^{(2)},\ldots\gamma_{1}^{(\lambda)})\) is a fundamental system for the field \(K(\alpha_{1})\) whose discriminant is not divisible by \(p\), then an integer
\[\EqKey{en-eq-1014-7}\beta_{1}=c_{1}\gamma_{1}^{(1)}+c_{2}\gamma_{1}^{(2)}+\cdots+c_{\lambda}\gamma_{1}^{(\lambda)} \tag{7}\]
is divisible by the prime divisor \(\mathfrak{p}\) if and only if it is divisible by the real prime number \(p\).

\noindent For it follows from this theorem that an integer \(\pi_{1}\) whose norm is of the lowest possible positive order must be exactly divisible by \(p\) itself.

Now if \(\beta_{1}\) in \Go{en-eq-1014-7}{(7)} is to be divisible by \(\mathfrak{p}\), the same holds for the conjugate numbers \(\beta_{2}\), \(\ldots\) \(\beta_{\lambda}\). So \(c_{1}\), \(c_{2}\), \(\ldots\) \(c_{\lambda}\) must be chosen to satisfy the \(\lambda\) linear congruences
\[\begin{aligned}&c_{1}\gamma_{1}^{(1)}+\cdots+c_{\lambda}\gamma_{1}^{(\lambda)}\equiv 0\\ &c_{1}\gamma_{2}^{(1)}+\cdots+c_{\lambda}\gamma_{2}^{(\lambda)}\equiv 0\\ &\vdots\\ &c_{1}\gamma_{\lambda}^{(1)}+\cdots+c_{\lambda}\gamma_{\lambda}^{(\lambda)}\equiv 0\end{aligned} \quad \ModB{\mon{\mathfrak{p}}}, \tag{7a}\]
and solving them gives the \(\lambda\) conditions
\[\EqKey{en-eq-1016-7b}c_{h}\cdot\left|\gamma_{k}^{(i)}\right|\equiv 0 \quad \ModB{\mon{\mathfrak{p}}} \quad (h=1,2,\cdots\lambda). \tag{7b}\]
\NFolio{HN08}{152}Now if, as we assumed, the discriminant
\[d(\gamma^{(1)},\ldots\gamma^{(\lambda)})=\left|\gamma_{k}^{(i)}\right|^{2}\]
is a unit modulo \(p\), then by \Go{en-eq-1016-7b}{(7b)} all the coefficients \(c_{1}\), \(c_{2}\), \(\ldots\) \(c_{\lambda}\) must be divisible by \(\mathfrak{p}\). But since they are rational integers, they can contain \(\mathfrak{p}\) only if they are all divisible by \(p\), that is, if in general \(c_{h}=p\overline{c}_{h}\), and hence
\[\beta=p(\overline{c}_{1}\gamma^{(1)}+\cdots+\overline{c}_{\lambda}\gamma^{(\lambda)}).\]
But then \(\beta\) is algebraically divisible by \(p\), which completes the proof of our assertion. Only later will I show the converse as well: if the discriminant of the field is divisible by \(p\), then \(p\) loses its prime character in this field. It will be an especially important task to determine the order number of the discriminant of the field if the order number \(e\) of the prime factor \(\pi\sim p^{\frac{1}{e}}\) is given.

The simplest case considered here certainly occurs if the discriminant \(d(\alpha)\) of the equation
\[f(x)=(x-\alpha_{1})(x-\alpha_{2})\ldots(x-\alpha_{\lambda})=0 \tag{8}\]
that defines the field \(K(\alpha)\) is not divisible by \(p\). For in that case the basis
\[1,\alpha,\ldots\alpha^{\lambda-1} \tag{8a}\]
is already a fundamental system modulo \(p\) for the field \(K(\alpha)\), since the discriminant
\[d(\alpha)=\left|1,\alpha_{i},\alpha_{i}^{2},\ldots\alpha_{i}^{\lambda-1}\right|^{2} \quad (i=1,2,\cdots\lambda) \tag{8b}\]
is not divisible by \(p\) by hypothesis. So in the field \(K(\alpha)\), \(p\) itself is a prime number, and every \(p\)-adic number of that field can be represented in just one way in the form
\[\beta=\varepsilon^{(0)}+\varepsilon^{(1)}p+\cdots=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\cdots.\]
Here the coefficients are definite algebraic integers reduced modulo \(p\),
\[\varepsilon=e_{0}+e_{1}\alpha+\cdots+e_{\lambda-1}\alpha^{\lambda-1},\]
whose coefficients \(e_{i}\) are numbers from the list \(0\), \(1\), \(\ldots\) \(p-1\).

\selectlanguage{english}\frenchspacing
\UnitStart{B7}{CHAPTER 7}{Solving equations, divisors}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~153--179}
\PaperTitle{\NFolio{HN08}{153}Chapter Seven.\NL The Solution of Equations with Integer Coefficients for the Domain of an Arbitrary Prime Number. Theory of Algebraic Divisors.}
\Head{\SecKey{B7-s1}\HeadMark{B7-h1018}{§ 1. The p-adic Algebraic Numbers of a Field K(α) and Polynomials with p-adic Algebraic Coefficients}§ 1. The \(p\)-adic Algebraic Numbers of a Field \(K(\alpha)\) and Polynomials with \(p\)-adic Algebraic Coefficients.}
The results of the preceding chapter have led us to consider the \(p\)-adic algebraic numbers
\[\EqKey{en-eq-1019-1}\beta=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots=\varepsilon^{(0)}+\varepsilon^{(1)}\pi+\varepsilon^{(2)}\pi^{2}+\cdots \tag{1}\]
of a given field \(K(\alpha)\) in exactly the same way as we studied the rational \(p\)-adic numbers
\[B=e^{(0)},e^{(1)}e^{(2)}\ldots=e^{(0)}+e^{(1)}p+e^{(2)}p^{2}+\cdots \tag{1a}\]
earlier. The main result was that the \(p\)-adic algebraic numbers obey literally the same laws as the \(p\)-adic rational numbers, except that the algebraic prime number \(\pi\), or, what amounts to the same thing, the algebraic prime divisor \(\mathfrak{p}\), takes the place of the rational prime number \(p\). But then all the elementary operations of arithmetic, when applied to arbitrary \(p\)-adic algebraic numbers, again give uniquely determined algebraic numbers, and we find these results by exactly the same rules as in the domain of the rational numbers.

It follows that all the theorems we proved for the rational \(p\)-adic numbers continue to hold for the algebraic \(p\)-adic numbers of a given field \(K(\alpha)\), and that the same holds for the polynomials
\[\EqKey{en-eq-1020-2}f(x)=A_{0}x^{n}+A_{1}x^{n-1}+\cdots+A_{n} \tag{2}\]
whose coefficients are now not rational but algebraic \(p\)-adic numbers of a field \(K(\alpha)\) chosen once and for all. So I give only those results here and refer to the proofs given in the third and fourth chapters.

\NFolio{HN08}{154}I call the ordinary algebraic integers
\[\beta^{(0)}=\varepsilon^{(0)}; \quad \beta^{(1)}=\varepsilon^{(0)},\varepsilon^{(1)}=\varepsilon^{(0)}+\varepsilon^{(1)}\pi; \quad \beta^{(2)}=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}=\varepsilon^{(0)}+\varepsilon^{(1)}\pi+\varepsilon^{(2)}\pi^{2};\cdots\]
the \Sp{zeroth, first, and second approximate values of the \(p\)-adic algebraic integer} \(\beta\) in \Go{en-eq-1019-1}{(1)} for the domain of \(\mathfrak{p}\), and I give the analogous definition for fractional \(p\)-adic algebraic numbers as well. This more precise definition of the approximate values differs from the one given on p. 127 only in that there the \(p\)-adic numbers still had to be expanded in powers of \(p\sim\pi^{e}\). Obviously, we pass from the expansion of \(\beta\) in powers of \(\pi\) to the expansion in powers of \(p\sim\pi^{e}\) given in the place cited by combining successive groups of \(e\) terms in \Go{en-eq-1019-1}{(1)} into single terms.

By dividing by a suitably chosen number \(\varepsilon\pi^{\delta}\), we can represent every function \(f(x)\) in \Go{en-eq-1020-2}{(2)} in the form
\[f(x)=\varepsilon\pi^{\delta}f_{0}(x), \tag{3}\]
where
\[f_{0}(x)=\pi^{\varrho}x^{n}+C_{1}x^{n-1}+\cdots+C_{n} \tag{3a}\]
is a primitive function, that is, a function whose coefficients \(\pi^{\varrho}\), \(C_{1}\), \(\ldots\) \(C_{n}\) are algebraic integers, at least one of which is a unit, and in which the coefficient of the highest power is a pure power \(\pi^{\varrho}\) of \(\pi\). Here too we will call the function \(f_{0}(x)\) \Sp{primary}. Then \(\pi^{\delta}\) is called \Sp{the numerical divisor} of \(f(x)\). Since the product of two primary functions is again primary here as well, we have the theorem:

(I) The numerical divisor of a product of two functions is equal to the product of the numerical divisors of its factors.

The polynomial
\[f^{(k)}(x)=A_{0}^{(k)}x^{n}+A_{1}^{(k)}x^{n-1}+\cdots+A_{n}^{(k)} \tag{4}\]
that we get from \(f(x)\) in \Go{en-eq-1020-2}{(2)} by replacing each coefficient \(A=\varepsilon^{(0)},\varepsilon^{(1)}\varepsilon^{(2)}\ldots\) by its \(k\)th approximate value \(A^{(k)}=\varepsilon^{(0)},\varepsilon^{(1)}\ldots\varepsilon^{(k)}\) I call \Sp{the \(k\)th approximate value of that function}. Then the approximate values of \(f(x)\) of orders zero, one, \(\ldots\),
\[f^{(0)}(x), \quad f^{(1)}(x), \quad f^{(2)}(x),\ldots,\]
form a sequence of well-defined polynomials with ordinary algebraic coefficients. I call two functions \(f(x)\) and \(\overline{f}(x)\) with \(p\)-adic algebraic coefficients \Sp{congruent modulo \(\mathfrak{p}^{k+1}\)} \NFolio{HN08}{155}if their \(k\)th approximate values \(f^{(k)}(x)\) and \(\overline{f}^{(k)}(x)\) are still equal, and I write this relation as follows:
\[f(x)\equiv\overline{f}(x) \quad \ModB{\mon{\mathfrak{p}^{k+1}}}.\]
On the other hand, the two functions will be called \Sp{equal for the domain of \(\mathfrak{p}\)} if their approximate values of sufficiently high order are congruent for every power of \(\mathfrak{p}\), however high. This is the case if and only if the two functions have equal coefficients, that is, if they are identical.

Since the Euclidean algorithm for finding the greatest common divisor still applies to functions with algebraic coefficients, the following theorems, which are only consequences of that fact, also hold for these functions:

(II) Two functions \(f(x)\) and \(g(x)\) with algebraic coefficients always have a greatest common divisor, which can be found by rational means, namely by the Euclidean algorithm. If this divisor is a constant, then \(f(x)\) and \(g(x)\) are called \Sp{coprime}. This last condition holds if and only if their resultant \(R(f(x),g(x))\) is not zero.

A function \(P(x)\) with \(p\)-adic algebraic coefficients of the domain \(K(\alpha)\) that cannot be decomposed into factors of lower degree whose coefficients belong to the same domain \(K(p,\alpha)\) is called an \Sp{irreducible function or prime function}. Here too, exactly as on p. 66 and the following pages, we prove that the fundamental theorem holds:

(III) Every function \(F(x)\) can be decomposed into prime functions in just one way, and there is a finite procedure for carrying out this decomposition to any given accuracy.

The question whether a given function \(F(x)\) of this domain splits into factors, and what they are, is answered by the following theorem, which is proved in just the same way as the corresponding theorem on pp. 68--70:

\LineKey{en-eq-1030-IV}\Go{en-eq-1030-IV}{(IV)} If the discriminant
\[D(F(x))=R(F(x),F'(x))=\pi^{\delta}E \quad (\mathfrak{p})\]
of \(F(x)\) is exactly divisible by \(\mathfrak{p}^{\delta}\), then the function \(F(x)\) splits into factors of lower degree if and only if its \(\delta\)th approximate value \(F^{(\delta)}(x)\) splits modulo \(\mathfrak{p}^{\delta+1}\); whether or not this last condition holds can be decided by a finite number of trials (see the top of p. 67).

\NFolio{HN08}{156}To each decomposition of \(F^{(\delta)}(x)\) modulo \(\mathfrak{p}^{\delta+1}\),
\[F^{(\delta)}(x)\equiv\overline{f}(x)\overline{g}(x) \quad \ModB{\mon{\mathfrak{p}^{\delta+1}}},\]
into two factors \(\overline{f}(x)\) and \(\overline{g}(x)\) of lower degree, there then corresponds a decomposition
\[F(x)=f(x)g(x) \quad (\mathfrak{p})\]
of the given function into two factors of the same degrees as \(\overline{f}\) and \(\overline{g}\), respectively, in such a way that \(\overline{f}(x)\) and \(\overline{g}(x)\) are the approximate values of \(f(x)\) and \(g(x)\), respectively. These factors can be computed step by step to any given accuracy.

Of course, all the theorems on decomposing a function within a field \(K(\alpha)\) remain true when the function \(F(x)\) under study has \Sp{rational} \(p\)-adic coefficients, for their domain is, after all, a subdomain of the algebraic \(p\)-adic numbers of every field \(K(\alpha)\). So every such function can be decomposed in just one way into irreducible factors within any algebraic field \(K(p,\alpha)\).

\Head{\SecKey{B7-s2}\HeadMark{B7-h1033}{§ 2. The Decomposition of Polynomials into Their p-adic Linear Factors. Gauss’s Fundamental Theorem for the Domain of the p-adic Numbers}§ 2. The Decomposition of Polynomials into Their \(p\)-adic Linear Factors.\NL Gauss's Fundamental Theorem for the Domain of the \(p\)-adic Numbers.}
I now use the theorems proved in the previous section to solve the following fundamental problem:

Given an arbitrary function
\[f(x)=x^{\lambda}+a_{1}x^{\lambda-1}+\cdots+a_{\lambda}\]
with \Sp{rational} \(p\)-adic coefficients, we are to decompose it in a suitably chosen algebraic field into a product of \(\lambda\) linear factors \(x-\xi_{i}\) in such a way that the equation
\[f(x)=(x-\xi_{1})(x-\xi_{2})\ldots(x-\xi_{\lambda}) \quad (p)\]
holds identically for variable \(x\).

I will solve this problem completely and show that it can be solved in only one way. Once this is done, it will also be proved that, for the domain of an arbitrary prime \(p\), every equation \(f(x)=0\) always has exactly as many \(p\)-adic algebraic roots \((\xi_{1},\xi_{2},\ldots\xi_{\lambda})\) as its degree indicates. That is, \Sp{Gauss}'s fundamental theorem in the theory of equations will then have been proved for the domain of the \(p\)-adic numbers as well, where \(p\) stands for any prime.

I need only solve this problem on the assumption that \(f(x)\) is irreducible \NFolio{HN08}{157}for the domain of the rational \(p\)-adic numbers, for every reducible function splits uniquely into irreducible factors. So if we can decompose every irreducible function into linear factors, the same holds for reducible functions.

Second, we need only determine one of the \(\lambda\) linear factors of such a function; once that is done, the other \(\lambda-1\) factors follow from it in the simplest way, as we will see in a moment.

Third, we can and will assume that the coefficients \(a_{1}\), \(\ldots\) \(a_{\lambda}\) of the irreducible function \(f(x)\) to be decomposed are \Sp{integral} \(p\)-adic numbers. For if they were fractions and \(p^{\varrho}\) were their common denominator, then, as was proved at the bottom of p. 119, the substitution
\[x=\frac{y}{p^{\varrho}}\]
would turn the irreducible function \(f(x)\) into another function \(g(y)\) in which the coefficient of \(y^{\lambda}\) is again equal to one and all the other coefficients are \Sp{integral} \(p\)-adic numbers; and the decomposition of \(f(x)\) into linear factors follows at once from that of \(g(y)\).

So I now pose the following problem:

How must the algebraic number \(\alpha\) be chosen so that the irreducible polynomial with integer coefficients
\[\EqKey{en-eq-1041-1}f(x)=x^{\lambda}+a_{1}x^{\lambda-1}+\cdots+a_{\lambda} \tag{1}\]
has a \(p\)-adic linear factor \(x-\xi\) in the field \(K(\alpha)\)?

Let
\[\EqKey{en-eq-1042-2}D(f)=p^{\delta}E \tag{2}\]
be the discriminant of \(f(x)\), and let the polynomial
\[f^{(\delta)}(x)=x^{\lambda}+a_{1}^{(\delta)}x^{\lambda-1}+\cdots+a_{\lambda}^{(\delta)}\]
with nonnegative integer coefficients \(a_{i}^{(\delta)}\) be the \(\delta\)th approximate value of \(f(x)\); then
\[f(x)\equiv f^{(\delta)}(x), \quad D(f)\equiv D(f^{(\delta)}) \quad \ModB{\mon{p^{\delta+1}}},\]
and \(f^{(\delta)}(x)\) is also irreducible modulo \(p^{\delta+1}\), hence also for the domain of the rational \(p\)-adic numbers, since otherwise \(f(x)\) too would have to be decomposable by \Go{en-eq-1030-IV}{(IV)} on p. 155.

Now if \(f(x)\) is to have a linear factor for the domain \(K(\alpha)\), then by the theorem just cited on p. 155, \(\alpha\) must be chosen so that the polynomial with integer coefficients \(f^{(\delta)}(x)\) acquires such a linear factor \NFolio{HN08}{158}modulo \(p^{\delta+1}\). The simplest way to do this, however, is to choose for \(\alpha\) one of the \(\lambda\) roots \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\lambda}\) of the irreducible equation
\[f^{(\delta)}(x)=0,\]
say \(\alpha_{1}\), for then we have the identity
\[f^{(\delta)}(x)=(x-\alpha_{1})\overline{f}^{(\delta)}(x).\]
So of course we also have, modulo \(p^{\delta+1}\), the congruence
\[f(x)\equiv(x-\alpha_{1})\overline{f}^{(\delta)}(x) \quad \ModB{\mon{p^{\delta+1}}},\]
from which, by theorem \Go{en-eq-1030-IV}{(IV)} already cited, we get a decomposition
\[f(x)=(x-\xi_{1})\overline{f}(x) \quad (p)\]
in which \(\xi_{1}\) is a uniquely determined \(p\)-adic number of the field \(K(\alpha_{1})\) generated by \(\alpha_{1}\), whose approximate value is just that root \(\alpha_{1}\) itself.

So if \(\alpha_{1}\) is one of the \(\lambda\) roots of the irreducible equation
\[f^{(\delta)}(x)=0,\]
if \(\pi_{1}\) is the corresponding prime of the field \(K(\alpha_{1})\), and if
\[\alpha_{1}=\varepsilon_{1}^{(0)},\overline{\varepsilon}_{1}^{(1)}\overline{\varepsilon}_{1}^{(2)}\cdots=\varepsilon_{1}^{(0)}+\overline{\varepsilon}_{1}^{(1)}\pi_{1}+\overline{\varepsilon}_{1}^{(2)}\pi_{1}^{2}+\cdots\]
is the representation of that root \(\alpha_{1}\) as a \(p\)-adic number of \(K(\alpha_{1})\), then there is a uniquely determined \(p\)-adic number of the same field,
\[\xi_{1}=\varepsilon_{1}^{(0)},\varepsilon_{1}^{(1)}\varepsilon_{1}^{(2)}\ldots,\]
which has the same initial term as \(\alpha_{1}\) but differs from \(\alpha_{1}\) in its later digits, and which is a \(p\)-adic root of the irreducible equation \(f(x)=0\).

This completely solves the problem of finding \Sp{one} root of the irreducible equation \Go{en-eq-1041-1}{(1)}. But the same procedure gives all \(\lambda\) roots of that equation at once, and with them the complete decomposition of its left-hand side into linear factors. For if we replace the root \(\alpha_{1}\) first chosen from \(f^{(\delta)}(x)=0\) successively by its conjugates \(\alpha_{2}\), \(\alpha_{3}\), \(\ldots\) \(\alpha_{\lambda}\), the corresponding numbers are the \(\lambda\) conjugate \(p\)-adic algebraic numbers
\[\xi_{1},\xi_{2},\ldots\xi_{\lambda},\]
where in general
\[\xi_{i}=\varepsilon_{i}^{(0)}+\varepsilon_{i}^{(1)}\pi_{i}+\varepsilon_{i}^{(2)}\pi_{i}^{2}+\cdots=\varepsilon_{i}^{(0)},\varepsilon_{i}^{(1)}\varepsilon_{i}^{(2)}\cdots \quad (p),\]
and so far we know of these numbers only that the first, \(\xi_{1}\), is a root of the equation \(f(x)=0\). But it is very easy to show \NFolio{HN08}{159}that all these \(\lambda\) numbers are distinct from one another and satisfy the equation \(f(x)=0\). For if we form the function of degree \(\lambda\)
\[\overline{f}(x)=(x-\xi_{1})(x-\xi_{2})\cdots(x-\xi_{\lambda})=x^{\lambda}+\overline{a}_{1}x^{\lambda-1}+\cdots+\overline{a}_{\lambda},\]
whose roots are the numbers \(\xi_{i}\), then by the theorem proved in the middle of p. 131 this function is either irreducible or a power of an irreducible function with rational \(p\)-adic coefficients, according as the \(\xi_{i}\) are all distinct or some of them are equal. On the other hand, the two functions \(f(x)\) and \(\overline{f}(x)\) have at least the one root \(\xi_{1}\) in common; but since \(f(x)\) is irreducible by hypothesis, we must have \(\overline{f}(x)=f(x)\). Thus all those \(\lambda\) conjugate algebraic numbers \(\xi_{i}\) are distinct from one another, and for variable \(x\) we have the identity
\[\EqKey{en-eq-1045-3}f(x)=(x-\xi_{1})(x-\xi_{2})\cdots(x-\xi_{\lambda}) \quad (p). \tag{3}\]
Finally, just as on p. 52, we see that the equation \(f(x)=0\) cannot have any further root \(\xi_{0}\) that is a rational or algebraic \(p\)-adic number. For if we put \(x=\xi_{0}\) in identity \Go{en-eq-1045-3}{(3)}, the equation
\[(\xi_{0}-\xi_{1})(\xi_{0}-\xi_{2})\ldots(\xi_{0}-\xi_{\lambda})=0 \quad (p)\]
implies that at least one of these factors is equal to zero, that is, that its approximate values of sufficiently high order must be divisible by every power of \(p\), however high. This proves our assertion in full.

This gives the following simple rule for solving an irreducible equation with arbitrary \Sp{rational \(p\)-adic} coefficients completely.

To solve the irreducible equation of degree \(\lambda\)
\[\EqKey{en-eq-1047-4}f(x)=0 \quad (p) \tag{4}\]
completely for the domain of the \(p\)-adic numbers, first form its discriminant. If \(\delta\) is its order number, solve the equation of degree \(\lambda\)
\[f^{(\delta)}(x)=0, \tag{4a}\]
whose left-hand side is the \(\delta\)th approximate value of \(f(x)\) and which therefore has ordinary positive integer coefficients. If then
\[f^{(\delta)}(x)=(x-\alpha_{1})(x-\alpha_{2})\ldots(x-\alpha_{\lambda}) \tag{4b}\]
is the decomposition of \(f^{(\delta)}(x)\) into the conjugate linear factors, the corresponding decomposition is \NFolio{HN08}{160}\[f(x)=(x-\xi_{1})(x-\xi_{2})\ldots(x-\xi_{\lambda}) \quad (p), \tag{4c}\]
where \(\xi_{1}\), \(\xi_{2}\), \(\ldots\) \(\xi_{\lambda}\) are uniquely determined conjugate \(p\)-adic numbers of the fields \(K(\alpha_{1})\), \(\ldots\) \(K(\alpha_{\lambda})\), so that in general
\[\xi_{i}=\varepsilon_{i}^{(\varrho)}\pi_{i}^{\varrho}+\varepsilon_{i}^{(\varrho+1)}\pi_{i}^{\varrho+1}+\cdots \quad (p) \tag{4d}\]
and \(\alpha_{i}\) is an approximate value of \(\xi_{i}\).

Thus every irreducible equation of degree \(\lambda\) in the domain of the rational \(p\)-adic numbers has exactly \(\lambda\) conjugate \(p\)-adic roots, which form a single cycle. It is also clear that such an equation \Go{en-eq-1047-4}{(4)} of degree \(\lambda\) cannot have as a root any \(p\)-adic algebraic number of order lower than \(\lambda\). Indeed, suppose, for example, that
\[\eta_{1}=\zeta_{1}^{(0)}+\zeta_{1}^{(1)}\varrho_{1}+\zeta_{1}^{(2)}\varrho_{1}^{2}+\cdots\]
is a root of our equation \(f(x)=0\), where \(\varrho_{1}\) is now the prime factor belonging to \(p\), and suppose that this number is only of order \(\mu<\lambda\). If then
\[\eta_{1},\eta_{2},\cdots\eta_{\mu}\]
are the \(\mu\) \(p\)-adic numbers conjugate to \(\eta_{1}\), and if
\[h(x)=(x-\eta_{1})(x-\eta_{2})\cdots(x-\eta_{\mu})\]
is the equation of degree \(\mu\) with rational \(p\)-adic coefficients that \(\eta_{1}\), \(\ldots\) \(\eta_{\mu}\) satisfy, then \(h(x)\) and \(f(x)\) would again have the linear factor \((x-\eta_{1})\) in common. So the irreducible function \(f(x)\) would have to be a divisor of \(h(x)\), which contradicts the assumption \(\mu<\lambda\) made above.

I use this result to solve the most general problem that arises in the theory of equations. Let
\[\EqKey{en-eq-1049-5}F(x)=A_{0}x^{n}+A_{1}x^{n-1}+\cdots+A_{n}=0 \tag{5}\]
be an arbitrary equation of degree \(n\) with \Sp{ordinary positive or negative integer coefficients}, and let \(p\) be any real prime. Our problem is to solve this equation completely in the domain of the rational or algebraic \(p\)-adic numbers. To this end I decompose the function \(F(x)\) into its irreducible factors with rational \(p\)-adic coefficients. For simplicity, let us assume that \(F(x)\) splits into three such factors. Let
\[\EqKey{en-eq-1049-6}F(x)=A_{0}f(x)g(x)h(x) \quad (p) \tag{6}\]
be this decomposition, and let \NFolio{HN08}{161}\[\lambda,\mu,\nu\]
be the degrees of those three factors, so that \(\lambda+\mu+\nu=n\).

Then the equation
\[f(x)=0\]
has in the \(\lambda\) suitably chosen conjugate fields
\[K(\alpha_{1}),K(\alpha_{2}),\ldots K(\alpha_{\lambda})\]
the \(\lambda\) conjugate roots \(\xi_{1}\), \(\xi_{2}\), \(\ldots\) \(\xi_{\lambda}\), and we have the identity
\[f(x)=(x-\xi_{1})(x-\xi_{2})\ldots(x-\xi_{\lambda}) \quad (p). \tag{7}\]
Likewise, let
\[\eta_{1},\eta_{2}\cdots\eta_{\mu}; \quad \zeta_{1},\zeta_{2},\cdots\zeta_{\nu}\]
be the roots of the other two irreducible equations \(g(x)=0\) and \(h(x)=0\) in the domain of the \(p\)-adic numbers. These too form one cycle each, of \(\mu\) and \(\nu\) conjugate \(p\)-adic algebraic numbers, respectively, and we have identically
\[g(x)=(x-\eta_{1})(x-\eta_{2})\ldots(x-\eta_{\mu}) \quad (p) \tag{7a}\]
and
\[h(x)=(x-\zeta_{1})(x-\zeta_{2})\ldots(x-\zeta_{\nu}). \quad (p). \tag{7b}\]
Substituting these values of \(f(x)\), \(g(x)\), and \(h(x)\) into equation \Go{en-eq-1049-6}{(6)} gives the following decomposition of \(F(x)\) into linear factors:
\[F(x)=A_{0}(x-\xi_{1})\ldots(x-\xi_{\lambda})\cdot(x-\eta_{1})\ldots(x-\eta_{\mu})\cdot(x-\zeta_{1})\ldots(x-\zeta_{\nu}) \quad (p). \tag{8}\]
So we have the fundamental theorem:

Every equation \(F(x)=0\) with integer coefficients has, for the domain of an arbitrary prime \(p\), exactly as many roots as its degree indicates, and these arrange themselves in exactly as many cycles of conjugate \(p\)-adic algebraic numbers as there are irreducible factors of \(F(x)\) for the domain of \(p\).

The roots in each cycle proceed in integral or fractional powers of the prime \(p\). By the theorem proved on p. 151, however, the latter can occur only if the discriminant of the field corresponding to the irreducible factor \(f(x)\), \(g(x)\), or \(h(x)\) in question is divisible by \(p\). It follows easily that there are altogether only finitely many real primes for which certain cycles of roots can proceed in fractional powers of those primes. For if we form the discriminant \(D(F)\) of the \NFolio{HN08}{162}given equation \Go{en-eq-1049-5}{(5)}, it is an ordinary positive or negative integer; so it has only finitely many real primes
\[q, r, \ldots s\]
as divisors. Now if \(p\) is a prime not contained in \(D(F)\), it follows from the equation
\[D(F)=D(A_{0}f(x)g(x)h(x))=\pm A_{0}^{2n-1}D(f)D(g)D(h)R^{2}(f,g)R^{2}(g,h)R^{2}(h,f)\]
that not one of the discriminants \(D(f)\), \(D(g)\), and \(D(h)\) is divisible by \(p\). By the theorem just cited, then, the roots of all three cycles that occur here proceed in integral powers of \(p\). If, on the other hand, \(D(F)\) is divisible by \(p\), all that follows from the equation above is that some of the discriminants
\[D(f), D(g), D(h)\]
\Sp{may} contain \(p\), but that the resultants may just as well be divisible by the power of \(p\) on the left. But even if one of the three discriminants, say \(D(f(x))\), is divisible by \(p\), the \(\lambda\) roots of the corresponding cycle need not on that account proceed in fractional powers of \(p\): the discriminant of the \Sp{field} belonging to \(f(x)=0\) need not be divisible by \(p\) just because the discriminant of the \Sp{equation} contains \(p\).

We will call a prime \(p\) a \Sp{ramification number} for the equation \(F(x)=0\) if at least one cycle of its roots proceeds in fractional powers of \(p\). The result we have just reached can then be stated as follows:

If \(p\) is an arbitrary prime, the \(n\) \(p\)-adic roots of the equation \(F(x)=0\) of degree \(n\) in general proceed in integral powers of \(p\). Only for a finite number of primes, the so-called ramification numbers of the equation, do some of them proceed in fractional powers of those primes. The ramification numbers are certain of the divisors of the discriminant of \(F(x)\).

\Head{\SecKey{B7-s3}\HeadMark{B7-h1055}{§ 3. The Algebraic Prime Divisors Belonging to a Real Prime}§ 3. The Algebraic Prime Divisors Belonging to a Real Prime.}
I now use the results of the previous section to study the numbers of a field \(K(\alpha)\) in their relation to a prime \(p\), under the more general assumption that the defining equation for \(\alpha\),
\[\EqKey{en-eq-1056-1}F(x)=x^{n}+a_{1}x^{n-1}+\cdots+a_{n}=0, \tag{1}\]
\NFolio{HN08}{163}is irreducible for the domain \(K(1)\) of the ordinary rational numbers, but splits into irreducible factors of lower degree for the domain of the rational \(p\)-adic numbers. More specifically, I will again assume that
\[\EqKey{en-eq-1056-2}F(x)=f(x)g(x)h(x)\quad (p) \tag{2}\]
is this decomposition of \(F(x)\). I proved that in this case equation \Go{en-eq-1056-1}{(1)} has exactly \(n\) algebraic \(p\)-adic roots
\[\EqKey{en-eq-1056-3}\alpha_{1}, \alpha_{2}, \ldots \alpha_{\lambda};\quad \alpha_{\lambda+1}, \alpha_{\lambda+2}, \ldots \alpha_{\lambda+\mu};\quad \alpha_{\lambda+\mu+1}, \ldots \alpha_{n}, \tag{3}\]
whose expansions proceed in integral or fractional powers of \(p\) and which form three cycles of conjugate series, corresponding to the three irreducible factors into which \(F(x)\) splits in \Go{en-eq-1056-2}{(2)}. Let those series be labeled in \Go{en-eq-1056-3}{(3)} so that the first \(\lambda\) of them are the roots of the equation \(f(x)=0\), the next \(\mu\) are the roots of \(g(x)=0\), and thus the last \(\nu\) are all the roots of \(h(x)=0\). Let \(\alpha\) again be any one of these \(n\) roots.

All the theorems proved in Chapter Five about the \(n\) conjugate roots that an irreducible equation has in magnitude, and about the properties of all rational functions of those roots, rest solely on the fact that for variable values of \(x\) the identity
\[x^{n}+a_{1}x^{n-1}+\cdots+a_{n}=(x-\alpha_{1})(x-\alpha_{2})\cdots(x-\alpha_{n})\]
holds, and on the fundamental theorem that a product is zero in magnitude if and only if one of its factors vanishes. But since, as we have seen, both the equation above and that fundamental theorem hold for the \(p\)-adic algebraic numbers, all the consequences proved in the place cited still hold for the domain of \(p\). I will therefore use them in what follows and now show how they give us a clear insight into the nature of algebraic numbers.

I consider the totality
\[\beta=\psi(\alpha) \tag{4}\]
of all rational functions of \(\alpha\) with \Sp{ordinary} rational coefficients, that is, the algebraic number field \(K(\alpha)\) generated by \(\alpha\). Since the rational numerical coefficients of \(\psi(\alpha)\) are equal, for the domain of \(p\), to \Sp{periodic} \(p\)-adic numbers, this field \(K(\alpha)\) is a subdomain of the \(p\)-adic numbers
\[\EqKey{en-eq-1058-4a}\gamma=\varphi(\alpha) \tag{4a}\]
\NFolio{HN08}{164}that are rational functions of \(\alpha\) with arbitrary rational \(p\)-adic coefficients, including nonperiodic ones. These numbers form the domain of all \Sp{\(p\)-adic} algebraic numbers belonging to the field \(K(p,\alpha)\) and have exactly the same algebraic properties as the numbers of the field \(K(\alpha)\); so it is these \(p\)-adic numbers that we will examine more closely from the outset.

If in equation \Go{en-eq-1058-4a}{(4a)} we replace the number \(\alpha\) successively by \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{n}\), we get the corresponding \(n\) \(p\)-adic algebraic numbers
\[\EqKey{en-eq-1059-5}\gamma_{1}, \ldots \gamma_{\lambda};\quad \gamma_{\lambda+1}, \ldots \gamma_{\lambda+\mu};\quad \gamma_{\lambda+\mu+1}, \ldots \gamma_{n}, \tag{5}\]
where in general
\[\gamma_{k}=\varphi(\alpha_{k}). \tag{5a}\]
By the theorem proved on p. 103 under \Go{en-B7-s4}{No. 4}, these too satisfy an equation of degree \(n\)
\[\EqKey{en-eq-1059-5b}G(x)=x^{n}+c_{1}x^{n-1}+\cdots+c_{n}=(x-\gamma_{1})\cdots(x-\gamma_{n})=0\quad (p) \tag{5b}\]
with rational \(p\)-adic coefficients, and it is now easy to show that \(G(x)\), just like \(F(x)\) itself, splits into three \(p\)-adic factors of degrees \(\lambda\), \(\mu\), and \(\nu\), which are either themselves irreducible or powers of irreducible functions. For each of these rational functions \(\gamma_{k}=\varphi(\alpha_{k})\) can, just like \(\alpha_{k}\), be expanded in a uniquely determined way into a series that proceeds in integral powers of \(p\) or of the \(\pi_{k}\sim p^{\frac{1}{e_{k}}}\) belonging to \(\alpha_{k}\), and whose coefficients are uniquely determined algebraic integers reduced modulo \(\pi_{k}\). Thus the first \(\lambda\) roots \(\gamma_{1}\), \(\ldots\) \(\gamma_{\lambda}\), like \(\alpha_{1}\), \(\ldots\) \(\alpha_{\lambda}\), are conjugate \(p\)-adic numbers, and the product
\[\overline{f}(x)=(x-\gamma_{1})\cdots(x-\gamma_{\lambda})=x^{\lambda}+d_{1}x^{\lambda-1}+\cdots+d_{\lambda}\]
is a polynomial with rational \(p\)-adic coefficients which is itself irreducible or is a power of an irreducible function according as all the conjugate numbers \(\gamma_{1}\), \(\ldots\) \(\gamma_{\lambda}\) are distinct from one another or not.

In the same way we see that the next \(\mu\) roots
\[\gamma_{\lambda+1}, \ldots \gamma_{\lambda+\mu}\]
form a second cycle of conjugate algebraic \(p\)-adic numbers, and that the same holds for the last \(\nu\) roots. Thus for \(G(x)\) too we get the following decomposition into three \(p\)-adic factors of degrees \(\lambda\), \(\mu\), and \(\nu\):
\[\EqKey{en-eq-1060-6}G(x)=\overline{f}(x)\cdot\overline{g}(x)\cdot\overline{h}(x)\quad (p), \tag{6}\]
\NFolio{HN08}{165}where \(\overline{g}(x)\) and \(\overline{h}(x)\) consist of the linear factors belonging to the second and third cycles of roots, respectively.

Thus every \(p\)-adic algebraic number \(\gamma\) of the field \(K(\alpha)\), together with its \(n\) conjugates, satisfies an equation of degree \(n\) with rational \(p\)-adic coefficients, whose left-hand side splits into just as many factors with rational coefficients, and of the same degrees, as the corresponding defining equation. Each of these factors is either irreducible or a power of an irreducible function, and the \(n\) conjugate numbers \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) \(\gamma_{n}\) fall into exactly as many cycles of conjugate numbers as the numbers \(\alpha_{1}\), \(\ldots\) \(\alpha_{n}\), so that each cycle of roots comprises all the roots \(\gamma\) of a rational \(p\)-adic factor.

I now look a little more closely at the roots of a single cycle, say the first, that is, at the first \(\lambda\) numbers
\[\gamma_{1}, \gamma_{2}, \ldots \gamma_{\lambda} \tag{6a}\]
in the list \Go{en-eq-1059-5}{(5)}. They all take the form
\[\EqKey{en-eq-1062-6b}\gamma_{i}=\pi_{i}^{\varrho}\cdot\varepsilon_{i}=\varepsilon_{i}^{(\varrho)}\pi_{i}^{\varrho}+\varepsilon_{i}^{(\varrho+1)}\pi_{i}^{\varrho+1}+\cdots\quad (i=1,2,\cdots\lambda), \tag{6b}\]
where \(\pi_{i}\) denotes the prime belonging to the field \(K(\alpha_{i})\) and \(\varepsilon_{i}\) a unit of that field; all \(\lambda\) conjugate numbers \Go{en-eq-1062-6b}{(6b)} then have the same order number.

I now assign a first prime divisor \(\mathfrak{p}_{f}\) to this first cycle of roots, the one corresponding to the \(\lambda\) roots \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\lambda}\) of the first factor in \Go{en-eq-1056-2}{(2)},
\[f(x)=(x-\alpha_{1})\cdots(x-\alpha_{\lambda})\quad (p),\]
and say that the \(p\)-adic number \(\gamma\) is exactly divisible by \(\mathfrak{p}_{f}^{\varrho}\) if the roots \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) \(\gamma_{\lambda}\) have order number exactly \(\varrho\), and so are exactly divisible by \(\pi_{i}^{\varrho}\).

In the same way, to the second and third cycles of roots
\[\alpha_{\lambda+1}, \ldots \alpha_{\lambda+\mu}\text{ and }\alpha_{\lambda+\mu+1}, \ldots \alpha_{n}\]
or to the corresponding second and third factors in decomposition \Go{en-eq-1056-2}{(2)},
\[g(x)=(x-\alpha_{\lambda+1})\cdots(x-\alpha_{\lambda+\mu})\text{ and }h(x)=(x-\alpha_{\lambda+\mu+1})\cdots(x-\alpha_{n}),\]
I assign one prime factor each,
\[\mathfrak{p}_{g}\text{ and }\mathfrak{p}_{h},\]
and say that the algebraic number \(\gamma\) is exactly divisible by
\[\mathfrak{p}_{g}^{\sigma}\text{ or }\mathfrak{p}_{h}^{\tau}\]
\NFolio{HN08}{166}if the \(\mu\) roots \(\gamma_{\lambda+1}\), \(\ldots\) \(\gamma_{\lambda+\mu}\) of the second cycle have the common order number \(\sigma\), or if the \(\nu\) roots \(\gamma_{\lambda+\mu+1}\), \(\ldots\) \(\gamma_{n}\) of the last cycle have the common order number \(\tau\), respectively.

Thus the real prime \(p\) has three distinct prime factors \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), \(\mathfrak{p}_{h}\), uniquely assigned to the three irreducible factors \(f(x)\), \(g(x)\), and \(h(x)\), or to the three cycles of roots \Go{en-eq-1056-3}{(3)} into which the \(n\) roots of the defining equation split, or, what amounts to the same thing, into which the \(n\) roots of any equation of the same field split.

Every number \(\gamma\) of the field \(K(\alpha)\) is then exactly divisible by a uniquely determined power of each of these prime factors, whose exponent is the order number of the roots in the cycle corresponding to that divisor.

Now let \(\beta\) be any other number of our field that is exactly divisible by \(\mathfrak{p}_{f}^{\varrho'}\), so that the \(\lambda\) numbers \(\beta_{1}\), \(\ldots\) \(\beta_{\lambda}\) and \(\gamma_{1}\), \(\ldots\) \(\gamma_{\lambda}\) in the first cycle of roots belonging to \(\mathfrak{p}_{f}\) for \(\beta\) and \(\gamma\) have the representations
\[\beta_{i}=\pi_{i}^{\varrho'}\varepsilon_{i}',\quad \gamma_{i}=\pi_{i}^{\varrho}\varepsilon_{i}.\quad (i=1,2,\cdots\lambda).\]
Then for the first cycle of roots of \(\beta\gamma\) and \(\frac{\gamma}{\beta}\), belonging to the same prime divisor, we have the respective equations
\[\begin{aligned}(\beta\gamma)_{i}&=\beta_{i}\gamma_{i}=\pi_{i}^{\varrho+\varrho'}\varepsilon_{i}\varepsilon_{i}'=\pi_{i}^{\varrho+\varrho'}\overline{\varepsilon}_{i},\\ \left(\frac{\gamma}{\beta}\right)_{i}&=\frac{\gamma_{i}}{\beta_{i}}=\pi_{i}^{\varrho-\varrho'}\frac{\varepsilon_{i}}{\varepsilon_{i}'}=\pi_{i}^{\varrho-\varrho'}\overline{\overline{\varepsilon}}_{i},\end{aligned}\]
that is, \(\beta\gamma\) and \(\frac{\gamma}{\beta}\) are exactly divisible by \(\mathfrak{p}_{f}^{\varrho+\varrho'}\) and \(\mathfrak{p}_{f}^{\varrho-\varrho'}\), respectively, and of course the corresponding results hold for each of the three prime divisors \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), \(\mathfrak{p}_{h}\) belonging to \(p\).

If a number \(\gamma\) is exactly divisible by \(\mathfrak{p}_{f}^{\varrho}\), by \(\mathfrak{p}_{g}^{\sigma}\), and by \(\mathfrak{p}_{h}^{\tau}\), we will say that this number is exactly divisible by the product
\[\mathfrak{p}_{f}^{\varrho}\mathfrak{p}_{g}^{\sigma}\mathfrak{p}_{h}^{\tau}.\]
Every number of our field is exactly divisible by such a uniquely determined product of powers, whose exponents \(\varrho\), \(\sigma\), and \(\tau\) equal the order numbers of the cycles of roots belonging to the divisors \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), \(\mathfrak{p}_{h}\).

If the two numbers \(\gamma\) and \(\beta\) are exactly divisible by the respective products
\[\mathfrak{p}_{f}^{\varrho}\mathfrak{p}_{g}^{\sigma}\mathfrak{p}_{h}^{\tau}\text{ and }\mathfrak{p}_{f}^{\varrho'}\mathfrak{p}_{g}^{\sigma'}\mathfrak{p}_{h}^{\tau'},\]
then it follows from what we have just shown that their product \(\gamma\beta\) and their quotient \(\frac{\gamma}{\beta}\) are exactly divisible, respectively, by \NFolio{HN08}{167}\[\mathfrak{p}_{f}^{\varrho+\varrho'}\mathfrak{p}_{g}^{\sigma+\sigma'}\mathfrak{p}_{h}^{\tau+\tau'}\text{ and }\mathfrak{p}_{f}^{\varrho-\varrho'}\mathfrak{p}_{g}^{\sigma-\sigma'}\mathfrak{p}_{h}^{\tau-\tau'},\]
or, what amounts to the same thing, by
\[(\mathfrak{p}_{f}^{\varrho}\mathfrak{p}_{g}^{\sigma}\mathfrak{p}_{h}^{\tau})(\mathfrak{p}_{f}^{\varrho'}\mathfrak{p}_{g}^{\sigma'}\mathfrak{p}_{h}^{\tau'})\text{ and }\frac{\mathfrak{p}_{f}^{\varrho}\mathfrak{p}_{g}^{\sigma}\mathfrak{p}_{h}^{\tau}}{\mathfrak{p}_{f}^{\varrho'}\mathfrak{p}_{g}^{\sigma'}\mathfrak{p}_{h}^{\tau'}}.\]

A number \(\gamma\) was called an algebraic integer for the domain of \(p\) if the equation \Go{en-eq-1059-5b}{(5b)} of degree \(n\) that it satisfies has coefficients \(c_{i}\) that are all integral modulo \(p\). But it follows at once from the decomposition \Go{en-eq-1060-6}{(6)} of \(G(x)\) that the three factors \(\overline{f}(x)\), \(\overline{g}(x)\), and \(\overline{h}(x)\) all have coefficients that are integral modulo \(p\) if and only if the same holds for \(G(x)\). For if the primary function \(G(x)\) (see p. 64 \Go{en-eq-1056-1}{(1)}), in which the coefficient of \(x^{n}\) is equal to 1, splits into the product \(\overline{f}(x)\overline{g}(x)\overline{h}(x)\), then by p. 64 \Go{en-eq-1056-2}{(2)} it is also equal to the product \(\overline{\overline{f}}(x)\overline{\overline{g}}(x)\overline{\overline{h}}(x)\) of three \Sp{primary} factors, which could differ from the preceding ones at most by numerical factors; but since they too must have one as the coefficient of the highest power of \(x\), they are identical to the preceding ones, so our assertion is proved. On the other hand, by the result in the middle of p. 140, the first factor, for example,
\[\overline{f}(x)=x^{\lambda}+a_{1}x^{\lambda-1}+\cdots+a_{\lambda}\]
has fractional coefficients modulo \(p\) if and only if the roots \(\gamma_{1}\), \(\ldots\) \(\gamma_{\lambda}\) belonging to \(\overline{f}(x)\) are of negative order, that is, if \(\gamma\) contains the prime divisor \(\mathfrak{p}_{f}\) belonging to this cycle to a negative power; and the same holds for the prime divisors \(\mathfrak{p}_{g}\) and \(\mathfrak{p}_{h}\). This gives the important theorem:

An algebraic number \(\gamma\) is an algebraic integer modulo \(p\) if and only if all the conjugate numbers \(\gamma_{1}\), \(\ldots\) \(\gamma_{n}\) have nonnegative order for the domain of \(p\), or, what amounts to the same thing, if \(\gamma\) has a nonnegative order number with respect to each of the prime divisors belonging to \(p\).

Let \(\gamma\) be an algebraic number of our field and let \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) \(\gamma_{n}\) be the \(n\) conjugate \(p\)-adic numbers to which \(\gamma\) is equal for the domain of \(p\). Then from \Go{en-eq-1059-5b}{(5b)} it follows that
\[\gamma_{1}\gamma_{2}\cdots\gamma_{n}=(-1)^{n}c_{n}\quad (p). \tag{7}\]
I called this rational number \Sp{the full norm of the algebraic number \(\gamma\)} (cf. p. 104 \Go{en-eq-1059-5}{(5)}) and denoted it by
\[n(\gamma)=(-1)^{n}c_{n}. \tag{7a}\]
\NFolio{HN08}{168}So for the domain of each prime \(p\), \(n(\gamma)\) equals the product of all the conjugate \(p\)-adic roots. To distinguish the two, as already mentioned in the place cited, we will call the corresponding product, but taken only over the roots of a single cycle, say the one belonging to \(\mathfrak{p}_{f}\),
\[\gamma_{1}\gamma_{2}\cdots\gamma_{\lambda}=n_{\mathfrak{p}_{f}}(\gamma), \tag{8}\]
the \Sp{norm taken with respect to \(\mathfrak{p}_{f}\), or partial norm} of \(\gamma\). The definition of the partial norms for \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), and \(\mathfrak{p}_{h}\) then gives the equation at once:
\[\EqKey{en-eq-1072-8a}n(\gamma)=n_{\mathfrak{p}_{f}}(\gamma)\cdot n_{\mathfrak{p}_{g}}(\gamma)\cdot n_{\mathfrak{p}_{h}}(\gamma)\quad (p). \tag{8a}\]
The full norm of a number \(\gamma\) is equal, for the domain of \(p\), to the product of its partial norms with respect to all the prime factors belonging to \(p\).

Now if \(\gamma\) is exactly divisible by the product \(\mathfrak{p}_{f}^{\varrho}\mathfrak{p}_{g}^{\sigma}\mathfrak{p}_{h}^{\tau}\), and if the degrees of \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), and \(\mathfrak{p}_{h}\) are \(f_{0}\), \(g_{0}\), and \(h_{0}\), respectively, then the product on the right in \Go{en-eq-1072-8a}{(8a)} is exactly divisible by
\[\EqKey{en-eq-1073-9}p^{\varrho f_{0}+\sigma g_{0}+\tau h_{0}}. \tag{9}\]
It follows in particular that the norm of an algebraic \Sp{integer} \(\gamma\) can be divisible by the prime \(p\) at all if and only if at least one of the three exponents \(\varrho\), \(\sigma\), or \(\tau\) is positive, that is, if \(\gamma\) is divisible by a positive power of at least one of the three prime divisors \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), \(\mathfrak{p}_{h}\) belonging to \(p\). For if \(\gamma\) is an algebraic integer modulo \(p\), none of the three exponents \(\varrho\), \(\sigma\), and \(\tau\) can be negative, and if all three are zero, then by \Go{en-eq-1073-9}{(9)} the full norm of \(\gamma\) is also exactly divisible by \(p^{0}\).

\Head{\SecKey{B7-s4}\HeadMark{B7-h1074}{§ 4. The Divisor Belonging to an Algebraic Number}§ 4. The Divisor Belonging to an Algebraic Number.}
If \(q\) is an arbitrary real prime, the equation on which our investigations are based, which is irreducible for the domain \(K(1)\) of the rational numbers,
\[F(x)=x^{n}+a_{1}x^{n-1}+\cdots+a_{n}=0, \tag{1}\]
has exactly \(n\) roots for the domain of \(q\), all of which are algebraic \(q\)-adic numbers. These roots arrange themselves in as many cycles of conjugate \(q\)-adic numbers as there are irreducible factors with rational \(q\)-adic coefficients into which \(F(x)\) splits, namely \(h\).

Now let
\[F(x)=k_{1}(x)k_{2}(x)\cdots k_{h}(x)\quad (q) \tag{2}\]
\NFolio{HN08}{169}be this decomposition, let
\[k(x)=x^{r}+d_{1}x^{r-1}+\cdots+d_{r}=(x-\beta_{1})(x-\beta_{2})\cdots(x-\beta_{r})\quad (q) \tag{3}\]
be one of these \(h\) irreducible factors, and let
\[\EqKey{en-eq-1076-3a}\beta_{1}, \beta_{2}, \cdots \beta_{r} \tag{3a}\]
be the corresponding cycle of roots. These \(r\) conjugate \(q\)-adic numbers then proceed in integral powers of \(\varkappa_{1}\), \(\varkappa_{2}\), \(\ldots\) \(\varkappa_{r}\), where in general \(\varkappa_{i}\) is the prime divisor of \(q\) belonging to \(K(\beta_{i})\). To each of these \(h\) factors \(k(x)\), or, what amounts to the same thing, to each of these \(h\) cycles \Go{en-eq-1076-3a}{(3a)}, we assign a prime divisor. Let
\[\mathfrak{q}_{1}, \mathfrak{q}_{2}, \ldots \mathfrak{q}_{h} \tag{4}\]
be these \(h\) prime divisors, and let \(\mathfrak{q}\) denote the prime divisor belonging to \(k(x)\) or, equivalently, to the cycle \((\beta_{1}, \ldots \beta_{r})\). If for the prime divisor belonging to \(K(\beta_{i})\) we have \(\varkappa_{i}\sim q^{\frac{1}{e}}\), then \(e\), the order of the prime divisor \(\mathfrak{q}\), is a divisor of \(r\), and we again set
\[r=ef. \tag{5}\]

If
\[\gamma=\varphi(\beta) \tag{6}\]
is any algebraic number of the field \(K(\beta)\), that is, a rational function of \(\beta\) with \Sp{ordinary} rational coefficients, then this prime divisor \(\mathfrak{q}\) of \(q\) again has a corresponding cycle
\[\EqKey{en-eq-1077-7}\gamma_{1}, \gamma_{2}, \ldots \gamma_{r} \tag{7}\]
of conjugate \(q\)-adic numbers, related to the numbers of cycle \Go{en-eq-1076-3a}{(3a)} by the equations
\[\gamma_{i}=\varphi(\beta_{i}).\]
Each of these \(r\) numbers \(\gamma_{i}\) is divisible by the same uniquely determined power \(\mathfrak{q}^{\varrho}\) of \(\mathfrak{q}\), whose exponent is the order number of the cycle of roots \Go{en-eq-1077-7}{(7)} belonging to \(\mathfrak{q}\).

We see, then, that to each real prime \(q\) we have assigned a number \(h\) of prime divisors \(\mathfrak{q}\), in each case as many as there are irreducible rational factors of the defining equation for the domain of \(q\). For each algebraic number \(\gamma\) we can say how many times each of these prime divisors is contained in \(\gamma\): this exponent is just the common order number of all the roots in the cycle belonging to \(\mathfrak{q}\).

\NFolio{HN08}{170}If \(\gamma\) in particular is an algebraic \Sp{integer}, that is, if the equation of degree \(n\) it satisfies has no fractional coefficients at all, then it is also an algebraic integer with respect to every real prime \(q\), that is, it is not exactly divisible by a negative power of any prime divisor \(\mathfrak{q}\). If, on the other hand, \(\gamma\) is not an algebraic integer, then it is not integral with respect to at least one real prime \(q\); so it must contain at least one of the prime divisors \(\mathfrak{q}\) belonging to \(q\) to a negative power. We thus get the following characteristic property of all algebraic integers, which agrees completely with the corresponding property of all rational integers.

An algebraic number \(\gamma\) is an algebraic integer if and only if it contains no prime divisor to a negative power, or, what amounts to the same thing, if its expansions for the domain of each prime \(q\) have nonnegative order\Fn{This theorem is also the exact analog of the familiar theorem in the theory of functions that a rational or algebraic function of one variable is integral if and only if its expansion in the neighborhood of every \Sp{finite} place has nonnegative order, that is, if it has no poles at finite places.}.

\noindent From this the fundamental theorem follows easily:

An arbitrary integral or fractional algebraic number \(\gamma\) is divisible by only finitely many prime factors to a positive or negative power.

\noindent First, for algebraic \Sp{integers} this follows at once from the theorem proved at the end of \Go{en-B7-s3}{§ 3}: by that theorem, the integer \(\gamma\) contains at least one of the prime divisors \(\mathfrak{q}\) belonging to \(q\) if and only if its full norm \(n(\gamma)=(-1)^{n}c_{n}\) is divisible by \(q\) at least once. But since \(n(\gamma)\) is a rational integer, and so can have only finitely many real primes \(q\) as divisors, \(\gamma\) really is divisible by only finitely many prime divisors \(\mathfrak{q}\). And by forming all the cycles of roots belonging to \(q\), we can always check which prime factors \(\mathfrak{q}\) occur at all in \(\gamma\) and which power of each is contained in \(\gamma\).

Now if
\[\mathfrak{p}^{h}, \mathfrak{q}^{k}, \mathfrak{r}^{l}, \ldots \mathfrak{t}^{m}\]
are all the distinct powers of prime divisors that are contained exactly in an algebraic integer \(\beta\)---whether they all belong to different real primes or \NFolio{HN08}{171}some of them are merely different prime factors of the same real prime \(q\)---I will express this fact by the equivalence
\[\EqKey{en-eq-1084-8}\beta\sim\mathfrak{p}^{h}\mathfrak{q}^{k}\mathfrak{r}^{l}\cdots\mathfrak{t}^{m}. \tag{8}\]
This equivalence thus means that the cycles of roots of \(\beta\) belonging to \(\mathfrak{p}\), \(\mathfrak{q}\), \(\mathfrak{r}\), \(\ldots\) \(\mathfrak{t}\) have the positive order numbers \(h\), \(k\), \(l\), \(\ldots\) \(m\), respectively, while all the infinitely many other cycles of roots have order number zero and so are units. It is clear from this definition itself that the product of divisors on the right-hand side of this equivalence is uniquely determined.

Of course, the same representation in the sense of equivalence also holds for every \Sp{rational} integer \(m\), and in particular for every prime \(q\). We have
\[q\sim\mathfrak{q}_{1}^{e_{1}}\mathfrak{q}_{2}^{e_{2}}\cdots\mathfrak{q}_{h}^{e_{h}} \tag{8a}\]
if in general the prime in the cycle of roots belonging to the prime divisor \(\mathfrak{q}_{i}\) satisfies \(\varkappa_{i}\sim q^{\frac{1}{e_{i}}}\); for in this case all \(n\) numbers conjugate to \(q\) are equal to \(q\) itself, and we have precisely \(q=\varepsilon_{i}\varkappa_{i}^{e_{i}}\).

For brevity, I will from now on denote the product of divisors on the right-hand side of equivalence \Go{en-eq-1084-8}{(8)} by a letter \(\mathfrak{d}_{\beta}\), and call \(\mathfrak{d}_{\beta}\) \Sp{the divisor belonging to \(\beta\)}, so that
\[\EqKey{en-eq-1086-9}\beta\sim\mathfrak{d}_{\beta}=\mathfrak{p}^{h}\mathfrak{q}^{k}\mathfrak{r}^{l}\cdots\mathfrak{t}^{m}. \tag{9}\]
Thus to every algebraic integer \(\beta\) there belongs a uniquely determined divisor \(\mathfrak{d}_{\beta}\). I also call \(\mathfrak{d}_{\beta}\) an \Sp{integral} divisor because not one of the prime divisors that occur in it is raised to a negative power.

Thus every algebraic integer \(\beta\) is equivalent to a uniquely determined integral algebraic divisor.

\noindent An integral divisor \(\mathfrak{d}_{\beta}\) is unchanged in the sense of equivalence if we append to it any prime factor \(\mathfrak{n}\) raised to the zeroth power; for the equivalence
\[\beta\sim\mathfrak{n}^{0}\mathfrak{p}^{h}\mathfrak{q}^{k}\cdots\mathfrak{t}^{m} \tag{9a}\]
says exactly the same thing as equivalence \Go{en-eq-1086-9}{(9)}. The second equivalence merely makes explicit that the cycle of roots belonging to the prime divisor \(\mathfrak{n}\) has order number zero, which also follows from \Go{en-eq-1086-9}{(9)}.

\NFolio{HN08}{172}Now let
\[\beta\sim\mathfrak{d}_{\beta}=\mathfrak{p}^{h}\mathfrak{q}^{k}\cdots\mathfrak{t}^{m},\quad \beta'\sim\mathfrak{d}_{\beta'}=\mathfrak{p}^{h'}\mathfrak{q}^{k'}\cdots\mathfrak{t}^{m'} \tag{10}\]
be two arbitrary algebraic integers, with \(\mathfrak{d}_{\beta}\) and \(\mathfrak{d}_{\beta'}\) their corresponding divisors. For simplicity, we assume that these are made up of the same prime divisors, which we may certainly do, since if, for example, \(\mathfrak{p}\) does not occur in \(\mathfrak{d}_{\beta}\) while this prime divisor is contained in \(\mathfrak{d}_{\beta'}\), we simply take \(h=0\). Then the divisor belonging to the product \(\beta\beta'\) is
\[\EqKey{en-eq-1089-10a}\mathfrak{d}_{(\beta\beta')}=\mathfrak{p}^{h+h'}\mathfrak{q}^{k+k'}\cdots\mathfrak{t}^{m+m'}, \tag{10a}\]
that is, the product of the divisors corresponding to the factors. For if, for example, the two cycles of roots of \(\beta\) and \(\beta'\) belonging to \(\mathfrak{p}\) have order numbers \(h\) and \(h'\), respectively, then by the theorem proved at the bottom of p. 166 the cycle of \(\beta\beta'\) belonging to \(\mathfrak{p}\) has order number \(h+h'\), and the same holds for the other prime divisors \(\mathfrak{q}\), \(\ldots\) \(\mathfrak{t}\).

Since, furthermore, on the assumptions above, the cycle of roots of \(\frac{\beta}{\beta'}\) belonging to \(\mathfrak{p}\) has order number \(h-h'\), and so on, the divisor corresponding to the quotient \(\frac{\beta}{\beta'}\) is
\[\EqKey{en-eq-1090-10b}\mathfrak{d}_{\frac{\beta}{\beta'}}=\mathfrak{p}^{h-h'}\cdot\mathfrak{q}^{k-k'}\cdots\mathfrak{t}^{m-m'}. \tag{10b}\]

If none of the order numbers \(h\), \(k\), \(\ldots\) \(m\) is less than the corresponding \(h'\), \(k'\), \(\ldots\) \(m'\), then an integral divisor belongs to the quotient \(\frac{\beta}{\beta'}\) as well. This quotient is an algebraic integer, that is, by the definition given in the middle of p. 101, \(\beta\) is algebraically divisible by \(\beta'\). But if even one of the exponents of \(\beta\) is less than the corresponding one of \(\beta'\), then \(\frac{\beta}{\beta'}\) is a fractional algebraic number, and to it belongs a divisor that contains at least one prime divisor to a negative power. We will bring such divisors into our discussion as well and call them \Sp{fractional divisors}.

Since, by the theorem proved on p. 100 (9b), we can always represent a fractional algebraic number \(\beta\) as the quotient
\[\beta=\frac{\gamma}{b_{0}}\]
of two algebraic integers, of which the denominator is even a \Sp{rational} integer, though that does not matter here, to each fractional algebraic number \(\beta\) there also corresponds \NFolio{HN08}{173}a unique divisor \(\mathfrak{d}_{\beta}\), namely a fractional one. We find it by forming the integral divisors \(\mathfrak{d}_{\gamma}\) and \(\mathfrak{d}_{b_{0}}\) belonging to \(\gamma\) and \(b_{0}\) and finding their quotient by \Go{en-eq-1090-10b}{(10b)}:
\[\frac{\mathfrak{d}_{\gamma}}{\mathfrak{d}_{b_{0}}}=\mathfrak{d}_{\frac{\gamma}{b_{0}}}=\mathfrak{d}_{\beta}.\]
Since the divisor belonging to the fraction \(\beta\) still determines the order numbers of the cycles of roots of \(\beta\) corresponding to the individual prime divisors, the divisor \(\mathfrak{d}_{\beta}\) is uniquely determined in this case too, and we have the following fundamental theorem:

Every algebraic number is equivalent to a uniquely determined algebraic divisor, which is integral or fractional according as the corresponding number is an algebraic integer or a fractional algebraic number.

\Head{\SecKey{B7-s5}\HeadMark{B7-h1094}{§ 5. Theory of Algebraic Divisors}§ 5. Theory of Algebraic Divisors.}
In the previous section we proved that every algebraic number is assigned a uniquely determined divisor
\[\mathfrak{d}=\mathfrak{p}^{h}\mathfrak{q}^{k}\cdots\mathfrak{t}^{m}.\]
In general the converse is not true. If the divisor \(\mathfrak{d}\) is given arbitrarily as a product of powers of prime divisors, there is in general no number \(\beta\) of our field to which \(\mathfrak{d}\) is equivalent and for which, accordingly, the cycles of roots assigned to the prime divisors \(\mathfrak{p}\), \(\mathfrak{q}\), \(\ldots\) \(\mathfrak{t}\) have order numbers \(h\), \(k\), \(\ldots\) \(m\), while all the other roots are units for their respective prime divisors. One of the main tasks of our later investigations will be to determine which divisors have algebraic numbers belonging to them and which do not.

This is an essential difference between rational and algebraic numbers: if \(b\) is an arbitrary rational number, then apart from a unit it can be represented in only one way as a product of rational prime factors, namely in the form
\[b=ep^{h}q^{k}\cdots t^{m}\quad (e=\pm 1).\]
This says that the rational \(p\)-adic number equal to \(b\) has order number \(h\), the corresponding \(q\)-adic number has order number \(k\), and so on, while \(b\) is a unit for the domain of all primes other than \(p\), \(q\), \(\ldots\) \(t\).

Conversely, given any product of divisors
\[\mathfrak{d}=p^{h}q^{k}\cdots t^{m},\]
\NFolio{HN08}{174}there is always, apart from sign, a rational number \(b\) that has just this divisor.

Now just as in the arithmetic of rational numbers it is useful to represent each number as a product of its prime divisors, that is, to consider its divisor \(p^{h}q^{k}\cdots t^{m}\) rather than the number \(b\), so here, in every question of divisibility by an algebraic number \(\beta\), we will take the divisor \(\mathfrak{d}_{\beta}\) assigned to that number as our starting point rather than \(\beta\) itself. In most cases it makes no difference at all whether or not there is a number \(\beta\) to which the divisor \(\mathfrak{d}_{\beta}\) is equivalent. So, to make it easier to study the divisibility of algebraic numbers by given divisors, we will from the outset admit these divisors into our discussion as quantities in their own right. This happens of itself in the arithmetic of rational numbers, since there all those rational divisors belong to the field of rational numbers.

The elements of our divisors are still all the algebraic prime divisors of our field \(K(\alpha)\) belonging to the real primes, and their positive or negative powers. I will also include the zeroth powers \(\mathfrak{p}^{0}\) of an arbitrary divisor and, as in ordinary arithmetic, understand them to mean the number one.

I then call every product
\[\mathfrak{d}=\mathfrak{p}^{h}\mathfrak{q}^{k}\cdots\mathfrak{t}^{m}\]
of arbitrary positive or negative powers of arbitrary prime divisors an \Sp{algebraic divisor of the field \(K(\alpha)\)}, taking no account now of whether or not it is equivalent to a number of this field. I will first give the basic rules for calculating with these divisors, and note at once that they agree word for word with the rules of elementary arithmetic for calculating with integers and fractions decomposed into their prime factors. We will then see how much introducing algebraic divisors simplifies the results and methods of the whole theory.

Let
\[\mathfrak{d}=\mathfrak{p}^{h}\mathfrak{q}^{k}\cdots\mathfrak{r}^{m},\quad \mathfrak{d}'=\mathfrak{p}^{h'}\mathfrak{q}^{k'}\cdots\mathfrak{r}^{m'} \tag{1}\]
be two arbitrary divisors made up of the same prime factors \(\mathfrak{p}\), \(\mathfrak{q}\), \(\ldots\) \(\mathfrak{r}\). Then, just as in elementary arithmetic, I define their product and quotient by the equations
\[\begin{aligned}\mathfrak{d}\mathfrak{d}'&=\mathfrak{p}^{h+h'}\mathfrak{q}^{k+k'}\cdots\mathfrak{r}^{m+m'},\\ \frac{\mathfrak{d}}{\mathfrak{d}'}&=\mathfrak{p}^{h-h'}\mathfrak{q}^{k-k'}\cdots\mathfrak{r}^{m-m'}.\end{aligned} \tag{1a}\]
\NFolio{HN08}{175}If one of the two divisors is, say, \(\mathfrak{d}'=\mathfrak{p}^{0}\mathfrak{q}^{0}\cdots\mathfrak{r}^{0}=1\), then, as in elementary arithmetic, I will stipulate that \(\mathfrak{d}\cdot 1=\mathfrak{d}\), that is, that a divisor stays unchanged when multiplied by the zeroth power of one or more prime divisors. Our definition of the product and quotient of two divisors therefore holds even if they are not made up of the same prime divisors, since, just as before (at the top of p. 172), we can, for example, add the power \(\mathfrak{p}^{0}\) to \(\mathfrak{d}\) if the prime divisor \(\mathfrak{p}\) does not occur in \(\mathfrak{d}\).

A divisor
\[\mathfrak{g}=\mathfrak{p}^{g}\mathfrak{q}^{g'}\cdots\mathfrak{t}^{g^{(\mu)}}\]
is called \Sp{integral} if not one of its exponents \(g\), \(g'\), \(\ldots\) \(g^{(\mu)}\) is negative; but if even one of these exponents is negative, it is called \Sp{a fractional divisor}.

\noindent Every fractional divisor \(\mathfrak{d}\) can be written as the quotient of two integral divisors, namely in the form
\[\mathfrak{d}=\frac{\mathfrak{p}^{g}\mathfrak{q}^{g'}\ldots\mathfrak{t}^{g^{(\mu)}}}{\overline{\mathfrak{p}}^{h}\overline{\mathfrak{q}}^{h'}\ldots\overline{\mathfrak{r}}^{h^{(\nu)}}}=\frac{\mathfrak{z}}{\mathfrak{n}}, \tag{2}\]
where the numerator \(\mathfrak{z}\) contains all the prime factors with positive exponents and the denominator \(\mathfrak{n}\) all those with negative exponents.

We can think of such a fraction \(\mathfrak{d}=\frac{\mathfrak{z}}{\mathfrak{n}}\) as written in its \Sp{reduced form}, in which the numerator and denominator have no common divisor, that is, no prime factor \(\mathfrak{p}\) occurs in both. But \(\mathfrak{d}\) also stays unchanged if we ``expand'' the fraction \(\frac{\mathfrak{z}}{\mathfrak{n}}\) by an arbitrary integral divisor \(\mathfrak{g}\). For we have the identity
\[\mathfrak{d}=\frac{\mathfrak{z}}{\mathfrak{n}}=\frac{\mathfrak{z}\mathfrak{g}}{\mathfrak{n}\mathfrak{g}}, \tag{2a}\]
since multiplication by the quotient \(\frac{\mathfrak{g}}{\mathfrak{g}}=1\) leaves the divisor \(\mathfrak{d}\) unchanged.

A divisor \(\mathfrak{d}\) is said to be \Sp{divisible} by another divisor \(\mathfrak{d}'\) if the quotient
\[\frac{\mathfrak{d}}{\mathfrak{d}'}=\mathfrak{g} \tag{3}\]
is an integral divisor, that is, if \(\mathfrak{d}\) contains each prime factor \(\mathfrak{p}\) at least as many times as \(\mathfrak{d}'\) does.

If \(\mathfrak{d}\) and \(\mathfrak{d}'\) are any two integral or fractional divisors, we call the divisor
\[\mathfrak{D}=(\mathfrak{d},\mathfrak{d}')\]
\NFolio{HN08}{176}their \Sp{greatest common divisor}, which contains each prime divisor \(\mathfrak{p}\) to the \Sp{minimum} of its exponents in \(\mathfrak{d}\) and \(\mathfrak{d}'\). Once \(\mathfrak{D}\) is determined in this way, \(\mathfrak{d}\) and \(\mathfrak{d}'\) are obviously both divisible by \(\mathfrak{D}\), that is,
\[\mathfrak{d}=\mathfrak{D}\mathfrak{g},\quad \mathfrak{d}'=\mathfrak{D}\mathfrak{g}', \tag{3a}\]
where \(\mathfrak{g}\) and \(\mathfrak{g}'\) are \Sp{integral} divisors that have not a single prime divisor \(\mathfrak{p}\) in common and can therefore be called \Sp{coprime or relatively prime} integral divisors. If, for example,
\[\mathfrak{d}=\frac{\mathfrak{p}^{7}\mathfrak{r}^{13}\mathfrak{t}^{2}}{\mathfrak{q}^{3}\mathfrak{s}^{9}},\quad \mathfrak{d}'=\frac{\mathfrak{p}^{3}\mathfrak{q}^{4}}{\mathfrak{r}^{9}\mathfrak{v}^{5}},\]
we find \(\mathfrak{D}\) by taking each of the six prime divisors that occur in \(\mathfrak{d}\) and \(\mathfrak{d}'\), giving it the smaller of its two exponents, and combining them into a product. This gives
\[\mathfrak{D}=\frac{\mathfrak{p}^{3}}{\mathfrak{q}^{3}\mathfrak{r}^{9}\mathfrak{s}^{9}\mathfrak{v}^{5}};\]
moreover,
\[\mathfrak{d}=\mathfrak{D}(\mathfrak{p}^{4}\mathfrak{r}^{22}\mathfrak{v}^{5}\mathfrak{t}^{2}),\quad \mathfrak{d}'=\mathfrak{D}(\mathfrak{q}^{7}\mathfrak{s}^{9}),\]
and we see that the two integral divisors
\[\mathfrak{g}=\mathfrak{p}^{4}\mathfrak{r}^{22}\mathfrak{v}^{5}\mathfrak{t}^{2},\quad \mathfrak{g}'=\mathfrak{q}^{7}\mathfrak{s}^{9}\]
are indeed coprime.

In the same way we can also define the greatest common divisor
\[\mathfrak{D}=(\mathfrak{d}_{1}, \mathfrak{d}_{2}, \cdots \mathfrak{d}_{\nu}) \tag{4}\]
of several divisors and write it down directly in each individual case. If the \(\nu\) divisors \(\mathfrak{d}_{i}\) are all integral, so that all the exponents of their prime divisors \(\mathfrak{p}\), \(\mathfrak{q}\), \(\ldots\) are positive or zero, then \(\mathfrak{D}\) too is an integral divisor, since it contains each prime divisor to the \Sp{minimum} of its exponents in all the divisors \(\mathfrak{d}_{i}\). But if the divisors \(\mathfrak{d}_{i}\) are not all integral, so that even just one of them contains a prime divisor, say \(\mathfrak{p}\), in the negative power \(\mathfrak{p}^{-h}\), then \(\mathfrak{D}\) also has a factor \(\mathfrak{p}^{-\overline{h}}\) whose exponent satisfies \(\overline{h}\geqq h\), that is, \(\mathfrak{D}\) too is a fractional divisor. Thus we have the theorem:

The greatest common divisor of any number of divisors is integral if and only if the same is true of all those divisors.

To each prime divisor \(\mathfrak{p}\) there corresponds a unique real prime \(p\), namely the one that is divisible by \(\mathfrak{p}\). If \(f\) is the degree of \(\mathfrak{p}\), we set
\[\EqKey{en-eq-1109-5}n(\mathfrak{p})=p^{f}. \tag{5}\]
\NFolio{HN08}{177}If \(\pi_{1}\), \(\pi_{2}\), \(\ldots\) \(\pi_{\lambda}\) are conjugate primes of the \(\lambda\) fields belonging to \(\mathfrak{p}\), then \(p^{f}\) equals the power of \(p\) contained in the product \(\pi_{1}\pi_{2}\ldots\pi_{\lambda}\). I will call \(p^{f}\) \Sp{the prime power belonging to the prime divisor \(\mathfrak{p}\)}.

I now extend the notion of norm to composite divisors by stipulating that for any two divisors \(\mathfrak{d}\) and \(\mathfrak{d}'\), whether integral or fractional, we always have
\[n(\mathfrak{d}\cdot\mathfrak{d}')=n(\mathfrak{d})n(\mathfrak{d}'). \tag{5a}\]
Together with the defining equation \Go{en-eq-1109-5}{(5)} for the norm of a prime divisor, this completely defines the norm of any divisor. For a power of a prime divisor we have, to begin with,
\[n(\mathfrak{p}^{h})=(n(\mathfrak{p}))^{h}=p^{fh}, \tag{5b}\]
and for a divisor composed in any way,
\[\EqKey{en-eq-1110-5c}n(\mathfrak{p}^{h}\mathfrak{q}^{k}\cdots\mathfrak{r}^{t})=p^{fh}q^{gk}\cdots r^{lt}, \tag{5c}\]
where \(p^{f}\), \(q^{g}\), \(\cdots\) \(r^{l}\) denote the prime powers belonging to the prime divisors \(\mathfrak{p}\), \(\mathfrak{q}\), \(\cdots\) \(\mathfrak{r}\). This gives the following general definition:

To every algebraic divisor \(\mathfrak{d}\) there belongs a uniquely determined rational number \(n(\mathfrak{d})\), which we get from \(\mathfrak{d}\) by replacing each prime divisor \(\mathfrak{p}\), \(\mathfrak{q}\), \(\ldots\) that occurs in \(\mathfrak{d}\) by its corresponding prime power \(p^{f}\), \(q^{g}\), \(\ldots\).

\noindent It follows that the norm of an integral divisor must be a rational integer. The norm of a fractional divisor \(\mathfrak{d}=\frac{\mathfrak{z}}{\mathfrak{n}}\), on the other hand, can also be integral, for the numerator and denominator of \(\mathfrak{d}\) can contain prime divisors \(\mathfrak{p}_{1}\) and \(\mathfrak{p}_{2}\) belonging to the same real prime \(p\), and the corresponding norms \(p^{f_{1}}\) and \(p^{f_{2}}\) can cancel in whole or in part.

I now apply these results to the numbers \(\beta\) of the field \(K(\alpha)\) and to the particular divisors \(\mathfrak{d}_{\beta}\) that belong to them. From the result found on p. 171 and the following pages we get the important theorem at once:

To each number \(\beta\) there corresponds a unique algebraic divisor equivalent to it. If
\[\beta\sim\mathfrak{d}_{\beta},\quad \beta'\sim\mathfrak{d}_{\beta'}\]
are two arbitrary numbers, then
\[\beta\beta'\sim\mathfrak{d}_{\beta}\mathfrak{d}_{\beta'},\quad \frac{\beta}{\beta'}\sim\frac{\mathfrak{d}_{\beta}}{\mathfrak{d}_{\beta'}}.\]
\NFolio{HN08}{178}In fact, the divisors found on p. 172 in \Go{en-eq-1089-10a}{(10a)} and \Go{en-eq-1090-10b}{(10b)} equivalent to \(\beta\beta'\) and \(\frac{\beta}{\beta'}\) are indeed equal to \(\mathfrak{d}_{\beta}\mathfrak{d}_{\beta'}\) and \(\frac{\mathfrak{d}_{\beta}}{\mathfrak{d}_{\beta'}}\), respectively.

A number is an algebraic integer if and only if the divisor equivalent to it is also integral. Every fraction \(\beta\) is equivalent to a fractional divisor
\[\beta\sim\frac{\mathfrak{z}_{\beta}}{\mathfrak{n}_{\beta}},\]
whose numerator and denominator are coprime integral divisors.

Any two algebraic numbers \(\beta\) and \(\beta'\), whether integral or fractional, always have a greatest common divisor
\[\delta_{(\beta,\beta')}=(\beta,\beta')=(\mathfrak{d}_{\beta},\mathfrak{d}_{\beta'});\]
it is equal to the greatest common divisor of the two corresponding divisors. This greatest common divisor is an integral divisor if and only if \(\beta\) and \(\beta'\) are both algebraic integers.

\noindent For if even one of these numbers is fractional, its divisor contains at least one prime divisor to a negative power, and the same is then true of the greatest common divisor, as was shown at the bottom of p. 176.

In general we will deal only with the greatest common divisor of two or more algebraic \Sp{integers}. Two \Sp{integers} are called \Sp{relatively prime} or \Sp{coprime} if their corresponding divisors are coprime, or, what amounts to the same thing, if they have not a single prime divisor in common.

Of two numbers \(\beta\) and \(\gamma\), the first is said to be divisible by the second if the quotient \(\frac{\beta}{\gamma}\) is an algebraic integer, that is, if \(\mathfrak{d}_{\beta}\) is divisible by \(\mathfrak{d}_{\gamma}\). If, conversely, \(\gamma\) is also divisible by \(\beta\), the two are called equivalent. This is the case if and only if their divisors \(\mathfrak{d}_{\beta}\) and \(\mathfrak{d}_{\gamma}\) are equal. If \(\beta\) and \(\gamma\) are equivalent, then \(\beta=\gamma\varepsilon\), and \(\varepsilon\) is an algebraic unit. We called an algebraic number \(\varepsilon\) a unit if both it and its reciprocal \(\frac{1}{\varepsilon}\) are algebraic integers. This is so if and only if its associated divisor \(\mathfrak{d}_{\varepsilon}\) and the one belonging to \(\frac{1}{\varepsilon}\), namely \(\frac{1}{\mathfrak{d}_{\varepsilon}}\), are integral, that is, if \(\mathfrak{d}_{\varepsilon}\sim 1\).

Thus a number \(\varepsilon\) is a unit if and only if its corresponding divisor satisfies \(\mathfrak{d}_{\varepsilon}\sim 1\).

\NFolio{HN08}{179}Now let \(\beta\) be any algebraic number, and let
\[n(\beta)=(-1)^{n}b_{n}\]
be its norm, so that \(b_{n}\) is the constant term of the equation \(G(y)=0\) belonging to \(\beta\). If \(\mathfrak{d}_{\beta}\) is the divisor equivalent to \(\beta\), and \(n(\mathfrak{d}_{\beta})\) its norm formed by the rule just given, then it follows at once from the proof on p. 168 that
\[n(\beta)=\pm n(\mathfrak{d}_{\beta}),\]
that is, these two norms are equal apart from sign. Indeed, suppose, for example, that three prime divisors \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), \(\mathfrak{p}_{h}\) belong to some real prime \(p\), and that \(\beta\) is exactly divisible by the product
\[\mathfrak{p}_{f}^{\varrho}\mathfrak{p}_{g}^{\sigma}\mathfrak{p}_{h}^{\tau}.\]
Then by the proof given in the place cited, \(n(\beta)=\beta_{1}\beta_{2}\cdots\beta_{n}\) is exactly divisible by
\[p^{f_{0}\varrho+g_{0}\sigma+h_{0}\tau},\]
where \(p^{f_{0}}\), \(p^{g_{0}}\), \(p^{h_{0}}\) are the prime powers belonging to the divisors \(\mathfrak{p}_{f}\), \(\mathfrak{p}_{g}\), \(\mathfrak{p}_{h}\). But by the rule \Go{en-eq-1110-5c}{(5c)} given in the middle of p. 177, \(n(\mathfrak{d}_{\beta})\) contains exactly the same power of \(p\), and since the same is true for each real prime, our assertion is completely proved. In particular, this also gives the theorem already proved in a different way on p. 102, that the norm of an algebraic unit is always equal to \(\pm 1\), since the divisor belonging to a unit is equal to one.

\selectlanguage{english}\frenchspacing
\UnitStart{B8}{CHAPTER 8}{The domain of a prime divisor}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~180--213}
\PaperTitle{\NFolio{HN08}{180}Chapter Eight.\NL Investigation of the Algebraic Numbers of a Field for the Domain of a Prime Divisor.}
\Head{\SecKey{B8-s1}\HeadMark{B8-h1122}{§ 1. The Equivalent Fundamental Systems and the Equivalent Primes for the Domain of p}§ 1. The Equivalent Fundamental Systems and the Equivalent Primes for the Domain of \(\mathfrak{p}\).}
The most general problem to which all questions of divisibility can be reduced may be stated as follows:

We are to find a complete system of all algebraic numbers of a field \(K(\alpha)\) that are divisible by a given divisor \(\mathfrak{d}\).

\noindent We will easily show that this general problem can be reduced to the simple case where \(\mathfrak{d}=\mathfrak{p}^{\alpha}\) is a power of a prime divisor. This particular question is very easy to settle once we know more about the general behavior of the numbers of the field for the domain of this prime divisor.

I therefore turn first to this investigation, and will now show that the algebraic \(p\)-adic numbers have exactly the same simple properties for the domain of a prime divisor \(\mathfrak{p}\) as the rational \(p\)-adic numbers do with respect to the real prime \(p\).

So let \(\mathfrak{p}\) be an arbitrary prime divisor of the field \(K(\alpha)\) belonging to the real prime \(p\), let \(e\) be its order and \(f\) its degree, so that
\[n(\mathfrak{p})=p^{f}, \tag{1}\]
and finally let us again set
\[ef=\lambda. \tag{2}\]
I now study all rational functions
\[\beta=\varphi(\alpha) \tag{3}\]
\NFolio{HN08}{181}of the algebraic number \(\alpha\) of order \(n\) with arbitrary rational \(p\)-adic coefficients. In this larger domain the numbers of the field \(K(\alpha)\), that is, the functions of \(\alpha\) with ordinary integers or rational fractions as coefficients, form a subdomain; for these are equal, for the domain of \(p\), to all and only the functions \(\beta=\varphi(\alpha)\) whose coefficients are all \Sp{periodic} \(p\)-adic numbers. So all the results we derive here also hold for the numbers of \(K(\alpha)\), and we will then apply them to those numbers.

Now there belong to the divisor \(\mathfrak{p}\) precisely \(ef=\lambda\) conjugate \(p\)-adic algebraic numbers
\[\EqKey{en-eq-1128-4}\beta_{1}, \beta_{2}, \ldots \beta_{\lambda}, \tag{4}\]
which form a cycle of conjugate roots of the equation of degree \(n\)
\[G(y)=0\quad (\mathfrak{p})\]
that the number \(\beta\) satisfies for the domain of \(\mathfrak{p}\). Let \(\beta\) be one of these \(\lambda\) algebraic numbers \Go{en-eq-1128-4}{(4)}. It can then be represented as follows:
\[\beta=\varepsilon^{(0)}+\varepsilon^{(1)}\pi+\varepsilon^{(2)}\pi^{2}+\cdots\quad (\mathfrak{p}), \tag{5}\]
where the coefficients are uniquely determined numbers from a complete residue system
\[\EqKey{en-eq-1128-6}\overset{(0)}{\varepsilon}, \overset{(1)}{\varepsilon}, \overset{(2)}{\varepsilon}, \ldots \overset{(\sigma-1)}{\varepsilon}\quad (\sigma=p^{f}) \tag{6}\]
for the prime divisor \(\mathfrak{p}\), and where
\[\EqKey{en-eq-1128-6a}\pi\sim p^{\frac{1}{e}} \tag{6a}\]
is any prime for the domain of \(\mathfrak{p}\), that is, a number divisible once and only once by the prime divisor \(\mathfrak{p}\).

There is now a great deal of freedom in choosing the \(\sigma\) numbers of the complete residue system \Go{en-eq-1128-6}{(6)}. For if
\[\EqKey{en-eq-1129-6b}\overset{(0)}{\eta}, \overset{(1)}{\eta}, \overset{(2)}{\eta}, \ldots \overset{(\sigma-1)}{\eta} \tag{6b}\]
is any other complete residue system for the field \(K(\alpha)\) with respect to the prime divisor \(\mathfrak{p}\), and for simplicity we arrange its elements at the outset so that in general
\[\overset{(i)}{\eta}\equiv\overset{(i)}{\varepsilon} \Mod{\mathfrak{p}}\quad (i=0,1,\cdots\sigma-1), \tag{7}\]
then every number \(\beta\) can also be expanded in powers of \(\pi\), but in such a way that in the representation
\[\EqKey{en-eq-1129-8}\beta=\eta^{(0)}+\eta^{(1)}\pi+\eta^{(2)}\pi^{2}+\cdots\quad (\mathfrak{p}) \tag{8}\]
\NFolio{HN08}{182}of \(\beta\) the coefficients \(\eta^{(i)}\) are now uniquely determined numbers from the system \Go{en-eq-1129-6b}{(6b)}. For every integer in our domain, considered modulo \(\mathfrak{p}\), is congruent to one and only one number in the list \Go{en-eq-1129-6b}{(6b)}; so if \(\beta\) is an algebraic integer, we can now set up, as on p. 145 (3b), a system of equations
\[\begin{aligned}\beta&=\eta^{(0)}+\pi\beta^{(1)},\\ \beta^{(1)}&=\eta^{(1)}+\pi\beta^{(2)},\\ \vdots\end{aligned},\]
from which the expansion \Go{en-eq-1129-8}{(8)} of \(\beta\) follows in just the same way as in the place cited. The same applies if \(\beta\) is of negative order with respect to \(\mathfrak{p}\).

I will now use this freedom in choosing systems of residues to make the expansions of algebraic numbers for the domain of \(p\) as simple as possible. Even for the rational \(p\)-adic numbers
\[A=a_{0}+a_{1}p+a_{2}p^{2}+\cdots=a_{0},a_{1}a_{2}\cdots\quad (p),\]
where the digits \(a_{i}\) are numbers of the complete residue system
\[\EqKey{en-eq-1130-9}0, 1, 2, \cdots p-1 \tag{9}\]
for the modulus \(p\), this is by no means always the most suitable system. For many investigations, especially those concerning the theory of quadratic residues and the law of reciprocity, it is simpler, for example, to choose the following system rather than the one above:
\[-\frac{p-1}{2}, \cdots -1, 0, +1, \cdots +\frac{p-1}{2}. \tag{9a}\]
In many cases the system
\[\EqKey{en-eq-1130-9b}0, 1, \omega, \omega^{2}, \ldots \omega^{p-2} \tag{9b}\]
turns out to be much more suitable still. Here \(\omega\) is a primitive \((p-1)\)th root of unity, that is, a primitive root of the equation
\[x^{p-1}-1=0\quad (p),\]
and is of course a particular rational \(p\)-adic number; for in \Go{en-B8-s6}{§ 6} of Chapter Four we proved that these numbers too, considered modulo \(p\), are congruent to the numbers \Go{en-eq-1130-9}{(9)}, apart from their order, and so also form a complete residue system modulo \(p\). We thus have the theorem:

Every rational \(p\)-adic number can be represented in exactly one way in the form \NFolio{HN08}{183}\[A=\omega^{(r)}p^{r}+\omega^{(r+1)}p^{r+1}+\cdots,\]
in which the coefficients \(\omega^{(k)}\) are either \((p-1)\)th roots of unity or zero, and so are uniquely determined numbers from the list \Go{en-eq-1130-9b}{(9b)} of all the roots of the equation
\[x^{p}-x=0\quad (p). \tag{10}\]
All the theorems of the elementary theory of numbers are simple consequences of precisely this representation of numbers for the domain of \(p\). I will show that this expansion generalizes directly to the representation of algebraic numbers for the domain of an arbitrary prime divisor \(\mathfrak{p}\), and that this leads to a wonderfully simple derivation of the arithmetic properties of all algebraic numbers.

Besides choosing a suitable system of residues \Go{en-eq-1128-6}{(6)} for the modulus \(\mathfrak{p}\), we can also simplify the representation of the numbers \(\beta\) considerably by our choice of the expansion number \(\pi\) in \Go{en-eq-1128-6a}{(6a)}. In fact, the only restriction on this number \(\pi\) is that it be a prime for the domain of \(\mathfrak{p}\); so any other number
\[\EqKey{en-eq-1132-11}\pi'=\varepsilon^{(1)}\pi+\varepsilon^{(2)}\pi^{2}+\cdots \tag{11}\]
in which only \(\varepsilon^{(1)}\) need be a unit can be chosen in place of \(\pi\) as the expansion number. I will use this fact in what follows to find for \(\pi\) the simplest of all these equivalent primes \Go{en-eq-1132-11}{(11)}.

\Head{\SecKey{B8-s2}\HeadMark{B8-h1133}{§ 2. The Fundamental Systems Modulo p}§ 2. The Fundamental Systems Modulo \(\mathfrak{p}\).}
I will first show how, in the domain of all the algebraic \(p\)-adic numbers of the field \(K(p,\alpha)\), one can find a complete residue system modulo \(\mathfrak{p}\) as simple as the system \((0,\penalty300  1,\penalty300  \omega,\penalty300  \omega^{2},\penalty300  \ldots \omega^{p-2})\) of the \((p-1)\)th roots of unity is for the domain of the rational \(p\)-adic numbers and the prime number \(p\).

To this end I first derive a property common to all the units of \(K(p,\alpha)\) modulo \(\mathfrak{p}\), which is a direct generalization of the so-called \Sp{Fermat's little theorem} for rational integers. Let
\[\EqKey{en-eq-1135-1}\overset{(1)}{\varepsilon}, \overset{(2)}{\varepsilon}, \ldots \overset{(\sigma-1)}{\varepsilon}\quad (\sigma=p^{f}) \tag{1}\]
again be a complete system of incongruent units of \(K(p,\alpha)\) modulo \(\mathfrak{p}\), and let \(\varepsilon\) be any unit of the same domain. Then the \(\sigma-1\) products \NFolio{HN08}{184}\[\EqKey{en-eq-1135-1a}\varepsilon\overset{(1)}{\varepsilon}, \varepsilon\overset{(2)}{\varepsilon}, \ldots \varepsilon\overset{(\sigma-1)}{\varepsilon} \tag{1a}\]
likewise form a complete system of incongruent units modulo \(\mathfrak{p}\): first, these \(\sigma-1\) numbers are all units, and second, no two of them can be congruent, since from the first congruence below the second would follow:
\[\varepsilon\overset{(i)}{\varepsilon}\equiv\varepsilon\overset{(k)}{\varepsilon} \ModB{\mon{\mathfrak{p}}},\quad \overset{(i)}{\varepsilon}\equiv\overset{(k)}{\varepsilon} \ModB{\mon{\mathfrak{p}}},\]
contrary to our assumption about the system \Go{en-eq-1135-1}{(1)}. Thus, since the units in the two rows \Go{en-eq-1135-1}{(1)} and \Go{en-eq-1135-1a}{(1a)} are congruent modulo \(\mathfrak{p}\) apart from their order, the product of the units in \Go{en-eq-1135-1a}{(1a)} must be congruent to that of the units in \Go{en-eq-1135-1}{(1)}. Dividing the congruence
\[\varepsilon^{\sigma-1}\left(\overset{(1)}{\varepsilon}\overset{(2)}{\varepsilon}\ldots\overset{(\sigma-1)}{\varepsilon}\right)\equiv\left(\overset{(1)}{\varepsilon}\overset{(2)}{\varepsilon}\ldots\overset{(\sigma-1)}{\varepsilon}\right) \ModB{\mon{\mathfrak{p}}}\]
by \(\left(\overset{(1)}{\varepsilon}\ldots\overset{(\sigma-1)}{\varepsilon}\right)\) then establishes the following theorem:

Every unit of the domain \(K(p,\alpha)\) modulo \(\mathfrak{p}\) satisfies the congruence
\[\varepsilon^{p^{f}-1}\equiv 1 \ModB{\mon{\mathfrak{p}}}. \tag{2}\]
Thus the congruence
\[\EqKey{en-eq-1136-2a}x^{p^{f}-1}-1\equiv 0 \ModB{\mon{\mathfrak{p}}} \tag{2a}\]
has in the domain \(K(p,\alpha)\) exactly as many roots incongruent modulo \(\mathfrak{p}\) as its degree indicates, namely all the \(\sigma-1=p^{f}-1\) units \Go{en-eq-1135-1}{(1)} of this domain that are incongruent modulo \(\mathfrak{p}\).

\noindent Like the congruence \Go{en-eq-1136-2a}{(2a)}, the congruence
\[\EqKey{en-eq-1137-2b}H_{f}(x)=x^{p^{f}}-x\equiv 0 \ModB{\mon{\mathfrak{p}}}, \tag{2b}\]
whose left-hand side is obtained from that of \Go{en-eq-1136-2a}{(2a)} by multiplication by \(x\), has exactly \(p^{f}\) incongruent solutions, namely all the numbers
\[\overset{(0)}{\varepsilon}, \overset{(1)}{\varepsilon}, \ldots \overset{(\sigma-1)}{\varepsilon}\]
of a complete residue system modulo \(\mathfrak{p}\). For the only number added to the units \Go{en-eq-1135-1}{(1)} is \(\overset{(0)}{\varepsilon}\equiv 0 \ModB{\mon{\mathfrak{p}}}\), which obviously satisfies the congruence \Go{en-eq-1137-2b}{(2b)} as well. Since we thus have
\[H_{f}(x)=H_{f}\left(\overset{(i)}{\varepsilon}\right)+\left(x-\overset{(i)}{\varepsilon}\right)\overline{H}_{i}(x)\equiv\left(x-\overset{(i)}{\varepsilon}\right)\overline{H}_{i}(x) \Mod{\mathfrak{p}},\]
the function \(H_{f}(x)\), considered modulo \(\mathfrak{p}\), contains each of the \(\sigma\) incongruent linear factors \(\left(x-\overset{(i)}{\varepsilon}\right)\). We therefore have the theorem:

\NFolio{HN08}{185}If \(\left(\overset{(0)}{\varepsilon}, \overset{(1)}{\varepsilon}, \overset{(2)}{\varepsilon}, \ldots \overset{(\sigma-1)}{\varepsilon}\right)\) is any complete residue system for the field \(K(\alpha)\) and the prime divisor \(\mathfrak{p}\), then for variable \(x\) we have the decomposition modulo \(\mathfrak{p}\):
\[H_{f}(x)=x^{p^{f}}-x\equiv\left(x-\overset{(0)}{\varepsilon}\right)\left(x-\overset{(1)}{\varepsilon}\right)\cdots\left(x-\overset{(\sigma-1)}{\varepsilon}\right) \ModB{\mon{\mathfrak{p}}}. \tag{2c}\]
From this theorem I now draw a consequence that is far more important than the theorem itself and gives us at once the simplest complete residue system modulo \(\mathfrak{p}\). We have the following theorem:

The \Sp{equation}
\[\EqKey{en-eq-1139-3}H_{f}(x)=x^{p^{f}}-x=0\quad (\mathfrak{p}) \tag{3}\]
always has \(p^{f}\) distinct roots
\[\EqKey{en-eq-1139-3a}\overset{(0)}{\eta}, \overset{(1)}{\eta}, \ldots \overset{(\sigma-1)}{\eta}\quad (\sigma=p^{f}) \tag{3a}\]
among the algebraic \(p\)-adic numbers of \(K(\alpha)\), that is, we have the identity
\[x^{p^{f}}-x=\left(x-\overset{(0)}{\eta}\right)\left(x-\overset{(1)}{\eta}\right)\cdots\left(x-\overset{(\sigma-1)}{\eta}\right)\quad (\mathfrak{p});\]
these numbers \(\left(\overset{(0)}{\eta}, \overset{(1)}{\eta}, \ldots \overset{(\sigma-1)}{\eta}\right)\), considered modulo \(\mathfrak{p}\), likewise form a complete residue system for the field \(K(p,\alpha)\), and indeed the simplest one.

\noindent To prove this theorem I show that, for each number \(\varepsilon=\overset{(i)}{\varepsilon}\) of the complete residue system \(\left(\overset{(0)}{\varepsilon}, \ldots \overset{(\sigma-1)}{\varepsilon}\right)\), one can find an \(\eta=\overset{(i)}{\eta}\) congruent to it modulo \(\mathfrak{p}\), that is, a number
\[\EqKey{en-eq-1140-4}\eta=\varepsilon+\varepsilon'\pi+\varepsilon''\pi^{2}+\cdots \tag{4}\]
of our domain that satisfies the algebraic \Sp{equation} \Go{en-eq-1139-3}{(3)}. In fact, \(\varepsilon\) is a root of the congruence
\[H_{f}(x)\equiv 0 \ModB{\mon{\mathfrak{p}}},\]
that is, \(H_{f}(\varepsilon)\) is divisible at least by \(\mathfrak{p}\). On the other hand,
\[H_{f}'(x)=p^{f}x^{p^{f}-1}-1\equiv -1 \ModB{\mon{\mathfrak{p}}},\]
so \(H_{f}'(\varepsilon)\) is certainly not divisible by \(\mathfrak{p}\). Thus the quotient
\[\frac{H_{f}(\varepsilon)}{(H_{f}'(\varepsilon))^{2}}\]
\NFolio{HN08}{186}is of at least the first order, and in any case of positive order modulo \(\mathfrak{p}\). By the theorem proved on p. 71, \Go{en-eq-1139-3}{(3)}, we can therefore indeed find in the domain \(K(p,\alpha)\) a number \(\eta=\overset{(i)}{\eta}\) of the form \Go{en-eq-1140-4}{(4)} that satisfies the \Sp{equation} \Go{en-eq-1139-3}{(3)} and is congruent to \(\varepsilon=\overset{(i)}{\varepsilon}\) modulo \(\mathfrak{p}\); and since the same holds for each of the \(p^{f}\) numbers \(\overset{(i)}{\varepsilon}\), our assertion is fully proved.

Since
\[x^{p^{f}}-x=x(x^{p^{f}-1}-1),\]
one of the roots \(\overset{(i)}{\eta}\) of \Go{en-eq-1139-3}{(3)} is zero; we will take \(\overset{(0)}{\eta}=0\). Then the remaining numbers \(\left(\overset{(1)}{\eta}, \overset{(2)}{\eta}, \ldots \overset{(\sigma-1)}{\eta}\right)\) of our complete residue system modulo \(\mathfrak{p}\) are all the roots of the pure equation
\[x^{p^{f}-1}=1\quad (\mathfrak{p});\]
they are therefore all the \((p^{f}-1)\)th roots of unity for the domain of \(p\).

This result seems to me remarkable enough to dwell on for a moment. For it shows that, whatever the nature of the field \(K(\alpha)\) under investigation and whichever real prime number \(p\) is chosen, the coefficients \(\eta^{(i)}\) of all the algebraic \(p\)-adic numbers of this field
\[\beta=\eta^{(r)}\pi^{r}+\eta^{(r+1)}\pi^{r+1}+\cdots\quad (\mathfrak{p}) \tag{5}\]
can always be chosen as roots of unity if they are not zero, and that their degree \((p^{f}-1)\) depends solely on the \Sp{degree} \(f\) of the prime divisor \(\mathfrak{p}\) in question. Thus these roots of unity are the only new irrationalities that need to be adjoined to the domain of the \(p\)-adic numbers to get the coefficients of all algebraic \(p\)-adic numbers whatsoever.\Fn{If the same prime number \(p\) has a prime divisor of the same degree \(f\) for another field \(K(\gamma)\), then equation \Go{en-eq-1139-3}{(3)} likewise has \(\sigma=p^{f}\) roots \(\left(\overset{(0)}{\zeta}, \overset{(1)}{\zeta}, \ldots \overset{(\sigma-1)}{\zeta}\right)\) in the domain \(K(p,\gamma)\), which, apart from their order, are \Sp{equal} to the numbers \Go{en-eq-1139-3a}{(3a)} for the domain of \(p\).} For this reason the very simple properties of these algebraic numbers \(\eta\) that we are about to introduce will be examined more closely in the next section.

\Head{\SecKey{B8-s3}\HeadMark{B8-h1143}{§ 3. The Properties of the Roots of the General Equation x\textasciicircum{}(p\textasciicircum{}f − 1) = 1}§ 3. The Properties of the Roots of the General Equation \(x^{p^{f}-1}=1\).}
Let \(\eta\) be one of the \((p^{f}-1)\) roots of the equation
\[\EqKey{en-eq-1144-1}x^{\sigma-1}=x^{p^{f}-1}=1\quad (p). \tag{1}\]
\NFolio{HN08}{187}Then, just as on p. 81, \Go{en-eq-1147-3}{(3)}, it follows that all the powers \((1,\penalty300  \eta,\penalty300  \eta^{2},\penalty300  \ldots)\) also satisfy that equation, because in general
\[(\eta^{k})^{\sigma-1}=(\eta^{\sigma-1})^{k}=1\quad (p).\]
And since equation \Go{en-eq-1144-1}{(1)} has only \((\sigma-1)\) roots in all, it follows, just as in the place cited, that there is a smallest exponent \(d\) for which
\[\eta^{d}=1\quad (p) \tag{1a}\]
and that the first \(d\) powers of \(\eta\),
\[\EqKey{en-eq-1144-1b}1, \eta, \eta^{2}, \ldots \eta^{d-1}, \tag{1b}\]
are distinct roots of equation \Go{en-eq-1144-1}{(1)}. I say again that the root \(\eta\) \Sp{belongs} to this exponent \(d\) if \(\eta^{d}\) is the lowest power of \(\eta\) equal to one. We then see that a power \(\eta^{k}\) of \(\eta\) is equal to one if and only if \(k\) is a multiple of \(d\). But since by \Go{en-eq-1144-1}{(1)} we have \(\eta^{\sigma-1}=1\) for every root \(\eta\), the exponent \(\sigma-1=p^{f}-1\) must be divisible by every exponent \(d\) to which a root \(\eta\) belongs. We thus have the theorem:

Each of the \((p^{f}-1)\) units \(\overset{(1)}{\eta}\), \(\overset{(2)}{\eta}\), \(\ldots\) \(\overset{(\sigma-1)}{\eta}\) belongs to an exponent \(d\) that is a divisor of \((p^{f}-1)\) or is equal to \((p^{f}-1)\) itself.

Now, for each divisor \(d\) of \((p^{f}-1)\), let \(\psi(d)\) be the number of roots \(\eta\) that belong to precisely this exponent \(d\), so that we would set \(\psi(d)=0\) if not a single root \(\eta\) happened to belong to the exponent \(d\). Since each of these \((p^{f}-1)\) roots must belong to one and only one divisor \(d\) of \((p^{f}-1)\), it follows at once that the sum over all divisors \(d\) of \(p^{f}-1\) is
\[\sum_{(d)}\psi(d)=p^{f}-1. \tag{2}\]

Now let \(d\) be any divisor of \((p^{f}-1)\), and suppose there is at least one root \(\eta\) that belongs to precisely this exponent \(d\). Then \(\eta^{d}=1\), that is, \(\eta\) is a root of the equation
\[\EqKey{en-eq-1147-3}x^{d}-1=0\quad (p); \tag{3}\]
but the \(d\) powers
\[\EqKey{en-eq-1147-3a}1, \eta, \eta^{2}, \ldots \eta^{d-1}, \tag{3a}\]
which by \Go{en-eq-1144-1b}{(1b)} are all distinct, also satisfy the same equation, since for every power \(\eta^{k}\) we obviously have \((\eta^{k})^{d}=(\eta^{d})^{k}=1\). \NFolio{HN08}{188}Since equation \Go{en-eq-1147-3}{(3)}, of degree \(d\), cannot have more than \(d\) roots, there is no other root of \Go{en-eq-1144-1}{(1)} whose \(d\)th power is equal to one. Thus we find the number \(\psi(d)\) of all the \((p^{f}-1)\)th roots of unity belonging to the exponent \(d\) by finding how many of the powers \(\eta^{k}\) in \Go{en-eq-1147-3a}{(3a)} belong to the exponent \(d\), that is, for how many there is no lower power satisfying
\[(\eta^{k})^{d'}=\eta^{kd'}=1\quad (p)\quad (d'<d).\]
But if \(\eta^{kd'}=1\) for a given exponent \(k\), the exponent \(kd'\) must be divisible by \(d\). Now the smallest number \(d'\) for which
\[kd'\equiv 0 \ModB{\mon{d}}\]
is, as we know, equal to
\[\frac{d}{(k,d)},\]
where \((k,d)\) denotes the greatest common divisor of \(k\) and \(d\). We see, then, that the powers \(\eta^{k}\) of \(\eta\) that belong to the exponent \(d\) itself are all and only the \(\varphi(d)\) powers for which \((k,d)=1\), that is, for which the exponent \(k\) is coprime to \(d\). So if there is at least one root of unity \(\eta\) belonging to the exponent \(d\), there are exactly \(\varphi(d)\) roots of unity in all with the same property. The number \(\psi(d)\) of all the roots of unity belonging to a given divisor \(d\) of \((p^{f}-1)\) as exponent is therefore always either \(\varphi(d)\) or zero.

Now this second possibility cannot occur for any divisor. For, as we know, the same equation
\[\sum_{(d)}\varphi(d)=p^{f}-1\]
holds for the arithmetic function \(\varphi(d)\) as for the numbers \(\psi(d)\), so we cannot have \(\psi(d)=0\) for a single one of them, since otherwise at least one other number would have to satisfy \(\psi(d')>\varphi(d')\). This gives the important theorem:

There are exactly \(\varphi(d)\) roots of unity that belong to a given divisor \(d\) of \((p^{f}-1)\) as exponent. Since \(\varphi(d)\) is always at least one, for every divisor \(d\) there is at least one root of unity belonging to the exponent \(d\).

Of particular importance are the so-called \Sp{primitive \((p^{f}-1)\)th roots of unity}, namely those that belong to the exponent \((p^{f}-1)\) itself. I will also call these primitive roots of unity \Sp{primitive units modulo \(\mathfrak{p}\) of the domain \(K(p,\alpha)\)}. Whatever the value of \(f\), such primitive roots always exist. \NFolio{HN08}{189}If \(\eta\) is in particular a primitive \((p^{f}-1)\)th root of unity, then the \((p^{f}-1)\) powers
\[1, \eta, \eta^{2}, \ldots \eta^{p^{f}-2} \tag{4}\]
are distinct roots of equation \Go{en-eq-1144-1}{(1)}, and since that equation can have only \((p^{f}-1)\) roots, all its roots can be written as powers of \(\eta\). We therefore have the theorem:

If \(\eta\) is one of the \(\varphi(p^{f}-1)\) primitive \((p^{f}-1)\)th roots of unity, then every other \((p^{f}-1)\)th root of unity can be written as a power of \(\eta\), and for the function \(H_{f}(x)=x^{p^{f}}-x\) we have the following identity decomposing it into its linear factors:
\[H_{f}(x)=x^{p^{f}}-x=x(x-1)(x-\eta)(x-\eta^{2})\cdots(x-\eta^{p^{f}-2}).\quad (p).\]
Thus in the representation
\[\EqKey{en-eq-1151-5}\beta=\eta^{(r)}\pi^{r}+\eta^{(r+1)}\pi^{r+1}+\cdots\quad (\mathfrak{p}) \tag{5}\]
given on p. 186, \Go{en-eq-1151-5}{(5)}, of the algebraic numbers of \(K(\alpha)\) for the domain of \(\mathfrak{p}\), all the coefficients \(\eta^{(k)}\) are either zero or powers of \(\eta\). We therefore have, finally, the theorem:

Every algebraic number \(\beta\) of the domain \(K(\alpha)\) can be represented in just one way in the form \Go{en-eq-1151-5}{(5)} for the domain of any prime divisor \(\mathfrak{p}\), and the coefficients \(\eta^{(k)}\) that occur here are either zero or powers of a primitive \((p^{f}-1)\)th root of unity if \(\mathfrak{p}\) is of degree \(f\).

\noindent For this reason the field \(K(\eta)\) of the primitive \((p^{f}-1)\)th roots of unity will be called \Sp{the coefficient field belonging to the prime divisor \(\mathfrak{p}\)}; it is completely determined by the degree \(f\) of \(\mathfrak{p}\) and the corresponding prime number \(p\) alone.

\Head{\SecKey{B8-s4}\HeadMark{B8-h1154}{§ 4. The Equations for the (p\textasciicircum{}f − 1)th Roots of Unity That Are Irreducible Within K(p)}§ 4. The Equations for the \((p^{f}-1)\)th Roots of Unity That Are Irreducible Within \(K(p)\).}
Like every other number of the domain \(K(p,\alpha)\), the primitive unit \(\eta\) of the coefficient field satisfies an equation of degree \(\lambda=ef\) with rational \(p\)-adic coefficients, whose left-hand side is either itself irreducible or a power of an irreducible function of the same kind. I will now show that this unit \(\eta\), together with the \(f\) powers
\[\eta, \eta^{p}, \eta^{p^{2}}, \ldots \eta^{p^{f-1}}, \tag{1}\]
satisfies an irreducible equation of degree \(f\),
\[g(x)=(x-\eta)(x-\eta^{p})\cdots(x-\eta^{p^{f-1}})=0\quad (\mathfrak{p}), \tag{2}\]
with rational \(p\)-adic coefficients.

\NFolio{HN08}{190}For the proof I take the function \(H_{f}(x)\) that determines the field \(K(\eta)\) and think of it as decomposed into its irreducible \(p\)-adic factors; let
\[\EqKey{en-eq-1156-3}H_{f}(x)=x^{p^{f}}-x=g(x)g_{1}(x)\cdots g_{\nu-1}(x)\quad (p) \tag{3}\]
be this decomposition. Since \(D(H_{f}(x))\) is not divisible by \(p\), the zeroth approximate values
\[\EqKey{en-eq-1156-3a}g^{(0)}(x), g_{1}^{(0)}(x), \cdots g_{\nu-1}^{(0)}(x) \tag{3a}\]
of these functions, considered modulo \(p\), are likewise irreducible and all distinct (cf. p. 84\Fn{Finally, by passing from \Go{en-eq-1156-3}{(3)} to the discriminants, we see that the discriminants of all \(\nu\) equations \(g_{i}(x)=0\) do not contain \(p\) either, so that in the coefficient field \(K(\eta)\), \(p\) itself is a prime number (see p. 152, middle).}). Now let \(\eta^{k}\) be a particular root of the equation \(H_{f}(x)=0\). It follows from the decomposition \Go{en-eq-1156-3}{(3)} that \(\eta^{k}\) must also satisfy one and only one of the equations \(g_{i}(x)=0\). If, say,
\[g(\eta^{k})=0\quad (\mathfrak{p}), \tag{4}\]
then by passing to the zeroth approximate value we see that we must also have
\[\EqKey{en-eq-1156-4a}g^{(0)}(\eta^{k})\equiv 0 \ModB{\mon{\mathfrak{p}}}. \tag{4a}\]
But since the discriminant \(D(g(x))\) is not divisible by \(p\), conversely it also follows from \Go{en-eq-1156-4a}{(4a)} that \(\eta^{k}\) satisfies the equation \(g(x)=0\). For by what was shown at the bottom of p. 155 for \(\delta=0\), this congruence implies that the equation \(g(x)=0\) must have a root congruent to \(\eta^{k}\) modulo \(\mathfrak{p}\). But since this equation has only roots \(\eta^{l}\), and since these are all incongruent modulo \(\mathfrak{p}\), the equation \(g(x)=0\) does indeed have a particular one of the powers \(\eta^{k}\) as a root if and only if \(g^{(0)}(\eta^{k})\), or, what amounts to the same thing, \(g(\eta^{k})\) itself, is divisible by so much as the first power of \(\mathfrak{p}\).

It is now very easy to find the roots of unity that are conjugate to any unit \(\eta_{0}\) for the domain of \(\mathfrak{p}\). Let
\[\EqKey{en-eq-1157-5}g(x)=0 \tag{5}\]
be the irreducible equation of which \(\eta_{0}\) is a root. If we then raise the congruence
\[\EqKey{en-eq-1157-5a}g^{(0)}(\eta_{0})\equiv 0 \ModB{\mon{\mathfrak{p}}}, \tag{5a}\]
which follows from \(g(\eta_{0})=0\), successively to the \(p\)th, \((p^{2})\)th, \(\ldots\) powers and take account of the theorem proved on p. 78, \Go{en-eq-1156-4a}{(4a)}, we get the congruences
\[g^{(0)}(\eta_{0}^{p})\equiv g^{(0)}(\eta_{0}^{p^{2}})\equiv\cdots\equiv g^{(0)}(\eta_{0}^{p^{f-1}})\equiv 0 \ModB{\mon{\mathfrak{p}}}; \tag{5b}\]
the next congruence again coincides with the first, \Go{en-eq-1157-5a}{(5a)}, because \(\eta_{0}^{p^{f}}=\eta_{0}\).

\NFolio{HN08}{191}Thus if \(\eta_{0}\) is a root of one of the irreducible equations \(g(x)=0\), this equation also has the roots \((\eta_{0}, \eta_{0}^{p}, \eta_{0}^{p^{2}}\ldots)\), and since it cannot have multiple roots, all those of the above roots of unity that are distinct from one another are \Sp{simple} roots of this equation.

Now let \(\eta_{0}^{p^{k}}\) be the first root of unity in the sequence
\[\EqKey{en-eq-1159-6}\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{k}}, \ldots \eta_{0}^{p^{k+f_{0}}}, \ldots \tag{6}\]
that is equal to a later one, \(\eta_{0}^{p^{k+f_{0}}}\). If we then raise both sides of the equation
\[\eta_{0}^{p^{k}}=\eta_{0}^{p^{k+f_{0}}}\quad (\mathfrak{p})\]
to the \((p^{f-k})\)th power and note that \(\eta_{0}^{p^{f}}=\eta_{0}\), we get
\[\eta_{0}=\eta_{0}^{p^{f_{0}}}\quad (\mathfrak{p}), \tag{6a}\]
that is, in the sequence \Go{en-eq-1159-6}{(6)} above, only the first \(f_{0}\) powers are distinct, while
\[\eta_{0}^{p^{f_{0}}}=\eta_{0},\quad \eta_{0}^{p^{f_{0}+1}}=\eta_{0}^{p}, \cdots \eta_{0}^{p^{f_{0}+l}}=\eta_{0}^{p^{l}}, \cdots. \tag{6b}\]
Thus in the unending sequence \Go{en-eq-1159-6}{(6)} the elements
\[\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{f_{0}-1}} \tag{6c}\]
recur over and over in the same order, and these are all distinct. It follows that a power \(\eta_{0}^{p^{\overline{f}}}\) is equal to \(\eta_{0}\) if and only if the exponent \(\overline{f}\) is divisible by \(f_{0}\). Now since \(\eta_{0}^{p^{f}}=\eta_{0}\) for every \(\eta_{0}\), that smallest exponent \(f_{0}\) must always be a divisor of \(f\).

Following a term due to Mr. P. \Sp{Bachmann}, I will say that a root of unity \(\eta_{0}\) \Sp{fits} the exponent \(f_{0}\) if \(f_{0}\) is the smallest exponent for which \(\eta_{0}^{p^{f_{0}}}=\eta_{0}\). We then have the theorem:

Every root of unity \(\eta_{0}\) fits an exponent \(f_{0}\) that is a divisor of \(f\). If
\[\EqKey{en-eq-1161-7}g_{0}(x)=0 \tag{7}\]
is the irreducible equation with rational \(p\)-adic coefficients that \(\eta_{0}\) satisfies, then the same equation also has the conjugate roots
\[\eta_{0}, \eta_{0}^{p}, \eta_{0}^{p^{2}}, \ldots \eta_{0}^{p^{f_{0}-1}}, \tag{7a}\]
so its left-hand side is divisible by the product
\[\EqKey{en-eq-1161-7b}\overline{g}(x)=(x-\eta_{0})(x-\eta_{0}^{p})\cdots(x-\eta_{0}^{p^{f_{0}-1}})=x^{f_{0}}+S_{f_{0}-1}x^{f_{0}-1}+\cdots+S_{0}. \tag{7b}\]
\NFolio{HN08}{192}But we can go further and prove that we must have \(g(x)=\overline{g}(x)\), that is, that the irreducible equation \Go{en-eq-1161-7}{(7)} has just the one cycle of roots \((\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{f_{0}-1}})\). For if we consider the expanded product \(\overline{g}(x)\) in \Go{en-eq-1161-7b}{(7b)} only modulo \(\mathfrak{p}\), and note that each of the coefficients \(S_{i}\) of \(x^{i}\) that occur here is a symmetric function of the \(f_{0}\) numbers \(\eta_{0}^{p^{k}}\) with integer coefficients, we see that any one of these coefficients
\[S_{i}=S_{i}(\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{f_{0}-1}})\]
must be congruent modulo \(\mathfrak{p}\) to one of the numbers \(0\), \(1\), \(\cdots\) \(p-1\). Indeed, by the multinomial theorem, just as in \Go{en-eq-1156-4a}{(4a)} on p. 78, we have
\[S_{i}(\eta_{0}, \eta_{0}^{p}, \cdots \eta_{0}^{p^{f_{0}-1}})^{p}\equiv S_{i}(\eta_{0}^{p}, \eta_{0}^{p^{2}}, \ldots \eta_{0})\equiv S_{i}(\eta_{0}, \ldots \eta_{0}^{p^{f_{0}-1}}) \ModB{\mon{\mathfrak{p}}},\]
that is, the number \(S_{i}\) satisfies the congruence
\[S_{i}^{p}-S_{i}\equiv S_{i}(S_{i}-1)\cdots(S_{i}-\overline{p-1})\equiv 0 \ModB{\mon{\mathfrak{p}}},\]
from which the last assertion follows at once. Thus the zeroth approximate value modulo \(\mathfrak{p}\) of \(\overline{g}(x)\) in \Go{en-eq-1161-7b}{(7b)},
\[\overline{g}^{(0)}(x)=x^{f_{0}}+S_{f_{0}-1}^{(0)}x^{f_{0}-1}+\cdots+S_{0}^{(0)},\]
has only numbers from the list \(0\), \(1\), \(\cdots\) \(p-1\) as coefficients. Now if \(g(x)\) contained more linear factors than \(\overline{g}(x)\), so that
\[g(x)=\overline{g}(x)\overline{h}(x)\quad (\mathfrak{p}),\]
then by passing to the zeroth approximate values we would get
\[g^{(0)}(x)\equiv\overline{g}^{(0)}(x)\overline{h}^{(0)}(x) \ModB{\mon{\mathfrak{p}}},\]
and so, by the note on p. 190, the congruence would also hold modulo \(p\). That is, \(g^{(0)}(x)\), considered modulo \(p\), would also have the factor \(\overline{g}^{(0)}(x)\) of lower degree and with integer coefficients, which is impossible by the remark at \Go{en-eq-1156-3a}{(3a)}.

Thus every \((p^{f}-1)\)th root of unity \(\eta_{0}\), together with its \(f_{0}\) conjugates \((\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{f_{0}-1}})\), satisfies an irreducible rational \(p\)-adic equation whose degree \(f_{0}\) is equal to the exponent that \(\eta_{0}\) fits, and is always equal to \(f\) or to a divisor of \(f\). Every symmetric function of these \(f_{0}\) roots of unity is a rational \(p\)-adic number. The function \(H_{f}(x)\) splits, for the domain of \(p\), entirely into factors \(g_{i}(x)\) whose degree is equal to \(f\) or to a divisor of \(f\).

\noindent From the irreducibility, for the domain of \(p\), of the equation with roots \(\eta_{0}\), \(\eta_{0}^{p}\), \(\ldots\) \(\eta_{0}^{p^{f_{0}-1}}\), it follows by the theorem proved on p. 131, \Go{en-eq-1157-5}{(5)}, that:

Any equation of arbitrary degree
\[G(\eta_{0})=A_{0}\eta_{0}^{\varrho}+A_{1}\eta_{0}^{\varrho-1}+\cdots+A_{\varrho}=0\quad (\mathfrak{p})\]
\NFolio{HN08}{193}with rational \(p\)-adic coefficients remains true if we replace \(\eta_{0}\) in turn by the conjugate numbers
\[\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{f_{0}-1}}.\]

\noindent If \(\eta_{0}=\eta\) is in particular a \Sp{primitive} root of unity, then it fits only the exponent \(f\) itself; for if we already had \(\eta^{p^{f_{0}}}=\eta\) with \(f_{0}<f\), then \(\eta\) would already satisfy the equation \(\eta^{p^{f_{0}}-1}=1\) and thus certainly would not belong to the exponent \((p^{f}-1)\).

Every \((p^{f}-1)\)th root of unity \(\eta_{0}\) \Sp{belongs} to an exponent \(d_{0}\), a divisor of \((p^{f}-1)\), namely the smallest exponent for which
\[\EqKey{en-eq-1166-8}\eta_{0}^{d_{0}}=1; \tag{8}\]
further, \(\eta_{0}\) \Sp{fits} an exponent \(f_{0}\), a divisor of \(f\), namely the smallest exponent for which
\[\EqKey{en-eq-1166-8a}\eta_{0}^{p^{f_{0}}}=\eta_{0}\text{ and hence }\eta_{0}^{p^{f_{0}}-1}=1. \tag{8a}\]
These two exponents stand in a very simple relation: for it follows at once from \Go{en-eq-1166-8}{(8)} and \Go{en-eq-1166-8a}{(8a)} that \(f_{0}\) must be the smallest exponent for which
\[p^{f_{0}}\equiv 1 \ModB{\mon{d_{0}}}, \tag{8b}\]
that is, we have the theorem:

If \(d_{0}\) and \(f_{0}\) are the two exponents that one and the same root of unity \(\eta_{0}\) belongs to and fits, respectively, then \(f_{0}\) is the exponent to which the prime number \(p\) belongs modulo \(d_{0}\).

I apply the results found so far to the simplest case: the equation \(F(x)=0\) of degree \(n\) with integer coefficients that defines the field \(K(\alpha)\) is irreducible for the prime modulus \(p\), that is, the zeroth approximate value \(F^{(0)}(x)\) does not split into factors of lower degree modulo \(p\). Then by the bottom of p. 79, \(F(x)\) is also irreducible \Sp{for the domain of this prime number}, and hence a fortiori absolutely irreducible; thus in this case \(n=\lambda=ef\). Further, the discriminant of the equation is not divisible by \(p\), so by the theorem proved on p. 152, middle, \(p\) is itself a prime for the field \(K(\alpha)\), that is, \(e=1\), and hence \(n=f\). Thus the \(f\) roots \(\varepsilon\), \(\varepsilon_{1}\), \(\ldots\) \(\varepsilon_{f-1}\) of this equation
\[\EqKey{en-eq-1168-9}F(x)=x^{f}+a_{1}x^{f-1}+\cdots+a_{f}=0\quad (p) \tag{9}\]
for the domain of \(p\) form a single cycle of roots. Let
\[\varepsilon=\eta_{0}+\eta_{1}p+\eta_{2}p^{2}+\cdots\]
be one of these \(f\) roots; then the coefficients \(\eta_{i}\) are either zero or uniquely determined \((p^{f}-1)\)th roots of unity, which can all be written in the form
\[\eta_{i}=\eta^{k_{i}},\]
\NFolio{HN08}{194}if \(\eta\) is a primitive \((p^{f}-1)\)th root of unity and the \(k_{i}\) are integer exponents. Thus \(\varepsilon\) can also be written in the form
\[\varepsilon=\varphi(\eta),\]
where \(\varphi(\eta)\) denotes a polynomial in \(\eta\) with integral \(p\)-adic coefficients. Now, since the equation
\[0=F(\varepsilon)=F(\varphi(\eta))\]
remains true by the theorem proved at the top of p. 193 if we replace \(\eta\) by \(\eta^{p}\), \(\eta^{p^{2}}\), \(\ldots\) \(\eta^{p^{f-1}}\), equation \Go{en-eq-1168-9}{(9)} has not only the root \(\varepsilon\) but also all the roots we get from \(\varepsilon\) by replacing \(\eta\) throughout the coefficients \(\eta_{i}=\eta^{k_{i}}\) by \(\eta^{p^{r}}\). Now under this substitution
\[\eta_{i}=\eta^{k_{i}}\text{ goes over into }\eta^{p^{r}\cdot k_{i}}=\eta_{i}^{p^{r}},\]
so equation \Go{en-eq-1168-9}{(9)} has the following cycle of \(p\)-adic roots:
\[\EqKey{en-eq-1168-10}\begin{array}{llllll}\varepsilon&=\eta_{0}&+\eta_{1}p&+\eta_{2}p^{2}&+\cdots,&\\ \varepsilon_{1}&=\eta_{0}^{p}&+\eta_{1}^{p}p&+\eta_{2}^{p}p^{2}&+\cdots,&\\ \varepsilon_{2}&=\eta_{0}^{p^{2}}&+\eta_{1}^{p^{2}}p&+\eta_{2}^{p^{2}}p^{2}&+\cdots,&\quad (p)\\ \vdots&&&&&\\ \varepsilon_{f-1}&=\eta_{0}^{p^{f-1}}&+\eta_{1}^{p^{f-1}}p&+\eta_{2}^{p^{f-1}}p^{2}&+\cdots.&\end{array}. \tag{10}\]
Further, the function
\[(x-\varepsilon)(x-\varepsilon_{1})\cdots(x-\varepsilon_{f-1})\]
formed from these numbers, as a symmetric function of the conjugate roots of unity
\[(\eta, \eta^{p}, \ldots \eta^{p^{f-1}}),\]
has rational \(p\)-adic coefficients and has a common divisor with the function \(F(x)\) in \Go{en-eq-1168-9}{(9)}, which is irreducible for the domain of \(p\), namely the linear factor \(x-\varepsilon\). We must therefore have
\[F(x)=(x-\varepsilon)(x-\varepsilon_{1})\cdots(x-\varepsilon_{f-1}); \tag{11}\]
thus those \(f\) \(p\)-adic numbers are all distinct and are precisely the cycle of roots of equation \Go{en-eq-1168-9}{(9)} belonging to \(p\). We therefore have the theorem:

The roots of every equation of degree \(f\),
\[F(x)=0\quad (p),\]
whose left-hand side is also irreducible modulo \(p\), can be represented completely by \((p^{f}-1)\)th roots of unity alone.

Thus for the corresponding field \(K(\varepsilon)\), \(p\) itself is a prime, and the field \(K(p,\varepsilon)\) is identical to the coefficient field \(K(p,\eta)\).

\NFolio{HN08}{195}From now on I will sometimes denote by \(\varepsilon^{(p^{k})}\) the series \Go{en-eq-1168-10}{(10)} conjugate to
\[\varepsilon=\eta_{0}+\eta_{1}p+\eta_{2}p^{2}+\cdots,\]
namely
\[\eta_{0}^{p^{k}}+\eta_{1}^{p^{k}}p+\eta_{2}^{p^{k}}p^{2}+\cdots\quad (k=1,2,\cdots f-1),\]
which we get from \(\varepsilon\) by replacing each coefficient \(\eta_{i}\) by its \(p^{k}\)th power. Thus equation \Go{en-eq-1168-9}{(9)} has the following \(f\) conjugate roots:
\[\varepsilon, \varepsilon^{(p)}, \varepsilon^{(p^{2})}, \ldots \varepsilon^{(p^{f-1})}, \tag{12}\]
and we always have \(\varepsilon^{(p^{f})}=\varepsilon\).

The \(f\) roots of such an equation, considered modulo \(p\), are congruent to the initial terms
\[\EqKey{en-eq-1172-13}\eta_{0}, \eta_{0}^{p}, \ldots \eta_{0}^{p^{f-1}} \tag{13}\]
of the series \Go{en-eq-1168-10}{(10)}, and here \(\eta_{0}\) fits the exponent \(f\) itself and not a divisor of \(f\), since otherwise two of the numbers \Go{en-eq-1172-13}{(13)} would be congruent modulo \(p\), contrary to the irreducibility of \(F(x)\) modulo \(p\). It follows from the top of p. 190 that the zeroth approximate value of the defining equation satisfies
\[F^{(0)}(x)\equiv(x-\eta_{0})(x-\eta_{0}^{p})\cdots(x-\eta_{0}^{p^{f-1}}) \ModB{\mon{p}}, \tag{13a}\]
that is, it is congruent modulo \(p\) to one of the irreducible factors of degree \(f\) into which the function \(x^{p^{f}}-x\) splits modulo \(p\). And since we assumed only that \(F^{(0)}(x)\) was an arbitrary function of degree \(f\) irreducible modulo \(p\), it follows that \(x^{p^{f}}-x\), considered modulo \(p\), is divisible by \Sp{all} functions of degree \(f\) that are irreducible for this modulus. Now if \(f_{0}\) is any divisor of \(f=f_{0}\overline{f}_{1}\), and
\[\overline{g}(x)=x^{f_{0}}+g_{1}x^{f_{0}-1}+\cdots+g_{f_{0}}\]
is any function of degree \(f_{0}\) irreducible modulo \(p\), then for the same reason \(\overline{g}(x)\), considered modulo \(p\), is a simple divisor of \(x^{p^{f_{0}}}-x\). And since \(x^{p^{f}}-x\) is in turn divisible by \(x^{p^{f_{0}}}-x\), because \((p^{f_{0}}-1)\) is a divisor of \(p^{f}-1\) and hence every \((p^{f_{0}}-1)\)th root of unity is also a \((p^{f}-1)\)th root of unity, it follows that \(\overline{g}(x)\), considered modulo \(p\), is also a simple divisor of \(x^{p^{f}}-x\). Finally, since by the theorem proved at the bottom of p. 192, \(x^{p^{f}}-x\), considered modulo \(p\), contains no irreducible factors other than those whose degree is equal to \(f\) or to a divisor of \(f\), we have the following remarkable theorem:

\NFolio{HN08}{196}The function \(x^{p^{f}}-x\) is congruent modulo \(p\) to the product of all and only the polynomials with integer coefficients that are irreducible modulo \(p\) and whose degree is equal to \(f\) or to a divisor of \(f\).

For example, for \(f=1\) we have the decomposition
\[x^{p}-x\equiv x(x-1)\cdots(x-\overline{p-1}) \Mod{p},\]
and the linear factors on the right are indeed all the functions of degree one that are incongruent modulo \(p\). Further, for \(f=2\), \(p=2\), we have
\[x^{2^{2}}-x=x^{4}-x\equiv(x^{2}+x+1)(x+1)x \Mod{2},\]
that is, \(x^{2}+x+1\) is the only function of degree two irreducible modulo 2. For \(f=3\), \(p=2\), we readily find
\[x^{2^{3}}-x=x^{8}-x\equiv(x^{3}+x^{2}+1)(x^{3}+x+1)(x+1)x \ModB{\mon{2}}.\]
Finally, for \(f=4\), \(p=2\), we get the decomposition
\[\begin{gathered}x^{2^{4}}-x=x^{16}-x\equiv(x^{4}+x^{3}+x^{2}+x+1)(x^{4}+x^{3}+1)(x^{4}+x+1)\\ (x^{2}+x+1)(x+1)x \Mod{2},\end{gathered}\]
and the six factors on the right are the only incongruent irreducible functions of degrees four, two, and one modulo 2.

\Head{\SecKey{B8-s5}\HeadMark{B8-h1175}{§ 5. The Primes π of K(α) That Are Equivalent for the Domain of p}§ 5. The Primes \(\pi\) of \(K(\alpha)\) That Are Equivalent for the Domain of \(\mathfrak{p}\).}
The considerations we have just gone through show that the field \(K(\eta)\) of the \((p^{f}-1)\)th roots of unity, together with the \(p\)-adic numbers belonging to it,
\[\varepsilon=\eta_{0}+\eta_{1}p+\cdots,\]
suffices to solve for the domain of \(p\) all equations that are also irreducible modulo \(p\) and whose degree is equal to \(f\) or to a divisor of \(f\). But that coefficient field \(K(\eta)\) is also of fundamental importance in the investigation of an algebraic field \(K(\alpha)\) of degree \(n\) in relation to any prime divisor \(\mathfrak{p}\) of \(p\) of order \(e\) and degree \(f\).

I now prove that every prime \(\pi\) belonging to \(\mathfrak{p}\) satisfies, for the domain of \(\mathfrak{p}\), an irreducible Eisenstein equation of degree \(e\),
\[\EqKey{en-eq-1177-1}\psi(\pi)=\pi^{e}+pc_{e-1}\pi^{e-1}+\cdots+pc_{0}=0\quad (\mathfrak{p}), \tag{1}\]
whose coefficients \(c_{i}\) are integral \(p\)-adic numbers of the coefficient field \(K(\eta)\) and whose last coefficient \(c_{0}\) is not itself divisible by \(p\).

\NFolio{HN08}{197}This follows directly from the fact that \(\pi^{e}=p\varepsilon\) is equal for the domain of \(\mathfrak{p}\) to a number of \(K(\alpha)\) exactly divisible by \(p\), so that for \(\pi\) we have an equation
\[\pi^{e}=p(\eta_{0}+\eta_{1}\pi+\cdots+\eta_{e-1}\pi^{e-1}+p\varepsilon_{1})\quad (\mathfrak{p}) \tag{2}\]
in which all the coefficients \(\eta_{i}\) denote roots of unity, and \(\eta_{0}\gtrless 0\). Here \(p\varepsilon_{1}\) denotes the sum of all the terms that follow \(\eta_{e-1}\pi^{e-1}\), since they all contain \(p\). If we now write \(\varepsilon_{1}\) in the same form again,
\[\varepsilon_{1}=\eta_{0}'+\eta_{1}'\pi+\cdots+\eta_{e-1}'\pi^{e-1}+p\varepsilon_{2},\]
and continue in this way, we get a series of equations:
\[\begin{array}{rl}\pi^{e}=&p\eta_{e-1}\pi^{e-1}+p\eta_{e-2}\pi^{e-2}+\cdots+p\eta_{0}+p^{2}\varepsilon_{1},\\ p^{2}\varepsilon_{1}=&p^{2}\eta_{e-1}'\pi^{e-1}+p^{2}\eta_{e-2}'\pi^{e-2}+\cdots+p^{2}\eta_{0}'+p^{3}\varepsilon_{2},\\ p^{3}\varepsilon_{2}=&p^{3}\eta_{e-1}''\pi^{e-1}+p^{3}\eta_{e-2}''\pi^{e-2}+\cdots+p^{3}\eta_{0}''+p^{4}\varepsilon_{3},\\ \hdotsfor{2}\end{array}. \tag{3}\]
If we add these equations, cancel the terms \(p^{i}\varepsilon_{i-1}\) on the left and right, and denote the resulting coefficients of \(\pi^{e-1}\), \(\pi^{e-2}\), \(\ldots\) \(1\), which are obviously all \(p\)-adic numbers of \(K(\eta)\) and multiples of \(p\), by \(-pc_{e-1}\), \(-pc_{e-2}\), \(\cdots\) \(-pc_{0}\), respectively, we do indeed get equation \Go{en-eq-1177-1}{(1)} above for \(\pi\). Its last term
\[pc_{0}=-p(\eta_{0}+\eta_{0}'p+\cdots)\]
is a \(p\)-adic number of \(K(\eta)\) \Sp{exactly} divisible by \(p\), since the initial term \(\eta_{0}\) is certainly a unit.

Equation \Go{en-eq-1177-1}{(1)} for \(\pi\) is irreducible for the domain of the \(p\)-adic numbers of \(K(\eta)\), since its left-hand side is an Eisenstein function and its constant term has only the first power of \(p\) as a divisor. (See p. 76, top.)

Conversely, every Eisenstein equation
\[\EqKey{en-eq-1180-4}\psi(x)=x^{e}+pc_{e-1}x^{e-1}+\cdots+pc_{0}=0\quad (p) \tag{4}\]
whose coefficients \(c_{i}\) are integers of any coefficient field \(K(\eta)\) and whose constant term \(pc_{0}\) is divisible only by the first power of \(p\) always defines an \(e\)th root of \(p\). For if we substitute \(x=p^{\frac{1}{e}}\varepsilon\) in \(\psi(x)\) and divide the left-hand side by \(p\), we find that the algebraic quantity \(\varepsilon\) satisfies the equation
\[\EqKey{en-eq-1180-4a}\varepsilon^{e}+p^{\frac{e-1}{e}}c_{e-1}\varepsilon^{e-1}+p^{\frac{e-2}{e}}c_{e-2}\varepsilon^{e-2}+\cdots+p^{\frac{1}{e}}c_{1}\varepsilon+c_{0}=0\quad (p), \tag{4a}\]
that is, \(\varepsilon\) really is an algebraic unit modulo \(p\), since all the coefficients of equation \Go{en-eq-1180-4a}{(4a)} are algebraic integers, \NFolio{HN08}{198}and the constant term \(c_{0}\) is a unit. If in equation \Go{en-eq-1180-4}{(4)} we choose for \(x\) \Sp{any} number exactly divisible by \(\mathfrak{p}\sim p^{\frac{1}{e}}\), then each term \(p^{k}\eta_{i}^{(k)}x^{i}\) of \(\psi(x)\) is exactly divisible by the power \(\mathfrak{p}^{ke+i}\sim p^{k+\frac{i}{e}}\) of \(\mathfrak{p}\) whose exponent is to be called \Sp{the order number of this term}. All these order numbers are distinct except for those of the two terms \(x^{e}\) and the initial term \(pc_{0}^{(0)}\) of \(pc_{0}\), which both have the lowest order number \(e\).

By an approximate value of the \((\varrho^{(0)})\)th order of \(\psi(x)\) I mean the function \(\psi_{0}(x)\) made up of all the terms of \(\psi(x)\) whose order numbers are equal to or less than \(\varrho^{(0)}\), so that for every \(x\sim p^{\frac{1}{e}}\) we have
\[\EqKey{en-eq-1181-5}\psi(x)\equiv\psi_{0}(x) \ModB{\mon{\mathfrak{p}^{\varrho^{(0)}+1}}}. \tag{5}\]

Here too I want to calculate the roots of the irreducible equation \Go{en-eq-1177-1}{(1)}, with \(p\)-adic coefficients of \(K(\eta)\), to any prescribed accuracy by considering in its place an approximate equation
\[\EqKey{en-eq-1182-6}\psi_{0}(x)=x^{e}+pc_{e-1}^{(0)}x^{e-1}+\cdots+pc_{1}^{(0)}x+pc_{0}^{(0)}=0, \tag{6}\]
whose left-hand side is an approximate value of \(\psi(x)\) of a sufficiently high order \(\varrho^{(0)}\) to be specified in a moment. For this I use Newton's method of approximation for \(p\)-adic equations, explained on p. 72 and following. The proof given there applied in the first instance only to equations with \Sp{rational} \(p\)-adic numerical coefficients and roots of the same kind, but a glance at it shows that it applies without any change to the case considered here, where the coefficients and roots are \Sp{algebraic} \(p\)-adic numbers of the field \(K(\alpha)\); only here, of course, the prime divisor \(\mathfrak{p}\) belonging to \(K(\alpha)\) takes the place of the prime number \(p\).

Now to apply Newton's method of approximation to equation \Go{en-eq-1177-1}{(1)}, I define the first approximate value \(\pi_{0}\) of \(\pi\) as a root of the algebraic equation \Go{en-eq-1182-6}{(6)}. Thus the congruence \Go{en-eq-1181-5}{(5)} holds for variable \(x\sim p^{\frac{1}{e}}\). I first choose \(\varrho^{(0)}\geqq e\); then in \(\psi_{0}(x)\) too the last term \(pc_{0}^{(0)}\) is nonzero and exactly divisible by \(p\sim\mathfrak{p}^{e}\). Thus \(\psi_{0}(x)\) in \Go{en-eq-1182-6}{(6)} is also an Eisenstein function, and the approximate value \(\pi_{0}\) of \(\pi\) defined by the approximate equation \Go{en-eq-1182-6}{(6)} is certainly equivalent to \(p^{\frac{1}{e}}\) as well. If \NFolio{HN08}{199}we now put \(x=\pi_{0}\) in the congruence \Go{en-eq-1181-5}{(5)}, so that the right-hand side vanishes, we will certainly have
\[\psi(\pi_{0})\equiv 0 \ModB{\mon{\mathfrak{p}^{\varrho^{(0)}+1}}}. \tag{6a}\]

I now want to choose the number \(\varrho^{(0)}\), which is still at our disposal, large enough for Newton's method of approximation to apply. For this purpose, following the instructions at the bottom of p. 72, I form the derivatives
\[\psi'(x), \frac{\psi''(x)}{2!}, \frac{\psi'''(x)}{3!}, \cdots \frac{\psi^{(e)}(x)}{e!}, \tag{7}\]
set \(x=\pi_{0}\sim p^{\frac{1}{e}}\) in them, and determine their order numbers
\[\EqKey{en-eq-1184-7a}\varrho', \varrho'', \varrho''', \ldots \varrho^{(e)}. \tag{7a}\]
These order numbers are very easy to find here. For we have
\[\begin{aligned}\psi'(\pi_{0})&=e\pi_{0}^{e-1}+(e-1)pc_{e-1}\pi_{0}^{e-2}+\cdots+pc_{1},\\ \frac{\psi''(\pi_{0})}{1\cdot 2}&=e_{2}\pi_{0}^{e-2}+(e-1)_{2}pc_{e-1}\pi_{0}^{e-3}+\cdots+pc_{2},\\ \vdots\\ \frac{\psi^{(e)}(\pi_{0})}{e!}&=1,\end{aligned} \tag{7b}\]
where in general \(r_{k}\) denotes the \(k\)th binomial coefficient of \(r\).

The sums on the right are all such that no two summands of one and the same number \(\frac{\psi^{(i)}(\pi_{0})}{i!}\) have the same order number, since all these derivatives are polynomials in \(\pi_{0}\sim p^{\frac{1}{e}}\) of degree less than \(e\) whose coefficients contain only \Sp{integer} powers of \(p\). Thus two summands in such a sum can never cancel, since they all begin with different powers of \(p^{\frac{1}{e}}\). Each of these \(e\) numbers \(\frac{\psi^{(i)}(\pi_{0})}{i!}\) therefore has, with respect to the prime divisor \(\mathfrak{p}\sim p^{\frac{1}{e}}\), the order number \(\varrho^{(i)}\) of its lowest term; this is consequently very easy to determine. The same consideration also shows that the order numbers \(\varrho'\), \(\varrho''\), \(\ldots\) \(\varrho^{(e)}\) stay unchanged if we replace the first approximate value \(\pi_{0}\) by a subsequent one \(\pi_{0}'\), since this too is equivalent to \(p^{\frac{1}{e}}\). In particular, the last order number \(\varrho^{(e)}\) is obviously zero, while for all the other order numbers \(\varrho^{(i)}\) the inequalities
\[\EqKey{en-eq-1185-8}\varrho^{(i)}\geqq e-i\quad (i=1,2,\cdots e-1) \tag{8}\]
are satisfied. \NFolio{HN08}{200}For in general the initial term \(e_{i}\pi_{0}^{e-i}\) of \(\frac{\psi^{(i)}(\pi_{0})}{i!}\) is divisible at least by \(\mathfrak{p}^{e-i}\), and all the other terms at least by \(p\sim\mathfrak{p}^{e}\).

For the order number \(\varrho^{(0)}\) of the approximate value \(\psi_{0}(x)\) of \(\psi(x)\) I now choose the smallest integer satisfying both conditions
\[\EqKey{en-eq-1186-9}\varrho^{(0)}\geqq e, \tag{9}\]
\[\EqKey{en-eq-1186-10}\varrho^{(0)}+1>\operatorname{Max}\left(\frac{2\varrho'-\varrho''}{1}, \frac{3\varrho'-\varrho'''}{2}, \cdots \frac{e\varrho'-\varrho^{(e)}}{e-1}\right). \tag{10}\]
It then follows from the first condition that the approximate value \(\pi_{0}\sim p^{\frac{1}{e}}\), and from the second, by \Go{en-eq-1184-7a}{(7a)} on p. 73 (bearing in mind that here \(\varrho^{(0)}+1\) has taken the place of \(\varrho\)), that applying Newton's method gives a \Sp{more accurate} approximate value
\[\pi_{0}'=\pi_{0}+h,\]
where
\[h=-\frac{\psi(\pi_{0})}{\psi'(\pi_{0})}\]
has order number at least \(\varrho^{(0)}+1-\varrho'\), and this is certainly greater than 1, hence at least 2. Indeed, the last condition in \Go{en-eq-1186-10}{(10)}, taking \Go{en-eq-1185-8}{(8)} into account, gives the inequality
\[\varrho^{(0)}+1>\frac{e\varrho'}{e-1},\text{ hence }\varrho^{(0)}+1-\varrho'>\frac{\varrho'}{e-1}\geqq 1.\]
Continuing this procedure therefore gives for \(\pi\) an expansion of the form
\[\pi=\pi_{0}+\eta_{2}\pi_{0}^{2}+\eta_{3}\pi_{0}^{3}+\cdots\quad (\mathfrak{p}),\]
and solving this equation for \(\pi_{0}\) gives a representation
\[\pi_{0}=\pi+\overline{\eta}_{2}\pi^{2}+\overline{\eta}_{3}\pi^{3}+\cdots\quad (\mathfrak{p})\]
of \(\pi_{0}\) in terms of \(\pi\) in which \(\overline{\eta}_{2}\), \(\overline{\eta}_{3}\), \(\ldots\) are well-defined \((p^{f}-1)\)th roots of unity or zero. Thus the \Sp{ordinary} algebraic number \(\pi_{0}\) defined by the equation \(\psi_{0}(x)=0\) really is a prime of the field \(K(p,\alpha)\) equivalent to \(\pi\). I state the important theorem we have thus found in the following form:

If
\[\EqKey{en-eq-1187-11}\psi(x)=0\quad (\mathfrak{p}) \tag{11}\]
is the equation satisfied by an arbitrarily chosen prime of the field \(K(\alpha)\), and the \(e\) numbers
\[\frac{\psi'(\pi)}{1}, \frac{\psi''(\pi)}{2!}, \cdots \frac{\psi^{(e)}(\pi)}{e!} \tag{11a}\]
\NFolio{HN08}{201}have the order numbers \(\varrho'\), \(\varrho''\), \(\ldots\) \(\varrho^{(e)}\), respectively, then in place of equation \Go{en-eq-1187-11}{(11)} we can use its \(\varrho^{(0)}\)th approximate value
\[\psi^{(0)}(x)=0 \tag{11b}\]
to define the prime of that domain, provided that the order number \(\varrho^{(0)}\) is the smallest integer for which
\[\EqKey{en-eq-1187-11c}\varrho^{(0)}+1>\operatorname{Max}\left(\frac{2\varrho'-\varrho''}{1}, \frac{3\varrho'-\varrho'''}{2}, \cdots \frac{e\varrho'-\varrho^{(e)}}{e-1}\right). \tag{11c}\]

In this theorem the first condition \(\varrho^{(0)}\geqq e\) in \Go{en-eq-1186-9}{(9)} could be left out because it is contained in the second. Indeed, it follows from
\[\varrho^{(0)}+1>\frac{e\varrho'-\varrho^{(e)}}{e-1},\]
since \(\varrho^{(e)}=0\), \(\varrho'\geqq e-1\).

\Head{\SecKey{B8-s6}\HeadMark{B8-h1189}{§ 6. The Simplest Equations for the Primes π Within the Coefficient Field K(η)}§ 6. The Simplest Equations for the Primes \(\pi\) Within the Coefficient Field \(K(\eta)\).}
In general the equation
\[\psi_{0}(x)=x^{e}+pc_{e-1}^{(0)}x^{e-1}+\cdots+pc_{0}^{(0)}=0\]
that we can choose to define the prime \(\pi_{0}\) now becomes extraordinarily simple: it reduces to a pure equation
\[x^{e}-p\eta_{0}=0, \tag{1}\]
where \(\eta_{0}\) is a \((p^{f}-1)\)th root of unity that depends on the nature of the prime divisor in question. And this extreme simplification of the equation for \(\pi_{0}\) can fail only in the quite singular case when \(e\), that is, the order of the prime divisor \(\mathfrak{p}\), is divisible by the prime number \(p\) itself. Since \(ef=\lambda\leqq n\), this exceptional case can arise at all only for very few prime numbers, which are smaller than the degree of the defining equation. Yet it was precisely these quite singular cases that until now showed anomalies on investigation which the earlier theories could not remove, whereas with the procedure followed here there will never be an exception to the results we are to derive later.

But what matters most is the normal case, which I will consider first, when \(e\) is not divisible by \(p\). Suppose that in the equation for \(\pi\),
\[\psi(x)=x^{e}+pc_{e-1}x^{e-1}+\cdots+pc_{0}=0,\]
\(e\) is not a multiple of \(p\). Then first of all the order number \(\varrho'\) of the first derivative, \NFolio{HN08}{202}\[\psi'(\pi)=e\pi^{e-1}+pc_{e-1}(e-1)\pi^{e-2}+\cdots+pc_1,\]
is exactly \(e-1\), since the first term has this order number and all the following terms are divisible at least by \(p\sim\mathfrak{p}^{e}\). In exactly the same way it follows in general that the order number \(\varrho^{(i)}\) of
\[\frac{\psi^{(i)}(\pi)}{i!}=e_i\pi^{e-i}+pc_{e-1}(e-1)_i\pi^{e-i-1}+\cdots\]
is equal to or greater than \(e-i\).

Thus in this case we have in general
\[\frac{i\varrho'-\varrho^{(i)}}{i-1}\leqq\frac{i(e-1)-(e-i)}{i-1}=e.\]
So if we choose the \(e\)th approximate value of \(\psi(x)\) for \(\psi_0(x)\), it follows from \Go{en-eq-1187-11c}{(11c)} on the preceding page that the number \(\pi_0\) defined by the equation \(\psi_0(x)=0\) is likewise a prime modulo \(\mathfrak{p}\) for the domain of \(K(\alpha)\). Now all the coefficients in \(\psi(x)\) except that of \(x^{e}\) and the initial term of \(pc_0\) are of order higher than \(e\). If, then, we denote this last term by \(-p\eta_0\), where \(\eta_0\) is a uniquely determined \((p^{f}-1)\)th root of unity, the expansion number \(\pi_0\) in this case really does satisfy the pure equation
\[\pi_0^{e}-p\eta_0=0\quad (p),\]
as was to be proved.

The \((p^{f}-1)\)th root of unity \(\eta_0\) that occurs in this pure equation as the coefficient of \(p\) can itself be reduced considerably. Let \(\eta\) be a primitive \((p^{f}-1)\)th root of unity and
\[\eta_0=\eta^{k_0}.\]
If we then replace \(\pi_0\) by the equivalent prime
\[\overline{\pi}=\eta^{k}\pi_0,\]
then \(\overline{\pi}\) obviously satisfies the pure equation
\[\EqKey{en-eq-1193-2}\overline{\pi}^{e}=\eta^{k_0+ek}p=\eta^{k_0+ek+(p^{f}-1)k'}\cdot p,\tag{2}\]
where \(k\) and \(k'\) can be chosen quite arbitrarily, since \(\eta^{(p^{f}-1)k'}\) is always equal to \(1\). Now let
\[e_0=(e,p^{f}-1)\]
be the greatest common divisor of \(e\) and \((p^{f}-1)\). Then we can always choose \(k\) and \(k'\) so that \(ek+(p^{f}-1)k'=\mu e_0\) is any desired multiple of \(e_0\). We can now choose this multiplier \(\mu\) in just one way so that the exponent of \(\eta\) in \Go{en-eq-1193-2}{(2)} is nonnegative and less than \(e_0\). If we now denote this uniquely determined prime \(\overline{\pi}\) by \(\pi\), we have the following interesting theorem:

\NFolio{HN08}{203}If \(\mathfrak{p}\) is a prime divisor of a real prime number \(p\), of degree \(f\) and order \(e\), and \(e\) is not divisible by \(p\), then in the field \(K(\alpha)\) there is always a prime \(\pi\) belonging to \(\mathfrak{p}\) that satisfies the pure equation
\[\EqKey{en-eq-1194-3}\pi^{e}=\eta^{k_0}p.\tag{3}\]
Here \(\eta\) denotes a primitive \((p^{f}-1)\)th root of unity, \(k_0\) is one of the numbers \((0,\penalty300 1,\penalty300 2,\penalty300 \ldots e_0-1)\), and finally
\[e_0=(e,p^{f}-1).\tag{3a}\]

In essence, then, \(\pi\) is equal to \(p^{\frac{1}{e}}\), but in general that root of unity \(\eta^{k_0}\) comes in as well, and, as we see, cannot be removed by choosing \(\pi\) differently. This unit will always be absent only when \(e\) and \((p^{f}-1)\) are coprime, that is, when \(e_0=1\). The number of fields \(K(p,\alpha)\) that cannot in this sense be reduced to one another is therefore equal to the greatest common divisor of \(e\) and \(p^{f}-1\), provided \(e\) is not divisible by \(p\).

I now consider the most general case, when the order \(e\) of the prime divisor \(\mathfrak{p}\) is divisible by an arbitrarily high power of \(p\); let
\[e=p^{s}e_0.\tag{4}\]
I will show that solving the equation of degree \((p^{s}e_0)\) for \(\pi\) can be reduced to solving a \Sp{pure} equation of degree \(e_0\) in the field \(K(\eta)\) and an equation of degree \((p^{s})\). To this end, alongside the prime \(\pi\) I consider its \((p^{s})\)th power
\[\pi^{p^{s}}=\Pi.\tag{5}\]
If we then introduce this prime power \(\Pi\) into the equation for \(\pi\),
\[\EqKey{en-eq-1196-6}\psi(\pi)=\pi^{e}+pc_{e-1}\pi^{e-1}+\cdots+pc_0=0,\tag{6}\]
every power of \(\pi\) that occurs in it can be written in the form
\[\pi^{k}=\pi^{p^{s}k_0+l_0}=\Pi^{k_0}\pi^{l_0},\]
where \(k_0\leqq e_0\) and \(l_0<p^{s}\). If we arrange the resulting equation in powers of \(\Pi\), we get an equation for \(\Pi\),
\[\Psi(\Pi)=\Pi^{e_0}+pC_{e_0-1}\Pi^{e_0-1}+\cdots+pC_1\Pi+pC_0=0,\tag{6a}\]
where the coefficients \(C_i\) obviously have the following form:
\[C_i=c_0^{(i)}+c_1^{(i)}\pi+\cdots+c_{p^{s}-1}^{(i)}\pi^{p^{s}-1},\tag{6b}\]
\NFolio{HN08}{204}and where \(C_0\) is again a unit, since its initial term is equal to \(c_0\) in equation \Go{en-eq-1196-6}{(6)} for \(\pi\). Thus \(\Pi=\pi^{p^{s}}\) satisfies, to begin with, the Eisenstein equation of degree \(e_0\),
\[\Psi(X)=X^{e_0}+pC_{e_0-1}X^{e_0-1}+\cdots+pC_0=0,\tag{6c}\]
whose coefficients \(C_i\) are all algebraic integers of the field \(K(\varepsilon,\pi)\) and in whose last term \(C_0\) is a unit modulo \(\mathfrak{p}\).

To solve this equation I now introduce a root \(\Pi_0\) of the approximate equation
\[\Psi^{(0)}(X)=X^{e_0}+pc_0^{(0)}=0,\tag{7}\]
where \(c_0^{(0)}\) denotes the zeroth approximate value of \(C_0\), that is, the initial term of \(c_0\) in \(\psi(x)\). Then we also have \(\Pi_0\sim\Pi\sim p^{\frac{1}{e_0}}\), and we show just as before that by Newton's method of approximation we can represent \(\Pi\) in the form
\[\EqKey{en-eq-1197-8}\Pi=\Pi_0(1+\eta'\pi+\eta''\pi^{2}+\cdots)\quad (\mathfrak{p}),\tag{8}\]
and so conversely we also have
\[\begin{aligned}\Pi_0&=\Pi(1+\eta_1\pi+\eta_2\pi^{2}+\cdots)\\&=\pi^{p^{s}}(1+\eta_1\pi+\cdots)\quad (\mathfrak{p})\end{aligned},\tag{8a}\]
where \(\eta_1\), \(\eta_2\), \(\ldots\) denote well-defined \((p^{f}-1)\)th roots of unity.

We see at once that Newton's method of approximation applies in this case. Of the successive derivatives
\[\begin{array}{rl}\Psi'(\Pi_0)=&e_0\Pi_0^{e_0-1}+p(e_0-1)C_{e_0-1}\Pi_0^{e_0-2}+\cdots+pC_1,\\ \frac{\Psi''(\Pi_0)}{1\cdot 2}=&(e_0)_2\Pi_0^{e_0-2}+p(e_0-1)_2C_{e_0-1}\Pi_0^{e_0-3}+\cdots+pC_2\\ \hdotsfor{2}\end{array},\tag{9}\]
the first, since \(e_0\) does not contain \(p\), is exactly divisible by \(\Pi_0^{e_0-1}\), while among the later ones \(\frac{\Psi^{(i)}(\Pi_0)}{i!}\) in general contains at least \(\Pi_0^{e_0-i}\). Finally, since
\[\Psi(\Pi_0)=(\Pi_0^{e_0}+pc_0^{(0)})+pC_{e_0-1}\Pi_0^{e_0-1}+\cdots+pC_1\Pi_0+p(C_0-c_0^{(0)})\tag{9a}\]
is obviously divisible at least by \(p\pi\), in this case we get for the order numbers \(\varrho^{(i)}\) the values: \NFolio{HN08}{205}\[\begin{array}{rcl}\varrho^{(0)}+1&\geqq&e_0p^{s}+1,\\ \varrho'&=&(e_0-1)p^{s},\\ \vdots&&\vdots\\ \varrho^{(i)}&\geqq&(e_0-i)p^{s}\\ \vdots&&\vdots\quad .\end{array}\tag{10}\]
Since then in general \(\frac{i\varrho'-\varrho^{(i)}}{i-1}\leqq e_0p^{s}\), we can see that
\[\EqKey{en-eq-1198-10a}\varrho^{(0)}+1>\operatorname{Max}\left(\frac{i\varrho'-\varrho^{(i)}}{i-1}\right),\tag{10a}\]
and this proves that Newton's method of approximation applies.

Now let \(\Pi_0\) be one of the \(e_0\) roots of the pure equation
\[\Pi_0^{e_0}+pc_0^{(0)}=0.\tag{11}\]
Then it follows from \Go{en-eq-1197-8}{(8)} that for \(\pi^{p^{s}}=\Pi\) we have the following representation:
\[\pi^{P}=\Pi_0(1+\eta'\pi+\eta''\pi^{2}+\cdots+\eta^{(P-1)}\pi^{P-1}+\Pi_0\varepsilon_1),\]
where for brevity we have set
\[p^{s}=P,\tag{12}\]
and where \(\Pi_0\varepsilon_1\), just as in \Go{en-eq-1193-2}{(2)} on p. 197, denotes the sum of all the terms following \(\eta^{(P-1)}\pi^{P-1}\). If we again write \(\varepsilon_1\) in the same form as in the place cited,
\[\eta_1^{(0)}+\eta_1'\pi+\cdots+\eta_1^{(P-1)}\pi^{P-1}+\Pi_0\varepsilon_2,\]
and continue in this way, we get exactly the equations numbered \Go{en-eq-1194-3}{(3)} in the place cited, except that \(\Pi_0\) has taken the place of \(p\). From them it follows, then, that \(\pi\) now satisfies an Eisenstein equation of the following form:
\[\psi_0(\pi)=\pi^{P}+\Pi_0c_{P-1}\pi^{P-1}+\cdots+\Pi_0c_1\pi+\Pi_0c_0=0,\]
in which the coefficients \(c_i=-\sum\limits_{k}\eta_k^{(i)}\Pi_0^{k}\) are integral \(p\)-adic numbers of the field \(K(\eta,\Pi_0)\) and \(c_0\) is a unit modulo \(p\).

Thus if \(e=p^{s}e_0\) is divisible by an arbitrarily high power of \(p\), every prime of the domain \(K(\alpha)\) satisfies an Eisenstein equation of degree \(P=p^{s}\) of the form
\[\psi_0(x)=x^{P}+\Pi_0c_{P-1}x^{P-1}+\cdots+\Pi_0c_1x+\Pi_0c_0=0,\tag{13}\]
in which \(\Pi_0\) denotes one of the \(e_0\) roots of the pure equation
\[X^{e_0}=p\eta_0\tag{13a}\]
and \(\eta_0\) denotes a \((p^{f}-1)\)th root of unity.

\NFolio{HN08}{206}Thus only these equations of degree \(p^{s}\) remain to be simplified by the method set out in \Go{en-B8-s5}{§ 5}. I first consider the simplest case, when the order number \(e\) of the prime divisor \(\mathfrak{p}\) is equal to \(e_0p\), so that the equation for the algebraic prime \(\pi\) has the form
\[\psi(x)=x^{p}+\Pi_0c_{p-1}x^{p-1}+\cdots+\Pi_0c_kx^{k}+\cdots+\Pi_0c_0=0,\tag{14}\]
where \(\Pi_0\sim p^{\frac{1}{e_0}}\sim\pi^{p}\). Now let \(\Pi_0c_kx^{k}\) be the term of lowest positive degree whose coefficient \(c_k\) is not itself divisible by \(\Pi_0\). If we then form the derivatives
\[\begin{array}{rll}\psi'(\pi)&=p\pi^{p-1}+\cdots+\Pi_0c_kk\pi^{k-1}+\cdots+\Pi_0c_1,&\\ \hdotsfor{3}\\ \frac{\psi^{(i)}(\pi)}{i!}&=p_i\pi^{p-i}+\cdots+\Pi_0c_kk_i\pi^{k-i}+\cdots,&(i=2,\cdots p-1)\\ \hdotsfor{3}\\ \frac{\psi^{(p)}(\pi)}{p!}&=1,&\end{array},\tag{14a}\]
we can easily prove the following assertions:

First, the order number of \(\psi'(\pi)\) is
\[\varrho'=p+k-1,\tag{15}\]
because the term \(\Pi_0c_k\cdot k\pi^{k-1}\) is exactly divisible by \(\mathfrak{p}^{p+k-1}\), while all the preceding terms contain a higher power of \(\mathfrak{p}\) and all the following terms are even divisible at least by \(\Pi_0^{2}\sim\mathfrak{p}^{2p}\).

Second, for the order numbers \(\varrho^{(i)}\) of all the derivatives \(\frac{\psi^{(i)}(\pi)}{i!}\) with \(i=2,3,\cdots p-1\), we have in general
\[\varrho^{(i)}\geqq p+k-i.\tag{15a}\]
For in the element of lowest order, the one multiplied by \(\Pi_0\pi^{k-i}\), the binomial coefficient \(k_i\) is divisible by \(p\) only when it is zero, that is, when \(i>k\). But if that is the case, another term \(\Pi_0c_{k'}\pi^{k'-i}\) of lowest order takes its place, with \(k'>k\), while all the preceding and following terms again have higher order numbers.

Third, for the \(p\)th derivative we obviously have
\[\varrho^{(p)}=0.\tag{15b}\]
Thus in this case
\[\begin{array}{ll}\frac{i\varrho'-\varrho^{(i)}}{i-1}\leqq p+k,&(i=2,3,\cdots p-1)\\ \frac{p\varrho'-\varrho^{(p)}}{p-1}=\frac{p}{p-1}\varrho'=p+k+\frac{k}{p-1}.&\end{array}.\tag{15c}\]
\NFolio{HN08}{207}In this case, then, the order number \(\varrho^{(0)}\) of the approximate value must be chosen to be the smallest integer for which
\[\EqKey{en-eq-1204-15d}\varrho^{(0)}+1>p+k+\frac{k}{p-1}.\tag{15d}\]
--- I now distinguish the following three cases:
\[k<p-1\quad \frac{k}{p-1}<1.\tag*{I)}\]
Then the smallest such number is obviously \(\varrho^{(0)}=p+k\). If we leave out of \(\psi(\pi)\) all the terms whose order number is greater than that of \(\Pi_0\pi^{k}\), we get the reduced equation
\[\psi_0(x)=x^{p}+\Pi_0\eta_kx^{k}+\Pi_0\eta_0=0,\tag{16}\]
where \(\eta_k\) and \(\eta_0\) are \((p^{f}-1)\)th roots of unity.

\noindent II) If \(k=p-1\), then from \Go{en-eq-1204-15d}{(15d)} it follows that \(\varrho^{(0)}+1>2p\), hence \(\varrho^{(0)}=2p\). So in this case the reduced equation is
\[\psi_0(x)=x^{p}+\Pi_0\eta_{p-1}x^{p-1}+\Pi_0(\eta_0+\Pi_0\eta_0')=0.\tag{16a}\]
III) If \(k=p\), then we must have \(\varrho^{(0)}+1>2p+1+\frac{1}{p-1}\), hence \(\varrho^{(0)}=2p+1\). So we now have
\[\psi_0(x)=x^{p}+{\Pi_0}^{2}\eta_1x+\Pi_0(\eta_0+\Pi_0\eta_0')=0.\tag{16b}\]
In all cases, then, \(\pi\) is defined here by a very simple trinomial equation.

I now consider the most general case, when
\[e=p^{s}e_0\tag{17}\]
is exactly divisible by the \(s\)th power of \(p\). Then \(\pi\) satisfies the Eisenstein equation of degree \(e\),
\[\EqKey{en-eq-1206-18}\psi(\pi)=\pi^{e}+pc_{e-1}\pi^{e-1}+pc_{e-2}\pi^{e-2}+\cdots+pc_0=0,\tag{18}\]
which we could replace by a pure equation of degree \({e_0}\) and a new Eisenstein equation of degree \(\frac{e}{e_0}=(p^{s})\). But since the reduction I am about to give is independent of the degree of the equation to be reduced, I will examine directly, for equation \Go{en-eq-1206-18}{(18)} before us, what order \(\varrho^{(0)}\) must be chosen for the approximate equation \(\psi_0(x)=0\) so that the prime \(\pi\) can be replaced by the equivalent root \(\pi_0\) of that approximate equation.

\NFolio{HN08}{208}In this most general case the order number of
\[\psi'(\pi)=e\pi^{e-1}+p(e-1)c_{e-1}\pi^{e-2}+\cdots+pc_1\tag{18a}\]
is at most that of the initial term \(e\pi^{e-1}\), since this term certainly occurs in \(\psi'(\pi)\) and cannot cancel, that is,
\[\varrho'\leqq se+e-1,\tag{19}\]
while for all the following order numbers
\[\varrho^{(i)}\geqq e-i.\tag{19a}\]
For in each derivative \(\frac{\psi^{(i)}(\pi)}{i!}=e_i\pi^{e-i}+\cdots\) the initial term is divisible at least by \(\mathfrak{p}^{e-i}\), and all the following terms at least by \(p\sim\mathfrak{p}^{e}\). Thus in this case
\[\begin{aligned}\frac{i\varrho'-\varrho^{(i)}}{i-1}&\leqq\frac{i(se+e-1)-(e-i)}{i-1}=e\left(\frac{i}{i-1}s+1\right)\\&\leqq e(2s+1).\end{aligned}\tag{19b}\]
If we therefore choose
\[\varrho^{(0)}\geqq e(2s+1),\tag{20}\]
the condition \Go{en-eq-1198-10a}{(10a)} for \(\varrho^{(0)}\) is certainly satisfied. We are sure to get the \(\varrho^{(0)}\)th approximate function \(\psi_0(x)\) if in the coefficients \(c_i\) of \(\psi(x)\) we leave out all the terms that are multiplied by \(p^{2s+1}\). We thus have the theorem in this most general case:

If the order number \(e=p^{s}e_0\) of the prime divisor \(\mathfrak{p}\) is divisible by \(p\), we can always choose a prime \(\pi\) belonging to \(\mathfrak{p}\) within the field \(K(\alpha)\) so that it is defined by an equation
\[\psi_0(x)=x^{e}+pc_{e-1}x^{e-1}+\cdots+pc_1x+pc_0=0\]
whose coefficients
\[c_i=\eta_0^{(i)}+\eta_1^{(i)}p+\cdots+\eta_{2s}^{(i)}p^{2s}\]
are integers of the coefficient field \(K(\eta)\) whose expansion in powers of \(p\) goes no higher than degree \(2s\).

\noindent I add that in the most general case, where \(e=e_0p^{s}\), the equation for \(\pi\) can be replaced not merely by two equations of degrees \({e_0}\) and \((p^{s})\), but by a completely determined chain of several simple equations, and that this very decomposition of those equations gives a very important insight into the algebraic nature of the field under consideration. But I will go into this more closely only later.

\NFolio{HN08}{209}\Head{\SecKey{B8-s7}\HeadMark{B8-h1210}{§ 7. The Cycle of Roots Belonging to a Prime Divisor p}§ 7. The Cycle of Roots Belonging to a Prime Divisor \(\mathfrak{p}\).}
With the results found so far I now examine how the numbers of an algebraic field \(K(\alpha)\) behave in relation to an arbitrary prime divisor \(\mathfrak{p}\). Let \(e\) be the order and \(f\) the degree of \(\mathfrak{p}\), and let us again set \(\lambda=ef\). If then \(\beta=\varphi(\alpha)\) is any number of the field \(K(\alpha)\), it satisfies, for the domain of \(\mathfrak{p}\), an equation of degree \(\lambda\),
\[\EqKey{en-eq-1211-1}G(y)=0,\quad (\mathfrak{p}),\tag{1}\]
with rational \(p\)-adic coefficients, whose left-hand side is irreducible in general and, should it be reducible, is equal to a power of an irreducible function. Suppose in particular that \(\beta\) is a proper number of \(K(\alpha)\). Then that equation is irreducible.

If \(\beta_1\) is one of the \(\lambda\) algebraic \(p\)-adic numbers belonging to \(\mathfrak{p}\) to which \(\beta\) is equal, it has a representation of the following form:
\[\beta_1^{(0)}=\eta_0+\eta_1\pi_1^{(0)}+\eta_2{\pi_1^{(0)}}^{2}+\cdots\quad (\mathfrak{p}),\tag{2}\]
where \(\pi_1^{(0)}\sim p^{\frac{1}{e}}\) is a prime of \(K(\alpha_1)\) belonging to \(\mathfrak{p}\), and the coefficients \(\eta_i\) denote uniquely determined \((p^{f}-1)\)th roots of unity. The prime \(\pi_1^{(0)}\), together with its \(e\) conjugates
\[\EqKey{en-eq-1212-3}\pi_1^{(0)},\pi_2^{(0)},\cdots\pi_e^{(0)},\tag{3}\]
satisfies a reduced Eisenstein equation specified more precisely in the preceding section,
\[\EqKey{en-eq-1212-4}\psi(x,\eta)=x^{e}+pc_{e-1}^{(0)}x^{e-1}+\cdots+pc_0^{(0)}=0,\tag{4}\]
whose coefficients \(c_i^{(0)}\) are integers of the coefficient field \(K(\eta)\) of degree \(f\), and this equation is irreducible within that field \(K(\eta)\). It follows, by exactly the same argument as for theorem \Go{en-eq-1212-5}{(5)} on p. 131, that every equation for \(\pi_1^{(0)}\) with rational \(p\)-adic coefficients, or with \(p\)-adic coefficients of the field \(K(\eta)\), remains true if \(\pi_1^{(0)}\) is replaced by the conjugate numbers \Go{en-eq-1212-3}{(3)}. Now since equation \Go{en-eq-1211-1}{(1)} has the root \(y=\beta_1^{(0)}\), we have \(G(\beta_1^{(0)})=0\), and this equation remains true if \(\beta_1^{(0)}\) is replaced by the \(e\) conjugate numbers
\[\EqKey{en-eq-1212-5}\left.\begin{aligned}\beta_1^{(0)}&=\eta_0+\eta_1\pi_1^{(0)}+\eta_2{\pi_1^{(0)}}^{2}+\cdots\\ \beta_2^{(0)}&=\eta_0+\eta_1\pi_2^{(0)}+\eta_2{\pi_2^{(0)}}^{2}+\cdots\\ \vdots\\ \beta_e^{(0)}&=\eta_0+\eta_1\pi_e^{(0)}+\eta_2{\pi_e^{(0)}}^{2}+\cdots\end{aligned}\right.\quad (\mathfrak{p}).\tag{5}\]
\NFolio{HN08}{210}Further, since every symmetric function
\[S(\beta_1^{(0)},\beta_2^{(0)},\cdots\beta_e^{(0)})\]
of these \(e\) conjugate numbers is also a symmetric function of \((\pi_1^{(0)},\cdots\pi_e^{(0)})\), and hence a \(p\)-adic number of the coefficient field \(K(\eta)\), the number \(\beta_1^{(0)}\), together with its conjugates \(\beta_2^{(0)}\), \(\cdots\) \(\beta_e^{(0)}\), satisfies an equation of degree \(e\),
\[g(y,\eta)=(y-\beta_1^{(0)})(y-\beta_2^{(0)})\cdots(y-\beta_e^{(0)}),\tag{6}\]
with \(p\)-adic coefficients of the coefficient field \(K(\eta)\), whose left-hand side is a divisor of the rational \(p\)-adic function \(G(y)\) of degree \(ef\) in \Go{en-eq-1211-1}{(1)}.

Now by the theorem proved at the bottom of p. 192, the equation we thus get,
\[G(y)=g(y,\eta)\overline{G}(y,\eta),\tag{7}\]
remains true if in it we replace the root of unity \(\eta\) by its \(f\) conjugates \(\eta\), \(\eta^{p}\), \(\eta^{p^{2}}\), \(\cdots\) \(\eta^{p^{f-1}}\) modulo \(\mathfrak{p}\). It follows from the resulting \(f\) equations
\[G(y)=g\left(y,\eta^{p^{k}}\right)\overline{G}\left(y,\eta^{p^{k}}\right)\quad (k=0,1,\cdots f-1)\tag{7a}\]
that \(G(y)\) must also be divisible by each of the \(f\) conjugate functions of degree \(e\),
\[g(y,\eta),g(y,\eta^{p}),\cdots g\left(y,\eta^{p^{f-1}}\right).\]
Finally, the product of those \(f\) functions,
\[\overline{G}(y)=g(y,\eta)\cdot g(y,\eta^{p})\cdots g\left(y,\eta^{p^{f-1}}\right),\]
as a symmetric function of the \(f\) conjugate numbers \(\eta^{p^{k}}\), is a polynomial in \(y\) of degree \(\lambda=ef\) with \Sp{rational} \(p\)-adic coefficients, and it has the divisor \(g(y,\eta)\) in common with the irreducible function \(G(y)\) of degree \(\lambda\). So we must have \(G(y)=\overline{G}(y)\), once we also take into account that the coefficients of \(y^{\lambda}\) in both functions are one. Thus we have the equation
\[G(y)=g(y,\eta)\cdot g(y,\eta^{p})\cdots g\left(y,\eta^{p^{f-1}}\right),\tag{8}\]
that is, the \(\lambda\) conjugate \(p\)-adic numbers \(\beta_1\), \(\beta_2\), \(\cdots\) \(\beta_{\lambda}\) are identical to the roots of the \(f\) equations of degree \(e\),
\[\EqKey{en-eq-1213-9}g\left(y,\eta^{p^{k}}\right)=0\quad (k=0,1,\cdots f-1).\tag{9}\]

\NFolio{HN08}{211}All these \(ef\) roots are distinct, since the same is true of the numbers \(\beta_1\), \(\cdots\) \(\beta_{\lambda}\) to which they are equal. It follows easily that the \(f\) equations of degree \(e\) in \Go{en-eq-1213-9}{(9)} are irreducible within the coefficient field \(K(\eta)\). We need only prove this for one of these \(f\) equations, say the first. For if, for example, the last one split into two factors of lower degree, then from the equation
\[g\left(y,\eta^{p^{f-1}}\right)=g_1(y,\eta)g_2(y,\eta)\]
the permitted replacement of \(\eta\) by \(\eta^{p}\) would give
\[g(y,\eta)=g_1(y,\eta^{p})g_2(y,\eta^{p}),\]
and so \(g(y,\eta)\) would also be decomposable.

Now suppose that \(g(y,\eta)\) is decomposable and that
\[g(y,\eta)=h(y,\eta)\cdot k(y,\eta)\]
is a decomposition of this function into two factors of lower degree. If then \(\beta_1^{(0)}\) is a root of the equation \(h(y,\eta)=0\), the equation \(h(\beta_1^{(0)},\eta)=0\) must remain true if \(\beta_1^{(0)}\) is replaced by the \(e\) conjugate roots \(\beta_2^{(0)}\), \(\cdots\) \(\beta_e^{(0)}\). And since these are all distinct, the assumption that \(g(y,\eta)\) has a divisor of lower degree is false. Thus we have, first, the theorem:

The irreducible function \(G(y)\) of degree \(\lambda\) with rational \(p\)-adic coefficients that an arbitrary number \(\beta\) of the field \(K(\alpha)\) satisfies for the domain of a prime divisor \(\mathfrak{p}\) of \(p\) splits, on adjoining the coefficient field \(K(\eta)\), into \(f\) irreducible conjugate factors of degree \(e\).

Now let, in general,
\[\beta_1^{(k)},\beta_2^{(k)},\cdots\beta_e^{(k)}\]
be the \(e\) roots of the irreducible equation
\[g\left(y,\eta^{p^{k}}\right)=(y-\beta_1^{(k)})(y-\beta_2^{(k)})\cdots(y-\beta_e^{(k)})=0.\]
Since the left-hand side of this equation is obtained from
\[g(y,\eta)=(y-\beta_1^{(0)})(y-\beta_2^{(0)})\cdots(y-\beta_e^{(0)})\]
by replacing \(\eta\) with \(\eta^{p^{k}}\), its roots are obtained from the series \(\beta_i^{(0)}\) by the same substitution. If we make \NFolio{HN08}{212}this substitution in the roots \(\beta_1^{(0)}\), \(\cdots\) \(\beta_e^{(0)}\) in \Go{en-eq-1212-5}{(5)}, we get the following representation for the subcycle belonging to \(g\left(y,\eta^{p^{k}}\right)\):
\[\EqKey{en-eq-1217-10}\left.\begin{aligned}\beta_1^{(k)}&=\eta_0^{p^{k}}+\eta_1^{p^{k}}\pi_1^{(k)}+\eta_2^{p^{k}}{\pi_1^{(k)}}^{2}+\cdots\\ \beta_2^{(k)}&=\eta_0^{p^{k}}+\eta_1^{p^{k}}\pi_2^{(k)}+\eta_2^{p^{k}}{\pi_2^{(k)}}^{2}+\cdots\\ \vdots\\ \beta_e^{(k)}&=\eta_0^{p^{k}}+\eta_1^{p^{k}}\pi_e^{(k)}+\eta_2^{p^{k}}{\pi_e^{(k)}}^{2}+\cdots,\end{aligned}\right.\quad (\mathfrak{p}).\tag{10}\]
Here the corresponding primes \(\pi_1^{(k)}\), \(\pi_2^{(k)}\), \(\cdots\) \(\pi_e^{(k)}\) are the \(e\) conjugate roots of the equation
\[\EqKey{en-eq-1217-11}\psi\left(x,\eta^{p^{k}}\right)=x^{e}+pc_{e-1}^{(k)}x^{e-1}+\cdots+pc_0^{(k)}=0,\tag{11}\]
whose left-hand side is obtained from \Go{en-eq-1212-4}{(4)} by replacing \(\eta\) with \(\eta^{p^{k}}\). This gives the theorem:

If \(\mathfrak{p}\) is a prime divisor for the field \(K(\alpha)\) of a real prime number \(p\), of order \(e\) and degree \(f\), and \(\beta\) is a number of this field, then on adjoining the coefficient field \(K(\eta)\) the cycle of \(ef\) conjugate algebraic \(p\)-adic numbers belonging to \(\mathfrak{p}\) splits into \(f\) subcycles
\[\EqKey{en-eq-1218-12}\begin{array}{lll}\beta_1^{(0)},&\beta_2^{(0)},&\cdots\beta_e^{(0)}\\ \beta_1^{(1)},&\beta_2^{(1)},&\cdots\beta_e^{(1)}\\ \vdots&&\\ \beta_1^{(f-1)},&\beta_2^{(f-1)},&\cdots\beta_e^{(f-1)}\end{array},\tag{12}\]
each consisting of \(e\) \(p\)-adic numbers conjugate for the domain of \(K(\eta)\). The \(e\) numbers \(\beta_1^{(k)}\), \(\cdots\) \(\beta_e^{(k)}\) of such a subcycle are obtained from the first, \(\beta_1^{(k)}\), by replacing the expansion number \(\pi_1^{(k)}\) by its conjugates \(\pi_2^{(k)}\), \(\cdots\) \(\pi_e^{(k)}\) for the domain of \(K(\eta)\), and the numbers of all \(f\) subcycles are obtained from the corresponding numbers of the first cycle by substituting the conjugate numbers \(\eta^{p}\), \(\eta^{p^{2}}\), \(\cdots\) \(\eta^{p^{f-1}}\) in turn for \(\eta\).

The expansions \Go{en-eq-1217-10}{(10)} of the \(e\) roots \((\beta_1^{(k)},\beta_2^{(k)},\cdots\beta_e^{(k)})\) are obtained from the corresponding series \Go{en-eq-1212-5}{(5)} for \((\beta_1^{(0)},\beta_2^{(0)},\cdots\beta_e^{(0)})\) by replacing the coefficients \(\eta_0\), \(\eta_1\), \(\eta_2\), \(\cdots\) in those series by their \((p^{k})\)th powers and at the same time replacing the roots \((\pi_1^{(0)},\cdots\pi_e^{(0)})\) of the equation \(\psi(x,\eta)=0\) in \Go{en-eq-1212-4}{(4)} by the roots \((\pi_1^{(k)},\cdots\pi_e^{(k)})\) of the equation \(\psi\left(x,\eta^{p^{k}}\right)=0\) in \Go{en-eq-1217-11}{(11)}, whose left-hand \NFolio{HN08}{213}side is obtained from the preceding one by the same replacement of the units \(\eta\) by their \((p^{k})\)th powers. For this reason, to extend consistently the notation introduced at the top of p. 195, I will sometimes also denote the \(ef\) conjugate \(p\)-adic series \Go{en-eq-1218-12}{(12)} by
\[\begin{array}{lll}\beta_1,&\beta_2,&\cdots\beta_e,\\ \beta_1^{(p)},&\beta_2^{(p)},&\cdots\beta_e^{(p)},\\ \vdots&&\\ \beta_1^{(p^{f-1})},&\beta_2^{(p^{f-1})},&\cdots\beta_e^{(p^{f-1})}\end{array}.\tag{12a}\]

\selectlanguage{english}\frenchspacing
\UnitStart{B9}{CHAPTER 9}{Fundamental system and discriminant}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~214--260}
\PaperTitle{\NFolio{HN08}{214}Chapter Nine.\NL The Representation of Algebraic Integers by a Fundamental System and the Determination of the Discriminant of the Field. The Ideal Belonging to a Divisor.}
\Head{\SecKey{B9-s1}\HeadMark{B9-h1220}{§ 1. Simplifying the Problem}§ 1. Simplifying the Problem.}
I now turn to a closer investigation of the algebraic integers of a field \(K(\alpha)\), in particular of their representation by a fundamental system, so that I can then explain the properties of these fundamental systems and how the corresponding discriminants of the fields are made up.

Since an algebraic number of the field \(K(\alpha)\) is an algebraic integer if and only if it is integral with respect to every prime divisor \(\mathfrak{p}\) of this field, the problem at hand reduces to the simpler one of representing, by a fundamental system modulo \(\mathfrak{p}\), all the algebraic numbers of \(K(\alpha)\) that are integral for the domain of a prime factor \(\mathfrak{p}\).

Let \(\mathfrak{p}\) again be a prime divisor belonging to the real prime number \(p\), of order \(e\) and degree \(f\), and let \(ef=\lambda\). If then \(\beta\) is any number of the field \(K(\alpha)\) and \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\lambda}\) are the \(\lambda\) conjugate algebraic \(p\)-adic numbers belonging to \(\mathfrak{p}\), they always satisfy an algebraic equation of degree \(\lambda\) with rational \(p\)-adic coefficients, whose left-hand side is either itself irreducible or a power of an irreducible function. By the theorem proved on p. 132, we can then always determine a system of \(\lambda\) algebraic integers
\[\EqKey{en-eq-1223-1}\eta^{(1)},\eta^{(2)},\ldots\eta^{(\lambda)}\tag{1}\]
of the field \(K(\alpha)\) such that every other integer \(\gamma\) can be represented in just one way in the form
\[\gamma=u_1\eta^{(1)}+u_2\eta^{(2)}+\cdots+u_{\lambda}\eta^{(\lambda)}\tag{1a}\]
with \Sp{integral} rational \(p\)-adic coefficients. Such a system will be called \Sp{a fundamental system for the domain} \NFolio{HN08}{215}\Sp{of \(\mathfrak{p}\)}. A system of \(\lambda\) algebraic integers is such a fundamental system for the domain of \(\mathfrak{p}\) if and only if the discriminant formed from its conjugates,
\[D(\eta^{(1)},\eta^{(2)},\cdots\eta^{(\lambda)})=\begin{vmatrix}\eta_1^{(1)},&\eta_1^{(2)},&\ldots&\eta_1^{(\lambda)}\\ \eta_2^{(1)},&\eta_2^{(2)},&\ldots&\eta_2^{(\lambda)}\\ \vdots&&&\\ \eta_{\lambda}^{(1)},&\eta_{\lambda}^{(2)},&\ldots&\eta_{\lambda}^{(\lambda)}\end{vmatrix}^{2},\]
is divisible by as low a power of \(p\) as possible. The power of \(p\) contained in \(D(\eta^{(1)},\eta^{(2)},\ldots\eta^{(\lambda)})\) will be called \Sp{the discriminant divisor of the field \(K(\alpha)\) belonging to \(\mathfrak{p}\)} and, subject to a small change to be specified later, denoted by \(D(\mathfrak{p})\). Such a discriminant divisor belongs to every prime divisor \(\mathfrak{p}\). It will now turn out that the discriminant of the field, which it is the chief task of this chapter to determine, is equal, apart from its sign, to the product \(\Pi D(\mathfrak{p})\) of the discriminant divisors belonging to all the prime factors \(\mathfrak{p}\). For this reason, in the next two sections we will determine a fundamental system \Go{en-eq-1223-1}{(1)} for a prime divisor \(\mathfrak{p}\) and use it to find the corresponding discriminant divisor \(D(\mathfrak{p})\).

\Head{\SecKey{B9-s2}\HeadMark{B9-h1224}{§ 2. Determining the Discriminant Divisor D(p) When the Degree f or the Order e of the Prime Divisor p Is One}§ 2. Determining the Discriminant Divisor \(D(\mathfrak{p})\) When the Degree \(f\) or the Order \(e\) of the Prime Divisor \(\mathfrak{p}\) Is One.}
I first consider the simplest case, in which the prime divisor \(\mathfrak{p}\) is not a ramification divisor, so that its order is \(e=1\) and hence \(\lambda=f\). In this case \(p\) itself is a prime for the domain of \(\mathfrak{p}\), and the \(f\) \(p\)-adic algebraic numbers conjugate to a number \(\beta\) for the domain of \(\mathfrak{p}\),
\[\begin{array}{llll}\beta_1&=\eta_0&+\eta_1p&+\eta_2p^{2}+\cdots,\\ \beta_2&=\eta_0^{p}&+\eta_1^{p}p&+\eta_2^{p}p^{2}+\cdots,\\ \vdots&&&\\ \beta_f&=\eta_0^{p^{f-1}}&+\eta_1^{p^{f-1}}p&+\eta_2^{p^{f-1}}p^{2}+\cdots\end{array},\tag{1}\]
proceed in integral powers of \(p\), with coefficients that are conjugate \((p^{f}-1)\)th roots of unity.

Now let \(\eta\) be a primitive \((p^{f}-1)\)th root of unity. Its \(f\) conjugates \(\eta\), \(\eta^{p}\), \(\eta^{p^{2}}\), \(\ldots\) \(\eta^{p^{f-1}}\) are therefore all distinct, and hence incongruent modulo \(p\). The \(f\) powers \((1,\penalty300 \eta,\penalty300 \eta^{2},\penalty300 \ldots\eta^{f-1})\) then form a fundamental system modulo \(\mathfrak{p}\), for their discriminant, \NFolio{HN08}{216}\[D(\eta)=\begin{vmatrix}1,&\eta,&\eta^{2},&\ldots&\eta^{f-1}\\ 1,&\eta^{p},&\eta^{2p},&\ldots&\eta^{(f-1)p}\\ \vdots&&&&\\ 1,&\eta^{p^{f-1}},&\eta^{2p^{f-1}},&\ldots&\eta^{(f-1)p^{f-1}}\end{vmatrix}^{2}=\pm\prod\limits_{i\gtrless k}\left(\eta^{p^{i}}-\eta^{p^{k}}\right),\]
is certainly divisible by as low a power of \(p\) as possible, since it does not contain \(p\) at all. We thus have the theorem:

If \(\mathfrak{p}\) is a prime divisor of \(K(\alpha)\) of degree \(f\) and order one, and \(\eta\) is a primitive \((p^{f}-1)\)th root of unity, then the \(f\) algebraic integers
\[1,\eta,\ldots\eta^{f-1}\tag{2}\]
always form a fundamental system modulo \(\mathfrak{p}\) for the field \(K(\alpha)\); that is, every algebraic integer \(\gamma\) of \(K(\alpha)\) can be written uniquely in the form
\[\gamma=u_0+u_1\eta+u_2\eta^{2}+\cdots+u_{f-1}\eta^{f-1}\tag{2a}\]
with integral \(p\)-adic coefficients \(u_i\). The discriminant \(D(\eta)\) of the fundamental system is not divisible by the prime factor \(\mathfrak{p}\) at all; that is, the discriminant divisor \(D(\mathfrak{p})\) belonging to \(\mathfrak{p}\) is one in this case.

In \Go{en-B9-s7}{§ 7} of the sixth chapter, on p. 151, we proved that \(\mathfrak{p}\) is not a ramification divisor of the field \(K(\alpha)\) if the corresponding discriminant divisor \(D(\mathfrak{p})\) is one. We have just proved the converse, announced on p. 152, and can now state the important theorem:

A divisor \(\mathfrak{p}\) is not a ramification divisor in the field \(K(\alpha)\) if and only if its discriminant divisor \(D(\mathfrak{p})\) is one.

I now consider the second special case, in which the order \(e\) of the divisor \(\mathfrak{p}\) is arbitrary but its degree is \(f=1\). The coefficient field \(K(\eta)\) is then simply the field of rational numbers, and the \(\lambda=e\) \(p\)-adic numbers conjugate to an algebraic integer \(\beta\) for the domain of \(\mathfrak{p}\) have the following form:
\[\begin{aligned}\beta_1&=b_0+b_1\pi_1+b_2\pi_1^{2}+\cdots,\\ \beta_2&=b_0+b_1\pi_2+b_2\pi_2^{2}+\cdots,\\ \vdots\\ \beta_e&=b_0+b_1\pi_e+b_2\pi_e^{2}+\cdots.\end{aligned}\]
Here the coefficients \(b_i\) are either numbers in the sequence \(0\), \(1\), \(\cdots\) \(p-1\), or, if we prefer, uniquely determined \((p-1)\)th roots \NFolio{HN08}{217}of unity or zero, and \(\pi_1\), \(\pi_2\), \(\ldots\) \(\pi_e\) are the \(e\) conjugate roots of a certain reduced equation
\[\EqKey{en-eq-1230-3}\psi(x)=x^{e}+pc_{e-1}x^{e-1}+\cdots+pc_0=0\tag{3}\]
with rational integer coefficients \(c_i\). In this case the following important theorem is easy to prove:

If \(\mathfrak{p}\) is a prime divisor of \(K(\alpha)\) of degree one and \(\pi\sim p^{\frac{1}{e}}\) is a prime of \(K(\alpha)\) belonging to \(\mathfrak{p}\), then the \(e\) algebraic integers
\[\EqKey{en-eq-1231-4}1,\pi,\pi^{2},\ldots\pi^{e-1}\tag{4}\]
form a fundamental system modulo \(\mathfrak{p}\) for \(K(\alpha)\); that is, every algebraic number \(\beta\) of this field that is integral modulo \(\mathfrak{p}\) can be written uniquely in the form
\[\EqKey{en-eq-1231-4a}\beta=u_0+u_1\pi+u_2\pi^{2}+\cdots+u_{e-1}\pi^{e-1}\tag{4a}\]
with integral rational \(p\)-adic coefficients \(u_i\).

Since \(\pi\) is a root of the equation \Go{en-eq-1230-3}{(3)} of degree \(e\), which is irreducible for the domain of \(p\), every number \(\beta\), integer or fraction, can first of all be written uniquely in the form \Go{en-eq-1231-4a}{(4a)} with rational \(p\)-adic coefficients \(u_i\). All that remains is to show that these coefficients are integral if and only if \(\beta\) is an algebraic integer, that is, divisible by a nonnegative power of \(\mathfrak{p}\). But this is very easy to see. For a given number \(\beta\), suppose that \(u_i\pi^{i}\) is the one of the \(e\) summands of \(\beta\) whose order number \(\varrho_i\) is smallest. Then \(\beta\) has that same order number, for the \(e\) products \(u_k\pi^{k}\) have different order numbers, just as in \Go{en-eq-1308-7b}{(7b)} on p. 199, so the initial term of \(u_i\pi^{i}\) cannot cancel against any other. Thus \(\beta\) is an algebraic integer modulo \(\mathfrak{p}\) if and only if the order number \(\varrho_i\) of this term \(u_i\pi^{i}\) is zero or positive, and this is the case only if the coefficient \(u_i\) has nonnegative order with respect to \(p\). For if \(u_i=\frac{v_i}{p}\) were divided by even the first power of \(p\), then surely the product
\[u_i\pi^{i}=\frac{v_i\pi^{i}}{p}\sim\frac{v_i}{\pi^{e-i}}\]
would have a negative order number. In the same way it now follows that all the coefficients \(u_k\) of the other powers of \(\pi\) in \Go{en-eq-1231-4a}{(4a)} must be integral \(p\)-adic \NFolio{HN08}{218}numbers, and this completes the proof of our assertion.

Here too I ask how large the corresponding discriminant divisor \(D(\mathfrak{p})\) is, that is, by what power of \(p\) the discriminant
\[D(\pi)=\begin{vmatrix}1,&\pi_1,&\pi_1^{2},&\ldots&\pi_1^{e-1}\\ 1,&\pi_2,&\pi_2^{2},&\ldots&\pi_2^{e-1}\\ \vdots&&&&\\ 1,&\pi_e,&\pi_e^{2},&\ldots&\pi_e^{e-1}\end{vmatrix}^{2}=\pm\prod\limits_{i\gtrless k}(\pi_i-\pi_k)\tag{5}\]
of the fundamental system \Go{en-eq-1231-4}{(4)} is exactly divisible. Since each of the \(e(e-1)\) differences \((\pi_i-\pi_k)\) is divisible by at least the first power of \(\mathfrak{p}\), \(D(\pi)\) contains at least the power
\[\mathfrak{p}^{e(e-1)}\sim p^{e-1};\tag{5a}\]
and it is easy to show that if \(e\) is not divisible by \(p\), this is also the highest power of \(p\) contained in \(D(\pi)\).

Indeed, by \Go{en-eq-1308-7b}{(7b)} and \Go{en-eq-1246-6a}{(6a)} on p. 105,
\[\EqKey{en-eq-1234-6}D(\pi)=(-1)^{\frac{e(e-1)}{2}}n_{\mathfrak{p}}(\psi'(\pi_1)).\tag{6}\]
Now if \(e\) is not divisible by \(p\), we can take \(\psi(x)\) in the reduced form
\[\EqKey{en-eq-1234-7}\psi(x)=x^{e}-\omega p,\tag{7}\]
where \(\omega\) denotes a certain \((p-1)\)th root of unity. Thus
\[n_{\mathfrak{p}}(\psi'(\pi_1))=n_{\mathfrak{p}}(e\pi_1^{e-1})=e^{e}(n(\pi_1))^{e-1},\]
and since equation \Go{en-eq-1234-7}{(7)} for \(\pi_1\) gives
\[n(\pi_1)=(-1)^{e-1}\omega p,\]
we readily find in the end that
\[D(\pi)=(-1)^{\frac{(e-1)(e-2)}{2}}e^{e}\omega^{e-1}p^{e-1},\tag{8}\]
and therefore
\[D(\mathfrak{p})=p^{e-1}.\]
This completes the proof of our assertion.

But the equation found in \Go{en-eq-1234-6}{(6)},
\[D(\pi)=(-1)^{\frac{e(e-1)}{2}}n_{\mathfrak{p}}(\psi'(\pi_1)),\]
\NFolio{HN08}{219}also determines the discriminant of the field completely when \(e\) is divisible by a power of \(p\). To do this I form the derivative
\[\psi'(\pi_1)=e{\pi_1}^{e-1}+p(e-1)c_{e-1}\pi_1^{e-2}+\cdots+ pic_i\pi_1^{i-1}+\cdots+pc_1\tag{9}\]
and expand it in ascending powers of \(\pi_1\). Since the \(e\) individual terms of \(\psi'(\pi_1)\) again all have different orders with respect to \(\mathfrak{p}\), no terms of lowest order can cancel. If, then, we put
\[\psi'(\pi_1)=c_{\overline{e}-1}\pi_1^{\overline{e}-1}+c_{\overline{e}}\pi_1^{\overline{e}}+\cdots,\tag{9a}\]
the initial term of \(\psi'(\pi_1)\) is simply the initial term of the summand of lowest order,
\[pic_i\pi_1^{i-1},\]
in \(\psi'(\pi_1)\), which can be specified at once in each case. If we now take the norm of \(\psi'(\pi_1)\) and note that
\[n_{\mathfrak{p}}(\pi_1)=(-1)^{e}pc_0,\]
we find for \(D(\pi)\), and thus for \(D(\mathfrak{p})\), the values
\[D(\pi)=(-1)^{\frac{e(e-1)}{2}}c_{\overline{e}-1}^{e}((-1)^{e}pc_0)^{\overline{e}-1}+\cdots,\]
\[D(\mathfrak{p})=p^{\overline{e}-1}.\tag{10}\]

The number \(\overline{e}\), that is, the order number of \(\psi'(\pi)\) increased by one, will be called \Sp{the order of ramification of the divisor \(\mathfrak{p}\)}. In general \(\overline{e}\) is equal to the order \(e\) of the prime divisor \(\mathfrak{p}\); this is in fact the case if and only if \(e\) is not divisible by \(p\). For then \(\psi'(\pi_1)=e\pi_1^{e-1}\), so it is exactly divisible by \(\mathfrak{p}^{e-1}\). If, on the other hand, \(e=p^{s}e_0\) contains a power of \(p\) as a divisor, then \(\overline{e}>e\), and it is easy to show that the integer \(\overline{e}\) must always lie between the two bounds
\[e+1\text{ and }(s+1)e.\]
Indeed, the greatest value that the order of ramification \(\overline{e}\) can take occurs when the initial term \(e\pi_1^{e-1}=p^{s}e_0\pi_1^{e-1}\) in \(\psi'(\pi_1)\) is the term of lowest order; then
\[\overline{e}=(s+1)e.\]
The smallest value occurs when the coefficient \(c_1\) in the last term \(pc_1\) of \(\psi'(\pi_1)\) is a unit. In that case we do have \(\overline{e}-1=e\), so \(\overline{e}=e+1\). We thus reach the final result:

\NFolio{HN08}{220}If \(\mathfrak{p}\) is a prime divisor of \(K(\alpha)\) of degree one and order \(e\), then its discriminant divisor \(D(\mathfrak{p})\) is always equal to \(p^{\overline{e}-1}\), where \(\overline{e}\) denotes the order of ramification of \(\mathfrak{p}\). The order of ramification \(\overline{e}\) is equal to the order \(e\) of \(\mathfrak{p}\) if and only if \(e\) is not divisible by \(p\). If, on the other hand, \(e=p^{s}e_0\), then \(\overline{e}\) is an integer between the two bounds \(e+1\) and \((s+1)e\), and in each case it can easily be determined from the equation for \(\pi\).

\Head{\SecKey{B9-s3}\HeadMark{B9-h1238}{§ 3. Determining the Discriminant Divisor D(p) for an Arbitrary Prime Divisor p}§ 3. Determining the Discriminant Divisor \(D(\mathfrak{p})\) for an Arbitrary Prime Divisor \(\mathfrak{p}\).}
I now examine the most general case, in which the order \(e\) and the degree \(f\) of \(\mathfrak{p}\) are arbitrary integers. Every number of the field \(K(\alpha)\) then satisfies, for the domain of \(\mathfrak{p}\), an equation of degree \(e\),
\[g(x,\eta)=0\quad (\mathfrak{p}),\tag{1}\]
whose coefficients are \(p\)-adic numbers of the coefficient field \(K(\eta)\). Thus, following exactly the method set out on p. 111 and the following pages, we can first choose a fundamental system for the domain of \(\mathfrak{p}\) \Sp{with respect to} \(K(\eta)\), that is, a system of \(e\) integers of \(K(\alpha)\),
\[\xi^{(1)},\xi^{(2)},\cdots\xi^{(e)},\tag{2}\]
such that all numbers of this field that are integral modulo \(\mathfrak{p}\) can be written uniquely in the form
\[U_1\xi^{(1)}+U_2\xi^{(2)}+\cdots+U_e\xi^{(e)}\tag{2a}\]
with integral coefficients of \(K(\eta)\). Here too it is easy to find such a system: if \(\pi\) is a prime modulo \(\mathfrak{p}\), then once again
\[\EqKey{en-eq-1239-2b}1,\pi,\pi^{2},\cdots\pi^{e-1}\tag{2b}\]
is such a fundamental system. For since \(\pi\) satisfies an irreducible equation of degree \(e\) in \(K(\eta)\), every number \(\beta\) of \(K(\alpha)\), integer or fraction, can be written uniquely in the form
\[\EqKey{en-eq-1239-2c}\beta=U_0+U_1\pi+\cdots+U_{e-1}\pi^{e-1}\tag{2c}\]
with integral or fractional \(p\)-adic coefficients of \(K(\eta)\); and since here too all \(e\) products \(U_i\pi^{i}\) have different order numbers, \NFolio{HN08}{221}the order number of \(\beta\) is again equal to the lowest order of those \(e\) products. Thus, for \(\beta\) to be an algebraic integer, none of these products may have a negative order number; that is, \(\beta\) is an algebraic integer if and only if all the coefficients \(U_i\) are \Sp{integral} \(p\)-adic numbers of \(K(\eta)\). So the system \Go{en-eq-1239-2b}{(2b)} really is a fundamental system with respect to the coefficient field \(K(\eta)\).

Now let
\[\EqKey{en-eq-1240-3}\begin{aligned}\psi(x,\eta)&=x^{e}+pc_{e-1}^{(0)}x^{e-1}+\cdots+pc_0^{(0)}\\&=(x-\pi_1^{(0)})(x-\pi_2^{(0)})\cdots(x-\pi_e^{(0)})\quad (\mathfrak{p})\end{aligned}\tag{3}\]
be the equation satisfied by \(\pi=\pi_1^{(0)}\) together with its conjugates. Then again the discriminant
\[D(\pi^{(0)})=\left|1,\pi_i^{(0)},{\pi_i^{(0)}}^{2},\cdots{\pi_i^{(0)}}^{e-1}\right|^{2}\quad (i=1,2,\cdots e)\tag{3a}\]
of this fundamental system is exactly divisible by
\[p^{\overline{e}-1},\]
where \(\overline{e}\) is the order of ramification of \(\mathfrak{p}\), that is, \(\overline{e}-1\) is the order number of \(\psi'(\pi,\eta)\) with respect to \(\mathfrak{p}\). Here too \(\overline{e}-1\) is then simply the order number of the element \(pic_i^{(0)}\pi^{i-1}\) of lowest order in \(\psi'(\pi,\eta)\). More generally, if
\[\psi\left(x,\eta^{p^{k}}\right)=x^{e}+pc_{e-1}^{(k)}x^{e-1}+\cdots+pc_0^{(k)}=(x-\pi_1^{(k)})\cdots(x-\pi_e^{(k)})=0\]
is the equation conjugate to \Go{en-eq-1240-3}{(3)} that the \(e\) conjugate primes of the \(k\)th subcycle satisfy, and
\[D(\pi^{(k)})=\left|1,\pi_i^{(k)},{\pi_i^{(k)}}^{2},\cdots{\pi_i^{(k)}}^{e-1}\right|^{2}\tag{3b}\]
is its discriminant, then this discriminant too is exactly divisible by \(p^{\overline{e}-1}\). For the term \(pic_i^{(k)}{\pi^{(k)}}^{i-1}\) conjugate to \(pic_i^{(0)}{\pi^{(0)}}^{i-1}\) likewise has the lowest order number among the \(e\) summands of \(\psi'\left(\pi^{(k)},\eta^{p^{k}}\right)\), and its order number is also \(\overline{e}-1\).

From the fundamental system \((1,\pi,\cdots\pi^{e-1})\) for the coefficient field \(K(\eta)\) it is now easy to find a fundamental system for the domain of rational \(p\)-adic numbers. We need only note that each of the integral algebraic coefficients \(U_i\) in \Go{en-eq-1239-2c}{(2c)} can be written uniquely in the form
\[U=u_0+u_1\eta+\cdots+u_{f-1}\eta^{f-1}\]
\NFolio{HN08}{222}with integral rational \(p\)-adic coefficients \(u_k\), where \(\eta\) denotes a primitive \((p^{f}-1)\)th root of unity. If we write all \(e\) coefficients \(U_i\) in \Go{en-eq-1239-2c}{(2c)} in this form, it follows at once that all and only the algebraic integers can be written uniquely as homogeneous linear functions of the \(ef=\lambda\) numbers
\[\EqKey{en-eq-1241-4}1,\eta,\cdots\eta^{f-1};\pi,\pi\eta,\cdots\pi\eta^{f-1};\cdots\pi^{e-1},\pi^{e-1}\eta,\cdots\pi^{e-1}\eta^{f-1}\tag{4}\]
with integral rational \(p\)-adic coefficients. These numbers therefore form a fundamental system modulo \(\mathfrak{p}\) for the field \(K(\alpha)\).

It is now easy to find the power of \(\mathfrak{p}\) contained in the discriminant of the field in this general case too. To do this I form the determinant from the \(\lambda^{2}\) algebraic numbers conjugate to the elements \Go{en-eq-1241-4}{(4)}; its square, of course, is the discriminant of the field with respect to \(\mathfrak{p}\). If, in general, \((\pi_1^{(i)},\pi_2^{(i)},\cdots\pi_e^{(i)})\) for \((i=0,1,\cdots f-1)\) are the numbers conjugate to \(\pi\), and we denote the conjugate numbers \(\left(\eta,\eta^{p},\cdots\eta^{p^{f-1}}\right)\) for short by \((\eta^{(0)},\eta^{(1)},\ldots\eta^{(f-1)})\), we get the following determinant:
\[\EqKey{en-eq-1242-4a}\Delta(\eta,\pi)=\left|\left({\eta^{(i)}}^{l}\cdot{\pi_k^{(i)}}^{m}\right)\right|=\begin{vmatrix}\ldots&{\eta^{(0)}}^{l}{\pi_1^{(0)}}^{m}&\ldots\\ \hdotsfor{3}\\ \ldots&{\eta^{(0)}}^{l}{\pi_e^{(0)}}^{m}&\ldots\\ \ldots&{\eta^{(1)}}^{l}{\pi_1^{(1)}}^{m}&\ldots\\ \hdotsfor{3}\\ \ldots&{\eta^{(1)}}^{l}{\pi_e^{(1)}}^{m}&\ldots\\ \hdotsfor{3}\\ \hdotsfor{3}\\ \ldots&{\eta^{(f-1)}}^{l}{\pi_1^{(f-1)}}^{m}&\ldots\\ \hdotsfor{3}\\ \ldots&{\eta^{(f-1)}}^{l}{\pi_e^{(f-1)}}^{m}&\ldots\end{vmatrix}\begin{array}{l}\left.\begin{matrix}\\ \\ \\ \end{matrix}\right\}e\text{ rows}\\ \left.\begin{matrix}\\ \\ \\ \end{matrix}\right\}e\text{ rows}\\ \\ \\ \left.\begin{matrix}\\ \\ \\ \end{matrix}\right\}e\text{ rows}\end{array}\quad \begin{pmatrix}i,l=0,1,\cdots f-1\\ m=0,1,\cdots e-1\\ k=1,2,\cdots e\end{pmatrix}.\tag{4a}\]
This determinant splits into \(f\) partial systems of \(e\) rows each. Consider any one of these systems, say the first. We see at once that two of its rows, say the \(i\)th and the \(k\)th, become equal as soon as we set the corresponding \(\pi_i^{(0)}=\pi_k^{(0)}\). It follows that every determinant of order \(e^{\text{ter}}\) formed from this first partial system has the same property and is therefore divisible by each of the differences \(\pi_i^{(0)}-\pi_k^{(0)}\), and hence by their product: \NFolio{HN08}{223}\[\pm\prod\limits_{i>k}(\pi_i^{(0)}-\pi_k^{(0)})=\begin{vmatrix}1,&\pi_1^{(0)},&\ldots&{\pi_1^{(0)}}^{e-1}\\ 1,&\pi_2^{(0)},&\ldots&{\pi_2^{(0)}}^{e-1}\\ \hdotsfor{4}\\ 1,&\pi_e^{(0)},&\ldots&{\pi_e^{(0)}}^{e-1}\end{vmatrix}=\left|{\pi_k^{(0)}}^{m}\right|.\tag{4b}\]

Now by Laplace's theorem on determinants, \(\Delta(\eta,\pi)\) can be expressed as a homogeneous linear function of all the determinants of order \(e\) that can be formed from that first partial system. So \(\Delta(\eta,\pi)\) itself is also divisible by that product of differences.

The same argument, applied to the second partial system of \(\Delta(\eta,\pi)\), shows that \(\Delta(\eta,\pi)\) is also divisible by the determinant
\[\left|{\pi_k^{(1)}}^{m}\right|.\tag{4c}\]
Continuing in the same way gives the following determinant identity:
\[\EqKey{en-eq-1244-5}\left|{\eta^{(i)}}^{l}\cdot{\pi_k^{(i)}}^{m}\right|=G(\eta^{(i)})\cdot\left|{\pi_k^{(0)}}^{m}\right|\cdot\left|{\pi_k^{(1)}}^{m}\right|\cdots\left|{\pi_k^{(f-1)}}^{m}\right|,\tag{5}\]
where \(G(\eta^{(i)})\) must be a polynomial with integer coefficients in the \(\eta^{(i)}\) alone, as we see by comparing the degrees in any one of the elements \(\pi_k^{(i)}\). For the determinant on the left is obviously of degree at most \(e-1\) in each element \(\pi_k^{(i)}\), while in the determinants \(\left|{\pi_k^{(i)}}^{m}\right|\) each of their elements occurs to exactly the \((e-1)\)st power.

To determine the remaining factor \(G(\eta^{(0)},\eta^{(1)},\cdots\eta^{(f-1)})\) in \Go{en-eq-1244-5}{(5)}, which is entirely independent of the elements \(\pi_k^{(i)}\), I can give these latter elements any particular values I please, provided only that the determinants \(\left|{\pi_k^{(i)}}^{m}\right|\) on the right do not vanish. This condition is met if I take the \(f\) cycles
\[(\pi_1^{(0)},\ldots\pi_e^{(0)}),(\pi_1^{(1)},\ldots\pi_e^{(1)}),\ldots(\pi_1^{(f-1)},\ldots\pi_e^{(f-1)})\]
to be equal, so that a single cycle
\[(\pi_1,\pi_2,\ldots\pi_e)\]
of \(e\) distinct elements occurs \(f\) times.

I now set \(\pi_k^{(i)}=\pi_k\) throughout the determinant \Go{en-eq-1242-4a}{(4a)} and rearrange its rows, writing the \(f\) rows that contain \(\pi_1\) first, then the rows that contain \(\pi_2\), and so on. This gives a new expression for the determinant, which has changed at most in sign: \NFolio{HN08}{224}\[\EqKey{en-eq-1246-6}\pm\left|{\eta^{(i)}}^{l}{\pi_k}^{m}\right|=\begin{vmatrix}1,&\eta^{(0)},&\ldots{\eta^{(0)}}^{f-1};&\pi_1,\ldots\pi_1{\eta^{(0)}}^{f-1};&\ldots\\ 1,&\eta^{(1)},&\ldots{\eta^{(1)}}^{f-1};&\pi_1,\ldots\pi_1{\eta^{(1)}}^{f-1};&\ldots\\ \vdots&&&&\\ 1,&\eta^{(f-1)},&\ldots{\eta^{(f-1)}}^{f-1};&\pi_1,\ldots\pi_1{\eta^{(f-1)}}^{f-1};&\ldots\\ 1,&\eta^{(0)},&\ldots{\eta^{(0)}}^{f-1};&\pi_2,\ldots\pi_2{\eta^{(0)}}^{f-1};&\ldots\\ \vdots&&&&\\ 1,&\eta^{(f-1)},&\ldots{\eta^{(f-1)}}^{f-1};&\pi_2,\ldots\pi_2{\eta^{(f-1)}}^{f-1};&\ldots\\ \hdotsfor{5}\end{vmatrix}\begin{array}{l}\left.\begin{matrix}\\ \\ \\ \\ \end{matrix}\right\}f\text{ rows.}\\ \left.\begin{matrix}\\ \\ \\ \\ \end{matrix}\right\}f\text{ rows.}\end{array}.\tag{6}\]
Now consider again one of these new partial systems of \(f\) rows each, say the first, and note that in it the \(i\)th row becomes equal to the \(k\)th if we set the corresponding elements \(\eta^{(i)}\) and \(\eta^{(k)}\) equal. The same is therefore true of every determinant of order \(f\) that can be formed from this first partial system, and we find once again that each of these determinants is divisible by the determinant
\[\EqKey{en-eq-1246-6a}\pm\prod\limits_{i>k}(\eta^{(i)}-\eta^{(k)})=\begin{vmatrix}1,&\eta^{(0)},&\ldots{\eta^{(0)}}^{f-1}\\ 1,&\eta^{(1)},&\ldots{\eta^{(1)}}^{f-1}\\ \vdots&&\\ 1,&\eta^{(f-1)},&\ldots{\eta^{(f-1)}}^{f-1}\end{vmatrix}=\left|{\eta^{(i)}}^{l}\right|\tag{6a}\]
of the \(f\) elements \((\eta^{(0)},\ldots\eta^{(f-1)})\). But the same holds for every determinant of order \(f\) of the second, third, \(\ldots\) \(e\)th partial system. If we now expand the determinant \Go{en-eq-1246-6}{(6)} by \Sp{Laplace}'s theorem, first in the determinants of the first partial system, it takes the form of a sum:
\[\left|{\eta^{(i)}}^{l}{\pi_k}^{m}\right|=\sum\Delta_1\overline{\Delta}_1,\]
in which \(\Delta_1\) ranges over all those determinants of order \(f\) of the first system, and \(\overline{\Delta}_1\) is in each case the corresponding complementary determinant of order \((\lambda-f)\), formed from the last \(\lambda-f\) rows. If we expand each of these complementary determinants \(\overline{\Delta}_1\) in the same way in the determinants of the second partial system, and continue in this way, we finally get the following expression for our determinant:
\[\left|{\eta^{(i)}}^{l}{\pi_k}^{m}\right|=\sum\varepsilon\Delta_1\Delta_2\ldots\Delta_e,\]
where \(\Delta_1\) ranges over all determinants of order \(f\) of the first partial system, \(\Delta_2\) over all determinants of the second, \(\ldots\) and finally \(\Delta_e\) over all determinants of the \NFolio{HN08}{225}\(e\)th partial system, and the \(\varepsilon\) are certain numerical coefficients. Now, as we have just proved, each of these determinants \(\Delta_i\) is divisible by the determinant \(\left|{\eta^{(i)}}^{l}\right|\). It follows that the determinant we are examining is divisible by \(\left|{\eta^{(i)}}^{l}\right|^{e}\), so we have an equation:
\[\left|{\eta^{(i)}}^{l}{\pi_k}^{m}\right|=\left|{\eta^{(i)}}^{l}\right|^{e}\cdot H(\pi_k).\tag{7}\]
Comparing the degrees of the two sides in the \(\eta^{(i)}\) again shows that the second coefficient \(H(\pi_k)\) cannot contain any \(\eta^{(i)}\), since only then are both sides of degree \(e(f-1)\) in each \(\eta^{(i)}\). Thus the polynomial \(G(\eta^{(i)})\) still to be determined in \Go{en-eq-1244-5}{(5)} has the value \(\varepsilon\cdot\left|{\eta^{(i)}}^{l}\right|^{e}\), where \(\varepsilon\) denotes an integer still to be determined. This gives the following interesting determinant identity:
\[\sqrt{D}=\left|{\eta^{(i)}}^{l}{\pi_k^{(i)}}^{m}\right|=\varepsilon\left|{\eta^{(i)}}^{l}\right|^{e}\cdot\prod_{i=0}^{f-1}\left|{\pi_k^{(i)}}^{m}\right|,\tag{8}\]
and comparing, for example, the diagonal terms on the two sides shows at last that \(\varepsilon=\pm 1\).

This important identity immediately gives the power of \(\mathfrak{p}\) contained in the discriminant \(D\) of the field. First, neither \(\varepsilon\) nor the determinant
\[\left|{\eta^{(i)}}^{l}\right|=\pm\prod\limits_{i>k}\left(\eta^{p^{i}}-\eta^{p^{k}}\right)\]
contains the divisor \(\mathfrak{p}\), since the \(f\) conjugate roots of unity
\[\left(\eta,\eta^{p},\ldots\eta^{p^{f-1}}\right)\]
are, after all, incongruent modulo \(\mathfrak{p}\). Further, by the theorem proved on p. 221, each of the \(f\) squares of determinants
\[\left|{\pi_k^{(i)}}^{m}\right|^{2}=\pm\prod(\pi_g^{(i)}-\pi_k^{(i)})=\pm n(\psi'(\pi^{(i)},\eta^{(i)}))\]
is divisible by the same power of \(\mathfrak{p}\), namely
\[\mathfrak{p}^{e\cdot(\overline{e}-1)}\sim p^{\overline{e}-1},\]
where \(\overline{e}\) again denotes the order of ramification of \(\mathfrak{p}\). Thus the power of \(p\) contained in \(D\), that is, the discriminant divisor belonging to \(\mathfrak{p}\), is
\[D(\mathfrak{p})=p^{f(\overline{e}-1)}=n(\mathfrak{p}^{\overline{e}-1}).\tag{9}\]

In general the order of ramification \(\overline{e}\) is equal to the order \(e\) of the prime divisor \(\mathfrak{p}\); it is greater than \(e\) if and only if \NFolio{HN08}{226}\[e=p^{s}e_0\]
is divisible by \(p\), and it then lies between \(e+1\) and \((s+1)e\). Since \(\overline{e}\geqq e\) always holds, the discriminant of the field modulo \(\mathfrak{p}\) is not divisible by \(\mathfrak{p}\) at all if and only if \(\overline{e}\), and hence also the order \(e\), is one, that is, if \(\mathfrak{p}\) is not a ramification divisor of \(K(\alpha)\). This proves again the theorem stated on p. 216.

I state the important results of this last investigation in the following theorem:

If \(\mathfrak{p}\) is an arbitrary prime divisor of the real prime \(p\) for the field \(K(\alpha)\), and \(f\), \(e\), and \(\overline{e}\) are the degree, order, and order of ramification of \(\mathfrak{p}\), then we can always find a fundamental system modulo \(\mathfrak{p}\) of \(\lambda=ef\) algebraic integers modulo \(\mathfrak{p}\),
\[\EqKey{en-eq-1250-10}\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)},\tag{10}\]
and its discriminant,
\[D=\left|\gamma_k^{(i)}\right|^{2},\]
is exactly divisible by \(D(\mathfrak{p})=n(\mathfrak{p}^{\overline{e}-1})\).

I use this result to draw a much more general conclusion. I consider the domain of all algebraic numbers of \(K(\alpha)\) that are divisible by \(\mathfrak{p}^{r}\), where \(r\) denotes an arbitrary integer. If \(r=0\), the fundamental system found in \Go{en-eq-1250-10}{(10)},
\[\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)},\]
is a fundamental system for all numbers divisible by \(\mathfrak{p}^{0}\). If, on the other hand, \(r\gtrless 0\), then obviously the system
\[\overline{\gamma}^{(1)},\overline{\gamma}^{(2)},\ldots\overline{\gamma}^{(\lambda)}\tag{11}\]
whose elements are
\[\EqKey{en-eq-1251-11a}\overline{\gamma}^{(i)}=\pi^{r}\gamma^{(i)}\tag{11a}\]
forms a fundamental system in the same sense for all multiples of \(\mathfrak{p}^{r}\). Indeed, every number \(\overline{\gamma}\) divisible by \(\mathfrak{p}^{r}\) can be written uniquely in the form \(\pi^{r}\gamma\), where \(\gamma\) is an algebraic integer; that is,
\[\overline{\gamma}=\pi^{r}\gamma=\pi^{r}(u_1\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)})=u_1\overline{\gamma}^{(1)}+\cdots+u_{\lambda}\overline{\gamma}^{(\lambda)},\]
where the \(u_i\) are integral rational \(p\)-adic numbers. This completes the proof of our assertion.

Thus in every field \(K(\alpha)\) we can always find a fundamental system for the multiples of \(\mathfrak{p}^{r}\), where \(\mathfrak{p}\) denotes any prime divisor \NFolio{HN08}{227}and \(r\) any positive, negative, or zero exponent. If \((\overline{\delta}^{(1)},\overline{\delta}^{(2)},\ldots\overline{\delta}^{(\lambda)})\) is any other system of multiples of \(\mathfrak{p}^{r}\), its elements \(\overline{\delta}^{(i)}\) can be written in terms of the fundamental system \((\overline{\gamma}^{(1)},\ldots\overline{\gamma}^{(\lambda)})\) in the form
\[\EqKey{en-eq-1252-12}\overline{\delta}^{(i)}=\sum c_{ik}\overline{\gamma}^{(k)}\tag{12}\]
with integral \(p\)-adic coefficients. It follows from this, just as on p. 116, that the system \((\overline{\delta}^{(1)},\ldots\overline{\delta}^{(\lambda)})\) is also a fundamental system for the multiples of \(\mathfrak{p}^{r}\) if and only if the substitution determinant \(|c_{ik}|\) is not divisible by \(p\). If we also note that equations \Go{en-eq-1252-12}{(12)} remain valid when we pass to the \(\lambda\) conjugate numbers, we get the \(\lambda^{2}\) equations
\[\overline{\delta}_l^{(i)}=\sum\limits_{k}c_{ik}\overline{\gamma}_l^{(k)},\]
and by passing to the determinants we get the relation, just as in \Go{en-eq-1246-6}{(6)} on p. 117:
\[\left|\overline{\delta}_l^{(i)}\right|^{2}=\left|c_{ik}\right|^{2}\left|\overline{\gamma}_l^{(k)}\right|^{2}.\tag{12a}\]

Thus if \((\overline{\gamma}^{(1)},\ldots\overline{\gamma}^{(\lambda)})\) is any fundamental system for the multiples of \(\mathfrak{p}^{r}\), and \((\overline{\delta}^{(1)},\ldots\overline{\delta}^{(\lambda)})\) is any other system of multiples of \(\mathfrak{p}^{r}\), the latter is also a fundamental system for the multiples of \(\mathfrak{p}^{r}\) if and only if its discriminant contains no higher power of \(\mathfrak{p}\) than the discriminant of the first system. A system of \(\lambda\) multiples of \(\mathfrak{p}^{r}\) is therefore a fundamental system for these multiples if and only if its discriminant contains as low a power of \(\mathfrak{p}\) as possible.

\noindent I call the power of \(p\) contained in this discriminant \Sp{the discriminant divisor belonging to \(\mathfrak{p}^{r}\)} and denote it by \(D(\mathfrak{p}^{r})\). From now on, then, the discriminant divisor \(D(\mathfrak{p})=p^{f(\overline{e}-1)}\) introduced on p. 215 is to be denoted by \(D(\mathfrak{p}^{0})\), since it corresponds, after all, to the exponent \(r=0\).

It is now very easy to determine the power \(D(\mathfrak{p}^{r})\) of \(p\) contained in the discriminant
\[\begin{vmatrix}\overline{\gamma}_1^{(1)},&\overline{\gamma}_1^{(2)},&\ldots\overline{\gamma}_1^{(\lambda)},\\ \overline{\gamma}_2^{(1)},&\overline{\gamma}_2^{(2)},&\ldots\overline{\gamma}_2^{(\lambda)},\\ \vdots&&\\ \overline{\gamma}_{\lambda}^{(1)},&\overline{\gamma}_{\lambda}^{(2)},&\ldots\overline{\gamma}_{\lambda}^{(\lambda)},\end{vmatrix}^{2}=\begin{vmatrix}\gamma_1^{(1)}\pi_1^{r},&\gamma_1^{(2)}\pi_1^{r},&\ldots\gamma_1^{(\lambda)}\pi_1^{r},\\ \gamma_2^{(1)}\pi_2^{r},&\gamma_2^{(2)}\pi_2^{r},&\ldots\gamma_2^{(\lambda)}\pi_2^{r},\\ \vdots&&\\ \gamma_{\lambda}^{(1)}\pi_{\lambda}^{r},&\gamma_{\lambda}^{(2)}\pi_{\lambda}^{r},&\ldots\gamma_{\lambda}^{(\lambda)}\pi_{\lambda}^{r}\end{vmatrix}^{2}.\]
For if we take \(\pi_1^{r}\), \(\pi_2^{r}\), \(\ldots\) \(\pi_{\lambda}^{r}\) out of the first, second, \(\ldots\) \(\lambda\)th rows of the second determinant in turn, it becomes the determinant of the fundamental system \NFolio{HN08}{228}\((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)})\) for the numbers integral modulo \(\mathfrak{p}\), whose discriminant we have just determined and found equivalent to \(n(\mathfrak{p}^{\overline{e}-1})\). If we also note that the product taken out satisfies
\[((\pi_1\pi_2\ldots\pi_{\lambda})^{r})^{2}\sim n(\mathfrak{p}^{r})^{2}\sim n(\mathfrak{p}^{2r}),\]
we get the important theorem:

For the discriminant divisor \(D(\mathfrak{p}^{r})\) belonging to an arbitrary divisor power \(\mathfrak{p}^{r}\) we have the equation
\[D(\mathfrak{p}^{r})=n(\mathfrak{p}^{2r+\overline{e}-1})=p^{f(2r+\overline{e}-1)};\tag{13}\]
or, since for \(r=0\), that is, for the discriminant divisor \(D(\mathfrak{p}^{0})\) of a fundamental system for the algebraic integers modulo \(\mathfrak{p}\), we have
\[D(\mathfrak{p}^{0})=n(\mathfrak{p}^{\overline{e}-1}),\tag{13a}\]
the equation above can also be written in the form
\[D(\mathfrak{p}^{r})=(n(\mathfrak{p}^{r}))^{2}\cdot D(\mathfrak{p}^{0}).\tag{13b}\]

\Head{\SecKey{B9-s4}\HeadMark{B9-h1257}{§ 4. Determining the Power of an Arbitrary Prime p Contained in the Discriminant of the Field}§ 4. Determining the Power of an Arbitrary Prime \(p\) Contained in the Discriminant of the Field.}
We can now use the results of the preceding section to put together, from the fundamental systems for the individual prime divisors of a real prime \(p\), a fundamental system for this prime \(p\) itself.

For simplicity I again assume, as on p. 160, that \(p\) has only three distinct prime divisors \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\), so that the left-hand side of the defining equation of degree \(n\) splits into three irreducible factors for the domain of rational \(p\)-adic numbers. Let
\[\EqKey{en-eq-1259-1}F(x)=f(x)\cdot g(x)\cdot h(x)\quad (p)\tag{1}\]
be this decomposition, and let \(\lambda\), \(\mu\), and \(\nu\) again be the degrees of these factors, so that \(\lambda+\mu+\nu=n\). The \(n\) roots of this equation for the domain of \(p\) then split into the three cycles of conjugate \(p\)-adic numbers
\[\alpha_1,\ldots\alpha_{\lambda};\alpha_{\lambda+1},\ldots\alpha_{\lambda+\mu};\alpha_{\lambda+\mu+1},\ldots\alpha_n\tag{1a}\]
corresponding to the prime divisors \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\), respectively. We then have the following important theorem:

Let
\[\gamma_1,\gamma_2,\cdots\gamma_{\lambda};\delta_1,\delta_2,\cdots\delta_{\mu};\varepsilon_1,\varepsilon_2,\cdots\varepsilon_{\nu}\]
be three arbitrary cycles of \(\lambda\), \(\mu\), and \(\nu\) conjugate algebraic \(p\)-adic numbers, respectively, for the domain of \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\). \NFolio{HN08}{229}Then we can always choose a \(p\)-adic number \(\beta\) in \(K(\alpha)\) so that its \(n\) conjugates
\[\beta_1,\beta_2,\cdots\beta_{\lambda};\beta_{\lambda+1}\cdots\beta_{\lambda+\mu};\beta_{\lambda+\mu+1}\cdots\beta_n\]
for the domain of \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\) are equal, respectively, to
\[\gamma_1,\gamma_2,\cdots\gamma_{\lambda};\delta_1,\cdots\delta_{\mu};\varepsilon_1,\cdots\varepsilon_{\nu};\]
that is, its three cycles of roots have arbitrarily prescribed conjugate expansions.

For the proof it is enough, as we will see in a moment, to take \(\gamma=1\), \(\delta=\varepsilon=0\). If we now denote the product \(g(x)h(x)\) in \Go{en-eq-1259-1}{(1)} by \(f_1(x)\), the two functions \(f(x)\) and \(f_1(x)\) are coprime, so we can use the Euclidean algorithm to find two complementary factors \(\overline{f}(x)\) and \(\overline{f}_1(x)\) such that
\[f(x)\overline{f}(x)+f_1(x)\overline{f}_1(x)=1\quad (p).\]
If we then put
\[\EqKey{en-eq-1261-2}G(x)=f_1(x)\overline{f}_1(x)=1-f(x)\overline{f}(x),\tag{2}\]
\(G(x)\) is a polynomial in \(x\) with rational \(p\)-adic coefficients and has the property we want. For if we replace \(x\) by one of the numbers \(\alpha_1\), \(\ldots\) \(\alpha_{\lambda}\), the second expression for \(G(x)\) in \Go{en-eq-1261-2}{(2)} gives
\[G(\alpha_1)=G(\alpha_2)=\cdots=G(\alpha_{\lambda})=1.\tag{3}\]
If, on the other hand, we set \(x\) equal to one of the roots \(\alpha_{\lambda+r}\) of
\[f_1(x)=g(x)h(x)=0,\]
the first expression for \(G(x)\) in \Go{en-eq-1261-2}{(2)} gives
\[G(\alpha_{\lambda+1})=\cdots=G(\alpha_n)=0.\tag{3a}\]
This proves our assertion.

In the same way I now take three algebraic \(p\)-adic numbers \(d_{100}\), \(d_{010}\), \(d_{001}\) of \(K(\alpha)\), chosen so that for \(d_{100}\) the cycle of roots belonging to \(\mathfrak{p}_1\) is equal to one, for \(d_{010}\) likewise the cycle belonging to \(\mathfrak{p}_2\), and for \(d_{001}\) the cycle belonging to \(\mathfrak{p}_3\), while in each case the other two cycles are zero. If \(\gamma\), \(\delta\), and \(\varepsilon\) are then any three numbers at all of \(K(\alpha)\), the number
\[\beta=\gamma d_{100}+\delta d_{010}+\varepsilon d_{001}\tag{4}\]
has the property that its cycle of roots belonging to \(\mathfrak{p}_1\) agrees with the corresponding cycle of \(\gamma\), while the cycles belonging to \(\mathfrak{p}_2\) and \(\mathfrak{p}_3\) agree with the corresponding \NFolio{HN08}{230}cycles of \(\delta\) and \(\varepsilon\), respectively. This proves our fundamental theorem in its most general form.

Now let
\[\EqKey{en-eq-1263-5}\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(\lambda)};\delta^{(1)},\delta^{(2)},\ldots\delta^{(\mu)};\varepsilon^{(1)},\varepsilon^{(2)},\ldots\varepsilon^{(\nu)}\tag{5}\]
be fundamental systems for the algebraic integers of \(K(\alpha)\), one for each of the three prime divisors \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), and \(\mathfrak{p}_3\). These three systems remain fundamental systems if I multiply the elements \(\gamma^{(i)}\) of the first by \(d_{100}\) and the elements \(\delta^{(i)}\) and \(\varepsilon^{(i)}\) by \(d_{010}\) and \(d_{001}\), respectively. For those three multipliers \(d_{100}\), \(d_{010}\), \(d_{001}\) are of course equal to one for the domain of \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\), respectively, and each is always zero for the other two divisors. After multiplying by those three numbers I will use the same letters again for the resulting elements. I claim, then, that the numbers \Go{en-eq-1263-5}{(5)} found in this way together form a fundamental system modulo \(p\); that is, a sum with rational \(p\)-adic coefficients,
\[\EqKey{en-eq-1263-6}\beta=u_1\gamma^{(1)}+\cdots+u_{\lambda}\gamma^{(\lambda)}+v_1\delta^{(1)}+\cdots+v_{\mu}\delta^{(\mu)}+w_1\varepsilon^{(1)}+\cdots+w_{\nu}\varepsilon^{(\nu)},\tag{6}\]
is an algebraic integer if and only if the \(n\) coefficients \(u_i\), \(v_k\), \(w_l\) are all \Sp{integral} rational \(p\)-adic numbers. We see first that the determinant of this system is nonzero, so that the system is a basis modulo \(p\) for the field \(K(\alpha)\). For this determinant is equal to
\[\EqKey{en-eq-1263-7}\begin{vmatrix}\gamma_1^{(1)}&\ldots&\gamma_1^{(\lambda)}&0&\ldots&0&0&\ldots&0\\ \vdots&&&&&&&&\\ \gamma_{\lambda}^{(1)}&\ldots&\gamma_{\lambda}^{(\lambda)}&0&\ldots&0&0&\ldots&0\\ 0&\ldots&0&\delta_1^{(1)}&\ldots&\delta_1^{(\mu)}&0&\ldots&0\\ \vdots&&&\vdots&&&&&\\ 0&\ldots&0&\delta_{\mu}^{(1)}&\ldots&\delta_{\mu}^{(\mu)}&0&\ldots&0\\ 0&\ldots&0&0&\ldots&0&\varepsilon_1^{(1)}&\ldots&\varepsilon_1^{(\nu)}\\ \vdots&&\vdots&\vdots&&&\vdots&&\\ 0&\ldots&0&0&\ldots&0&\varepsilon_{\nu}^{(1)}&\ldots&\varepsilon_{\nu}^{(\nu)}\end{vmatrix}=\left|\gamma_{k_1}^{(i_1)}\right|\left|\delta_{k_2}^{(i_2)}\right|\left|\varepsilon_{k_3}^{(i_3)}\right|,\tag{7}\]
since the expansions of \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) belonging to \(\mathfrak{p}_2\) and \(\mathfrak{p}_3\) are zero, and so on.

Thus every number \(\beta\) of \(K(\alpha)\) for the domain of \(p\) can be written uniquely in the form \Go{en-eq-1263-6}{(6)} with rational \(p\)-adic coefficients, and this number is an algebraic integer modulo \(p\) if and only if it is integral for the domain of \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), and \(\mathfrak{p}_3\). Now since, \NFolio{HN08}{231}for example, the numbers \(\delta^{(i)}\) and \(\varepsilon^{(k)}\) are zero for the domain of \(\mathfrak{p}_1\), the \(\lambda\) conjugate numbers \(\beta_1\), \(\ldots\) \(\beta_{\lambda}\) belonging to \(\mathfrak{p}_1\) have the following expression for this domain:
\[\beta_i=u_1\gamma_i^{(1)}+\cdots+u_{\lambda}\gamma_i^{(\lambda)}\quad (\mathfrak{p}_1)\quad (i=1,2,\cdots\lambda).\]
And since \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) is a fundamental system by hypothesis, \(\beta\) is integral modulo \(\mathfrak{p}_1\) if and only if \(u_1\), \(\ldots\) \(u_{\lambda}\) are \Sp{integral} \(p\)-adic numbers. In exactly the same way we show that \(\beta\) is an algebraic integer modulo \(\mathfrak{p}_2\) or \(\mathfrak{p}_3\) only if all the coefficients \(v_1\), \(\ldots\) \(v_{\mu}\) or \(w_1\), \(\ldots\) \(w_{\nu}\), respectively, are integral \(p\)-adic numbers. This completes the proof of our assertion.

We can now easily determine the power \(D(p)\) of the prime \(p\) contained in the discriminant of the field \(K(\alpha)\). For if we square the determinant relation \Go{en-eq-1263-7}{(7)}, we get on the left the discriminant of the fundamental system \Go{en-eq-1263-5}{(5)} modulo \(p\), and on the right the product of the discriminants of the field modulo \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\). We thus get the following theorem, which I will state at once for the case in which \(p\) has \(h\) distinct prime divisors in \(K(\alpha)\):

The power of an arbitrary prime \(p\) contained in the discriminant of the field \(K(\alpha)\) is always equal to the product of all the discriminant divisors belonging to the distinct prime factors of \(p\); that is,
\[\EqKey{en-eq-1266-8}D(p)=\prod\limits_{\mathfrak{p}_i|p}D(\mathfrak{p}_i^{0})=\prod p^{f_i(\overline{e}_i-1)}=n(\Pi\mathfrak{p}_i^{\overline{e}_i-1}),\tag{8}\]
if
\[p=\prod_{i=1}^{h}\mathfrak{p}_i^{e_i},\tag{8a}\]
and if, in general, \(f_i\) denotes the degree and \(\overline{e}_i\) the order of ramification of the prime divisor \(\mathfrak{p}_i\).

Conversely, a system of algebraic integers modulo \(p\) whose discriminant is exactly divisible by \(p^{\Sigma f_i(\overline{e}_i-1)}\) is always a fundamental system modulo \(p\).

If, in particular, the prime \(p\) is not a divisor of any of the order numbers \(e_i\) of its prime divisors \(\mathfrak{p}_i\), then
\[\overline{e}_i=e_i\]
for each of them, and since \(e_1f_1+\cdots+e_hf_h=n\), it follows that in this case \(D(p)\) is exactly equal to
\[p^{n-f},\]
where
\[f=f_1+f_2+\cdots+f_h\tag{8b}\]
\NFolio{HN08}{232}denotes the sum of the degrees of all the distinct prime divisors of \(p\). If, on the other hand, even one of the order numbers \(e_i\) is divisible by \(p\), then \(D(p)\) is certainly greater than \(p^{n-f}\).

Finally, the discriminant of the field does not contain the prime \(p\) at all if and only if each of the \(h\) prime divisors \(\mathfrak{p}_i\) has order \(e_i=1\), that is, if not one of them is a ramification divisor.

Thus \(p\) is not a divisor of the discriminant of the field \(K(\alpha)\) if and only if all the conjugate \(p\)-adic numbers of this field for the domain of \(p\) proceed in \Sp{integral} powers of \(p\).

Let \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\) again be the distinct prime divisors contained in the prime \(p\). I now want to consider, more generally, all the numbers of \(K(\alpha)\) that are divisible by an arbitrary product
\[\mathfrak{d}=\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\tag{9}\]
of powers of these divisors, and thus have order numbers at least \(r_1\), \(r_2\), and \(r_3\) with respect to \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), and \(\mathfrak{p}_3\), respectively. For these numbers too we can very easily put together a fundamental system from the fundamental systems for the divisors \(\mathfrak{p}_1^{r_1}\), \(\mathfrak{p}_2^{r_2}\), \(\mathfrak{p}_3^{r_3}\). Indeed, let the \(n=\lambda+\mu+\nu\) numbers
\[\EqKey{en-eq-1271-10}\overline{\gamma}^{(1)},\ldots\overline{\gamma}^{(\lambda)};\overline{\delta}^{(1)},\ldots\overline{\delta}^{(\mu)};\overline{\varepsilon}^{(1)},\ldots\overline{\varepsilon}^{(\nu)}\tag{10}\]
again be fundamental systems for the multiples of the three divisor powers
\[\mathfrak{p}_1^{r_1},\quad \mathfrak{p}_2^{r_2},\quad \mathfrak{p}_3^{r_3},\]
respectively, as determined on p. 226 and the following pages. As on p. 230, let them again be chosen from the outset so that the \(\mu+\nu\) conjugates of each of \(\overline{\gamma}^{(1)}\), \(\ldots\) \(\overline{\gamma}^{(\lambda)}\) for the domain of \(\mathfrak{p}_2\) and \(\mathfrak{p}_3\) are zero, and so that the corresponding statement holds for the other two partial systems \((\overline{\delta}^{(1)},\ldots\overline{\delta}^{(\mu)})\) and \((\overline{\varepsilon}^{(1)},\ldots\overline{\varepsilon}^{(\nu)})\). Then, word for word as for the system \Go{en-eq-1263-5}{(5)} on p. 230, we prove that the \(n\) numbers \Go{en-eq-1271-10}{(10)} also form a fundamental system for the divisor \(\mathfrak{d}\); namely, a number
\[\EqKey{en-eq-1271-11}\overline{\beta}=u_1\overline{\gamma}^{(1)}+\cdots+u_{\lambda}\overline{\gamma}^{(\lambda)}+v_1\overline{\delta}^{(1)}+\cdots+v_{\mu}\overline{\delta}^{(\mu)}+w_1\overline{\varepsilon}^{(1)}+\cdots+w_{\nu}\overline{\varepsilon}^{(\nu)}\tag{11}\]
is divisible by \(\mathfrak{d}\) if and only if all the \(n\) coefficients \(u_i\), \(v_k\), \(w_l\) are integral rational \(p\)-adic numbers. Indeed, just as in \Go{en-eq-1263-7}{(7)} on p. 230, the determinant of this system is
\[\EqKey{en-eq-1271-12}\left|\overline{\gamma}_m^{(i)},\overline{\delta}_m^{(k)},\overline{\varepsilon}_m^{(l)}\right|=\left|\overline{\gamma}_{k_1}^{(i_1)}\right|\cdot\left|\overline{\delta}_{k_2}^{(i_2)}\right|\cdot\left|\overline{\varepsilon}_{k_3}^{(i_3)}\right|,\tag{12}\]
\NFolio{HN08}{233}and hence nonzero. Every number \(\overline{\beta}\) can therefore certainly be written in the form \Go{en-eq-1271-11}{(11)} with integral or fractional coefficients \(u_i\). But if \(\overline{\beta}\) is to be divisible by \(\mathfrak{p}_1^{r_1}\), and we note that the numbers \(\overline{\delta}^{(i)}\) and \(\overline{\varepsilon}^{(k)}\) are again zero for the domain of \(\mathfrak{p}_1\), it follows that we must again have
\[\overline{\beta}\equiv u_1\overline{\gamma}^{(1)}+\cdots+u_{\lambda}\overline{\gamma}^{(\lambda)}\equiv 0\quad \left(\mon{\mathfrak{p}_1^{r_1}}\right).\]
This is possible if and only if the coefficients \(u_1\), \(\ldots\) \(u_{\lambda}\) are \Sp{integral} \(p\)-adic numbers; and since exactly the same holds for the coefficients \(v_k\) and \(w_l\), this completes the proof of our assertion.

Squaring the determinant relation \Go{en-eq-1271-12}{(12)} gives, just as in \Go{en-eq-1266-8}{(8)}, the equation
\[\EqKey{en-eq-1272-13}D(\mathfrak{d})=D\left(\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\right)=D\left(\mathfrak{p}_1^{r_1}\right)D\left(\mathfrak{p}_2^{r_2}\right)D\left(\mathfrak{p}_3^{r_3}\right),\tag{13}\]
where \(D(\mathfrak{d})\) again denotes the power of \(p\) contained in the discriminant \Go{en-eq-1271-12}{(12)} of the fundamental system for the divisor \(\mathfrak{d}\). And since, by equation \Go{en-eq-1272-13b}{(13b)} proved on p. 228,
\[\EqKey{en-eq-1272-13a}D\left(\mathfrak{p}_i^{r_i}\right)=n\left(\mathfrak{p}_i^{r_i}\right)^{2}\cdot D\left(\mathfrak{p}_i^{0}\right),\tag{13a}\]
we get the equation
\[\EqKey{en-eq-1272-13b}D(\mathfrak{d})=n(\mathfrak{d}^{2})D(p),\tag{13b}\]
where \(D(p)\) again denotes the power of \(p\) contained in the discriminant of the fundamental system for the algebraic integers modulo \(p\).

If \((\xi^{(1)},\ldots\xi^{(n)})\) is any fundamental system for the multiples of \(\mathfrak{d}\), say the system \((\overline{\gamma}^{(i)},\overline{\delta}^{(k)},\overline{\varepsilon}^{(l)})\) considered in \Go{en-eq-1271-10}{(10)}, and \((\eta^{(1)},\ldots\eta^{(n)})\) are \(n\) other multiples of \(\mathfrak{d}\), the elements \(\eta^{(i)}\) can be written in terms of the system \((\xi^{(1)},\ldots\xi^{(n)})\) in the form
\[\eta^{(i)}=\sum c_{ik}\xi^{(k)}\]
with integral \(p\)-adic coefficients. And just as on p. 116, we show that the system \((\eta^{(1)},\ldots\eta^{(n)})\) is also a fundamental system for the same divisor if and only if the integral determinant \(|c_{ik}|\) is a unit modulo \(p\). Since the discriminants of these two systems are related by the equation
\[D(\eta^{(i)})=|c_{ik}|^{2}\cdot D(\xi^{(i)}),\]
it follows that any two fundamental discriminants for the same divisor \(\mathfrak{d}\) contain the same power \(D(\mathfrak{d})\) of \(p\). We therefore have the theorem:

\NFolio{HN08}{234}A system of \(n\) multiples of \(\mathfrak{d}=\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\) is a fundamental system for this divisor if and only if its discriminant is divisible by the smallest possible power of \(p\), namely, if it is exactly divisible by
\[\EqKey{en-eq-1274-13b}D(\mathfrak{d})=n(\mathfrak{d}^{2})D(p)=n(\mathfrak{d}^{2})n(\Pi(\mathfrak{p}_i^{\overline{e}_i-1})).\tag{13b}\]

\Head{\SecKey{B9-s5}\HeadMark{B9-h1275}{§ 5. Determining the Discriminant of the Field in Full}§ 5. Determining the Discriminant of the Field in Full.}
The preceding section examined in full the fundamental systems for the domain of an arbitrary prime \(p\). This now gives us the means to understand precisely the absolute fundamental systems for the integers of the field \(K(\alpha)\) as well, and to describe in full the structure of the discriminant of the field, one of the main problems of the whole theory.

In \Go{en-B9-s5}{§ 5} of the fifth chapter we showed that in the field \(K(\alpha)\) of degree \(n\) we can always find, in finitely many trials, a system \((\eta^{(1)},\eta^{(2)},\ldots\eta^{(n)})\) of \(n\) algebraic integers such that all and only the algebraic \Sp{integers} of \(K(\alpha)\) can be written in the form
\[u_1\eta^{(1)}+u_2\eta^{(2)}+\cdots+u_n\eta^{(n)}\tag{1}\]
with real coefficients \(u_i\) that are integers. We called such a system a fundamental system for the field \(K(\alpha)\). We then proved on p. 121, VIII, and p. 122, IX, that a system \((\eta^{(1)},\ldots\eta^{(n)})\) is a fundamental system if and only if it has this same property for the domain of \Sp{every} real prime \(p\), \(q\), \(\ldots\). By the theorem proved in the preceding section, a system \((\eta^{(i)})\) of integers has this last property with respect to the prime \(p\) if and only if its discriminant is exactly divisible by the product
\[n(\Pi(\mathfrak{p}_i^{\overline{e}_i-1}))\]
taken over all prime divisors \(\mathfrak{p}_i\) of \(p\). Since exactly the same holds for each of the infinitely many real primes \(p\), \(q\), \(\ldots\), it now follows that a system of \(n\) algebraic integers \((\eta^{(1)},\eta^{(2)},\cdots\eta^{(n)})\) is an absolute fundamental system for the field \(K(\alpha)\), and hence that its discriminant
\[D(\eta^{(1)},\eta^{(2)},\ldots\eta^{(n)})=\left|\eta_k^{(i)}\right|^{2}\]
is the discriminant of the field, if and only if this discriminant is equal, apart from the sign, to \NFolio{HN08}{235}\[\EqKey{en-eq-1277-2}n\left(\prod\limits_{\mathfrak{p}}\mathfrak{p}^{\overline{e}-1}\right)=\prod\limits_{(\mathfrak{p})}p^{f(\overline{e}-1)},\tag{2}\]
where the product is taken over \Sp{all the infinitely many} prime divisors \(\mathfrak{p}\) of the whole field \(K(\alpha)\), and in each case \(p\) denotes the prime belonging to \(\mathfrak{p}\) and \(\overline{e}\) the order of ramification of this divisor.

The discriminant of any system of \(n\) linearly independent algebraic integers is a nonzero rational integer, and so is always equal to the product of \Sp{a finite number} of equal or distinct prime divisors \(\mathfrak{p}\). It follows that the product \Go{en-eq-1277-2}{(2)} above can likewise contain only finitely many prime divisors \(\mathfrak{p}\); that is, \(\overline{e}>1\) can hold for only finitely many of them. We therefore have the important theorem:

In every field \(K(\alpha)\) there are only finitely many ramification divisors.

\noindent I now call the product
\[\mathfrak{Z}=\prod\mathfrak{p}^{\overline{e}-1},\tag{3}\]
taken over all prime divisors \(\mathfrak{p}\) of \(K(\alpha)\), or, what amounts to the same thing by the remark just made, over only the ramification divisors of \(K(\alpha)\), the \Sp{divisor of ramification, or the ramification divisor, of} \(K(\alpha)\). We now have the following beautiful result, fundamental to the whole theory of algebraic numbers:

The discriminant of an arbitrary field \(K(\alpha)\) is completely determined up to sign by the equation
\[D(\alpha)=\pm n(\mathfrak{Z}).\tag{4}\]

\noindent In general the divisor of ramification \(\mathfrak{Z}\) contains each prime divisor \(\mathfrak{p}\) to the \((e-1)\)st power, where \(e\) is the order of \(\mathfrak{p}\). Only for prime divisors whose order is divisible by the corresponding prime \(p\) is \(\overline{e}>e\). Since the order \(e\) of a prime divisor can be at most \(n\), the only prime divisors that \(\mathfrak{Z}\) can contain to a power higher than the \((e-1)\)st are those of primes \(p\) equal to or less than \(n\), and even these only when \(e\) is divisible by \(p\). So for a field \(K(\alpha)\) there are always only a very small number of such higher powers of prime factors in the ramification divisor. But they really do occur in many cases, and it seems a substantial advantage of the theory set out here that they have no exceptional status in it and present not the slightest difficulty for the investigation.

\NFolio{HN08}{236}The preceding investigation has determined the discriminant of the field only up to sign. But the sign too is easy to give, by a method that brings out clearly the full analogy between our investigation so far into the divisibility of algebraic numbers and the considerations on the magnitude of algebraic numbers that will come later.

First, it is clear that all nonzero discriminants in the field \(K(\alpha)\) have the same sign, since the ratio of any two is only the square of a rational number, namely the substitution determinant. So we need only find the sign of, say, the product \(d(f(x))=\Pi(\alpha_i-\alpha_k)^{2}\) of the squared differences of the roots of the defining equation
\[f(x)=0.\]
This product, as we know from \Go{en-eq-1338-7c}{(7c)} on p. 105, is related to the discriminant \(D(f(x))\) of that equation by
\[\EqKey{en-eq-1284-5}d(f(x))=(-1)^{\frac{n(n-1)}{2}}D(f(x)).\tag{5}\]

Now let
\[\EqKey{en-eq-1285-6}f(x)=f_1(x)f_2(x)\ldots f_h(x)\tag{6}\]
be the decomposition of the function \(f(x)\) into its irreducible real factors, that is, into its real linear factors and its real quadratic factors
\[(x-(a-bi))(x-(a+bi))=x^{2}-2ax+(a^{2}+b^{2}),\tag{6a}\]
the two linear factors of each of the latter corresponding to a pair of complex conjugate roots. If we pass to the squared differences of the roots on both sides of \Go{en-eq-1285-6}{(6)}, we get\Fn{This equation follows either directly or from the corresponding equation for discriminants in \Go{en-eq-1285-7}{(7)} on p. 60, if we use \Go{en-eq-1284-5}{(5)} there to replace \(D(h(x))\), \(D(k(x))\), and \(D(h(x)k(x))\) by \(d(h(x))\), \(d(k(x))\), and \(d(h(x)k(x))\), and note that the sign \((-1)^{\alpha\beta}\) then drops out.}:
\[\EqKey{en-eq-1285-7}d(f(x))=\prod\limits_{i}d(f_i)\cdot\prod\limits_{i>k}R^{2}(f_i,f_k).\tag{7}\]
And since the real squares \(R^{2}(f_i,f_k)\) are all positive, passing to signs gives
\[\operatorname{sgn}d(f(x))=\prod\limits_{i}\operatorname{sgn}d(f_i(x)),\]
\NFolio{HN08}{237}where in general \(\operatorname{sgn}(a)\) denotes the sign of the number \(a\). Now for a real linear factor and for an irreducible real quadratic factor we have
\[d(x-\alpha)=\alpha^{2},\quad d\left((x-(a-bi))(x-(a+bi))\right)=(2bi)^{2}=-4b^{2};\]
that is, their signs are positive and negative, respectively. Thus if, in general, the irreducible factor \(f_i(x)\) is of degree \(\mathfrak{f}_i\), where \(\mathfrak{f}_i\) can be \(1\) or \(2\), then
\[\operatorname{sgn}d(f_i(x))=(-1)^{\mathfrak{f}_i-1}.\]
If we also note that obviously
\[\mathfrak{f}_1+\mathfrak{f}_2+\cdots+\mathfrak{f}_h=n,\]
it follows at once that
\[\operatorname{sgn}d(f(x))=\prod(-1)^{\mathfrak{f}_i-1}=(-1)^{n-h}.\tag{8}\]

All the discriminants of the field \(K(\alpha)\) are therefore positive or negative according as the difference \(n-h\) between the degree of the field and the number \(h\) of irreducible real factors of the defining equation is even or odd.

This gives the following expression for the discriminant \(D(\alpha)\) of the field, with its sign now determined as well:
\[D(\alpha)=(-1)^{n-h}n(\mathfrak{Z}).\tag{9}\]

\Head{\SecKey{B9-s6}\HeadMark{B9-h1288}{§ 6. The Ideals J(d) of the Field K(α). The Fundamental Systems for an Ideal and Their Discriminants}§ 6. The Ideals \(J(\mathfrak{d})\) of the Field \(K(\alpha)\). The Fundamental Systems for an Ideal and Their Discriminants.}
I had already put the fundamental problem behind all questions of divisibility in the theory of algebraic numbers in simple terms at the beginning of the eighth chapter. The considerations we have just worked through now let us solve it without difficulty. I stated the problem as follows:

Let
\[\mathfrak{d}=\mathfrak{p}^{h}\mathfrak{q}^{k}\mathfrak{r}^{l}\ldots\mathfrak{t}^{m}\]
be an arbitrary algebraic divisor of the field \(K(\alpha)\); we are to find all multiples of \(\mathfrak{d}\) in \(K(\alpha)\).

In particular, if \(\mathfrak{d}=1\), the multiples of \(\mathfrak{d}\) are all the algebraic \Sp{integers} of \(K(\alpha)\). We have proved that they can all be expressed as homogeneous linear combinations with integer coefficients in terms of a fundamental system \((\zeta^{(1)},\cdots\zeta^{(n)})\) that can be found in finitely many trials and whose discriminant \((-1)^{n-h}n(\mathfrak{Z})\) we determined exactly in the preceding section. The corresponding \NFolio{HN08}{238}results now hold exactly as before for the domain of all multiples of \(\mathfrak{d}\).

All multiples of \(\mathfrak{d}\) form a domain completely characterized by this divisor. It will be denoted by \(\mathfrak{J}(\mathfrak{d})\) and, should a name ever be wanted, called, after \Sp{Dedekind}, \Sp{the ideal belonging to \(\mathfrak{d}\)}.

The following theorems then obviously hold for the multiples of \(\mathfrak{d}\) belonging to the domain \(\mathfrak{J}(\mathfrak{d})\):

1. If \(\zeta^{(1)}\), \(\ldots\) \(\zeta^{(r)}\) are multiples of \(\mathfrak{d}\), then every number
\[\eta=u_1\zeta^{(1)}+u_2\zeta^{(2)}+\cdots+u_r\zeta^{(r)}\]
is also a multiple of \(\mathfrak{d}\), provided that the coefficients \(u_i\) are rational \Sp{integers}.

2. Every number \(\eta\) of the field \(K(\alpha)\) can be multiplied by a rational integer \(g\) such that the product
\[\zeta=g\eta\]
is a multiple of \(\mathfrak{d}\) and so belongs to the domain \(\mathfrak{J}(\mathfrak{d})\).

For if \(\eta\) is not a multiple of \(\mathfrak{d}\), so that
\[\frac{\eta}{\mathfrak{d}}=\frac{\mathfrak{z}}{\mathfrak{n}}\]
in its reduced form is not yet an integral divisor, and if \(g\) is the least rational integer divisible by the reduced denominator \(\mathfrak{n}\) of \(\frac{\eta}{\mathfrak{d}}\), then \(g\eta\) is divisible by \(\mathfrak{d}\) and hence belongs to the domain \(\mathfrak{J}(\mathfrak{d})\).

3. From the preceding theorem it follows that we can always find a system of \(n\) linearly independent multiples of \(\mathfrak{d}\) in the field \(K(\alpha)\).

For suppose \((\eta^{(1)},\ldots\eta^{(n)})\) is any system of \(n\) linearly independent numbers of \(K(\alpha)\), so its discriminant \(D(\eta^{(i)})\) is nonzero, and suppose not all its elements are multiples of \(\mathfrak{d}\). We can then multiply them by integers \(g_1\), \(\ldots\) \(g_n\) so that the \(n\) numbers \(\zeta^{(i)}=g_i\eta^{(i)}\) all contain \(\mathfrak{d}\). And since the determinant
\[\left|\zeta_i^{(1)},\ldots\zeta_i^{(n)}\right|=\left|g_1\eta_i^{(1)},g_2\eta_i^{(2)},\ldots g_n\eta_i^{(n)}\right|=g_1g_2\ldots g_n\left|\eta_i^{(1)},\ldots\eta_i^{(n)}\right|\]
is obviously nonzero as well, our assertion is proved.

Now let \((\zeta^{(1)},\zeta^{(2)},\ldots\zeta^{(n)})\) be any system of multiples of \(\mathfrak{d}\) with nonvanishing discriminant. Then every number \(\zeta\) of \(K(\alpha)\) can be written uniquely in the form \NFolio{HN08}{239}\[\zeta=u_1\zeta^{(1)}+\cdots+u_n\zeta^{(n)}\]
with rational coefficients, and \(\zeta\) is certainly also a multiple of \(\mathfrak{d}\) if all the coefficients \(u_i\) are integers. On the other hand, \(\zeta\) can be divisible by \(\mathfrak{d}\) even if not all the \(u_i\) are integers, but we can prove the following theorem just as on pp. 112--115:

For an arbitrary divisor \(\mathfrak{d}\) we can always find a \Sp{fundamental system} \((\xi^{(1)},\ldots\xi^{(n)})\), that is, a system of \(n\) multiples of \(\mathfrak{d}\) such that every multiple \(\xi\) can be written uniquely in the form
\[\xi=u_1\xi^{(1)}+\cdots+u_n\xi^{(n)}\]
with \Sp{integer} coefficients.

In proving this theorem we can assume that the divisor \(\mathfrak{d}\) is integral. For if \(\mathfrak{d}\) is fractional and \(g\) is a rational integer such that
\[\mathfrak{d}_0=g\mathfrak{d}\]
is an integral divisor, and if
\[\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)}\]
is a fundamental system for the integral divisor \(\mathfrak{d}_0\), then obviously
\[\frac{\xi^{(1)}}{g},\frac{\xi^{(2)}}{g},\ldots\frac{\xi^{(n)}}{g}\]
is a fundamental system for the fractional divisor \(\frac{\mathfrak{d}_0}{g}=\mathfrak{d}\); for a number \(\xi\) contains the divisor \(\mathfrak{d}_0\) if and only if \(\frac{\xi}{g}\) has the divisor \(\frac{\mathfrak{d}_0}{g}\).

Now if \(\mathfrak{d}\) is an arbitrary integral divisor and \((\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) is a linearly independent system of \(n\) algebraic integers divisible by \(\mathfrak{d}\), we prove the following theorem just as on p. 112:

A number
\[\xi=\frac{v_1\xi^{(1)}+v_2\xi^{(2)}+\cdots+v_n\xi^{(n)}}{d}\tag{1}\]
can be a multiple of \(\mathfrak{d}\) only if, in its representation by the system \((\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\), the denominator \(d\) is equal to the discriminant of the system \((\xi^{(1)},\ldots\xi^{(n)})\).

Let \(s\) now be one of the numbers \(1\), \(2\), \(\ldots\) \(n\). As in the place cited, I then consider all those multiples of \(\mathfrak{d}\), \NFolio{HN08}{240}\[\gamma^{(s)}=\frac{v_1\xi^{(1)}+\cdots+v_s\xi^{(s)}}{d},\tag{1a}\]
whose numerator coefficients are nonnegative and at most \(d\). Among these let
\[\beta^{(s)}=\frac{v_1^{(s)}\xi^{(1)}+\cdots+v_s^{(s)}\xi^{(s)}}{d}\tag{1b}\]
be the one, or one of those, for which the coefficient \(v_s^{(s)}\) of \(\xi^{(s)}\) is as small as possible without being zero. Then, just as on p. 114, we prove that for any other number \(\gamma^{(s)}\) the corresponding coefficient \(v_s\) must be divisible by this smallest coefficient \(v_s^{(s)}\). Thus if the \(n\) numbers
\[\EqKey{en-eq-1304-2}\begin{aligned}\beta^{(1)}&=\frac{v_1^{(1)}\xi^{(1)}}{d},\\ \beta^{(2)}&=\frac{v_1^{(2)}\xi^{(1)}+v_2^{(2)}\xi^{(2)}}{d},\\ \beta^{(3)}&=\frac{v_1^{(3)}\xi^{(1)}+v_2^{(3)}\xi^{(2)}+v_3^{(3)}\xi^{(3)}}{d},\\ \vdots\\ \beta^{(n)}&=\frac{v_1^{(n)}\xi^{(1)}+v_2^{(n)}\xi^{(2)}+\cdots+v_n^{(n)}\xi^{(n)}}{d}\end{aligned}\tag{2}\]
again form a complete system of \(n\) multiples of \(\mathfrak{d}\) in which the respective coefficients \(v_1^{(1)}\), \(v_2^{(2)}\), \(\ldots\) \(v_n^{(n)}\) are positive and as small as possible, we prove, word for word as on p. 115, that all and only the multiples of \(\mathfrak{d}\) can be written uniquely in the form
\[u_1\beta^{(1)}+\cdots+u_n\beta^{(n)}\tag{3}\]
with \Sp{integer} coefficients, and hence that these \(n\) numbers \Go{en-eq-1304-2}{(2)} really do form a fundamental system for the divisor \(\mathfrak{d}\).

Every other fundamental system \((\gamma^{(1)},\ldots\gamma^{(n)})\) for the same divisor is obtained from \Sp{one} such system, say the one we have just found, \((\beta^{(1)},\ldots\beta^{(n)})\), by an integral substitution
\[\EqKey{en-eq-1305-4}\gamma^{(i)}=\sum\limits_{k}c_{ik}\beta^{(k)}\tag{4}\]
for which the determinant satisfies \(|c_{ik}|=\pm 1\).

This follows without any change from the proof given for absolute fundamental systems on pp. 116--117. Passing to the discriminants, we again get from \Go{en-eq-1305-4}{(4)} the equation
\[d(\gamma^{(1)},\ldots\gamma^{(n)})=|c_{ik}|^{2}\cdot d(\beta^{(1)},\ldots\beta^{(n)}).\tag{5}\]
\NFolio{HN08}{241}Since the system of \(n\) multiples \(\gamma^{(i)}\) of \(\mathfrak{d}\) is a fundamental system for this divisor if and only if the integral determinant satisfies \(|c_{ik}|=\pm 1\), here too we have the theorem:

A system of \(n\) multiples of \(\mathfrak{d}\) is a fundamental system for \(\mathfrak{d}\) if and only if its discriminant is as small as possible.

Using the result derived at the end of \Go{en-B9-s4}{§ 4}, we can now easily determine what is called the \Sp{fundamental discriminant for a divisor \(\mathfrak{d}\)}, that is, the discriminant of the fundamental system belonging to \(\mathfrak{d}\). Indeed, let \(p\) be any real prime, which for simplicity we again assume to contain in \(K(\alpha)\) only the three distinct prime factors \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\), though each may occur more than once. Further, let
\[\mathfrak{d}_p=\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\tag{6}\]
be the product of the powers of \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), and \(\mathfrak{p}_3\) contained in \(\mathfrak{d}\). The exponents \(r_i\) are then zero in general and nonzero only if the corresponding prime divisor \(\mathfrak{p}_i\) actually occurs in \(\mathfrak{d}\). Now if \((\gamma^{(1)},\gamma^{(2)},\ldots\gamma^{(n)})\) is a fundamental system for the divisor \(\mathfrak{d}\), the same system is also a fundamental system for the product \(\mathfrak{d}_p=\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\) contained in \(\mathfrak{d}\). For one thing, only multiples of \(\mathfrak{d}_p\) can be written in the form
\[\EqKey{en-eq-1308-7}u_1\gamma^{(1)}+u_2\gamma^{(2)}+\cdots+u_n\gamma^{(n)}\tag{7}\]
with \Sp{integral \(p\)-adic} coefficients, since of course all the elements \(\gamma^{(i)}\) are divisible by \(\mathfrak{d}\), and hence also by \(\mathfrak{d}_p\). On the other hand, if even one such number with fractional \(p\)-adic coefficients,
\[\frac{v_1\gamma^{(1)}+v_2\gamma^{(2)}+\cdots+v_n\gamma^{(n)}}{p},\tag{7a}\]
were divisible by \(\mathfrak{d}_p\), then just as in the middle of p. 121 we could show that its zeroth approximate value, that is, the \Sp{ordinary} algebraic number
\[\EqKey{en-eq-1308-7b}\beta_0=\frac{v_1^{(0)}\gamma^{(1)}+v_2^{(0)}\gamma^{(2)}+\cdots+v_n^{(0)}\gamma^{(n)}}{p},\tag{7b}\]
would also have to be divisible by \(\mathfrak{d}_p\), since by \Go{en-eq-1308-7}{(7)} the part left out is certainly a multiple of \(\mathfrak{d}_p\). But this quotient \(\beta_0\) contains all the prime divisors of \(\mathfrak{d}\) not contained in \(p\) just as often as \(\mathfrak{d}\) itself does, and we have just proved that the same holds for \(\mathfrak{p}_1^{r_1}\), \(\mathfrak{p}_2^{r_2}\), and \(\mathfrak{p}_3^{r_3}\). Thus this quotient would be an algebraic number divisible by \(\mathfrak{d}\), and the system \((\gamma^{(1)},\ldots\gamma^{(n)})\), contrary to our assumption, would not yet be a fundamental system for \(\mathfrak{d}\). This proves our assertion.

\NFolio{HN08}{242}But we know from theorem \Go{en-eq-1272-13}{(13)} on p. 233 what power of \(p\) is contained in the discriminant of a fundamental system for a divisor \(\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\). Since this same power of \(p\) must occur in the discriminant of \((\gamma^{(1)},\ldots\gamma^{(n)})\), and since the same holds for every real prime, we get the important equation
\[\EqKey{en-eq-1309-8}D(\mathfrak{d})=\pm\prod\limits_{(\mathfrak{p})}D(\mathfrak{p}^{r}),\tag{8}\]
where the product on the right is taken over all the infinitely many prime divisors \(\mathfrak{p}\) of \(K(\alpha)\), and in each case \(\mathfrak{p}^{r}\) denotes the power of \(\mathfrak{p}\) contained in \(\mathfrak{d}\). Finally, by the theorem proved on p. 228 in \Go{en-eq-1272-13a}{(13a)} and \Go{en-eq-1274-13b}{(13b)}, we have the equation
\[D(\mathfrak{p}^{r})=n((\mathfrak{p}^{r})^{2})n(\mathfrak{p}^{\overline{e}-1}),\tag{8a}\]
so substituting this value in \Go{en-eq-1309-8}{(8)} gives
\[D(\mathfrak{d})=n\left(\left(\prod\limits_{\mathfrak{p}}\mathfrak{p}^{r}\right)^{2}\right)\cdot n\left(\prod\limits_{\mathfrak{p}}\mathfrak{p}^{\overline{e}-1}\right);\]
or, since by our definition
\[\begin{gathered}\prod\mathfrak{p}^{r}=\mathfrak{d},\\ \prod\mathfrak{p}^{\overline{e}-1}=\mathfrak{Z}\end{gathered},\]
for each exponent \(r\) tells us how often the corresponding divisor \(\mathfrak{p}\) is contained in \(\mathfrak{d}\), we finally arrive, taking into account the sign that occurs here as well, at the fundamental equation
\[\EqKey{en-eq-1309-9}D(\mathfrak{d})=(-1)^{n-h}n(\mathfrak{d}^{2}\mathfrak{Z}).\tag{9}\]

\Head{\SecKey{B9-s7}\HeadMark{B9-h1310}{§ 7. Characteristic Properties of Fundamental Systems for a Divisor}§ 7. Characteristic Properties of Fundamental Systems for a Divisor.}
The result we have just found readily gives us a necessary and sufficient condition for a given system
\[\EqKey{en-eq-1311-1}(\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\tag{1}\]
to be a fundamental system for an ideal \(I(\mathfrak{D})\), and if it is, the result also tells us at once for which divisor \(\mathfrak{D}\) the \(n\) numbers \Go{en-eq-1311-1}{(1)} form a fundamental system. For the following remarkable theorem holds:

Let \((\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) be an arbitrary system of algebraic numbers, integral or fractional, and let \NFolio{HN08}{243}\[\mathfrak{D}=(\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\tag{1a}\]
be the greatest common divisor of its \(n\) elements. Then this system is a fundamental system for a divisor if and only if the equation
\[\EqKey{en-eq-1312-1b}d(\xi^{(i)})=|\xi_k^{(i)}|^{2}=\pm n(\mathfrak{D}^{2}\mathfrak{Z})\tag{1b}\]
holds, and in that case the divisor is precisely \(\mathfrak{D}\).

Indeed, if the divisor \(\mathfrak{D}=(\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) is the greatest common divisor of the \(n\) elements \(\xi^{(i)}\), then obviously all the algebraic numbers
\[w=u_1\xi^{(1)}+\cdots+u_n\xi^{(n)}\]
with integer coefficients \(u_i\) are multiples of \(\mathfrak{D}\). Moreover, \(\mathfrak{D}\) is the \Sp{greatest} common divisor of all these infinitely many numbers \(w\), for we can always choose the \(u_k\) so that the corresponding \(w\) contains any given prime divisor \(\mathfrak{p}\) exactly as many times as \(\mathfrak{D}\) itself. If, namely, \(\xi^{(i)}\) is an element of the system divisible by exactly the power of \(\mathfrak{p}\) contained in \(\mathfrak{D}\), set \(u_i=1\) and all the other \(u_l=0\). Thus if \((\xi^{(1)},\ldots\xi^{(n)})\) is a fundamental system for any divisor at all, that divisor must be \(\mathfrak{D}\).

Now let \((\eta^{(1)},\ldots\eta^{(n)})\) be a fundamental system for this divisor \(\mathfrak{D}\). Then by theorem \Go{en-eq-1309-9}{(9)}, proved in the preceding section,
\[|\eta_k^{(i)}|^{2}=\pm n(\mathfrak{D}^{2}\mathfrak{Z}).\]
Since all \(n\) numbers \(\xi^{(i)}\) also contain \(\mathfrak{D}\) and can therefore be represented by the system \((\eta^{(1)},\ldots\eta^{(n)})\), the \(n\) equations
\[\xi^{(i)}=\sum\limits_{k}c_{ik}\eta^{(k)}\]
hold with integer coefficients, that is,
\[\EqKey{en-eq-1314-1c}d(\xi^{(i)})=|c_{ik}|^{2}\cdot d(\eta^{(k)})=\pm|c_{ik}|^{2}\cdot n(\mathfrak{D}^{2}\mathfrak{Z}).\tag{1c}\]
If and only if \(|c_{ik}|^{2}=1\) can the system \((\eta^{(k)})\) in turn be expressed in terms of \((\xi^{(i)})\) with integer coefficients. Only then, therefore, is \((\xi^{(1)},\ldots\xi^{(n)})\) a fundamental system for the divisor \(\mathfrak{D}\); and since \Go{en-eq-1314-1c}{(1c)} then becomes \Go{en-eq-1312-1b}{(1b)}, this completes the required proof.

I now want to give another expression for the necessary and sufficient condition that a system \((\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) be a fundamental system for a divisor. To do this I write equation \Go{en-eq-1312-1b}{(1b)} above in a different but entirely equivalent form. Let \(\mathfrak{D}_p\), \(\mathfrak{Z}_p\), and \(d(\xi^{(1)}\ldots\xi^{(n)})_p\) be the powers of the prime divisors belonging to \(p\), or of \(p\) itself, that are contained respectively in \(\mathfrak{D}\), \(\mathfrak{Z}\), \NFolio{HN08}{244}and \(d(\xi^{(1)},\ldots\xi^{(n)})\). Taking out on each side of equation \Go{en-eq-1312-1b}{(1b)} the part belonging to the prime \(p\) gives the more specific equation
\[d(\xi^{(1)},\ldots\xi^{(n)})_p=n(\mathfrak{D}_p^{2}\mathfrak{Z}_p).\tag{1d}\]
But since taking the product of both sides of this equation over all primes \(p\) gives back the preceding equation \Go{en-eq-1312-1b}{(1b)}, the two conditions are equivalent. We can therefore state the result we have now reached as follows:

A system \((\xi^{(1)},\ldots\xi^{(n)})\) is a fundamental system for the multiples of a divisor \(\mathfrak{D}\) if and only if, for the domain of each prime \(p\), it is a fundamental system for the multiples of the corresponding divisor \(\mathfrak{D}_p\). Conversely, if this is the case, and for the domain of each prime \(p\) the divisor \(\mathfrak{D}_p\) is the one for which \((\xi^{(i)})\) is a fundamental system, then the divisor \(\mathfrak{D}\) belonging to this system equals the product taken over all rational primes \(p\):
\[\EqKey{en-eq-1316-2}\mathfrak{D}=\prod\limits_{(p)}\mathfrak{D}_p.\tag{2}\]
Since, as we will now see, it is very easy to determine the divisor \(\mathfrak{D}_p\) belonging to a fundamental system \((\xi^{(1)},\ldots\xi^{(n)})\), equation \Go{en-eq-1316-2}{(2)} gives a very simple way of finding the divisor \(\mathfrak{D}\) belonging to a fundamental system.

For let \((\xi^{(i)})\) be a fundamental system for the multiples of a divisor \(\mathfrak{D}\), and let, again as on p. 241,
\[\mathfrak{D}_p=\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\tag{3}\]
be the divisor of \(\mathfrak{D}\) belonging to an arbitrary prime
\[\EqKey{en-eq-1317-4}p=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\mathfrak{p}_3^{e_3}.\tag{4}\]
Then this system \((\xi^{(i)})\) is a fundamental system for the multiples of \(\mathfrak{D}_p\) if and only if, for the domain of \(p\), it is equivalent to a system
\[\gamma^{(1)},\ldots\gamma^{(\lambda)};\delta^{(1)},\ldots\delta^{(\mu)};\varepsilon^{(1)}\ldots\varepsilon^{(\nu)}\]
whose three parts \((\gamma^{(i)})\), \((\delta^{(k)})\), \((\varepsilon^{(l)})\) are fundamental systems for the multiples of \(\mathfrak{p}_1^{r_1}\), \(\mathfrak{p}_2^{r_2}\), \(\mathfrak{p}_3^{r_3}\), respectively. These parts can again be chosen so that the expansions of the numbers \((\gamma^{(i)})\) belonging to \(\mathfrak{p}_2\) and \(\mathfrak{p}_3\) are zero, and so on. I will call the system formed from \((\gamma^{(1)},\ldots\gamma^{(\lambda)})\) and its \(\lambda\) conjugates for the domain of \(\mathfrak{p}_1\), \NFolio{HN08}{245}\[(\Gamma_{r_1}^{(1)})=\begin{pmatrix}\gamma_1^{(1)},&\cdots&\gamma_1^{(\lambda)}\\ \vdots&&\\ \gamma_{\lambda}^{(1)},&\cdots&\gamma_{\lambda}^{(\lambda)}\end{pmatrix},\tag{5}\]
\Sp{a partial system of order \(r_1\)} if it is a fundamental system for the multiples of \(\mathfrak{p}_1^{r_1}\), and the corresponding name will apply to the other systems
\[(\Gamma_{r_2}^{(2)})=(\delta_{k_2}^{(i_2)}),\quad (\Gamma_{r_3}^{(3)})=(\varepsilon_{k_3}^{(i_3)}).\tag{5a}\]
We can then state the result we have reached so far as follows:

A system \((\xi_k^{(1)},\xi_k^{(2)},\ldots\xi_k^{(n)})\) is a fundamental system for the multiples of a divisor if and only if, for the domain of each rational prime \(p\), it is equivalent to a system
\[\EqKey{en-eq-1318-6}\begin{pmatrix}\Gamma_{r_1}^{(1)},&0,&0\\ 0,&\Gamma_{r_2}^{(2)},&0\\ 0,&0,&\Gamma_{r_3}^{(3)}\end{pmatrix}\tag{6}\]
that splits into partial systems corresponding to the prime factors \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\) of \(p\). If, moreover, \(r\) is in each case the order of the partial system \((\Gamma_r)\) belonging to a prime divisor \(\mathfrak{p}\), then the divisor \(\mathfrak{D}\) belonging to the fundamental system \((\xi_k^{(i)})\) is uniquely determined by the product over all prime divisors \(\mathfrak{p}\):
\[\mathfrak{D}=\prod\limits_{(\mathfrak{p})}\mathfrak{p}^{r}.\tag{7}\]

Two systems are equivalent to one another for the domain of a prime \(p\) if and only if they can be transformed into one another by an invertible transformation with rational integral \(p\)-adic coefficients. Equivalent systems have in common all the essential properties of their behavior at this prime \(p\). So here, instead of the fundamental systems \((\xi_k^{(i)})\), we can study the equivalent split systems \Go{en-eq-1318-6}{(6)}, and in place of the partial systems \((\Gamma_r)\) of order \(r\) that occur in them we can consider the simplest equivalent systems of this kind, for example those formed from the \(ef=\lambda\) conjugates of a system
\[\begin{gathered}(\eta^{i}\pi^{r+k})=(\pi^{r},\eta\pi^{r},\ldots\eta^{f-1}\pi^{r};\pi^{r+1},\eta\pi^{r+1},\ldots\eta^{f-1}\pi^{r+1};\ldots;\pi^{r+e-1},\ldots\eta^{f-1}\pi^{r+e-1})\\ \begin{pmatrix}i=0,1,\cdots f-1\\ k=0,1,\cdots e-1\end{pmatrix}\end{gathered};\tag{8}\]
\NFolio{HN08}{246}for this system comes from the fundamental system \Go{en-eq-1317-4}{(4)} on p. 222 for the divisor \(\mathfrak{p}^{0}\) by multiplication by \(\pi^{r}\), so by \Go{en-eq-1271-11}{(11)} and \Go{en-eq-1251-11a}{(11a)} on p. 226 it is a fundamental system for the divisor \(\mathfrak{p}^{r}\). When we use these reduced fundamental systems in place of the general ones, most of their otherwise rather hidden properties become so evident that we can simply read them off. The next section will make this clear in the interesting example of the so-called \Sp{complementary divisors}.

\Head{\SecKey{B9-s8}\HeadMark{B9-h1320}{§ 8. Complementary Systems and Complementary Divisors}§ 8. Complementary Systems and Complementary Divisors.}
It is well known that to any system
\[\EqKey{en-eq-1321-1}(\eta_{k}^{(i)})=\begin{pmatrix} \eta_{1}^{(1)}, & \ldots & \eta_{1}^{(n)} \\ \vdots & & \\ \eta_{n}^{(1)}, & \ldots & \eta_{n}^{(n)} \end{pmatrix} \tag{1}\]
with nonzero determinant
\[\mathrm{H}=|\eta_{k}^{(i)}| \tag{1a}\]
there belongs a uniquely determined system, \Sp{the} so-called \Sp{reciprocal system}\Fn{The few lemmas from the theory of determinants needed for this section alone are proved here only briefly. They are set out in detail, for example, in Kronecker's Vorlesungen über die Theorie der Determinanten, Lecture XX.}:
\[\EqKey{en-eq-1321-2}(\overline{\eta}_{k}^{(i)})=\begin{pmatrix} \overline{\eta}_{1}^{(1)}, & \ldots & \overline{\eta}_{1}^{(n)} \\ \vdots & & \\ \overline{\eta}_{n}^{(1)}, & \ldots & \overline{\eta}_{n}^{(n)} \end{pmatrix}=\begin{pmatrix} \frac{\mathrm{H}_{1}^{(1)}}{\mathrm{H}}, & \ldots & \frac{\mathrm{H}_{n}^{(1)}}{\mathrm{H}} \\ \vdots & & \\ \frac{\mathrm{H}_{1}^{(n)}}{\mathrm{H}}, & \ldots & \frac{\mathrm{H}_{n}^{(n)}}{\mathrm{H}} \end{pmatrix}, \tag{2}\]
in which each entry
\[\EqKey{en-eq-1321-2a}\overline{\eta}_{k}^{(i)}=\frac{\mathrm{H}_{i}^{(k)}}{\mathrm{H}} \tag{2a}\]
equals the cofactor \(\mathrm{H}_{i}^{(k)}\) of \(\eta_{i}^{(k)}\) (not of \(\eta_{k}^{(i)}\)) in \Go{en-eq-1321-1}{(1)}, divided by the determinant.

As is well known, the nature of these two systems immediately gives the \(n^{2}\) equations
\[\EqKey{en-eq-1322-3}\overline{H}_{i}V_{l}=\overline{\eta}_{i}^{(1)}\eta_{1}^{(l)}+\overline{\eta}_{i}^{(2)}\eta_{2}^{(l)}+\cdots+\overline{\eta}_{i}^{(n)}\eta_{n}^{(l)}=\delta_{i}^{(l)}, \tag{3}\]
where the symbolic product \(\overline{H}_{i}V_{l}\) means the sum of the products of the entries \((\overline{\eta}_{i}^{(1)}, \ldots \overline{\eta}_{i}^{(n)})\) of the \(i\)th row \(\overline{H}_{i}\) of \Go{en-eq-1321-2}{(2)} with the corresponding \NFolio{HN08}{247}entries of the \(l\)th column \(V_{l}=(\eta_{1}^{(l)}, \ldots \eta_{n}^{(l)})\) of \Go{en-eq-1321-1}{(1)}, and \(\delta_{i}^{(l)}\) is zero or one according as \(i\gtrless l\) or \(i=l\).

By the familiar definition of the product of two systems, these \(n^{2}\) equations can be replaced entirely by the single equation between systems
\[\EqKey{en-eq-1323-3a}(\overline{\eta}_{k}^{(i)})(\eta_{k}^{(i)})=(\overline{H}_{i}V_{l})=(\delta_{k}^{(i)})=(1), \tag{3a}\]
in which the system \((\delta_{k}^{(i)})=(1)\) denotes \Sp{the} so-called \Sp{identity system}, that is, the diagonal system whose diagonal entries are all one and whose other entries are all zero.

From equation \Go{en-eq-1323-3a}{(3a)} it is now easy to deduce the more general relation
\[(\overline{\eta}_{k}^{(i)})(\eta_{k}^{(i)})=(\eta_{k}^{(i)})(\overline{\eta}_{k}^{(i)})=(1), \tag{3b}\]
that is, every system commutes with its reciprocal system.

So if \((\overline{\eta}_{k}^{(i)})\) is reciprocal to \((\eta_{k}^{(i)})\), then conversely \((\eta_{k}^{(i)})\) is reciprocal to \((\overline{\eta}_{k}^{(i)})\) as well.

\noindent Taking determinants in \Go{en-eq-1323-3a}{(3a)} also gives
\[|\overline{\eta}_{k}^{(i)}||\eta_{k}^{(i)}|=1, \tag{3c}\]
that is, the determinants of reciprocal systems are reciprocal numbers.

If
\[(\zeta_{k}^{(i)})=(\eta_{k}^{(i)})(a_{k}^{(i)}) \tag{4}\]
is a system formed from \((\eta_{k}^{(i)})\) by right multiplication by a system \((a_{k}^{(i)})\) with nonzero determinant, then the reciprocal system \((\overline{\zeta}_{k}^{(i)})\) is given by
\[(\overline{\zeta}_{k}^{(i)})=(\overline{a}_{k}^{(i)})(\overline{\eta}_{k}^{(i)}), \tag{4a}\]
for this system does indeed satisfy the equation
\[(\overline{\zeta}_{k}^{(i)})(\zeta_{k}^{(i)})=(\overline{a}_{k}^{(i)})(\overline{\eta}_{k}^{(i)})(\eta_{k}^{(i)})(a_{k}^{(i)})=(\overline{a}_{k}^{(i)})(1)(a_{k}^{(i)})=(1). \tag{4b}\]

The reciprocal system of a product of two (or more than two) factors is the product of the reciprocal systems of the factors, but in reverse order.

If we interchange any two columns in a system \((\eta_{k}^{(i)})\), say \(V_{1}\) and \(V_{2}\), and at the same time interchange the two corresponding rows \(\overline{H}_{1}\) and \(\overline{H}_{2}\) in the reciprocal system \((\overline{\eta}_{k}^{(i)})\), then the resulting systems obviously satisfy the \NFolio{HN08}{248}equations \Go{en-eq-1323-3a}{(3a)} as well, since this interchange changes only the order of those equations. The systems altered in this way are therefore reciprocal too.

In place of the reciprocal systems I will now consider the so-called \Sp{complementary systems}, which differ from them in no essential way and are related to them by the following definition:

The complementary system \((\breve{\eta}_{k}^{(i)})\) belonging to a system \((\eta_{k}^{(i)})\) comes from the reciprocal system \((\overline{\eta}_{k}^{(i)})\) by interchanging the rows and columns.

\noindent Thus by \Go{en-eq-1321-2a}{(2a)} we have in general
\[\breve{\eta}_{k}^{(i)}=\overline{\eta}_{i}^{(k)}=\frac{\mathrm{H}_{k}^{(i)}}{\mathrm{H}}, \tag{5}\]
that is, \(\breve{\eta}_{k}^{(i)}\) equals the cofactor \(\mathrm{H}_{k}^{(i)}\) of the \Sp{corresponding} entry \(\eta_{k}^{(i)}\), divided by the determinant.

If we now carry over the results we found for the reciprocal system to the complementary system, we get the following theorems:

Every system \((\eta_{k}^{(i)})\) with nonzero determinant \(\mathrm{H}\) has exactly one complementary system
\[(\breve{\eta}_{k}^{(i)})=\left(\frac{\mathrm{H}_{k}^{(i)}}{\mathrm{H}}\right) \tag{5}\]
whose entries are related to those of \((\eta_{k}^{(i)})\) by the \(n^{2}\) equations
\[\EqKey{en-eq-1334-5a}\breve{V}_{i}V_{l}=\sum_{k=1}^{n}\breve{\eta}_{k}^{(i)}\eta_{k}^{(l)}=\breve{\eta}_{1}^{(i)}\eta_{1}^{(l)}+\cdots+\breve{\eta}_{n}^{(i)}\eta_{n}^{(l)}=\delta_{il}, \tag{5a}\]
or alternatively by the corresponding equations for the rows:
\[\breve{H}_{i}H_{l}=\sum_{k}\breve{\eta}_{i}^{(k)}\eta_{l}^{(k)}=\delta_{il}. \tag{5b}\]
If \((\breve{\eta}_{k}^{(i)})\) is complementary to \((\eta_{k}^{(i)})\), then conversely the second system is complementary to the first. Complementary systems have reciprocal determinants.

\noindent Finally, if we make the same interchange of two rows or of two columns in both complementary systems, say of \(H_{1}\) with \(H_{2}\) and of \(\breve{H}_{1}\) with \(\breve{H}_{2}\), the resulting systems remain complementary.

If
\[\EqKey{en-eq-1336-6}(\zeta_{k}^{(i)})=(\eta_{k}^{(i)})(a_{k}^{(i)}) \tag{6}\]
\NFolio{HN08}{249}is the product of two systems with nonzero determinants, then on passing to the reciprocal systems we found
\[\EqKey{en-eq-1336-6a}(\overline{\zeta}_{k}^{(i)})=(\overline{a}_{k}^{(i)})(\overline{\eta}_{k}^{(i)}). \tag{6a}\]
If we now interchange the rows and columns of the reciprocal systems on both sides, turning them into the complementary systems, the \(n^{2}\) equations for the product that follow from \Go{en-eq-1336-6a}{(6a)},
\[\overline{\zeta}_{i}^{(l)}=\sum_{k}\overline{a}_{i}^{(k)}\overline{\eta}_{k}^{(l)}=H_{i}(\overline{a})V_{l}(\overline{\eta}), \tag{6b}\]
become
\[\breve{\zeta}_{l}^{(i)}=\sum_{k}\breve{a}_{k}^{(i)}\breve{\eta}_{l}^{(k)}, \tag{6c}\]
or, if we also interchange the index \Sp{labels} \(i\) and \(l\) on both sides,
\[\breve{\zeta}_{i}^{(l)}=\sum_{k}\breve{\eta}_{i}^{(k)}\breve{a}_{k}^{(l)}=H_{i}(\breve{\eta})V_{l}(\breve{a}). \tag{6d}\]
That is, the equation between systems
\[\EqKey{en-eq-1336-6e}(\breve{\zeta}_{k}^{(i)})=(\breve{\eta}_{k}^{(i)})(\breve{a}_{k}^{(i)}). \tag{6e}\]
holds.

The system complementary to a product of two (or more) systems is the product of the complements of the factors in the \Sp{same} order.

I now assume, in particular, that the system \((\eta_{k}^{(i)})\) splits into subsystems as follows:
\[\EqKey{en-eq-1338-7}(\eta_{k}^{(i)})=\begin{pmatrix} \mathrm{H}^{(1)}, & 0 \\ 0, & \mathrm{H}^{(2)} \end{pmatrix}=\begin{pmatrix} \eta_{1}^{(1)} & \ldots & \eta_{1}^{(\lambda)} & 0 & \ldots & 0 \\ \vdots & & & & & \\ \eta_{\lambda}^{(1)} & \ldots & \eta_{\lambda}^{(\lambda)} & 0 & \ldots & 0 \\ 0 & \ldots & 0 & \eta_{\lambda+1}^{(\lambda+1)} & \ldots & \eta_{\lambda+1}^{(n)} \\ \vdots & & \vdots & \vdots & & \\ 0 & & 0 & \eta_{n}^{(\lambda+1)} & \ldots & \eta_{n}^{(n)} \end{pmatrix}, \tag{7}\]
and that its determinant
\[|\eta_{k}^{(i)}|=|\mathrm{H}^{(1)}|\cdot|\mathrm{H}^{(2)}| \tag{7a}\]
is nonzero. Then the subsystems \((\mathrm{H}^{(1)})\) and \((\mathrm{H}^{(2)})\) have nonzero determinants as well. Each of these two smaller systems therefore has a complementary system, \((\breve{\mathrm{H}}^{(1)})\) and \((\breve{\mathrm{H}}^{(2)})\), of orders \(\lambda\) and \((n-\lambda)\), respectively, and we can \NFolio{HN08}{250}easily show that the system complementary to \((\eta_{k}^{(i)})\) is made up of them as follows:
\[\EqKey{en-eq-1338-7b}(\breve{\eta}_{k}^{(i)})=\begin{pmatrix} \breve{\mathrm{H}}^{(1)}, & 0 \\ 0, & \breve{\mathrm{H}}^{(2)} \end{pmatrix}=\begin{pmatrix} \breve{\eta}_{1}^{(1)} & \ldots & \breve{\eta}_{1}^{(\lambda)} & 0 & \ldots & 0 \\ \vdots & & & & & \\ \breve{\eta}_{\lambda}^{(1)} & \ldots & \breve{\eta}_{\lambda}^{(\lambda)} & 0 & \ldots & 0 \\ 0 & \ldots & 0 & \breve{\eta}_{\lambda+1}^{(\lambda+1)} & \ldots & \breve{\eta}_{\lambda+1}^{(n)} \\ \vdots & & \vdots & \vdots & & \\ 0 & & 0 & \breve{\eta}_{n}^{(\lambda+1)} & \ldots & \breve{\eta}_{n}^{(n)} \end{pmatrix}. \tag{7b}\]
Indeed, the equations characteristic of complementary systems,
\[\EqKey{en-eq-1338-7c}V_{i}(\eta)V_{l}(\breve{\eta})=\delta_{il}, \tag{7c}\]
hold for the two systems \Go{en-eq-1338-7}{(7)} and \Go{en-eq-1338-7b}{(7b)}. For if \(i\) and \(l\) both belong to the sequence \((1, 2, \ldots \lambda)\) or both to the sequence \((\lambda+1, \ldots n)\), then equation \Go{en-eq-1338-7c}{(7c)} holds because \(\mathrm{H}^{(1)}\) and \(\breve{\mathrm{H}}^{(1)}\), or \(\mathrm{H}^{(2)}\) and \(\breve{\mathrm{H}}^{(2)}\), are complementary. If, on the other hand, one of the indices \(i\) and \(l\) belongs to the first sequence of numbers and the other to the second, then
\[V_{i}(\eta)V_{l}(\breve{\eta})=0,\]
since in each of the \(n\) products on the left at least one factor is zero. Since exactly the same theorem holds when \((\eta_{k}^{(i)})\) splits into more than two subsystems, we have the following result:

If a system \((\eta_{k}^{(i)})\) with nonzero determinant is made up of subsystems, its complementary system is made up of the complementary subsystems in the same way.

I now use these results to study algebraic systems. Let \((\eta^{(1)}, \eta^{(2)}, \ldots \eta^{(n)})\) be an arbitrary algebraic system of the field \(K(\alpha)\), and let \((\eta_{k}^{(i)})\) be the matrix formed from the \(n^{2}\) algebraic numbers conjugate to \((\eta^{(1)}, \ldots \eta^{(n)})\), so that its rows \(H_{i}\) contain the numbers in the field \(K(\alpha_{i})\) conjugate to that system.

If, then, as we will assume, the determinant \(\mathrm{H}=|\eta_{k}^{(i)}|\) is nonzero, the system \((\eta_{k}^{(i)})\) has a uniquely determined complementary system
\[\EqKey{en-eq-1341-8}(\breve{\eta}_{k}^{(i)})=\left(\frac{\mathrm{H}_{k}^{(i)}}{\mathrm{H}}\right), \tag{8}\]
whose entries \((\breve{\eta}_{k}^{(i)})\) are therefore rational functions of \((\alpha_{1}, \alpha_{2}, \ldots \alpha_{n})\) as well. I can readily show, first, that here too the entries of one row, say the first row \(\breve{H}_{1}\), are rational functions of \(\alpha_{1}\) \Sp{alone}, that is, \NFolio{HN08}{251}numbers of the field \(K(\alpha_{1})\), and that the entries of the other rows are conjugate to the corresponding entries of \(\breve{H}_{1}\) for the fields \(K(\alpha_{2})\), \(\ldots\) \(K(\alpha_{n})\). For if we interchange any two roots \(\alpha_{i}\) and \(\alpha_{k}\) of the defining equation, the only rows of the system \((\eta_{k}^{(i)})\) that interchange are the two corresponding rows \(H_{i}\) and \(H_{k}\); the others remain unchanged. By the theorem just proved at the bottom of p. 248, the same rows \(\breve{H}_{i}\) and \(\breve{H}_{k}\) then interchange in the complementary system. It follows, for example, that the entries \((\breve{\eta}_{1}^{(1)}, \ldots \breve{\eta}_{1}^{(n)})\) of the first row \(\breve{H}_{1}\) of \((\breve{\eta}_{k}^{(i)})\) are rational functions of \((\alpha_{1}, \alpha_{2}, \ldots \alpha_{n})\) that do not change when we permute two roots \(\alpha_{i}\) and \(\alpha_{k}\) in the sequence \((\alpha_{2}, \ldots \alpha_{n})\). So they are symmetric functions of \(\alpha_{2}\), \(\ldots\) \(\alpha_{n}\), that is, they can be expressed rationally in terms of \(\alpha_{1}\) alone. But finally, since, for example, \(\breve{H}_{1}\) goes over into \(\breve{H}_{i}\) when \(\alpha_{1}\) and \(\alpha_{i}\) are interchanged, it follows that, for example, the entries \((\breve{\eta}_{i}^{(1)}, \ldots \breve{\eta}_{i}^{(n)})\) of \(\breve{H}_{i}\) are the same rational functions of \(\alpha_{i}\) as the corresponding entries of the row \(\breve{H}_{1}\) were of \(\alpha_{1}\). This completes the required proof.

Thus every algebraic system \((\eta^{(1)}, \ldots \eta^{(n)})\) of the field \(K(\alpha)\) with nonzero determinant has a uniquely determined complementary system \((\breve{\eta}^{(1)}, \breve{\eta}^{(2)}, \ldots \breve{\eta}^{(n)})\) of the same field.

If \((\eta^{(i)})\) and \((\breve{\eta}^{(i)})\) are two complementary systems, and \((\eta_{k}^{(i)})\) and \((\breve{\eta}_{k}^{(i)})\) the corresponding complementary matrices, then by \Go{en-eq-1334-5a}{(5a)} they are related in such a way that the \(n^{2}\) equations
\[\EqKey{en-eq-1343-9}V^{(i)}\breve{V}^{(l)}=\sum_{k=1}^{n}\eta_{k}^{(i)}\breve{\eta}_{k}^{(l)}=\delta_{il} \tag{9}\]
always hold, and these equations uniquely determine the complementary system. Now for algebraic systems the numbers in a column \(V^{(i)}\) or \(\breve{V}^{(l)}\) are all the algebraic numbers conjugate to \(\eta^{(i)}\) or \(\breve{\eta}^{(l)}\), respectively.

Following Dedekind, I will from now on always call the sum of the \(n\) conjugates \(\zeta_{1}\), \(\zeta_{2}\), \(\ldots\) \(\zeta_{n}\) of an algebraic number \(\zeta\) of order \(n\) \Sp{the trace of} \(\zeta\) and denote it by
\[\EqKey{en-eq-1344-9a}S(\zeta)=\zeta_{1}+\zeta_{2}+\cdots+\zeta_{n}. \tag{9a}\]
I can then replace those \(n^{2}\) characteristic equations \Go{en-eq-1343-9}{(9)} with the simpler ones
\[\EqKey{en-eq-1344-9b}S(\eta^{(i)}\breve{\eta}^{(l)})=\delta_{il}. \tag{9b}\]
\NFolio{HN08}{252}I will now combine these equations into a single one by the following argument:

If \((\eta^{(1)}, \ldots \eta^{(n)})\) is an arbitrary algebraic system, I will call the linear form with indeterminate coefficients
\[w=u_{1}\eta^{(1)}+u_{2}\eta^{(2)}+\cdots+u_{n}\eta^{(n)} \tag{10}\]
\Sp{the linear form belonging to that system}. Every such linear form \(w\) then has \(n\) conjugate forms
\[w_{i}=u_{1}\eta_{i}^{(1)}+\cdots+u_{n}\eta_{i}^{(n)}, \quad (i=1, 2, \cdots n), \tag{10a}\]
which come from \(w\) by replacing \(\alpha\) successively by \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{n}\).

Now let \((\eta^{(i)})\) and \((\breve{\eta}^{(i)})\) be two complementary systems and
\[w=\sum_{i}u_{i}\eta^{(i)}, \quad \breve{w}=\sum_{i}\breve{u}_{i}\breve{\eta}^{(i)} \tag{11}\]
the corresponding linear forms, which I will call \Sp{complementary linear forms}. If we then form the product
\[w\breve{w}=\sum_{i}\sum_{l}u_{i}\breve{u}_{l}\eta^{(i)}\breve{\eta}^{(l)} \tag{11a}\]
and add the \(n\) conjugate products \(w_{i}\breve{w}_{i}\), the remarkable and simple relation
\[\EqKey{en-eq-1346-11b}S(w\breve{w})=\sum_{i}\sum_{l}u_{i}\breve{u}_{l}\delta_{il}=u_{1}\breve{u}_{1}+u_{2}\breve{u}_{2}+\cdots+u_{n}\breve{u}_{n} \tag{11b}\]
follows at once from equations \Go{en-eq-1344-9b}{(9b)}. Conversely, we recover the \(n^{2}\) equations \Go{en-eq-1344-9b}{(9b)} by setting, for each combination of indices \((i, l)\), \(u_{i}=\breve{u}_{l}=1\) and all the other indeterminates equal to zero in \Go{en-eq-1346-11b}{(11b)}. This gives us the theorem:

Two algebraic linear forms \(w\) and \(\breve{w}\) are complementary if and only if the trace \(S(w\breve{w})\) of their product equals the so-called \Sp{unit form} \(\sum u_{i}\breve{u}_{i}\).

I now give a few elementary properties of complementary algebraic systems that will make the proof of the fundamental theorem I am about to state much easier. Let \((\eta^{(1)}, \ldots \eta^{(n)})\) be an arbitrary algebraic system with nonzero determinant. If \((\zeta^{(1)}, \ldots \zeta^{(n)})\) is any other algebraic system of the same field, its elements are related to those of the system \((\eta^{(i)})\) by a substitution
\[\EqKey{en-eq-1348-12}\zeta^{(i)}=\sum_{k=1}^{n}a_{k}^{(i)}\eta^{(k)} \tag{12}\]
\NFolio{HN08}{253}with rational coefficients. Its determinant \(|a_{k}^{(i)}|\) is nonzero if the system \((\zeta^{(i)})\) also has nonzero determinant, as we will assume. Now equations \Go{en-eq-1348-12}{(12)} give the equation between systems
\[(\zeta_{k}^{(i)})=(\eta_{k}^{(i)})(a_{k}^{(i)}). \tag{12a}\]
Passing here to the complementary systems, we have by \Go{en-eq-1336-6e}{(6e)} the equation
\[(\breve{\zeta}_{k}^{(i)})=(\breve{\eta}_{k}^{(i)})(\breve{a}_{k}^{(i)}), \tag{12b}\]
from which it follows that the elements \((\breve{\zeta}^{(i)})\) and \((\breve{\eta}^{(i)})\) of the two complementary systems are related by the equations
\[\breve{\zeta}^{(i)}=\sum\breve{a}_{k}^{(i)}\breve{\eta}^{(k)}. \tag{12c}\]
This gives us the theorem:

If an algebraic system \((\zeta^{(i)})\) is formed from another system \((\eta^{(i)})\) by the substitution \((a_{k}^{(i)})\), then the complementary system \((\breve{\zeta}^{(i)})\) is related to the complementary system \((\breve{\eta}^{(i)})\) by the complementary substitution \((\breve{a}_{k}^{(i)})\).

\noindent If, in particular, the substitution system \((a_{k}^{(i)})\) is integral and unimodular, the same holds for the complementary system \((\breve{a}_{k}^{(i)})\), since the only denominator that occurs in the latter is the determinant \(|a_{k}^{(i)}|\). The corresponding statement holds for the domain of a prime \(p\) when the entries \(a_{k}^{(i)}\) are integral modulo \(p\), that is, are integral \(p\)-adic numbers, and the determinant is a unit modulo \(p\). Let us call two systems \((\eta^{(i)})\) and \((\zeta^{(i)})\) \Sp{absolutely equivalent or equivalent for the domain of \(p\)} if each is related to the other by a substitution that is integral absolutely or modulo \(p\), respectively. We can then state the result we have just found as follows:

\LineKey{en-eq-1351-12d}\Go{en-eq-1351-12d}{(12d)} If two systems \((\eta^{(i)})\) and \((\zeta^{(i)})\) are absolutely equivalent or equivalent for the domain of \(p\), the same holds, respectively, for the two complementary systems \((\breve{\eta}^{(i)})\) and \((\breve{\zeta}^{(i)})\).

If \((\eta^{(i)})\) and \((\breve{\eta}^{(i)})\) are two complementary systems of a field \(K(\alpha)\) and \(\xi\) is an arbitrary number of the same field, then
\[\EqKey{en-eq-1352-13}(\xi\eta^{(1)}, \ldots \xi\eta^{(n)}) \text{ and } \left(\frac{\breve{\eta}^{(1)}}{\xi}, \cdots \frac{\breve{\eta}^{(n)}}{\xi}\right) \tag{13}\]
are also complementary systems.

\noindent For if \(w\) and \(\breve{w}\) are the linear forms belonging to the first complementary systems, \NFolio{HN08}{254}then the forms \(\xi w\) and \(\frac{\breve{w}}{\xi}\) correspond to the last two. Thus we do indeed have
\[S\left((\xi w)\cdot\left(\frac{\breve{w}}{\xi}\right)\right)=S(w\breve{w})=\sum u_{i}\breve{u}_{i}. \tag{14}\]

Now let \(\eta\) be an arbitrary algebraic number of order \(\nu\), and let
\[g(x)=x^{\nu}+a_{\nu-1}x^{\nu-1}+a_{\nu-2}x^{\nu-2}+\cdots+a_{0}=0 \tag{15}\]
be the irreducible equation satisfied by the \(\nu\) conjugate numbers \(\eta_{1}\), \(\eta_{2}\), \(\ldots\) \(\eta_{\nu}\). We are to determine the system \((\breve{\eta}^{(0)}, \breve{\eta}^{(1)}, \ldots \breve{\eta}^{(\nu-1)})\) complementary to
\[(1, \eta, \eta^{2}, \ldots \eta^{\nu-1}). \tag{16}\]

Expanding the quotient
\[\frac{g(x)}{(x-\eta)g'(\eta)}=\frac{1}{g'(\eta)}\cdot\frac{g(x)-g(\eta)}{x-\eta}=\breve{\eta}^{(0)}+\breve{\eta}^{(1)}x+\cdots+\breve{\eta}^{(\nu-1)}x^{\nu-1} \tag{17}\]
in powers of \(x\) gives a polynomial in \(x\) of degree \(\nu-1\), whose coefficients are rational functions of \(\eta\), that is, numbers of the field \(K(\eta)\). In fact, as the division shows,
\[\EqKey{en-eq-1355-17a}\begin{aligned} \breve{\eta}^{(0)} &=\frac{\eta^{\nu-1}+a_{\nu-1}\eta^{\nu-2}+a_{\nu-2}\eta^{\nu-3}+\cdots+a_{1}}{g'(\eta)}, \\ \breve{\eta}^{(1)} &=\frac{\eta^{\nu-2}+a_{\nu-1}\eta^{\nu-3}+\cdots+a_{2}}{g'(\eta)}, \\ \vdots & \\ \breve{\eta}^{(\nu-1)} &=\frac{1}{g'(\eta)}. \end{aligned} \tag{17a}\]
These \(\nu\) numbers \((\breve{\eta}^{(i)})\) then form the complementary system to \((\eta^{i})\). For if we form the sum
\[\begin{aligned} & S((u_{0}+u_{1}\eta+\cdots+u_{\nu-1}\eta^{\nu-1})(\breve{\eta}^{(0)}+\breve{\eta}^{(1)}x+\cdots+\breve{\eta}^{(\nu-1)}x^{\nu-1})) \\ & \quad =S\left((u_{0}+u_{1}\eta+\cdots+u_{\nu-1}\eta^{\nu-1})\frac{g(x)}{(x-\eta)g'(\eta)}\right), \end{aligned} \tag{18}\]
it is a polynomial in \(x\) of degree \(\nu-1\), which by Lagrange's interpolation formula equals
\[\EqKey{en-eq-1355-18a}u_{0}+u_{1}x+\cdots+u_{\nu-1}x^{\nu-1}. \tag{18a}\]
Indeed, the sum \NFolio{HN08}{255}\[\sum_{i=1}^{\nu}(u_{0}+u_{1}\eta_{i}+\cdots+u_{\nu-1}\eta_{i}^{\nu-1})\frac{g(x)}{(x-\eta_{i})g'(\eta_{i})} \tag{18b}\]
equals the function \Go{en-eq-1355-18a}{(18a)}, because it is a polynomial in \(x\) of degree \(\nu-1\) that agrees with that function at the \(\nu\) values \(x=\eta_{i}\). So if we equate the coefficients of all the products \(u_{i}x^{l}\) on both sides of the identity we have just proved,
\[\begin{gathered} S((u_{0}+u_{1}\eta+\cdots+u_{\nu-1}\eta^{\nu-1})(\breve{\eta}^{(0)}+\breve{\eta}^{(1)}x+\cdots+\breve{\eta}^{(\nu-1)}x^{\nu-1})) \\ =u_{0}+u_{1}x+\cdots+u_{\nu-1}x^{\nu-1} \end{gathered},\]
we get the \(\nu^{2}\) equations
\[S(\eta^{i}\breve{\eta}^{(l)})=\delta_{il}, \tag{18c}\]
which say that the two systems \((\eta^{i})\) and \((\breve{\eta}^{(i)})\) are indeed complementary.

Equations \Go{en-eq-1355-17a}{(17a)} show that the system
\[\EqKey{en-eq-1356-19}(\breve{\eta}^{(0)}, \breve{\eta}^{(1)}, \ldots \breve{\eta}^{(\nu-1)}) \tag{19}\]
comes from the system
\[\EqKey{en-eq-1356-19a}\left(\frac{\eta^{\nu-1}}{g'(\eta)}, \frac{\eta^{\nu-2}}{g'(\eta)}, \cdots \frac{1}{g'(\eta)}\right) \tag{19a}\]
by the linear substitution
\[\EqKey{en-eq-1356-19b}(a_{k}^{(i)})=\begin{pmatrix} 1, & a_{\nu-1}, & a_{\nu-2}, & \ldots & a_{1} \\ 0, & 1, & a_{\nu-1}, & \ldots & a_{2} \\ 0, & 0, & 1, & \ldots & a_{3} \\ \vdots & & & & \\ 0, & 0, & 0, & \ldots & 1 \end{pmatrix} \tag{19b}\]
with determinant \(|a_{k}^{(i)}|=1\). So if \(\eta\) is an algebraic integer, the coefficients \(a_{i}\) of its equation are integers as well. In that case the two systems \Go{en-eq-1356-19}{(19)} and \Go{en-eq-1356-19a}{(19a)} are equivalent, since they are related by the unimodular integral substitution \Go{en-eq-1356-19b}{(19b)}. Thus the following theorem holds:

If \(\eta\) is any algebraic integer of order \(\nu\) satisfying the equation \(g(x)=0\), then the system complementary to
\[(1, \eta, \ldots \eta^{\nu-1})\]
is equivalent to the system
\[\EqKey{en-eq-1357-19c}\left(\frac{1}{g'(\eta)}, \frac{\eta}{g'(\eta)}, \cdots \frac{\eta^{\nu-1}}{g'(\eta)}\right). \tag{19c}\]

\NFolio{HN08}{256}I apply this result to determine the system complementary to the partial system of order \(r\) given on p. 245 in \Go{en-eq-1341-8}{(8)}:
\[\EqKey{en-eq-1358-20}\eta^{i}\pi^{k+r} \quad \begin{pmatrix} i=0, 1, \cdots f-1 \\ k=0, 1, \cdots e-1 \end{pmatrix}. \tag{20}\]
Since this differs from a partial system of order zero,
\[\eta^{i}\pi^{k} \quad \begin{pmatrix} i=0, 1, \cdots f-1 \\ k=0, 1, \cdots e-1 \end{pmatrix}, \tag{20a}\]
only by the common factor \(\pi^{r}\), we need only find the system complementary to the latter; by \Go{en-eq-1352-13}{(13)} the system complementary to \Go{en-eq-1358-20}{(20)} then follows simply by dividing by \(\pi^{r}\).

Now let
\[\EqKey{en-eq-1359-21}\begin{aligned} \varphi(x) &=x^{f}+a_{f-1}x^{f-1}+\cdots+a_{0}=(x-\eta_{1})(x-\eta_{2})\cdots(x-\eta_{f})=0, \\ \psi(y, \eta_{i}) &=y^{e}+pC_{e-1}y^{e-1}+\cdots+pC_{0}=(y-\pi_{1}^{(i)})(y-\pi_{2}^{(i)})\cdots(y-\pi_{e}^{(i)})=0 \end{aligned} \tag{21}\]
be the equations satisfied by the \(f\) conjugates of \(\eta\) and the \(ef\) conjugates of \(\pi^{(i)}\) for \(i=1, 2, \cdots f\). If we again form the two quotients
\[\EqKey{en-eq-1359-21a}\begin{aligned} \frac{\varphi(x)}{(x-\eta)\varphi'(\eta)} &=\breve{\eta}^{(0)}+\breve{\eta}^{(1)}x+\cdots+\breve{\eta}^{(f-1)}x^{f-1}, \\ \frac{\psi(y, \eta)}{(y-\pi)\psi'(\pi)} &=\breve{\pi}^{(0)}+\breve{\pi}^{(1)}y+\cdots+\breve{\pi}^{(e-1)}y^{e-1}, \end{aligned} \tag{21a}\]
where the coefficients \(\breve{\eta}^{(i)}\) and \(\breve{\pi}^{(k)}\) have the meaning given by \Go{en-eq-1355-17a}{(17a)},
\[\begin{aligned} \breve{\eta}^{(i)} &=\frac{\eta^{f-i-1}+a_{f-1}\eta^{f-i-2}+\cdots+a_{i+1}}{\varphi'(\eta)}, \\ \breve{\pi}^{(k)} &=\frac{\pi^{e-k-1}+pC_{e-1}\pi^{e-k-2}+\cdots+pC_{k+1}}{\psi'(\pi, \eta)}, \end{aligned} \tag{22}\]
then I claim that the system formed from these numbers,
\[(\breve{\eta}^{(i)}\breve{\pi}^{(k)}) \quad \begin{pmatrix} i=0, 1, \cdots f-1 \\ k=0, 1, \cdots e-1 \end{pmatrix}, \tag{22a}\]
is the complementary system to \((\eta^{i}\pi^{k})\).

The proof of this theorem again follows at once from the identity
\[\begin{aligned} & \sum_{l=1}^{f}\sum_{m=1}^{e}(u_{0}+u_{1}\eta_{l}+\cdots+u_{f-1}\eta_{l}^{f-1})(v_{0}+v_{1}\pi_{m}^{(l)}+\cdots+v_{e-1}{\pi_{m}^{(l)}}^{e-1}) \\ & \quad \times\frac{\varphi(x)}{(x-\eta_{l})\varphi'(\eta_{l})}\frac{\psi(y, \eta_{l})}{(y-\pi_{m}^{(l)})\psi'(\pi_{m}^{(l)}, \eta_{l})} \\ & \quad =(u_{0}+u_{1}x+\cdots+u_{f-1}x^{f-1})(v_{0}+v_{1}y+\cdots+v_{e-1}y^{e-1}), \end{aligned} \tag{23}\]
\NFolio{HN08}{257}which here too is nothing more than a special case of Lagrange's interpolation formula. For the polynomial on the right, of degree \((f-1)\) in \(x\) and \((e-1)\) in \(y\), agrees with the sum on the left at the \(ef\) pairs of values \((x=\eta_{l}, y=\pi_{m}^{(l)})\), so it is identical with that sum. But if we replace the last two factors in each term of the sum on the left by their expansions \Go{en-eq-1359-21a}{(21a)} and then multiply out on both sides, that equation becomes
\[S\left(\left(\sum_{i, k}u_{i}v_{k}\eta^{i}\pi^{k}\right)\left(\sum_{i', k'}x^{i'}y^{k'}\breve{\eta}^{(i')}\breve{\pi}^{(k')}\right)\right)=\sum_{i, k}u_{i}v_{k}x^{i}y^{k}, \tag{23a}\]
and by comparing coefficients we find the following \((ef)^{2}\) equations:
\[S((\eta^{i}\pi^{k})(\breve{\eta}^{(i')}\breve{\pi}^{(k')}))=\left\{\begin{aligned} & 1 \\ & 0 \end{aligned}\right., \tag{23b}\]
according as the two pairs of indices \((i, k)\) and \((i', k')\) are the same or different. And these equations do indeed say that the two systems
\[(\eta^{i}\pi^{k}) \text{ and } (\breve{\eta}^{(i)}\breve{\pi}^{(k)})\]
are complementary. Finally, as already mentioned above, it follows that for the general partial system of order \(r\)
\[(\eta^{i}\pi^{r+k}) \text{ the system } \left(\frac{\breve{\eta}^{(i)}\breve{\pi}^{(k)}}{\pi^{r}}\right) \tag{24}\]
is the complement.

Now the partial system of order \(r\), \((\eta^{i}\pi^{r+k})\), was, as we proved on p. 245 in \Go{en-eq-1341-8}{(8)}, a fundamental system for all multiples of \(\mathfrak{p}^{r}\), with \(\mathfrak{p}\) the corresponding prime divisor. It is a particularly important and remarkable fact that the complementary system \(\left(\frac{\breve{\eta}^{(i)}\breve{\pi}^{(k)}}{\pi^{r}}\right)\) is also a fundamental system for the multiples of another power \(\mathfrak{p}^{\breve{r}}\) of the same prime divisor, namely the one for which
\[\EqKey{en-eq-1361-25}\mathfrak{p}^{r+\breve{r}}=\frac{1}{\mathfrak{p}^{\overline{e}-1}} \tag{25}\]
holds, where \(\overline{e}\) again denotes the order of ramification of \(\mathfrak{p}\).

For this I need only show that the system complementary to \((\eta^{i}\pi^{r+k})\),
\[\left(\frac{\breve{\eta}^{(i)}\breve{\pi}^{(k)}}{\pi^{r}}\right),\]
\NFolio{HN08}{258}is equivalent to the partial system
\[(\eta^{i}\pi^{\breve{r}+k}),\]
where \(\breve{r}\) is defined by equation \Go{en-eq-1361-25}{(25)}; that is, that the \(ef\) elements of the complementary system can be expressed as homogeneous linear combinations of those of the partial system \((\eta^{i}\pi^{\breve{r}+k})\) with coefficients integral modulo \(p\), and that the converse holds as well.

Now theorem \Go{en-eq-1357-19c}{(19c)} shows that the system
\[(\breve{\eta}^{(0)}, \breve{\eta}^{(1)}, \ldots \breve{\eta}^{(f-1)})\]
is equivalent to
\[\left(\frac{1}{\varphi'(\eta)}, \frac{\eta}{\varphi'(\eta)}, \cdots \frac{\eta^{f-1}}{\varphi'(\eta)}\right),\]
that is, that the numbers \(\breve{\eta}^{(i)}\) can be expressed as homogeneous linear combinations of the elements \(\frac{\eta^{i}}{\varphi'(\eta)}\) with integer coefficients, and conversely. The same theorem also shows that the elements of the systems
\[(\breve{\pi}^{(0)}, \breve{\pi}^{(1)}, \ldots \breve{\pi}^{(e-1)}) \text{ and } \left(\frac{1}{\psi'(\pi)}, \frac{\pi}{\psi'(\pi)}, \cdots \frac{\pi^{e-1}}{\psi'(\pi)}\right)\]
can be expressed in terms of one another as homogeneous linear combinations with integral coefficients. Here, to be sure, by \Go{en-eq-1356-19}{(19)} and \Go{en-eq-1359-21}{(21)} the substitution coefficients are not rational integers but \Sp{integral} algebraic numbers of \(K(\eta)\); this makes no difference to what follows. It follows that every element of the system \((\breve{\eta}^{(i)}\breve{\pi}^{(k)})\) can likewise be expressed as a homogeneous linear combination with integer coefficients of the elements of the system
\[\left(\frac{\eta^{i}\pi^{k}}{\varphi'(\eta)\psi'(\pi)}\right),\]
and that the converse also holds. For I need only multiply each of the linear equations for \(\breve{\eta}^{(0)}\), \(\breve{\eta}^{(1)}\), \(\ldots\) \(\breve{\eta}^{(f-1)}\) by each equation for \(\breve{\pi}^{(0)}\), \(\breve{\pi}^{(1)}\), \(\ldots\) \(\breve{\pi}^{(e-1)}\) to get those equations for all the products \(\breve{\eta}^{(i)}\breve{\pi}^{(k)}\), and do the same with the inverse equations. If we then divide both systems by \(\pi^{r}\), it follows that the two systems
\[\left(\frac{\breve{\eta}^{(i)}\breve{\pi}^{(k)}}{\pi^{r}}\right) \text{ and } \left(\frac{\eta^{i}\pi^{k-r}}{\varphi'(\eta)\psi'(\pi)}\right)\]
are equivalent. So all that remains is to see whether the second system is a partial system, and if it is, what its order \(\breve{r}\) is. But \(\varphi'(\eta)\) is a unit modulo \(\mathfrak{p}\) because \(\eta\) belongs to the exponent \(f\), and \(\psi'(\pi)=\pi^{\overline{e}-1}\varepsilon\), where \(\varepsilon\) is also a unit (cf. p. 219 \Go{en-eq-1344-9a}{(9a)}). Thus this second system is equivalent to
\[(\eta^{i}\pi^{-(r-k+\overline{e}-1)})=(\eta^{i}\pi^{\breve{r}+k}),\]
\NFolio{HN08}{259}if we set
\[-(r+\overline{e}-1)=\breve{r} \text{ hence } r+\breve{r}=-(\overline{e}-1).\]
And from this, together with theorem \Go{en-eq-1351-12d}{(12d)}, we do indeed get the theorem:

If a system is a fundamental system for all multiples of a power \(\mathfrak{p}^{r}\) of a prime divisor, its complementary system is also a fundamental system for the multiples of a power \(\mathfrak{p}^{\breve{r}}\) of the same prime divisor, and the two powers always satisfy the equation
\[\EqKey{en-eq-1364-26}\mathfrak{p}^{r}\mathfrak{p}^{\breve{r}}=\frac{1}{\mathfrak{p}^{\overline{e}-1}}. \tag{26}\]

With these results I now prove the fundamental theorem in the theory of complementary systems, which can be stated as follows:

If \((\eta^{(1)}, \eta^{(2)}, \ldots \eta^{(n)})\) is a fundamental system for all multiples of an arbitrarily given divisor \(\mathfrak{D}\), then the complementary system \((\breve{\eta}^{(1)}, \breve{\eta}^{(2)}, \ldots \breve{\eta}^{(n)})\) is also a fundamental system for the multiples of another divisor, the so-called \Sp{complementary divisor} \(\breve{\mathfrak{D}}\). --- Any two complementary divisors \(\mathfrak{D}\) and \(\breve{\mathfrak{D}}\) are always related by the equation
\[\mathfrak{D}\breve{\mathfrak{D}}=\frac{1}{\mathfrak{Z}}, \tag{27}\]
where \(\mathfrak{Z}\) denotes the ramification divisor of the field.

The two complementary systems \((\eta^{(i)})\) and \((\breve{\eta}^{(i)})\) are fundamental systems for the two complementary divisors \(\mathfrak{D}\) and \(\breve{\mathfrak{D}}\), respectively, if and only if, for the domain of each prime \(p\), those same systems are fundamental systems for the multiples of the parts \(\mathfrak{D}_{p}\) and \(\breve{\mathfrak{D}}_{p}\) of those complementary divisors that belong to \(p\). These parts are thus related by the equation
\[\EqKey{en-eq-1367-27a}\mathfrak{D}_{p}\cdot\breve{\mathfrak{D}}_{p}=\frac{1}{\mathfrak{Z}_{p}}, \tag{27a}\]
where \(\mathfrak{Z}_{p}\) denotes the part of the ramification divisor belonging to \(p\). So I need only prove the theorem above for the domain of a rational prime \(p\).

Let \(p=\mathfrak{p}_{1}^{e_{1}}\mathfrak{p}_{2}^{e_{2}}\mathfrak{p}_{3}^{e_{3}}\) then be an arbitrary prime, and let \((\eta^{(i)})\) be, for the domain of \(p\), a fundamental system for the multiples of the divisor
\[\mathfrak{D}_{p}=\mathfrak{p}_{1}^{r_{1}}\mathfrak{p}_{2}^{r_{2}}\mathfrak{p}_{3}^{r_{3}}.\]
By theorem \Go{en-eq-1336-6}{(6)} proved on p. 245, this holds if and only if \NFolio{HN08}{260}\[\EqKey{en-eq-1368-28}(\eta_{k}^{(i)})\sim\begin{pmatrix} \Gamma_{r_{1}}^{(1)}, & 0, & 0 \\ 0, & \Gamma_{r_{2}}^{(2)}, & 0 \\ 0, & 0, & \Gamma_{r_{3}}^{(3)} \end{pmatrix} \quad (p), \tag{28}\]
where in general \(\Gamma_{r_{i}}^{(i)}\) denotes the partial system of order \(r_{i}\) belonging to \(\mathfrak{p}_{i}^{r_{i}}\).

But by the theorem proved in the middle of p. 250 we then have
\[(\breve{\eta}_{k}^{(i)})\sim\begin{pmatrix} \breve{\Gamma}^{(1)}, & 0, & 0 \\ 0, & \breve{\Gamma}^{(2)}, & 0 \\ 0, & 0, & \breve{\Gamma}^{(3)} \end{pmatrix} \quad (p), \tag{28a}\]
where in general \(\breve{\Gamma}^{(i)}\) denotes the system complementary to \(\Gamma_{r_{i}}^{(i)}\). Now since by theorem \Go{en-eq-1364-26}{(26)} each such complementary system \(\breve{\Gamma}^{(i)}\) is also equivalent to a partial system \(\breve{\Gamma}_{\breve{r}_{i}}^{(i)}\), whose order \(\breve{r}_{i}\) is related to \(r_{i}\) by the equation
\[\EqKey{en-eq-1369-28b}r_{i}+\breve{r}_{i}=-(\overline{e}_{i}-1), \tag{28b}\]
equivalence \Go{en-eq-1368-28}{(28)} gives, for the complementary system,
\[(\breve{\eta}_{k}^{(i)})\sim\begin{pmatrix} \breve{\Gamma}_{\breve{r}_{1}}^{(1)}, & 0, & 0 \\ 0, & \breve{\Gamma}_{\breve{r}_{2}}^{(2)}, & 0 \\ 0, & 0, & \breve{\Gamma}_{\breve{r}_{3}}^{(3)} \end{pmatrix} \quad (p). \tag{28c}\]
The system on the right, and hence the one on the left, is thus a fundamental system, namely for the divisor
\[\breve{\mathfrak{D}}_{p}=\mathfrak{p}_{1}^{\breve{r}_{1}}\mathfrak{p}_{2}^{\breve{r}_{2}}\mathfrak{p}_{3}^{\breve{r}_{3}},\]
whose exponents \(\breve{r}_{i}\) are determined by equations \Go{en-eq-1369-28b}{(28b)}. These equations therefore give
\[\mathfrak{D}_{p}\breve{\mathfrak{D}}_{p}=\mathfrak{p}_{1}^{r_{1}+\breve{r}_{1}}\mathfrak{p}_{2}^{r_{2}+\breve{r}_{2}}\mathfrak{p}_{3}^{r_{3}+\breve{r}_{3}}=\frac{1}{\mathfrak{p}_{1}^{\overline{e}_{1}-1}\mathfrak{p}_{2}^{\overline{e}_{2}-1}\mathfrak{p}_{3}^{\overline{e}_{3}-1}}=\frac{1}{\mathfrak{Z}_{p}},\]
which fully proves equation \Go{en-eq-1367-27a}{(27a)} and with it our entire fundamental theorem.

\selectlanguage{english}\frenchspacing
\UnitStart{B10}{CHAPTER 10}{The fundamental form}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~261--297}
\PaperTitle{\NFolio{HN08}{261}Chapter Ten.\NL Algebraic Integers. The Fundamental Form, the Fundamental Equation, and the Fundamental Discriminant of a Field. Essential and Inessential Divisors of the Discriminant. Common Inessential Divisors of the Discriminant.}
\Head{\SecKey{B10-s1}\HeadMark{B10-h1370}{§ 1. The Fundamental Form, the Fundamental Equation, and the Fundamental Discriminant}§ 1. The Fundamental Form, the Fundamental Equation, and the Fundamental Discriminant.}
I now turn to a detailed study of the integers of a field \(K(\alpha)\). It is precisely when we probe the deeper properties of these numbers that we will see how natural the view of algebraic numbers set out here is; after all, the results we are about to derive agree almost word for word with the corresponding results in the theory of curves.

Let \(K(\alpha)\) again be an arbitrary field of order \(n\), and let
\[(\xi^{(1)}, \xi^{(2)}, \ldots \xi^{(n)}) \tag{1}\]
be an arbitrary fundamental system for its algebraic integers, so that all the integers of \(K(\alpha)\) are represented in one and only one way by the corresponding linear form
\[\EqKey{en-eq-1372-1a}w=u_{1}\xi^{(1)}+u_{2}\xi^{(2)}+\cdots+u_{n}\xi^{(n)} \tag{1a}\]
when we let \(u_{1}\), \(u_{2}\), \(\ldots\) \(u_{n}\) run independently through all rational integers. For this reason the linear form \Go{en-eq-1372-1a}{(1a)} with indeterminate coefficients \(u_{i}\) is called \Sp{the fundamental form belonging to \(K(\alpha)\)}.

Another algebraic linear form of the same field,
\[\overline{w}=v_{1}\eta^{(1)}+v_{2}\eta^{(2)}+\cdots+v_{n}\eta^{(n)}, \tag{1b}\]
is likewise a fundamental form if and only if the system \((\eta^{(k)})\) is also a fundamental system, that is, if its elements \NFolio{HN08}{262}are related to those of the system \((\xi^{(i)})\) by a unimodular integral substitution. If this is the case and
\[\EqKey{en-eq-1373-1c}\eta^{(k)}=\sum_{i}c_{ki}\xi^{(i)} \tag{1c}\]
is that substitution, then by it the form \(\overline{w}\) goes over into
\[\overline{w}=\sum_{k}v_{k}\eta^{(k)}=\sum_{k, i}v_{k}c_{ki}\xi^{(i)}=\sum_{i}u_{i}\xi^{(i)}=w \tag{1d}\]
when in \(w\) we set the coefficients
\[u_{i}=\sum_{k}c_{ki}v_{k}, \tag{1e}\]
that is, when we apply to the coefficients \(u_{i}\) the \Sp{transposed substitution} corresponding to \Go{en-eq-1373-1c}{(1c)}, the one in which rows and columns are interchanged. Since it too is unimodular if the original substitution was, we have the theorem:

\LineKey{en-eq-1374-1f}\Go{en-eq-1374-1f}{(1f)} All fundamental forms of the field \(K(\alpha)\) arise from any one of them by an arbitrary unimodular integral transformation of its indeterminates.

More generally, if \((\zeta^{(1)}, \zeta^{(2)}, \ldots \zeta^{(n)})\) is a fundamental system of the field \(K(\alpha)\) for the domain of a prime \(p\), I call the corresponding linear form
\[\EqKey{en-eq-1375-1g}\overline{w}=v_{1}\zeta^{(1)}+v_{2}\zeta^{(2)}+\cdots+v_{n}\zeta^{(n)} \tag{1g}\]
\Sp{a fundamental form for the domain of that prime}. In this case and only in this case the system \((\zeta^{(i)})\) arises from the absolute fundamental system \((\xi^{(i)})\) by a substitution \((c_{ik})\) whose coefficients are integral modulo \(p\) and whose determinant is a unit modulo \(p\). So, exactly as before, we have the theorem that all and only the fundamental forms \Go{en-eq-1375-1g}{(1g)} for the domain of \(p\) arise from any one of them by an arbitrary transformation of the indeterminates \((u_{1}, u_{2}, \ldots u_{n})\) that is unimodular and integral modulo \(p\).

The \(n\) conjugates of a fundamental form,
\[\EqKey{en-eq-1376-2}\begin{aligned} w_{1} &=u_{1}\xi_{1}^{(1)}+u_{2}\xi_{1}^{(2)}+\cdots+u_{n}\xi_{1}^{(n)}, \\ w_{2} &=u_{1}\xi_{2}^{(1)}+u_{2}\xi_{2}^{(2)}+\cdots+u_{n}\xi_{2}^{(n)}, \\ \vdots & \\ w_{n} &=u_{1}\xi_{n}^{(1)}+u_{2}\xi_{n}^{(2)}+\cdots+u_{n}\xi_{n}^{(n)} \end{aligned}, \tag{2}\]
are fundamental forms for the \(n\) conjugate fields
\[K(\alpha_{1}), K(\alpha_{2}), \ldots K(\alpha_{n}).\]
\NFolio{HN08}{263}From them we get all the conjugate algebraic integers of \(K(\alpha)\) and only those by giving the indeterminates \(u_{i}\) in \Go{en-eq-1376-2}{(2)} all integer values.

For indeterminate \(u_{1}\), \(\ldots\) \(u_{n}\) the \(n\) conjugate fundamental forms satisfy an equation of degree \(n\):
\[\EqKey{en-eq-1377-3}F(w; u_{1}, \ldots u_{n})=w^{n}+U^{(1)}w^{n-1}+\cdots+U^{(n)}=0, \tag{3}\]
whose coefficients \(U^{(1)}\), \(U^{(2)}\), \(\ldots\) \(U^{(n)}\) are obviously homogeneous functions in \(u_{1}\), \(\ldots\) \(u_{n}\) of degrees one, two, \(\ldots\) \(n\), with integer coefficients. If we give the quantities \(u\) all possible integer values here, we get the equations for all the integers of the field \(K(\alpha)\) and only those, whereas we would get \Sp{all} equations of that field by substituting all rational integers or fractions for the indeterminates \(u_{i}\). For this reason equation \Go{en-eq-1377-3}{(3)} is called, after \Sp{Kronecker, the fundamental equation of that field}. This equation is obviously indecomposable in the domain of rational numbers, that is, for indeterminate \(u_{i}\) it does not split into rational integral factors of lower degree. Otherwise all the equations satisfied by the numbers of \(K(\alpha)\) would split in the same way, and the field would therefore not be of order \(n\).

\Sp{The discriminant of the fundamental equation} (see p. 105 \Go{en-eq-1389-7}{(7)}) \Sp{or the fundamental discriminant},
\[\EqKey{en-eq-1378-4}\mathfrak{D}(u_{1}, u_{2}, \ldots u_{n})=\prod_{i>k}(w_{i}-w_{k})^{2}=\begin{vmatrix} 1, & 1, & \ldots & 1 \\ w_{1}, & w_{2}, & \ldots & w_{n} \\ \vdots & & & \\ w_{1}^{n-1}, & w_{2}^{n-1}, & \ldots & w_{n}^{n-1} \end{vmatrix}^{2}, \tag{4}\]
that is, the square of the differences of all the conjugate fundamental forms \(w_{i}\), is obviously a homogeneous polynomial with integer coefficients of degree \(n(n-1)\) in \(u_{1}\), \(\ldots\) \(u_{n}\). When the \(u_{i}\) are given all integer values it represents all and only the equation discriminants \(d(1, \beta, \ldots \beta^{n-1})\) for the algebraic integers \(\beta\) of the field \(K(\alpha)\).

As was already pointed out at the end of p. 117, all these equation discriminants have the discriminant of the field \(D=|\xi_{k}^{(i)}|^{2}\) as a common divisor, since it occurs in every discriminant of a basis of algebraic integers. But a simple argument shows more precisely that the form \(\mathfrak{D}(u_{1}, u_{2}, \ldots u_{n})\) must have the discriminant of the field \(D\) as a numerical divisor \Sp{for indeterminate} \(u_{i}\). For if we form, for indeterminate \(u_{i}\), the homogeneous forms of dimensions zero, one, \(\ldots\) \((n-1)\), namely \(1\), \(w\), \(w^{2}\), \(\ldots\) \(w^{n-1}\), then they have \NFolio{HN08}{264}\Sp{integral} algebraic numbers as coefficients, which can therefore all be expressed as homogeneous linear combinations of the fundamental system \((\xi^{(1)}, \ldots \xi^{(n)})\) with integer coefficients. Doing this gives \(n\) equations of the form
\[\begin{aligned} 1 &=U_{1}^{(0)}\xi^{(1)}+U_{2}^{(0)}\xi^{(2)}+\cdots+U_{n}^{(0)}\xi^{(n)}, \\ w &=U_{1}^{(1)}\xi^{(1)}+U_{2}^{(1)}\xi^{(2)}+\cdots+U_{n}^{(1)}\xi^{(n)}, \\ \vdots & \\ w^{n-1} &=U_{1}^{(n-1)}\xi^{(1)}+U_{2}^{(n-1)}\xi^{(2)}+\cdots+U_{n}^{(n-1)}\xi^{(n)}, \end{aligned} \tag{5}\]
in which each \(U_{k}^{(i)}\) is a homogeneous polynomial in \(u_{1}\), \(\ldots\) \(u_{n}\) of dimension \(i\) with integer coefficients. If we note further that the same equations hold for the \(n\) conjugate fields \(K(\alpha_{i})\), the fundamental discriminant \Go{en-eq-1378-4}{(4)} takes the form
\[\EqKey{en-eq-1379-5a}\mathfrak{D}(u_{1}, \ldots u_{n})=|w_{i}^{k-1}|^{2}=|U_{m}^{(l)}|^{2}|\xi_{k}^{(i)}|^{2}=D\cdot|U_{m}^{(l)}|^{2}. \tag{5a}\]
Thus the discriminant of the fundamental equation equals the form \(|U_{m}^{(l)}|^{2}\) with integer coefficients multiplied by the discriminant of the field \(D\).

But this gives us only a lower bound for the greatest common divisor of all the equation discriminants of \(K(\alpha)\), for the form \(|U_{m}^{(l)}|^{2}\) with integer coefficients may very well have a further numerical divisor \Sp{for indeterminate} \(u_{1}\), \(\ldots\) \(u_{n}\). In the next section we will examine that question in full and answer it, and we will reach the fundamental result that for indeterminate \(u_{i}\) the discriminant of the fundamental equation has no numerical divisor beyond the discriminant of the field. Thus every equation discriminant of an algebraic integer
\[\beta=a_{1}\xi^{(1)}+\cdots+a_{n}\xi^{(n)}\]
of the field \(K(\alpha)\) can be written as follows:
\[d(1, \beta, \cdots \beta^{n-1})=D\cdot|A_{m}^{(l)}|^{2},\]
where \(|A_{m}^{(l)}|^{2}\) is the value the primitive form \(|U_{m}^{(l)}|^{2}\) takes for \(u_{i}=a_{i}\). Following \Sp{Kronecker}, we will now call the numerical divisor \(D\) common to all those equation discriminants \(d(\beta)\), and thus equal to the discriminant of the field, the \Sp{essential divisor of these discriminants}. The primitive form \(|U_{m}^{(l)}|^{2}\) in \Go{en-eq-1379-5a}{(5a)} will be called \Sp{the inessential part of the fundamental discriminant}; correspondingly, for each discriminant \(d(\beta)\) the number \(|A_{m}^{(l)}|^{2}\) will be called its \Sp{inessential divisor}.

While the essential divisor \(D\) is the same for all discriminants \(d(\beta)\), the inessential divisor \(|A_{m}^{(l)}|^{2}\) will have \NFolio{HN08}{265}a different value for each discriminant. Yet although the inessential part \(|U_{m}^{(l)}|^{2}\) of the fundamental discriminant is primitive, and thus not divisible by any prime \(p\) whatever for indeterminate \(u_{i}\), the form might very well be such that all the integers \(|A_{m}^{(l)}|^{2}\) it equals for arbitrary integer values of the indeterminates have one and the same prime \(p\) as a divisor. This second question too will be solved very simply in \Go{en-B10-s4}{§ 4} of this chapter, and we will see that, in general, such so-called \Sp{inessential divisors \(p\) of the discriminant do occur} in every field \(K(\alpha)\). They are thus contained alongside the discriminant of the field \(D\) in all the equation discriminants \(d(\beta)\) of the field, without occurring as numerical divisors in the discriminant of the fundamental equation for indeterminate \(u_{i}\). --- I turn first to finding the full numerical divisor of the fundamental discriminant \(\mathfrak{D}(u_{1}, u_{2}, \ldots u_{n})\).

\Head{\SecKey{B10-s2}\HeadMark{B10-h1382}{§ 2. Proof of the Equivalence of the Discriminant of the Field and the Discriminant of the Fundamental Equation}§ 2. Proof of the Equivalence of the Discriminant of the Field and the Discriminant of the Fundamental Equation.}
Let \(\mathfrak{D}\) now be the numerical divisor of the discriminant of a fundamental equation for the field \(K(\alpha)\), so that
\[\EqKey{en-eq-1383-1}\mathfrak{D}(u_{1}, \ldots u_{n})=\mathfrak{D}\cdot\mathfrak{E}(u_{1}, \ldots u_{n}), \tag{1}\]
where \(\mathfrak{E}(u_{i})\) denotes a \Sp{primitive form or unit form}, that is, a form with coprime integer coefficients. Then \(\mathfrak{D}\) is certainly a multiple of the discriminant of the field \(D\), and we are now to prove that we must always have \(\mathfrak{D}=D\). If we replace the fundamental form \(\sum u_{i}\xi^{(i)}\) belonging to \Go{en-eq-1383-1}{(1)} by any other one \(\sum v_{i}\eta^{(i)}\), and if
\[\EqKey{en-eq-1383-1a}\overline{\mathfrak{D}}(v_{1}, \ldots v_{n})=\overline{\mathfrak{D}}\overline{\mathfrak{E}}(v_{1}, \ldots v_{n}) \tag{1a}\]
is the corresponding decomposition of its discriminant, then we must have \(\mathfrak{D}=\overline{\mathfrak{D}}\). For since by \Go{en-eq-1374-1f}{(1f.)} on p. 262 the two fundamental forms, and hence the two discriminants \Go{en-eq-1383-1}{(1)} and \Go{en-eq-1383-1a}{(1a)}, go over into one another by two integral transformations
\[u_{i}=\sum_{k}c_{ik}v_{k}, \quad v_{i}=\sum_{k}c_{ik}'u_{k}, \tag{1b}\]
applying the first transformation to \Go{en-eq-1383-1}{(1)} shows that \(\overline{\mathfrak{D}}\) is a multiple of \(\mathfrak{D}\), while applying the second transformation to \Go{en-eq-1383-1a}{(1a)} shows that \(\mathfrak{D}\) must be a multiple of \(\overline{\mathfrak{D}}\).

\NFolio{HN08}{266}To find the numerical divisor of \(\mathfrak{D}(u_{i})\), we now need only determine the power of an arbitrary prime \(p\) that is contained in \(\mathfrak{D}\). Let us again denote this power by \(\mathfrak{D}_{p}\), so that
\[\EqKey{en-eq-1384-2}\mathfrak{D}(u_{1}, \ldots u_{n})=\mathfrak{D}_{p}\cdot\mathfrak{E}_{p}(u_{1}, \ldots u_{n}), \tag{2}\]
where \(\mathfrak{E}_{p}(u_{i})\) now denotes a \Sp{primitive form for the domain of \(p\)}, that is, a form with integer coefficients for which the only requirement is that no power of \(p\) be a common divisor of its coefficients. If \(\sum v_{i}\eta^{(i)}\) is then any other fundamental form for the domain of \(p\), it follows from the remarks at \Go{en-eq-1375-1g}{(1g)} on p. 262, just as before, that its discriminant \(\overline{\mathfrak{D}}(v_{1}, \ldots v_{n})\) has exactly the same divisor \(\mathfrak{D}_{p}\) as discriminant \Go{en-eq-1384-2}{(2)}. To determine this divisor we can therefore start with any fundamental system for the domain of \(p\).

Now let \(K(\alpha_{1})\) be one of the \(n\) conjugate fields, and let
\[\EqKey{en-eq-1385-3}w_{1}=u_{1}\xi_{1}^{(1)}+\cdots+u_{n}\xi_{1}^{(n)} \tag{3}\]
be a fundamental form of \(K(\alpha_{1})\) for the domain of \(p\). If, as before, \(\mathfrak{p}\) is the prime divisor belonging to \(K(\alpha_{1})\), \(e\) its order and \(f\) its degree, all the numbers \(\xi_{1}^{(i)}\) can be expanded in increasing powers of a prime \(\pi_{1}\) belonging to \(\mathfrak{p}\), with all coefficients either \((p^{f}-1)\)th roots of unity or zero. Substituting these series in \Go{en-eq-1385-3}{(3)} and arranging the terms by powers of \(\pi_{1}\) gives an expansion for the form \(w_{1}\):
\[\EqKey{en-eq-1385-3a}w_{1}=U_{0}+U_{1}\pi_{1}+U_{2}\pi_{1}^{2}+\cdots, \tag{3a}\]
whose coefficients \(U_{i}\) are homogeneous linear forms in the \((u_{i})\) multiplied by \((p^{f}-1)\)th roots of unity. Now for the domain of the coefficient field \(K(\eta)\) the conjugates of this form are, to begin with, the \(e\) forms \(w_{1}\), \(w_{2}\), \(\ldots\) \(w_{e}\), which come from \(w_{1}\) by replacing \(\pi_{1}\) in turn by the \(e-1\) primes \(\pi_{2}\), \(\pi_{3}\), \(\ldots\) \(\pi_{e}\) conjugate to \(\pi_{1}\) for the domain of \(\eta\) and satisfying the corresponding Eisenstein equation
\[\EqKey{en-eq-1385-4}\psi(x, \eta)=x^{e}+pc_{e-1}x^{e-1}+\cdots+pc_{0}=0. \tag{4}\]
For these forms we have in general
\[w_{i}=U_{0}+U_{1}\pi_{i}+U_{2}\pi_{i}^{2}+\cdots \quad (i=1, 2, \cdots e). \tag{5}\]
If in these \(e\) conjugate series we replace the roots of unity occurring in the coefficients \(U_{k}\) everywhere by their \((p)\)th, \((p^{2})\)th, \(\ldots\) \((p^{f-1})\)th \NFolio{HN08}{267}powers, we get all \(ef=\lambda\) fundamental forms conjugate for the domain of this prime divisor \(\mathfrak{p}\), which we can now write as follows, using the notation given on p. 213 in (12a):
\[\EqKey{en-eq-1385-5a}\begin{array}{llll} w_{1}, & w_{2}, & \ldots & w_{e}, \\ w_{1}^{(p)}, & w_{2}^{(p)}, & \ldots & w_{e}^{(p)}, \\ \vdots & & & \\ w_{1}^{(p^{f-1})}, & w_{2}^{(p^{f-1})}, & \ldots & w_{e}^{(p^{f-1})}. \end{array} \tag{5a}\]
Here in general
\[w_{i}^{(p^{k})}=U_{0}^{(p^{k})}+U_{1}^{(p^{k})}\pi_{i}^{(p^{k})}+U_{2}^{(p^{k})}(\pi_{i}^{(p^{k})})^{2}+\cdots, \tag{5b}\]
and we get the coefficients \(U_{h}^{(p^{k})}\) from the corresponding linear forms \(U_{h}\) by replacing all their coefficients by their \((p^{k})\)th powers, while the primes \(\pi_{i}^{(p^{k})}\) are correspondingly the roots of the Eisenstein equation \(\psi(x, \eta^{p^{k}})=0\) whose left-hand side comes from that of \Go{en-eq-1385-4}{(4)} by the same substitutions.

All these \(\lambda=ef\) conjugate fundamental forms now satisfy, for the domain of \(\mathfrak{p}\), an equation of degree \(\lambda\):
\[\EqKey{en-eq-1386-6}F_{0}(w)=\prod_{i=1}^{e}\prod_{k=0}^{f-1}(w-w_{i}^{(p^{k})})=w^{\lambda}+U_{1}^{(0)}w^{\lambda-1}+\cdots+U_{\lambda}^{(0)}=0 \quad (\mathfrak{p}), \tag{6}\]
whose coefficients \(U_{1}^{(0)}\), \(U_{2}^{(0)}\), \(\ldots\) \(U_{\lambda}^{(0)}\) are homogeneous functions in \(u_{1}\), \(\ldots\) \(u_{n}\) of degrees one, two, \(\ldots\) \(\lambda\), with \Sp{rational} \(p\)-adic coefficients. If we give the indeterminates \(u_{i}\) all possible rational values integral modulo \(p\), or all fractional rational values, we get the equations satisfied by all the integral or all the fractional algebraic numbers of \(K(\alpha)\) for the domain of \(\mathfrak{p}\), respectively. For this reason I will call equation \Go{en-eq-1386-6}{(6)} \Sp{the fundamental equation of the field \(K(\alpha)\) for the domain of the prime divisor} \(\mathfrak{p}\). This equation is obviously indecomposable in the domain of rational \(p\)-adic numbers, that is, for indeterminate \(u_{i}\) it does not split into rational \(p\)-adic factors of lower degree. Otherwise all the equations satisfied by the numbers of \(K(\alpha)\) for the domain of \(\mathfrak{p}\) would split as well, whereas the very number \(\alpha\) that defines the field is primitive for the domain of \(\mathfrak{p}\), that is, it satisfies an irreducible equation of degree \(\lambda\).

Applying the result we have just found to all the prime divisors \(\mathfrak{p}_{i}\) of \(p\) gives the theorem:

\NFolio{HN08}{268}To each prime divisor \(\mathfrak{p}_{i}\) of \(p\) of degree \(f_{i}\) and order \(e_{i}\) there belongs a fundamental equation, irreducible for the domain of \(p\),
\[\EqKey{en-eq-1388-6a}F_{i}(w)=0 \quad (i=1, 2, \cdots h), \tag{6a}\]
of degree \(e_{i}f_{i}=\lambda_{i}\) with rational \(p\)-adic coefficients, which the \(\lambda_{i}\) fundamental forms conjugate for this prime divisor satisfy for indeterminate \(u_{1}\), \(u_{2}\), \(\ldots\) \(u_{n}\).

\noindent Thus if
\[p=\mathfrak{p}_{1}^{e_{1}}\mathfrak{p}_{2}^{e_{2}}\cdots\mathfrak{p}_{h}^{e_{h}}\]
is the decomposition of the prime \(p\) into its prime divisors for the field \(K(\alpha)\) of order \(n\), and \(F(w)=0\) is the fundamental equation of degree \(n\), then grouping together the conjugate linear factors belonging to \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\) \(\mathfrak{p}_{h}\), respectively, gives the following decomposition of the function \(F(w)\) into factors irreducible for the domain of \(p\):
\[\EqKey{en-eq-1389-7}F(w)=F_{1}(w)F_{2}(w)\cdots F_{h}(w) \quad (p), \tag{7}\]
where in general \(F_{i}(w)=0\) is the fundamental equation \Go{en-eq-1388-6a}{(6a)} belonging to the prime divisor \(\mathfrak{p}_{i}\).

Now to determine the power of \(p\) contained in the discriminant of the fundamental equation
\[\mathfrak{D}(F)=\prod_{k>l}(w_{k}-w_{l})^{2} \quad (k, l=1, 2, \cdots n),\]
I need only ask exactly what power of \(p\) divides each difference \(w_{k}-w_{l}\) of two conjugate fundamental forms for indeterminate \((u_{1}, \ldots u_{n})\). If a particular difference, say \(w_{1}-w_{2}\), is divisible by exactly \(p^{\varrho}\), then the corresponding difference \(\gamma_{1}-\gamma_{2}\) of any two conjugate integers is divisible \Sp{at least} by that same power of \(p\), since each algebraic integer together with its conjugates comes from the conjugate fundamental forms by an integral specialization \((u_{i}=a_{i})\) of the indeterminates. Conversely, \(w_{1}-w_{2}\) is divisible \Sp{at most} by \(p^{\sigma}\) if there is an integer \(\gamma\) for which \(\gamma_{1}-\gamma_{2}\) is divisible by exactly \(p^{\sigma}\).

With this simple observation the problem before us can be solved surprisingly easily. First, if the two conjugate fundamental forms \(w_{k}\) and \(w_{l}\) belong to two different prime divisors of \(p\), the difference \(w_{k}-w_{l}\) for indeterminate \(u_{1}\), \(\ldots\) \(u_{n}\) is not divisible by \(p\) at all. For at the bottom of p. 228 \NFolio{HN08}{269}we showed that we can find an integral \(p\)-adic number \(\gamma\) for which, say, \(\gamma_{k}=1\) and \(\gamma_{l}=0\), and then of course \(\gamma_{k}-\gamma_{l}=1\) and so is not divisible by \(p\).

Second, suppose that \(w_{k}\) and \(w_{l}\) belong to the same prime divisor \(\mathfrak{p}\) of \(p\). If \(e\) is again the order and \(f\) the degree of \(\mathfrak{p}\), then \(w_{k}\) and \(w_{l}\) are to be any two of the \(\lambda=ef\) conjugate fundamental forms that we arranged in \Go{en-eq-1385-5a}{(5a)} as follows:
\[\EqKey{en-eq-1392-8}\begin{array}{llll} w_{1}, & w_{2}, & \ldots & w_{e}, \\ w_{1}^{(p)}, & w_{2}^{(p)}, & \ldots & w_{e}^{(p)}, \\ \vdots & & & \\ w_{1}^{(p^{f-1})}, & w_{2}^{(p^{f-1})}, & \ldots & w_{e}^{(p^{f-1})}. \end{array} \tag{8}\]
If \(w_{k}\) and \(w_{l}\) now belong to different rows of this system, then again \(w_{k}-w_{l}\) is not divisible by \(p\) for indeterminate \(u_{i}\). Indeed, if we set specifically \(w_{1}=\eta\), where \(\eta\) is a number of the coefficient field that belongs to the exponent \(f\) itself, then of course
\[w_{1}=w_{2}=\cdots=w_{e}=\eta,\]
and correspondingly all the numbers in each of the second, third, \(\ldots\) \(f\)th rows become equal to one another, namely to \(\eta^{p}\), \(\eta^{p^{2}}\), \(\ldots\) \(\eta^{p^{f-1}}\), respectively. Since these \(f\) powers are all different by our assumption on \(\eta\), no difference \(w_{k}-w_{l}\) for indeterminate \(u_{h}\) can contain \(p\) when \(w_{k}\) and \(w_{l}\) belong to different rows of our array.

Finally, suppose now that the conjugate forms \(w_{k}\) and \(w_{l}\) both belong to the same row of our array, say the first. They are then conjugate for the corresponding coefficient field \(K(\eta)\), and their expansions have the form
\[\begin{aligned} w_{k} &=U_{0}+U_{1}\pi_{k}+U_{2}\pi_{k}^{2}+\cdots, \\ w_{l} &=U_{0}+U_{1}\pi_{l}+U_{2}\pi_{l}^{2}+\cdots, \end{aligned} \tag{9}\]
where the \(U_{i}\) are \(p\)-adic forms of the coefficient field \(K(\eta)\). Then from the equation
\[w_{k}-w_{l}=(\pi_{k}-\pi_{l})(U_{1}+U_{2}(\pi_{k}+\pi_{l})+\cdots) \tag{9a}\]
it follows that the difference \(w_{k}-w_{l}\) for variable \(u_{1}\), \(\ldots\) \(u_{n}\) is divisible at least by \(\pi_{k}-\pi_{l}\). But it cannot contain a higher power of \(\mathfrak{p}\) than is contained in \((\pi_{k}-\pi_{l})\). For if we set, as we can always do, \(w_{k}=\pi_{k}\) and hence \(w_{l}=\pi_{l}\), then we get \(w_{k}-w_{l}=\pi_{k}-\pi_{l}\) \NFolio{HN08}{270}itself. That is, \(w_{k}-w_{l}\) really cannot contain a higher power of \(\mathfrak{p}\). We can therefore state the following important theorem:

\LineKey{en-eq-1394-10}\Go{en-eq-1394-10}{(10)} If \(w_{1}\), \(w_{2}\), \(\ldots\) \(w_{n}\) are the \(n\) conjugate fundamental forms of a field of order \(n\), and \(p\) is an arbitrary prime, then the differences \(w_{k}-w_{l}\) divisible by a power of \(p\) with positive exponent are all and only those in which \(w_{k}\) and \(w_{l}\) belong to the same prime divisor \(\mathfrak{p}\) of \(p\) and are also conjugate for the corresponding coefficient field \(K(\eta)\). If this is the case, then for indeterminate \(u_{1}\), \(\ldots\) \(u_{n}\) the difference \(w_{k}-w_{l}\) is divisible by exactly the power of \(\mathfrak{p}\) contained in the difference \(\pi_{k}-\pi_{l}\) of the corresponding conjugate primes.

\noindent It follows first that the discriminant of the numbers \(w_{1}\), \(w_{2}\), \(\ldots\) \(w_{e}\) in the first row of \Go{en-eq-1392-8}{(8)} is divisible by exactly the power of \(p\) contained in
\[\prod_{i>k}(\pi_{i}-\pi_{k})^{2}=|\pi_{1}^{h}, \pi_{2}^{h}, \cdots \pi_{e}^{h}|^{2},\]
and so, by \Go{en-eq-1394-10}{(10)} on p. 219, by exactly \(p^{\overline{e}-1}\). Word for word, the same holds for the discriminants of the forms in the second, third, \(\ldots\) \(f\)th rows. Thus the discriminant of all \(ef\) fundamental forms belonging to \(\mathfrak{p}\) in \Go{en-eq-1392-8}{(8)} is divisible by exactly
\[p^{f(\overline{e}-1)}=n(\mathfrak{p}^{\overline{e}-1}).\]
Finally, since the same holds for each of the \(h\) prime divisors belonging to \(p\), and in addition the difference \(w_{k}-w_{l}\) between two fundamental forms belonging to different prime divisors does not contain \(p\) at all, it follows that the whole fundamental discriminant is divisible by exactly
\[n(\mathfrak{p}_{1}^{\overline{e}_{1}-1}\ldots\mathfrak{p}_{h}^{\overline{e}_{h}-1}),\]
and so contains \(p\) just as many times as the discriminant of the field. But since \(p\) was chosen quite arbitrarily, we have now proved the fundamental theorem:

(11) The discriminant of the fundamental equation \(\mathfrak{D}(u_{1}, \ldots u_{n})\) is a homogeneous form in the indeterminates \(u_{1}\), \(u_{2}\), \(\ldots\) \(u_{n}\) whose numerical divisor is exactly equal to the discriminant of the field.

\NFolio{HN08}{271}\Head{\SecKey{B10-s3}\HeadMark{B10-h1397}{§ 3. The Common Inessential Divisors of the Equation Discriminants of a Field}§ 3. The Common Inessential Divisors of the Equation Discriminants of a Field.}
The results of the preceding section show that the discriminant of the fundamental equation,
\[\EqKey{en-eq-1398-1}d(1, w, w^{2}, \cdots w^{n-1})=|1, w_{i}, w_{i}^{2}, \cdots w_{i}^{n-1}|^{2}=D\cdot|U_{k}^{(i)}|^{2}, \tag{1}\]
is equal to the discriminant \(D\) of the field multiplied by a \Sp{primitive} form \(|U_{k}^{(i)}|^{2}\), and thus has not a single numerical divisor apart from that discriminant of the field. If we now give the indeterminates in the fundamental form
\[w=u_{1}\eta^{(1)}+u_{2}\eta^{(2)}+\cdots+u_{n}\eta^{(n)} \tag{1a}\]
all possible integer values \(u_{i}=a_{i}\), we get all the integers
\[\gamma=a_{1}\eta^{(1)}+a_{2}\eta^{(2)}+\cdots+a_{n}\eta^{(n)} \tag{1b}\]
of that field, and the same substitutions in \Go{en-eq-1398-1}{(1)} give all the equation discriminants belonging to those integers:
\[\EqKey{en-eq-1398-2}d(1, \gamma, \gamma^{2}, \cdots \gamma^{n-1})=|1, \gamma_{i}, \gamma_{i}^{2}, \cdots \gamma_{i}^{n-1}|^{2}=D|A_{k}^{(i)}|^{2}. \tag{2}\]
Now if we could choose \(\gamma\) so that the integer \(|A_{k}^{(i)}|^{2}\) were equal to one, the \(n\) powers \((1, \gamma, \ldots \gamma^{n-1})\) would form a fundamental system for the field \(K(\alpha)\), that is, all the integers \(\overline{\gamma}\) of this field could be written in the form
\[\EqKey{en-eq-1398-3}\overline{\gamma}=b_{0}+b_{1}\gamma+\cdots+b_{n-1}\gamma^{n-1} \tag{3}\]
with integer coefficients; and then the arithmetic theory of these algebraic numbers would not present the slightest difficulty. Indeed, for any prime \(p\) one could then derive directly and in the simplest way the prime divisors \(\mathfrak{p}\) belonging to it, their order and degree, and also the prime numbers \(\pi\) belonging to each of these divisors, as will be explained in more detail in \Go{en-B10-s1}{§ 1} of Chapter Eleven.

It soon became clear, however, that in general it is not possible to find an integer \(\gamma\) satisfying this requirement for every field \(K(\alpha)\). But we would get exactly the same simplification of the whole theory if for each individual real prime \(p\) we could find an integer \(\gamma\) such that the \(n\) powers \((1,\penalty300  \gamma,\penalty300  \gamma^{2},\penalty300  \ldots \gamma^{n-1})\) formed a fundamental system just \Sp{for that prime}, so that all numbers integral modulo \(p\) could be written in the form \Go{en-eq-1398-3}{(3)} with \NFolio{HN08}{272}coefficients integral modulo \(p\). All this would require is to replace the coefficients \(u_{i}\) in \Go{en-eq-1398-1}{(1)} by integers \(a_{i}\) such that the integer \(|A_{k}^{(i)}|^{2}\) was not divisible by \(p\), though it might very well have other divisors; for it then follows from \Go{en-eq-1398-2}{(2)} that the discriminant \(d(1, \gamma, \ldots \gamma^{n-1})\) contains \Sp{this} prime no more often than the discriminant \(D\) of the field, and thus that these \(n\) powers \((1, \gamma, \ldots \gamma^{n-1})\) really do form a fundamental system modulo \(p\).

Before the peculiar difficulties of this theory were better understood, it seemed almost self-evident that such a number \(\gamma\) could be found for every prime \(p\), and so there was no lack of attempts to build a general theory of algebraic numbers on this basis. But, strangely enough, for certain primes \(p\) it proved impossible to find such a fundamental system \((1, \gamma, \ldots \gamma^{n-1})\).

Mr. \Sp{Dedekind} found the first example of this kind in the field \(K(\overline{\alpha})\) defined by the irreducible cubic equation
\[\EqKey{en-eq-1401-4}F(x)=x^{3}-x^{2}-2x-8=0. \tag{4}\]
For the discriminant of the general cubic equation
\[x^{3}+a_{1}x^{2}+a_{2}x+a_{3}=(x-\overline{\alpha}_{1})(x-\overline{\alpha}_{2})(x-\overline{\alpha}_{3})=0\]
we have the following expression (cf., e.g., Weber's Algebra, vol. I, p. 169 \Go{en-eq-1394-10}{(10)}):
\[d(1, \overline{\alpha}, \overline{\alpha}^{2})=a_{1}^{2}a_{2}^{2}+18a_{1}a_{2}a_{3}-4a_{2}^{3}-4a_{1}^{3}a_{3}-27a_{3}^{2}. \tag{5}\]
From this we get in our case
\[d(1, \overline{\alpha}, \overline{\alpha}^{2})=-2012=-2^{2}\cdot 503. \tag{5a}\]
The discriminant of the field is therefore either \(-503\) or \(-4\cdot 503\), since the prime 503, which is raised to the first power, cannot occur in the inessential divisor, which is a square. We will now easily prove not only that the prime 2 is indeed an inessential discriminant divisor, but also that it is a common inessential divisor of all the equation discriminants of this cubic field.

Here, however, as in the other particular fields discovered later, the occurrence of these \Sp{common inessential divisors} seemed at first to be a very rare anomaly. It was felt to be especially inconvenient and troublesome, because for them and for them alone the theory of prime divisors had to be developed in an altogether different \NFolio{HN08}{273}way. Moreover, in those first investigations the underlying reason why these common inessential divisors occurred was far from clear.

The preceding considerations now show at once that the occurrence of such common inessential discriminant divisors is really not the exception but the rule, and at the same time they uncover the very simple reason for this seemingly astonishing fact. To make this as clear as possible at the outset, I will consider the simple case in which the defining equation of the \(n\)th-order field \(K(\alpha)\) splits, for the domain of a prime \(p\), into \(n\) rational \(p\)-adic linear factors, so that for the domain of \(p\) the defining equation has the following decomposition:
\[f(x)=(x-\alpha_{1})(x-\alpha_{2})\cdots(x-\alpha_{n}) \quad (p), \tag{6}\]
where the roots
\[\alpha_{i}=a_{0}^{(i)}+a_{1}^{(i)}p+a_{2}^{(i)}p^{2}+\cdots \quad (p) \tag{6a}\]
are \(p\)-adic integers, so that their coefficients \(a^{(i)}\) are numbers in the sequence \(0, 1, \cdots p-1\). Thus \(p\) splits within \(K(\alpha)\) into \(n\) distinct prime divisors \(\mathfrak{p}_{i}\), whose degree \(f_{i}\) and order \(e_{i}\) are equal to one. Finally, by the theorem on p. 232, the discriminant of the field is not divisible by \(p\).

Now if \(\gamma=\varphi(\alpha)\) is any integer of the field \(K(\alpha)\), the \(n\) conjugate numbers \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) \(\gamma_{n}\) can be represented in the same way for the domain of \(p\); that is, we have \(n\) equations
\[\begin{array}{l} \gamma_{1}=b_{0}^{(1)}+b_{1}^{(1)}p+b_{2}^{(1)}p^{2}+\cdots, \\ \gamma_{2}=b_{0}^{(2)}+b_{1}^{(2)}p+b_{2}^{(2)}p^{2}+\cdots, \\ \hdotsfor{1} \\ \gamma_{n}=b_{0}^{(n)}+b_{1}^{(n)}p+b_{2}^{(n)}p^{2}+\cdots, \end{array} \quad (p) \tag{6b}\]
in which all the coefficients \(b^{(i)}\) are likewise numbers from the sequence \(0, 1, \cdots p-1\). So for the discriminant of \(\gamma\), that is, for the product of the differences of these conjugate numbers \((\gamma_{1}, \gamma_{2}, \ldots \gamma_{n})\), we have the congruence
\[\EqKey{en-eq-1404-6c}d(1, \gamma, \cdots \gamma^{n-1})=\prod_{i>k}(\gamma_{i}-\gamma_{k})^{2}\equiv\prod_{i>k}(b_{0}^{(i)}-b_{0}^{(k)})^{2} \quad \ModB{\mon{p}}. \tag{6c}\]
Suppose now, in addition, that \(p\) is smaller than the degree \(n\) of the defining equation. Then the product of the differences of the \(n\) initial terms \(b_{0}^{(1)}\), \(b_{0}^{(2)}\), \(\ldots\) \(b_{0}^{(n)}\) is always divisible by \(p\), however these initial terms may be chosen. Indeed, these \(n\) numbers \(b_{0}^{(i)}\) can take only the \(p\) values \(0, 1, \ldots p-1\), and since \(p\) is smaller than \(n\), at least \NFolio{HN08}{274}two of them must be equal. This gives us, to begin with, the remarkable theorem:

If \(p\) is a prime smaller than the degree \(n\) of the field \(K(\alpha)\) and splits in the domain of this field into \(n\) distinct prime divisors, then \(p\) is a common inessential discriminant divisor of this field.

The prime \(p\), then, has to occur here as a divisor in all the equation discriminants simply because there are fewer incongruent numbers modulo \(p\) than there are conjugate numbers. This theorem is therefore only a simple generalization of those familiar, trivial facts expressed in the elementary theory of numbers, for example, in the following statements:

The product of the differences
\[(u_{1}-u_{2})(u_{2}-u_{3})(u_{3}-u_{1})\]
of three arbitrary integers is always an even number; the product of the differences
\[(u_{1}-u_{2})(u_{2}-u_{3})(u_{3}-u_{4})(u_{4}-u_{1})(u_{1}-u_{3})(u_{2}-u_{4})\]
of four arbitrary integers is always a multiple of six, and so on.

It already follows from the theorem just proved that for \Sp{Dedekind}'s equation \Go{en-eq-1401-4}{(4)} the prime 2 is a common inessential divisor of all the equation discriminants of the corresponding field. The left-hand side of that equation does in fact split into three rational dyadic linear factors for the domain of 2. For since the equation discriminant \(-2^{2}\cdot 503\) has order number \(\delta=2\) for the domain of 2, the theorem proved at the top of p. 68 tells us that we need only show that this function has three incongruent linear factors when considered modulo \(2^{\delta+1}=8\). Thus it follows from the congruence
\[x^{3}-x^{2}-2x-8\equiv x(x+1)(x-2) \quad \ModB{\mon{8}}\]
that for the domain of 2 there is a decomposition
\[x^{3}-x^{2}-2x-8=(x-\alpha_{1})(x-\alpha_{2})(x-\alpha_{3}) \quad (2)\]
in which \(\alpha_{1}\), \(\alpha_{2}\), \(\alpha_{3}\) are dyadic integers congruent modulo 4 to \(0\), \(-1\), \(2\), respectively. So 2 splits within \(K(\alpha)\) into three distinct prime factors of degree one, and hence, by the theorem just proved, this prime really is a common inessential divisor of all the equation discriminants of this field.

\NFolio{HN08}{275}\Head{\SecKey{B10-s4}\HeadMark{B10-h1409}{§ 4. The Necessary and Sufficient Conditions for a Prime p to Be a Common Inessential Discriminant Divisor of a Field K(α)}§ 4. The Necessary and Sufficient Conditions for a Prime \(p\) to Be a Common Inessential Discriminant Divisor of a Field \(K(\alpha)\).}
I now turn to the full answer to the question of when a given prime \(p\) is \Sp{not} a common inessential divisor of the equation discriminants of all the integers of a field \(K(\alpha)\). This is so if and only if one can choose an integer \(\gamma\) in this field whose discriminant
\[d(\gamma)=\prod_{i>k}(\gamma_{i}-\gamma_{k})^{2}\]
contains this prime no more often than the discriminant
\[\mathfrak{D}(u_{1}\cdots u_{n})=\prod_{i>k}(w_{i}-w_{k})^{2}\]
of the fundamental equation, or, what amounts to exactly the same thing, if one can choose \(\gamma\) so that none of the \(\frac{n(n-1)}{2}\) differences \(\gamma_{i}-\gamma_{k}\) contains a higher power of \(p\) as a divisor than does the difference \(w_{i}-w_{k}\) of the corresponding conjugate fundamental forms. An algebraic integer of this kind will be called \Sp{regular for the domain of \(p\)}.

By the theorem proved at the top of p. 270, \(\gamma\) is regular for the domain of \(p\) if and only if the only differences \(\gamma_{i}-\gamma_{k}\) that contain a power of \(p\) with positive exponent as a divisor are those for which \(\gamma_{i}\) and \(\gamma_{k}\) belong to the same prime divisor \(\mathfrak{p}\) of \(p\) and are also conjugate for the corresponding coefficient field \(K(\eta)\); in that event \(\gamma_{i}-\gamma_{k}\) must be divisible by exactly the power of \(p\) contained in the difference \(\pi_{i}-\pi_{k}\). If no such number \(\gamma\) can be found, then \(p\) is an inessential divisor of all the equation discriminants of \(K(\alpha)\).

I first ask how a number \(\gamma\) must be chosen if it is to be regular with respect to just \Sp{one} prime divisor \(\mathfrak{p}\) of \(p\), that is, if it is only for the differences \(\gamma_{i}-\gamma_{k}\) between conjugate numbers belonging to \(\mathfrak{p}\) that we require them to contain the same power of \(p\) as the corresponding differences \(w_{i}-w_{k}\) between the conjugate fundamental forms. If \(e\) and \(f\) are again the order and degree of \(\mathfrak{p}\), then by (12a) on p. 213 the \(ef\) conjugate numbers belonging to \(\mathfrak{p}\) form the following array:
\[\EqKey{en-eq-1412-1}\begin{array}{llll} \gamma_{1}, & \gamma_{2}, & \cdots & \gamma_{e}, \\ \gamma_{1}^{(p)}, & \gamma_{2}^{(p)}, & \ldots & \gamma_{e}^{(p)}, \\ \vdots & & & \\ \gamma_{1}^{(p^{f-1})}, & \gamma_{2}^{(p^{f-1})}, & \ldots & \gamma_{e}^{(p^{f-1})}; \end{array} \tag{1}\]
\NFolio{HN08}{276}the numbers in any one row are conjugate for the domain of the corresponding coefficient field \(K(\eta)\). Then by \Go{en-eq-1418-5}{(5)} on p. 209 the \(e\) conjugate numbers \(\gamma_{i}\) in the first row can be expanded as follows in powers of a prime number \(\pi_{i}\):
\[\EqKey{en-eq-1412-2}\gamma_{i}=\eta_{0}+\eta_{1}\pi_{i}+\eta_{2}\pi_{i}^{2}+\cdots \quad (i=1, 2, \cdots e), \tag{2}\]
where \(\eta_{0}\), \(\eta_{1}\), \(\eta_{2}\), \(\ldots\) stand for particular \((p^{f}-1)\)th roots of unity or zero, and so can take \(p^{f}\) different values in all; and by the theorem proved at the foot of p. 228 we can always choose the \(p\)-adic number \(\gamma\) so that the coefficients \(\eta_{k}\) of the expansion take any prescribed values among these \(p^{f}\) possibilities. In general the corresponding numbers in the \((h+1)\)st row of \Go{en-eq-1412-1}{(1)} then have the following expansions:
\[\gamma_{i}^{(p^{h})}=\eta_{0}^{p^{h}}+\eta_{1}^{p^{h}}\pi_{i}^{(p^{h})}+\eta_{2}^{p^{h}}(\pi_{i}^{(p^{h})})^{2}+\cdots \quad \begin{pmatrix} i=1, 2, \cdots e \\ h=0, 1, \cdots f-1 \end{pmatrix}. \tag{2a}\]
Now if \(\gamma\) is to be regular for the domain of \(\mathfrak{p}\) in the first place, the \(f\) initial terms
\[\EqKey{en-eq-1412-2b}\eta_{0}, \eta_{0}^{p}, \eta_{0}^{p^{2}}, \ldots \eta_{0}^{p^{f-1}} \tag{2b}\]
of the conjugate numbers in the first, second, \(\ldots\) \(f\)th row of \Go{en-eq-1412-1}{(1)} must be distinct. For if, for example, \(\eta_{0}^{p^{2}}=\eta_{0}\), then every difference \(\gamma_{i}^{(p^{2})}-\gamma_{k}\) between a number in the first row and a number in the third would be divisible at least by \(\mathfrak{p}\), and so \(\gamma\) would certainly not be regular for the domain of \(\mathfrak{p}\). By the remark on p. 191 \Go{en-eq-1404-6c}{(6c)}, those \(f\) initial terms \Go{en-eq-1412-2b}{(2b)} are all distinct if and only if the first initial term \(\eta_{0}\), and thus every other \(\eta_{0}^{p^{h}}\), fits the exponent \(f\) itself and not a proper divisor of \(f\). But if, secondly, every difference
\[\gamma_{i}-\gamma_{k}=(\pi_{i}-\pi_{k})(\eta_{1}+\eta_{2}(\pi_{i}+\pi_{k})+\cdots)\]
between any two numbers in the first row is to be divisible by exactly the power of \(p\) contained in \(\pi_{i}-\pi_{k}\), all that is needed is that \(\eta_{1}\gtrless 0\); if this is so, then of course the corresponding coefficients \(\eta_{1}^{p^{h}}\) are nonzero as well. That is, the differences \(\gamma_{i}^{(p^{h})}-\gamma_{k}^{(p^{h})}\) between any two numbers in the \((h+1)\)st row are also divisible by exactly the power of \(p\) contained in \(\pi_{i}^{(p^{h})}-\pi_{k}^{(p^{h})}\). This gives us, to begin with, the theorem:

A number \(\gamma\) is regular with respect to a prime divisor \(\mathfrak{p}\) of degree \(f\) if and only if the initial terms of its expansions \Go{en-eq-1412-2}{(2)} belonging to \(\mathfrak{p}\) fit the exponent \(f\) itself, while the coefficients of \(\pi\) need only be nonzero. \NFolio{HN08}{277}By the remark above, both requirements can always be met at once: \(\gamma\) can be chosen so that \(\eta_{0}\) is any root of unity that fits the exponent \(f\) and \(\eta_{1}\) is an arbitrary root of unity, say one.

It remains only to ask how the \(p\)-adic number \(\gamma\) must be chosen if it is to be regular with respect to the prime \(p\) itself. If again
\[\EqKey{en-eq-1414-3}p=\mathfrak{p}_{1}^{e_{1}}\mathfrak{p}_{2}^{e_{2}}\cdots\mathfrak{p}_{h}^{e_{h}} \tag{3}\]
is the decomposition of \(p\) into its prime factors, then \(\gamma\) must first be regular with respect to each of these \(h\) prime divisors. Thus if \(f_{l}\) is the degree of \(\mathfrak{p}_{l}\) in general, the initial terms of the conjugate numbers belonging to \(\mathfrak{p}_{l}\) must fit the exponent \(f_{l}\) itself, and the next coefficients must be nonzero. But in addition, and this is the only further condition, the expansions
\[\begin{aligned} \gamma' &=\eta_{0}'+\eta_{1}'\pi'+\eta_{2}'\pi'^{2}+\cdots, \\ \gamma'' &=\eta_{0}''+\eta_{1}''\pi''+\eta_{2}''\pi''^{2}+\cdots \end{aligned}\]
of any two conjugate numbers belonging to different prime divisors \(\mathfrak{p}'\) and \(\mathfrak{p}''\) must be such that their difference is not divisible by any power of \(p\) with positive exponent.\Fn{Here, as in the whole investigation that follows, the prime numbers \(\pi\) corresponding to the prime divisors \(\mathfrak{p}\) are to be chosen so that they are divisible by the corresponding divisor \(\mathfrak{p}\) only once, but by each of the \((h-1)\) conjugate divisors \(\mathfrak{p}'\) at least as often as the prime \(p\) itself. By the theorem proved at the foot of p. 228, it is always possible to find \(p\)-adic numbers that meet this requirement, and it follows further from the general theorem derived on p. 282 that \Sp{ordinary} algebraic numbers can always be found to meet the same requirement. If the expansion number \(\pi\) is chosen this way, it is algebraically divisible by the fractional power \(p^{\frac{1}{e}}\), but by no higher power of \(p\), for it contains \(\mathfrak{p}\) exactly as often as \(p^{\frac{1}{e}}\) does, but every other prime divisor \(\mathfrak{p}'\) at least as often as \(p\) itself. Two prime numbers \(\pi'\) and \(\pi''\) belonging to \(\mathfrak{p}'\) and \(\mathfrak{p}''\) are \Sp{both} divisible by \(p^{\varrho}\) if \(\varrho\) is the smaller of the fractions \(\frac{1}{e'}\) and \(\frac{1}{e''}\).} Now for the smallest power \(p^{\varrho}\) of \(p\) contained in both \(\pi'\) and \(\pi''\) we plainly have the congruence
\[\gamma'-\gamma''\equiv\eta_{0}'-\eta_{0}'' \quad \ModB{\mon{p^{\varrho}}},\]
so that this difference is divisible by \(p^{\varrho}\) only if
\[\eta_{0}'\equiv\eta_{0}'' \Mod{p^{\varrho}},\]
and here \(\eta_{0}'\) and \(\eta_{0}''\) must be \((p^{f'}-1)\)th and \((p^{f''}-1)\)th roots of unity that fit the exponents \(f'\) and \(f''\), respectively. \NFolio{HN08}{278}But such a congruence can hold only when \(\eta_{0}'=\eta_{0}''\) and hence \(f'=f''\), that is, when the prime divisors \(\mathfrak{p}'\) and \(\mathfrak{p}''\) are of the same degree. Indeed, for the domain of \(p\) the numbers \(\eta_{0}'\) and \(\eta_{0}''\) satisfy irreducible equations of degrees \(f'\) and \(f''\), whose zeroth approximate values remain irreducible even when considered modulo \(p\). These can therefore have a common root modulo \(p^{\varrho}\) only if those irreducible functions are congruent modulo \(p\), and hence if \(f''=f'\). Finally, since by p. 190 \Go{en-eq-1414-3}{(3)} and \Go{en-eq-1385-3a}{(3a)} all distinct \((p^{f'}-1)\)th roots of unity are also incongruent modulo \(p\), we must indeed have \(\eta_{0}'=\eta_{0}''\).

If, then, we arrange the \(h\) prime divisors of \(p\) by their degree \(f\), and in general the \(\lambda_{f}\) prime factors
\[\EqKey{en-eq-1415-4}\overset{(f)}{\mathfrak{p}}_{1}, \overset{(f)}{\mathfrak{p}}_{2}, \ldots \overset{(f)}{\mathfrak{p}}_{\lambda_{f}} \quad (f=1, 2, \cdots) \tag{4}\]
are all those of the same degree \(f\), then there is one further condition to add to those already stated for \(\gamma\) to be regular for the domain of \(p\):

The initial terms of the conjugate numbers belonging to the \(\lambda_{f}\) prime divisors of degree \(f\) must all be distinct.

Now let \(\gamma\) be any algebraic integer of the field \(K(\alpha)\), and let the initial terms of the conjugate numbers belonging to the divisor \(\overset{(f)}{\mathfrak{p}}_{i}\) be, in general,
\[\overset{(i)}{\eta}_{0}, \overset{(i)}{\eta}_{0}^{p}, \overset{(i)}{\eta}_{0}^{p^{2}}, \ldots \overset{(i)}{\eta}_{0}^{p^{f-1}}, \quad (i=1, 2, \cdots \lambda_{f}).\]
Then all these \(f\lambda_{f}\) \((p^{f}-1)\)th roots of unity must fit the exponent \(f\) itself and must be distinct if \(\gamma\) is to be regular. But there are only finitely many \((p^{f}-1)\)th roots of unity that fit the exponent \(f\). I will denote their number by \(g(f)\); in \Go{en-B10-s6}{§ 6} it will be found by the simplest means. From the considerations just carried out we get, very simply, the following theorem, which settles the question of the common inessential divisors of a field \(K(\alpha)\) completely and in the simplest way:

Let
\[p=\mathfrak{p}_{1}^{e_{1}}\mathfrak{p}_{2}^{e_{2}}\ldots\mathfrak{p}_{h}^{e_{h}}\]
be the decomposition of a prime \(p\) within the field \(K(\alpha)\), and let the numbers \(\lambda_{1}\), \(\lambda_{2}\), \(\ldots\) \(\lambda_{f}\), \(\ldots\) give the numbers of these \(h\) distinct prime divisors that have degrees \(1,\penalty300  2,\penalty300  \ldots f,\penalty300  \ldots\), respectively. If then \(g(f)\) is in general the number of \((p^{f}-1)\)th roots of unity that fit the exponent \(f\), then \(p\) is a common inessential divisor of all the equation discriminants of \(K(\alpha)\) if \NFolio{HN08}{279}and only if at least one of the inequalities
\[\EqKey{en-eq-1418-5}\begin{aligned} \lambda_{1} &>g(1), \\ 2\lambda_{2} &>g(2), \\ \vdots & \\ f\lambda_{f} &>g(f) \\ \vdots & \end{aligned} \tag{5}\]
holds; for only in this case is it impossible to find in the field \(K(\alpha)\) a number \(\gamma\) regular for the domain of \(p\).

To prove this remarkable theorem, I first assume that for every degree \(f\) we have
\[f\lambda_{f}\leqq g(f) \quad (f=1, 2, \cdots),\]
and I first show that among the \(p\)-adic integers of \(K(\alpha)\) we can always find a number \(\gamma\) regular with respect to \(p\). For \(f=1, 2, \ldots\) in general, let
\[\EqKey{en-eq-1419-6}\overset{(i)}{\eta}_{0}, \overset{(i)}{\eta}_{0}^{p}, \ldots \overset{(i)}{\eta}_{0}^{p^{f-1}} \quad (i=1, 2, \cdots \lambda_{f}) \tag{6}\]
be \(f\lambda_{f}\) distinct \((p^{f}-1)\)th roots of unity that fit the exponent \(f\). Such roots can always be found, since by hypothesis \(f\lambda_{f}\leqq g(f)\). Now choose the \(p\)-adic algebraic number \(\gamma\), as we can always do, so that the roots belonging to the \(i\)th prime divisor \(\overset{(f)}{\mathfrak{p}}_{i}\) of degree \(f\) have the initial terms \Go{en-eq-1419-6}{(6)}, while the next term, of first order, has an arbitrary nonzero coefficient, say the coefficient 1. Then all the conditions laid down above are met, and so \(\gamma\) really is a number regular for the domain of \(p\).

If, on the other hand, even one of those conditions \Go{en-eq-1418-5}{(5)} is not met, so that, for example, for some particular \(f\) we have
\[f\lambda_{f}>g(f),\]
then among the \(f\lambda_{f}\) initial terms of the roots conjugate to any given number that belong to the \(\lambda_{f}\) prime divisors \(\overset{(f)}{\mathfrak{p}}_{i}\) of degree \(f\), some are bound to be equal, precisely because there are not \(f\lambda_{f}\) distinct \((p^{f}-1)\)th roots of unity that fit the exponent \(f\). So in this case it really is impossible to find a number \(\gamma\) regular for the domain of \(p\).

In the example worked out on p. 273, \(p\) had \(n\) prime factors of degree one in the \(n\)th-order field; so here \NFolio{HN08}{280}\[\lambda_{1}=n, \quad \lambda_{2}=\lambda_{3}=\cdots=0,\]
while the number \(g(1)\) of all distinct \(p\)-adic numbers that fit the exponent one, and hence satisfy the equation
\[x^{p}-x=0 \quad (p),\]
is equal to \(p\). So it follows from our general theorem, just as it did before, that \(p\) is a common inessential discriminant divisor of \(K(\alpha)\) if and only if
\[1\cdot\lambda_{1}>g(1) \text{ that is, if } n>p.\]

\Head{\SecKey{B10-s5}\HeadMark{B10-h1422}{§ 5. The Relations between the Ordinary and the p-Adic Algebraic Numbers of a Field}§ 5. The Relations between the Ordinary and the \(p\)-Adic Algebraic Numbers of a Field.}
The considerations we have just carried out prove for the moment only that a \Sp{\(p\)-adic} number regular for the domain of \(p\) can be found in the field \(K(\alpha)\) only under the conditions \Go{en-eq-1418-5}{(5)} given above on p. 279. But it might very well be that even in this case there is no \Sp{ordinary} algebraic number that meets the requirements for a regular number. The following general theorem will easily dispose of this concern:

If \(\beta\) is any given \Sp{\(p\)-adic} number of the field \(K(\alpha)\), one can always find in the same field an \Sp{ordinary} algebraic number congruent to it with an arbitrarily high power \(p^{k+1}\) as modulus.

Indeed, let
\[\EqKey{en-eq-1425-1}\gamma^{(1)}, \gamma^{(2)}, \ldots \gamma^{(n)} \tag{1}\]
be any fundamental system for the integers of \(K(\alpha)\), whose elements \(\gamma^{(i)}\) are therefore \Sp{ordinary} (not \(p\)-adic) algebraic numbers. Then the given \(p\)-adic number \(\beta\) can be represented in terms of this system in the form
\[\EqKey{en-eq-1425-2}\beta=u_{1}\gamma^{(1)}+u_{2}\gamma^{(2)}+\cdots+u_{n}\gamma^{(n)}, \tag{2}\]
where the coefficients \(u_{i}\) are rational \(p\)-adic numbers. If \(u_{1}^{(k)}\), \(u_{2}^{(k)}\), \(\ldots\) \(u_{n}^{(k)}\) are the \(k\)th approximate values of those coefficients, the ordinary (not \(p\)-adic) algebraic number of the same field
\[\beta^{(k)}=u_{1}^{(k)}\gamma^{(1)}+u_{2}^{(k)}\gamma^{(2)}+\cdots+u_{n}^{(k)}\gamma^{(n)}, \tag{2a}\]
\NFolio{HN08}{281}which is to be called \Sp{the \(k\)th approximate value of \(\beta\) with respect to the system} \((\gamma^{(1)}, \ldots \gamma^{(n)})\), plainly has the property that
\[\beta\equiv\beta^{(k)} \quad \ModB{\mon{p^{k+1}}},\]
since in the difference \(\beta-\beta^{(k)}\) all the terms \((u_{h}-u_{h}^{(k)})\gamma^{(h)}\) are divisible at least by \(p^{k+1}\). In fact, for all \(n\) conjugate numbers we have
\[\beta_{i}\equiv\beta_{i}^{(k)} \quad \ModB{\mon{p^{k+1}}}.\]
This proves our theorem.

I first use this general theorem to show that if there exists in \(K(\alpha)\) a \Sp{\(p\)-adic} number \(\beta\) regular for \(p\), then a regular \Sp{ordinary} number can certainly be found in the same domain. For this purpose I express the \(p\)-adic number \(\beta\) as in \Go{en-eq-1425-2}{(2)} in terms of the fundamental system \Go{en-eq-1425-1}{(1)} above and form the first approximate value of \(\beta\) with respect to the system, that is, the ordinary algebraic number
\[\beta^{(1)}=u_{1}^{(1)}\gamma^{(1)}+u_{2}^{(1)}\gamma^{(2)}+\cdots+u_{n}^{(1)}\gamma^{(n)},\]
whose coefficients \(u_{h}^{(1)}\) are the first approximate values of the numbers \(u_{h}\). Then for all \(n\) numbers conjugate to \(\beta\) we have the congruence
\[\beta_{i}\equiv\beta_{i}^{(1)} \quad \ModB{\mon{p^{2}}}.\]
So a fortiori for each prime divisor \(\mathfrak{p}_{i}\) of \(p\) we have
\[\beta_{i}\equiv\beta_{i}^{(1)} \quad \ModB{\mon{\mathfrak{p}_{i}^{2}}},\]
that is, the expansions of the conjugate numbers \(\beta_{i}\) and \(\beta_{i}^{(1)}\) all agree in at least their first two terms. But since the conditions for \(\beta\) to be regular concern only the first two terms of the numbers \(\beta_{i}\), \(\beta^{(1)}\) really is regular for the domain of \(p\) if and only if \(\beta\) is. This completes the proof of our last assertion, and with it that of the theorem on p. 279.

I use this result further to point out the remarkable relationship of fundamental importance between the \(p\)-adic and the ordinary algebraic numbers of the field \(K(\alpha)\). In Chapter Two it was shown that a rational \(p\)-adic number is any series
\[A=a_{r}p^{r}+a_{r+1}p^{r+1}+a_{r+2}p^{r+2}+\cdots\]
whose coefficients \(a_{i}\) can be quite arbitrary integers reduced modulo \(p\). For the domain of \(p\) such a number is in \NFolio{HN08}{282}general not equal to an ordinary rational number, but one can always find rational numbers, namely its approximate values of sufficiently high order, that are equal to such numbers for the domain of \(p\) to any prescribed accuracy.

In exactly the same way we now see that the conjugate \(p\)-adic algebraic numbers of a field \(K(\alpha)\) can be represented for the domain of this prime by series
\[\gamma_{i}=\overset{(i)}{\eta}_{r}\pi_{i}^{r}+\overset{(i)}{\eta}_{r+1}\pi_{i}^{r+1}+\cdots \quad (i=1, 2, \ldots n)\]
whose coefficients can be chosen arbitrarily within the corresponding coefficient field \(K(\overset{(i)}{\eta})\) in such a way that the conjugate expansions belonging to different prime factors
\[\mathfrak{p}_{1}, \mathfrak{p}_{2}, \cdots \mathfrak{p}_{h}\]
of \(p\) are completely independent of one another (cf. the foot of p. 228).

These conjugate \(p\)-adic numbers
\[\gamma_{1}, \gamma_{2}, \cdots \gamma_{n}\]
are in general not equal, for the domain of \(p\), to \Sp{ordinary} conjugate numbers of the same field. But it does follow from the considerations just carried out that there are ordinary conjugate numbers of the same field, namely their approximate values
\[\gamma_{1}^{(k)}, \gamma_{2}^{(k)}, \ldots \gamma_{n}^{(k)}\]
of sufficiently high order \(k\), that agree with these numbers for the domain of \(p\) to any prescribed accuracy. This immediately gives the important theorem:

One can always find an ordinary algebraic number of the field \(K(\alpha)\) whose \(n\) conjugates have expansions whose coefficients are prescribed in advance through terms of arbitrarily high order.

Indeed, one can find a \(p\)-adic number \(\gamma\) for which the expansions corresponding to the individual prime divisors \(\mathfrak{p}_{k}\) can be prescribed quite arbitrarily, and its approximate values \(\gamma^{(k)}\) are then ordinary algebraic numbers whose expansions agree with those of \(\gamma\) for all \(n\) conjugates up to terms divisible by \(p^{k+1}\).

If, for example, \(\mathfrak{p}\) is a prime divisor of \(p\) of degree \(f\) and order \(e\), then in general there is no \Sp{ordinary} algebraic number in the field \(K(\alpha)\) whose expansions belonging to \(\mathfrak{p}\) are \NFolio{HN08}{283}equal to \(\eta\), \(\eta^{p}\), \(\ldots\) \(\eta^{p^{f-1}}\), respectively, where \(\eta\) is a primitive \((p^{f}-1)\)th root of unity, while the conjugate numbers belonging to each other prime divisor \(\mathfrak{p}'\) are all zero. But ordinary numbers do exist whose conjugates are, respectively, congruent to those roots of unity modulo an arbitrarily high power \(p^{k+1}\) or algebraically divisible by an arbitrarily high power of \(p\). Likewise there is in general no \Sp{ordinary} algebraic number \(\pi\) whose \(ef\) conjugates for the domain of \(\mathfrak{p}\) are equal, respectively, to
\[\sqrt[e]{\eta p}, \sqrt[e]{\eta^{p}p}, \ldots \sqrt[e]{\eta^{p^{f-1}}p},\]
where the \(e\)th root is given each of its \(e\) different values, while all the other conjugate numbers are equal to zero. But ordinary algebraic numbers can certainly be found in this field whose conjugates are congruent to those numbers with any power of \(p\) as modulus, however high.

So however great the accuracy demanded for the domain of \(p\), we can always find ordinary algebraic numbers in the field \(K(\alpha)\) that can safely replace the \(p\)-adic numbers introduced into the calculation, just as any irrational number can be replaced, to any prescribed accuracy in its magnitude, by its rational approximate values.

On p. 317 \Go{en-eq-1415-4}{(4)}, following on from these considerations, we will show that in the field \(K(\alpha)\) one can always find algebraic numbers which, for the domain of arbitrarily many prime divisors \(\mathfrak{p}\), \(\mathfrak{q}\), \(\mathfrak{r}\), \(\ldots\) \(\mathfrak{s}\), possibly even belonging to different real primes, have arbitrarily prescribed expansions through terms of arbitrarily high order, and which behave regularly everywhere else.

In the theory of algebraic functions of one variable, too, as I may mention in passing, one can expand the \(n\) roots \(u_{1}\), \(u_{2}\) \(\ldots\) \(u_{n}\) of an algebraic equation of degree \(n\),
\[f(u, z)=0,\]
in \(u\) with rational functions of \(z\) as coefficients, in power series near a place \(z=a\). Whenever \(e\) of these series belong to one and the same \(e\)-sheeted branch point, they proceed in integer powers of \((z-a)^{\frac{1}{e}}\) and are conjugate; and the same expansions hold for every rational function \(w=\varphi(u, z)\) of \(z\) and \(u\), that is, for every function of the corresponding field \(K(z, u)\).

More generally, consider the totality of all rational functions \(\overline{w}=\overline{\varphi}(u, z)\) of \(u\) whose coefficients are now merely power series of a rational character convergent near \NFolio{HN08}{284}the place \((z=a)\). Near that place these functions admit exactly the same expansions as the functions of the field \(K(z, u)\), with this proviso: one can always find a function \(\overline{w}\) that has arbitrarily prescribed expansions \(\overline{w}_{1}\), \(\ldots\) \(\overline{w}_{n}\) near the branch points belonging to the place \(z=a\). Such a function \(\overline{w}\) will not in general belong to the field \(K(z, u)\), so it will not depend rationally on \(u\) \Sp{and on} \(z\). But here too one can show that within this field there are functions \(w\) that agree with \(\overline{w}\) near the place \((z=a)\) to any prescribed accuracy, that is, have arbitrarily prescribed expansions. For example, one can always find functions of that field whose conjugates near an \(e\)-sheeted branch point are equal to \((z-a)^{\frac{1}{e}}\) itself to any desired approximation, while near every other place belonging to \((z=a)\) they become zero to the same approximation.

\Head{\SecKey{B10-s6}\HeadMark{B10-h1437}{§ 6. The Number g(f) of (p\textasciicircum{}f − 1)th Roots of Unity That Fit the Exponent f}§ 6. The Number \(g(f)\) of \((p^{f}-1)\)th Roots of Unity That Fit the Exponent \(f\).}
To settle completely the question of the common inessential discriminant divisors of a field \(K(\alpha)\), it remains to determine the number \(g(f)\) of all the \((p^{f}-1)\)th roots of unity that fit the exponent \(f\). I solve this simply by finding the equation
\[\EqKey{en-eq-1438-1}G_{f_{0}}(x)=\prod(x-\overset{(f_{0})}{\eta})=0 \tag{1}\]
whose simple roots are all and only the roots of unity \(\overset{(f_{0})}{\eta}\) that fit the exponent \(f_{0}\), where \(f_{0}\) denotes any divisor of \(f\) or \(f\) itself. The degree of this equation is then the desired number \(g(f_{0})\).

The theorems derived on pp. 189 ff. now make this function \(G_{f_{0}}(x)\) very easy to determine. For the equation of degree \((p^{f})\),
\[H_{f}(x)=x^{p^{f}}-x=\prod(x-\eta)=0,\]
has as simple roots all and only the roots of unity \(\eta\) that fit \(f\) or a divisor of \(f\). Thus if on the right we group together all the \NFolio{HN08}{285}linear factors \((x-\overset{(f_{0})}{\eta})\) that fit one and the same exponent \(f_{0}\) and denote their product by \(G_{f_{0}}(x)\), we find the equation
\[\EqKey{en-eq-1439-2}H_{f}(x)=x^{p^{f}}-x=\prod_{f_{0}|f}G_{f_{0}}(x), \tag{2}\]
where the product on the right is to extend over all divisors \(f_{0}\) of \(f\); and this equation holds identically for every \(f\). If, for example, we take \(f=6\) and write down the corresponding equations for all the divisors 3, 2, and 1 of 6 as well, we get the following four equations:
\[\begin{array}{lllll} H_{6}(x)= & G_{6}(x) & G_{3}(x) & G_{2}(x) & G_{1}(x), \\ H_{3}(x)= & & G_{3}(x) & & G_{1}(x), \\ H_{2}(x)= & & & G_{2}(x) & G_{1}(x), \\ H_{1}(x)= & & & & G_{1}(x). \end{array} \tag{2a}\]
From these the four functions \(G(x)\) on the right are easily computed as follows:
\[\begin{aligned} G_{6}(x) &=\frac{H_{6}(x)H_{1}(x)}{H_{3}(x)H_{2}(x)} &&=\frac{(x^{p^{6}}-x)(x^{p}-x)}{(x^{p^{3}}-x)(x^{p^{2}}-x)}, \\ G_{3}(x) &=\frac{H_{3}(x)}{H_{1}(x)} &&=\frac{x^{p^{3}}-x}{x^{p}-x}, \\ G_{2}(x) &=\frac{H_{2}(x)}{H_{1}(x)} &&=\frac{x^{p^{2}}-x}{x^{p}-x}, \\ G_{1}(x) &=H_{1}(x) &&=x^{p}-x. \end{aligned} \tag{2b}\]
Thus the values of the numbers \(g(6)\), \(g(3)\), \(g(2)\), \(g(1)\) that we sought are
\[\begin{aligned} g(6) &=p^{6}-p^{3}-p^{2}+p, & g(3) &=p^{3}-p, \\ g(2) &=p^{2}-p, & g(1) &=p. \end{aligned} \tag{2c}\]

In exactly the same way we can now determine in general the function \(G_{f}(x)\) belonging to an arbitrary exponent \(f\). For if here too we write down equation \Go{en-eq-1439-2}{(2)} for \(f\) and all divisors \(f_{0}\) of \(f\), we again get just as many equations
\[\EqKey{en-eq-1440-3}H_{f_{0}}(x)=\prod_{\overline{f}_{0}|f_{0}}G_{\overline{f}_{0}}(x) \tag{3}\]
as there are divisors \(f_{0}\) of \(f\), in each of which the product on the right is to extend over all divisors \(\overline{f}_{0}\) of \(f_{0}\). Thus if \(A\) is the number of all divisors of \(f\), \Go{en-eq-1440-3}{(3)} gives a system of \(A\) equations in the \(A\) unknowns \(G_{\overline{f}_{0}}(x)\) that is very easy to solve. In fact, a simple consideration shows that the function \(G_{f}(x)\) can be expressed in the \NFolio{HN08}{286}following remarkably simple way in terms of the given functions \(H_{f_0}(x)=x^{p^{f_0}}-x\):
\[\EqKey{en-eq-1440-4}\begin{aligned} G_f(x)&=\frac{H_f(x)\cdot\prod\limits_{(q,q')}H_{\frac{f}{qq'}}(x)\cdots}{\prod\limits_{(q)}H_{\frac{f}{q}}(x)\cdot\prod\limits_{(q,q',q'')}H_{\frac{f}{qq'q''}}(x)\cdots} \\ &=\frac{(x^{p^{f}}-x)\cdot\prod\limits_{(q,q')}(x^{p^{\frac{f}{qq'}}}-x)\cdots}{\prod\limits_{(q)}(x^{p^{\frac{f}{q}}}-x)\cdot\prod\limits_{(q,q',q'')}(x^{p^{\frac{f}{qq'q''}}}-x)\cdots}. \end{aligned}\tag{4}\]
Here \(q\), \(q'\), \(q''\), \(\ldots\) denote all the \Sp{distinct} prime factors of \(f\). That is, the product in the numerator is to extend over all and only those functions \(H_{f_0}(x)=x^{p^{f_0}}-x\) whose exponent \(f_0\) is equal to \(f\) or has an \Sp{even} number of \Sp{distinct} prime factors \(q\), \(q'\), \(q''\), \(\ldots\) fewer than \(f\), while the denominator is the product of all those functions \(x^{p^{f_0}}-x\) whose exponent has an odd number of \Sp{distinct} prime factors fewer than \(f\). Those functions \(x^{p^{f_0}}-x\) for which the divisor \(f_0\) of \(f\) has even two \Sp{equal} prime factors fewer than \(f\) occur in neither the numerator nor the denominator.

In proof I first note that the only linear factors \(x-\eta\) that can occur in the numerator and denominator of the quotient \Go{en-eq-1440-4}{(4)} are those in which \(\eta\) is a root of unity that fits the exponent \(f\) or a divisor of \(f\), since the functions \(H(x)\) in the numerator and denominator contain no other linear factors. Second, we see at once that every linear factor \((x-\overset{(f)}{\eta})\) of \(G_f(x)\) in which \(\overset{(f)}{\eta}\) fits the exponent \(f\) itself is contained by definition only in \(H_f(x)\) and only once, so that it really does occur just once on the right-hand side of \Go{en-eq-1440-4}{(4)}. It remains only to show that every linear factor \((x-\overset{(f_0)}{\eta})\) in which \(\overset{(f_0)}{\eta}\) fits a given \Sp{proper} divisor \(f_0\) of \(f\) occurs as often in the numerator as in the denominator of \Go{en-eq-1440-4}{(4)}, and so cancels out of that quotient.

To prove this last point, suppose that
\[\EqKey{en-eq-1442-5}q_1, q_2, \cdots q_h\tag{5}\]
are the \Sp{distinct} primes that occur less often in the proper divisor \(f_0\) than in \(f\). Then \((x-\overset{(f_0)}{\eta})\) is contained in all and \NFolio{HN08}{287}only those functions \(H_{\frac{f}{qq'\ldots}}(x)\) whose index is a multiple of \(f_0\), and this is the case only if the denominator of the index \(\frac{f}{qq'\ldots}\) consists only of primes from \Go{en-eq-1442-5}{(5)}. For if that denominator \(qq'q''\ldots\) contains even one prime \(q_0\) not occurring in \Go{en-eq-1442-5}{(5)}, the index \(\frac{f}{qq'\ldots}\) is not divisible by \(f_0\), since \(f_0\) contains the prime \(q_0\) just as often as \(f\) does, whereas the index has one fewer occurrence of \(q_0\). But if the denominator of the index \(\frac{f}{qq'\ldots}\) consists only of primes from \Go{en-eq-1442-5}{(5)}, then the index is certainly a multiple of \(f_0\), since \(f_0\) contains each of these prime factors at least one time fewer than \(f\) does, while the index leaves out only one occurrence of each of the primes selected.

Thus \((x-\overset{(f_0)}{\eta})\) is contained in all and only those functions \(H(x)\) in the numerator and denominator of \Go{en-eq-1440-4}{(4)} whose indices are the following:
\[f, \frac{f}{q_i}, \frac{f}{q_iq_k}, \frac{f}{q_iq_kq_l}, \cdots,\tag{6}\]
where \(q_i\), \(q_iq_k\), \(q_iq_kq_l\), \(\ldots\) denote the \(h\) primes \Go{en-eq-1442-5}{(5)}, their \(\frac{h(h-1)}{1\cdot 2}\) products taken two at a time, their \(\frac{h(h-1)(h-2)}{1\cdot 2\cdot 3}\) products taken three at a time, etc. These functions stand in the numerator or denominator of the quotient \Go{en-eq-1440-4}{(4)} according as the number of primes in the denominator of their index is even or odd. Thus the exponent of \((x-\overset{(f_0)}{\eta})\) in that quotient is
\[1-h+\frac{h(h-1)}{1\cdot 2}-\frac{h(h-1)(h-2)}{1\cdot 2\cdot 3}+\cdots\pm 1=(1-1)^{h}=0\]
if \(h>0\), that is, if \(f_0\) really is a \Sp{proper} divisor of \(f\). This completes the proof of equation \Go{en-eq-1440-4}{(4)}.

From \Go{en-eq-1438-1}{(1)} it followed, to begin with, only that \(G_f(x)\) is a polynomial in \(x\) with integral \Sp{\(p\)-adic} coefficients of the field \(K(\eta)\). But by \Go{en-eq-1440-4}{(4)} this function is the quotient of two polynomials with \Sp{rational} integer coefficients, in each of which the coefficient of the highest power is one. It follows that all the functions \(G_f(x)\) have \Sp{ordinary} integer coefficients.

We can write the expression \Go{en-eq-1440-4}{(4)} for \(G_f(x)\) much more simply if we introduce into this equation the so-called \Sp{Möbius coefficients} in \Sp{Kronecker}'s notation. If \(d\) is an arbitrary positive integer, we will always take the symbol \(\varepsilon_d\) to mean the number zero whenever the index \(d\) contains even one prime more than once. If, on the other hand, \NFolio{HN08}{288}\[d=q_1q_2\cdots q_h\]
has all distinct prime factors, then \(\varepsilon_d=(-1)^{h}\), that is, it is to be equal to \(+1\) or to \(-1\) according as the number of these prime factors is even or odd.

We can then plainly write the expression \Go{en-eq-1440-4}{(4)} for \(G_f(x)\) in the following simple form:
\[\EqKey{en-eq-1446-7}G_f(x)=\prod_{d|f}H_{\frac{f}{d}}(x)^{\varepsilon_d}=\prod_{dd'=f}H_{d'}(x)^{\varepsilon_d},\tag{7}\]
where the first product on the right extends over all divisors \(d\) of \(f\), and the second over all decompositions \(f=dd'\) into two complementary factors. For by the properties of the Möbius coefficients all powers \(H_{\frac{f}{d}}(x)^{\varepsilon_d}\) are equal to one if their denominator \(d\) contains even one prime more than once, since for their exponent we then have \(\varepsilon_d=0\).

Finally, equation \Go{en-eq-1440-4}{(4)} or \Go{en-eq-1446-7}{(7)} gives the number of roots of unity \(\overset{(f)}{\eta}\) that fit the exponent \(f\) as the degree of \(G_f(x)\); thus
\[\begin{aligned} g(f)&=p^{f}-\sum_{(q)}p^{\frac{f}{q}}+\sum_{(q,q')}p^{\frac{f}{qq'}}-\sum_{(q,q',q'')}p^{\frac{f}{qq'q''}}+\cdots \\ &=\sum_{d|f}\varepsilon_dp^{\frac{f}{d}}=\sum_{dd'=f}\varepsilon_dp^{d'}. \end{aligned}\tag{8}\]
This number must be a multiple of \(f\), for the roots of unity that fit the exponent \(f\) can be arranged in rows
\[\eta_i, \eta_i^{p}, \eta_i^{p^{2}}, \ldots \eta_i^{p^{f-1}}\tag{9}\]
of \(f\) terms each, all distinct from one another.

With what we have just learned, we can now state the result of the investigation in \Go{en-B10-s4}{§ 4} as follows:

Let \(\lambda_f\) denote, in general, the number of distinct prime factors of degree \(f\) that the prime \(p\) has in the field \(K(\alpha)\). Then \(p\) is a common inessential discriminant divisor of the field \(K(\alpha)\) if and only if at least one of the inequalities
\[\lambda_f>\frac{1}{f}\left(\sum_{dd'=f}\varepsilon_dp^{d'}\right)\quad (f=1,2,\cdots)\]
holds.

\NFolio{HN08}{289}\Head{\SecKey{B10-s7}\HeadMark{B10-h1450}{§ 7. Another Criterion for the Common Inessential Discriminant Divisors. The Supplementary Fields for a Field with Respect to a Prime}§ 7. Another Criterion for the Common Inessential Discriminant Divisors. The Supplementary Fields for a Field with Respect to a Prime.}
The investigation just carried out shows that, in the discriminant of the fundamental equation
\[\mathfrak{D}(u_1,\cdots u_n)=\mathfrak{D}\cdot\mathfrak{E}(u_1,\cdots u_n)\tag{1}\]
for a field \(K(\alpha)\), the primitive form \(\mathfrak{E}(u_1,u_2,\ldots u_n)\), though it has no numerical divisor as a function of the indeterminates \(u_i\), can nevertheless contain one and the same prime divisor \(p\) as a factor for all sets of integer values of these indeterminates. In that case \(p\) is a common inessential divisor of all the equation discriminants of \(K(\alpha)\). Now, as I will show briefly, we can answer the same question without any knowledge at all of the nature of the primitive form \(\mathfrak{E}(u_1,\ldots u_n)\), using the following lemma, which is easy to prove:

A polynomial form \(\mathfrak{E}(u_1,\ldots u_n)\) with integer coefficients is divisible by a prime \(p\) for all integer \(u_i\) if and only if it contains the system of moduli
\[\EqKey{en-eq-1452-2}P=(p, u_1^{p}-u_1, u_2^{p}-u_2, \cdots u_n^{p}-u_n),\tag{2}\]
that is, if it can be written as follows:
\[\EqKey{en-eq-1452-2a}\mathfrak{E}(u_i)=p\mathfrak{G}_0(u_i)+(u_1^{p}-u_1)\mathfrak{G}_1(u_i)+\cdots+(u_n^{p}-u_n)\mathfrak{G}_n(u_i),\tag{2a}\]
where the coefficients \(\mathfrak{G}_h(u_i)\) are also polynomials with integer coefficients in the indeterminates \(u_1\), \(\ldots\) \(u_n\).

\noindent First, every function \(\mathfrak{E}(u_1,\ldots u_n)\) that contains the system of moduli \(P\), and so can be written in the form \Go{en-eq-1452-2a}{(2a)}, is divisible by \(p\) for all integer values of the indeterminates \(u_i\), since by Fermat's theorem the \(n\) differences \((u_k^{p}-u_k)\) contain this prime for every integer value \(u_i=a_i\). To show conversely that the same condition \Go{en-eq-1452-2a}{(2a)} is necessary, I note that every polynomial \(\mathfrak{E}(u_i)\) with integer coefficients can plainly be written in the following form:
\[\mathfrak{E}(u_i)=\mathfrak{E}_0(u_i)+p\mathfrak{G}_0(u_i)+\sum_{k=1}^{n}(u_k^{p}-u_k)\mathfrak{G}_k(u_i),\tag{3}\]
where the ``reduced function'' \(\mathfrak{E}_0(u_i)\) has degree less than \(p\) in each of the \(n\) indeterminates, and all its coefficients are numbers from the sequence \(0\), \(1\), \(\ldots\) \(p-1\). By the remark we have just made, the congruence
\[\mathfrak{E}(a_i)\equiv\mathfrak{E}_0(a_i)\quad \ModB{\mon{p}}.\]
then holds for every set of integer values \((u_i=a_i)\). \NFolio{HN08}{290}So it remains only to prove that such a reduced function \(\mathfrak{E}_0(u_1,\ldots u_n)\) is divisible by \(p\) for all integer values \((u_i=a_i)\) only if it is zero.

If we now expand \(\mathfrak{E}_0(u_i)\) in powers of one of its indeterminates, say \(u_n\), we get
\[\begin{aligned} \mathfrak{E}_0(u_i)=\overline{\mathfrak{E}}_0(u_1,\cdots u_{n-1})&+\overline{\mathfrak{E}}_1(u_1,\cdots u_{n-1})u_n+\cdots \\ &+\overline{\mathfrak{E}}_{p-1}(u_1,\cdots u_{n-1})u_n^{p-1}, \end{aligned}\]
where the coefficients \(\overline{\mathfrak{E}}_k(u_1,\ldots u_{n-1})\) are now ``reduced'' functions of exactly the same kind as \(\mathfrak{E}_0(u_1,\ldots u_n)\), except that they contain only \((n-1)\) indeterminates. If we now give the quantities \(u_1\), \(\ldots\) \(u_{n-1}\) any set of integer values \(a_1\), \(\ldots\) \(a_{n-1}\), the function of degree \((p-1)\) in the single indeterminate \(u_n\),
\[\begin{gathered} \mathfrak{E}_0(a_1,\cdots a_{n-1}, u_n)=\overline{\mathfrak{E}}_0(a_l)+\overline{\mathfrak{E}}_1(a_l)u_n+\cdots+\overline{\mathfrak{E}}_{p-1}(a_l)u_n^{p-1} \\ (l=1,2,\cdots n-1) \end{gathered},\]
must be divisible by \(p\) for the \(p\) incongruent values
\[u_n=0,1,\cdots p-1,\]
and this is possible only if all the \(p\) coefficients \(\overline{\mathfrak{E}}_k(a_l)\) are divisible by \(p\). Since this must hold no matter how the set of integer values \((a_1,\ldots a_{n-1})\) is chosen, it follows that the reduced form \(\mathfrak{E}_0(u_1,\ldots u_n)\) is divisible by \(p\) for all integer values of its \(n\) indeterminates if and only if the same holds for the \(p\) reduced functions \(\overline{\mathfrak{E}}_k(u_1,\ldots u_{n-1})\) of the \((n-1)\) indeterminates \(u_1\), \(\ldots\) \(u_{n-1}\) that form the coefficients of the individual powers \(1\), \(u_n\), \(\ldots\) \(u_n^{p-1}\). If we continue the argument in the same way, we finally see that \(\mathfrak{E}_0(u_1,\ldots u_n)\) has the required property only if all its individual numerical coefficients contain \(p\), or, since these could be taken to be reduced modulo \(p\), only if they are all zero. This completes the proof of our assertion.

Applying this theorem to the discriminant of the field, we immediately get the following result:

(4) A prime \(p\) is a common inessential divisor of all the equation discriminants of \(K(\alpha)\) if and only if the primitive part of the discriminant of the field contains the system of moduli \(P=(p; u_i^{p}-u_i)\).

The reduction of the primitive form \(\mathfrak{E}(u_1,\ldots u_n)\) modulo the system of moduli \(P\) becomes very simple once we note that for a variable \(u\) we always have the congruence \NFolio{HN08}{291}\[u^{a}\equiv u^{s_a}\quad \ModB{\mon{(u^{p}-u)}},\tag{5}\]
where \(s_a\) is the digit sum of the exponent
\[\EqKey{en-eq-1457-5a}a=a_0+a_1p+\cdots+a_{\nu}p^{\nu}\tag{5a}\]
written in the \(p\)-adic number system. Indeed,
\[u^{a}=u^{a_0}\cdot(u^{p})^{a_1}(u^{p^{2}})^{a_2}\cdots\equiv u^{a_0+a_1+\cdots+a_{\nu}}\equiv u^{s_a}\quad \ModB{\mon{(u^{p}-u)}}.\]
So if in the primitive form \(\mathfrak{E}(u_1,\ldots u_n)\) we replace every exponent of the \(u_i\) by the sum of its \(p\)-adic digits, reduce these new exponents in the same way until all the exponents have become less than \(p\), and finally reduce all the coefficients of the resulting form modulo \(p\) to their least residues, then \(p\) is a common inessential discriminant divisor of \(K(\alpha)\) if and only if that remainder is zero.

Since by \Go{en-eq-1457-5a}{(5a)} on p. 264
\[\mathfrak{E}(u_1,\ldots u_n)=|U_m^{(l)}|^{2}\]
is the square of a homogeneous form of degree \(\left(\frac{n(n-1)}{2}\right)\) in \(u_1\), \(\ldots\) \(u_n\), we have the further theorem:

A prime can be an inessential discriminant divisor for the \(n\)th-order field \(K(\alpha)\) only if it is no greater than \(\frac{n(n-1)}{2}\).

\noindent For if \(p>\frac{n(n-1)}{2}\), the exponents of the indeterminates \(u_i\) in \(|U_m^{(l)}|\) are already reduced modulo the system of divisors \((u_i^{p}-u_i)\). So if that primitive form were divisible by \(p\) for all integer values of the \(u_i\), all its coefficients would have to be divisible by \(p\), which cannot be the case.

Without changing its proof in the least, we can state the lemma \Go{en-eq-1452-2}{(2)} in a much more general form. In its proof we used only the two assumptions that the \(n\) congruences
\[u_i^{p}-u_i\equiv 0\quad \ModB{\mon{p}}\quad (i=1,2,\cdots n)\]
have exactly as many incongruent roots in the field \(K(1)\) of rational numbers as their degree indicates, and that \(p\) is a prime in this field. So suppose we first replace the \(n\) functions \(u_i^{p}-u_i\) with arbitrary polynomials with integer coefficients
\[F_1(u_1),\cdots F_n(u_n)\]
in \(u_1\), \(u_2\), \(\cdots\) \(u_n\), respectively, such that each of the \(n\) congruences
\[F_i(u_i)\equiv 0\quad \ModB{\mon{p}}\]
\NFolio{HN08}{292}has exactly as many incongruent roots as its degree indicates. Then we get, word for word as before, the more general theorem:

(6) A polynomial \(\mathfrak{E}(u_1,\cdots u_n)\) with integer coefficients is divisible by \(p\) at all roots of the \(n\) integral congruences
\[F_1(u_1)\equiv 0,\quad F_2(u_2)\equiv 0,\cdots F_n(u_n)\equiv 0\quad \ModB{\mon{p}},\]
each of which has exactly as many roots as its degree indicates, if and only if it contains the system of moduli
\[\overline{P}=(p, F_1(u_1),\cdots F_n(u_n)).\]

I get a further generalization of this lemma by working in an arbitrary algebraic field \(K(\beta)\) instead of the field \(K(1)\) of rational numbers. The only change is that the modulus must then, of course, be a prime divisor \(\mathfrak{p}\) of a real prime \(p\) within \(K(\beta)\) rather than the real prime itself. If the \(n\) functions \(F_i(u_i)\) then have as many incongruent roots modulo \(\mathfrak{p}\) in \(K(\beta)\) as their degree indicates, a function \(\mathfrak{E}(u_1,\cdots u_n)\) is divisible by \(\mathfrak{p}\) at all roots of the \(n\) congruences
\[F_i(u_i)\equiv 0\quad \ModB{\mon{\mathfrak{p}}}\tag{7}\]
if and only if it contains the system of moduli
\[(\mathfrak{p}, F_1(u_1),\ldots F_n(u_n)).\tag{8}\]

Finally, I make the further special assumption that both the function \(\mathfrak{E}(u_1,\ldots u_n)\) under investigation and the \(n\) functions \(F_i(u_i)\) have as coefficients not algebraic numbers of the field \(K(\beta)\) but integers of \(K(1)\), and that the latter functions nevertheless have as many roots incongruent modulo \(\mathfrak{p}\) in the field \(K(\beta)\) as their degree indicates. Of course the theorem just proved still holds; but if we first reduce the function \(\mathfrak{E}(u_1,\ldots u_n)\) modulo the system of moduli \((F_1(u_1),\ldots F_n(u_n))\) to its least remainder, we get a polynomial over the field \(K(1)\) with integer coefficients, all of which are divisible by the prime divisor \(\mathfrak{p}\) if and only if they contain the corresponding prime \(p\) itself.

Under this assumption, then, the polynomial \(\mathfrak{E}(u_1,\ldots u_n)\) is divisible by the \Sp{algebraic} prime divisor \(\mathfrak{p}\) at all algebraic roots of the congruences
\[F_i(u_i)\equiv 0\quad \ModB{\mon{\mathfrak{p}}}\tag{9}\]
if and only if it contains the \Sp{rational} system of moduli
\[(p, F_1(u_1),\ldots F_n(u_n)).\]

\NFolio{HN08}{293}I use this theorem to give an interesting extension of the problem of the inessential discriminant divisors. Any common discriminant divisors that occur in a field \(K(\alpha)\) can in fact be removed by choosing the coefficients \(u_1\), \(u_2\), \(\ldots\) \(u_n\) of the \(n\) conjugate fundamental forms
\[w_i=u_1\xi_i^{(1)}+u_2\xi_i^{(2)}+\cdots+u_n\xi_i^{(n)}\quad (i=1,2,\cdots n)\]
arbitrarily, no longer in the domain of the real integers but in the larger space of the algebraic integers of another field. Let \(\mathfrak{E}(u_1,\ldots u_n)\) again be the discriminant of the fundamental equation with its numerical divisor, the discriminant of the field, removed. Now let \(K(\beta)\) be any other field and \(\mathfrak{p}\) a prime divisor of the real prime \(p\) for that field. We first ask under what condition \(\mathfrak{p}\) is a common inessential divisor of all the discriminants \(\prod(w_i-w_k)^{2}\) when \(u_1\), \(\ldots\) \(u_n\) are taken to be arbitrary algebraic integers of the field \(K(\beta)\) rather than real integers. Or, what amounts to the same thing, we ask under what condition the primitive form \(\mathfrak{E}(u_1,\ldots u_n)\) is always divisible by \(\mathfrak{p}\) when we take \(u_1\), \(\ldots\) \(u_n\) to be arbitrary integers of the domain \(K(\beta)\).

Now if \(\mathfrak{f}\) is the degree of the prime divisor \(\mathfrak{p}\) for the field \(K(\beta)\), so that the number of integers of this field incongruent modulo \(\mathfrak{p}\) is \(p^{\mathfrak{f}}\), then every number of this domain satisfies the congruence
\[u^{p^{\mathfrak{f}}}-u\equiv 0\quad \ModB{\mon{\mathfrak{p}}}.\]
Thus within \(K(\beta)\) this congruence has exactly as many incongruent roots as its degree indicates. The question above can therefore also be put this way: Under what condition is the primitive form \(\mathfrak{E}(u_1,\ldots u_n)\) divisible by \(\mathfrak{p}\) at all roots modulo \(\mathfrak{p}\) of the congruences for the \(n\) functions
\[u_1^{p^{\mathfrak{f}}}-u_1,\quad u_2^{p^{\mathfrak{f}}}-u_2,\cdots u_n^{p^{\mathfrak{f}}}-u_n\]
? The theorem last derived answers this question at once when we replace its \(n\) functions \(F_i(u_i)\) by \(u_i^{p^{\mathfrak{f}}}-u_i\). So we get the theorem:

(10) The prime divisor \(\mathfrak{p}\) of the field \(K(\beta)\) is a common inessential divisor of all the equation discriminants of \(K(\alpha)\) in the sense just specified if and only if the discriminant of the field with its numerical divisor removed, \(\mathfrak{E}(u_1,u_2,\ldots u_n)\), contains the system of divisors
\[P_{\mathfrak{f}}=(p; u_1^{p^{\mathfrak{f}}}-u_1,\cdots u_n^{p^{\mathfrak{f}}}-u_n);\]
here \(\mathfrak{f}\) denotes the degree of \(\mathfrak{p}\) for the field \(K(\beta)\). \NFolio{HN08}{294}Since the criterion found here depends only on the degree \(\mathfrak{f}\) of \(\mathfrak{p}\), it holds for all divisors of \(p\) within \(K(\beta)\) that have the same degree.

We can now use this result to decide under what conditions it is possible to choose the coefficients \(u_1\), \(\ldots\) \(u_n\) of the \(n\) conjugate fundamental forms
\[w_i=u_1\xi_i^{(1)}+u_2\xi_i^{(2)}+\cdots+u_n\xi_i^{(n)}\quad (i=1,2,\cdots n)\]
within a field \(K(\beta)\) so that their discriminant
\[\mathfrak{D}(w)=\prod_{i>k}(w_i-w_k)^{2}=\mathfrak{D}\cdot\mathfrak{E}(u_1,\cdots u_n)\]
contains \Sp{not a single} prime factor of \(p\) more often than the discriminant of the field does, or, what amounts to the same thing, to decide whether it is possible to choose the indeterminates \(u_1\), \(u_2\), \(\ldots\) \(u_n\) in \(K(\beta)\) so that the primitive form \(\mathfrak{E}(u_1,\ldots u_n)\) is coprime to \(p\).

For this, plainly, we must first be able to choose \(u_1\), \(\ldots\) \(u_n\) so that \(\mathfrak{E}(u_1,\ldots u_n)\) is relatively prime to each individual prime divisor of \(p\); that is, none of those prime divisors may be a common inessential discriminant divisor of \(K(\alpha)\). Thus if
\[p=\mathfrak{p}_1^{\mathfrak{e}_1}\mathfrak{p}_2^{\mathfrak{e}_2}\cdots\mathfrak{p}_l^{\mathfrak{e}_l}\]
is the decomposition of \(p\) within \(K(\beta)\) and
\[\mathfrak{f}_1, \mathfrak{f}_2, \cdots \mathfrak{f}_l\]
are the degrees of the individual prime divisors, then \(p\) can have the required property only if the primitive form contains not a single one of the \(l\) systems of divisors
\[P_{\mathfrak{f}_i}=\left(p; u_1^{p^{\mathfrak{f}_i}}-u_1,\cdots u_n^{p^{\mathfrak{f}_i}}-u_n\right)\quad (i=1,2,\cdots l),\]
where of course we need to examine only the systems for which the numbers \(\mathfrak{f}_i\) are distinct.

But if these conditions hold, it is easy to see that numbers \(\beta_1\), \(\ldots\) \(\beta_n\) of the field \(K(\beta)\) can always be chosen for the indeterminates \(u_1\), \(\ldots\) \(u_n\) so that the algebraic number \(\mathfrak{E}(\beta_1,\beta_2,\ldots\beta_n)\) is coprime to \(p\). For in general, if \(\mathfrak{p}_i\) is not a common inessential discriminant divisor of \(K(\alpha)\), we can find \(n\) numbers \(\beta_1^{(i)}\), \(\ldots\) \(\beta_n^{(i)}\) such that
\[\mathfrak{E}\left(\beta_1^{(i)},\beta_2^{(i)},\cdots\beta_n^{(i)}\right)\gtrless 0\quad \ModB{\mon{\mathfrak{p}_i}}.\]
Now suppose we have found \(n\) such numbers \(\beta_k^{(i)}\) for each of the \(l\) prime divisors \(\mathfrak{p}_i\) of \(p\), and choose, as we can always do by the theorem proved on p. 282, \(n\) algebraic integers \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_n\) of the field \(K(\beta)\) so that \NFolio{HN08}{295}\[\beta_1\equiv\beta_1^{(i)},\quad \beta_2\equiv\beta_2^{(i)},\cdots\beta_n\equiv\beta_n^{(i)}\quad \ModB{\mon{\mathfrak{p}_i}}\quad (i=1,2,\cdots l).\]
Then we have, in general,
\[\mathfrak{E}\left(\beta_1,\cdots\beta_n\right)\equiv\mathfrak{E}\left(\beta_1^{(i)},\cdots\beta_n^{(i)}\right)\gtrless 0\quad \ModB{\mon{\mathfrak{p}_i}}\quad (i=1,2,\cdots l),\]
that is, \(\mathfrak{E}(\beta_k)\) really is coprime to \(p\).

I will call \(K(\beta)\) a \Sp{supplementary field} for \(K(\alpha)\) \Sp{with respect to the prime} \(p\) if the indeterminates \(u_i\) of the fundamental form of \(K(\alpha)\) can be chosen in \(K(\beta)\) so that the discriminant \(\prod(w_i-w_k)^{2}\) contains no prime divisor of \(p\) more often than the discriminant of the field \(K(\alpha)\). The necessary and sufficient condition for \(K(\beta)\) to be a supplementary field for \(K(\alpha)\) with respect to \(p\) can then be stated as follows:

(11) Let \(p=\mathfrak{p}_1^{\mathfrak{e}_1}\mathfrak{p}_2^{\mathfrak{e}_2}\cdots\mathfrak{p}_l^{\mathfrak{e}_l}\) be the decomposition of the real prime \(p\) into its prime factors within \(K(\beta)\), and let \(\mathfrak{f}_1\), \(\mathfrak{f}_2\), \(\ldots\) \(\mathfrak{f}_{\lambda}\) be the distinct degrees of these factors. Then \(K(\beta)\) is a supplementary field for \(K(\alpha)\) with respect to \(p\) if and only if the discriminant of the fundamental equation of \(K(\alpha)\) with its numerical factor removed contains not a single one of the \(\lambda\) systems of divisors
\[P_{\mathfrak{f}_1}, P_{\mathfrak{f}_2}, \ldots P_{\mathfrak{f}_{\lambda}}.\]

I will now specify the supplementary field \(K(\beta)\) of lowest degree for a field \(K(\alpha)\) with respect to an arbitrary prime \(p\). To this end I test the discriminant of the fundamental equation with its numerical factor removed, \(\mathfrak{E}(u_1,u_2,\ldots u_n)\), for divisibility by the systems of divisors
\[\EqKey{en-eq-1474-12}P_1, P_2, P_3, \ldots,\tag{12}\]
where again in general
\[P_k=\left(p; u_1^{p^{k}}-u_1,\cdots u_n^{p^{k}}-u_n\right).\]
If this primitive form does not contain the first system
\[P_1=(p; u_1^{p}-u_1,\ldots u_n^{p}-u_n),\]
then \(p\) is not an inessential divisor of \(K(\alpha)\) at all, that is, the supplementary field of lowest order is the field \(K(1)\) of rational numbers. But if \(\mathfrak{E}(u_1,\ldots,u_n)\) is divisible by \(P_1\), then in the sequence \(P_1\), \(P_2\), \(\ldots\) we must eventually come to a system of divisors \(P_{\mathfrak{f}}\) that is no longer contained in the primitive form \(\mathfrak{E}(u_i)=|U_i^{(k)}|^{2}\). For if we choose \(\mu\) large enough that the power \(p^{\mu}\) is greater than the degree \(\frac{n(n-1)}{2}\) of the homogeneous form \(|U_i^{(k)}|\), then \NFolio{HN08}{296}the system of moduli \((u_1^{p^{\mu}}-u_1,\cdots u_n^{p^{\mu}}-u_n)\) does not reduce this to a form of lower degree at all, since all the exponents of the indeterminates \(u_i\) are smaller than \(p^{\mu}\). So the form \(|U_i^{(k)}|\), and hence \(\mathfrak{E}(u_i)\) as well, could contain the system of moduli
\[P_{\mu}=(p; u_1^{p^{\mu}}-u_1,\cdots u_n^{p^{\mu}}-u_n)\]
only if all its coefficients were divisible by \(p\), which contradicts the fact that \(\mathfrak{E}(u_1,\ldots u_n)\) is primitive. This form can therefore contain only a finite number of the systems of divisors \(P_1\), \(P_2\), \(\ldots\), and that number is certainly less than \(\mu\) if \(p^{\mu}\) denotes the lowest power of \(p\) greater than \(\frac{n(n-1)}{2}\).

Now let \(P_{\mathfrak{f}}\) be the first system of moduli in the sequence \Go{en-eq-1474-12}{(12)} that is not contained in \(\mathfrak{E}(u_i)\). If then
\[g(y)=y^{\mathfrak{f}}+b_1y^{\mathfrak{f}-1}+\cdots+b_{\mathfrak{f}}=0\]
is any equation of degree \(\mathfrak{f}\) whose left-hand side is irreducible modulo \(p\) as well, and \(\beta\) is one of its \(\mathfrak{f}\) roots, it is easy to see that the \(\mathfrak{f}\)th-order field so defined is a supplementary field of lowest degree for \(K(\alpha)\) with respect to \(p\).

First, we can always find a function \(g(y)\) of any prescribed degree \(\mathfrak{f}\) that is irreducible modulo \(p\), since every \((p^{\mathfrak{f}}-1)\)th root of unity that belongs to the exponent \((p^{\mathfrak{f}}-1)\) determines such a function. We also see at once that \(K(\beta)\) is indeed a supplementary field for \(K(\alpha)\) with respect to \(p\). For since \(g(y)\) is irreducible modulo \(p\), \(p\) is itself a prime within \(K(\beta)\) and its degree is \(\mathfrak{f}\). So for the field \(K(\beta)\) the prime \(p\) would be a common inessential divisor of all the equation discriminants of \(K(\alpha)\) if and only if \(\mathfrak{E}(u_1,\ldots u_n)\) contained the system of divisors \(P_{\mathfrak{f}}=(p; u_k^{p^{\mathfrak{f}}}-u_k)\), which contradicts the assumption made above.

Finally, if \(K(\gamma)\) is another field whose degree is less than \(\mathfrak{f}\), and \(\overline{\mathfrak{p}}\) is any prime divisor of \(p\) for this field, then its degree \(\overline{\mathfrak{f}}\) is at most the degree of \(K(\gamma)\) and so is less than \(\mathfrak{f}\). Thus \(\overline{\mathfrak{p}}\) is certainly a common inessential discriminant divisor of \(K(\alpha)\) for the domain \(K(\gamma)\), since the form \(\mathfrak{E}(u_i)\) contains the system of divisors \((p; u_i^{p^{\overline{\mathfrak{f}}}}-u_i)\) whose index \(\overline{\mathfrak{f}}\) is less than \(\mathfrak{f}\). So we have the theorem:

(13) If \(P_{\mathfrak{f}}=(p; u_i^{p^{\mathfrak{f}}}-u_i)\) is the system of divisors of lowest order that is \Sp{not} contained in the primitive form \(\mathfrak{E}(u_i)\), then the supplementary field \(K(\beta)\) of lowest degree for \(K(\alpha)\) with respect to \NFolio{HN08}{297}the prime \(p\) has degree \(\mathfrak{f}\), and any equation of degree \(\mathfrak{f}\) with integer coefficients whose left-hand side is irreducible modulo \(p\) defines such a field.

For the field \(K(\alpha)\) defined by the equation
\[\alpha^{3}-\alpha^{2}-2\alpha-8=0,\]
the prime \(2\) was a common inessential discriminant divisor.

Here the discriminant of the fundamental equation
\[\mathfrak{D}(w)=(w_1-w_2)^{2}(w_2-w_3)^{2}(w_3-w_1)^{2}=-503\cdot\mathfrak{E}(u_1,u_2,u_3),\]
apart from its numerical divisor, is the square of a homogeneous function of degree three. So our theorem shows that we can avoid the occurrence of the common inessential divisor \(2\) by choosing \(u_1\), \(u_2\), \(u_3\) as integers of a field \(K(\beta)\) defined by a quadratic equation that is irreducible modulo \(2\) as well. If we choose the particular equation
\[\beta^{2}+\beta+1=\frac{\beta^{3}-1}{\beta-1}=0,\]
we see that in this case \(\beta\) can be taken to be a third root of unity. So here the simplest supplementary field is a cyclotomic field. There is also the interesting general theorem that for every field \(K(\alpha)\) and with respect to any prime \(p\), we can always find a supplementary field of the greatest \Sp{algebraic} simplicity, namely one formed by roots of unity of prime degree. But I will not go into this any further here. (Cf. my paper ``Arithmetische Untersuchungen über die gemeinsamen außerwesentlichen Diskriminantenteiler einer Gattung. Crelle's Journal, vol. 113, p. 128--160.)

\selectlanguage{english}\frenchspacing
\UnitStart{B11}{CHAPTER 11}{Representation of the divisors}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~298--325}
\PaperTitle{\NFolio{HN08}{298}Chapter Eleven.\NL The Representation of Algebraic Divisors.}
\Head{\SecKey{B11-s1}\HeadMark{B11-h1481}{§ 1. The Decomposition of Real Primes into Their Prime Divisors}§ 1. The Decomposition of Real Primes into Their Prime Divisors.}
I now want to show how simple it is to decompose the real primes into their prime factors within the field \(K(\alpha)\), assuming at first that a number regular for the domain of \(p\) can be found in that field. For all primes that do not occur at all in the discriminant \(d(\alpha)\) of the defining equation, the number \(\alpha\) itself is regular, since \(d(\alpha)\) then certainly contains \(p\) to as low a power as possible. But even if \(p\) is a divisor of the discriminant \(d(\alpha)\), \(\alpha\) may still be regular, provided \(p\) occurs no more often in \(d(\alpha)\) than in the discriminant of the field. In the opposite case, however, one can always find within \(K(\alpha)\) another number \(\gamma\) that is regular for \(p\), unless \(p\) is a common inessential divisor of all the discriminants of the equations of \(K(\alpha)\). The considerations we are about to carry out will make it easy to see in the next section how to solve the same problem with the help of the fundamental equation even in this last case, and thus for every prime \(p\) without exception.

Let \(p\), then, be any real prime, let
\[p=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots\mathfrak{p}_h^{e_h}\tag{1}\]
be its decomposition within \(K(\alpha)\), and let \(f_i\) again denote the degree of \(\mathfrak{p}_i\) in general. I denote any one of these \(h\) prime factors by \(\mathfrak{p}\), and its order and its degree by \(e\) and \(f\). If \(\gamma\) is an algebraic integer regular for the domain of \(p\), the \(ef\) numbers belonging to \(\mathfrak{p}\) and conjugate to \(\gamma\),
\[\begin{array}{lll} \gamma_1, & \gamma_2, & \cdots\gamma_e \\ \gamma_1^{(p)}, & \gamma_2^{(p)}, & \cdots\gamma_e^{(p)} \\ \hdotsfor{3} \\ \gamma_1^{(p^{f-1})}, & \gamma_2^{(p^{f-1})}, & \ldots\gamma_e^{(p^{f-1})}, \end{array}\tag{2}\]
\NFolio{HN08}{299}have the following expansions for the domain of \(p\):
\[\EqKey{en-eq-1483-2a}\begin{array}{ll} \gamma_i & =\eta_0+\eta_1\pi_i+\eta_2\pi_i^{2}+\eta_3\pi_i^{3}+\cdots \\ \vdots & \hdotsfor{1} \\ \gamma_i^{(p^{f-1})} & =\eta_0^{p^{f-1}}+\eta_1^{p^{f-1}}\pi_i^{(p^{f-1})}+\eta_2^{p^{f-1}}\left(\pi_i^{(p^{f-1})}\right)^{2}+\cdots \end{array}\quad (i=1,2,\ldots e).\tag{2a}\]

The initial terms of all the conjugate numbers in the first, second, \(\ldots\), \(f\)th rows are the roots of unity
\[\eta_0, \eta_0^{p}, \ldots \eta_0^{p^{f-1}},\]
and by the hypothesis on \(\gamma\) they are distinct from one another and from the initial terms of all the conjugate numbers belonging to the other prime divisors; finally, the second coefficients \(\eta_1^{p^{k}}\) are all nonzero.

For each of these \(ef\) conjugate numbers \(\gamma_i^{(p^{k})}\) we then have the congruence modulo \(\mathfrak{p}\):
\[\gamma_i^{(p^{k})}\equiv\eta_0^{p^{k}}\quad \ModB{\mon{\mathfrak{p}}}.\]
So if we now form the product of the linear factors belonging to the prime divisor \(\mathfrak{p}\), we have, for a variable \(x\), the congruence
\[\EqKey{en-eq-1485-3}\prod_{i=1}^{e}\prod_{k=0}^{f-1}\left(x-\gamma_i^{(p^{k})}\right)\equiv\prod_{i=1}^{e}\prod_{k=0}^{f-1}\left(x-\eta_0^{p^{k}}\right)\equiv\mathfrak{F}(x)^{e} \ModB{\mon{\mathfrak{p}}},\tag{3}\]
where
\[\mathfrak{F}(x)=(x-\eta_0)(x-\eta_0^{p})\cdots\left(x-\eta_0^{p^{f-1}}\right)\tag{3a}\]
is a polynomial of degree \(f\) in \(x\) with rational \(p\)-adic coefficients. It is irreducible even modulo \(p\), because by hypothesis the initial term \(\eta_0\) belongs to the exponent \(f\) itself. Now the left-hand side of this congruence, being a symmetric function of the \(ef\) conjugate numbers \(\gamma_i^{(p^{k})}\) belonging to \(\mathfrak{p}\), is likewise a polynomial with rational \(p\)-adic coefficients. So congruence \Go{en-eq-1485-3}{(3)} can hold modulo \(\mathfrak{p}\) only if it also holds with the real prime \(p\) as modulus.

If we now generally denote by \(F_i(x)\) the product of all the \(e_if_i\) linear factors belonging to one of the \(h\) prime factors \(\mathfrak{p}_i\), and by \(\mathfrak{F}_i(x)\) the product
\[\left(x-\overset{(i)}{\eta}_0\right)\left(x-\overset{(i)}{\eta}_0^{p}\right)\cdots\left(x-\overset{(i)}{\eta}_0^{p^{f_i-1}}\right)\]
of the \(f_i\) linear factors belonging to the corresponding initial terms, we first get the following \(h\) congruences:
\[F_i(x)\equiv\mathfrak{F}_i(x)^{e_i}\quad \ModB{\mon{p}}\quad (i=1,2,\ldots h).\tag{4}\]
\NFolio{HN08}{300}Multiplying these \(h\) congruences finally gives the following important decomposition:
\[\EqKey{en-eq-1486-5}F(x)=F_1(x)F_2(x)\cdots F_h(x)\equiv\mathfrak{F}_1(x)^{e_1}\mathfrak{F}_2(x)^{e_2}\cdots\mathfrak{F}_h(x)^{e_h} \ModB{\mon{p}},\tag{5}\]
where \(F(x)\) is just the left-hand side of the irreducible equation of degree \(n\) satisfied by \(\gamma\) together with its \(n\) conjugates.

The \(h\) functions \(\mathfrak{F}_i(x)\) are irreducible not only for the domain of \(p\) but also modulo \(p\); that is, their zeroth approximate values \(\mathfrak{F}_i^{(0)}(x)\) are indecomposable modulo \(p\). They are also all incongruent to one another modulo \(p\), since otherwise \(\gamma\) would not be regular. Each of these \(h\) functions \(\mathfrak{F}_i(x)\) is uniquely associated with one of the \(h\) prime factors \(\mathfrak{p}_i\): its degree \(f_i\) equals the degree of \(\mathfrak{p}_i\), and the exponent \(e_i\) of the power of \(\mathfrak{F}_i(x)\) contained in \(F(x)\) equals the order of the associated prime divisor.

To bring out further the close connection between these functions and their associated prime factors, I make the following simple observation. Let \(\mathfrak{p}\) again be one of the \(h\) prime factors, and let
\[\mathfrak{F}(x)=(x-\eta_0)(x-\eta_0^{p})\cdots(x-\eta_0^{p^{f-1}})\]
be the associated function. If we first substitute for \(x\) any one of the \(ef\) numbers \(\gamma_i^{(p^{k})}\) belonging to \(\mathfrak{p}\), say \(\gamma_1\), we get
\[\mathfrak{F}(\gamma_1)=(\gamma_1-\eta_0)(\gamma_1-\eta_0^{p})\cdots(\gamma_1-\eta_0^{p^{f-1}})\equiv 0\quad \ModB{\mon{\mathfrak{p}}},\]
because the initial term \(\eta_0\) cancels in the one difference \(\gamma_1-\eta_0\). But in this difference
\[\gamma_1-\eta_0=\eta_1\pi_1+\cdots\]
the initial term \(\eta_1\) is nonzero by hypothesis, and the initial terms \(\eta_0-\eta_0^{p^{k}}\) of all the other differences \(\gamma_1-\eta_0^{p^{k}}\) do not contain \(\mathfrak{p}\) at all. Hence \(\mathfrak{F}(\gamma_1)\) is divisible by only the \Sp{first} power of \(\mathfrak{p}\); that is, we have the congruences
\[\EqKey{en-eq-1488-6}\mathfrak{F}(\gamma_1)\equiv 0 \ModB{\mon{\mathfrak{p}}},\quad \mathfrak{F}(\gamma_1)\gtrless 0 \ModB{\mon{\mathfrak{p}^{2}}}.\tag{6}\]
If, on the other hand, we substitute for \(x\) in \(\mathfrak{F}(x)\) a root \(\gamma_1'\) belonging to another prime divisor \(\mathfrak{p}'\), we get
\[\EqKey{en-eq-1488-6a}\mathfrak{F}(\gamma_1')\gtrless 0\quad \ModB{\mon{\mathfrak{p}'}};\tag{6a}\]
for otherwise the two functions \(\mathfrak{F}(x)\) and \(\mathfrak{F}'(x)\), belonging to \(\mathfrak{p}\) and \(\mathfrak{p}'\) and irreducible modulo \(p\), would have a common divisor modulo \(\mathfrak{p}'\), and hence also modulo \(p\), and so would be congruent for this modulus.

\NFolio{HN08}{301}The \(h\) \(p\)-adic algebraic integers
\[\EqKey{en-eq-1489-7}\mathfrak{F}_1(\gamma),\quad \mathfrak{F}_2(\gamma),\ldots\mathfrak{F}_h(\gamma)\tag{7}\]
thus have the property that, in general,
\[\overline{\pi}_i=\mathfrak{F}_i(\gamma)\tag{7a}\]
is divisible exactly once by the associated prime divisor \(\mathfrak{p}_i\) but contains none of the \((h-1)\) other prime divisors \(\mathfrak{p}_k\). These \(h\) numbers are therefore primes for the domains of \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_h\), respectively.

It follows that we have the decomposition of the real prime \(p\) into its prime factors entirely in hand as soon as we can find the irreducible functions \(\mathfrak{F}_i(x)\) occurring in congruence \Go{en-eq-1486-5}{(5)}. For they give us the order \(e_i\) and the degree \(f_i\) of each of these prime divisors, as well as an associated prime \(\overline{\pi}_i=\mathfrak{F}_i(\gamma)\). But to find those very factors \(\mathfrak{F}_i(x)\) we need the expansions of the conjugate numbers \(\gamma\) in integral or fractional powers of \(p\), and that in turn presupposes that we know the prime factors of \(p\).

Those \(h\) functions \Go{en-eq-1489-7}{(7)} do not lose their essential properties if we replace them by their zeroth approximate values modulo \(p\),
\[\EqKey{en-eq-1491-7b}\mathfrak{F}_1^{(0)}(x),\quad \mathfrak{F}_2^{(0)}(x),\ldots\mathfrak{F}_h^{(0)}(x).\tag{7b}\]
These are polynomials with ordinary integer coefficients, irreducible modulo \(p\), which we can find from the defining equation \(F(x)\) by a finite number of trials without knowing anything else beforehand. In fact, each function \(\mathfrak{F}_i(x)\) is related to its zeroth approximate value by an equation
\[\EqKey{en-eq-1491-8}\mathfrak{F}_i^{(0)}(x)=\mathfrak{F}_i(x)-p\overline{\mathfrak{F}}_i(x),\tag{8}\]
where \(\overline{\mathfrak{F}}_i(x)\) is a polynomial of degree less than \(f_i\) with integral \(p\)-adic coefficients. If we now replace the functions \(\mathfrak{F}_i(x)\) in congruence \Go{en-eq-1486-5}{(5)} by the congruent functions \(\mathfrak{F}_i^{(0)}(x)\), we get
\[F(x)\equiv\mathfrak{F}_1^{(0)}(x)^{e_1}\mathfrak{F}_2^{(0)}(x)^{e_2}\ldots\mathfrak{F}_h^{(0)}(x)^{e_h}\quad \ModB{\mon{p}},\tag{9}\]
and this congruence gives the decomposition of the function \(F(x)\) into its factors with integer coefficients that are irreducible modulo \(p\). By the theorem proved on p. 77, this decomposition is uniquely determined and can be found by a finite number of trials.

The approximate values \Go{en-eq-1491-7b}{(7b)} also have the first of the properties expressed in \Go{en-eq-1488-6}{(6)} and the property expressed in \Go{en-eq-1488-6a}{(6a)}. For if in equation \Go{en-eq-1491-8}{(8)} we substitute \NFolio{HN08}{302}for \(x\) first a number \(\gamma_i\) belonging to \(\mathfrak{p}_i\) and then a number \(\gamma_k\) associated with another prime divisor \(\mathfrak{p}_k\), and consider the equation first modulo \(\mathfrak{p}_i\) and then modulo \(\mathfrak{p}_k\), the following two congruences follow from \Go{en-eq-1488-6}{(6)} and \Go{en-eq-1488-6a}{(6a)}:
\[\begin{aligned} \mathfrak{F}_i^{(0)}(\gamma_i)&\equiv\mathfrak{F}_i(\gamma_i)\equiv 0 \ModB{\mon{\mathfrak{p}_i}} \\ \mathfrak{F}_i^{(0)}(\gamma_k)&\equiv\mathfrak{F}_i(\gamma_k)\gtrless 0 \ModB{\mon{\mathfrak{p}_k}}. \end{aligned}\tag{10}\]
If, further, \(\mathfrak{p}_i\) is a prime divisor of \(p\) whose order \(e_i\) is greater than one, the second congruence in \Go{en-eq-1488-6}{(6)} for \(\mathfrak{F}_i(x)\) also holds for the approximate value \(\mathfrak{F}_i^{(0)}(x)\). For in that case \(p\) is divisible by at least the power \(\mathfrak{p}_i^{2}\), so substituting \(x=\gamma_i\) in that congruence \Go{en-eq-1491-8}{(8)} gives, with \(\mathfrak{p}_i^{2}\) as modulus, the relation
\[\mathfrak{F}_i^{(0)}(\gamma_i)\equiv\mathfrak{F}_i(\gamma_i)\gtrless 0 \mon{\mathfrak{p}_i^{2}}.\tag{10a}\]
In this case the zeroth approximate value \(\mathfrak{F}_i^{(0)}(x)\) also has the property that the ordinary algebraic number
\[\pi_i^{(0)}=\mathfrak{F}_i^{(0)}(\gamma)\]
is divisible once and only once by the associated prime divisor \(\mathfrak{p}_i\), but not at all by the other prime divisors \(\mathfrak{p}_k\).

Only when \(p\) contains the prime divisor \(\mathfrak{p}_i\) once could the number \(\mathfrak{F}_i^{(0)}(\gamma)\) be divisible by \(\mathfrak{p}_i^{2}\) while \(\mathfrak{F}_i(\gamma)\) contains only the first power of \(\mathfrak{p}_i\); for in that case \(\mathfrak{F}_i(\gamma)\) and \(\mathfrak{F}_i^{(0)}(\gamma)\) are congruent by \Go{en-eq-1491-8}{(8)} not modulo \(\mathfrak{p}_i^{2}\) but only modulo \(\mathfrak{p}_i\). Whether or not this exceptional case happens to occur is clear as soon as we take the norm of \(\mathfrak{F}_i^{(0)}(\gamma)\). For since this number contains no prime divisor of \(p\) other than \(\mathfrak{p}_i\), \(n(\mathfrak{F}_i^{(0)}(\gamma))\) is divisible by exactly \(n(\mathfrak{p}_i)=p^{f_i}\) if and only if \(\mathfrak{F}_i^{(0)}(\gamma)\) is divisible by exactly \(\mathfrak{p}_i\), whereas otherwise that norm would contain at least the power \(n(\mathfrak{p}_i^{2})=p^{2f_i}\), in which the exponent \(f_i\) equals the degree of \(\mathfrak{F}_i^{(0)}(x)\). Now if taking the norm shows that \(\mathfrak{F}_i^{(0)}(\gamma)\) is divisible by \(\mathfrak{p}_i^{2}\), then certainly
\[\pi_i^{(0)}=p+\mathfrak{F}_i^{(0)}(\gamma)\]
is an ordinary algebraic integer of \(K(\alpha)\) divisible by \(\mathfrak{p}_i\) only once and containing no other divisor \(\mathfrak{p}_k\). For then we have
\[\begin{aligned} \pi_i^{(0)}&\equiv\mathfrak{F}_i^{(0)}(\gamma)\equiv 0\quad \mon{\mathfrak{p}_i} \\ \pi_i^{(0)}&\equiv\mathfrak{F}_i^{(0)}(\gamma)\gtrless 0\quad \mon{\mathfrak{p}_k}, \end{aligned}\tag{10b}\]
\NFolio{HN08}{303}and finally \(\pi_i^{(0)}\) is not divisible by \(\mathfrak{p}_i^{2}\), since by hypothesis \(\mathfrak{F}_i^{(0)}(\gamma)\) contains that divisor twice, whereas it occurs only once in \(p\).

The argument we have just gone through gives us a way to represent each of the \(h\) prime divisors \(\mathfrak{p}_i\) of \(p\) all by itself, namely as the greatest common divisor of two integers. For if \(\mathfrak{F}_i^{(0)}(x)\) is again the irreducible function belonging to \(\mathfrak{p}_i\), then in every case we have the equation
\[\mathfrak{p}_i=\left(p, \mathfrak{F}_i^{(0)}(\gamma)\right);\tag{11}\]
that is, \(\mathfrak{p}_i\) is the greatest common divisor of the prime \(p\) belonging to \(\mathfrak{p}_i\) and the algebraic integer \(\mathfrak{F}_i^{(0)}(\gamma)\). Indeed, first of all, a prime divisor \(\mathfrak{q}\) not belonging to \(p\) is not a common divisor of these two numbers, since it is not contained in \(p\); nor is a prime divisor \(\mathfrak{p}_k\) belonging to \(p\) but different from \(\mathfrak{p}_i\) a divisor of both numbers, for it is not contained in \(\mathfrak{F}_i^{(0)}(\gamma)\). Finally, \(\mathfrak{p}_i\) is certainly contained once in both numbers, but not twice. For if \(\mathfrak{p}_i\) occurs twice in \(p\), then by the proof above \(\mathfrak{F}_i^{(0)}(\gamma)\) is divisible by exactly the first power of \(\mathfrak{p}_i\); in the other case \(\mathfrak{p}_i\) itself certainly occurs only once in \(p\). We can therefore state the following important theorem:

Let \(\gamma\) be a number regular for the domain of \(p\), and let
\[F(x)=0\]
be the equation it satisfies. If
\[F(x)\equiv\mathfrak{F}_1^{(0)}(x)^{e_1}\mathfrak{F}_2^{(0)}(x)^{e_2}\cdots\mathfrak{F}_h^{(0)}(x)^{e_h}\quad \ModB{\mon{p}}\tag{12}\]
is the decomposition of the function \(F(x)\) into its irreducible factors modulo \(p\), then
\[p=\left(p, \mathfrak{F}_1^{(0)}(\gamma)\right)^{e_1}\left(p, \mathfrak{F}_2^{(0)}(\gamma)\right)^{e_2}\cdots\left(p, \mathfrak{F}_h^{(0)}(\gamma)\right)^{e_h}\tag{12a}\]
is the decomposition of this prime into its prime factors. In general, the prime divisor associated with \(\mathfrak{F}_i^{(0)}(x)\),
\[\EqKey{en-eq-1495-12b}\mathfrak{p}_i=\left(p, \mathfrak{F}_i^{(0)}(\gamma)\right),\tag{12b}\]
has degree \(f_i\) and order \(e_i\) if the irreducible function \(\mathfrak{F}_i^{(0)}(x)\) has degree \(f_i\) and, modulo \(p\), is a divisor of \(F(x)\) of multiplicity \(e_i\).

\noindent This theorem makes the decomposition of those real primes that, for example, do not divide the discriminant of the defining equation \NFolio{HN08}{304}quite wonderfully simple. I show this using the equation considered earlier:
\[\EqKey{en-eq-1496-13}F(x)=x^{3}-x^{2}-2x-8=0.\tag{13}\]
The method just explained can be used here to decompose all primes \(p\) except the number \(2\), since it alone is an inessential divisor of the discriminant \(-4\cdot 503\) of the equation. All we need for this is to decompose the function \(F(x)\) into its factors with integer coefficients that are irreducible modulo \(p\). Now this function splits at all modulo \(p\) if and only if it has at least one linear factor with integer coefficients, so for each prime \(p\) we need only check whether \(F(i)\) is divisible by \(p\) for \(i=0,\penalty300  \pm 1,\penalty300  \pm 2,\penalty300  \cdots,\penalty300  \pm\frac{p-1}{2}\). A simple calculation shows, for example, that the function is indecomposable modulo \(3\), \(7\), \(11\), \(13\), \(23\), while for the primes \(5\), \(17\), \(19\) we have the following decompositions into irreducible factors:
\[\begin{aligned} x^{3}-x^{2}-2x-8&\equiv(x-1)(x^{2}-2)&&\ModB{\mon{5}} \\ &\equiv(x-7)(x^{2}+6x+6)&&\ModB{\mon{17}} \\ &\equiv(x+3)(x^{2}-4x+10)&&\ModB{\mon{19}}. \end{aligned}\tag{14}\]
In the field \(K(\alpha)\) belonging to equation \Go{en-eq-1496-13}{(13)}, \(3\), \(7\), \(11\), \(13\), \(23\) are thus themselves primes; by contrast, \(5\), \(17\), and \(19\) each split into one prime factor of the first degree and one of the second, as follows:
\[\begin{aligned} 5&=(5, \alpha-1)(5, \alpha^{2}-2) \\ 17&=(17, \alpha-7)(17, \alpha^{2}+6\alpha+6) \\ 19&=(19, \alpha+3)(19, \alpha^{2}-4\alpha+10). \end{aligned}\tag{14a}\]
The decompositions of the other primes in the first hundred are just as easy to find this way. Finally, since the prime \(503\) occurs only once in the discriminant of \(F(x)\), it follows easily from the remarks at the bottom of p. 231 that with modulus \(503\) the following decomposition of \(F(x)\) must hold:
\[F(x)\equiv(x-a)^{2}(x-b)\quad \ModB{\mon{503}}.\]
The first linear factor \(x-a\) is found as the greatest common divisor of \(F(x)\) and \(F'(x)\) modulo \(503\):
\[(x^{3}-x^{2}-2x-8, 3x^{2}-2x-2)=x+\frac{37}{7}.\]
Substituting the value \(a=-\frac{37}{7}\) and comparing coefficients readily gives \(b=\frac{81}{7}\); thus we have
\[x^{3}-x^{2}-2x-8\equiv(x+\frac{37}{7})^{2}(x-\frac{81}{7})\quad \ModB{\mon{503}},\tag{14b}\]
and from this we get the decomposition of \(503\) into prime factors:
\[503=(503, \alpha+\frac{37}{7})^{2}(503, \alpha-\frac{81}{7}).\tag{14c}\]

\NFolio{HN08}{305}\Head{\SecKey{B11-s2}\HeadMark{B11-h1497}{§ 2. The Decomposition of the Fundamental Equation with a Real Prime as Modulus}§ 2. The Decomposition of the Fundamental Equation with a Real Prime as Modulus.}
The example in the previous section shows that for almost all real primes the decomposition into their prime divisors within a field \(K(\alpha)\) can be carried out very simply. If, on the other hand, the prime \(p\) in question is a common inessential divisor of the discriminant of \(K(\alpha)\), the method just explained is not enough, for in this case no defining equation can be found that does not contain \(p\) as an inessential divisor. I will therefore give a procedure that solves the fundamental problem of decomposing any prime into its prime divisors within any field, completely and without exception. It rests on the fact proved at the bottom of p. 270 that the discriminant \(D(u_1,\ldots,u_n)\) of the fundamental equation, \Sp{for indeterminate} \(u_i\), is divisible only by the discriminant of the field, and therefore contains no inessential divisors. It follows that the fundamental form
\[\EqKey{en-eq-1498-1}w=u_1\xi^{(1)}+u_2\xi^{(2)}+\cdots+u_n\xi^{(n)},\tag{1}\]
for \Sp{indeterminate} \(u_1\), \(u_2\), \(\ldots\) \(u_n\), will have the character of a regular number with respect to \Sp{every} real prime. So if we decompose the left-hand side of the fundamental equation satisfied by the form \(w\) together with its \(n\) conjugates into its irreducible factors modulo \(p\), with the \(u_i\) left indeterminate, we may expect these factors always to give us the prime factors of \(p\) in the same way as in the preceding section, where the irreducible factors \(\mathfrak{F}_i^{(0)}(x)\) came from decomposing the left-hand side of the equation for the number \(\gamma\), regular modulo \(p\). This is indeed the case, and the proof proceeds just as in the place cited. I therefore need to bring out only what is essentially new.

Let \Go{en-eq-1498-1}{(1)} be the fundamental form of the field \(K(\alpha)\), and let
\[\EqKey{en-eq-1499-2}p=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots\mathfrak{p}_h^{e_h}\tag{2}\]
be the decomposition within this field of the real prime we are examining. Let \(\mathfrak{p}\) now denote one of these \(h\) prime factors, and let \(e\) and \(f\) be its order and its degree. Then, as in \Go{en-eq-1499-2}{(2)} on p. 298, I denote by
\[\EqKey{en-eq-1499-3}\begin{array}{lll} w_1, & w_2, & \ldots w_e \\ w_1^{(p)}, & w_2^{(p)}, & \ldots w_e^{(p)} \\ \vdots & & \\ w_1^{(p^{f-1})}, & w_2^{(p^{f-1})}, & \ldots w_e^{(p^{f-1})} \end{array}\tag{3}\]
\NFolio{HN08}{306}the \(ef\) conjugate fundamental forms belonging to \(\mathfrak{p}\). If we think of these as expanded for the domain of \(\mathfrak{p}\) in powers of an associated prime \(\pi\), we get, as in \Go{en-eq-1483-2a}{(2a)} on p. 299, the following series:
\[\EqKey{en-eq-1499-3a}\begin{gathered} \begin{array}{lllll} w_i & =U_0 & +U_1\pi_i & +U_2\pi_i^{2} & +\cdots \\ w_i^{(p)} & =U_0^{(p)} & +U_1^{(p)}\pi_i^{(p)} & +U_2^{(p)}\left(\pi_i^{(p)}\right)^{2} & +\cdots \\ \vdots & & & & \\ w_i^{(p^{f-1})} & =U_0^{(p^{f-1})} & +U_1^{(p^{f-1})}\pi_i^{(p^{f-1})} & +U_2^{(p^{f-1})}\left(\pi_i^{(p^{f-1})}\right)^{2} & +\cdots, \end{array} \\ (i=1,2,\ldots e) \end{gathered},\tag{3a}\]
where \(U_0\), \(U_1\), \(\ldots\), \(U_0^{(p)}\), \(U_1^{(p)}\), \(\ldots\) denote linear forms in the indeterminates \(u_1\), \(u_2\), \(\ldots\) \(u_n\) whose coefficients are conjugate numbers of the coefficient field \(K(\eta)\).

Each of these \(ef\) expansions is now congruent, with \(\mathfrak{p}\) as modulus, to its respective initial term
\[U_0, U_0^{(p)}, \ldots U_0^{(p^{f-1})},\]
and the \(e\) forms in any one row of \Go{en-eq-1499-3}{(3)} have the same initial term. It follows that for the left-hand side of the fundamental equation belonging to \(\mathfrak{p}\), that is, for the product of the \(ef\) linear factors \(\overline{w}-w_i^{(p^{k})}\), the following congruence holds modulo \(\mathfrak{p}\) for a variable \(\overline{w}\) and indeterminate \(u_i\):
\[\EqKey{en-eq-1500-3b}\prod_{i,k}\left(\overline{w}-w_i^{(p^{k})}\right)\equiv\mathfrak{F}(\overline{w})^{e}\quad \ModB{\mon{\mathfrak{p}}},\tag{3b}\]
where again, as in \Go{en-eq-1499-3a}{(3a)} on p. 299,
\[\EqKey{en-eq-1500-4}\mathfrak{F}(\overline{w})=(\overline{w}-U_0)(\overline{w}-U_0^{(p)})\cdots\left(\overline{w}-U_0^{(p^{f-1})}\right)\tag{4}\]
denotes the product of the linear factors belonging to the initial terms.

On each side of congruence \Go{en-eq-1500-3b}{(3b)} modulo \(\mathfrak{p}\) stands a polynomial in the \((n+1)\) variables \(\overline{w}\), \(u_1\), \(\ldots\) \(u_n\) with \Sp{rational} \(p\)-adic coefficients, so the congruence must also hold modulo \(p\) itself. Moreover, the function \(\mathfrak{F}(\overline{w},u_i)\) on the right is irreducible modulo \(p\) for indeterminate \(u_i\), since under all integral specializations \(u_i=a_i\) it becomes the corresponding functions \(\mathfrak{F}(\overline{w})\) of degree \(f\) in \Go{en-eq-1499-3a}{(3a)} on p. 299, which all the numbers of the field \(K(\alpha)\) satisfy when considered modulo \(\mathfrak{p}\). Thus if \(\mathfrak{F}(\overline{w},u_i)\) were to split for indeterminate \(u_i\), the same would have to hold for every function \(\mathfrak{F}(x)\) belonging to a number of the field \(K(\alpha)\), yet \NFolio{HN08}{307}there are integers that belong to the exponent \(f\) itself and hence, when considered modulo \(\mathfrak{p}\), satisfy irreducible congruences of degree \(f\).

Now imagine forming the corresponding fundamental equations \(F_i(\overline{w})=0\) for all \(h\) prime factors \(\mathfrak{p}_i\) and then writing their left-hand sides modulo \(p\) in the form \(\mathfrak{F}_i(\overline{w},u_k)^{e_i}\) as in \Go{en-eq-1500-3b}{(3b)}. These are all incongruent modulo \(p\), for otherwise the same functions would have to be congruent for every integral specialization of the \(u_i\) as well. Finally, for the left-hand side of the full fundamental equation we get the following decomposition into \(p\)-adic factors irreducible modulo \(p\):
\[F(\overline{w},u_k)\equiv\mathfrak{F}_1(\overline{w},u_k)^{e_1}\mathfrak{F}_2(\overline{w},u_k)^{e_2}\ldots\mathfrak{F}_h(\overline{w},u_k)^{e_h}\quad \ModB{\mon{p}},\tag{5}\]
corresponding to the decomposition of the prime \(p\)
\[p=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_h^{e_h}\tag{5a}\]
into its prime factors.

It is now clear at once that the function
\[\mathfrak{F}(\overline{w},u_k)=(\overline{w}-U_0)\left(\overline{w}-U_0^{(p)}\right)\cdots\left(\overline{w}-U_0^{(p^{f-1})}\right)\]
belonging to a prime divisor \(\mathfrak{p}\), for indeterminate \(u_k\), becomes divisible by \(\mathfrak{p}\) once and only once when \(\overline{w}\) is set equal to the fundamental form \(w\) in \Go{en-eq-1498-1}{(1)}, but contains no other prime divisor \(\mathfrak{p}'\). For if in \Go{en-eq-1500-4}{(4)} we replace \(\overline{w}\) by one of the \(ef\) expansions belonging to \(\mathfrak{p}\), say by \(w_i\) in \Go{en-eq-1499-3a}{(3a)}, we see, just as in the middle of p. 300, that \(\mathfrak{F}(w_i,u_k)\) becomes divisible by \(\mathfrak{p}\) exactly once, because the initial term cancels only in the one linear factor \(w_i-U_0\), while the coefficient \(U_1\) of \(\pi_i\) is nonzero. If, on the other hand, for \(\overline{w}\) in \Go{en-eq-1500-4}{(4)} we substitute an expansion \(w'\) belonging to another prime divisor \(\mathfrak{p}'\), then in the product
\[\mathfrak{F}(w',u_k)=(w'-U_0)\left(w'-U_0^{(p)}\right)\cdots\left(w'-U_0^{(p^{f-1})}\right)\]
not a single factor is divisible by \(\mathfrak{p}'\) for indeterminate \(u_i\). For otherwise \(\mathfrak{F}(\overline{w},u_k)\) and the function \(\mathfrak{F}'(\overline{w},u_k)\) belonging to \(\mathfrak{p}'\) would, for indeterminate \(u_i\), have a common rational divisor modulo \(p\) that could be found by the Euclidean algorithm. They would therefore be either decomposable or identical modulo \(p\). Here too, then, the \(h\) \(p\)-adic algebraic forms
\[\overline{\pi}_i=\mathfrak{F}_i(w,u_k)\tag{6}\]
are prime functions for the domain of the corresponding divisor \(\mathfrak{p}_i\), and they are not divisible by any of the other \(h-1\) prime divisors.

\NFolio{HN08}{308}The zeroth approximate values \(\mathfrak{F}_i^{(0)}(\overline{w},u_k)\) of those functions \(\mathfrak{F}_i(\overline{w},u_k)\) have essentially the same properties. They are thus polynomials in \(\overline{w}\), \(u_1\), \(\ldots\) \(u_n\) with numerical coefficients from the list \(0\), \(1\), \(\ldots\) \(p-1\), and they come directly from the uniquely determined decomposition of the fundamental equation
\[F(\overline{w},u_k)\equiv\mathfrak{F}_1^{(0)}(\overline{w},u_k)^{e_1}\cdots\mathfrak{F}_h^{(0)}(\overline{w},u_k)^{e_h}\quad \ModB{\mon{p}}\tag{7}\]
into its factors with integer coefficients that are irreducible modulo \(p\). For a \(p\)-adic function \(\mathfrak{F}_i(\overline{w},u_k)\) and its zeroth approximate value are related by the equation
\[\EqKey{en-eq-1504-8}\mathfrak{F}_i^{(0)}(\overline{w},u_k)=\mathfrak{F}_i(\overline{w},u_k)-p\overline{\mathfrak{F}}_i(\overline{w},u_k),\tag{8}\]
so it follows, just as in \Go{en-eq-1504-8}{(8)} on p. 301, that \(\mathfrak{F}_i^{(0)}(w,u_k)\), for indeterminate \(u_k\), is also divisible by the associated divisor \(\mathfrak{p}_i\) but by no other divisor of \(p\). If, further, \(\mathfrak{p}_i\) is a ramification divisor, so that \(e_i>1\), then \(\mathfrak{F}_i^{(0)}(w,u_k)\) is certainly not divisible by \(\mathfrak{p}_i^{2}\), and so \(\overline{\pi}_i=\mathfrak{F}_i^{(0)}(w,u_k)\) is likewise a prime for the domain of \(\mathfrak{p}_i\). If, on the other hand, \(e_i=1\), then here too \(\mathfrak{F}_i^{(0)}(w,u_k)\) can happen to contain a higher power of \(\mathfrak{p}_i\). In either case we again have
\[\mathfrak{p}_i=\left(p, \mathfrak{F}_i^{(0)}(w,u_k)\right)\quad (i=1,2,\ldots h).\tag{9}\]
This gives us the following quite general procedure for finding directly all the prime factors of any field \(K(\alpha)\):

Let \(w=u_1\xi^{(1)}+\cdots+u_n\xi^{(n)}\) be a fundamental form for the field \(K(\alpha)\), and let
\[F(\overline{w},u_k)=0\tag{10}\]
be the corresponding fundamental equation. To decompose any real prime \(p\) into its prime factors within \(K(\alpha)\), decompose \(F(\overline{w},u_k)\), with the \(u_k\) left indeterminate, into its irreducible factors modulo \(p\), which can always be done by a finite number of trials. The resulting congruence
\[\EqKey{en-eq-1505-10a}F(\overline{w},u_k)\equiv\mathfrak{F}_1^{(0)}(\overline{w},u_k)^{e_1}\cdots\mathfrak{F}_h^{(0)}(\overline{w},u_k)^{e_h}\quad \ModB{\mon{p}}\tag{10a}\]
then corresponds to the following decomposition of \(p\) into its prime factors:
\[\EqKey{en-eq-1505-10b}p=\left(p, \mathfrak{F}_1^{(0)}(w,u_k)\right)^{e_1}\cdots\left(p, \mathfrak{F}_h^{(0)}(w,u_k)\right)^{e_h}.\tag{10b}\]
Further, if \(f_i\) is the degree of the irreducible function \(\mathfrak{F}_i^{(0)}(\overline{w},u_k)\), \NFolio{HN08}{309}the corresponding prime divisor \(\mathfrak{p}_i\) also has degree \(f_i\), and its order is the \(e_i\) given by \Go{en-eq-1505-10a}{(10a)}.

\noindent Thus to represent all prime divisors \(\mathfrak{p}\) completely, one need only find a fundamental system for \(K(\alpha)\) and form the corresponding fundamental equation. Decomposing its left-hand side with each real prime as modulus then gives all prime divisors without exception, and in each case gives their degree and order.

I want to use this important result to settle the decomposition, still outstanding, of the prime \(2\) within the cubic field \(K(\alpha)\) defined by the equation
\[\EqKey{en-eq-1507-11}F(\alpha)=\alpha^{3}-\alpha^{2}-2\alpha-8=0.\tag{11}\]
For this field, as we saw, \(2\) was the only common inessential divisor of the discriminant. The numbers \((1,\alpha,\alpha^{2})\) do not form an absolute fundamental system here, because their discriminant \(d(\alpha)=-2^{2}\cdot 503\) still contains the inessential divisor \(2\), though only to the second power. But if we write equation \Go{en-eq-1507-11}{(11)} in the form
\[\frac{\alpha^{2}-\alpha-2}{2}=\frac{4}{\alpha}\tag{12}\]
and denote these two equal numbers of \(K(\alpha)\) by \(\beta\), we readily see that \(\beta=\frac{4}{\alpha}\) is an integer, since substituting \(\alpha=\frac{4}{\beta}\) in \Go{en-eq-1507-11}{(11)} shows that \(\beta\) satisfies the equation with integer coefficients
\[G(\beta)=\beta^{3}+\beta^{2}+2\beta-8=0.\]
The three numbers \(1\), \(\alpha\), and \(\beta=\frac{\alpha^{2}-\alpha-2}{2}\) now form an absolute fundamental system for \(K(\alpha)\), since we plainly have the determinant equation
\[|1,\alpha_i,\beta_i|^{2}=\left|1,\alpha_i,\frac{\alpha_i^{2}-\alpha_i-2}{2}\right|^{2}=\frac{1}{2^{2}}|1,\alpha_i,\alpha_i^{2}|^{2}=-503;\tag{13}\]
thus that integral system has the smallest possible discriminant.

If we now decompose the left-hand side of the fundamental equation \(F(w)=0\), which the fundamental form
\[\EqKey{en-eq-1508-14}w=u_0+u_1\alpha+u_2\beta\tag{14}\]
belonging to \((1,\alpha,\beta)\) satisfies along with its conjugates, into its irreducible linear factors modulo \(2\), with the \(u_i\) left indeterminate, these factors give us, by \Go{en-eq-1505-10a}{(10a)}, the prime factors of the prime \(2\) that we are looking for.

The considerations on p. 274 had already shown that the real prime \(2\) has three distinct prime divisors of the first \NFolio{HN08}{310}degree, so that all three roots of equation \Go{en-eq-1507-11}{(11)} are equal, for the domain of \(2\), to rational dyadic numbers. A simple discussion of this equation now shows that the three conjugate roots \(\alpha_1\), \(\alpha_2\), \(\alpha_3\) are congruent modulo \(4\) to \(0\), \(2\), \(3\), respectively, and it follows that the corresponding conjugates \(\beta_1\), \(\beta_2\), \(\beta_3\) of
\[\beta=\frac{\alpha^{2}-\alpha-2}{2}\]
are congruent modulo \(2\) to \(1\), \(0\), \(0\), respectively. Hence the three conjugate fundamental forms \(w_i=u_0+u_1\alpha_i+u_2\beta_i\) for \(i=1,2,3\) are congruent modulo \(2\), respectively, to
\[u_0+0\cdot u_1+u_2,\quad u_0+0\cdot u_1+0\cdot u_2,\quad u_0+u_1+0\cdot u_2.\tag{15}\]
It follows that the left-hand side of the fundamental equation \(F(\overline{w},u_i)\) splits modulo \(2\), for indeterminate \(u_i\), into three rational linear factors:
\[\EqKey{en-eq-1509-16}F(\overline{w},u_i)\equiv(\overline{w}-(u_0+u_2))(\overline{w}-u_0)(\overline{w}-(u_0+u_1))\quad \ModB{\mon{2}}.\tag{16}\]
If, then, in \Go{en-eq-1509-16}{(16)} we substitute the fundamental form \Go{en-eq-1508-14}{(14)} for the variable \(\overline{w}\), we get from \Go{en-eq-1505-10b}{(10b)} the following decomposition of \(2\):
\[2=(2, u_1\alpha+u_2(\beta-1))(2, u_1\alpha+u_2\beta)(2, u_1(\alpha-1)+u_2\beta).\tag{17}\]
Each of the three prime divisors of \(2\) is thus represented here as the greatest common divisor of \(2\) and a linear form with two algebraic coefficients. We can also write these prime divisors in the following form, leaving out the indeterminates:
\[\begin{aligned} \mathfrak{p}_1&=(2,\alpha,\beta-1)&&=\left(2,\alpha,\frac{\alpha^{2}-\alpha}{2}\right) \\ \mathfrak{p}_2&=(2,\alpha,\beta)&&=\left(2,\alpha,\frac{\alpha^{2}-\alpha-2}{2}\right) \\ \mathfrak{p}_3&=(2,\alpha-1,\beta)&&=\left(2,\alpha-1,\frac{\alpha^{2}-\alpha-2}{2}\right), \end{aligned}\tag{17a}\]
for we see at once that the greatest common divisor of, for example, the three numbers \((2,\alpha,\beta-1)\) must equal that of the number \(2\) and the form \(u\alpha+v(\beta-1)\), since both contain every prime divisor equally often. (Cf. also the remarks in the middle of p. 312.)

\Head{\SecKey{B11-s3}\HeadMark{B11-h1510}{§ 3. The Representation of Divisors by Algebraic Forms}§ 3. The Representation of Divisors by Algebraic Forms.}
The two preceding sections showed how simply one can represent every prime divisor of any field in closed form, even if it is a ramification divisor or a common inessential divisor of the discriminant of the field. I want to use these results to give, in much the same simple way, an actual representation of every composite integral \NFolio{HN08}{311}or fractional divisor. Strictly speaking, we no more need to represent the divisors explicitly for the theory presented here than in Riemann's theory of algebraic functions of one variable, since here too all we need is to be able to expand the numbers for the domain of a prime divisor. But the results we are about to derive are so interesting and come so particularly easily here that I will briefly set them out after all.

A simple way to represent divisors is to define them as greatest common divisors of algebraic numbers of the field. For if \(\zeta^{(1)}\), \(\zeta^{(2)}\), \(\ldots\) \(\zeta^{(\mu)}\) are any number of integers or fractions of \(K(\alpha)\), their greatest common divisor
\[\EqKey{en-eq-1512-1}\mathfrak{D}=(\zeta^{(1)},\zeta^{(2)},\ldots\zeta^{(\mu)})\tag{1}\]
is the algebraic divisor that contains each prime divisor \(\mathfrak{p}\) the least number of times it occurs among the \(\mu\) numbers \(\zeta^{(i)}\). Thus if \(\mathfrak{p}^{r}\) is the power of \(\mathfrak{p}\) contained in \(\mathfrak{D}\), all these \(\mu\) numbers are divisible by \(\mathfrak{p}^{r}\), and at least one of them contains no higher power of \(\mathfrak{p}\).

If
\[\mathfrak{E}=(\vartheta^{(1)},\vartheta^{(2)},\ldots\vartheta^{(\nu)})\tag{2}\]
is any other divisor represented in the same way, the product of the two divisors has the following representation:
\[\EqKey{en-eq-1513-3}\mathfrak{D}\mathfrak{E}=(\zeta^{(1)}\vartheta^{(1)},\ldots\zeta^{(i)}\vartheta^{(k)},\ldots)\quad \begin{pmatrix} i=1,2,\cdots\mu \\ k=1,2,\cdots\nu \end{pmatrix}.\tag{3}\]
That is, this product too can be represented simply as a greatest common divisor of algebraic numbers. For if \(\mathfrak{p}\) is again any prime divisor occurring \(d\) times in \(\mathfrak{D}\), \(e\) times in \(\mathfrak{E}\), and hence \((d+e)\) times in \(\mathfrak{D}\mathfrak{E}\), and if \(\zeta^{(i)}\) and \(\vartheta^{(k)}\) are two numbers of the two divisors divisible by exactly \(\mathfrak{p}^{d}\) and \(\mathfrak{p}^{e}\), respectively, it follows that the divisor on the right in \Go{en-eq-1513-3}{(3)} is divisible by exactly \(\mathfrak{p}^{d+e}\). This certainly holds for the one product \(\zeta^{(i)}\vartheta^{(k)}\), whereas all the others contain at least this power of \(\mathfrak{p}\). Thus the divisor on the right does indeed contain this prime divisor \(\mathfrak{p}\), and so every other prime divisor as well, exactly as often as the product \(\mathfrak{D}\mathfrak{E}\). This proves the equation above in full.

In many cases we do not need all those \(\mu\nu\) products \(\zeta^{(i)}\vartheta^{(k)}\) to represent the product of divisors \(\mathfrak{D}\mathfrak{E}\): many of them can simply be left out. In particular, it is easy to see that any \(r\)th power of the divisor \(\mathfrak{D}\) is determined already by the simple equation: \NFolio{HN08}{312}\[\mathfrak{D}^{r}=\left(\zeta^{(1)^{r}},\zeta^{(2)^{r}},\ldots\zeta^{(\mu)^{r}}\right).\tag{4}\]
For if \(\mathfrak{p}^{d}\) is again the power of an arbitrary prime divisor \(\mathfrak{p}\) contained in \(\mathfrak{D}\), and if \(\zeta^{(i)}\) is divisible by exactly \(\mathfrak{p}^{d}\), then both \(\mathfrak{D}^{r}\) and \(\zeta^{(i)^{r}}\) are divisible by exactly \(\mathfrak{p}^{rd}\), while all the other powers \(\zeta^{(k)^{r}}\) contain at least the same power of \(\mathfrak{p}\).

The question now is whether, conversely, every divisor \(\mathfrak{D}\) can be represented in the form \Go{en-eq-1512-1}{(1)} as the greatest common divisor of suitably chosen algebraic numbers. This is indeed the case, and theorem \Go{en-eq-1529-1a}{(1a)}, proved on p. 243, already gives us a way to solve this problem for any divisor \(\mathfrak{D}\), though not in the simplest way. For if \((\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) is a fundamental system for the multiples of this divisor, or for the associated ideal \(\mathfrak{J}(\mathfrak{D})\), the theorem tells us that we have simply
\[\EqKey{en-eq-1515-5}\mathfrak{D}=(\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)});\tag{5}\]
that is, the divisor is the greatest common divisor of the \(n\) integers or fractions \(\xi^{(i)}\). Indeed, \(\mathfrak{D}\) is \Sp{a} common divisor of these \(n\) numbers, because each is a multiple of \(\mathfrak{D}\), but by that very theorem \(\mathfrak{D}\) is also their \Sp{greatest} common divisor. We have thus found a representation that applies to \Sp{all} algebraic divisors.

There is another way to represent any divisor \(\mathfrak{D}\) in closed form if we again bring in indeterminates. Under hypothesis \Go{en-eq-1515-5}{(5)}, the equation
\[\EqKey{en-eq-1516-5a}\mathfrak{D}=u_1\xi^{(1)}+u_2\xi^{(2)}+\cdots+u_n\xi^{(n)}\tag{5a}\]
holds; that is, the divisor is equal to the fundamental form belonging to the ideal \(\mathfrak{J}(\mathfrak{D})\). Indeed, with the \(u_i\) left indeterminate, the form is divisible by exactly the same power \(\mathfrak{p}^{r}\) of any prime divisor \(\mathfrak{p}\) as is contained in \(\mathfrak{D}\), since by \Go{en-eq-1515-5}{(5)} at least one of the \(n\) numbers \(\xi^{(i)}\) is divisible by exactly \(\mathfrak{p}^{r}\), while all the others contain the same power of \(\mathfrak{p}\) or a higher one.

I will now generalize this representation of divisors by linear forms with algebraic coefficients and make it more useful in practice by using algebraic forms of arbitrary degree with any number of indeterminates to represent the divisors as well. Let
\[F(v_1,v_2,\cdots v_m)=V_1\zeta^{(1)}+V_2\zeta^{(2)}+\cdots+V_{\mu}\zeta^{(\mu)}\tag{6}\]
be a form in the \(m\) indeterminates \(v_1\), \(\ldots\) \(v_m\) with integers or fractions \(\zeta^{(i)}\) of the field as coefficients, in which the quantities \NFolio{HN08}{313}\[V_i=v_1^{r_1^{(i)}}v_2^{r_2^{(i)}}\cdots v_m^{r_m^{(i)}}\tag{6a}\]
denote arbitrary but pairwise distinct products of powers of the indeterminates \(v_i\) with positive or negative integer exponents. If again
\[\mathfrak{F}=(\zeta^{(1)},\zeta^{(2)},\cdots\zeta^{(\mu)})\tag{6b}\]
is the greatest common divisor of the \(\mu\) coefficients \(\zeta^{(i)}\), so that \(\mathfrak{F}\) contains every prime divisor \(\mathfrak{p}\) the least number of times it occurs among the \(\mu\) numbers \(\zeta^{(i)}\), then, just as above for the linear forms, it follows that for indeterminate \(v_i\) we may set
\[\mathfrak{F}=V_1\zeta^{(1)}+\cdots+V_{\mu}\zeta^{(\mu)}.\tag{6c}\]
The divisor \(\mathfrak{F}\) will therefore be called \Sp{the divisor of the algebraic form} \(F(v_1,\ldots v_m)\). Thus if \(\mathfrak{F}\) is again any divisor and \((\xi^{(1)},\xi^{(2)},\ldots\xi^{(n)})\) the associated fundamental system, we have, in addition to the representation \Go{en-eq-1516-5a}{(5a)}, the more general equation
\[\mathfrak{F}=V_1\xi^{(1)}+V_2\xi^{(2)}+\cdots+V_n\xi^{(n)},\tag{6d}\]
provided \(V_1\), \(\ldots\) \(V_n\) are arbitrary but pairwise distinct products of powers of any number of indeterminates \(v_1\), \(\ldots\) \(v_m\).

Such forms were already considered in \Go{en-B11-s1}{§ 1} of Chapter Three, p. 46 ff., in the trivial case where they depend on just one variable \(x\), so that the quantities \(V_i\) are simply different powers \(x^{i}\) of this variable \(x\). There, more specifically, the coefficients were taken to be rational \(p\)-adic integers, and their greatest common divisor \(\mathfrak{D}=p^{\delta}\) was again called \Sp{the numerical divisor} of the function \(f(x)\). The fundamental theorem of this theory, that the numerical divisor of a product \(f(x)g(x)\) equals the product of the numerical divisors of its factors, was so easy to prove there because we could put the terms \(A_kx^{k}\) of all the functions in a definite order, namely by the degree \(k\) of the corresponding power of \(x\). If we can likewise arrange the products of powers \(V_1\), \(V_2\), \(\ldots\) \(V_{\mu}\) in a form \(F(v_1,\ldots v_m)\) depending on several variables in a uniquely determined order, and do so in such a way that the term of highest order in the product of two forms is always equal to the product of the highest terms of its factors, then we can prove the fundamental theorem of the theory of forms in exactly the same way as in that simplest case:

If \(\mathfrak{E}\) and \(\mathfrak{F}\) are the divisors of two forms \(E(v_1,\ldots v_m)\) and \(F(v_1,\ldots v_m)\), then the product \(E(v_1,\ldots v_m)\cdot F(v_1,\ldots v_m)\) has the divisor \(\mathfrak{E}\mathfrak{F}\). \NFolio{HN08}{314}Such an ordering of these products of powers \(V\) in several variables is easily set up as follows. First I label all the variables \(v\) that occur, once and for all, in an arbitrary but fixed order, as \(v_1\), \(v_2\), \(\ldots\) \(v_m\), and assign to each product
\[V=v_1^{r_1}v_2^{r_2}\cdots v_m^{r_m}\]
the system of exponents
\[(r_i)=(r_1,r_2,\cdots r_m),\tag{7}\]
that is, the system of its \(m\) integer exponents (some of which may be zero), \Sp{in this order}. If two such products \(V=v_1^{r_1}v_2^{r_2}\cdots v_m^{r_m}\) and \(W=v_1^{s_1}v_2^{s_2}\cdots v_m^{s_m}\) have the systems of exponents \((r_i)\) and \((s_i)\), then their product \(VW\) and their quotient \(\frac{V}{W}\) plainly have the systems of exponents \((r_i+s_i)\) and \((r_i-s_i)\). I now give the following definition:

A product \(V=v_1^{r_1}v_2^{r_2}\cdots v_m^{r_m}\) is of \Sp{positive} or \Sp{negative} order according as the \Sp{first} nonzero exponent \(r_i\) in its system of exponents \((r_1,r_2,\ldots r_m)\) is positive or negative.

\noindent It follows at once that a product \(VW\) is certainly of positive or negative order, respectively, if its factors \(V\) and \(W\) are both of positive or both of negative order.

If, further, two products
\[V=v_1^{r_1}v_2^{r_2}\cdots v_m^{r_m}\text{ and }W=v_1^{s_1}v_2^{s_2}\cdots v_m^{s_m}\]
have the systems of exponents \((r_i)\) and \((s_i)\), the order of \(V\) is to be called \Sp{less} than that of \(W\) if the quotient \(\frac{V}{W}\) is of negative order, that is, if the \Sp{first} nonzero exponent in its system of exponents \((r_1-s_1,r_2-s_2,\cdots r_m-s_m)\) is negative. If three such products \(U\), \(V\), and \(W\) are then ordered so that \(U\) is of higher order than \(V\) and \(V\) is of higher order than \(W\), the order of \(U\) is certainly greater than that of \(W\), because under this hypothesis the quotient
\[\frac{W}{U}=\frac{W}{V}\cdot\frac{V}{U},\]
as a product of two factors of negative order, is itself of negative order.

It follows that we can always arrange any number of such products \(V_1\), \(V_2\), \(\ldots\) so that the order of each term is \NFolio{HN08}{315}less than that of every preceding term, and from now on the terms of any form are to be ordered in this way. If now
\[\EqKey{en-eq-1523-8}\begin{aligned} E(v_1,\cdots v_m)&=U_1\eta^{(1)}+U_2\eta^{(2)}+\cdots+U_{\lambda}\eta^{(\lambda)}, \\ F(v_1,\cdots v_m)&=V_1\zeta^{(1)}+V_2\zeta^{(2)}+\cdots+V_{\mu}\zeta^{(\mu)} \end{aligned}\tag{8}\]
are two forms so ordered, with \(U_1\) and \(V_1\) as their terms of highest order, then in their product
\[\EqKey{en-eq-1523-8a}EF=U_1V_1\eta^{(1)}\zeta^{(1)}+\cdots+U_iV_k\eta^{(i)}\zeta^{(k)}+\cdots\tag{8a}\]
the first term \(U_1V_1\) is likewise of highest order, for every quotient
\[\frac{U_iV_k}{U_1V_1}=\left(\frac{U_i}{U_1}\right)\left(\frac{V_k}{V_1}\right)\]
is of negative order, since the same is true of both factors \(\frac{U_i}{U_1}\) and \(\frac{V_k}{V_1}\). It follows that this initial term \(U_1V_1\eta^{(1)}\zeta^{(1)}\) cannot cancel for indeterminate \(v_1\), \(\ldots\) \(v_m\), because none of the following terms \(U_iV_k\eta^{(i)}\zeta^{(k)}\) has the same system of exponents.

Suppose now that the two forms \(E(v_1,\ldots v_m)\) and \(F(v_1,\ldots v_m)\) contain the divisors \(\mathfrak{E}\) and \(\mathfrak{F}\), respectively. I will now give the proof, announced at the bottom of p. 313, that the divisor of their product
\[\EqKey{en-eq-1524-9}E(v_1\ldots v_m)F(v_1\ldots v_m)=\sum_{i=1}^{\lambda}\sum_{k=1}^{\mu}U_iV_k\eta^{(i)}\zeta^{(k)}\tag{9}\]
is exactly equal to \(\mathfrak{E}\mathfrak{F}\). Since every product \(\eta^{(i)}\zeta^{(k)}\) is divisible by \(\mathfrak{E}\mathfrak{F}\), we see at once that all the terms of the product \(EF\) occurring in \Go{en-eq-1524-9}{(9)} must contain at least the divisor \(\mathfrak{E}\mathfrak{F}\). But if we combine into a single term all the terms there for which the corresponding products \(U_iV_k\) are equal, the resulting form might very well, for indeterminate \(v_i\), contain a multiple of \(\mathfrak{E}\mathfrak{F}\) as a common divisor of all its coefficients. To prove the fundamental theorem, it is now enough to show that the sum on the right in \Go{en-eq-1524-9}{(9)}, for indeterminate \(v_1\), \(\ldots\) \(v_m\), contains any given prime divisor \(\mathfrak{p}\) exactly as often as the product of divisors \(\mathfrak{E}\mathfrak{F}\) does.

Let \(\mathfrak{E}\) and \(\mathfrak{F}\) be divisible by exactly \(\mathfrak{p}^{e}\) and \(\mathfrak{p}^{f}\), respectively, so that \(\mathfrak{E}\mathfrak{F}\) is divisible by exactly \(\mathfrak{p}^{e+f}\). If we then consider the forms \(E\) and \(F\) in \Go{en-eq-1523-8}{(8)} modulo \(\mathfrak{p}^{e+1}\) and \(\mathfrak{p}^{f+1}\), respectively, and, starting with the first term in each, leave out all those terms \(U_1\eta^{(1)}\), \(\ldots\), \(V_1\zeta^{(1)}\), \(\ldots\) whose coefficients are divisible by \(\mathfrak{p}^{e+1}\) or \(\mathfrak{p}^{f+1}\), respectively, we get the two congruences
\[\EqKey{en-eq-1525-10}\begin{aligned} E&\equiv U_r\eta^{(r)}+U_{r+1}\eta^{(r+1)}+\cdots \ModB{\mon{\mathfrak{p}^{e+1}}} \\ F&\equiv V_s\zeta^{(s)}+V_{s+1}\zeta^{(s+1)}+\cdots \ModB{\mon{\mathfrak{p}^{f+1}}}. \end{aligned}\tag{10}\]
\NFolio{HN08}{316}Thus \(U_r\) and \(V_s\) are the products whose coefficients \(\eta^{(r)}\) and \(\zeta^{(s)}\) are divisible by exactly \(\mathfrak{p}^{e}\) and \(\mathfrak{p}^{f}\), respectively, and \(U_r\) and \(V_s\) are of higher order than all the products that follow them.

If we now multiply the two congruences \Go{en-eq-1525-10}{(10)} and note that all products in which even one omitted term occurs are divisible by at least \(\mathfrak{p}^{e+f+1}\), we get the following congruence modulo \(\mathfrak{p}^{e+f+1}\):
\[EF\equiv U_rV_s\eta^{(r)}\zeta^{(s)}+U_rV_{s+1}\eta^{(r)}\zeta^{(s+1)}+\cdots \ModB{\mon{\mathfrak{p}^{e+f+1}}}.\]
But here the initial term \(\eta^{(r)}\zeta^{(s)}\) is divisible by exactly \(\mathfrak{p}^{e+f}\), and by the theorem just proved in \Go{en-eq-1523-8a}{(8a)} it cannot cancel against a later term. This shows that the product of forms \(EF\) contains this prime divisor \(\mathfrak{p}\), and so every other one, to exactly the same power as the product of divisors \(\mathfrak{E}\mathfrak{F}\). Our theorem is thus fully proved.

The definitions given for divisors can be carried over directly to the forms equal to them. In particular, I call a form \Sp{primitive} if its divisor is equal to one; it is called \Sp{a prime form} if its divisor is a prime divisor. By an \Sp{integral form} I mean one whose divisor is an integral divisor, even if it is not a polynomial when considered as a function of the indeterminates \(v_1\), \(\ldots\) \(v_m\). A form is called \Sp{divisible} by another if the divisor of the first is a multiple of the divisor of the second. Finally, every integral form equals the product of a finite number of prime forms, and this decomposition is unique.

\Head{\SecKey{B11-s4}\HeadMark{B11-h1528}{§ 4. The Representation of All Divisors by Two-Term Forms}§ 4. The Representation of All Divisors by Two-Term Forms.}
We were able to represent the prime forms in a particularly simple way, namely as \Sp{two-term} forms. For if \(p\) is any prime, \(\mathfrak{p}\) a prime divisor of \(p\), and \(\pi\) a prime belonging to \(\mathfrak{p}\) that contains none of the other prime divisors \(\mathfrak{p}'\) of \(p\), then of course we have
\[\EqKey{en-eq-1529-1}\mathfrak{p}=(p,\pi)=p+u\pi.\tag{1}\]
In particular, if \(\gamma\) is an algebraic number regular for \(p\), then by theorem \Go{en-eq-1495-12b}{(12b)} on p. 303 we could set \(\pi=\mathfrak{F}^{(0)}(\gamma)\), and hence
\[\EqKey{en-eq-1529-1a}\mathfrak{p}=(p,\mathfrak{F}^{(0)}(\gamma))=p+u\mathfrak{F}^{(0)}(\gamma).\tag{1a}\]
Finally, by theorem \Go{en-eq-1531-4}{(4)} on p. 312, any positive power of a prime divisor can also be represented as a two-term form, for from \Go{en-eq-1529-1}{(1)} we get: \NFolio{HN08}{317}\[\mathfrak{p}^{r}=(p^{r},\pi^{r})=p^{r}+u\pi^{r}.\tag{1b}\]
Thus by the general theorem proved at the end of the previous section, every integral divisor can be represented as follows:
\[\mathfrak{D}=\prod_{(\mathfrak{p})}\mathfrak{p}_i^{r_i}=\prod\left(p_i^{r_i},\pi_i^{r_i}\right)=\prod\left(p_i^{r_i}+u_i\pi_i^{r_i}\right),\tag{2}\]
where \(p_i\) in each case denotes the real prime belonging to the prime divisor \(\mathfrak{p}_i\) in question.

I have just shown that all powers of prime divisors \(\mathfrak{p}^{r}\) can be represented as the greatest common divisors of just two numbers of the field, or as two-term linear forms. This makes one want to see whether all integral and fractional divisors \(\mathfrak{D}\) might perhaps be represented in the simple form
\[\mathfrak{D}=(\alpha,\beta)=\alpha+\beta u,\tag{3}\]
as greatest common divisors of just two numbers of the field, or as two-term linear forms. This is indeed the case. The assertion follows at once from the following fundamental theorem, which shows quite clearly that the algebraic prime divisors of a field \(K(\alpha)\) stand in exactly the same relation to the numbers of that field as the real primes do to the rational numbers of the field \(K(1)\):

The prime divisors of a field \(K(\alpha)\) are independent of one another in the following sense: one can always find a number of this field that has, for the domain of arbitrarily chosen prime divisors
\[\EqKey{en-eq-1531-4}\mathfrak{p},\mathfrak{q},\mathfrak{r},\ldots\mathfrak{s},\tag{4}\]
any prescribed expansions up to terms of arbitrarily high order, while it is regular for the domain of all the other prime divisors.

\noindent I can easily reduce this important and very general theorem to the following special case, which in turn is an immediate consequence of the theorem proved in the middle of p. 280.

\LineKey{en-eq-1533-4a}\Go{en-eq-1533-4a}{(4a)} Let \(p\), \(q\), \(r\), \(\ldots\) \(s\) be any rational primes, and let \(M\) be a positive number given as large as one likes. Then one can always find an algebraic number \(\mathrm{T}\) whose \(n\) conjugate roots have, for the domain of \(p\), any prescribed values modulo \(p^{M}\), and which is also divisible by \((qr\ldots s)^{M}\) and is regular everywhere else.

\NFolio{HN08}{318}This theorem is easy to prove. I showed in the middle of p. 280 that one can find an algebraic number \(\mathrm{T}_0\) whose \(n\) conjugate expansions for the domain of \(p\) have any prescribed values up to terms of arbitrarily high order, and that therefore meets the first requirement for \(\mathrm{T}\). The number found there in \Go{en-eq-1483-2a}{(2a)},
\[u_1^{(k)}\gamma^{(1)}+u_2^{(k)}\gamma^{(2)}+\cdots+u_n^{(k)}\gamma^{(n)},\]
is also regular at all places not belonging to \(p\), since the numbers \(\gamma^{(i)}\) are algebraic integers and the rational numbers \(u_i^{(k)}\) have at most the denominator \(p\). If this number is now also to be divisible by \((qr\ldots s)^{M}\), choose a real rational integer \(P_0\) so that
\[P_0(qr\ldots s)^{M}\equiv 1\quad \ModB{\mon{p^{M}}}\]
holds, which is always possible. Thus the product on the left is congruent to zero with any of the powers \(q^{M}\), \(\ldots\) \(s^{M}\) as modulus, but congruent to one modulo \(p^{M}\). The algebraic number
\[\mathrm{T}=P_0(qr\ldots s)^{M}\mathrm{T}_0\tag{5}\]
then obviously meets all the requirements of theorem \Go{en-eq-1533-4a}{(4a)}.

To prove the general theorem \Go{en-eq-1531-4}{(4)}, I assume first that the prime divisors \(\mathfrak{p}\), \(\mathfrak{q}\), \(\mathfrak{r}\), \(\ldots\) \(\mathfrak{s}\) specified there belong to the real primes \(p\), \(q\), \(r\), \(\ldots\) \(s\), without ruling out the possibility that several distinct prime divisors \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) belong to the same real prime \(p\). Second, suppose that for the domain of all these prime divisors the expansion is prescribed at most up to terms of order \(M\). For those among the prime divisors \(\mathfrak{p}\), \(\mathfrak{q}\), \(\ldots\) for which the expansion is given only up to terms of lower order, let the missing terms be filled in arbitrarily. Likewise, for the prime divisors belonging to the primes \(p\), \(q\), \(r\), \(\ldots\) \(s\) that do not occur among the divisors \(\mathfrak{p}\), \(\mathfrak{q}\), \(\ldots\) and for which no expansion is prescribed, I take as given an arbitrary but \Sp{regular} expansion up to terms of order \(M\).

I now choose an algebraic number \(\mathrm{T}\) in the field \(K(\alpha)\) such that, first, it has the prescribed expansions up to terms of order \(M\) for all the prime divisors belonging to \(p\); second, it is divisible by the product \((qr\ldots s)^{M}\); and third, it is regular for the domain of all the other prime divisors. By lemma \Go{en-eq-1533-4a}{(4a)} this is always possible. Likewise let \(\mathrm{K}\) be a number that stands in the same relation to the second real prime \(q\) and to the product \NFolio{HN08}{319}\((pr\ldots s)^{M}\), and so on; and let the algebraic number \(\Sigma\) be assigned in the same way to the last prime \(s\).

We can then see at once that the number formed from them,
\[\beta=\mathrm{T}+\mathrm{K}+\cdots+\Sigma,\tag{6}\]
meets all the requirements of our theorem. For if \(\mathfrak{p}\) is any prime divisor in our list, then we have
\[\beta\equiv\mathrm{T}\quad \ModB{\mon{\mathfrak{p}^{M}}},\]
and \(\mathrm{T}\) has the expansion prescribed for the domain of \(\mathfrak{p}\) up to terms of order \(M\).

In the next section I will give some important applications of this theorem. Here I want to use it only to prove the assertion made at the beginning of this section, in the following substantially stronger form:

Every integral or fractional divisor \(\mathfrak{D}\) of the field \(K(\alpha)\) can always be represented in the form
\[\mathfrak{D}=(\beta,\gamma)=\beta+u\gamma,\tag{7}\]
that is, as the greatest common divisor of just two algebraic numbers divisible by \(\mathfrak{D}\), and one of them can be chosen quite arbitrarily from among the multiples of \(\mathfrak{D}\).

\noindent Indeed, if
\[\beta=\mathfrak{D}\mathfrak{G}\tag{8}\]
is any number divisible by \(\mathfrak{D}\), so that \(\mathfrak{G}\) is an integral divisor, we need only choose
\[\gamma=\mathfrak{D}\mathfrak{H}\tag{8a}\]
from the multiples of \(\mathfrak{D}\) in such a way that the integral divisor \(\mathfrak{H}\) is coprime to \(\mathfrak{G}\), for then we have
\[(\beta,\gamma)=\mathfrak{D}(\mathfrak{G},\mathfrak{H})=\mathfrak{D}.\tag{8b}\]
The theorem just proved lets us meet this requirement every time. For if \(\mathfrak{p}\) is any prime divisor of the integral divisor \(\mathfrak{G}\) that occurs in \(\mathfrak{D}\) and \(\mathfrak{G}\) with multiplicities \(d\) and \(g\), respectively, we need only choose the algebraic number \(\gamma\) to be divisible by exactly \(\mathfrak{p}^{d}\). Now the integral divisor \(\mathfrak{G}\) contains only finitely many prime divisors, so there are only finitely many such conditions on the number \(\gamma\) to be found. By the theorem cited, these can always be met, and our assertion is fully proved.

\NFolio{HN08}{320}\Head{\SecKey{B11-s5}\HeadMark{B11-h1541}{§ 5. An Examination of the Numbers of an Ideal with a Divisor of That Ideal as Modulus. Fermat’s Theorem for Integral Divisors}§ 5. An Examination of the Numbers of an Ideal with a Divisor of That Ideal as Modulus. Fermat's Theorem for Integral Divisors.}
I now use the theorem proved in the preceding section on the independence of the prime divisors of a field to examine more closely the divisibility of the multiples of an integral or fractional divisor \(\mathfrak{D}\), or the numbers of an ideal \(\mathfrak{J}(\mathfrak{D})\). The results found here will then be applied in particular to the multiples of the divisor \(\mathfrak{D}=1\), that is, to the domain of the algebraic integers.

Let \(\mathfrak{D}\), then, be any divisor of the field \(K(\alpha)\), and let
\[\mathfrak{M}=\mathfrak{D}\mathfrak{G}\tag{1}\]
be any multiple of \(\mathfrak{D}\), so that \(\mathfrak{G}\) is an integral divisor. Then \(\mathfrak{M}\) can and will be called \Sp{a divisor of the ideal associated with \(\mathfrak{D}\)}, \(\mathfrak{J}(\mathfrak{D})\). I now want to examine the numbers of the domain \(\mathfrak{J}(\mathfrak{D})\) for divisibility by \(\mathfrak{M}\) and in particular to find a complete residue system for the multiples of \(\mathfrak{D}\) modulo \(\mathfrak{M}\). Let \(\mathfrak{p}\) now be any prime divisor of order \(e\) and degree \(f\); let \(p\) be the associated real prime, and let \(\mathfrak{p}^{d}\) and \(\mathfrak{p}^{m}\) be the powers of \(\mathfrak{p}\) contained in \(\mathfrak{D}\) and \(\mathfrak{M}\). Since \(\mathfrak{M}\) is a multiple of \(\mathfrak{D}\), we must have \(m\geqq d\).

Every number of \(K(\alpha)\) divisible by \(\mathfrak{D}\), and hence by \(\mathfrak{p}^{d}\), is then equal, for the domain of \(\mathfrak{p}\), to
\[\EqKey{en-eq-1544-2}A_d\pi^{d}+A_{d+1}\pi^{d+1}+\cdots,\tag{2}\]
where \(\pi\) is a prime belonging to \(\mathfrak{p}\) and each of the coefficients
\[A_i=\overset{(i)}{a}_0+\overset{(i)}{a}_1\eta+\cdots+\overset{(i)}{a}_{f-1}\eta^{f-1}\tag{2a}\]
is an integer of the coefficient field belonging to \(\mathfrak{p}\), reduced modulo \(p\). Thus each of these coefficients can take \(p^{f}=n(\mathfrak{p})\) different values. Conversely, by the theorem proved in the previous section, we can also always find an algebraic number of the field divisible by \(\mathfrak{D}\) that has any chosen expansion \Go{en-eq-1544-2}{(2)} for the domain of \(\mathfrak{p}\) up to terms of any prescribed order.

Every number of the domain \(\mathfrak{J}(\mathfrak{D})\), considered modulo \(\mathfrak{p}^{m}\), is now congruent to one and only one of the \(p^{f(m-d)}\) numbers
\[A_d\pi^{d}+A_{d+1}\pi^{d+1}+\cdots+A_{m-1}\pi^{m-1}\tag{3}\]
that we get by giving each of the \(m-d\) coefficients \(A_d\), \(A_{d+1}\), \(\ldots\) \(A_{m-1}\), independently of the others, its \(p^{f}\) values incongruent modulo \(p\). We can also always find \(p^{f(m-d)}\) numbers of the domain \(\mathfrak{J}(\mathfrak{D})\) that, considered modulo \(\mathfrak{p}^{m}\), are congruent to precisely these \NFolio{HN08}{321}numbers. These numbers then form a complete residue system for the numbers of \(\mathfrak{J}(\mathfrak{D})\) with respect to the divisor \(\mathfrak{p}^{m}\), and their number \(\mathfrak{A}(\mathfrak{p}^{m})\) is given by the equation
\[\EqKey{en-eq-1545-4}\mathfrak{A}(\mathfrak{p}^{m})=p^{f(m-d)}=n\left(\frac{\mathfrak{p}^{m}}{\mathfrak{p}^{d}}\right).\tag{4}\]

Let \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_r\) now be all the prime divisors that actually occur in at least one of the two divisors \(\mathfrak{D}\) and \(\mathfrak{M}\), let \(p_1\), \(p_2\), \(\ldots\) \(p_r\) be their associated real primes, and let
\[\mathfrak{D}=\mathfrak{p}_1^{d_1}\mathfrak{p}_2^{d_2}\cdots\mathfrak{p}_r^{d_r},\quad \mathfrak{M}=\mathfrak{p}_1^{m_1}\mathfrak{p}_2^{m_2}\cdots\mathfrak{p}_r^{m_r}\tag{5}\]
be the decompositions of \(\mathfrak{D}\) and \(\mathfrak{M}\). In general, the number of all numbers in the domain \(\mathfrak{J}(\mathfrak{D})\) that are incongruent modulo \(\mathfrak{p}_i^{m_i}\) is then equal to \(n\left(\frac{\mathfrak{p}_i^{m_i}}{\mathfrak{p}_i^{d_i}}\right)\). And by theorem \Go{en-eq-1545-4}{(4)} on p. 317, proved in the preceding section, one can always find a number divisible by \(\mathfrak{D}\) that, for each of the \(r\) prime powers \(\mathfrak{p}_i^{m_i}\) as modulus, is congruent to one of the \(n\left(\frac{\mathfrak{p}_i^{m_i}}{\mathfrak{p}_i^{d_i}}\right)\) numbers of the complete residue system modulo \(\mathfrak{p}_i^{m_i}\). The numbers of the domain \(\mathfrak{J}(\mathfrak{D})\) found in this way, of which there are plainly \(\mathfrak{A}\left(\mathfrak{p}_1^{m_1}\right)\ldots\mathfrak{A}\left(\mathfrak{p}_r^{m_r}\right)\), then form a complete residue system for the multiples of \(\mathfrak{D}\) modulo \(\mathfrak{M}\). For first, they are all divisible by \(\mathfrak{D}\); second, they are incongruent modulo \(\mathfrak{M}\), since any two of them have different expansions for at least one divisor \(\mathfrak{p}_i^{m_i}\) as modulus; and third, every number \(\beta\) divisible by \(\mathfrak{D}\) is congruent modulo \(\mathfrak{M}\) to a number in this system. For among these numbers there is a single one congruent to \(\beta\) modulo each of the \(r\) prime powers \(\mathfrak{p}_i^{m_i}\) and hence also modulo their product \(\mathfrak{M}\). By \Go{en-eq-1545-4}{(4)}, then, the number of multiples of \(\mathfrak{D}\) incongruent modulo \(\mathfrak{M}\) is equal to
\[\mathfrak{A}\left(\mathfrak{p}_1^{m_1}\right)\cdots\mathfrak{A}\left(\mathfrak{p}_r^{m_r}\right)=n\left(\frac{\mathfrak{p}_1^{m_1}\mathfrak{p}_2^{m_2}\cdots\mathfrak{p}_r^{m_r}}{\mathfrak{p}_1^{d_1}\mathfrak{p}_2^{d_2}\cdots\mathfrak{p}_r^{d_r}}\right)=n\left(\frac{\mathfrak{M}}{\mathfrak{D}}\right)=n(\mathfrak{G}).\tag{6}\]
The norm here need only be taken over all the prime divisors of the integral divisor \(\mathfrak{G}\), that is, those that occur more often in \(\mathfrak{M}\) than in \(\mathfrak{D}\). Thus this number depends only on the quotient \(\frac{\mathfrak{M}}{\mathfrak{D}}\) and so remains unchanged if \(\mathfrak{M}\) and \(\mathfrak{D}\) are both multiplied by the same divisor. This last result can also easily be \NFolio{HN08}{322}verified directly, which may be left to the reader. We thus have the following theorem:

(7) If \(\mathfrak{D}\) is any integral or fractional divisor of \(K(\alpha)\) and \(\mathfrak{M}=\mathfrak{D}\mathfrak{G}\) any multiple of \(\mathfrak{D}\), so that \(\mathfrak{M}\) is a divisor of the ideal \(\mathfrak{J}(\mathfrak{D})\) associated with \(\mathfrak{D}\), then the number of all multiples of \(\mathfrak{D}\) incongruent modulo \(\mathfrak{M}\) is always equal to the norm of the quotient \(\frac{\mathfrak{M}}{\mathfrak{D}}=\mathfrak{G}\).

If, in particular, \(\mathfrak{D}=1\), so that the domain of multiples of \(\mathfrak{D}\) is the domain of the algebraic integers, then \(\mathfrak{M}=\mathfrak{G}\mathfrak{D}=\mathfrak{G}\) must be some \Sp{integral} divisor. We therefore have the corollary:

(7a) If \(\mathfrak{M}\) is any integral divisor of \(K(\alpha)\), the number of all algebraic integers incongruent modulo \(\mathfrak{M}\) equals the norm of this divisor.

Let \(\mathfrak{D}\) again be any divisor, and let
\[\mathfrak{M}=\mathfrak{D}\mathfrak{G}\tag{8}\]
be any other divisor that is a multiple of \(\mathfrak{D}\) and hence a divisor of the ideal \(\mathfrak{J}(\mathfrak{D})\). Every algebraic number
\[\beta=\mathfrak{D}\mathfrak{B}\tag{8a}\]
belonging to the ideal \(\mathfrak{J}(\mathfrak{D})\) then has \(\mathfrak{D}\) as a common divisor with \(\mathfrak{M}\), since
\[(\mathfrak{M},\beta)=\mathfrak{D}(\mathfrak{G},\mathfrak{B})\tag{8b}\]
and \(\mathfrak{G}\) and \(\mathfrak{B}\) are integral divisors. The divisor \(\mathfrak{D}\) is the \Sp{greatest} common divisor of \(\mathfrak{M}\) and \(\beta\) if and only if \(\mathfrak{B}\) is coprime to \(\mathfrak{G}\), that is, if \(\beta\) contains every prime divisor contained in \(\mathfrak{G}\) exactly as often as it occurs in \(\mathfrak{D}\).

My task now is to find a complete system of all the numbers in the domain \(\mathfrak{J}(\mathfrak{D})\) that are incongruent modulo \(\mathfrak{M}\) and have \(\mathfrak{D}\) as their greatest common divisor with \(\mathfrak{M}\). By the observation just made, I find such a system by leaving out of the complete residue system modulo \(\mathfrak{M}\) all those numbers that contain even one of the prime factors of \(\mathfrak{G}\) more often than it occurs in \(\mathfrak{D}\).

Let \(\beta\) now be one of the \(n(\mathfrak{G})\) multiples of \(\mathfrak{D}\) incongruent modulo \(\mathfrak{M}\). If \(\mathfrak{p}\) is again one of the prime divisors contained in \(\mathfrak{G}\), occurring \(d\) times in \(\mathfrak{D}\) and \(m\) times in \(\mathfrak{M}\), then modulo \(\mathfrak{p}^{m}\) we have a congruence of the form
\[\EqKey{en-eq-1552-9}\beta\equiv A_d\pi^{d}+A_{d+1}\pi^{d+1}+\cdots+A_{m-1}\pi^{m-1}\quad \ModB{\mon{\mathfrak{p}^{m}}},\tag{9}\]
and \(\beta\) is divisible by exactly \(\mathfrak{p}^{d}\) if and only if \(A_d\gtrless 0\), while all the following coefficients may be chosen \NFolio{HN08}{323}quite arbitrarily. Of the \(p^{f(m-d)}\) numbers \Go{en-eq-1552-9}{(9)} incongruent modulo \(\mathfrak{p}^{m}\), we are thus to leave out all and only the \(p^{f(m-d-1)}\) numbers
\[A_{d+1}\pi^{d+1}+\cdots+A_{m-1}\pi^{m-1}\]
in which \(A_d=0\), and this leaves
\[p^{f(m-d)}\left(1-\frac{1}{p^{f}}\right)=n\left(\frac{\mathfrak{p}^{m}}{\mathfrak{p}^{d}}\right)\left(1-\frac{1}{n(\mathfrak{p})}\right)\tag{10}\]
numbers incongruent modulo \(\mathfrak{p}^{m}\) that are divisible by exactly \(\mathfrak{p}^{d}\).

From the whole list of the \(n(\mathfrak{G})\) multiples of \(\mathfrak{D}\) incongruent modulo \(\mathfrak{M}\), we are therefore to keep only those whose expansions for the domain of \Sp{all} the prime divisors \(\mathfrak{p}\) contained in \(\mathfrak{G}=\frac{\mathfrak{M}}{\mathfrak{D}}\) begin with the lowest power \(\pi^{d}\) of the associated prime. What remain are all and only those numbers that, for each of the powers of divisors \(\mathfrak{p}^{m}\) as modulus, are congruent to one of the expansions just described, no matter which. Thus the total number \(\varphi(\mathfrak{M},\mathfrak{D})\) of multiples of \(\mathfrak{D}\) that have \(\mathfrak{D}\) as their greatest common divisor with \(\mathfrak{M}\) is given by the following equation:
\[\varphi(\mathfrak{M},\mathfrak{D})=\prod_{\mathfrak{p}\left|\frac{\mathfrak{M}}{\mathfrak{D}}\right.}n\left(\frac{\mathfrak{p}^{m}}{\mathfrak{p}^{d}}\right)\left(1-\frac{1}{n(\mathfrak{p})}\right)=n\left(\frac{\mathfrak{M}}{\mathfrak{D}}\right)\cdot\prod_{\mathfrak{p}\left|\frac{\mathfrak{M}}{\mathfrak{D}}\right.}\left(1-\frac{1}{n(\mathfrak{p})}\right),\tag{11}\]
where the product runs over all distinct prime divisors of \(\frac{\mathfrak{M}}{\mathfrak{D}}=\mathfrak{G}\). Here too the number depends only on the quotient \(\frac{\mathfrak{M}}{\mathfrak{D}}=\mathfrak{G}\).

The most important special case is again that in which \(\mathfrak{D}=1\), so that \(\mathfrak{M}=\mathfrak{G}\) is any integral divisor. Then \(\varphi(\mathfrak{G},1)=\varphi(\mathfrak{G})\) gives the number of all algebraic integers incongruent modulo \(\mathfrak{G}\) and coprime to the integral divisor \(\mathfrak{G}\). This number is therefore the exact generalization of Euler's arithmetic function \(\varphi(m)\). We thus have the following theorem:

The number of all integers of the field \(K(\alpha)\) that are incongruent modulo \(\mathfrak{G}\) and coprime to \(\mathfrak{G}\) is equal to
\[\EqKey{en-eq-1555-11a}\varphi(\mathfrak{G})=n(\mathfrak{G})\prod_{\mathfrak{p}|\mathfrak{G}}\left(1-\frac{1}{n(\mathfrak{p})}\right),\tag{11a}\]
where \(\mathfrak{G}\) is any integral divisor.

This theorem gives a simple generalization of the representation of the arithmetic function
\[\varphi(g)=g\prod_{p|g}\left(1-\frac{1}{p}\right),\tag{11b}\]
\NFolio{HN08}{324}when \(g\) is a rational integer, and the generalization has exactly the same properties as the original. If, in particular, \(\mathfrak{G}=\mathfrak{p}^{g}\) is the power of a single prime divisor, then
\[\EqKey{en-eq-1556-12}\varphi(\mathfrak{p}^{g})=n(\mathfrak{p})^{g}-n(\mathfrak{p})^{g-1}.\tag{12}\]
If, further, \(\mathfrak{G}=\mathfrak{A}\cdot\mathfrak{B}\) is the product of two coprime integral divisors, it likewise follows from the general representation \Go{en-eq-1555-11a}{(11a)} of \(\varphi(\mathfrak{G})\) that we always have
\[\EqKey{en-eq-1556-12a}\varphi(\mathfrak{A}\mathfrak{B})=\varphi(\mathfrak{A})\varphi(\mathfrak{B}).\tag{12a}\]
An immediate consequence of these two theorems is the following general theorem:

If \(\mathfrak{G}\) is any integral divisor, the equation
\[\EqKey{en-eq-1557-13}\sum_{\mathfrak{D}|\mathfrak{G}}\varphi(\mathfrak{D})=n(\mathfrak{G})\tag{13}\]
always holds when \(\mathfrak{D}\) runs through all the integral divisors of \(\mathfrak{G}\).

\noindent For, to begin with, if \(\mathfrak{G}=\mathfrak{p}^{g}\) is a power of a prime divisor, the equation above is correct, since from \Go{en-eq-1556-12}{(12)} we have
\[\EqKey{en-eq-1558-14}P=\sum_{\mathfrak{D}|\mathfrak{p}^{g}}\varphi(\mathfrak{D})=\sum_{i=0}^{g}\varphi(\mathfrak{p}^{i})=1+\sum_{i=1}^{g}(n(\mathfrak{p}^{i})-n(\mathfrak{p}^{i-1}))=n(\mathfrak{p}^{g}),\tag{14}\]
as was to be proved.

To prove the same theorem for any composite divisor
\[\mathfrak{G}=\mathfrak{p}^{g}\mathfrak{q}^{h}\cdots\mathfrak{r}^{k},\tag{15}\]
I form the following product:
\[\begin{gathered} PQ\cdots R=(\varphi(1)+\varphi(\mathfrak{p})+\cdots+\varphi(\mathfrak{p}^{g}))(\varphi(1)+\varphi(\mathfrak{q})+\cdots+\varphi(\mathfrak{q}^{h}))\cdots \\ (\varphi(1)+\varphi(\mathfrak{r})+\cdots+\varphi(\mathfrak{r}^{k})). \end{gathered}\tag{16}\]
By \Go{en-eq-1558-14}{(14)} the factors \(P\), \(Q\), \(\ldots\) \(R\) on the right are equal to \(n(\mathfrak{p}^{g})\), \(n(\mathfrak{q}^{h})\), \(\ldots\) \(n(\mathfrak{r}^{k})\), respectively, so the value of their product is equal to \(n(\mathfrak{G})\). If, on the other hand, we multiply out the right-hand side, we see that by theorem \Go{en-eq-1556-12a}{(12a)} each of the resulting products
\[\varphi(\mathfrak{p}^{g_0})\varphi(\mathfrak{q}^{h_0})\ldots\varphi(\mathfrak{r}^{k_0})\quad \begin{pmatrix} g_0=0,1,\cdots g \\ h_0=0,1,\cdots h \\ \hdotsfor{1} \\ k_0=0,1,\cdots k \end{pmatrix}\]
can be written in the form
\[\varphi(\mathfrak{p}^{g_0}\mathfrak{q}^{h_0}\cdots\mathfrak{r}^{k_0})=\varphi(\mathfrak{D}),\]
with \(\mathfrak{D}\) running through all divisors of \(\mathfrak{G}\). Hence that product is also equal to \(\sum\limits_{\mathfrak{D}|\mathfrak{G}}\varphi(\mathfrak{D})\). This proves equation \Go{en-eq-1557-13}{(13)}.

\NFolio{HN08}{325}To close these investigations, I will also prove what is called \Sp{Fermat's theorem} for the integers of \(K(\alpha)\) with respect to an arbitrary integral divisor \(\mathfrak{G}\). Let
\[\EqKey{en-eq-1560-17}\beta_1,\beta_2,\ldots\beta_{\varphi(\mathfrak{G})}\tag{17}\]
be a complete residue system prime to \(\mathfrak{G}\) with respect to the divisor \(\mathfrak{G}\), and let \(\beta\) be an arbitrary integer coprime to \(\mathfrak{G}\). It is then clear that the \(\varphi(\mathfrak{G})\) products
\[\EqKey{en-eq-1560-17a}\beta\beta_1,\beta\beta_2,\ldots\beta\beta_{\varphi(\mathfrak{G})}\tag{17a}\]
are all incongruent modulo \(\mathfrak{G}\), and furthermore that they are again relatively prime to \(\mathfrak{G}\). Each of these products will therefore be congruent to one and only one term of the list \Go{en-eq-1560-17}{(17)}. The product of all the numbers \Go{en-eq-1560-17a}{(17a)} is thus congruent to the product of the numbers \Go{en-eq-1560-17}{(17)} modulo \(\mathfrak{G}\); that is,
\[\beta^{\varphi(\mathfrak{G})}(\beta_1\cdots\beta_{\varphi(\mathfrak{G})})\equiv(\beta_1\cdots\beta_{\varphi(\mathfrak{G})})\quad \ModB{\mon{\mathfrak{G}}},\]
and since the product that appears on the left and on the right is coprime to \(\mathfrak{G}\), we get the congruence
\[\beta^{\varphi(\mathfrak{G})}\equiv 1\quad \ModB{\mon{\mathfrak{G}}},\tag{18}\]
which states the generalized form of Fermat's theorem in the domain of algebraic integers.

\selectlanguage{english}\frenchspacing
\UnitStart{B12}{CHAPTER 12}{Size and the domain of a prime}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~326--346}
\PaperTitle{\NFolio{HN08}{326}Chapter Twelve.\NL The Representation of Algebraic Numbers in Magnitude and for the Domain of a Prime Number.}
\Head{\SecKey{B12-s1}\HeadMark{B12-h1561}{§ 1. A Study of the p-Adic Algebraic Numbers of a Field in Respect of Their Magnitude}§ 1. A Study of the \(p\)-Adic Algebraic Numbers of a Field in Respect of Their Magnitude.}
In § 5 of the second chapter I already showed that every rational number \(B\) can be expanded in a convergent series
\[B=\sum b_ip^{i}\]
in successive integral powers of \(p\), with ordinary rational numbers as coefficients, in such a way that the series converges to the limit \(B\) both in magnitude and for the domain of \(p\); that is, as \(k\) increases, its approximate values
\[B^{(k)}=b_0+b_1p+\cdots+b_kp^{k}\quad (k=0,1,\ldots)\]
differ from \(B\) by arbitrarily little both in magnitude and for the domain of \(p\). Then on p. 46 it followed that an arbitrary rational equation
\[\varphi(x,y,\cdots z)=0\]
with rational numerical coefficients is satisfied to any prescribed accuracy in magnitude by the \(p\)-adic expansions of the rational numbers
\[x=B, y=C,\cdots z=D\]
if and only if it holds for the domain of \(p\), and conversely.

Similarly, in § 8 of the fourth chapter I showed that the roots of an algebraic equation \(f(x)=0\) can also be represented by \Sp{rational} \(p\)-adic numbers, both in magnitude and for the domain of \(p\), but only on the assumption that this equation \NFolio{HN08}{327}has at least one \Sp{rational} \(p\)-adic root. As an example, I considered on p. 91 \Go{en-eq-1566-4}{(4)} the cyclotomic equation of degree \((p-1)\),
\[x^{p-1}-1=0,\]
which of course has exactly \(p-1\) rational \(p\)-adic roots
\[1,\omega,\omega^{2},\cdots\omega^{p-2}\]
for the domain of \(p\), and showed that they can always all be expanded in \Sp{convergent} \(p\)-adic series in such a way that every rational equation with rational coefficients that holds between them in magnitude is also satisfied for the domain of \(p\), and conversely.

I will now prove the fundamental theorem announced at the close of the fourth chapter: that all algebraic numbers, without exception, can be expanded for the domain of an arbitrary prime number \(p\) in convergent \(p\)-adic series in such a way that every rational equation with rational coefficients that holds between them in magnitude is also satisfied for the domain of \(p\), and conversely. I will show this first for the algebraic numbers of one and the same field.

Let \(K(\alpha)\) be an arbitrary field of order \(n\) generated by an algebraic number \(\alpha\), and let
\[\EqKey{en-eq-1565-1}F(x)=x^{n}+b_1x^{n-1}+\cdots+b_n=0\tag{1}\]
be the equation that defines it. Now let \(p\) be an arbitrary real prime number, let \(\mathfrak{p}\) be one of its prime divisors in \(K(\alpha)\), of order \(e\) and degree \(f\), and let
\[1,\varepsilon,\ldots\varepsilon^{f-1},\pi,\pi\varepsilon,\ldots\pi\varepsilon^{f-1},\ldots\pi^{e-1},\pi^{e-1}\varepsilon,\ldots\pi^{e-1}\varepsilon^{f-1}\tag{2}\]
denote a fundamental system of that field for the domain of \(\mathfrak{p}\). Then every number of \(K(\alpha)\), and in particular the base number \(\alpha\) itself, can be represented for the domain of \(\mathfrak{p}\) in one and only one way in the form
\[\EqKey{en-eq-1565-3}\alpha=\sum_{i=0}^{f-1}\sum_{k=0}^{e-1}c_{ik}\varepsilon^{i}\pi^{k}\quad (\mathfrak{p}),\tag{3}\]
where the \(c_{ik}\) denote rational \(p\)-adic numbers uniquely determined for the domain of \(p\).

Now I use the same letter \(\alpha\) to denote, in magnitude, an arbitrary but once and for all fixed one of the \(n\) real or complex roots of the same defining equation \Go{en-eq-1565-1}{(1)}, and I will choose the \(ef\) \(p\)-adic series \(c_{ik}\) so that they converge unconditionally in magnitude as well, and so that \NFolio{HN08}{328}\[\EqKey{en-eq-1566-4}\alpha=\sum_{i=0}^{f-1}\sum_{k=0}^{e-1}c_{ik}\varepsilon^{i}\pi^{k}.\tag{4}\]
This requirement can always be met, and in many ways that differ only in form. For in the middle of p. 44 I already showed that the coefficients of a \(p\)-adic series can always be chosen as complex numbers with rational coefficients integral modulo \(p\), so that the series converges in magnitude to any given real or complex number, and for the domain of \(p\) to any arbitrarily chosen \(p\)-adic number.

The simplest way to reach our goal here is to choose the \(ef\) coefficients \(c_{00}\), \(c_{01}\), \(c_{10}\), \(\ldots\) \(c_{f-1,e-1}\) so that the first, \(c_{00}\), is equal in magnitude to the root \(\alpha\) of the equation, while the remaining \(ef-1\) all converge to zero in magnitude. For the domain of \(p\), on the other hand, the \(ef\) numbers \(c_{ik}\) are to have the values uniquely determined by equation \Go{en-eq-1565-3}{(3)}. If the coefficients \(c_{ik}\) are chosen in this way, then both in magnitude and for the domain of \(p\) we have
\[\EqKey{en-eq-1567-5}\sum_{i}\sum_{k}c_{ik}\varepsilon^{i}\pi^{k}=\alpha,\tag{5}\]
where \(\alpha\) denotes any one of the \(n\) roots that the defining equation has in magnitude or for the domain of \(p\), respectively. The series determined in this way is to be called \Sp{the \(p\)-adic representation of the algebraic number} \(\alpha\). It is clear that the values in magnitude of the \(ef\) coefficients \(c_{ik}\) can be varied in many ways; each time, however, we get a \(p\)-adic representation of the number \(\alpha\) that agrees with the one just given both in magnitude and for the domain of \(p\).

If we now substitute the \(p\)-adic series for the coefficients \(c_{ik}\) in \Go{en-eq-1567-5}{(5)} and then arrange the series in powers of \(p\) and of \(\pi\), we get a representation of \(\alpha\):
\[\EqKey{en-eq-1568-5a}\alpha=\sum_{k=0}^{e-1}\sum_{l=0}^{\infty}A_{kl}(\varepsilon,i)\pi^{k}p^{l}.\tag{5a}\]
Here the coefficients \(A_{kl}(\varepsilon,i)\) are numbers of the coefficient field \(K(\varepsilon)\) with real or complex coefficients, integral modulo \(p\). Thus we get, to begin with, a series that converges unconditionally both in magnitude and for the domain of \(p\), and proceeds in integral powers of the prime number \(p\) \Sp{and} of the algebraic number \(\pi\sim p^{\frac{1}{e}}\). \NFolio{HN08}{329}It is now easy to derive from this series another one for \(\alpha\) that proceeds in integral powers of \(\pi\) \Sp{alone}.

Suppose first that \(\pi\) satisfies a \Sp{pure} equation of degree \(e\),
\[\pi^{e}-pC_e(\varepsilon)=0,\tag{6}\]
in which \(C_e(\varepsilon)\) is an ordinary integer of \(K(\varepsilon)\) but a unit modulo \(p\). Then of course it follows that
\[p^{l}=\frac{\pi^{le}}{(C_e(\varepsilon))^{l}}\quad (l=0,1,2,\ldots),\tag{6a}\]
and substituting these values in \Go{en-eq-1568-5a}{(5a)} gives a series for \(\alpha\) arranged in increasing powers of \(\pi\) alone:
\[\EqKey{en-eq-1569-6b}\alpha=\varepsilon_r\pi^{r}+\varepsilon_{r+1}\pi^{r+1}+\cdots.\tag{6b}\]
Its coefficients \(\varepsilon_i\) are ordinary numbers of the field \(K(\varepsilon,i)\) that are integral modulo \(p\), and this series too converges, both in magnitude and for the domain of \(p\), to the roots \(\alpha\) of the defining equation chosen earlier.

We get exactly the same simple result when the number \(\pi\), as an \(e\)th root of \(p\), is defined by a more general Eisenstein equation:
\[\pi^{e}-p(C_1(\varepsilon)\pi^{e-1}+C_2(\varepsilon)\pi^{e-2}+\cdots+C_e(\varepsilon))=\pi^{e}-p\varphi(\varepsilon,\pi)=0.\tag{6c}\]
Here, then, \(\varphi(\varepsilon,\pi)\) denotes a polynomial in \(\varepsilon\) and \(\pi\) with ordinary integer coefficients. By the theorem proved on p. 208, this occurs only in the exceptional case in which \(e\) is divisible by \(p\). Here, solving for \(p\) gives
\[p=\frac{\pi^{e}}{\varphi(\varepsilon,\pi)},\tag{6d}\]
or, if \(\Phi(\varepsilon,\pi)\) denotes the complementary factor of \(\varphi(\varepsilon,\pi)\) for which \(\varphi(\varepsilon,\penalty300 \pi)\Phi(\varepsilon,\penalty300 \pi)=n(\varphi(\varepsilon,\penalty300 \pi))=m\),
\[p=\frac{\pi^{e}\cdot\Phi(\varepsilon,\pi)}{m},\tag{6e}\]
where \(\frac{\Phi(\varepsilon,\pi)}{m}\) denotes a polynomial in \(\varepsilon\) and \(\pi\) with ordinary rational factors that are integral modulo \(p\), since, after all, \(\varphi(\varepsilon,\pi)\) is an algebraic, and hence \(m=n(\varphi(\varepsilon,\pi))\) a rational, unit modulo \(p\). If we now substitute this value of \(p\) in \Go{en-eq-1568-5a}{(5a)} and again arrange the result in powers of \(\pi\), we get the representation \Go{en-eq-1569-6b}{(6b)} above for \(\alpha\) in this case too.

In just the same way, every other number \(\beta=\psi(\alpha)\) in the field \(K(\alpha)\) can be expanded in a series in increasing integral powers of \(\pi\), \NFolio{HN08}{330}whose coefficients are numbers of the field \(K(\varepsilon, i)\) integral modulo \(p\), and which converges to \(\psi(\alpha)\) both in magnitude and for the domain of \(p\). Indeed, we can always suppose that \(\beta\) is represented in the form
\[\beta = a_0 + a_1\alpha + a_2\alpha^2 + \cdots + a_{n-1}\alpha^{n-1}\]
with ordinary rational numbers as coefficients, and substituting the series \Go{en-eq-1569-6b}{(6b)} for \(\alpha\) gives the desired series for \(\beta\) at once.

Thus if \(\alpha = \varepsilon_r\pi^r + \varepsilon_{r+1}\pi^{r+1} + \cdots\) is the \(p\)-adic representation of a root of the defining equation \(F(x) = 0\), then all the numbers \(\beta\) of the field \(K(\alpha)\) can be expanded in convergent algebraic power series
\[\beta = \sum_{\lambda} \overline{\varepsilon}_{\lambda}\pi^{\lambda}\]
in such a way that the series represent these numbers both in magnitude and for the domain of \(\mathfrak{p}\).

From the theorem just proved I draw an important conclusion. Let
\[\EqKey{en-eq-1573-7}\beta = g(\alpha),\quad \gamma = h(\alpha), \cdots \delta = k(\alpha) \tag{7}\]
be any rational functions of \(\alpha\) with ordinary rational numbers as coefficients, that is, any algebraic numbers in the field \(K(\alpha)\) generated by \(\alpha\). Then, first of all, we have the following theorem:

Every rational equation
\[\EqKey{en-eq-1574-8}\varphi(\beta, \gamma, \cdots \delta) = 0 \tag{8}\]
with rational numbers as coefficients between any number of elements of the field \(K(\alpha)\) remains valid when taken as an equation for the domain of \(\mathfrak{p}\); and conversely, if such an equation
\[\varphi(\beta, \gamma, \cdots \delta) = 0 \quad (\mathfrak{p}) \tag{8a}\]
holds for the domain of \(\mathfrak{p}\), the same equation is satisfied in magnitude.

For suppose that equation \Go{en-eq-1574-8}{(8)} holds in magnitude, and substitute in it the expressions \Go{en-eq-1573-7}{(7)} in terms of \(\alpha\) for the numbers \(\beta\), \(\gamma\), \(\ldots\) \(\delta\). Its left-hand side becomes a rational function of \(\alpha\) with ordinary rational numbers as coefficients, which in its reduced form we will denote by \(\Phi(\alpha)\). Because the defining equation \Go{en-eq-1565-1}{(1)} for \(\alpha\) is irreducible in the domain of the rational numbers, the equation \(\Phi(\alpha) = 0\) can hold only if \NFolio{HN08}{331}the function \(\Phi(x)\) is divisible by \(F(x)\), that is, only if there is an identity in the variable \(x\),
\[\EqKey{en-eq-1575-9}\Phi(x) = F(x)G(x), \tag{9}\]
in which \(G(x)\) denotes a rational function of \(x\) with rational numbers as coefficients whose denominator is not divisible by \(F(x)\). This identity between the three functions remains valid for the domain of \(p\), as follows at once from the theorem proved at the bottom of p. 46; for that equation holds only if the \Sp{rational} numerical coefficients of corresponding powers of \(x\) on the left and right are equal. If we now substitute the \(p\)-adic series \(\alpha\) in \Go{en-eq-1569-6b}{(6b)} for \(x\) again in the equation for the domain of \(p\) that follows from \Go{en-eq-1575-9}{(9)},
\[\Phi(x) = F(x)G(x) \quad (p), \tag{9a}\]
it becomes an equation for the domain of the prime divisor \(\mathfrak{p}\) belonging to \(\alpha\). If we also note that \(F(\alpha)\) is zero for the domain of \(\mathfrak{p}\), we get, for the domain of this prime divisor too,
\[\Phi(\alpha) = \varphi(g(\alpha), h(\alpha), \cdots k(\alpha)) = \varphi(\beta, \gamma, \cdots \delta) = 0 \quad (\mathfrak{p}), \tag{9b}\]
and this proves the first part of our assertion.

Conversely, suppose that for the numbers \(\beta\), \(\gamma\), \(\ldots\) \(\delta\) a rational equation with rational coefficients holds for the domain of \(\mathfrak{p}\):
\[\varphi(\beta, \gamma, \cdots \delta) = \varphi(g(\alpha), h(\alpha), \cdots k(\alpha)) = \Phi(\alpha) = 0 \quad (\mathfrak{p}).\]
Then the two rational equations with \Sp{rational} numerical coefficients,
\[\Phi(x) = 0,\quad F(x) = 0 \quad (p),\]
have a common root \(x = \alpha\); that is, the two functions \(\Phi(x)\) and \(F(x)\) have a greatest common divisor for the domain of \(p\). Since it is found from \(F(x)\) and \(\Phi(x)\) by the Euclidean algorithm, that is, by rational operations, it too has \Sp{rational} numerical coefficients. But even for the domain of \(p\), \(F(x)\) cannot split into factors of lower degree with \Sp{rational} coefficients, since from such an equation giving a decomposition for the domain of \(p\),
\[F(x) = f(x)g(x) \quad (p),\]
the theorem just cited would give the same decomposition \Sp{in magnitude}, contrary to the assumption that \(F(x)\) is indecomposable. Thus \(\Phi(x)\) must be divisible by \(F(x)\) for the domain of \(p\), and the equation
\[\Phi(x) = F(x)G(x) \quad (p), \tag{10}\]
in which \(G(x)\) likewise has rational coefficients, again remains \NFolio{HN08}{332}valid if we consider it not for the domain of \(p\) but in magnitude. If we substitute \(\alpha\) for \(x\) again in the resulting equation
\[\Phi(x) = F(x)G(x), \tag{10a}\]
we get, in magnitude as well,
\[\Phi(\alpha) = \varphi(g(\alpha), h(\alpha), \cdots k(\alpha)) = \varphi(\beta, \gamma, \cdots \delta) = 0,\]
and this completes the proof of our theorem.

According to the theorem just proved, a rational polynomial equation for the numbers \(\beta_1\), \(\gamma_1\), \(\ldots\) \(\delta_1\) of a field \(K(\alpha_1)\) of order \(n\),
\[\EqKey{en-eq-1577-11}\varphi(\beta_1, \gamma_1, \cdots \delta_1) = \varphi(g(\alpha_1), h(\alpha_1), \cdots k(\alpha_1)) = \Phi(\alpha_1) = 0, \tag{11}\]
holds in magnitude, or for the domain of \(p\), if and only if the rational function \(\Phi(x)\) is divisible by the irreducible function \(F(x)\) that forms the left-hand side of the defining equation \Go{en-eq-1565-1}{(1)}. If we now substitute into the resulting equation
\[\Phi(x) = F(x)G(x)\]
one of the \(n\) roots that this defining equation has in magnitude, or one of the \(n\) roots that it has for the domain of \(p\), the right-hand side of \Go{en-eq-1577-11}{(11)}, and hence the left-hand side as well, becomes zero. But substituting such a root makes the numbers
\[\beta_i = g(\alpha_i),\quad \gamma_i = h(\alpha_i), \cdots \delta_i = k(\alpha_i)\]
the conjugates of \(\beta_1\), \(\gamma_1\), \(\ldots\) \(\delta_1\) in the field \(K(\alpha_i)\) conjugate to \(K(\alpha_1)\). Equation \Go{en-eq-1577-11}{(11)} thus gives the following important theorem:

Every rational equation with rational coefficients
\[\varphi(\beta_1, \gamma_1, \cdots \delta_1) = 0 \quad (p) \quad (\text{or } \varphi(\beta_1, \gamma_1, \cdots \delta_1) = 0)\]
that holds for the domain of \(p\) (or in magnitude) between algebraic numbers of the field \(K(\alpha_1)\) remains valid when considered in magnitude (for the domain of \(p\)), and it also remains valid when the algebraic numbers are replaced by their \(n\) conjugates.

\Head{\SecKey{B12-s2}\HeadMark{B12-h1579}{§ 2. Galois Fields. A Study of the Numbers of a Galois Field in Magnitude and for the Domain of a Prime Number p}§ 2. Galois Fields. A Study of the Numbers of a Galois Field in Magnitude and for the Domain of a Prime Number \(p\).}
From the theorem proved in the previous section I will now derive a very remarkable theorem, which I will at first state and prove only for the most important case, in which the conjugate fields
\[K(\alpha_1), K(\alpha_2), \ldots K(\alpha_n) \tag{1a}\]
defined by the \(n\) roots \(\alpha = \alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) of the irreducible defining equation \NFolio{HN08}{333}\[\EqKey{en-eq-1580-1}F(x) = (x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n) = 0 \tag{1}\]
are identical to one another. In this case, to which the most general case will easily be reduced, I call the field generated by any one of the \(n\) roots \Sp{a Galois field}. The laws of algebra and arithmetic in such a domain are much simpler, and the great advance that higher algebra and higher arithmetic alike owe to the brilliant mathematician \Sp{Évariste Galois} (d. 1832), sadly taken from science far too soon, at barely 20 years of age, rests essentially on his having taught us to reduce the study of the most general fields to the study of these Galois fields. Accordingly, the theory of the Galois field will come first in the more detailed arithmetical investigation that follows, so the most important algebraic and arithmetical properties of these fields will be discussed briefly here.

If a root \(\alpha_1\) of the irreducible equation \Go{en-eq-1580-1}{(1)} is to define a Galois field, all \(n-1\) conjugate roots \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_n\) must belong to the field \(K(\alpha_1)\) and hence be rational polynomials in \(\alpha_1\). This necessary condition is also sufficient for \(K(\alpha_1)\) to be a Galois field. Indeed, if, for example, \(\alpha_i\) is a rational polynomial in \(\alpha_1\), so is every number \(\psi(\alpha_i)\) of the field \(K(\alpha_i)\); and since both fields have degree \(n\), they are identical. Since \(\alpha_1\) therefore also belongs to \(K(\alpha_i)\), it too can be expressed as a rational polynomial in \(\alpha_i\).

An irreducible equation all of whose roots can be expressed as rational polynomials in any one of them is to be called \Sp{a Galois equation}.

Thus \(K(\alpha_1)\) is a Galois field if and only if its defining equation \Go{en-eq-1580-1}{(1)} is a Galois equation. Moreover, if \(\beta_1\) is any primitive number of \(K(\alpha_1)\), then \(K(\beta_1) = K(\alpha_1)\) is also a Galois field, so the equation defining \(\beta_1\) must also be a Galois equation.

Thus a field \(K(\alpha_1)\) is a Galois field if and only if each of its primitive numbers satisfies a Galois equation.

A Galois field, for example, is defined by the irreducible equation of degree \(\varphi(p-1)\) \NFolio{HN08}{334}\[g(x) = (x-\overline{\omega}_1)(x-\overline{\omega}_2)\ldots(x-\overline{\omega}_{\sigma}) = 0,\]
which, as indicated in \Go{en-eq-1589-4}{(4)} on p. 84, is satisfied by the \(\sigma = \varphi(p-1)\) primitive \((p-1)\)th roots of unity. For if \(\overline{\omega}\) is any one of them, we have the \(\varphi(p-1)\) equations
\[\overline{\omega}_k = \overline{\omega}^{k'} \quad (k = 1, 2, \cdots \sigma),\]
where \(k'\) runs through the list of the \(\varphi(p-1)\) numbers coprime to \(p-1\).

I will now also call a field \(K(\alpha_1)\) defined by an irreducible equation of degree \(n\),
\[F(x) = 0,\]
\Sp{a Galois field for the domain of the prime number \(p\)} if its conjugates \(K(\alpha_2)\), \(\ldots\) \(K(\alpha_n)\) are identical with \(K(\alpha_1)\) for the domain of \(p\); and likewise an irreducible equation shall \Sp{be called a Galois equation for the domain of this prime number} if its roots are rational polynomials in one of them for the domain of \(p\). We then have the important theorem:

A field is a Galois field for the domain of \(p\) if and only if it has the same property in magnitude, and the corresponding statement holds for Galois equations.

Indeed, first suppose that \(K(\alpha_1)\) is a Galois field in magnitude. Then for the \(n\) conjugate numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\), the following \(n\) rational equations with rational coefficients hold in magnitude:
\[\EqKey{en-eq-1588-2}\alpha_1 = \alpha_1,\quad \alpha_2 = \varphi_2(\alpha_1), \ldots \alpha_n = \varphi_n(\alpha_1). \tag{2}\]
Let the \(n\) roots of the same defining equation \Go{en-eq-1580-1}{(1)} for the domain of \(p\) be denoted for the moment by
\[\EqKey{en-eq-1588-2a}\overline{\alpha}_1, \overline{\alpha}_2, \ldots \overline{\alpha}_n. \tag{2a}\]
I claim that they can always be ordered so that, for the domain of \(p\), they are related to one another by these same equations \Go{en-eq-1588-2}{(2)}, just as the \(n\) numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) are. For let
\[\EqKey{en-eq-1588-3}\sum \varepsilon_{\lambda}^{(1)}\pi^{\lambda} \tag{3}\]
again be a convergent \(p\)-adic series that represents the root \(\alpha_1\) in magnitude and an arbitrary one of the \(n\) \(p\)-adic roots \Go{en-eq-1588-2a}{(2a)} of the same equation for the domain of \(p\). I will then call this last root \Sp{the first of the roots} \Go{en-eq-1588-2a}{(2a)} as well, and now denote it by \(\alpha_1\) too. The series \Go{en-eq-1588-3}{(3)} is then again to be called \Sp{the \(p\)-adic representation of the first root of the defining equation}.

\NFolio{HN08}{335}If we now substitute this series for \(\alpha_1\) in the \(n\) rational functions \(\varphi_i(\alpha_1)\) on the right-hand side of \Go{en-eq-1588-2}{(2)}, we get \(n\) convergent \(p\)-adic series:
\[\EqKey{en-eq-1589-4}\begin{aligned} \alpha_1 &= \alpha_1 = \sum \varepsilon_{\lambda}^{(1)}\pi^{\lambda}, \\ \alpha_2 &= \varphi_2(\alpha_1) = \sum \varepsilon_{\lambda}^{(2)}\pi^{\lambda}, \\ \vdots & \\ \alpha_n &= \varphi_n(\alpha_1) = \sum \varepsilon_{\lambda}^{(n)}\pi^{\lambda}. \end{aligned} \tag{4}\]
By \Go{en-eq-1588-2}{(2)}, these represent the \(n\) distinct roots of the defining equation \Sp{in magnitude}; that is, in magnitude we have, first, in general,
\[\EqKey{en-eq-1589-5}F(\alpha_i) = F(\varphi_i(\alpha_1)) = 0, \tag{5}\]
and second, the product of differences of these \(n\) numbers satisfies the polynomial equation
\[\EqKey{en-eq-1589-5a}\prod_{i}\prod_{k}(\alpha_i-\alpha_k)-D = \prod_{i}\prod_{k}(\varphi_i(\alpha_1)-\varphi_k(\alpha_1))-D = 0, \tag{5a}\]
where \(D\) is the discriminant of the defining equation. Now both the \(n\) polynomial equations \Go{en-eq-1589-5}{(5)} for the series \(\alpha_1\) and equation \Go{en-eq-1589-5a}{(5a)} can hold in magnitude if and only if they are also satisfied for the domain of \(p\), and conversely. Thus the following equations follow for the same series:
\[\EqKey{en-eq-1589-6}F(\varphi_i(\alpha_1)) = 0 \quad (p) \quad (i = 1, 2, \ldots n) \tag{6}\]
\[\EqKey{en-eq-1589-6a}\prod_{i}\prod_{k}(\varphi_i(\alpha_1)-\varphi_k(\alpha_1))-D = 0 \quad (p). \tag{6a}\]
The first \(n\) equations tell us that the \(n\) series \(\varphi_i(\alpha_1)\) are also \(p\)-adic roots of the defining equation, and so are equal for the domain of \(p\) to certain of the numbers \(\overline{\alpha}_l\). The last equation shows that these \(n\) series are distinct from one another for the domain of \(p\), so they must be equal to the \(n\) numbers \(\overline{\alpha}_l\) apart from their order. For if even two of them were equal for the domain of \(p\), their product of differences, and hence by \Go{en-eq-1589-6a}{(6a)} the \Sp{rational} number \(D\), would be zero for the domain of \(p\); so \(D\) would also be zero in magnitude, contrary to the assumption that the defining equation is irreducible. This proves the first half of our assertion.

Now suppose, on the other hand, that \(K(\overline{\alpha}_1)\) is a Galois field for the domain of \(p\), that is, that the \(n\) conjugate fields
\[K(\overline{\alpha}_1), K(\overline{\alpha}_2), \ldots K(\overline{\alpha}_n)\]
\NFolio{HN08}{336}are equal to one another for the domain of \(p\). Then we can show, exactly as on p. 333, that each of the \((n-1)\) conjugate numbers \(\overline{\alpha}_2\), \(\ldots\) \(\overline{\alpha}_n\) is equal for the domain of \(p\) to a rational function of \(\overline{\alpha}_1\) with ordinary integer coefficients, so that the defining equation \Go{en-eq-1580-1}{(1)}, and likewise every equation satisfied by a primitive number \(\overline{\beta}_1\) of \(K(\overline{\alpha}_1)\), must be a Galois equation for the domain of \(p\). Let
\[\EqKey{en-eq-1590-7}\overline{\alpha}_1 = \overline{\alpha}_1, \overline{\alpha}_2 = \overline{\varphi}_2(\overline{\alpha}_1), \ldots \overline{\alpha}_n = \overline{\varphi}_n(\overline{\alpha}_1) \quad (p) \tag{7}\]
be these \(n\) rational equations for the \(n\) numbers \(\overline{\alpha}_i\). If
\[\sum \overline{\varepsilon}_{\lambda}^{(1)}\pi^{\lambda}\]
is again a convergent \(p\)-adic series equal to \(\overline{\alpha}_1\) for the domain of \(p\), while in magnitude it converges to one of the \(n\) roots \Go{en-eq-1588-2}{(2)}, say to \(\alpha_1\), then substituting that series for \(\overline{\alpha}_1\) in \Go{en-eq-1590-7}{(7)} gives \(n\) equations for \(\overline{\alpha}_1\), \(\ldots\) \(\overline{\alpha}_n\):
\[\overline{\alpha}_i = \sum \overline{\varepsilon}_{\lambda}^{(i)}\pi^{\lambda} \quad (i = 1, 2, \ldots n). \tag{7a}\]
These \(n\) series now satisfy the \((n+1)\) equations
\[\begin{gathered} F(\overline{\alpha}_i) = F(\overline{\varphi}_i(\overline{\alpha}_1)) = 0 \quad (p) \quad (i = 1, 2, \ldots n) \\ \prod_{i}\prod_{k}(\overline{\alpha}_i-\overline{\alpha}_k)-D = \prod_{i}\prod_{k}(\overline{\varphi}_i(\overline{\alpha}_1)-\overline{\varphi}_k(\overline{\alpha}_1))-D = 0 \quad (p). \end{gathered} \tag{7b}\]
for the domain of \(p\). Since these rational polynomial equations for \(\overline{\alpha}_1\) can again hold for the domain of \(p\) only if they are also satisfied in magnitude, it follows from them, exactly as before, that the \(n\) series \(\sum \overline{\varepsilon}_{\lambda}^{(i)}\pi^{\lambda}\) in \((7^{\text{a}})\) are equal in magnitude to the \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) of the equation apart from their order, and this completes the proof of our theorem.

If
\[\EqKey{en-eq-1591-8}\sum_{\lambda} \varepsilon_{\lambda}^{(1)}\pi^{\lambda} \tag{8}\]
is a convergent \(p\)-adic series that converges in magnitude to \(\alpha_1\) and for the domain of \(p\) to an arbitrarily chosen but fixed \(p\)-adic root of the defining equation, then the series found in \Go{en-eq-1589-4}{(4)},
\[\EqKey{en-eq-1591-8a}\sum \varepsilon_{\lambda}^{(i)}\pi^{\lambda} \quad (i = 1, 2, \ldots n), \tag{8a}\]
represent the real or complex numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) in magnitude, while for the domain of \(p\) they converge to the \(n\) \(p\)-adic roots \(\overline{\alpha}_1\), \(\overline{\alpha}_2\), \(\ldots\) \(\overline{\alpha}_n\) in a definite order. In \NFolio{HN08}{337}this order the \(n\) \(p\)-adic roots of the defining equation will from now on also be denoted by
\[\alpha_1, \alpha_2, \ldots \alpha_n,\]
and
\[\alpha_i = \sum \varepsilon_{\lambda}^{(i)}\pi^{\lambda}\]
is in general to be called \Sp{the \(p\)-adic representation of the \(i\)th root of our equation} \(F(x) = 0\). Since the \(p\)-adic root that the first series \Go{en-eq-1591-8}{(8)} is to represent can be chosen arbitrarily from the \(n\) \(p\)-adic roots \(\overline{\alpha}_1\), \(\overline{\alpha}_2\), \(\ldots\) \(\overline{\alpha}_n\), there are exactly \(n\), and only \(n\), such \(p\)-adic representations \Go{en-eq-1591-8a}{(8a)} of those \(n\) roots, and thus there are always \(n\), and only \(n\), ways of matching the roots
\[\alpha_1, \alpha_2, \ldots \alpha_n \text{ and } \overline{\alpha}_1, \overline{\alpha}_2, \ldots \overline{\alpha}_n.\]
It makes no difference which of these we take as the basis for what follows, since, as will be proved shortly, equations \Go{en-eq-1589-6}{(6)} and \Go{en-eq-1589-6a}{(6a)}, which hold between the roots both in magnitude and for the domain of \(p\), and all the other rational polynomial equations, which are of course consequences of these, are the same for each of these \(n\) matchings. From now on we will suppose that one of these matchings has been chosen arbitrarily but fixed and is kept throughout the rest of the investigation.

Now suppose that a rational equation
\[\varphi(\alpha_1, \alpha_2, \ldots \alpha_n) = 0 \tag{9}\]
with ordinary rational numbers as coefficients holds between the \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) of a Galois equation. Then, by the theorem proved on p. 330, it remains valid for the domain of any arbitrary prime number \(p\), and conversely, if such an equation holds for the domain of any one prime number \(p\), it is valid in magnitude and for every other prime number \(q\). This gives the fundamental theorem already pointed out at the beginning of this section:

If
\[F(x) = 0\]
is an arbitrary Galois equation of degree \(n\), its \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) can always be expanded in convergent \(p\)-adic series that satisfy the equation both in magnitude and for the domain of \(p\), in such a way, moreover, that every rational equation
\[\varphi(\alpha_1, \alpha_2, \ldots \alpha_n) = 0\]
\NFolio{HN08}{338}with rational coefficients that holds between them in magnitude is also satisfied for the domain of \(p\), and conversely.

If in the \((n+1)\) equations
\[F(\varphi_i(\alpha_1)) = 0,\quad \prod_{i}\prod_{k}(\varphi_i(\alpha_1)-\varphi_k(\alpha_1))-D = 0, \tag{10}\]
valid both in magnitude and for the domain of \(p\), we replace \(\alpha_1\) in turn by the \(n\) conjugate roots \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\), then by the theorem proved on p. 332 they remain valid. The resulting equations
\[F(\varphi_i(\alpha_l)) = 0,\quad \prod\prod(\varphi_i(\alpha_l)-\varphi_k(\alpha_l))-D = 0 \tag{10a}\]
show that the \(n\) numbers
\[\alpha_l, \varphi_2(\alpha_l), \ldots \varphi_n(\alpha_l)\]
are \(n\) distinct roots of the defining equation, both in magnitude and for the domain of \(p\), so that they differ from the roots \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) only in their order. Thus, for example, in magnitude we have
\[\varphi_2(\alpha_l) = \alpha_m, \tag{10b}\]
and by the theorem proved at the bottom of the previous page every such rational equation between two roots also remains valid for the domain of \(p\).

So if in the \(n\) roots
\[\alpha_1 = \alpha_1, \alpha_2 = \varphi_2(\alpha_1), \ldots \alpha_n = \varphi_n(\alpha_1)\]
we replace \(\alpha_1\) in turn by \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_n\), these \(n\) roots undergo a definite permutation each time, and always the same one in magnitude as for the domain of the prime number \(p\).

Let
\[\EqKey{en-eq-1596-11}\begin{aligned} \pi_0 &= (\alpha_1, \alpha_2, \alpha_3, \ldots \alpha_n) \\ \pi_1 &= (\alpha_{1'}, \alpha_{2'}, \alpha_{3'}, \ldots \alpha_{n'}) \\ \vdots & \\ \pi_{n-1} &= (\alpha_{1(n-1)}, \alpha_{2(n-1)}, \alpha_{3(n-1)}, \ldots \alpha_{n(n-1)}) \end{aligned} \tag{11}\]
be these \(n\) permutations. Then, in general, the indices
\[1^{(i)}, 2^{(i)}, \ldots n^{(i)}\]
that occur in \(\pi_i\) are the \(n\) numbers \(1\), \(2\), \(\ldots\) \(n\) in a definite permutation, and in particular \(1^{(i)} = i\).

\Sp{These \(n\) permutations form a group}; that is, two permutations \(\pi_i\) \NFolio{HN08}{339}and \(\pi_k\) applied in succession give another permutation \(\pi_l\) from the list \Go{en-eq-1596-11}{(11)}, so we always have an equation
\[\pi_i\pi_k = \pi_l.\]
Indeed, \(\pi_i\) and \(\pi_k\) correspond to replacing \(\alpha_1\) by \(\alpha_i\) and \(\alpha_1\) by \(\alpha_k\), respectively. Since in the second permutation each of the \(n\) roots is exchanged for another, under \(\pi_k\) the root \(\alpha_i\) goes to a definite other root \(\alpha_l\). Thus applying \(\pi_i\) and \(\pi_k\) in succession means changing \(\alpha_1\) into \(\alpha_i\) and then \(\alpha_i\) into \(\alpha_l\), or, what comes to the same thing, taking \(\alpha_1\) to \(\alpha_l\); so the permutation \(\pi_i\pi_k\) agrees with \(\pi_l\). The \(n\) permutations \Go{en-eq-1596-11}{(11)} thus really do form a group, which is called \Sp{the group of the Galois field} \(K(\alpha)\).

Every rational equation with rational coefficients
\[\varphi(\alpha_1, \alpha_2, \ldots \alpha_n) = 0 \tag{12}\]
that holds in magnitude between the \(n\) roots \(\alpha\) remains valid for the domain of \(p\), and conversely. By the theorem proved on p. 332, it also remains valid when we express all the roots in terms of one of them, say \(\alpha_1\), and then replace \(\alpha_1\) in turn by \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_n\). So from that one equation we get the following \(2n\) others:
\[\EqKey{en-eq-1598-12a}\begin{gathered} \varphi(\alpha_{1(k)}, \alpha_{2(k)}, \ldots \alpha_{n(k)}) = 0 \quad (p),\quad \varphi(\alpha_{1(k)}, \ldots \alpha_{n(k)}) = 0 \\ (k = 0, 1, \cdots n-1). \end{gathered} \tag{12a}\]

Every rational equation with rational coefficients that holds between the \(n\) roots of a Galois equation in magnitude or for the domain of an arbitrary prime number remains valid in both senses when we apply all \(n\) permutations of the corresponding Galois group to the \(n\) roots.

Suppose we match the first root \(\alpha_1\) that the defining equation has in magnitude, once with the \(p\)-adic root \(\overline{\alpha}_1\) and another time with a different \(p\)-adic root \(\overline{\alpha}_i\) of the same defining equation for the domain of \(p\). Then for the \(p\)-adic expansions of the \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) we get in the first case the series \(\overline{\alpha}_1\), \(\overline{\alpha}_2\), \(\ldots\) \(\overline{\alpha}_n\), and in the other case the same series but in the permutation
\[\pi_i = (\overline{\alpha}_{1(i)}, \overline{\alpha}_{2(i)}, \ldots \overline{\alpha}_{n(i)}),\]
which we get from the first by substituting \(\overline{\alpha}_i\) for \(\overline{\alpha}_1\). If we make the same substitution in the \(n\) \(p\)-adic equations that, by the theorem just proved, follow from an equation \NFolio{HN08}{340}\[\varphi(\overline{\alpha}_1, \overline{\alpha}_2, \ldots \overline{\alpha}_n) = 0 \quad (p)\]
between the \(n\) \(p\)-adic roots of the defining equation by applying the permutations \(\pi_0\), \(\pi_1\), \(\ldots\) \(\pi_{n-1}\) of the Galois group, and note that the resulting permutations \((\pi_i\pi_0, \pi_i\pi_1, \ldots \pi_i\pi_{n-1})\) agree with the preceding ones apart from their order, we see

\noindent that the \(2n\) equations \Go{en-eq-1598-12a}{(12a)}, which necessarily follow from any one of them, are quite independent of the choice of \(p\)-adic expansion of the first root \(\alpha_1\), since each of the \(n\) possible expansions gives the same \(n\) equations for the domain of \(p\).

\Head{\SecKey{B12-s3}\HeadMark{B12-h1602}{§ 3. A Study of the Numbers of an Arbitrary Field in Magnitude and for the Domain of p}§ 3. A Study of the Numbers of an Arbitrary Field in Magnitude and for the Domain of \(p\).}
The results found in the previous section for Galois fields can now easily be established for entirely arbitrary algebraic fields as well. This follows from the fact, which I will now prove, that every algebraic field is either itself a Galois field or a subfield of one, so that every algebraic number \(\beta_1\) can be regarded as a primitive or a nonprimitive number of a Galois field. Now by the results of the previous section, all the numbers \(\beta_1\) of a Galois field \(K(\alpha_1)\), along with their conjugates, can be expanded in convergent \(p\)-adic series so that every equation between them that holds in magnitude is also satisfied for the domain of \(p\), and conversely. This gives the desired proof for arbitrary algebraic numbers as well. I will therefore now prove the algebraic theorem just mentioned.

Let
\[f(x) = (x-\beta_1)(x-\beta_2)\ldots(x-\beta_{\nu}) = 0 \tag{1}\]
be an arbitrary irreducible equation of degree \(\nu\) with rational numbers as coefficients, and suppose that none of its roots generates a Galois field. Then I consider the field
\[K(\beta_1, \beta_2, \ldots \beta_{\nu}),\]
generated by the \(\nu\) conjugate numbers \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) \Sp{together}, and thus made up of all rational functions of these \(\nu\) numbers with rational numbers as coefficients. I now claim that this is a Galois field containing each of the \(\nu\) conjugate fields \(K(\beta_i)\) as a subfield.

\NFolio{HN08}{341}First, it is easy to see that in the field generated by the \(\nu\) numbers
\[\beta_1, \beta_2, \ldots \beta_{\nu}\]
a primitive number \(\alpha_1\) can be chosen in infinitely many ways so that all the numbers of the field can be expressed rationally in terms of \(\alpha_1\), that is, so that
\[K(\beta_1, \beta_2, \ldots \beta_{\nu}) = K(\alpha_1).\]
Indeed, let
\[\overline{\alpha}_1 = x_1\beta_1 + x_2\beta_2 + \cdots + x_{\nu}\beta_{\nu} \tag{2}\]
first be a homogeneous linear function of the \(\nu\) conjugate numbers \(\beta_i\) with indeterminate coefficients \(x_i\), and let
\[\overline{\alpha}_k = x_1\beta_{1(k)} + x_2\beta_{2(k)} + \cdots + x_{\nu}\beta_{\nu(k)} \quad (k = 1, 2, \ldots \nu!) \tag{2a}\]
be the \(\nu!\) forms we get from \(\overline{\alpha}_1\) when we permute the \(\nu\) elements \(\beta_i\) in all \(\nu!\) possible ways. For indeterminate \(x_i\) these forms are all distinct, because no two of the roots \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) are equal. Then every symmetric function
\[S(\overline{\alpha}_1, \overline{\alpha}_2, \ldots \overline{\alpha}_{\nu!})\]
of these \(\nu!\) forms \(\overline{\alpha}_k\) is also a symmetric function of \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\), because any permutation of the \(\beta_i\) among themselves simply permutes the forms \(\overline{\alpha}_k\); so every such function is a rational function of the indeterminates \(x_1\), \(\ldots\) \(x_{\nu}\) with rational numbers as coefficients. In particular, the discriminant
\[D(\overline{\alpha}_1, \ldots \overline{\alpha}_{\nu!}) = \prod_{i}\prod_{k}(\overline{\alpha}_i-\overline{\alpha}_k) \tag{3}\]
of these \(\nu!\) forms is a homogeneous polynomial in the \(x_1\), \(\ldots\) \(x_{\nu}\) with rational numbers as coefficients, and is nonzero for indeterminate \(x_k\), since, by the remark just made about the \(\beta_i\), none of the differences \(\overline{\alpha}_i-\overline{\alpha}_k\) can be zero for indeterminate \(x_h\).

Thus, since \(D(\overline{\alpha}_1, \overline{\alpha}_2, \ldots \overline{\alpha}_{\nu!})\) is a homogeneous polynomial in the indeterminates \(x_1\), \(x_2\), \(\ldots\) \(x_{\nu}\) that does not vanish identically, we can, as is well known\Fn{Cf., for example, Weber, Algebra, 2nd ed., vol. I, § 43.}, choose integer values for the quantities \(x_i\) in infinitely many ways so that this discriminant too is nonzero. Let
\[\EqKey{en-eq-1606-4}x_1 = a_1, x_2 = a_2, \ldots x_{\nu} = a_{\nu} \tag{4}\]
be one such choice, and \NFolio{HN08}{342}let
\[\begin{aligned} \alpha_1 &= a_1\beta_1 + a_2\beta_2 + \cdots + a_{\nu}\beta_{\nu} \\ \alpha_2 &= a_1\beta_{1(2)} + a_2\beta_{2(2)} + \cdots + a_{\nu}\beta_{\nu(2)} \\ \vdots & \\ \alpha_{\nu!} &= a_1\beta_{1(\nu!)} + a_2\beta_{2(\nu!)} + \cdots + a_{\nu}\beta_{\nu(\nu!)} \end{aligned} \tag{5}\]
be the \(\nu!\) numbers of the field \(K(\beta_1, \beta_2, \ldots \beta_{\nu})\) that this substitution \Go{en-eq-1606-4}{(4)} gives from \(\overline{\alpha}_1\), \(\ldots\) \(\overline{\alpha}_{\nu!}\). Then these numbers too are all distinct, and together they satisfy an equation of degree \((\nu!)\):
\[\EqKey{en-eq-1606-6}G(t) = (t-\alpha_1)(t-\alpha_2)\ldots(t-\alpha_{\nu!}) = 0. \tag{6}\]
Its coefficients, as symmetric functions of the \(\alpha_k\) and hence also of \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\), are ordinary rational numbers.

I now claim that the number \(\alpha_1\) found in this way is a \Sp{primitive} number of the field \(K(\beta_1, \beta_2, \ldots \beta_{\nu})\); that is, every other number \(\Theta(\beta_1, \beta_2, \ldots \beta_{\nu})\) of this field can be expressed rationally in terms of \(\alpha_1\). Indeed, let
\[\Theta_1, \Theta_2, \ldots \Theta_{\nu!}\]
be the values that \(\Theta(\beta_1, \beta_2, \ldots \beta_{\nu})\) takes under all \(\nu!\) permutations of the \(\nu\) numbers \(\beta_i\). Then
\[\chi(t) = G(t)\left\{\frac{\Theta_1}{t-\alpha_1} + \frac{\Theta_2}{t-\alpha_2} + \cdots + \frac{\Theta_{\nu!}}{t-\alpha_{\nu!}}\right\} \tag{7}\]
is a polynomial in the variable \(t\) with ordinary rational numbers as coefficients, since, of course, the linear factors in the denominators cancel against \(G(t)\) and \(\chi(t)\) is symmetric in \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\).

If we put \(t = \alpha_1\) in this equation and note that all the products \(G(t)\frac{\Theta_i}{t-\alpha_i}\) then vanish except the first, which becomes \(G'(\alpha_1)\Theta_1\), we get the following rational expression in terms of \(\alpha_1\) for the arbitrarily chosen number \(\Theta_1\) of the field \(K(\beta_1, \ldots \beta_{\nu})\):
\[\Theta_1 = \frac{\chi(\alpha_1)}{G'(\alpha_1)}.\]
This expression is not indeterminate, because
\[G'(\alpha_1) = \prod_{k=2}^{\nu!}(\alpha_1-\alpha_k)\]
is certainly nonzero. It follows that we do indeed have
\[K(\beta_1, \beta_2, \ldots \beta_{\nu}) = K(\alpha_1).\]

\NFolio{HN08}{343}I now claim, secondly, that \(K(\alpha_1)\) is a Galois field; that is, all the conjugates of \(\alpha_1\) can be expressed rationally in terms of \(\alpha_1\). Let
\[g(t) = (t-\alpha_1)(t-\alpha_1')\ldots(t-\alpha_1^{(n-1)}) = 0\]
be the irreducible equation satisfied by the algebraic number \(\alpha_1\) and its conjugates \(\alpha_1'\), \(\ldots\) \(\alpha_1^{(n-1)}\). Then the two equations \(g(t) = 0\) and \(G(t) = 0\) in \Go{en-eq-1606-6}{(6)} have the root \(\alpha_1\) in common, so they must have a common divisor; and since \(g(t)\) is irreducible, \(G(t)\) must be divisible by \(g(t)\). From the resulting equation
\[G(t) = g(t)H(t)\]
it now follows that the conjugates \(\alpha_1'\), \(\ldots\) \(\alpha_1^{(n-1)}\) of \(\alpha_1\) must be certain of the numbers \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_{\nu!}\). Let the notation be chosen so that \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) are these conjugate numbers. Now each of the numbers
\[\alpha_i = a_1\beta_{1(i)} + a_2\beta_{2(i)} + \cdots + a_{\nu}\beta_{\nu(i)} \quad (i = 1, 2, \ldots n)\]
belongs to the field \(K(\beta_1, \ldots \beta_{\nu})\), and by the proof just given this field agrees with \(K(\alpha_1)\). It follows that
\[K(\alpha_1) = K(\beta_1, \beta_2, \ldots \beta_{\nu})\]
really is a Galois field and contains the \(\nu\) conjugate fields \(K(\beta_i)\) as subfields.

Now let \(\beta_1\) be an arbitrary algebraic number of degree \(\nu\); let \(\beta_2\), \(\beta_3\), \(\ldots\) \(\beta_{\nu}\) denote the conjugates of \(\beta_1\), and let
\[\EqKey{en-eq-1610-8}f(x) = (x-\beta_1)(x-\beta_2)\ldots(x-\beta_{\nu}) = 0 \tag{8}\]
now be the irreducible equation satisfied by the numbers \(\beta_i\). I then consider the corresponding Galois field \(K(\beta_1, \beta_2, \ldots \beta_{\nu})\), of degree, say, \(n\), and denote by \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) any primitive number of that field and its conjugates. I now think of \(\alpha_1\) as represented by the corresponding series
\[\EqKey{en-eq-1610-9}\alpha_1 = \sum \varepsilon_{\lambda}\pi^{\lambda} \tag{9}\]
both in magnitude and for the domain of \(p\). Since the \(\nu\) numbers \(\beta_i\) are rational polynomials \(\psi_i(\alpha_1)\) in \(\alpha_1\), substituting the series \Go{en-eq-1610-9}{(9)} above for \(\alpha_1\) in the \(\nu\) equations
\[\beta_1 = \psi_1(\alpha_1), \beta_2 = \psi_2(\alpha_1), \ldots, \beta_{\nu} = \psi_{\nu}(\alpha_1) \tag{10}\]
gives \(\nu\) \(p\)-adic series
\[\EqKey{en-eq-1610-11}\beta_i = \sum \delta_{\lambda}^{(i)}\pi^{\lambda} \quad (i = 1, 2, \ldots \nu) \tag{11}\]
\NFolio{HN08}{344}for those numbers, such that every rational polynomial equation between them that holds in magnitude is also satisfied for the domain of \(p\), and conversely. Now since \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) satisfy the \((\nu+1)\) rational equations
\[\EqKey{en-eq-1610-12}f(\beta_i) = 0,\quad \prod_{i}\prod_{k}(\beta_i-\beta_k)-D = 0, \tag{12}\]
in which \(D\) is the discriminant of the defining equation \Go{en-eq-1610-8}{(8)}, substituting the \(\nu\) series \Go{en-eq-1610-11}{(11)} for \(\beta_1\), \(\ldots\) \(\beta_{\nu}\) in these equations shows that the series represent the \(\nu\) distinct roots of equation \Go{en-eq-1610-8}{(8)}, both in magnitude and for the domain of \(p\). More generally, if
\[\chi(\beta_1, \beta_2, \ldots \beta_{\nu}) = 0 \tag{12a}\]
is any rational polynomial equation between the \(\nu\) conjugate numbers \(\beta_i\), it follows from the same theorem that this equation is also satisfied for the domain of \(p\) when we substitute their series \Go{en-eq-1610-11}{(11)} for the numbers \(\beta_i\), and that conversely, if such an equation holds for the domain of \(p\), it is valid when we consider the numbers \(\beta_i\) in magnitude.

If we substitute in the \((\nu+1)\) equations \Go{en-eq-1610-12}{(12)} for the conjugate numbers \(\beta_i\) their rational expressions \(\psi_i(\alpha_1)\) in terms of the primitive number \(\alpha_1\) of the Galois field \(K(\beta_1, \beta_2, \ldots \beta_{\nu})\), then the equations
\[f(\psi_i(\alpha_1)) = 0,\quad \prod_{i}\prod_{k}(\psi_i(\alpha_1)-\psi_k(\alpha_1))-D = 0 \tag{13}\]
remain valid both in magnitude and for the domain of \(p\) when we replace \(\alpha_1\) by the \(n\) conjugate numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\). It follows that the numbers
\[\beta_{1(l)} = \psi_1(\alpha_l), \beta_{2(l)} = \psi_2(\alpha_l), \ldots \beta_{\nu(l)} = \psi_{\nu}(\alpha_l),\]
for \(l = 1, 2, \ldots n\), represent the \(\nu\) numbers \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) in a different order each time, both in magnitude and for the domain of \(p\). This gives \(n\) permutations of these \(\nu\) roots:
\[\begin{aligned} \pi_1 &= (\beta_{1'}, \beta_{2'}, \cdots \beta_{\nu'}) \\ \pi_2 &= (\beta_{1''}, \beta_{2''}, \cdots \beta_{\nu''}) \\ &\vdots \\ \pi_n &= (\beta_{1^{(n)}}, \beta_{2^{(n)}}, \cdots \beta_{\nu^{(n)}}). \end{aligned} \tag{14}\]
The first, \(\pi_1 = (1', 2', \cdots \nu')\), stands for the original ordering \((1, 2, \ldots \nu)\).

\NFolio{HN08}{345}I now claim:

1) The resulting permutations are the same whether the numbers \(\beta_i\) are considered in magnitude or for the domain of \(p\).

2) The \(n\) permutations \(\pi_i\) are all distinct from one another.

3) They form a group; that is, in general we have \(\pi_i\pi_k = \pi_l\).

For if, for example, in magnitude we have
\[\beta_{1''} = \psi_1(\alpha_2) = \beta_i = \psi_i(\alpha_1),\]
then the rational equation with rational coefficients
\[\psi_i(\alpha_1) = \psi_1(\alpha_2)\]
holds between \(\alpha_1\) and \(\alpha_2\). This equation remains valid for the domain of \(p\) if it is satisfied in magnitude, and that proves the first part of our assertion. Second, if, say, the second and third permutations of the \(\beta_i\) were equal, so that
\[\beta_{i''} = \beta_{i'''}, \text{ i.e. } \psi_i(\alpha_2) = \psi_i(\alpha_3) \quad (i = 1, 2, \cdots \nu),\]
then we would also have
\[a_1\beta_{1''} + a_2\beta_{2''} + \cdots + a_{\nu}\beta_{\nu''} = a_1\beta_{1'''} + \cdots + a_{\nu}\beta_{\nu'''},\]
that is, \(\alpha_2 = \alpha_3\), even though \(\alpha_1\) is a primitive number of the Galois field \(K(\alpha)\). Finally, these \(n\) permutations \(\pi_i\) form a group, since they are in one-to-one correspondence with the \(n\) replacements of \(\alpha_1\) by its \(n\) conjugates. I call them \Sp{the Galois group of each of the \(\nu\) conjugate fields} \(K(\beta_i)\).

Now suppose that some rational polynomial equation
\[\EqKey{en-eq-1617-15}\psi(\beta_1, \beta_2, \cdots \beta_{\nu}) = 0 \tag{15}\]
holds between these \(\nu\) conjugate numbers \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) in magnitude or for the domain of \(p\). If we then substitute for the numbers \(\beta_i\) their rational expressions \(\psi_i(\alpha_1)\) in terms of \(\alpha_1\) and then replace \(\alpha_1\) by the \(n\) conjugate numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\), the equation remains valid both in magnitude and for the domain of \(p\). But under these substitutions the roots \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\nu}\) undergo the \(n\) permutations \(\pi_1\), \(\pi_2\), \(\ldots\) \(\pi_n\) of their Galois group; that is, from \Go{en-eq-1617-15}{(15)} we get at once the \(2n\) equations
\[\begin{gathered} \psi(\beta_{1^{(i)}}, \beta_{2^{(i)}}, \cdots \beta_{\nu^{(i)}}) = 0 \quad (p);\quad \psi(\beta_{1^{(i)}}, \beta_{2^{(i)}}, \cdots \beta_{\nu^{(i)}}) = 0 \\ (i = 1, 2, \cdots n), \end{gathered} \tag{15a}\]
and we reach the following conclusion:

All algebraic numbers can always be expanded in convergent \(p\)-adic power series so that every rational equation with rational \NFolio{HN08}{346}numerical coefficients that holds between them in magnitude remains valid for the domain of \(p\) as well, and conversely. Moreover, every such equation remains valid in both senses when we apply all the permutations of the corresponding Galois group to its left-hand side.

Every rational equation between specified algebraic numbers, or every system of such equations, gives an algebraic theorem, and conversely almost every such theorem can be stated as the interpretation of a system of equations of this kind. Similarly, every system of equations for the domain of a real prime number \(p\) gives an arithmetical truth, and conversely the whole arithmetic of algebraic numbers is nothing but the interpretation of all the equations that hold between those numbers for the domain of all real prime numbers. The general theorem we have just found shows that to every algebraic theorem there corresponds an arithmetical truth, and conversely. The investigations in the next volume will be devoted in large part to working out this duality for particular algebraic number fields.

\Center{--- End of the first volume. ---}
\selectlanguage{english}\frenchspacing
\UnitStart{B13}{INDEX}{Index}
\Source{Leipzig and Berlin: Teubner, 1908, pp.~347--349}
\PaperTitle{\NFolio{HN08}{347}Subject Index.}
\Center{(The numbers indicate the page on which the word in question is found, usually printed in spaced type, and is explained.)}
\textbf{A}bsolute value of \(p\)-adic numbers 6, 27.

Addition of \(p\)-adic numbers 24, 128.

Equivalent \(p\)-adic numbers, rational 19.

--- --- --- algebraic 136.

--- systems 253.

Algebraic numbers 96.

--- --- equivalent 101.

--- integers 98, 111, 126, 170.

--- --- for the domain of \(p\) 132, 134.

--- --- modulo \(p\) 119, 167.

--- --- conjugate 97, 103.

Solution of an algebraic equation for the domain of \(p\) 159, 160.

Common inessential divisors of the discriminant 265, 271.

\textbf{B}asis of a field 108.

\textbf{R}epresentation of a number for the domain of a prime number 6.

Different 105.

Discriminant of a function 56.

--- of the product of two functions 60.

--- of an algebraic number 105.

--- of an algebraic system 108.

Divisors of the discriminant, essential and inessential 117, 264.

--- the one belonging to a prime divisor \(\mathfrak{p}\), \(D(\mathfrak{p})\) 215.

--- --- --- --- a power \(\mathfrak{p}^r\), \(D(\mathfrak{p}^r)\) 227.

--- common inessential 265, 271.

Division of \(p\)-adic numbers 29.

Divisors, those belonging to algebraic numbers 168, 171.

--- integral and fractional 171, 172, 175.

--- multiplication and division of 174.

--- their representation in reduced form 175.

--- their representation by algebraic forms 310.

--- --- --- by two-term forms 316.

--- of an ideal 320.

\textbf{U}nits, rational, for the domain of \(p\) 6, 21.

--- algebraic 101.

--- --- for the domain of \(p\) 135.

Unit form 252.

Identity system 247.

Roots of unity, \((p-1)\)th 83.

--- --- \(p\)-adic 80.

--- \((p^f-1)^{\text{te}}\) 186.

--- primitive \((p-1)\)th 82, 83.

--- --- \((p^f-1)^{\text{te}}\) 188.

Eisenstein functions 75.

Supplementary field 295.

Supplementary theorem in the theory of power residues 89.

Euclidean algorithm for finding the greatest common divisor 52.

Proof of the existence of the \(p\)-adic roots of an equation 156.

Exponent to which a root of unity belongs 81, 187.

--- that a root of unity fits 191, 284.

\textbf{F}ermat's theorem for prime divisors 183.

--- --- for integral divisors 325.

Forms, primitive 316.

--- prime forms 316.

--- integral and fractional 316.

Fundamental discriminant 263.

--- inessential part of the 264.

--- for a divisor \(\mathfrak{d}\) 241.

Fundamental form of a field 261.

--- --- --- for the domain of a prime number 262.

Fundamental equation of a field 263.

--- --- --- for the domain of a prime divisor 267.

--- its decomposition with a real prime number as modulus 305.

Fundamental system 116.

--- modulo \(p\) 120.

--- for the domain of a prime divisor \(\mathfrak{p}\) 214.

--- for a divisor \(\mathfrak{d}\) 239.

--- characteristic properties of the fundamental systems 242.

\NFolio{HN08}{348}Functions, integral for the domain of \(p\) 47.

--- primitive 47.

--- primary 64, 154.

--- rational, with algebraic coefficients 153.

--- indecomposable or irreducible 63.

Theory of functions, its methods compared with those of the theory of numbers 1--4, 170 note, 283.

\textbf{G}alois equation 333.

--- --- for the domain of \(p\) 334.

--- field 332.

--- --- for the domain of \(p\) 334.

Integral and fractional rational \(p\)-adic numbers 33.

--- --- --- algebraic numbers modulo \(p\) 118.

Gauss's fundamental theorem for the domain of the \(p\)-adic numbers 156.

Degree of algebraic numbers 97.

--- of a prime divisor 143.

Equality of rational \(p\)-adic numbers 20, 22.

--- of algebraic numbers 128.

--- of rational functions for the domain of \(\mathfrak{p}\) 155.

``Greater'' and ``less'' in the domain of \(p\)-adic numbers 19.

Greatest common divisors of two functions 52.

--- --- --- of divisors 176.

Group of a Galois field 339.

--- of an arbitrary field 345.

\textbf{P}rincipal unit 85.

Principal part of a fractional \(p\)-adic number 34.

\textbf{I}deal 237.

--- divisors of an ideal 320.

Irreducible functions in the domain of \(p\)-adic numbers 63.

\textbf{C}oefficient field, the one belonging to a prime divisor 189.

Complementary divisors 246, 259.

--- systems 246, 248.

Congruent integers 8.

--- \(p\)-adic numbers 20, 22, 35.

--- algebraic numbers 123, 127, 136.

--- --- numbers modulo \(\mathfrak{p}^{\varrho}\) 143, 150.

--- functions 48, 154.

Field \(K(p)\) of \(p\)-adic numbers 35.

--- \(K(1)\) of rational numbers 37.

--- \(K(1, x)\) and \(K(p, x)\) 49.

--- \(K(\alpha)\) of algebraic numbers 102.

--- \(K(p, \alpha)\) of \(p\)-adic algebraic numbers 126.

Discriminant of the field 117.

\textbf{L}inear form, the one belonging to a system 252.

--- complementary 252.

\textbf{M}oduli, system of 289.

Multiplication of \(p\)-adic numbers 26, 128.

\textbf{A}pproximate values of a rational number for the domain of \(p\) 7, 20, 21, 34.

--- of an algebraic number 127, 145, 154.

--- of a function 48, 154.

--- of a number with respect to a system 281.

Newton's method of approximation for the domain of \(p\) 72.

Norm of an algebraic number 104, 167.

--- of a divisor 143, 177.

\textbf{O}rder of a prime divisor 143.

--- of a product of variables 314.

Order number of rational numbers 6, 21.

--- of algebraic numbers 140.

\(p\)-adic representation of rational numbers 45.

--- --- --- algebraic numbers 92, 145, 328, 334, 337.

--- --- --- conjugate numbers 147, 150.

--- numbers, algebraic 126.

--- --- rational 16.

Partial norm with respect to a prime divisor 168.

Partial systems 245.

Periodic \(p\)-adic numbers are rational 38.

--- \(p\)-adic algebraic numbers 163.

\(\mu\)th power residue for the domain of \(p\) 87.

Primary functions 64, 154.

Prime forms 316.

Prime functions for the domain of \(p\) 70, 155.

--- modulo \(p\) 77.

Primitive number of a field 107.

--- \((p-1)\)th roots of unity 82, 83.

--- \((p^f-1)\)th roots of unity 188.

--- form, or unit form 265.

--- --- --- --- for the domain of \(p\) 266.

Prime divisor \(\mathfrak{p}\) of the field \(K(p, \alpha)\) 142.

--- --- the one associated with a cycle of roots 165.

--- their representation with the aid of a regular number 298.

--- --- --- by decomposition of the fundamental equation 305.

--- independence of the --- from one another 317.

Prime numbers 4.

--- of an algebraic field \(K(p, \alpha)\) 138, 141.

\NFolio{HN08}{349}Prime number, simplest equation of a --- within the coefficient field \(K(\eta)\) 201.

Prime power belonging to a prime divisor 177.

Product of two systems 246.

\textbf{R}ationally dependent algebraic numbers 110.

Reduced and unreduced \(p\)-adic rational numbers 9, 21, 24.

--- --- --- --- \(p\)-adic algebraic numbers 128.

--- algebraic numbers modulo \(p\) 123.

Regular prime numbers for the domain \(K(\alpha)\) 149.

--- numbers for the domain of \(p\) 275.

System of residues modulo \(\mathfrak{p}\) 144.

Resultant 54.

Reciprocal systems 246.

\textbf{T}race of a number 251.

Subtraction of \(p\)-adic numbers 12, 24, 128.

\textbf{D}ivisibility of one function by another 52.

--- --- --- --- --- --- modulo \(p\) 76.

--- of one algebraic number by another 101.

--- --- --- --- --- --- --- for the domain of \(p\) 120, 136.

--- of a number by a prime-divisor power \(\mathfrak{p}^{\varrho}\) 143, 149, 165.

Divisibility of one divisor by another 175.

--- of one form by another 316.

Divisor of a function 47, 49, 154.

--- of an algebraic form 313.

Coprime functions 53, 155.

--- --- modulo \(p\) 77.

--- algebraic numbers 178.

--- divisors 176.

Subfield or divisor of a field 107; proper divisor 108.

\textbf{O}rder of ramification of a prime divisor 219.

Ramification divisor of a field 235.

Ramification numbers 149, 162.

\textbf{R}oot of an equation for the domain of \(p\) 50, 158.

--- multiple 51.

Cycle of roots, the one belonging to a prime divisor 209.

\textbf{N}umber, positive integer 4.

Number systems with a composite base number \(n\) 28.

Number field, see Field.

Decomposability of polynomials, criteria for 70.

Decomposition of functions into irreducible factors, unique 66, 77.

Cycle of conjugate numbers 165.

--- the one belonging to a prime divisor \(\mathfrak{p}\) 209.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Hensel wrote these papers and the book in German. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Numbers and divisibility}
\TermRow{1}{ganze Zahl}{integer}{HN97-86}{1, p.~86. \Go{ref-11}{[11] Reid}, p.~13; \Go{ref-9}{[9] Mathews}, p.~13}
\TermRow{2}{ganze rationale Zahl; rationale ganze Zahl}{rational integer}{HN04b-10}{4, p.~10. \Go{ref-11}{[11] Reid}, p.~13; \Go{ref-9}{[9] Mathews}, p.~220}
\TermRow{3}{gebrochene Zahl}{fraction}{HN04a-65}{3, p.~65. \Go{ref-11}{[11] Reid}, p.~154; \Go{ref-9}{[9] Mathews}, p.~30}
\TermRow{4}{Primzahl}{prime number, prime}{HN97-84}{1, p.~84. \Go{ref-11}{[11] Reid}, p.~13; \Go{ref-9}{[9] Mathews}, p.~18}
\TermRow{5}{Primzahlpotenz}{prime power}{HN08-5}{5, p.~5}
\TermRow{6}{zusammengesetzte Zahl; zusammengesetzt}{composite number, composite}{HN08-28}{5, p.~28. \Go{ref-11}{[11] Reid}, p.~20; \Go{ref-9}{[9] Mathews}, p.~198}
\TermRow{7}{teilbar; theilbar}{divisible}{HN97-86}{1, p.~86. \Go{ref-11}{[11] Reid}, p.~20; \Go{ref-9}{[9] Mathews}, p.~15}
\TermRow{8}{Teiler; Theiler}{divisor}{HN97-84}{1, p.~84. \Go{ref-11}{[11] Reid}, p.~20; \Go{ref-9}{[9] Mathews}, p.~13}
\TermRow{9}{aufgehen}{divide}{HN01-308}{2, p.~308}
\TermRow{10}{Vielfaches; Multiplum}{multiple}{HN04a-53}{3, p.~53. \Go{ref-11}{[11] Reid}, p.~37; \Go{ref-9}{[9] Mathews}, p.~13}
\TermRow{11}{größter gemeinsamer Teiler; grösster gemeinsamer Theiler}{greatest common divisor}{HN04a-73}{3, p.~73. \Go{ref-11}{[11] Reid}, p.~36; \Go{ref-9}{[9] Mathews}, p.~13}
\TermRow{12}{teilerfremd}{coprime}{HN04a-74}{3, p.~74}
\TermRow{13}{relativ prim}{relatively prime}{HN08-52}{5, p.~52. \Go{ref-9}{[9] Mathews}, p.~59; \Go{ref-13}{[13] Smith}, p.~242. The same as \emph{teilerfremd}, coprime; the two words are kept apart.}
\TermRow{14}{Zerlegung; Zerfällung}{decomposition}{HN97-83}{1, p.~83. \Go{ref-13}{[13] Smith}, p.~223; \Go{ref-9}{[9] Mathews}, p.~71}
\TermRow{15}{unzerlegbar}{indecomposable}{HN01-316}{2, p.~316}
\TermRow{16}{irreduktibel; irreduktible; irreductibel; irreductiblen}{irreducible}{HN04a-76}{3, p.~76. \Go{ref-4}{[4] Dickson, \emph{Equations}}, p.~46; \Go{ref-10}{[10] Netto, tr. Cole}, p.~174}
\TermRow{17}{reduktibel; reduktible; reductibel; reduzibel}{reducible}{HN04b-1}{4, p.~1. \Go{ref-4}{[4] Dickson, \emph{Equations}}, p.~46; \Go{ref-10}{[10] Netto, tr. Cole}, p.~174}
\TermRow{18}{kongruent; congruent; inkongruent; incongruent}{congruent, incongruent}{HN04a-52}{3, p.~52. \Go{ref-11}{[11] Reid}, p.~30; \Go{ref-9}{[9] Mathews}, p.~15}
\TermRow{19}{Kongruenz; Congruenz}{congruence}{HN04a-52}{3, p.~52. \Go{ref-11}{[11] Reid}, p.~30; \Go{ref-9}{[9] Mathews}, p.~13}
\TermRow{20}{Modul; modulo}{modulus, modulo; module}{HN97-84}{1, p.~84. \Go{ref-11}{[11] Reid}, p.~30; \Go{ref-9}{[9] Mathews}, p.~13. A modulus of a congruence. A system of numbers that is closed under addition and subtraction is a module.}
\TermRow{21}{Rest}{remainder; residue}{HN04a-54}{3, p.~54. \Go{ref-11}{[11] Reid}, p.~33; \Go{ref-9}{[9] Mathews}, p.~274. Remainder of a division, residue for a modulus.}
\TermRow{22}{Restsystem; vollständiges Restsystem}{system of residues, complete system of residues}{HN04b-20}{4, p.~20. \Go{ref-9}{[9] Mathews}, p.~33; \Go{ref-5}{[5] Dickson~I}, p.~83; \Go{ref-11}{[11] Reid}, p.~33 (\emph{complete residue system})}
\TermRow{23}{quadratischer Rest}{quadratic residue}{HN04a-82}{3, p.~82. \Go{ref-11}{[11] Reid}, p.~121; \Go{ref-9}{[9] Mathews}, p.~33}
\TermRow{24}{Potenzrest}{power residue}{HN97-83}{1, p.~83}
\TermRow{25}{primitive Wurzel; primitive Zahl}{primitive root; primitive number}{HN04b-4}{4, p.~4. \Go{ref-9}{[9] Mathews}, p.~18; \Go{ref-11}{[11] Reid}, p.~152}
\TermRow{26}{gehört zum Exponenten; zum Exponenten}{belong to the exponent}{HN04a-67}{3, p.~67. \Go{ref-9}{[9] Mathews}, p.~19 (\emph{appertains to}); \Go{ref-5}{[5] Dickson~I}, p.~18 (\emph{belongs to})}
\TermRow{27}{Reziprozitätsgesetz}{law of reciprocity}{HN08-182}{5, p.~182. \Go{ref-13}{[13] Smith}, p.~216; \Go{ref-9}{[9] Mathews}, p.~38. The quadratic one is the law of quadratic reciprocity.}
\TermRow{28}{Ergänzungssatz}{supplementary theorem}{HN08-88}{5, p.~88. The laws for \(-1\), 2 and the units that complete the law of reciprocity.}
\TermRow{29}{Einheitswurzel; Wurzel der Einheit}{root of unity}{HN08-82}{5, p.~82. \Go{ref-4}{[4] Dickson, \emph{Equations}}, p.~20; \Go{ref-10}{[10] Netto, tr. Cole}, p.~64}
\TermRow{30}{Dezimalbruch; Dezimalbrüche}{decimal fraction}{HN04a-52}{3, p.~52}
\TermRow{31}{absoluter Betrag; absoluter Wert; absoluter Werth}{absolute value}{HN08-6}{5, p.~6. \Go{ref-8}{[8] Harkness and Morley}, p.~13}
\TermRow{32}{Zahlentheorie}{theory of numbers}{HN08-IV}{5, p.~IV. \Go{ref-11}{[11] Reid}, p.~69; \Go{ref-9}{[9] Mathews}, p.~30}
\TermRow{33}{unendlich viele}{infinitely many}{HN04b-1}{4, p.~1}
\TermRow{34}{ganzzahlige Substitution; ganzzahlige Substitutionen}{integral substitution}{HN08-116}{5, p.~116}
\TermRow{35}{ganzzahlig}{integral, with integers}{HN97-84}{1, p.~84}
\TermRow{36}{ganzzahlige Funktion; ganzzahlige Function; ganze ganzzahlige Funktion; ganzen ganzzahligen Funktionen}{polynomial with integer coefficients}{HN04a-69}{3, p.~69}
\TermRow{37}{reelle Primzahl; reellen Primzahl}{real prime number, real prime}{HN97-84}{1, p.~84. A prime number of the rational integers, as distinct from a prime divisor of a field.}
\Subhead{Algebraic numbers and their fields}
\TermRow{38}{algebraische Zahl}{algebraic number}{HN97-83}{1, p.~83. \Go{ref-11}{[11] Reid}, p.~42; \Go{ref-5}{[5] Dickson~I}, p.~86}
\TermRow{39}{ganze algebraische Zahl; algebraisch ganz}{algebraic integer}{HN97-87}{1, p.~87. \Go{ref-11}{[11] Reid}, p.~157}
\TermRow{40}{Zahlkörper; Körper}{number field, field}{HN97-84}{1, p.~84. Dedekind's word; Reid (1910) wrote \emph{realm}.}
\TermRow{41}{Teilkörper; Unterkörper}{subfield}{HN04a-66}{3, p.~66}
\TermRow{42}{Oberkörper}{extension field}{HN01-312}{2, p.~312}
\TermRow{43}{Galoisscher Körper}{Galois field}{HN08-332}{5, p.~332. A field that contains the conjugates of all its numbers; today it is called normal. It is not the finite field that English calls by this name.}
\TermRow{44}{Koeffizientenkörper}{coefficient field}{HN08-189}{5, p.~189. Hensel's word for the field of the roots of unity whose numbers serve as digits in the expansions.}
\TermRow{45}{Ergänzungskörper}{supplementary field}{HN08-289}{5, p.~289. Hensel's word.}
\TermRow{46}{konjugiert; conjugirt}{conjugate}{HN04b-2}{4, p.~2. \Go{ref-11}{[11] Reid}, p.~154; \Go{ref-9}{[9] Mathews}, p.~70}
\TermRow{47}{konjugiert komplex}{complex conjugate}{HN08-236}{5, p.~236}
\TermRow{48}{Norm}{norm}{HN97-87}{1, p.~87. \Go{ref-11}{[11] Reid}, p.~154; \Go{ref-9}{[9] Mathews}, p.~105}
\TermRow{49}{Partialnorm; volle Norm}{partial norm, full norm}{HN08-104}{5, p.~104. Hensel's words.}
\TermRow{50}{Spur}{trace}{HN08-251}{5, p.~251}
\TermRow{51}{Diskriminante; Discriminante}{discriminant}{HN04a-71}{3, p.~71. \Go{ref-11}{[11] Reid}, p.~221; \Go{ref-9}{[9] Mathews}, p.~59}
\TermRow{52}{Diskriminante des Körpers; Körperdiskriminante; Discriminante des Körpers}{discriminant of the field}{HN08-152}{5, p.~152. \Go{ref-11}{[11] Reid}, p.~229}
\TermRow{53}{außerwesentlicher Teiler; außerwesentlichen Diskriminantenteiler}{inessential divisor (of the discriminant)}{HN08-117}{5, p.~117. Kronecker's word. A divisor of the discriminant of a number that does not belong to the discriminant of the field. The common ones are now called common index divisors.}
\TermRow{54}{Differente}{different}{HN01-310}{2, p.~310}
\TermRow{55}{Basis}{basis}{HN08-108}{5, p.~108. \Go{ref-11}{[11] Reid}, p.~83}
\TermRow{56}{Fundamentalsystem}{fundamental system}{HN01-318}{2, p.~318. Kronecker's word for a basis of the integers of a field.}
\TermRow{57}{Fundamentalgleichung}{fundamental equation}{HN97-88}{1, p.~88}
\TermRow{58}{Einheit}{unit}{HN97-86}{1, p.~86. \Go{ref-11}{[11] Reid}, p.~13}
\TermRow{59}{Ideal}{ideal}{HN97-87}{1, p.~87. \Go{ref-11}{[11] Reid}, p.~247}
\TermRow{60}{ideale Zahl}{ideal number}{HN04b-32}{4, p.~32. \Go{ref-11}{[11] Reid}, p.~253. Kummer's word.}
\TermRow{61}{Rationalitätsbereich}{domain of rationality}{HN01-335}{2, p.~335. \Go{ref-4}{[4] Dickson, \emph{Equations}}, p.~43}
\Subhead{Hensel's numbers}
\TermRow{62}{p-adische Zahl; adischen Zahlen; adische}{p-adic number}{HN08-5}{5, p.~5. \Go{ref-3}{[3] Dickson on Hensel}, p.~24. Hensel's own word. He first used it in a lecture in September 1905; in the papers of 1897 to 1905 he says \emph{für den Bereich von \(p\)}.}
\TermRow{63}{adische Entwicklung; Entwicklung}{expansion}{HN08-41}{5, p.~41}
\TermRow{64}{für den Bereich von; für den Bereich}{for the domain of (p)}{HN04a-52}{3, p.~52. Hensel's constant phrase: of two numbers or equations it says that they agree in the \(p\)-adic numbers.}
\TermRow{65}{Bereich}{domain; region}{HN01-328}{2, p.~328}
\TermRow{66}{Zahlgröße; Zahlgrösse}{number-quantity}{HN04a-55}{3, p.~55. Weierstrass's word for a number that a series represents.}
\TermRow{67}{Näherungswert; Näherungswerth}{approximate value}{HN04a-53}{3, p.~53. \Go{ref-3}{[3] Dickson on Hensel}, p.~25 (\emph{convergent of rank \(k\)}). The \(k\)th approximate value of a \(p\)-adic number is the sum of its terms up to \(p^{k}\), now called a partial sum.}
\TermRow{68}{Ziffer}{digit}{HN04a-52}{3, p.~52}
\TermRow{69}{Stelle}{place}{HN97-83}{1, p.~83. The place of a prime number corresponds to the point of a Riemann surface.}
\TermRow{70}{Grundzahl}{base number}{HN01-302}{2, p.~302. The number in whose powers one expands.}
\TermRow{71}{Entwicklungszahl; Entwickelungszahl}{expansion number}{HN04b-22}{4, p.~22. The numbers \(\alpha\) and \(\pi\) with which the numbers of a field are expanded: \(\pi\) gives the powers, \(\alpha\) the coefficients.}
\TermRow{72}{reduziert; reducirt}{reduced}{HN04a-54}{3, p.~54. \Go{ref-9}{[9] Mathews}, p.~66 (\emph{reduced form})}
\TermRow{73}{Haupteinheit}{principal unit}{HN08-85}{5, p.~85}
\TermRow{74}{Hauptteil}{principal part}{HN08-34}{5, p.~34. \Go{ref-16}{[16] Whittaker and Watson}, p.~474}
\TermRow{75}{Maßzahl}{measure}{HN04a-53}{3, p.~53. The real number \(b_0+\frac{b_1}{g}+\frac{b_2}{g^2}+\cdots\) that Hensel assigns to \(b_0+b_1p+b_2p^2+\cdots\); it puts these numbers in an order.}
\TermRow{76}{Zahlenteiler}{numerical divisor}{HN04a-69}{3, p.~69. The number that can be taken out of all coefficients of a function, so that a primitive one is left.}
\TermRow{77}{Primteiler; Primtheiler; Primdivisor}{prime divisor}{HN97-87}{1, p.~87. \Go{ref-11}{[11] Reid}, p.~228; \Go{ref-9}{[9] Mathews}, p.~20}
\TermRow{78}{Divisor}{divisor}{HN01-304}{2, p.~304}
\TermRow{79}{Ordnungszahl}{order number}{HN01-301}{2, p.~301. The exponent of the highest power of a prime divisor in a number.}
\TermRow{80}{Verzweigungszahl; Verzweigungstheiler; Verzweigungsteiler; Verzweigungsordnung}{ramification number, ramification divisor, order of ramification}{HN97-85}{1, p.~85. Hensel takes the word from the branch points of a Riemann surface, \emph{Verzweigungspunkte}.}
\TermRow{81}{Verzweigungspunkt; Verzweigungspunct}{branch point}{HN97-84}{1, p.~84. \Go{ref-6}{[6] Forsyth}, p.~35 (\emph{branch-point}); \Go{ref-8}{[8] Harkness and Morley}, p.~106 (\emph{branch-point})}
\TermRow{82}{Zyklus; Cyklus; Zyklen; Cyklen}{cycle}{HN04b-27}{4, p.~27. Roots that go over into each other.}
\TermRow{83}{Primfunktion}{prime function}{HN08-70}{5, p.~70. A polynomial that is irreducible in the domain considered.}
\TermRow{84}{Resultante}{resultant}{HN97-83}{1, p.~83}
\TermRow{85}{System}{system}{HN01-314}{2, p.~314}
\TermRow{86}{komplementäre; complementäre}{complementary}{HN04a-75}{3, p.~75}
\TermRow{87}{Annäherung}{approximation}{HN04a-58}{3, p.~58}
\TermRow{88}{periodisch}{periodic}{HN04a-60}{3, p.~60}
\TermRow{89}{Exponentensystem}{system of exponents}{HN08-313}{5, p.~313}
\TermRow{90}{Entwicklungskoeffizient}{coefficient of the expansion}{HN04b-7}{4, p.~7}
\TermRow{91}{Periode}{period}{HN04a-67}{3, p.~67. \Go{ref-1}{[1] Baker}, p.~297 (\emph{half-period}); \Go{ref-6}{[6] Forsyth}, p.~85. Of a periodic \(p\)-adic number: the digits that return.}
\TermRow{92}{primär; primäre}{primary}{HN08-63}{5, p.~63. \Go{ref-3}{[3] Dickson on Hensel}, p.~28 (\emph{primary function}). Of a function: primitive, and its highest coefficient is a power of \(p\).}
\Subhead{Polynomials, determinants, substitutions}
\TermRow{93}{Linearform}{linear form}{HN01-310}{2, p.~310. \Go{ref-9}{[9] Mathews}, p.~60}
\TermRow{94}{Determinante}{determinant}{HN01-318}{2, p.~318. \Go{ref-10}{[10] Netto, tr. Cole}, p.~153; \Go{ref-2}{[2] Chrystal}, p.~489}
\TermRow{95}{äquivalent; aequivalent; Äquivalenz}{equivalent, equivalence}{HN01-304}{2, p.~304. \Go{ref-9}{[9] Mathews}, p.~13; \Go{ref-13}{[13] Smith}, p.~217}
\TermRow{96}{unimodular}{unimodular}{HN08-253}{5, p.~253}
\TermRow{97}{reduzierte Form}{reduced form}{HN04a-55}{3, p.~55. \Go{ref-9}{[9] Mathews}, p.~66}
\TermRow{98}{Nullpunkt; Nullpunct}{origin}{HN08-3}{5, p.~3. \Go{ref-12}{[12] Salmon, space}, p.~14; \Go{ref-15}{[15] Veblen and Young}, p.~13}
\TermRow{99}{Kette}{chain}{HN08-208}{5, p.~208}
\TermRow{100}{Index; Indizes}{index, indices}{HN97-86}{1, p.~86}
\TermRow{101}{algebraisches Gebilde}{algebraic configuration}{HN97-84}{1, p.~84. Weierstrass's word; the totality of the pairs of values that satisfy an equation, now an algebraic curve or a Riemann surface.}
\Subhead{Functions of a complex variable}
\TermRow{102}{Funktionalgleichung}{functional equation}{HN08-1}{5, p.~1. \Go{ref-14}{[14] Titchmarsh}, p.~19}
\TermRow{103}{Nullstelle}{zero}{HN97-87}{1, p.~87. \Go{ref-14}{[14] Titchmarsh}, p.~14 (\emph{zeros of}); \Go{ref-16}{[16] Whittaker and Watson}, p.~269 (\emph{zeros of})}
\TermRow{104}{Pol}{pole}{HN97-87}{1, p.~87. \Go{ref-16}{[16] Whittaker and Watson}, p.~138; \Go{ref-8}{[8] Harkness and Morley}, p.~23}
\TermRow{105}{Fortsetzung; fortsetzbar}{continuation, that can be continued}{HN01-302}{2, p.~302. \Go{ref-16}{[16] Whittaker and Watson}, p.~141 (\emph{analytic continuation}); \Go{ref-6}{[6] Forsyth}, p.~54}
\TermRow{106}{Funktion; Function; Funktionen; Functionen}{function}{HN04a-51}{3, p.~51}
\TermRow{107}{ganze Funktion; ganze Function; ganze Funktionen}{polynomial}{HN04a-69}{3, p.~69. \Go{ref-7}{[7] Goursat~II}, p.~21 (\emph{integral function}); \Go{ref-16}{[16] Whittaker and Watson}, p.~139 (\emph{integral function}). In this volume always a polynomial.}
\TermRow{108}{ganze rationale Funktion}{polynomial}{HN08-47}{5, p.~47. \Go{ref-10}{[10] Netto, tr. Cole}, p.~14; \Go{ref-9}{[9] Mathews}, p.~25}
\TermRow{109}{rationale Funktion; rationale Function; rationaler Functionen}{rational function}{HN04a-69}{3, p.~69. \Go{ref-16}{[16] Whittaker and Watson}, p.~238; \Go{ref-8}{[8] Harkness and Morley}, p.~119}
\TermRow{110}{algebraische Funktion; algebraische Function; algebraischen Functionen; algebraischen Funktionen}{algebraic function}{HN04a-51}{3, p.~51. \Go{ref-6}{[6] Forsyth}, p.~168; \Go{ref-8}{[8] Harkness and Morley}, p.~14}
\TermRow{111}{analytische Funktion; analytische Function}{analytic function}{HN08-IV}{5, p.~IV. \Go{ref-16}{[16] Whittaker and Watson}, p.~83; \Go{ref-8}{[8] Harkness and Morley}, p.~101}
\TermRow{112}{eindeutig; vieldeutig}{single-valued, many-valued}{HN97-87}{1, p.~87. \Go{ref-6}{[6] Forsyth}, p.~22 (\emph{uniform}); \Go{ref-8}{[8] Harkness and Morley}, p.~14 (\emph{one-valued})}
\TermRow{113}{singuläre Stelle}{singular point}{HN08-2}{5, p.~2. \Go{ref-16}{[16] Whittaker and Watson}, p.~83; \Go{ref-8}{[8] Harkness and Morley}, p.~106}
\TermRow{114}{wesentlich singuläre Stelle; wesentlich singulären}{essential singular point}{HN08-2}{5, p.~2. \Go{ref-6}{[6] Forsyth}, p.~36 (\emph{essential singularity}); \Go{ref-16}{[16] Whittaker and Watson}, p.~138 (\emph{essential singularity})}
\TermRow{115}{Potenzreihe}{power series}{HN97-83}{1, p.~83. \Go{ref-16}{[16] Whittaker and Watson}, p.~31; \Go{ref-8}{[8] Harkness and Morley}, p.~86}
\TermRow{116}{konvergent}{convergent}{HN08-IV}{5, p.~IV. \Go{ref-16}{[16] Whittaker and Watson}, p.~13 (\emph{convergence}); \Go{ref-8}{[8] Harkness and Morley}, p.~62 (\emph{convergence})}
\TermRow{117}{Gebiet}{domain}{HN01-327}{2, p.~327}
\TermRow{118}{Grenze}{bound; limit}{HN01-304}{2, p.~304}
\TermRow{119}{Riemannsche Fläche}{Riemann surface}{HN08-IV}{5, p.~IV. \Go{ref-6}{[6] Forsyth}, p.~337 (\emph{Riemann's surface})}
\TermRow{120}{symmetrisch}{symmetric, symmetry}{HN01-316}{2, p.~316}
\TermRow{121}{Substitution; Substitutionen}{substitution}{HN04b-3}{4, p.~3. \Go{ref-4}{[4] Dickson, \emph{Equations}}, p.~19; \Go{ref-10}{[10] Netto, tr. Cole}, p.~14}
\TermRow{122}{lineare Substitution; linearen Substitutionen}{linear substitution}{HN04b-5}{4, p.~5. \Go{ref-6}{[6] Forsyth}, p.~595 (\emph{linear transformation}); \Go{ref-10}{[10] Netto, tr. Cole}, p.~27}
\Subhead{Words of general use}
\TermRow{123}{Kriterium}{criterion}{HN04a-51}{3, p.~51}
\TermRow{124}{abgeschlossen; abgeschlossene}{closed}{HN04a-66}{3, p.~66}
\TermRow{125}{obere Grenze; untere Grenze}{upper bound, lower bound}{HN01-308}{2, p.~308}
\TermRow{126}{Abschätzung; abschätzen}{estimate, to estimate}{HN08-26}{5, p.~26}
\TermRow{127}{Restglied}{remainder term}{HN08-43}{5, p.~43}
\TermRow{128}{Charakter; Charaktere}{character}{HN97-84}{1, p.~84. \Go{ref-9}{[9] Mathews}, p.~14; \Go{ref-5}{[5] Dickson~I}, p.~32}
\TermRow{129}{nichteuklidisch}{non-Euclidean}{HN08-17}{5, p.~17}
\TermRow{130}{Satz; Lehrsatz; Theorem}{theorem}{HN97-84}{1, p.~84}
\TermRow{131}{Hilfssatz; Hülfssatz; Hülfssätze}{lemma}{HN08-62}{5, p.~62}
\TermRow{132}{Zusatz}{corollary; addition}{HN04a-80}{3, p.~80}
\TermRow{133}{Beweis}{proof}{HN97-86}{1, p.~86}
\TermRow{134}{Behauptung}{assertion}{HN01-301}{2, p.~301}
\TermRow{135}{Voraussetzung}{hypothesis; assumption}{HN04b-4}{4, p.~4}
\TermRow{136}{Bedingung; notwendig und hinreichend; nothwendig und hinreichend}{condition, necessary and sufficient}{HN01-304}{2, p.~304}
\TermRow{137}{Größe; Grösse}{quantity; magnitude}{HN04a-52}{3, p.~52. \Go{ref-8}{[8] Harkness and Morley}, p.~17; \Go{ref-7}{[7] Goursat~II}, p.~18}
\TermRow{138}{Größenordnung; Größenanordnung}{order of magnitude, ordering by magnitude}{HN04a-52}{3, p.~52}
\TermRow{139}{Veränderliche; Variable; Variabeln; Unbestimmte}{variable; indeterminate}{HN08-313}{5, p.~313. \Go{ref-16}{[16] Whittaker and Watson}, p.~42; \Go{ref-8}{[8] Harkness and Morley}, p.~13}
\TermRow{140}{Koeffizient; Coefficient}{coefficient}{HN04a-51}{3, p.~51}
\TermRow{141}{Reihe}{series; row}{HN97-85}{1, p.~85}
\TermRow{142}{Horizontalreihe; Zeile; Vertikalreihe; Verticalreihe}{row, column}{HN08-106}{5, p.~106}
\TermRow{143}{Glied; Anfangsglied}{term, initial term}{HN97-86}{1, p.~86}
\TermRow{144}{Ableitung}{derivative}{HN01-303}{2, p.~303. \Go{ref-16}{[16] Whittaker and Watson}, p.~439; \Go{ref-8}{[8] Harkness and Morley}, p.~13}
\TermRow{145}{Grenzwert; Grenzwerth}{limit}{HN04a-60}{3, p.~60. \Go{ref-16}{[16] Whittaker and Watson}, p.~13; \Go{ref-8}{[8] Harkness and Morley}, p.~42}
\TermRow{146}{Menge}{set; number}{HN01-302}{2, p.~302}
\TermRow{147}{Funktionentheorie; funktionentheoretisch; Functionentheorie}{theory of functions, function-theoretic}{HN08-III}{5, p.~III. \Go{ref-8}{[8] Harkness and Morley}, p.~18}
\TermRow{148}{Gesamtheit; Gesammtheit}{totality}{HN04a-66}{3, p.~66}
\TermRow{149}{Gruppe}{group}{HN08-338}{5, p.~338. \Go{ref-4}{[4] Dickson, \emph{Equations}}, p.~19; \Go{ref-10}{[10] Netto, tr. Cole}, p.~21}
\TermRow{150}{Matrix}{matrix}{HN01-323}{2, p.~323}
\TermRow{151}{Rang}{rank}{HN08-III}{5, p.~III}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in these papers or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each paper; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here. The numbers in the head of a page, such as 5.4, mean the book of 1908 and its chapter. Hensel writes the digits of a \(p\)-adic number with the lowest power of \(p\) first, and the comma stands behind the digit of \(p^{0}\): \(216=1,331\) for \(p=5\) is \(1+3\cdot 5+3\cdot 5^{2}+5^{3}\). The comma and the order of the digits are kept in the translation. A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Numbers for the domain of a prime}
\KSym{HN08-22}{5, p.~22}{\(A=B\quad (p)\)}{\(A\) and \(B\) are equal \emph{for the domain of} \(p\): their approximate values are congruent for every power of \(p\), however high.}
\KSym{HN08-7}{5, p.~7}{\(0,0011011\)}{A \(p\)-adic number written with its digits, the lowest power of \(p\) first. In place of the comma one would write \(0+0\cdot p+0\cdot p^{2}+1\cdot p^{3}+\cdots\)}
\KSym{HN04a-53}{3, p.~53}{\(B_k,\quad B^{(k)}\)}{The \(k\)th approximate value of \(B\): the series broken off after the term with \(p^{k}\). The papers have the number below, the book has it above in brackets.}
\KSym{HN08-33}{5, p.~33}{\emph{fractional}, \emph{integral}}{A \(p\)-adic number with and without negative powers of \(p\).}
\KSym{HN08-6}{5, p.~6}{\emph{unit}}{A \(p\)-adic number whose first digit, that of \(p^{0}\), is not zero.}
\Subhead{Fields}
\KSym{HN08-37}{5, p.~37}{\(K(1),\quad K(p)\)}{The field of the rational numbers and the field of the \(p\)-adic numbers, now \(\mathbb{Q}\) and \(\mathbb{Q}_p\).}
\KSym{HN08-102}{5, p.~102}{\(K(\alpha),\quad K(p,\alpha)\)}{The field generated by the algebraic number \(\alpha\), and the field of its \(p\)-adic numbers.}
\KSym{HN08-49}{5, p.~49}{\(K(p,x)\)}{The domain of the rational functions of \(x\) with \(p\)-adic coefficients.}
\Subhead{Functions}
\KSym{HN08-54}{5, p.~54}{\(R(f,g),\quad D(f)\)}{The resultant of two functions and the discriminant of a function.}
\KSym{HN08-68}{5, p.~68}{\(\delta,\quad \varrho\)}{In the theorems on decomposition: the exponents of the powers of \(p\) contained in the discriminant and in the resultant.}
\Subhead{Prime divisors}
\KSym{HN08-143}{5, p.~143}{\(\mathfrak{p},\quad e\)}{A prime divisor of \(p\) and its order: \(p\) is exactly divisible by \(\mathfrak{p}^{e}\).}
\KSym{HN08-177}{5, p.~177}{\(f\)}{The degree of \(\mathfrak{p}\): its norm is \(p^{f}\). In the paper of 1901 the letters are \(k\) for this number and \(d\) for \(e\).}
\KSym{HN08-189}{5, p.~189}{\(\pi,\quad \eta\)}{A number divisible by the first power of \(\mathfrak{p}\) only, in whose powers one expands, and a primitive \((p^{f}-1)\)th root of unity, from which the coefficients are formed.}
\KSym{HN08-168}{5, p.~168}{\(n_{\mathfrak{p}}(\gamma)\)}{The partial norm: the product of the conjugates that belong to \(\mathfrak{p}\). \(n(\gamma)\) is the full norm.}
\KSym{HN08-219}{5, p.~219}{\(\overline{e}\)}{The order of ramification. The discriminant contains \(\mathfrak{p}\) as often as \(\overline{e}-1\) says; \(\overline{e}\) is greater than \(e\) only when \(p\) divides \(e\).}
\KSym{HN08-263}{5, p.~263}{\(u_1,\ldots,\ u_n\)}{Indeterminates. \(u_1\gamma^{(1)}+\cdots+u_n\gamma^{(n)}\) with a fundamental system \(\gamma\) is the fundamental form of the field.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 30 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\MisW{1}{or-f-HN01-301}{2, p.~301}{\(t^k + a_1t^{k-1} + \cdots + a_{\Hl{\varkappa}} \equiv 0 \Mod{P}\)}{\(t^k + a_1t^{k-1} + \cdots + a_{\Hl{k}} \equiv 0 \Mod{P}\)}{the constant term of a polynomial of degree \(k\); p.~\Go{en-f-HN01-302}{302} has \(a_1 \cdots a_k\)}
\Mis{2}{or-f-HN01-302}{2, p.~302}{\(C_l \Hl{>} 0\)}{\(C_l \Hl{\gtrless} 0\)}{\(C_l\) is an algebraic number; only "not zero" is meant, as with \(B_1\) on this page and \(D_l\) on p.~\Go{en-f-HN01-304}{304}}
\Mis{3}{or-f-HN01-303}{2, p.~303}{alle Coefficienten \Hl{\(C_i\)} durch \(p\)}{alle Coefficienten \Hl{\(pC_i\)} durch \(p\)}{the last of them is called \(pC_0\) on p.~\Go{en-f-HN01-304}{304}; \(C_0\) is not divisible by \(p\)}
\Mis{4}{or-f-HN01-304}{2, p.~304}{\(p^h\Hl{B_i^{(h)}}\pi^i\)}{\(p^h\Hl{B_i^{(h-1)}}\pi^i\)}{by (5) and (5a) \(p^h\) goes with \(B_i^{(h-1)}\); only so are the orders \(hd+i\)}
\MisW{5}{or-f-HN01-304}{2, p.~304}{wieder wie in (\Hl{2}) nach Potenzen von}{wieder wie in (\Hl{3}) nach Potenzen von}{the expansion in powers of \(\pi\) is (3) on p.~\Go{en-f-HN01-301}{301}; (2) is the congruence for \(\alpha\)}
\Mis{6}{or-f-HN01-305}{2, p.~305}{\(\displaystyle \frac{\Hl{\psi^{(i)}}(\pi)}{i!}\)}{\(\displaystyle \frac{\Hl{\psi_0^{(i)}}(\pi)}{i!}\)}{one of the numbers (7a)}
\Mis{7}{or-f-HN01-305}{2, p.~305}{\(\psi_0(\Hl{\pi_0}+\lambda\pi^r) = \psi(\pi) + \lambda\)}{\(\psi_0(\Hl{\pi}+\lambda\pi^r) = \psi(\pi) + \lambda\)}{so in (7) on p.~\Go{en-f-HN01-304}{304}}
\Mis{8}{or-f-HN01-305}{2, p.~305}{\(\pi_0+\lambda\pi^r) = \Hl{\psi}(\pi) + \lambda\pi^r\psi_0'\)}{\(\pi_0+\lambda\pi^r) = \Hl{\psi_0}(\pi) + \lambda\pi^r\psi_0'\)}{so in (7) on p.~\Go{en-f-HN01-304}{304} and in (8)}
\Mis{9}{or-f-HN01-306}{2, p.~306}{\(a_0 + a_1\alpha + \cdots + a_{\Hl{k-2}}\alpha^{k-1}\)}{\(a_0 + a_1\alpha + \cdots + a_{\Hl{k-1}}\alpha^{k-1}\)}{}
\Mis{10}{or-f-HN01-306}{2, p.~306}{\Hl{Köper-Discriminante} vorkommen}{\Hl{Körper-Discriminante} vorkommen}{}
\MisW{11}{or-f-HN01-308}{2, p.~308}{\(C_{d-1}\tau^{d-1} + \cdots + pC_0 \equiv 0 \Mod{\Hl{p^M}}\)}{\(C_{d-1}\tau^{d-1} + \cdots + pC_0 \equiv 0 \Mod{\Hl{P^M}}\)}{"Potenz des Moduls \(P\)"; so in (10) on p.~\Go{en-f-HN01-306}{306}}
\Mis{12}{or-f-HN01-309}{2, p.~309}{\(\Hl{\psi(t)}\)}{\(\Hl{\varphi(t)}\)}{so in the next sentence and in (1a)}
\Mis{13}{or-f-HN01-312}{2, p.~312}{\(\omega-\omega_2^{(0)})\Hl{,} \cdots (\omega-\omega_n^{(0)}\)}{\(\omega-\omega_2^{(0)}) \cdots (\omega-\omega_n^{(0)}\)}{a product, as in (2a)}
\Mis{14}{or-f-HN01-313}{2, p.~313}{\((k-1)\)}{\((k-1)^{\text{ten}}\)}{so on p.~\Go{en-f-HN01-312}{312}}
\Mis{15}{or-f-HN01-313}{2, p.~313}{\(\Hl{a_1^g}\pi_1^{(1)^{h}}\)}{\(\Hl{\alpha_1^g}\pi_1^{(1)^{h}}\)}{so in (4) and in the lines below}
\Mis{16}{or-f-HN01-313}{2, p.~313}{\(\Hl{p^{d\delta}}\)}{\(\Hl{\mathfrak{p}^{d\delta}}\)}{\(p\) contains \(\mathfrak{p}\) exactly \(d\delta\) times}
\MisW{17}{or-f-HN01-317}{2, p.~317}{gegründet werden \Hl{können}. Ich gehe}{gegründet werden \Hl{kann}. Ich gehe}{the subject is "die Theorie"}
\Mis{18}{or-f-HN01-318}{2, p.~318}{Primdivisor \(\mathfrak{P}\), \Hl{welche} in \(\pi_1^{(1)}\)}{Primdivisor \(\mathfrak{P}\), \Hl{welcher} in \(\pi_1^{(1)}\)}{refers to "Primdivisor"}
\Mis{19}{or-f-HN01-318}{2, p.~318}{\(\left|\alpha_r^g\Hl{\pi_r^{(s)^{h}}}\right|\)}{\(\left|\alpha_r^g\Hl{\pi_s^{(r)^{h}}}\right|\)}{\(r\) goes to \(k\), \(s\) to \(d\), and on pp.~\Go{en-f-HN01-309}{309}, \Go{en-f-HN01-310}{310} the upper index is that of \(\alpha\); likewise \(\pi_r^{(s)}\) on p.~\Go{en-f-HN01-319}{319}}
\MisW{20}{or-f-HN01-320}{2, p.~320}{Verzweigung \(\overline{d}\) \Hl{an nehmen} kann, wenn}{Verzweigung \(\overline{d}\) \Hl{annehmen} kann, wenn}{the hyphen at the end of the line is missing}
\MisW{21}{or-f-HN01-320}{2, p.~320}{Körperdiscriminante \(K(\gamma)\) stets}{Körperdiscriminante \Hl{von }\(K(\gamma)\) stets}{\emph{Uncertain.} A word is missing; or \(D_0(\gamma)\) instead of \(K(\gamma)\), as on p.~\Go{en-f-HN01-318}{318}, with the same sense}
\Mis{22}{or-f-HN01-320}{2, p.~320}{\(=\left|\alpha_{r}^{g}\cdot\Hl{\pi_{r}^{(s)^{h+\varrho}}}\right|^{2}\)}{\(=\left|\alpha_{r}^{g}\cdot\Hl{\pi_{s}^{(r)^{h+\varrho}}}\right|^{2}\)}{as in the determinant on p.~\Go{en-f-HN01-318}{318}}
\Mis{23}{or-f-HN01-321}{2, p.~321}{\(N(P^{\overline{d}-1})(p^{k\varrho})^{2}p^{k(\overline{d}-1)}\)}{\(N(P^{\overline{d}-1})\Hl{=}(p^{k\varrho})^{2}p^{k(\overline{d}-1)}\)}{the norms on the left have the values on the right: \(N(P^{\varrho})=p^{k\varrho}\), \(N(P^{\overline{d}-1})=p^{k(\overline{d}-1)}\) (p.~\Go{en-f-HN01-319}{319})}
\Mis{24}{or-f-HN01-322}{2, p.~322}{\(=1,2,\cdots\Hl{\lambda}\)}{\(=1,2,\cdots\Hl{\mu}\)}{there are \(\mu\) fields \(K(\delta_{h})\); so in (3)}
\Mis{25}{or-f-HN01-322}{2, p.~322}{\(\mathfrak{p}^{M}\) der \Hl{Conjugirten} Zahlen \(\xi_{1}\),}{\(\mathfrak{p}^{M}\) der \Hl{conjugirten} Zahlen \(\xi_{1}\),}{}
\Mis{26}{or-f-HN01-322}{2, p.~322}{\(\gamma_{1}^{(r)}=\alpha_{1}^{\Hl{\varrho}}\pi_{1}^{(1)^{h}}\)}{\(\gamma_{1}^{(r)}=\alpha_{1}^{\Hl{g}}\pi_{1}^{(1)^{h}}\)}{so in the definition at the top of the page}
\MisW{27}{or-f-HN01-322}{2, p.~322}{und für \Hl{welche} ausserdem der Exponent}{und für \Hl{welches} ausserdem der Exponent}{it refers to „das Product``}
\Mis{28}{or-f-HN01-323}{2, p.~323}{untersuchen. \Hl{Offenhar} genügt}{untersuchen. \Hl{Offenbar} genügt}{}
\MisW{29}{or-f-HN01-324}{2, p.~324}{man von \Hl{jedem} der \((n-1)\) folgenden}{man von \Hl{jeder} der \((n-1)\) folgenden}{}
\Mis{30}{or-f-HN01-324}{2, p.~324}{\(a_{i}^{(\Hl{1})}\)}{\(a_{i}^{(\Hl{2})}\)}{the coefficients of the \(n-1\) following numbers \(\xi^{(2)}\), \(\cdots\) \(\xi^{(n)}\) are compared with \(a_{i}^{(1)}\)}
\MisW{31}{or-f-HN01-324}{2, p.~324}{\(\left(\eta_{i}^{(1)}, \cdots \eta_{i}^{(n)}\right)\) \Hl{transformrt} werden,}{\(\left(\eta_{i}^{(1)}, \cdots \eta_{i}^{(n)}\right)\) \Hl{transformirt} werden,}{}
\Mis{32}{or-f-HN01-327}{2, p.~327}{\(u_{1}\xi_{1}^{(1)}+\cdots+u_{n}\xi_{\Hl{n}}^{(n)}\)}{\(u_{1}\xi_{1}^{(1)}+\cdots+u_{n}\xi_{\Hl{1}}^{(n)}\)}{the lower index numbers the conjugate; so (5) on p.~\Go{en-f-HN01-323}{323}}
\Mis{33}{or-f-HN01-328}{2, p.~328}{von \(n\) \Hl{solche} Zahlen von \(J(\mathfrak{D})\)}{von \(n\) \Hl{solchen} Zahlen von \(J(\mathfrak{D})\)}{}
\Mis{34}{or-f-HN01-331}{2, p.~331}{und \(\tau^{\text{ter}}\) \Hl{Crdnung} für die Körper}{und \(\tau^{\text{ter}}\) \Hl{Ordnung} für die Körper}{}
\Mis{35}{or-f-HN01-331}{2, p.~331}{Primzahl \Hl{\(P\)} die Aequivalenz:}{Primzahl \Hl{\(p\)} die Aequivalenz:}{\(P\) is the prime divisor}
\Mis{36}{or-f-HN01-331}{2, p.~331}{\(D(1)=N(\mathfrak{Z}_{\omega})=\prod p^{k(\overline{d}-1)}\)}{\(D(1)=\Hl{\pm}N(\mathfrak{Z}_{\omega})=\prod p^{k(\overline{d}-1)}\)}{the sign of the equation before it is lost; for \(K(i)\) the discriminant is \(-4\)}
\MisW{37}{or-f-HN01-332}{2, p.~332}{\Hl{deren} Elemente ebenfalls ein System}{\Hl{dessen} Elemente ebenfalls ein System}{it refers to „ein System``}
\Mis{38}{or-f-HN01-335}{2, p.~335}{\(a_{k-1}\alpha^{k-g-2}+\cdots+a_{\Hl{k-g-1}}\)}{\(a_{k-1}\alpha^{k-g-2}+\cdots+a_{\Hl{g+1}}\)}{the coefficient of \(t^{g}\) in (5) ends with \(a_{g+1}\)}
\Mis{39}{or-f-HN01-335}{2, p.~335}{\(C_{d-1}\pi^{d-h-2}+\cdots+pC_{\Hl{d-h-1}}\)}{\(C_{d-1}\pi^{d-h-2}+\cdots+pC_{\Hl{h+1}}\)}{the coefficient of \(\tau^{h}\) in (5) ends with \(pC_{h+1}\)}
\Mis{40}{or-f-HN01-335}{2, p.~335}{\(\pi^{-(\varrho+\overline{d}-1)}, \pi^{-(\varrho+\overline{d})}, \cdots\)}{\(\pi^{-(\varrho+\overline{d}-1)}, \pi^{-(\varrho+\overline{d}\Hl{-2})}, \cdots\)}{the exponents increase by one from \(-(\varrho+\overline{d}-1)\), as in the next formula}
\MisW{41}{or-f-HN01-335}{2, p.~335}{zu \(\Gamma_{\varrho}\) \Hl{reciproke} System ist also}{zu \(\Gamma_{\varrho}\) \Hl{complementäre} System ist also}{the complementary system was calculated; it is the reciprocal one with rows and columns interchanged (p.~\Go{en-f-HN01-332}{332})}
\Mis{42}{or-f-HN04a-57}{3, p.~57}{dagegen \(B\) \Hl{kleiner} ist als \(A\),}{dagegen \(B\) \Hl{größer} ist als \(A\),}{\(A-B\) is missing among the positive integers when \(B>A\)}
\Mis{43}{or-f-HN04a-57}{3, p.~57}{auf S. \Hl{51} gegebenen Definition}{auf S. \Hl{53} gegebenen Definition}{the approximate values are defined at the foot of p.~\Go{en-f-HN04a-53}{53}}
\MisW{44}{or-f-HN04a-62}{3, p.~62}{Näherungswerte von \Hl{\(A\)} einander gleich}{Näherungswerte von \Hl{\(A\) und \(A'\)} einander gleich}{the limits for \(A\) and \(A'\) are compared}
\Mis{45}{or-f-HN04a-71}{3, p.~71}{\(\Hl{f(x)}\)}{\(\Hl{f_{k}(x)}\)}{the \(A_{i}^{(k)}\) are the coefficients of \(f_{k}(x)\)}
\Mis{46}{or-f-HN04a-74}{3, p.~74}{\(\Hl{f(x)}\)}{\(\Hl{d(x)}\)}{the divisions give the greatest common divisor \(d(x)\)}
\Mis{47}{or-f-HN04a-74}{3, p.~74}{\(= x^{\mu}+A_1 x^{\mu-1}+\cdots+\Hl{A_n}\)}{\(= x^{\mu}+A_1 x^{\mu-1}+\cdots+\Hl{A_{\mu}}\)}{\(f(x)\) has the degree \(\mu\); so in the determinant}
\MisW{48}{or-f-HN04a-76}{3, p.~76}{höchstens \Hl{von} \((\mu+\nu-1)\)-ten Grade}{höchstens \Hl{vom} \((\mu+\nu-1)\)-ten Grade}{}
\Mis{49}{or-f-HN04a-79}{3, p.~79}{wie auf S. \Hl{70} bewiesen wurde, die}{wie auf S. \Hl{72} bewiesen wurde, die}{the congruence for the discriminants stands on p.~\Go{en-f-HN04a-72}{72}}
\Mis{50}{or-f-HN04a-83}{3, p.~83}{\((x)) \prod_{\Hl{i \lessgtr k}} R^{2}(f_i^{(0)}\)}{\((x)) \prod_{\Hl{i<k}} R^{2}(f_i^{(0)}\)}{every pair counts once, otherwise \(R^{4}\) would result; compare p.~\Go{en-f-HN04a-72}{72}}
\MisW{51}{or-f-HN04a-83}{3, p.~83}{\Hl{\(f_i(x)\) einer andern \(f_k(x)\)} kongruent}{\Hl{\(f_i^{(0)}(x)\) einer andern \(f_k^{(0)}(x)\)} kongruent}{the factors modulo \(p\) are meant, as in the resultant that follows}
\Mis{52}{or-f-HN04a-83}{3, p.~83}{\(R(f_i^{\Hl{0}}(x), f_k^{(0)}(x)\)}{\(R(f_i^{\Hl{(0)}}(x), f_k^{(0)}(x)\)}{}
\MisW{53}{or-f-HN04b-1}{4, p.~1}{auch auf \Hl{der} Untersuchung der algebraischen}{auch auf \Hl{die} Untersuchung der algebraischen}{``ausdehnen auf'' takes the accusative}
\Mis{54}{or-f-HN04b-3}{4, p.~3}{\(z^{n-1}+p^{\Hl{b_2}-2\delta} e_2 z^{n-2}\)}{\(z^{n-1}+p^{\Hl{\mathfrak{b}_2}-2\delta} e_2 z^{n-2}\)}{the order number \(\mathfrak{b}_2\) of \(b_2\), as in the first exponent}
\Mis{55}{or-f-HN04b-3}{4, p.~3}{\(z^{n-2}+\cdots+p^{\Hl{b_n}-n\delta} e_n = 0\)}{\(z^{n-2}+\cdots+p^{\Hl{\mathfrak{b}_n}-n\delta} e_n = 0\)}{the order number \(\mathfrak{b}_n\) of \(b_n\), as in the first exponent}
\Mis{56}{or-f-HN04b-4}{4, p.~4}{\(p^{\mathfrak{b}\Hl{i}-i\delta} e_i\)}{\(p^{\mathfrak{b}_i-i\delta} e_i\)}{index of \(\mathfrak{b}\), as in (4b.)}
\Mis{57}{or-f-HN04b-4}{4, p.~4}{\(z^{n-1}+\overline{b}_2 z^{n-2}+\cdots+\overline{b}_n\Hl{ z^{n}} = 0\)}{\(z^{n-1}+\overline{b}_2 z^{n-2}+\cdots+\overline{b}_n = 0\)}{the last coefficient is the constant term}
\Mis{58}{or-f-HN04b-4}{4, p.~4}{\(\displaystyle \varrho = e^{\frac{2\Hl{n} i}{s}}\)}{\(\displaystyle \varrho = e^{\frac{2\Hl{\pi} i}{s}}\)}{a primitive \(s\)-th root of unity}
\Mis{59}{or-f-HN04b-6}{4, p.~6}{\(\Hl{\mathrm{K}}(1, \alpha)\)}{\(\Hl{K}(1, \alpha)\)}{upright letter instead of the italic one}
\Mis{60}{or-f-HN04b-6}{4, p.~6}{\(c_i \Hl{=} c_i' \Mod{p^{r}}\)}{\(c_i \Hl{\equiv} c_i' \Mod{p^{r}}\)}{a congruence}
\Mis{61}{or-f-HN04b-7}{4, p.~7}{\(e_r^{(2)} \gamma^{(2)}+\cdots+e_r^{(n)} \gamma^{(\Hl{r})}\)}{\(e_r^{(2)} \gamma^{(2)}+\cdots+e_r^{(n)} \gamma^{(\Hl{n})}\)}{the last of the \(n\) numbers \(\gamma^{(i)}\), as in (2.)}
\Mis{62}{or-f-HN04b-7}{4, p.~7}{\(\Hl{c_{\varrho}^{(i)}}\)}{\(\Hl{e_{\varrho}^{(i)}}\)}{the coefficients of the series for \(c_i\) are called \(e_{\varrho}^{(i)}\)}
\Mis{63}{or-f-HN04b-7}{4, p.~7}{\(\Hl{c_{\varrho+1}^{(i)}}\)}{\(\Hl{e_{\varrho+1}^{(i)}}\)}{the coefficients of the series for \(c_i\) are called \(e_{\varrho+1}^{(i)}\)}
\MisW{64}{or-f-HN04b-9}{4, p.~9}{Bereich von \Hl{\(\gamma\)}, wenn ihre Näherungswerte}{Bereich von \Hl{\(p\)}, wenn ihre Näherungswerte}{so a few lines below: ``für den Bereich von \(p\)''}
\Mis{65}{or-f-HN04b-10}{4, p.~10}{§ \Hl{2}.}{§ \Hl{3}.}{§ 2 begins on p.~\Go{en-f-HN04b-6}{6}, § 4 follows on p.~\Go{en-f-HN04b-12}{12}}
\Mis{66}{or-f-HN04b-10}{4, p.~10}{\(= x^{n}+a_1 x^{n-1}+\cdots a_n = 0\)}{\(= x^{n}+a_1 x^{n-1}+\cdots\Hl{+} a_n = 0\)}{}
\Mis{67}{or-f-HN04b-11}{4, p.~11}{\(= g_1 x^{n-1}+\cdots+g_{\Hl{n-1}} = 0\)}{\(= g_1 x^{n-1}+\cdots+g_{\Hl{n}} = 0\)}{\emph{Uncertain.} \(n\) coefficients are needed; \(g_0 x^{n-1}+\cdots+g_{n-1}\) would do as well}
\Mis{68}{or-f-HN04b-14}{4, p.~14}{\(\gamma\) selbst, wie zu \Hl{bewiesen} war.}{\(\gamma\) selbst, wie zu \Hl{beweisen} war.}{}
\Mis{69}{or-f-HN04b-16}{4, p.~16}{\(\displaystyle p^{\frac{dd'+ee'}{e}} \varepsilon_0^{d'} = p^{\Hl{1}} \varepsilon\)}{\(\displaystyle p^{\frac{dd'+ee'}{e}} \varepsilon_0^{d'} = p^{\Hl{\frac{1}{e}}} \varepsilon\)}{since \(dd'+ee'=1\); fraction stroke and denominator are missing}
\MisW{70}{or-f-HN04b-16}{4, p.~16}{werden, in \Hl{welchen} \(d\) einen ganzzahligen}{werden, in \Hl{welcher} \(d\) einen ganzzahligen}{refers to ``Form''}
\Mis{71}{or-f-HN04b-17}{4, p.~17}{\(K(\Hl{1}, \alpha)\)}{\(K(\Hl{p}, \alpha)\)}{\(\beta\) is any number of \(K(p,\alpha)\), and below the quotient is a unit of \(K(p,\alpha)\)}
\MisW{72}{or-f-HN04b-17}{4, p.~17}{oder also die Ordnungszahl \(d\)}{oder also \Hl{mindestens }die Ordnungszahl \(d\)}{\emph{Uncertain.} Divisible by \(\pi^{d}\) means order at least \(d\); perhaps the word was left out by the author}
\Mis{73}{or-f-HN04b-20}{4, p.~20}{am Ende \Hl{der} vorigen Paragraphen}{am Ende \Hl{des} vorigen Paragraphen}{the end of § 4 is meant}
\Mis{74}{or-f-HN04b-22}{4, p.~22}{dem \(f\)-ten \Hl{Garde} mit modulo \(p\)}{dem \(f\)-ten \Hl{Grade} mit modulo \(p\)}{}
\MisW{75}{or-f-HN04b-22}{4, p.~22}{\(\varepsilon^{f}+g_1 \varepsilon^{f-1}+\cdots+g_f \Hl{=} 0 \Mod{\pi}\)}{\(\varepsilon^{f}+g_1 \varepsilon^{f-1}+\cdots+g_f \Hl{\equiv} 0 \Mod{\pi}\)}{a congruence, as on p.~\Go{en-f-HN04b-29}{29}, (1.)}
\Mis{76}{or-f-HN04b-24}{4, p.~24}{\(\displaystyle \frac{F(\overline{\gamma})}{F'(\overline{\gamma})^{2}} \text{(\Hl{5.})}\)}{\(\displaystyle \frac{F(\overline{\gamma})}{F'(\overline{\gamma})^{2}} \text{(\Hl{5a.})}\)}{\emph{Uncertain.} The number (5.) already stands at the top of the page; which number was intended is not certain}
\Mis{77}{or-f-HN04b-25}{4, p.~25}{\(\displaystyle \overline{\gamma}) h+\frac{F''(\Hl{\gamma})}{2!} h^{2}+\cdots\)}{\(\displaystyle \overline{\gamma}) h+\frac{F''(\Hl{\overline{\gamma}})}{2!} h^{2}+\cdots\)}{expansion at \(\overline{\gamma}\), as in the other terms}
\Mis{78}{or-f-HN04b-25}{4, p.~25}{Koeffizient von \Hl{\(\pi^{\varrho}\)} selbst durch}{Koeffizient von \Hl{\(\pi^{r}\)} selbst durch}{the coefficient \(\delta^{(r)}+\varepsilon^{(\varrho)}\xi^{(r-\varrho)}\) of \(\pi^{r}\) in the formula above}
\MisW{79}{or-f-HN04b-27}{4, p.~27}{Linearfaktor \Hl{\(\gamma_1\)} gemeinsam hat.}{Linearfaktor \Hl{\(x-\gamma_1\)} gemeinsam hat.}{}
\MisW{80}{or-f-HN04b-28}{4, p.~28}{folgende Zerlegung in \Hl{Linarfaktoren}:}{folgende Zerlegung in \Hl{Linearfaktoren}:}{}
\Mis{81}{or-f-HN04b-31}{4, p.~31}{\(= \Hl{b_1^{(i)} p+\cdots+b_r^{(i)}} p^{r}\)}{\(= \Hl{b_i^{(1)} p+\cdots+b_i^{(r)}} p^{r}\)}{the coefficients of \(B_i\) on p.~\Go{en-f-HN04b-30}{30}; the two indices are interchanged}
\Mis{82}{or-f-HN04b-31}{4, p.~31}{\(\pi^{e-2}+\cdots+i \Hl{\mathrm{B}_i} \pi^{i-1}+\cdots+B_1\)}{\(\pi^{e-2}+\cdots+i \Hl{B_i} \pi^{i-1}+\cdots+B_1\)}{upright letter instead of the italic one}
\MisW{83}{or-f-HN04b-31}{4, p.~31}{Ordnungszahl \(e\) von \Hl{\(\pi\)} durch \(p\) nicht}{Ordnungszahl \(e\) von \Hl{\(p\)} durch \(p\) nicht}{\emph{Uncertain.} On p.~\Go{en-f-HN04b-17}{17} it is \(p\) that has the order number \(e\); perhaps he means the exponent belonging to \(\pi\)}
\Mis{84}{or-f-HN04b-32}{4, p.~32}{\(\psi_0(\pi) = \pi^{e}\Hl{-}B_0 = \pi^{e}-p \varepsilon_0\)}{\(\psi_0(\pi) = \pi^{e}\Hl{+}B_0 = \pi^{e}-p \varepsilon_0\)}{\emph{Uncertain.} In (5.), p.~\Go{en-f-HN04b-30}{30}, the last term is \(+B_0\), and \(\pi^{e}=p\varepsilon\) gives \(B_0\equiv-p\varepsilon_0\). Uncertain whether Hensel means a new \(B_0\) here.}
\Mis{85}{or-f-HN08-5}{5, p.~5}{\(=a_{0}+\Hl{p_{1}A}\)}{\(=a_{0}+\Hl{pA_{1}}\)}{The index has slipped from \(A\) to \(p\); compare the next lines.}
\MisW{86}{or-f-HN08-18}{5, p.~18}{liegt nicht \Hl{vor und} von vornherein}{liegt nicht \Hl{vor, und} von vornherein}{Hensel's own correction, p.~\Go{en-f-HN08-349}{349}.}
\Mis{87}{or-f-HN08-19}{5, p.~19}{von \Hl{\(f(x)\) und \(g(x)\)}, und damit}{von \Hl{\(f(z)\) und \(g(z)\)}, und damit}{so on p.~\Go{en-f-HN08-18}{18}}
\Mis{88}{or-f-HN08-19}{5, p.~19}{\(+\cdots=0,\mathrm{oo}\cdots \Hl{c_{\sigma}c_{\sigma+1}}\cdots\)}{\(+\cdots=0,\mathrm{oo}\cdots \Hl{d_{\sigma}d_{\sigma+1}}\cdots\)}{These are the coefficients of \(D\).}
\Mis{89}{or-f-HN08-23}{5, p.~23}{\(O_{r+k}=p^{r+k}\)}{\(O_{r+k}=p^{r+k\Hl{+1}}\)}{\(p^{r+1}+p^{r+1}(p-1)=p^{r+2}\), and so on; it then agrees with \(O_{k}=p^{k+1}\) above.}
\Mis{90}{or-f-HN08-23}{5, p.~23}{\(=p\Hl{\varepsilon^{k}}\)}{\(=p\Hl{\varepsilon_{k}}\)}{}
\Mis{91}{or-f-HN08-25}{5, p.~25}{\(\Hl{\overline{121110022100121}}\ldots\)}{\(\Hl{\overline{121110022100}121}\ldots\)}{The period has 12 digits, as the text below says; the last three begin the next period.}
\Mis{92}{or-f-HN08-27}{5, p.~27}{\(p^{\alpha}(a_{\alpha}+a_{\alpha+1}\Hl{p^{\alpha+1}}+\cdots)\)}{\(p^{\alpha}(a_{\alpha}+a_{\alpha+1}\Hl{p}+\cdots)\)}{The factor \(p^{\alpha}\) has been taken out.}
\Mis{93}{or-f-HN08-44}{5, p.~44}{\(\displaystyle \frac{b_{0}}{c_{0}}+\Hl{\frac{b_{0}c_{1}-b_{1}c_{0}}{c_{0}^{2}}}+\cdots\)}{\(\displaystyle \frac{b_{0}}{c_{0}}+\Hl{\frac{b_{1}c_{0}-b_{0}c_{1}}{c_{0}^{2}}p}+\cdots\)}{From \(\beta=\gamma\cdot\frac{\beta}{\gamma}\): the sign is reversed and the factor \(p\) is missing.}
\Mis{94}{or-f-HN08-56}{5, p.~56}{\(\Hl{Rf((x)}, f'(x))\)}{\(\Hl{R(f(x)}, f'(x))\)}{bracket and \(f\) transposed}
\MisW{95}{or-f-HN08-61}{5, p.~61}{folgt aus der Gleichung \Hl{(5) a. S. 59}:}{folgt aus der Gleichung \Hl{(6) a. S. 60}:}{(5) holds for \(A_0=1\); the factor \(A_0^{\mu-1}\) comes from (6) with \(g=f'\), \(\nu=\mu-1\).}
\Mis{96}{or-f-HN08-64}{5, p.~64}{\(\cdots)(p^{\beta}x^{n}\cdots)=p^{\alpha+\beta}x^{m+n}\)}{\(\cdots)(p^{\beta}x^{n}\Hl{+}\cdots)=p^{\alpha+\beta}x^{m+n}\)}{as in the first factor}
\Mis{97}{or-f-HN08-67}{5, p.~67}{\(F(x)\)}{\(F\Hl{'}(x)\)}{The prime has dropped out; the print has a gap.}
\MisW{98}{or-f-HN08-69}{5, p.~69}{Kongruenz (6) die neue \Hl{Kougruenz}:}{Kongruenz (6) die neue \Hl{Kongruenz}:}{}
\Mis{99}{or-f-HN08-74}{5, p.~74}{\(\overline{F}(\Hl{x})=A_0\overline{x}^{\lambda}+A_1\overline{x}^{\lambda-1}\)}{\(\overline{F}(\Hl{\overline{x}})=A_0\overline{x}^{\lambda}+A_1\overline{x}^{\lambda-1}\)}{The variable on the right is \(\overline{x}\).}
\Mis{100}{or-f-HN08-79}{5, p.~79}{Kongruenz (\Hl{4a}) eine Zerlegung:}{Kongruenz (\Hl{5a}) eine Zerlegung:}{the congruence just derived is (5a)}
\Mis{101}{or-f-HN08-80}{5, p.~80}{\((x-\Hl{p-1})\)}{\((x-\Hl{\overline{p-1}})\)}{as in (1a): the root is \(p-1\)}
\Mis{102}{or-f-HN08-83}{5, p.~83}{\(\displaystyle \overline{\omega}_1=\cos\Hl{\frac{2\pi}{p}+i\sin\frac{2\pi}{p}}\)}{\(\displaystyle \overline{\omega}_1=\cos\Hl{\frac{2\pi}{p-1}+i\sin\frac{2\pi}{p-1}}\)}{a primitive \((p-1)\)-th root, as higher on the page and in (4b), p.~\Go{en-f-HN08-91}{91}}
\Mis{103}{or-f-HN08-85}{5, p.~85}{\(p\)-adische Einheit \Hl{\(B\)} ist in}{\(p\)-adische Einheit \Hl{\(B_0\)} ist in}{the unit is \(B_0\) in (1); \(B\) is the general number in (1a)}
\Mis{104}{or-f-HN08-92}{5, p.~92}{\((\omega_0, \omega_1, \ldots \Hl{\omega_{p-1}})\)}{\((\omega_0, \omega_1, \ldots \Hl{\omega_{p-2}})\)}{there are \(p-1\) roots, numbered from 0; so in (6)}
\MisW{105}{or-f-HN08-97}{5, p.~97}{\Hl{\(x\)} \Sp{eine algebraische Zahl \(\lambda^{\text{ten}}\) Grades}.}{\Hl{\(\alpha\)} \Sp{eine algebraische Zahl \(\lambda^{\text{ten}}\) Grades}.}{the number is \(\alpha\); \(x\) is the variable}
\Mis{106}{or-f-HN08-99}{5, p.~99}{sei nun \Hl{\(\alpha_1\)} eine \Sp{ganze} algebraische}{sei nun \Hl{\(\alpha\)} eine \Sp{ganze} algebraische}{the number is called \(\alpha\) in what follows}
\Mis{107}{or-f-HN08-101}{5, p.~101}{sind nun \Hl{reelle} \Sp{ganze} Zahlen,}{sind nun \Hl{rationale} \Sp{ganze} Zahlen,}{Hensel's own correction, p.~\Go{en-f-HN08-349}{349}.}
\Mis{108}{or-f-HN08-101}{5, p.~101}{\Hl{reellen}}{\Hl{rationalen}}{Hensel's own correction, p.~\Go{en-f-HN08-349}{349}.}
\Mis{109}{or-f-HN08-103}{5, p.~103}{\(\lambda\) konjugierten \Hl{Zahl} \(\beta_i\) ist}{\(\lambda\) konjugierten \Hl{Zahlen} \(\beta_i\) ist}{}
\Mis{110}{or-f-HN08-105}{5, p.~105}{\(\Hl{N}(m)=m^{\lambda}\)}{\(\Hl{n}(m)=m^{\lambda}\)}{the norm is written \(n\) in (5) and everywhere else}
\Mis{111}{or-f-HN08-105}{5, p.~105}{\(\beta_2-\beta_3)^2\cdots\Hl{(\beta_{n-1}-\beta_n)^2}\)}{\(\beta_2-\beta_3)^2\cdots\Hl{(\beta_{\lambda-1}-\beta_{\lambda})^2}\)}{there are \(\lambda\) conjugate numbers}
\Mis{112}{or-f-HN08-109}{5, p.~109}{\(\Hl{\gamma_{(\lambda)}^{(\lambda)}}\)}{\(\Hl{\gamma_{\lambda}^{(\lambda)}}\)}{the lower index is \(\lambda\), as in the rest of the row}
\Mis{113}{or-f-HN08-110}{5, p.~110}{\(v_1\gamma^{(1)}+\Hl{v_1}\gamma^{(2)}+\cdots+v_{\lambda}\)}{\(v_1\gamma^{(1)}+\Hl{v_2}\gamma^{(2)}+\cdots+v_{\lambda}\)}{the numbers are \(v_1, v_2, \ldots v_{\lambda}\)}
\Mis{114}{or-f-HN08-117}{5, p.~117}{\(\Hl{\gamma^{(\lambda)}}\)}{\(\Hl{\gamma^{(i)}}\)}{all elements are meant, as in (5b)}
\Mis{115}{or-f-HN08-118}{5, p.~118}{rationalen \Hl{Koffizienten} genügt,}{rationalen \Hl{Koeffizienten} genügt,}{}
\Mis{116}{or-f-HN08-121}{5, p.~121}{\(\overline{v}_{i}=\Hl{v_{i}-v_{i}^{(0)}}\)}{\(\displaystyle \overline{v}_{i}=\Hl{\frac{v_{i}-v_{i}^{(0)}}{p}}\)}{from \(v_{i}=v_{i}^{(0)}+p\overline{v}_{i}\)}
\Mis{117}{or-f-HN08-123}{5, p.~123}{\(\Hl{\overline{u}_{i}}=p^{\delta}\overline{u}_{i}\)}{\(\Hl{u_{i}}=p^{\delta}\overline{u}_{i}\)}{by comparison of the coefficients in the equation before}
\Mis{118}{or-f-HN08-124}{5, p.~124}{\(p(u_{1}'\gamma^{(1)}+\cdots+u_{\lambda}'\Hl{p})\)}{\(p(u_{1}'\gamma^{(1)}+\cdots+u_{\lambda}'\Hl{\gamma^{(\lambda)}})\)}{the sum in the bracket is \(\gamma'\) in (4)}
\Mis{119}{or-f-HN08-127}{5, p.~127}{\(\displaystyle =\frac{\Hl{\varepsilon^{-(r)}}}{p^{r}}+\frac{\varepsilon^{-(r-1)}}{p^{r-1}}\)}{\(\displaystyle =\frac{\Hl{\varepsilon^{(-r)}}}{p^{r}}+\frac{\varepsilon^{-(r-1)}}{p^{r-1}}\)}{the first digit, written \(\varepsilon^{(-r)}\) in the same line}
\Mis{120}{or-f-HN08-128}{5, p.~128}{\(\delta=\Hl{\delta^{(0)},\delta^{(1)}\delta^{(2)}}\ldots\)}{\(\delta=\Hl{\xi^{(0)},\xi^{(1)}\xi^{(2)}}\ldots\)}{the digits are called \(\xi\) on p.~\Go{en-f-HN08-129}{129}; \(\delta^{(k)}\) are the approximate values in (10)}
\Mis{121}{or-f-HN08-128}{5, p.~128}{\(\delta=\Hl{\delta^{(0)}+\delta^{(1)}p}+\cdots\)}{\(\delta=\Hl{\xi^{(0)}+\xi^{(1)}p}+\cdots\)}{the digits are called \(\xi\) on p.~\Go{en-f-HN08-129}{129}; \(\delta^{(k)}\) are the approximate values in (10)}
\Mis{122}{or-f-HN08-130}{5, p.~130}{Kapitels \Hl{mstande}, zu entscheiden,}{Kapitels \Hl{imstande}, zu entscheiden,}{Hensel's own correction, p.~\Go{en-f-HN08-349}{349}.}
\Mis{123}{or-f-HN08-133}{5, p.~133}{\(\Hl{K(\alpha)}\)}{\(\Hl{K(\alpha_{i})}\)}{the digits of \(\beta_{i}\) lie in the conjugate field \(K(\alpha_{i})\); so on p.~\Go{en-f-HN08-148}{148}}
\Mis{124}{or-f-HN08-134}{5, p.~134}{\(p\) ganze \Hl{Koffizienten}; die Zahl}{\(p\) ganze \Hl{Koeffizienten}; die Zahl}{}
\MisW{125}{or-f-HN08-135}{5, p.~135}{gebrochen, jenachdem \Hl{\(B_{\lambda}\)} eine Einheit}{gebrochen, jenachdem \Hl{\(B_{0}\)} eine Einheit}{\(\beta\) is an integer when \(B_{0}\) is a unit (p.~\Go{en-f-HN08-134}{134})}
\Mis{126}{or-f-HN08-143}{5, p.~143}{\(\mathfrak{p}^{\varrho+\varrho'}\) und \(\mathfrak{p}^{\varrho-\varrho'}\) \Hl{genau teilbar}.}{\(\mathfrak{p}^{\varrho+\varrho'}\) und \(\mathfrak{p}^{\varrho-\varrho'}\) \Hl{teilbar}.}{``genau'' stands twice in the clause}
\Mis{127}{or-f-HN08-148}{5, p.~148}{konjugierten \Hl{Primzalhen} \(\pi_{i}\)}{konjugierten \Hl{Primzahlen} \(\pi_{i}\)}{}
\Mis{128}{or-f-HN08-155}{5, p.~155}{des \Hl{Euklididischen} Verfahrens}{des \Hl{Euklidischen} Verfahrens}{one syllable printed twice at the end of the line}
\Mis{129}{or-f-HN08-158}{5, p.~158}{durch \Hl{ihren} konjugierten \(\alpha_{2}\),}{durch \Hl{ihre} konjugierten \(\alpha_{2}\),}{accusative after durch}
\Mis{130}{or-f-HN08-160}{5, p.~160}{\(F(x)=f(x)g(x)h(x)\)}{\(F(x)=\Hl{A_{0}}f(x)g(x)h(x)\)}{the factors in (7), (7a), (7b) have leading coefficient 1; so in (8)}
\Mis{131}{or-f-HN08-162}{5, p.~162}{vorgelegten Gleichung (\Hl{2}), so ist}{vorgelegten Gleichung (\Hl{5}), so ist}{the equation is (5) on p.~\Go{en-f-HN08-160}{160}}
\Mis{132}{or-f-HN08-162}{5, p.~162}{\(\Hl{D(f(x)g(x)h(x))=\pm }\)}{\(\Hl{D(A_{0}f(x)g(x)h(x))=\pm A_{0}^{2n-1}}\)}{\emph{Uncertain.} By (8a) on p.~\Go{en-f-HN08-61}{61}, when \(f\), \(g\), \(h\) have leading coefficient 1; the conclusion stays right. Nothing is missing if \(A_0\) is put into one of the factors.}
\Mis{133}{or-f-HN08-163}{5, p.~163}{\(\Hl{\varphi}(\alpha)\)}{\(\Hl{\psi}(\alpha)\)}{the function with ordinary rational coefficients is \(\psi\) in (4)}
\Mis{134}{or-f-HN08-166}{5, p.~166}{\(\displaystyle \Hl{\frac{\beta}{\gamma}}\)}{\(\displaystyle \Hl{\frac{\gamma}{\beta}}\)}{so in the equations that follow}
\Mis{135}{or-f-HN08-168}{5, p.~168}{\(\gamma_{1}\gamma_{2}\Hl{,}\cdots\gamma_{\lambda}=n_{\mathfrak{p}_{f}}(\gamma)\)}{\(\gamma_{1}\gamma_{2}\cdots\gamma_{\lambda}=n_{\mathfrak{p}_{f}}(\gamma)\)}{a product, not a list}
\Mis{136}{or-f-HN08-177}{5, p.~177}{\(\displaystyle \frac{\beta}{\beta'}\sim\frac{\mathfrak{d}_{\beta}}{\mathfrak{d}_{\Hl{\beta}}}\)}{\(\displaystyle \frac{\beta}{\beta'}\sim\frac{\mathfrak{d}_{\beta}}{\mathfrak{d}_{\Hl{\beta'}}}\)}{so on p.~\Go{en-f-HN08-178}{178}}
\Mis{137}{or-f-HN08-186}{5, p.~186}{\(\sigma=\Hl{p^{f}-1}\)}{\(\sigma=\Hl{p^{f}}\)}{equation (3) also has the root 0; \(\sigma=p^{f}\) in (3a)}
\Mis{138}{or-f-HN08-187}{5, p.~187}{\(\Hl{d-1}\)}{\(\Hl{d}\)}{(1b) has \(d\) members, as is said at (3a)}
\Mis{139}{or-f-HN08-191}{5, p.~191}{\(\Hl{\eta^{p^{f_{0}+1}}}=\eta_{0}^{p}, \cdots \eta_{0}^{p^{f_{0}+l}}\)}{\(\Hl{\eta_{0}^{p^{f_{0}+1}}}=\eta_{0}^{p}, \cdots \eta_{0}^{p^{f_{0}+l}}\)}{so in the whole line}
\Mis{140}{or-f-HN08-192}{5, p.~192}{\(\Hl{g^{(0)}}(x)\)}{\(\Hl{\overline{g}^{(0)}}(x)\)}{the factor in the congruence before it}
\Mis{141}{or-f-HN08-200}{5, p.~200}{\(\displaystyle h=-\Hl{\frac{\psi_{0}(\pi_{0})}{\psi_{0}'(\pi_{0})}}\)}{\(\displaystyle h=-\Hl{\frac{\psi(\pi_{0})}{\psi'(\pi_{0})}}\)}{\(\psi_0(\pi_0)=0\), since \(\pi_0\) is a root of (6) on p.~\Go{en-f-HN08-198}{198}}
\Mis{142}{or-f-HN08-205}{5, p.~205}{\(\displaystyle c_i=\Hl{\sum\limits_{k}\eta_k^{(i)}\Pi_0^{k-1}}\)}{\(\displaystyle c_i=\Hl{-\sum\limits_{k}\eta_k^{(i)}\Pi_0^{k}}\)}{\emph{Uncertain.} \(\eta_k^{(i)}\) comes from \(\varepsilon_k\), which has the factor \(\Pi_0^{k+1}\); minus sign as on p.~\Go{en-f-HN08-197}{197}. Perhaps only the numbering of the \(\eta\) differs.}
\Mis{143}{or-f-HN08-206}{5, p.~206}{\(\Pi_0c_kk\pi^{k-1}+\cdots+\Pi_0\Hl{p}c_1\)}{\(\Pi_0c_kk\pi^{k-1}+\cdots+\Pi_0c_1\)}{derivative of \(\Pi_0c_1x\) in (14)}
\Mis{144}{or-f-HN08-207}{5, p.~207}{\(\psi(\Hl{x})=\pi^{e}+pc_{e-1}\pi^{e-1}\)}{\(\psi(\Hl{\pi})=\pi^{e}+pc_{e-1}\pi^{e-1}\)}{so in (6) on p.~\Go{en-f-HN08-203}{203}}
\Mis{145}{or-f-HN08-208}{5, p.~208}{\(\Hl{pc_i}\)}{\(\Hl{c_i}\)}{\emph{Uncertain.} In \(pc_0\) the term with \(p^{2s+1}\) has the order \(e(2s+1)\) and must stay; so the theorem below. Or \(p^{2s+2}\) in place of \(p^{2s+1}\).}
\Mis{146}{or-f-HN08-208}{5, p.~208}{definiert \Hl{sind}, deren Koeffizienten}{definiert \Hl{ist}, deren Koeffizienten}{the subject is the prime \(\pi\)}
\MisW{147}{or-f-HN08-211}{5, p.~211}{Wurzeln der \Hl{irrduktiblen} Gleichung}{Wurzeln der \Hl{irre duktiblen} Gleichung}{}
\Mis{148}{or-f-HN08-217}{5, p.~217}{von \(p\) \Hl{teilbar} wäre, so besäße}{von \(p\) \Hl{geteilt} wäre, so besäße}{\emph{Uncertain.} \(u_i=\frac{v_i}{p}\) has \(p\) in the denominator; the wording that was meant is not certain}
\Mis{149}{or-f-HN08-219}{5, p.~219}{\(c_{e-1}\pi_1^{e-2}+\cdots pic_i\pi_1^{i-1}\)}{\(c_{e-1}\pi_1^{e-2}+\cdots\Hl{+} pic_i\pi_1^{i-1}\)}{a plus sign is missing}
\Mis{150}{or-f-HN08-220}{5, p.~220}{\(K(\eta)\) darstellbar \Hl{ist}. Auch hier}{\(K(\eta)\) darstellbar \Hl{sind}. Auch hier}{the subject is alle ganzen Zahlen}
\Mis{151}{or-f-HN08-222}{5, p.~222}{\(\Hl{f^{\text{ter}}}\)}{\(\Hl{e^{\text{ter}}}\)}{the partial system has \(e\) rows; so on p.~\Go{en-f-HN08-223}{223}}
\Mis{152}{or-f-HN08-223}{5, p.~223}{die \Hl{Körperdiskriminante} auch}{die \Hl{Determinante} auch}{\emph{Uncertain.} \(\Delta(\eta,\pi)\) is meant: the argument gives, and (5) needs, divisibility of \(\Delta(\eta,\pi)\); the discriminant is its square. The exact wording meant is uncertain.}
\MisW{153}{or-f-HN08-224}{5, p.~224}{Determinanten durch die \Hl{Diskriminante}:}{Determinanten durch die \Hl{Determinante}:}{(6a) is the determinant, not its square; so on p.~\Go{en-f-HN08-225}{225}}
\Mis{154}{or-f-HN08-225}{5, p.~225}{\(H(\Hl{\pi^{(k)}})\)}{\(H(\Hl{\pi_k})\)}{as in (7)}
\Mis{155}{or-f-HN08-227}{5, p.~227}{\(c_{ik}|^{2}|\overline{\gamma}_l^{(k)}|^{2}.\text{(\Hl{11a})}\)}{\(c_{ik}|^{2}|\overline{\gamma}_l^{(k)}|^{2}.\text{(\Hl{12a})}\)}{(11a) already stands on p.~\Go{en-f-HN08-226}{226}, and p.~\Go{en-f-HN08-246}{246} refers to that one}
\MisW{156}{or-f-HN08-231}{5, p.~231}{gehörigen \Hl{Diskriminantenteilern}, d.}{gehörigen \Hl{Diskriminantenteiler}, d.}{genitive after "aller"}
\Mis{157}{or-f-HN08-232}{5, p.~232}{\(\overline{\delta}_m^{(k)},\overline{\varepsilon}_m^{(\Hl{i})}|=|\overline{\gamma}_{k_1}^{(i_1)}\)}{\(\overline{\delta}_m^{(k)},\overline{\varepsilon}_m^{(\Hl{l})}|=|\overline{\gamma}_{k_1}^{(i_1)}\)}{the third block has its own index \(l\); so on p.~\Go{en-f-HN08-233}{233}}
\Mis{158}{or-f-HN08-234}{5, p.~234}{\(u_1\eta^{(1)}+\Hl{u_1}\eta^{(2)}+\cdots+u_n\)}{\(u_1\eta^{(1)}+\Hl{u_2}\eta^{(2)}+\cdots+u_n\)}{}
\Mis{159}{or-f-HN08-234}{5, p.~234}{nun genau \Hl{derselbe} für jede der}{nun genau \Hl{dasselbe} für jede der}{\emph{Uncertain.} Or "derselbe Satz"}
\Mis{160}{or-f-HN08-237}{5, p.~237}{Diskriminanten \Hl{der} Körpers \(K(\alpha)\)}{Diskriminanten \Hl{des} Körpers \(K(\alpha)\)}{}
\Mis{161}{or-f-HN08-239}{5, p.~239}{\(\xi=u_1\xi^{(1)}+\cdots+u_n\xi^{(n}\)}{\(\xi=u_1\xi^{(1)}+\cdots+u_n\xi^{(n\Hl{)}}\)}{the closing bracket is missing}
\Mis{162}{or-f-HN08-242}{5, p.~242}{\(D(\Hl{\mathfrak{p}^{r}})=n\left(\left(\prod\limits_{\mathfrak{p}}\mathfrak{p}^{r}\right)^{2}\right)\)}{\(D(\Hl{\mathfrak{d}})=n\left(\left(\prod\limits_{\mathfrak{p}}\mathfrak{p}^{r}\right)^{2}\right)\)}{the left side of (8), into which (8a) is substituted}
\Mis{163}{or-f-HN08-242}{5, p.~242}{\(\mathfrak{d})=(-1)^{n-\Hl{f}}n(\mathfrak{d}^{2}\mathfrak{Z})\)}{\(\mathfrak{d})=(-1)^{n-\Hl{h}}n(\mathfrak{d}^{2}\mathfrak{Z})\)}{\(h\) is the number of real irreducible factors; see (8) and (9) on p.~\Go{en-f-HN08-237}{237}}
\Mis{164}{or-f-HN08-244}{5, p.~244}{rechts den \Hl{auf die} Primzahl \(p\)}{rechts den \Hl{zu der} Primzahl \(p\)}{\emph{Uncertain.} Or "auf die Primzahl \(p\) bezüglichen Teil"}
\Mis{165}{or-f-HN08-247}{5, p.~247}{\(\overline{a}_{k}^{(i)})(1)(a_{k}^{(i)})=\Hl{(1}\)}{\(\overline{a}_{k}^{(i)})(1)(a_{k}^{(i)})=\Hl{(1)}\)}{Hensel's own correction, p.~\Go{en-f-HN08-349}{349}.}
\Mis{166}{or-f-HN08-247}{5, p.~247}{\(\overline{H}_{1}\) und \Hl{\(\overline{H}_{1}\)}, so bestehen offenbar}{\(\overline{H}_{1}\) und \Hl{\(\overline{H}_{2}\)}, so bestehen offenbar}{the rows corresponding to \(V_1\) and \(V_2\)}
\MisW{167}{or-f-HN08-249}{5, p.~249}{aus \Hl{(3)} folgenden Kompositionsgleichungen:}{aus \Hl{(6a)} folgenden Kompositionsgleichungen:}{\emph{Uncertain.} (6b) is (6a) written out; (3) speaks only of a system and its reciprocal. Perhaps he means the rule of composition used in (3).}
\Mis{168}{or-f-HN08-251}{5, p.~251}{Horizontalreihe \Hl{\(H_{1}\)} von \((\breve{\eta}_{k}^{(i)})\)}{Horizontalreihe \Hl{\(\breve{H}_{1}\)} von \((\breve{\eta}_{k}^{(i)})\)}{the row belongs to the complementary system}
\Mis{169}{or-f-HN08-251}{5, p.~251}{endlich z. B. \Hl{\(H_{1}\)} in \(\breve{H}_{i}\) übergeht,}{endlich z. B. \Hl{\(\breve{H}_{1}\)} in \(\breve{H}_{i}\) übergeht,}{the row belongs to the complementary system}
\Mis{170}{or-f-HN08-251}{5, p.~251}{\((\Hl{\eta_{i}^{(1)}, \ldots \eta_{i}^{(n)}})\)}{\((\Hl{\breve{\eta}_{i}^{(1)}, \ldots \breve{\eta}_{i}^{(n)}})\)}{elements of \(\breve{H}_{i}\)}
\Mis{171}{or-f-HN08-251}{5, p.~251}{\(\displaystyle \sum_{k=1}^{n}\eta_{k}^{(i)}\breve{\eta}_{k}^{(l)}=\Hl{\delta_{i}}\)}{\(\displaystyle \sum_{k=1}^{n}\eta_{k}^{(i)}\breve{\eta}_{k}^{(l)}=\Hl{\delta_{il}}\)}{as in (9b)}
\Mis{172}{or-f-HN08-252}{5, p.~252}{\(\displaystyle S(w\Hl{w})=\sum_{i}\sum_{l}u_{i}\breve{u}_{l}\delta_{il}\)}{\(\displaystyle S(w\Hl{\breve{w}})=\sum_{i}\sum_{l}u_{i}\breve{u}_{l}\delta_{il}\)}{from (11a); so in the theorem that follows}
\Mis{173}{or-f-HN08-253}{5, p.~253}{\(\Hl{\eta^{(i)})}\)}{\(\Hl{(\eta^{(i)})}\)}{Hensel's own correction, p.~\Go{en-f-HN08-349}{349}.}
\Mis{174}{or-f-HN08-255}{5, p.~255}{\(\displaystyle \sum_{i=1}^{\Hl{n}}(u_{0}+u_{1}\eta_{i}+\cdots+u_{\nu-1}\)}{\(\displaystyle \sum_{i=1}^{\Hl{\nu}}(u_{0}+u_{1}\eta_{i}+\cdots+u_{\nu-1}\)}{\(g(x)\) has \(\nu\) roots}
\Mis{175}{or-f-HN08-255}{5, p.~255}{\(\displaystyle \frac{\eta^{\nu-1}}{g'(\eta)}, \frac{\eta^{\Hl{(\nu-2)}}}{g'(\eta)}, \cdots\)}{\(\displaystyle \frac{\eta^{\nu-1}}{g'(\eta)}, \frac{\eta^{\Hl{\nu-2}}}{g'(\eta)}, \cdots\)}{a power, as in (17a)}
\Mis{176}{or-f-HN08-256}{5, p.~256}{\(\displaystyle \times\frac{\varphi(x)}{(x-\eta_{l})\varphi'(\Hl{\eta})}\)}{\(\displaystyle \times\frac{\varphi(x)}{(x-\eta_{l})\varphi'(\Hl{\eta_{l}})}\)}{the term belongs to the root \(\eta_l\)}
\Mis{177}{or-f-HN08-257}{5, p.~257}{die folgenden \Hl{\(ef\)} Gleichungen:}{die folgenden \Hl{\((ef)^{2}\)} Gleichungen:}{one equation for each pair of index systems \((i,k)\), \((i',k')\); compare the \(\nu^2\) equations on p.~\Go{en-f-HN08-255}{255}}
\Mis{178}{or-f-HN08-258}{5, p.~258}{\(\Hl{\eta^{(i)}}\)}{\(\Hl{\breve{\eta}^{(i)}}\)}{the elements of the complementary system}
\MisW{179}{or-f-HN08-265}{5, p.~265}{\Hl{Körperdiskriminante} primitiv,}{\Hl{Fundamentaldiskriminante} primitiv,}{so on p.~\Go{en-f-HN08-264}{264}}
\MisW{180}{or-f-HN08-265}{5, p.~265}{\Hl{Körperdiskriminante} \(\mathfrak{D}(u_{1}, u_{2}, \ldots u_{n})\).}{\Hl{Fundamentaldiskriminante} \(\mathfrak{D}(u_{1}, u_{2}, \ldots u_{n})\).}{\(\mathfrak{D}(u_1,\ldots u_n)\) is the fundamental discriminant, p.~\Go{en-f-HN08-263}{263}}
\Mis{181}{or-f-HN08-267}{5, p.~267}{dort alle \Hl{Koffizienten} durch ihre}{dort alle \Hl{Koeffizienten} durch ihre}{}
\Mis{182}{or-f-HN08-269}{5, p.~269}{\(w_{k}-w_{l}=\pi_{k}-\Hl{\pi}\)}{\(w_{k}-w_{l}=\pi_{k}-\Hl{\pi_{l}}\)}{since \(w_l=\pi_l\)}
\Mis{183}{or-f-HN08-270}{5, p.~270}{\(\Hl{\pi_{i}-\pi_{k}}\)}{\(\Hl{\pi_{k}-\pi_{l}}\)}{belonging to \(w_k-w_l\), as in (9a)}
\Mis{184}{or-f-HN08-270}{5, p.~270}{\(\Hl{\prod_{i, k=1}^{e}}(\pi_{i}-\pi_{k})^{2}=|\)}{\(\Hl{\prod_{i>k}}(\pi_{i}-\pi_{k})^{2}=|\)}{with all \(i,k\) the product is zero; the square of the determinant takes each pair once}
\MisW{185}{or-f-HN08-272}{5, p.~272}{empfunden wurde, weil \Hl{ür} sie und für}{empfunden wurde, weil \Hl{für} sie und für}{the first letter has fallen out}
\Mis{186}{or-f-HN08-276}{5, p.~276}{\((\eta_{1}+\eta_{2}(\pi_{i}\Hl{-}\pi_{k})+\cdots)\)}{\((\eta_{1}+\eta_{2}(\pi_{i}\Hl{+}\pi_{k})+\cdots)\)}{\(\pi_i^2-\pi_k^2=(\pi_i-\pi_k)(\pi_i+\pi_k)\)}
\Mis{187}{or-f-HN08-277}{5, p.~277}{\(\eta_{1}''\pi''+\eta_{2}''\Hl{\pi_{2}''^{2}}+\cdots\)}{\(\eta_{1}''\pi''+\eta_{2}''\Hl{\pi''^{2}}+\cdots\)}{the series proceeds in powers of \(\pi''\)}
\Mis{188}{or-f-HN08-279}{5, p.~279}{\((f=1, 2, \cdots\)}{\((f=1, 2, \cdots\Hl{)}\)}{}
\Mis{189}{or-f-HN08-279}{5, p.~279}{\(\Hl{\overset{(i)}{\mathfrak{p}}_{f}}\)}{\(\Hl{\overset{(f)}{\mathfrak{p}}_{i}}\)}{so in (4), p.~\Go{en-f-HN08-278}{278}, and further down on this page}
\Mis{190}{or-f-HN08-285}{5, p.~285}{\(\text{(\Hl{3a})}\)}{\(\text{(\Hl{2b})}\)}{it stands between (2a) and (2c)}
\Mis{191}{or-f-HN08-285}{5, p.~285}{\(H_{f_{0}}(x)=\prod_{\overline{f}_{0}|\Hl{f}}G_{\overline{f}_{0}}(x)\)}{\(H_{f_{0}}(x)=\prod_{\overline{f}_{0}|\Hl{f_{0}}}G_{\overline{f}_{0}}(x)\)}{the next sentence: over all divisors of \(f_0\)}
\Mis{192}{or-f-HN08-287}{5, p.~287}{Funktion von \Hl{\(\alpha\)} mit ganzzahligen}{Funktion von \Hl{\(x\)} mit ganzzahligen}{\(G_f(x)\) is a function of \(x\)}
\Mis{193}{or-f-HN08-292}{5, p.~292}{\(p, F_1(u_1)\Hl{)},\cdots F_n(u_n)\)}{\(p, F_1(u_1),\cdots F_n(u_n)\)}{one bracket too many; compare (8)}
\MisW{194}{or-f-HN08-292}{5, p.~292}{\((F_1(u_1),\ldots F_n(u_n))\) auf \Hl{seinen} kleinsten Rest,}{\((F_1(u_1),\ldots F_n(u_n))\) auf \Hl{ihren} kleinsten Rest,}{it refers to die Funktion}
\Mis{195}{or-f-HN08-293}{5, p.~293}{\(\prod(w_i-w_k)\)}{\(\prod(w_i-w_k)^{2}\)}{so on pp.~\Go{en-f-HN08-294}{294} and \Go{en-f-HN08-295}{295}}
\Mis{196}{or-f-HN08-296}{5, p.~296}{\(\mu\), wenn \Hl{\(\mu\)} die niedrigste Potenz}{\(\mu\), wenn \Hl{\(p^{\mu}\)} die niedrigste Potenz}{\(\mu\) is the exponent; so on p.~\Go{en-f-HN08-295}{295} below}
\Mis{197}{or-f-HN08-299}{5, p.~299}{\(\overset{(i)}{\eta}_0^{p})\cdots(x-\overset{(i)}{\eta}_0^{p^{\Hl{f}-1}})\)}{\(\overset{(i)}{\eta}_0^{p})\cdots(x-\overset{(i)}{\eta}_0^{p^{\Hl{f_i}-1}})\)}{there are \(f_i\) factors}
\Mis{198}{or-f-HN08-302}{5, p.~302}{Potenz von \Hl{\(p\)} enthält; denn dann}{Potenz von \Hl{\(\mathfrak{p}_i\)} enthält; denn dann}{the contrast is with \(\mathfrak{p}_i^2\)}
\Mis{199}{or-f-HN08-303}{5, p.~303}{Potenz von \Hl{\(p\)} teilbar; im anderen}{Potenz von \Hl{\(\mathfrak{p}_i\)} teilbar; im anderen}{by (10a), p.~\Go{en-f-HN08-302}{302}}
\Mis{200}{or-f-HN08-306}{5, p.~306}{\(+U_2^{(p)}\Hl{\left(\pi_i^{(p)^{2}}\right)}\)}{\(+U_2^{(p)}\Hl{\left(\pi_i^{(p)}\right)^{2}}\)}{so in (2a), p.~\Go{en-f-HN08-299}{299}}
\Mis{201}{or-f-HN08-306}{5, p.~306}{\(U_2^{(p^{f-1})}\Hl{\left(\pi_i^{(p^{f-1})^{2}}\right)}\)}{\(U_2^{(p^{f-1})}\Hl{\left(\pi_i^{(p^{f-1})}\right)^{2}}\)}{so in (2a), p.~\Go{en-f-HN08-299}{299}}
\Mis{202}{or-f-HN08-307}{5, p.~307}{\(\mathfrak{F}_i(\overline{w},u_k)^{\Hl{e}}\)}{\(\mathfrak{F}_i(\overline{w},u_k)^{\Hl{e_i}}\)}{so in (5)}
\Mis{203}{or-f-HN08-316}{5, p.~316}{für \Hl{\(\mathfrak{p}\)} reguläre algebraische}{für \Hl{\(p\)} reguläre algebraische}{theorem (12), p.~\Go{en-f-HN08-303}{303}, requires regularity for \(p\); otherwise other prime divisors of \(p\) can divide \(\mathfrak{F}^{(0)}(\gamma)\)}
\Mis{204}{or-f-HN08-317}{5, p.~317}{eine Zahl \Hl{dieser} Körpers finden}{eine Zahl \Hl{dieses} Körpers finden}{}
\MisW{205}{or-f-HN08-318}{5, p.~318}{280 Mitte, \Hl{das} man eine algebraische}{280 Mitte, \Hl{daß} man eine algebraische}{}
\Mis{206}{or-f-HN08-318}{5, p.~318}{aufgestellten \Hl{Forderung} genügt.}{aufgestellten \Hl{Forderungen} genügt.}{the first of several}
\Mis{207}{or-f-HN08-318}{5, p.~318}{\(\Hl{(\text{und }p^{M})}\)}{\(\Hl{\ModB{\mon{p^{M}}}}\)}{the next line: modulo \(p^M\) congruent to one}
\Mis{208}{or-f-HN08-320}{5, p.~320}{jedem der \Hl{\(m\)} Koeffizienten \(A_d\),}{jedem der \Hl{\(m-d\)} Koeffizienten \(A_d\),}{\(A_d\) to \(A_{m-1}\); there are \(p^{f(m-d)}\) numbers}
\Mis{209}{or-f-HN08-323}{5, p.~323}{Vielfachen von \Hl{\(\beta\)} sind also nur}{Vielfachen von \Hl{\(\mathfrak{D}\)} sind also nur}{\(\beta\) is itself one of these multiples, p.~\Go{en-f-HN08-322}{322}}
\MisW{210}{or-f-HN08-325}{5, p.~325}{vollständiges Restsystem in bezug auf}{vollständiges Restsystem \Hl{der zu \(\mathfrak{G}\) teilerfremden Zahlen }in bezug auf}{\emph{Uncertain.} Only the \(\varphi(\mathfrak{G})\) residues prime to \(\mathfrak{G}\) are meant, as the proof says; the wording is uncertain}
\MisW{211}{or-f-HN08-329}{5, p.~329}{dieser Werte in (\Hl{5}) liefert eine nach}{dieser Werte in (\Hl{5a}) liefert eine nach}{the powers \(p^l\) stand in (5a); so below on this page}
\Mis{212}{or-f-HN08-329}{5, p.~329}{\(C_e(\varepsilon))=\pi^{e}-p\varphi(\varepsilon,\pi)\)}{\(C_e(\varepsilon))=\pi^{e}-p\varphi(\varepsilon,\pi)\Hl{=0}\)}{it is called an equation; compare (6)}
\Mis{213}{or-f-HN08-330}{5, p.~330}{\(\Hl{f}(x) = 0\)}{\(\Hl{F}(x) = 0\)}{so in (1), p.~\Go{en-f-HN08-327}{327}, and on p.~\Go{en-f-HN08-331}{331}}
\Mis{214}{or-f-HN08-331}{5, p.~331}{\(\Hl{F}(x)\)}{\(\Hl{G}(x)\)}{the coefficients of \(F(x)\) are rational from the start; compare (9)}
\MisW{215}{or-f-HN08-333}{5, p.~333}{wenn jede \Hl{ihrer} primitiven Zahlen}{wenn jede \Hl{seiner} primitiven Zahlen}{it refers to der Körper}
\Mis{216}{or-f-HN08-334}{5, p.~334}{\((x-\overline{\omega}_2)\ldots(x-\Hl{\overline{\omega}^{(\sigma)}}) = 0\)}{\((x-\overline{\omega}_2)\ldots(x-\Hl{\overline{\omega}_{\sigma}}) = 0\)}{the roots are \(\overline{\omega}_1\), \(\overline{\omega}_2\), \(\ldots\) \(\overline{\omega}_{\sigma}\)}
\MisW{217}{or-f-HN08-334}{5, p.~334}{zusammenhängen, wie die \Hl{der }\(n\) Zahlen \(\alpha_1\),}{zusammenhängen, wie die \(n\) Zahlen \(\alpha_1\),}{}
\Mis{218}{or-f-HN08-342}{5, p.~342}{\(\displaystyle G(\Hl{\alpha_1})\frac{\Theta_i}{t-\alpha_i}\)}{\(\displaystyle G(\Hl{t})\frac{\Theta_i}{t-\alpha_i}\)}{the product is formed first, then \(t=\alpha_1\) is put in; compare (7)}
\Mis{219}{or-f-HN08-343}{5, p.~343}{\(a_2\beta_{2(i)} + \cdots + \Hl{a_n\beta_{n(i)}}\)}{\(a_2\beta_{2(i)} + \cdots + \Hl{a_{\nu}\beta_{\nu(i)}}\)}{there are \(\nu\) numbers \(\beta\); so in (5), p.~\Go{en-f-HN08-342}{342}}
\Mis{220}{or-f-HN08-346}{5, p.~346}{\Hl{Gleichungsystemes} ausgesprochen}{\Hl{Gleichungssystemes} ausgesprochen}{Gleichungssystem in the next sentence}
\MisW{221}{or-f-HN08-349}{5, p.~349}{Teilbarkeit eines \Hl{Divisor} durch einen}{Teilbarkeit eines \Hl{Divisors} durch einen}{}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in these papers, and where one can read about it.\par
\Subhead{The \(p\)-adic numbers}
\KSym{HN97-84}{1, p.~84}{The first place}{This is a lecture that Hensel gave in Brunswick in September 1897, at Dedekind's invitation; the volume with it was printed in 1899. In it he expands algebraic numbers in powers of a prime number, as functions are expanded in powers of \(x-a\). E.~Selling had come near to this in 1865 with roots of congruences modulo high powers of \(p\) (B.~Petri, pp.~161--167). The word \(p\)-adic does not yet occur; congruences modulo a very high power \(p^{M}\) stand in its place.}
\KSym{HN08-37}{5, p.~37}{From expansions to fields}{The field \(K(p)\) was one of the examples that led E.~Steinitz to the general theory of fields of 1910 (\href{https://doi.org/10.1515/crll.1910.137.167}{\emph{J.~reine angew.\ Math.} 137, 167--309}); he says so in its introduction. J.~K\"ursch\'ak drew from Hensel's work the notion of a valued field and of its completion (\href{https://doi.org/10.1515/crll.1913.142.211}{\emph{J.~reine angew.\ Math.} 142 (1913), 211--253}). P.~Roquette tells this history (\href{https://www.mathi.uni-heidelberg.de/~roquette/hist_val.pdf}{\emph{History of Valuation Theory}, part~I}).}
\KSym{HN08-IV}{5, p.~IV}{One place for every prime, one for magnitude}{Hensel gives the rational numbers a place for every prime number and one more for their magnitude. A.~Ostrowski proved that there are no others (\href{https://doi.org/10.1007/bf02422947}{\emph{Acta Math.} 41 (1916), 271--284}). Hensel's pupil H.~Hasse showed that a quadratic form with rational coefficients represents a number as soon as it does so at every one of these places (\href{https://doi.org/10.1515/crll.1923.152.129}{\emph{J.~reine angew.\ Math.} 152 (1923), 129--148}). From this comes the principle of passing from the local to the global.}
\Subhead{Hensel's lemma}
\KSym{HN04a-80}{3, p.~80}{The theorem of 1904}{A decomposition of \(F(x)\) modulo a power of \(p\) that is high enough belongs to a decomposition in the field \(K(p)\). When the two factors have no common divisor modulo \(p\), the first power is enough; in this form it is called Hensel's lemma today. Gauss had a form of it in a paper that he did not print, and H.~K\"uhne proved it in 1903 for polynomials over a finite field in place of the integers (\href{https://doi.org/10.1515/crll.1903.126.102}{\emph{J.~reine angew.\ Math.} 126, 102--115}). How high the power has to be is seen here from the discriminant and in the book, more sharply, from the resultant (\Go{en-f-HN08-71}{5, p.~71}).}
\KSym{HN08-71}{5, p.~71}{The criterion for a root}{If \(F(\xi_0)\) contains \(p\) more often than the square of \(F^{\prime}(\xi_0)\) does, there is a root near \(\xi_0\). In this form the lemma stands in most textbooks. It stands already in the fourth paper, for the fields considered there (\Go{en-f-HN04b-24}{4, p.~24}). It is Newton's method for the domain of \(p\).}
\Subhead{Ramification and discriminant}
\KSym{HN08-219}{5, p.~219}{How often \(\mathfrak{p}\) divides the discriminant}{The two bounds for \(\overline{e}\) say that the exponent of \(\mathfrak{p}\) in the different is \(e-1\) when \(p\) does not divide \(e\), and otherwise lies between \(e\) and \(e-1+es\), where \(p^{s}\) is the power of \(p\) in \(e\). In books of today they stand in this form.}
\KSym{HN08-272}{5, p.~272}{Common inessential divisors}{A prime number can divide the discriminants of all integers of a field without dividing the discriminant of the field. Dedekind gave the first example in 1871 and proved in 1878 when it happens: when among the prime divisors of \(p\) some degree occurs more often than there are irreducible polynomials of this degree modulo \(p\). Hensel worked on the question in his thesis of 1884; in 1894 he gave Dedekind's criterion and a second one of his own (\href{https://doi.org/10.1515/crll.1894.113.128}{\emph{J.~reine angew.\ Math.} 113, 128--160}). \S~4 of the tenth chapter derives them with the new method. F.~Q.~Gouv\^ea and J.~Webster have translated the papers of Dedekind (\href{https://arxiv.org/abs/2107.08905}{arXiv 2107.08905}) and the one of 1894 (\href{https://arxiv.org/abs/2108.05327}{arXiv 2108.05327}) into English.}
\Subhead{Transcendental numbers}
\KSym{HN04a-51}{3, p.~51}{A hope of 1904}{Hensel expects from his theory general criteria for a number to be transcendental. In a lecture in Meran in September 1905 he believed that he had proved in this way that \(e\) is transcendental. But for the domain of each \(p\) the exponential series gives a function of its own, and nothing ties its values to the real number \(e\): a series of rational numbers can converge in magnitude and for the domain of \(p\) and have two different sums. O.~Perron pointed out the gap in 1906 (B.~Petri, p.~282). J.-P.~B\'ezivin and P.~Robba carried out something of his idea in 1989 with a \(p\)-adic proof of the theorem of Lindemann and Weierstrass (\href{https://doi.org/10.2307/1971488}{\emph{Ann.\ of Math.} 129, 151--160}). The last chapter of the book examines when such series give the right sum in both senses.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{H.~F.~Baker, \emph{Abel’s Theorem and the Allied Theory Including the Theory of the Theta Functions} (Cambridge: University Press, 1897).\enspace\href{https://archive.org/details/abelstheoremalli00bakeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-91}{91}}
\GRef{2}{George Chrystal, \emph{Algebra: An Elementary Text-Book}, part~II, second edition (London: Adam and Charles Black, 1900; reprint of 1906).\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-94}{94}}
\GRef{3}{L.~E.~Dickson, Hensel's Theory of Algebraic Numbers, \emph{Bulletin of the American Mathematical Society}~17 (1910), 23--36.\enspace\href{https://doi.org/10.1090/S0002-9904-1910-01993-5}{\sffamily\footnotesize [Online]}}{\Go{g-62}{62}, \Go{g-67}{67}, \Go{g-92}{92}}
\GRef{4}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations} (New York: Wiley, 1903).\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-16}{16}, \Go{g-17}{17}, \Go{g-29}{29}, \Go{g-61}{61}, \Go{g-121}{121}, \Go{g-149}{149}}
\GRef{5}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~I, \emph{Divisibility and Primality} (Washington: Carnegie Institution, 1919).\enspace\href{https://archive.org/details/historyoftheoryo01dick}{\sffamily\footnotesize [Online]}}{\Go{g-22}{22}, \Go{g-26}{26}, \Go{g-38}{38}, \Go{g-128}{128}}
\GRef{6}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-81}{81}, \Go{g-91}{91}, \Go{g-105}{105}, \Go{g-110}{110}, \Go{g-112}{112}, \Go{g-114}{114}, \Go{g-119}{119}, \Go{g-122}{122}}
\GRef{7}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, \emph{Functions of a Complex Variable}, translated by Earle Raymond Hedrick and Otto Dunkel (Boston: Ginn, 1916).}{\Go{g-107}{107}, \Go{g-137}{137}}
\GRef{8}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-31}{31}, \Go{g-81}{81}, \Go{g-104}{104}, \Go{g-109}{109}, \Go{g-110}{110}, \Go{g-111}{111}, \Go{g-112}{112}, \Go{g-113}{113}, \Go{g-115}{115}, \Go{g-116}{116}, \Go{g-137}{137}, \Go{g-139}{139}, \Go{g-144}{144}, \Go{g-145}{145}, \Go{g-147}{147}}
\GRef{9}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-8}{8}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-13}{13}, \Go{g-14}{14}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-32}{32}, \Go{g-46}{46}, \Go{g-48}{48}, \Go{g-51}{51}, \Go{g-72}{72}, \Go{g-77}{77}, \Go{g-93}{93}, \Go{g-95}{95}, \Go{g-97}{97}, \Go{g-108}{108}, \Go{g-128}{128}}
\GRef{10}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-16}{16}, \Go{g-17}{17}, \Go{g-29}{29}, \Go{g-94}{94}, \Go{g-108}{108}, \Go{g-121}{121}, \Go{g-122}{122}, \Go{g-149}{149}}
\GRef{11}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-8}{8}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-25}{25}, \Go{g-32}{32}, \Go{g-38}{38}, \Go{g-39}{39}, \Go{g-46}{46}, \Go{g-48}{48}, \Go{g-51}{51}, \Go{g-52}{52}, \Go{g-55}{55}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-60}{60}, \Go{g-77}{77}}
\GRef{12}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, fourth edition (Dublin: Hodges, Figgis, 1882).\enspace\href{https://archive.org/details/treatiseanalytic00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-98}{98}}
\GRef{13}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-13}{13}, \Go{g-14}{14}, \Go{g-27}{27}, \Go{g-95}{95}}
\GRef{14}{E.~C.~Titchmarsh, \emph{The Zeta-Function of Riemann} (Cambridge: University Press, 1930).}{\Go{g-102}{102}, \Go{g-103}{103}}
\GRef{15}{Oswald Veblen and John Wesley Young, \emph{Projective Geometry}, volume~I (Boston: Ginn, 1910).\enspace\href{https://archive.org/details/projectivegeomet01vebluoft}{\sffamily\footnotesize [Online]}}{\Go{g-98}{98}}
\GRef{16}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-74}{74}, \Go{g-103}{103}, \Go{g-104}{104}, \Go{g-105}{105}, \Go{g-107}{107}, \Go{g-109}{109}, \Go{g-111}{111}, \Go{g-113}{113}, \Go{g-114}{114}, \Go{g-115}{115}, \Go{g-116}{116}, \Go{g-139}{139}, \Go{g-144}{144}, \Go{g-145}{145}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This volume holds five of the writings in which Kurt Hensel founded the \(p\)-adic numbers: the lecture of 1897, the papers of 1901, 1904 and 1905, and the book \emph{Theorie der algebraischen Zahlen} of 1908. His thought is that a number can be expanded in powers of a prime number as a function is expanded in powers of \(x-a\), so that the prime numbers play the part of the points of a surface. From this he builds algebra anew for the domain of one prime: equations, factors, fields, prime divisors, and at the end the discriminant of a field.\par
\Subhead{The author}
\noindent Kurt Hensel was born in K\"onigsberg on 29~December 1861, a grandson of the composer Fanny Hensel, born Mendelssohn. He studied in Bonn and Berlin, above all with Leopold Kronecker, whose works he edited, and taught in Berlin and from the autumn of 1902 in Marburg, where he became emeritus in 1929. Helmut Hasse, Abraham Fraenkel and Alexander Ostrowski learned from him. He died in Marburg on 1~June 1941.\par
\Subhead{Earlier translations}
\noindent Daniel E.~Otero translated the preface and the first four chapters of the book for the reading group ORESME at Xavier University in 2018 (\href{https://www.exhibit.xavier.edu/oresme_2018Oct/1/}{\emph{Theory of Algebraic Numbers}}, not published in print). We could not obtain the text and have not compared it. We found no translation of the four papers. L.~E.~Dickson described the book in English when it was new (\href{https://doi.org/10.1090/S0002-9904-1910-01993-5}{\emph{Bull.\ Amer.\ Math.\ Soc.} 17 (1910), 23--36}) and named some of its mistakes; we have compared his words and his corrections with ours, and he had noticed three of the places where the mathematics is not right. Birgit Petri explains the four papers step by step in her dissertation (\href{https://tuprints.ulb.tu-darmstadt.de/2785/}{\emph{Perioden, Elementarteiler, Transzendenz. Kurt Hensels Weg zu den \(p\)-adischen Zahlen}}, Darmstadt, 2011). Our notes on their history rest partly on it. We searched on 29~December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, Scribd and zbMATH, and on the web by the titles in both languages.\par
\Subhead{Reading the text}
\noindent The writings are numbered in the order of their dates. The \Go{list-1}{contents} give the page of each one in both languages. The words at the head of a page open the same paper in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par
\noindent When Hensel refers to a formula or a section of the same paper, the reference is a link.\par
\Subhead{The original text}
\noindent The text follows the first printings: \emph{Jahresbericht der Deutschen Mathematiker-Vereinigung}~6, \emph{Mathematische Annalen}~55, \emph{Journal f\"ur die reine und angewandte Mathematik}~127 and~128, and \emph{Theorie der algebraischen Zahlen. Erster Band}, Leipzig and Berlin: Teubner, 1908. A second volume did not appear.\par
\noindent The text is an AI transcription of 468 printed pages. Two AI models read each page independently of each other. On 401 pages the two readings were the same, apart from different ways of writing the same print; the 219 differences on the other 67 were decided on the photographs. The list of misprints that Hensel put at the end of his book has been carried out in the text; it is not repeated here. The table of contents of the book and the publisher's ten pages of announcements at its end are left out; our own contents list the chapters. Not in this volume are his other writings of these years on the same subject: the paper on the invariants of a field and the lecture in Meran, both of 1905, and the long exposition of 1907 (\emph{J.~reine angew.\ Math.} 129, \emph{Jahresbericht} 14 and 16). At the end four runs of Claude Opus 5.6 at effort high read 48~pages of this volume and of five others, drawn at random, sign by sign against the photographs; a program had put 96~errors into them. They found all of them, and besides one difference from the print, in the spacing of a word. \par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 206 in all, and besides them 15 uncertain places.
\par
\noindent \emph{What was not checked.} Letters that look alike, such as \(a\) and \(\alpha\), can be mistaken for each other by both readers at once, and no special comparison of them was made. The misprints in the list are those that came to light; nobody went through all proofs.\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Hensel, a patient teacher who explains with small examples, repeats himself on purpose and returns again and again to his comparison of numbers with functions. It had the glossary and the sentences in which the author explains his own words. The formulas were not given to the model to write: a program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, 64 words had been changed on purpose so that the sense was wrong; they found all of them. Titles of works stay in their own language, and so do quotations in a third language, with an English version at the foot of the page. The notes with a~Q are ours. The \Go{glossary}{glossary} names works in English that use the terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 29~December 2026. Claude Opus 5.6 at effort low, in eleven runs, made the first reading, Claude Sonnet 5.6 at effort low, in eleven runs, the second. Claude Opus 5.6 at effort medium decided the differences, in three runs. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Claude Opus 5.6 at effort medium, in 16 runs, read the English beside the original; besides the words changed on purpose these readers had 91 suggestions, of which 83 were taken in. Claude Opus 5.6 at effort high tested the notes on misprints in ten runs. Claude Opus 5.6 at effort max wrote the programs, compiled the glossary, wrote the guide to the notation and the notes, looked through the results of the others and set the reader.\par\smallskip
\noindent The photographs come from the \href{https://gdz.sub.uni-goettingen.de}{G\"ottingen digitization center} and the \href{https://archive.org}{Internet Archive}. The text was newly transcribed and typeset from them. No photographs are reproduced here. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/hensel-papers}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}